%% file: TOME.tex
\documentclass[11pt,oneside,openany]{book}
\usepackage{series}
\usepackage{hislayer}
\input{TOME_PREAMBLE}
\begin{document}
\frontmatter
\hypersetup{pdftitle={Book II, Tome A: The Climb to the Motives. De Rham cohomology, crystals, Barsotti–Tate groups, connections and the divided-power de Rham complex},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode},pdfsubject={The algebraic geometry of Alexander Grothendieck and its development; working version of 16 December 2026}}%
\begin{titlepage}
\centering
\vspace*{12mm}
{\large The algebraic geometry of Alexander Grothendieck\par and its development\par}
\vspace{20mm}
{\Large Book~II\quad Tome~A\par}
\vspace{8mm}
{\Huge\bfseries The Climb\par to the Motives\par}
\vspace{9mm}
{\large De Rham cohomology, crystals, Barsotti--Tate groups,\par connections and the divided-power de Rham complex\par}
\vfill
{\large AI-created by GPT-6 Astra (OpenAI), ChatGPT Pro mode\par}
\vspace{2mm}
{\normalsize No human review.\par}
\vspace{7mm}
{\large Working version of 16 December 2026\par}
\vspace{2mm}
{\normalsize Unfinished. The series will be continued.\par}
\vspace{8mm}
\begin{withouthis}
\begin{minipage}{\textwidth}\small\seriesfrontnote\end{minipage}\par
\end{withouthis}
\end{titlepage}
\input{his/front.tex}

\chapter*{The subject and this text}
\addcontentsline{toc}{chapter}{The subject and this text}
We study the passage from infinitesimal neighborhoods to cohomology in
positive and mixed characteristic. Divided powers keep the information
that ordinary powers lose when factorials vanish. Crystals express
transport through nilpotent thickenings; Frobenius and Cartier record
the additional structure imposed by characteristic~$p$. For curves,
their interaction already determines canonical pairings, deformation
parameters and two distinct Frobenius ranks.

We write as of 14 December 2026. A proved assertion in the text has the
hypotheses displayed with it. An assertion whose argument has an
unresolved step is separated from the proved results. The historical
locators refer to the numbered cotes and scan pages in the
\href{https://grothendieck.umontpellier.fr/archives-grothendieck/}{Montpellier archive}.
We distinguish the mathematical statement on a page from its present
formulation and from the proof that establishes that formulation.

\section*{Authorship}
This tome is AI-produced by GPT-6 Astra (OpenAI), ChatGPT Pro mode, December 2026. No human expert has checked its mathematics. Claude Opus 5.5 (Anthropic), at effort max and at effort high, and Claude Fable 5.2 (Anthropic), at effort max, edited it for publication on 15 and 16 December 2026: they wrote the front matter, put the bibliography in order and edited the wording, inside statements and proofs as well. The mathematics is GPT-6 Astra's.
Our mathematical text is dedicated to the public domain under CC0~1.0.

Finite computations test the stated identities and their failure cases;
they do not replace proofs over arbitrary bases. 

\input{chapters/00_plan}
\input{chapters/00_new_findings}
\tableofcontents
\mainmatter
\input{TOME_CONTENTS}

\backmatter
\bibliographystyle{plainnat}
\bibliography{TOME_references}
\end{document}

%% file: TOME_PREAMBLE.tex
\ifLuaTeX
  \directlua{collectgarbage("setpause",110);collectgarbage("setstepmul",400)}
  \AddToHook{shipout/after}{\directlua{collectgarbage("collect")}}
\fi
\usepackage{graphicx}
\makeatletter
\ifhislayer
  \protected\long\def\margin#1{%
    \ifmmode\ARCH@queuemathnote{#1}%
    \else\ifinner\ARCH@queuenote{#1}%
    \else\ARCH@blocknote{#1}\fi\fi}
  \protected\def\mspage#1{%
    \ifmmode\text{{\footnotesize\ArchiveMark{mspage}\textsf{[his p.~#1]}}}%
    \else{\footnotesize\ArchiveMark{mspage}\textsf{[his p.~#1]}}\fi}
\fi
\makeatother
\hypersetup{pdftitle={The climb to the motives, Book II, Tome A},pdfauthor={AI-produced: GPT-6 Astra (OpenAI), ChatGPT Pro mode}}
\setlist{itemsep=0.25em,topsep=0.5em,leftmargin=*}
\UseMicrotypeSet[protrusion]{alltext-nott}

\newtheorem{computation}[theorem]{Computation}

\newcommand{\OO}{\mathcal O}
\newcommand{\FF}{\mathbf F}
\newcommand{\ZZ}{\mathbf Z}
\newcommand{\QQ}{\mathbf Q}
\newcommand{\PP}{\mathbf P}
\newcommand{\Affine}{\mathbf A}
\newcommand{\GG}{\mathbf G}
\newcommand{\dd}{\mathrm d}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\Lie}{Lie}
\newcommand{\sourceplace}[2]{\sourcecredit{Grothendieck's manuscript discussion \cite[cote~#1, scans~#2]{GrothCote#1}.}}
\newcommand{\resultstatus}[1]{\par\smallskip\noindent\textit{Status.} #1\par\smallskip}
\newcommand{\proofidea}{\par\smallskip\noindent\textit{Proof mechanism.} }
\usepackage{tome_library_links}
\newcommand{\unresolvedpart}{\section{Statements not yet established}}

\providecommand{\noopsort}[1]{}

%% file: chapters/00_plan.tex
\chapter*{Plan of the tome}
\label{ch:plan}
\markboth{Plan of the tome}{Plan of the tome}
\addcontentsline{toc}{chapter}{Plan of the tome}
The chapters below give the mathematical order of the whole tome.
``Printed'' identifies material present in this edition, rather than a
claim that every question of that subject has been settled. Chapter~\ref{ch:universal-extensions-reconstruction}
is written in part.

\paragraph{Chapter~1. Divided powers, principal parts and infinitesimal transport}
Finite divided-power coefficient algebras and ordinary diagonal systems control infinitesimal transport.
Manuscripts: cotes~5,~7,~129.
Printed, p.~\pageref{sec:divided-powers-transport}.

\paragraph{Chapter~2. Infinitesimal sites, crystals and de Rham comparisons}
Ordinary crystals, stratifications, and completed diagonal complexes are compared at their precise coefficient scope.
Manuscripts: cotes~5,~6,~7,~10.
Printed, p.~\pageref{sec:infinitesimal-sites}.

\paragraph{Chapter~3. Frobenius, Cartier descent and crystalline realizations}
Frobenius descent and divided-power realizations are developed with their distinct completeness and coefficient hypotheses.
Manuscripts: cotes~4,~5,~7,~46,~93.
Printed, p.~\pageref{sec:crystals-cartier}.

\paragraph{Chapter~4. Finite group schemes, Barsotti--Tate groups and Dieudonn\'e crystals}
Finite and formal group schemes are compared with their Dieudonné and co-Lie data.
Manuscripts: cotes~6,~8,~9,~43,~46,~54,~129.
Printed, p.~\pageref{ch:finite-groups-dieudonne}.

\paragraph{Chapter~5. Universal extensions, deformation and integral reconstruction}
Universal extensions, filtered deformation data, and complete-base reconstruction are treated together with their integral obstructions.
Manuscripts: cotes~6,~8,~9,~100,~128,~129,~131,~133.
In progress, p.~\pageref{ch:universal-extensions-reconstruction}.

\paragraph{Chapter~6. Finite torsion and special inertia}
Finite torsion and its inertia representations are studied through their integral and crystalline structures.
To be written.

\paragraph{Chapter~7. Integral and Frobenius-stable Lefschetz theorems}
Restriction maps are studied with integral coefficients and Frobenius-stable structures.
To be written.

\paragraph{Chapter~8. Ordinary hypersurfaces and finite monodromy}
Ordinary hypersurfaces provide geometric tests of finite and crystalline monodromy.
To be written.

\paragraph{Chapter~9. Theta systems and Frobenius ranks}
Theta constructions and the distinct Frobenius ranks are compared in families.
To be written.

\paragraph{Chapter~10. Nonordinary theta monodromy}
The monodromy of theta constructions is studied beyond the ordinary locus.
To be written.

\paragraph{Chapter~11. Gauss--Manin connections, Picard--Fuchs equations and projective connections}
Connections and differential equations organize the variation of cohomology.
Manuscript: cote~93.
To be written.

\paragraph{Chapter~12. Cartier trace, exact-form duality and curve Frobenius}
Cartier trace determines exact-form pairings, their normalizations, and the two Frobenius ranks of curves.
Manuscript: cote~93.
Printed, p.~\pageref{sec:cartier-trace-pairing}.

\paragraph{Chapter~13. Weak-formal cohomology and rigid comparison}
Weak-formal constructions are compared with rigid and crystalline cohomology at their stated scopes.
To be written.

\paragraph{Chapter~14. Witt groups, polynomial laws and representation operations}
Witt coordinates and polynomial laws describe integral operations and their representation-theoretic forms.
Manuscripts: cotes~133,~136.
To be written.

\paragraph{Chapter~15. Simplicial models, universal cochains and reconstruction}
Simplicial constructions organize universal cochains and reconstruction statements.
Manuscripts: cotes~136,~137.
To be written.

\paragraph{Chapter~16. Divided-power forms, integral repairs and numerical obstructions}
Integral divided-power forms are studied together with torsion obstructions and corrected comparison statements.
Manuscript: cote~136.
To be written.

\paragraph{Chapter~17. Coalgebras, shadows and automorphisms of operations}
Coalgebraic structures and automorphisms describe the information retained by universal operations.
Manuscripts: cotes~136,~137,~153.
To be written.

\paragraph{Chapter~18. Crystalline and prismatic comparison}
Modern comparison theorems place the preceding crystalline constructions in their current framework.
To be written.

\paragraph{Appendix~A. Descent, coefficients and mathematical crosslinks}
Further results are placed where their descent and coefficient arguments connect to the tome.
To be written.

\paragraph{Appendix~B. Manuscript questions and unsettled sources}
Questions from the manuscripts whose exact subject or source is not yet settled are listed, each with its current status.
To be written.

Further material from the manuscripts has not yet been placed. Its mathematical placement will determine whether the chapter divisions above need refinement.

%% file: chapters/00_new_findings.tex
\chapter*{New findings}
\markboth{New findings}{New findings}
\addcontentsline{toc}{chapter}{New findings}
The entries below collect the extensions, corrections and explicit
obstructions proved in this tome. Their mathematical antecedents are
credited at the proofs, and a correction of a historical formula is
distinguished from a new theorem.

The finite divided-power coefficient rings admit exact translated
coefficient ideals for every intermediate ordinary quotient. These
ideals determine the scalar annihilator and, over an unramified
discrete valuation ring, the length; the proof appears on
pages~\pageref{thm:pd-normal-form} and
\pageref{cor:pd-annihilator-length}.

An ordinary quotient of those rings need not inherit divided powers,
and the universal cutoff structure need not agree with the canonical
structure on the coefficient base. The first binary quotient and the
initial truncation give the two explicit obstructions on
pages~\pageref{ex:pd-theta-quotient} and
\pageref{ex:pd-base-compatibility}.

For canonical powers of \(p^t\), the optimal exponent at exact weight
\(m\) is \(tm-v_p(m!)\), over every \(\ZZ_{(p)}\)-algebra.
The least uniform cutoff is determined by all later weights; the
binary boundary can have no finite cutoff. The precise theorem and
its sharpness proof appear on page~\pageref{thm:pd-canonical-weight}.

Two torsion-free rings show why ambient integrality of
\(x^n/n!\) does not suffice for divided powers on the specified
principal ideal. Their distinct constructions appear on
pages~\pageref{ex:pd-nonnormal} and
\pageref{ex:pd-three-generator-ring}.

The canonical structure on \((2)\subset\ZZ/4\) makes the weighted
logarithm finite but sends \(3\) to zero, while the exponential does
not terminate. This disproves the proposed inference from the weaker
weighted cutoff to inverse exponential and logarithm maps;
see page~\pageref{ex:pd-weak-logarithm}.

Three local corrections to the specified Kmail--Kozak--Miller preprint
retain its general theorem on differentials: the degree-\(p\) rule
needs its product term, its displayed relation needs a minus sign,
and its prime operators factor through ordinary indecomposables
rather than the indicated PD quotient. The detectors appear on
pages~\pageref{ex:pd-derivation-term},
\pageref{ex:pd-presentation-sign} and
\pageref{ex:pd-indecomposables}.

The characteristic-two finite detector in Stacks Tag~07LJ requires a
mixed \(de\,uv\) term in its divided square. We give the corrected
operations within an explicit generating polynomial valid at every
prime. Its uniform divided-power cutoff and nonzero detector are
proved on page~\pageref{prop:pd-all-prime-detector}.

The clean prime-power presentation question has an explicit ordinary
ring answer on page~\pageref{prop:pd-envelope-presentation-2}.
The classical principal-envelope relations retain powers of
annihilators; replacing them by linear annihilator relations changes
the ring, as the dual-number example on
page~\pageref{prop:pd-envelope-presentation-3} shows.
An independent operation family on a fixed ideal can satisfy the
weaker ordinary relations and fail PD iteration;
see page~\pageref{ex:pd-weaker-operation-list}.

The higher-diagonal coefficient systems are cartesian in the ordinary
pro-category, with one explicit cofinal bound valid for arbitrary
coefficient sheaves. The canonical comparison can nevertheless fail
to be invertible when only fixed additive shifts are allowed.
The precise comparison and its polynomial counterexample appear on
pages~\pageref{thm:transport-cartesian} and
\pageref{ex:transport-cartesian-ar}. The latter assertion concerns
the canonical map; it does not assert that every abstract isomorphism
between the two systems is impossible.

For a flat morphism locally of finite presentation over a locally
Noetherian base, ordinary crystals are recovered from coherent
stratifications, or from flat stratifications of arbitrary rank.
Flatness on the original scheme forces flatness on every test.
The completed-graph construction and its two effectivity arguments
are proved on page~\pageref{thm:ordinary-coefficient-comparison}.
Maps from an arbitrary source crystal are recovered when the target
has coherent or flat evaluation; see
page~\pageref{cor:ordinary-horizontal-hom}.

Two finite free families show why those conditions matter.
A non-Noetherian square-zero base admits a nonidentity automorphism
of its rank-one structure crystal invisible on the original scheme.
Over a regular Noetherian base a nonzero morphism with a noncoherent,
nonflat target can likewise disappear under evaluation.
Their all-test formulas and nonzero witnesses appear on
pages~\pageref{ex:ordinary-ghost-nonnoetherian} and
\pageref{ex:ordinary-ghost-coherent-boundary}.

Over an arbitrary characteristic-\(p\) base, relative Frobenius
division describes ordinary crystals with unrestricted
quasi-coherent coefficients. Module purity gives effective descent
of stratifications, and a bounded relative Frobenius factor gives
the relative cuspidal comparison. The statements and proofs are on
pages~\pageref{thm:ordinary-frobenius-division},
\pageref{prop:pure-homeomorphism-stratification} and
\pageref{thm:cuspidal-ordinary-comparison}, with the classical
field antecedents credited there.

Actual completed formalization has an explicit additive resolution
and a factorial-free wedge comparison. The latter is a
quasi-isomorphism in the stated smooth rational setting.
The coefficient spectral sequence retains its additional
cohomology and completion hypotheses; see
pages~\pageref{thm:completed-formalization},
\pageref{thm:completed-cohomology-spectral-sequence} and
\pageref{thm:completed-wedge-comparison}.

A rank-one free two-term complex on the smooth rational affine
line disproves the proposed flatness criterion for actual completed
sheaf cohomology. Its completed terms and both cohomology sheaves
are flat, but a nonzero class disappears at every finite outer
diagonal order. The proof and exact common-denominator kernel are
on pages~\pageref{prop:ci-actual-sheaf-counterexample}
and~\pageref{prop:ci-actual-sheaf-kernel}. The positive module,
order-zero and simultaneous local lifting comparisons are on
page~\pageref{prop:ci-positive-realizations}.

The ordinary Hodge-completed derived de Rham complex for
\(\QQ[[t]]\to\QQ[x]\) has surjective ordinary differential,
whereas multiplying that differential by \(t\) leaves a nonzero
degree-one quotient. This corrects the specified identification
in Antieau's version-one Theorem~10.3 and proof; the precise
scope and calculation are on
page~\pageref{counterexample:scaled-derived-de-rham}.

On the singular identity base \(K[\epsilon]/(\epsilon^2)\),
the derived relative operators of the residue module have nonzero
cohomology in every nonnegative degree. This refutes the
unrestricted boundedness clause in the introduction of the
preprint of Jeffries, Mallory, Miller, Pollitz and Quinlan-Gallego
on dg models for derived differential operators; its separate perfect-object
theorem is retained. The complete resolution is on
page~\pageref{counterexample:derived-operators-unbounded}.

Two worked calculations fix further comparison boundaries.
The full exterior de Rham complex of the rational cusp contracts,
although its two-term truncation has two degree-one classes.
The Legendre connection in characteristic three has a nonzero
square-zero curvature matrix, computed using reductions that
remain valid in that characteristic. See
pages~\pageref{ex:cusp-full-de-rham} and
\pageref{prop:legendre-pcurvature-three}; neither calculation is
presented as a new general comparison theorem.

The integral ordinary Witt comparison is a known theorem, with
its source credit and proof conventions on
page~\pageref{thm:integral-witt-comparison}.
Its local computation uses actual nilpotent quotients of the
Witt envelope, and its descent uses an fpqc cover defined on
the closed part of a test. The Artin--Schreier--Witt step is
a derived sheaf fiber; pointwise surjectivity of \(F-1\)
already fails on \(W(\FF_p)\). These clarifications retain
the integral theorem, including its torsion.

The image-ring form of inverse Cartier permits a noninjective relative
Frobenius and an infinite \(p\)-basis. Its split cohomology proof is on
page~\pageref{thm:ch03-ct-inverse-cartier}; the finite free universally
open example on page~\pageref{ex:ch03-ct-nonreduced} disproves the
proposed reducedness inference and shows why that coefficient ring
matters.

For a finite \(p\)-basis, explicit matrix units give Cartier descent
for arbitrary coefficient modules over the image ring, including
nonreduced rings of constants. The full construction and finite
Taylor inverse are on pages~\pageref{thm:ch03-ct-matrix-algebra}
and~\pageref{thm:ch03-ct-image-descent}; the classical field and
smooth forms retain their source credits.

An infinite \(p\)-basis does not give the same full endomorphism
algebra or the finite dual tensor description of \(p\)-curvature.
The two explicit counterexamples are on
page~\pageref{subsec:ch03-ct-infinite-boundary}.
The intrinsic tensor and connection-variation conventions, including
characteristic two, are proved on
pages~\pageref{thm:ch03-ct-intrinsic-p-curvature}
and~\pageref{prop:ch03-ct-connection-affine}.

Local logarithms over the image ring follow both from a horizontal
projector and from matrix innerness. The proofs and exact unit
kernel are on pages~\pageref{cor:ch03-ct-local-logarithms}
and~\pageref{prop:ch03-ct-unit-kernel}; the rational-function quotient
and normal-domain unit injection are proved on
pages~\pageref{prop:ch03-ct-rational-kernel}
and~\pageref{prop:ch03-ct-normal-unit-kernel}.

For a smooth proper geometrically connected scheme over a perfect
field, global Cartier-fixed forms are \(\Pic(X)[p]\); the explicit
cocycle proof is on page~\pageref{thm:ch03-ct-picard-p}.
The two characteristic-five elliptic calculations on
page~\pageref{ex:ch03-ct-elliptic-five} give groups with five and one
elements, while an independent degree calculation gives full kernel
group schemes of rank \(25\) in both cases.

A zero-\(p\)-curvature vector bundle has local horizontal frames,
but the descended module \(k[x]/(x^p)\) cannot be pulled back from a
\(k\)-vector space even \emph{étale} locally at the origin.
The precise implication structure and the counterexample are on
pages~\pageref{prop:ch03-ct-horizontal-frames}
and~\pageref{ex:ch03-ct-torsion-module}.

The Frobenius kernel of an affine group uses the ideal generated by
elementwise \(p^n\)-th powers, not the ordinary \(p^n\)-th ideal
power. The all-base calculation and the two-dimensional additive
group detector correcting scan~19 are on
page~\pageref{prop:ch03-frobenius-kernel-ideal}.

A sixteen-dimensional local rational algebra has a nonzero
\(f=x^5+y^5+x^3y^3\) with \(\dd f=0\).
Two independent dimension arguments and the full reduction are on
page~\pageref{ex:ch03-artin-sixteen}.
The finite-target transitivity and continuous formal-branch
calculations, with their two distinct finiteness alternatives,
appear on pages~\pageref{prop:ch03-finite-target-transitivity}
and~\pageref{prop:ch03-formal-branches}.

The exact obstruction to an integrable line connection in
characteristic zero lies in \(\mathbb H^2(F^1\Omega^\bullet)\).
Its map to the usual de Rham Chern class, and the hypotheses under
which vanishing of that image suffices, are proved on
page~\pageref{prop:ch03-line-obstruction}.

The displayed Taylor arrow in Bhatt--de Jong's specified version
requires the opposite displacement from the one printed there;
an actual square-zero test detects the imbalance on
page~\pageref{ex:ch03-taylor-sign}.
The unrestricted quasi-coherent algebraization wording also needs
completeness: the nonzero module \(\QQ_p\) disappears at every finite
level, as shown on page~\pageref{ex:ch03-qcoh-algebraization}.

Actual differential modules of a quotient system do not give
unshifted coordinate endomorphisms on each quotient.
The polynomial test on page~\pageref{ex:ch03-quotient-differentials}
corrects that identification in the specified Masullo version.
A genuine first-order PD construction with the required shifted
cutoff is proved on page~\pageref{prop:ch03-first-order-pd-cutoff}.

A principal square-zero PD ideal can have \(\gamma_2=0\) while
failing every factorial-weighted cutoff. Its complete PD identities
are verified on page~\pageref{ex:ch03-pd-product}.
The same product example has a weighted completion strictly larger
than its ordinary completion, while the canonical \(2\)-adic
example distinguishes cofinality from fixed-index equality;
see page~\pageref{ex:ch03-weighted-noncompletion}.

An actual objectwise quasi-coherent sheaf on the weighted PD site
has \(H^1=\FF_p[[t]]/\FF_p[t]\), although its ordinary-limit ambient
\v{C}ech complex is zero. The all-test construction and two proofs
of the derived-limit comparison on
page~\pageref{ex:ch03-pd-sheaf-derived-limit} correct the unrestricted
noncrystal assertion in Masullo's Proposition~5.2.1.

The actual integral crystal \(Q_T=\OO_T/p\) has nonfree thickening
values despite its free value on the special fiber. On the affine
line its endomorphism rings are \(k\) on the ordinary infinitesimal
site and \(k[x^p]\) on the PD site. The proofs on
pages~\pageref{ex:ch03-integral-inf-pd-torsion}
and~\pageref{prop:ch03-integral-inf-pd-endomorphisms}
correct three unqualified preliminary assertions in
Esnault--Shiho's published text; the example becomes zero rationally
and does not refute their rational theorem.

The rational connection \(\dd+\dd t/p\) on the restricted formal
line has no nonzero finite stable integral submodule.
The valuation and iterated-denominator proofs are on
page~\pageref{ex:ch03-no-integral-lattice}; the general essential-image
question is retained with its category requirements.

For the uniformizers \(\pi\) and \(\pi+\pi^2\), with \(\pi^4=2\),
the mixed delta-envelope of Abhinandan and Youcis's Construction~3.18
has no stipulated ordinary evaluation map. The forced impossible square
modulo two is computed on page~\pageref{ex:ch03-mixed-uniformizer};
this corrects the construction without refuting their intrinsic
comparison theorem.

For structural coefficients, the restricted locally retracting PD site
has the precise affine cohomology formula and, for separated \(X/S\),
a global formula in actual inverse-limit sheaves over an arbitrary base.
The PD quotients, one-test comparison and countable telescope are
proved on pages~\pageref{thm:ch03-drst-affine}
and~\pageref{thm:ch03-drst-global}.

The parallel-arrow topos construction includes an explicit small
generator argument, adapting the cited SGA foundations on
page~\pageref{thm:ch03-ft-existence}.
For one operator an exact free-object functor proves the derived
direct-image comparison; two operators admit an actual degree-zero
coinduction counterexample, including invertible structures.
These proofs appear on pages~\pageref{thm:ch03-ft-single-derived}
and~\pageref{ex:ch03-ft-coinduction}.

The quotient pairing selected by Cartier uses the index $i+j=p$ and has
determinant $(-1)^{(p+1)/2}$ for odd~$p$. Its ordered-wedge normalization
squares to the determinant pairing multiplied by that sign's inverse.
These are corrections of the formulas on cote~93, scans~183--185;
their proofs appear on pages~\pageref{prop:c-trace-quotient-pairing}
and~\pageref{prop:c-trace-pfaffian}.

The characteristic-two matrix also corrects the alternation adjective
in Tong's published discussion, Section~1.2.1, immediately before
Proposition~1.2.1.1, p.~526. Perfection and the characteristic-two
square-root construction are unchanged; see
page~\pageref{prop:c-trace-quotient-pairing}.

In characteristic two the canonical square root belongs to the
Frobenius twist. A smooth conic over $\FF_2(s,t)$ proves that the twist
cannot generally be removed. An imperfect separably closed field
refutes the assertion that every imperfect field of characteristic two
admits a smooth conic without a rational point. The proofs appear on
pages~\pageref{ex:c-trace-imperfect-conic}
and~\pageref{prop:c-trace-imperfect-quantifier}.

For a smooth proper curve of genus~$g$, de Rham Frobenius has rank~$g$,
while its coherent-cohomology quotient may have smaller rank. The
precise maps and adjoint convention appear on
page~\pageref{prop:c-trace-curve-transpose}; the two elliptic examples
appear on page~\pageref{ex:c-trace-elliptic}.

\paragraph{Two specified lifts.}
Over \(\ZZ_2\langle t\rangle\), the lifts \(t'\mapsto t^2\)
and \(t'\mapsto t^2+2t\) transform one rank-one \(2\)-connection
into connections with zero horizontal Hom in both directions.
The proof, including the restricted-convergence obstruction and
the different formal-power-series behavior, is on
page~\pageref{ex:ch03-two-frobenius-lifts}.

\paragraph{A characteristic-two logarithmic boundary.}
On the smooth cubic \(y^2+xy=x^3+1\), the rational logarithm
\(\dd x/x\) is everywhere regular and Cartier-fixed, but no
global unit has that logarithmic differential. Both exceptional
points are checked on page~\pageref{ex:ch03-ct-elliptic-two}.

\paragraph{Global co-Lie obstructions.}
The genuine height-one BBM middle complex need not split into its
cohomology bundles. Smooth projective threefolds support explicit
examples in every characteristic \(p\geq5\), with group rank \(p^2\),
and in characteristic two, with group rank \(16\). The known
representation obstructions are credited to Khare--Merkurjev,
including their cited antecedents; their geometric realization and
the nonzero derived classes are proved on
pages~\pageref{thm:ch04-global-beta-counterexample}
and~\pageref{thm:ch04-colie-p2-global}.
The exact splitting criterion on
page~\pageref{prop:ch04-ec-beta-criterion} preserves the affine
comparison and the all-base classification of the explicitly
specified split objects. These examples do not identify an
unspecified historical enhancement with that split category.

\paragraph{The limits of generic closure.}
For a supersingular elliptic curve \(E\) over an algebraically
closed field of characteristic two, a coefficient-flat
generic subgroup of \(E[4]^2\) over the regular plane can have
a schematic closure that
is nonflat and is not a subgroup scheme. Its generic rank is
\(16\), while its fiber at the origin has length \(24\).
The separate coproduct obstruction is proved on
page~\pageref{cor:ch04-elliptic-nonhopf-closure}.
Once the required finite locally free subgroup flag exists,
the balanced-rank and good-fiber criteria on
pages~\pageref{thm:ch04-level-two-balanced}
and~\pageref{thm:ch04-level-two-eight-general}
give the precise general-base equivalences.

\paragraph{Countably many divided-power torsion classes.}
The divided-power envelope of \((p,xy,xz)\) in
\(\ZZ_p[x,y,z]\), compatible with the canonical powers of \(p\),
contains explicit independent classes of order \(p\) at every
adjacent pair of positive \(p\)-power levels.
Their finite-support span embeds both in the envelope and in its
\(p\)-adic completion; see
page~\pageref{prop:ch04-countable-pd-torsion}.
The proof uses the full homogeneous relation module and does not
assume injectivity of the envelope's completion map.

\paragraph{Finite Frobenius neighborhoods.}
The classical finite-group criterion has an explicit formulation
using any one interior Frobenius map, with its correctly twisted
target. The equivalent graded conditions and the sharp ordinary
neighborhood order \(p^n-1\) appear on
pages~\pageref{thm:ch04-frobenius-one-index},
\pageref{prop:ch04-frobenius-associated-graded}
and~\pageref{cor:ch04-frobenius-finite-order}.
The proof retains the distinct ordinary and Frobenius filtrations
and treats the height-one endpoint separately. This explicit
reconstruction does not supply an identity for the manuscript's
unidentified Notes~I references.

\paragraph{The complete Hodge-pair boundary.}
For a separated \(p\)-adically complete ring, without noetherianity or
a bounded-torsion hypothesis, the complete Hodge-pair functor is faithful
and becomes fully faithful after inverting \(p\). Its integral full
faithfulness on the whole Barsotti--Tate category holds exactly at odd
primes, or at \(p=2\) when \(2A=0\). At two its Hom cokernels are killed
by two, and a Kummer construction detects the obstruction on every
complete base with \(2A\ne0\); see
pages~\pageref{thm:ch05-complete-reconstruction} and
\pageref{prop:ch05-dyadic-obstruction}. The rational theorem retains
Grothendieck's credit.

\paragraph{A canonical complex and its tensor boundary.}
Local abelian presentations construct the finite-group de Rham complex
over an arbitrary scheme, with its Hodge triangle, coherent comparison
maps and arbitrary derived base change; see
page~\pageref{thm:ch05-delta-all-bases}. Raynaud's and BBM's inputs are
credited there. This complex cannot replace the classical Dieudonn\'e
module in the co-Lie tensor formula. The distinct replacement assertion
and its counterexample appear on page~\pageref{cor:ch05-l6-whole-claim}.

\paragraph{Surface obstructions and exact minimum ranks.}
A nonliftable finite representation can be realized with nonzero
coherent co-Lie obstruction on a smooth projective surface, whereas
the corresponding complex splits on every smooth projective curve.
The minimum ranks of the \(\mathbf F_p\)-local system are
\(4,3,2\) at \(p=2\), \(p=3\), and \(p\geq5\), respectively;
below these ranks splitting holds on every characteristic-\(p\) base.
The geometric realization and exact rank argument are on
pages~\pageref{thm:ch05-colie-surface} and
\pageref{thm:ch05-colie-minimum-rank}. The character formula,
Godeaux--Serre method and representation-theoretic antecedents are
credited to their authors. The coefficient-change argument needs no
flatness of the structure sheaf; its sign and the rank-one
\(\mathbf Z/9\)-boundary are on
pages~\pageref{thm:ch05-gchar-nonflat},
\pageref{prop:ch05-gchar-lift-sign} and
\pageref{prop:ch05-gchar-rankone-nine}.

\paragraph{Representability depends on the tests.}
The unrestricted generic-openness condition fails even for the
terminal represented functor. A separate subgroup of \(\alpha_p\)
over \(\mathbf F_p[[t]]\) has descent and complete-adic continuity
but loses its local universality under generization; see
pages~\pageref{prop:ch05-terminal-functor-eight-condition-counterexample}
and~\pageref{ch05:repr-H-counterexample}. The positive theorems retain
locally finite-type tests, marked generization maps, or existing
Barsotti--Tate objects as appropriate; their proper Hom and marked
effectivity statements are on
pages~\pageref{ch05:repr-bt-proper-hom} and
\pageref{ch05:repr-local-family-effectivity}.

\paragraph{Entire extensions, formal groups and Lie data.}
A nonlinear infinitesimal automorphism can preserve a vector subgroup
while acting identically on Lie. Entire universal extensions can depend
on an ordinary nilpotent lift, and a lifted Lie line need not integrate
to a vector subgroup; see
pages~\pageref{prop:ch05-ue-nonlinear-automorphism},
\pageref{prop:ch05-ue-entire-group-dependence} and
\pageref{prop:ch05-ue-nonintegrable-lie-line}.
These examples preserve the precise normalization and linearity
hypotheses of Messing's classical transport. Bounded torsion kernels
give splitting after multiplication, while the supersingular universal
extension remains nonsplit integrally; see
pages~\pageref{prop:ch05-bounded-kernel-isogeny-splitting} and
\pageref{prop:ch05-supersingular-formal-extension-counterexample}.
The Picard correction on
page~\pageref{prop:ch05-picard-component-correction} retains
\(\operatorname{Pic}^0\) in Weil--Barsotti duality.

\paragraph{The two integral Lubin--Tate lattices.}
With the identity-normalized rational comparison and the integral
coefficient dual, the tangent exponent is always zero. Every elementary
exponent of the full comparison is computed, and the lattices agree
exactly when \(e\leq p\); see
pages~\pageref{ch05-lt-comparison} and
\pageref{ch05-lt-smith}. This endpoint differs from preservation of
ordinary maximal-ideal divided powers, \(e\leq p-1\), and their
nilpotence, \(e<p-1\), on page~\pageref{ch05-lt-pd}.
The period equations on page~\pageref{ch05-lt-periods} retain their
cyclotomic twist and \(K^\times\), rather than unnormalized
\(A^\times\), ambiguity.

The height-two calculation on page~\pageref{ch05-lt-newton}
determines every branch of the inverse Newton polygons over a complete
mixed-characteristic discrete valuation ring with perfect residue field,
including both equality endpoints and the zero deformation parameter.
Its integral coordinate construction retains the Hopkins--Gross and
Hazewinkel antecedents.

\paragraph{Sharp cyclic derivative and coefficient bounds.}
In the specified integral coordinates, arbitrary-unit cyclic displays
have sharp directional slopes and sharp affine loss \(h-|A|\).
The Honda dual has one mixed affine loss, including at two; see
pages~\pageref{thm:ch05-cyclic-divisibility} and
\pageref{thm:ch05-honda}. The total primal-and-dual slope has its exact
alternating-type equality criterion on
page~\pageref{thm:ch05-total-slope}. For odd primes and height at least
three, the primitive Poincar\'e calculation retains the exact coefficient
subsequence when its scalar exponent is divisible by \(p\), with a
sharp uniform bound for integral prefactors; see
page~\pageref{thm:ch05-poincare-nonunit}. The frame and coordinate
normalizations are part of these assertions.

\paragraph{Amitsur boundaries and finite-field nonembedding.}
Principal units identify square-zero coefficients but do not by
themselves identify the two first-cohomology reduction kernels:
their degree-zero boundaries have images \(\delta(C_0)\) and
\(\delta_{\log}(C_0^\times)\). The exact criterion is on
page~\pageref{prop:amitsur-square-zero-boundary-comparison}.
An explicit height-two formal group over \(\mathbf F_p\) has no nonzero
homomorphism to any abelian formal completion after any finite
extension; see page~\pageref{thm:finite-field-formal-nonembedding}.
The latter makes Grothendieck's Frobenius determinant mechanism explicit;
it does not replace finite extensions by arbitrary finitely generated ones.

\paragraph{Explicit universal-extension formulas.}
The coefficient dual, signed elliptic period determinant,
Picard--Fuchs eliminating operator and positive ordinary Kummer
convention are computed on
pages~\pageref{prop:ch05-compound-coefficient-dual},
\pageref{prop:ch05-compound-elliptic-periods},
\pageref{thm:ch05-compound-picard-fuchs-character} and
\pageref{prop:ch05-compound-ordinary-kummer}.
The stable-lattice criterion on
page~\pageref{prop:ch05-compound-joint-orbit} uses all joint words
in Frobenius and Verschiebung. These calculations retain the classical
universal-extension, connection and Serre--Tate antecedents.

\paragraph{A mixed elliptic product only up to isogeny.}
The genus-two curve \(y^2=x^6-x^4-1\) over
\(\overline{\mathbf F}_3\) has ordinary and supersingular elliptic
quotients giving an étale isogeny and an isomorphism of formal groups.
Its Jacobian is nevertheless not an unpolarized elliptic product.
The complete theta-divisor obstruction is on
pages~\pageref{ch05-genus2-mixed-theta-obstruction} and
\pageref{ch05-genus2-mixed-explicit}. This refutes the implication from such
an isogeny to an isomorphism with an elliptic product, without
asserting geometric simplicity
or proving the proposed open simple locus. The retained filtered,
adic and moduli questions are stated separately on
pages~\pageref{q:ch05-source-two-crystalline-triangles},
\pageref{q:ch05-source-ordinary-category},
\pageref{q:ch05-source-adic-filter} and
\pageref{ch05-genus2-mixed-scope}.

\paragraph{The stable-torsion comparison.}
The two stable-torsion defects on
page~\pageref{prop:ch03-stable-torsion-defect-correction} prove the
algebraic implication from dimension equality to comparison bijectivity,
while its geometric antecedent remains open.

%% file: TOME_CONTENTS.tex
\setcounter{chapter}{0}
\input{chapters/02_divided_powers_transport}
\setcounter{chapter}{1}
\input{chapters/03_infinitesimal_sites}
\setcounter{chapter}{2}
\input{chapters/04_crystals_cartier}
\setcounter{chapter}{3}
\input{chapters/05_finite_groups_dieudonne}

\setcounter{chapter}{4}
\input{chapters/06_universal_extensions}

\setcounter{chapter}{11}
\input{chapters/01_cartier_pairing}

%% file: chapters/02_divided_powers_transport.tex
\chapter[Divided powers and infinitesimal transport]{Divided powers, principal parts and infinitesimal transport}
\label{sec:divided-powers-transport}

\noindent\textit{Methods:} Integral divided-power identities; base-\(p\) digit expansions; coefficient normal forms; diagonal contraction and cofinal comparison.

Divided powers retain the factorial information needed to describe
infinitesimal algebra in the presence of torsion. We determine the
finite coefficient rings obtained by imposing a cutoff on the divided
powers of \(p\), and then use principal parts to describe transport
without dividing by factorials.

The coefficient calculation gives every annihilator in a translated
monomial basis, including the ordinary quotients obtained by killing
several translated variables. The differential calculation distinguishes
ordinary Kähler differentials, their divided-power-compatible quotient,
and the higher operators retained by a stratification.
The principal-part systems are cartesian in the ordinary
pro-category for arbitrary coefficients. Their inverse comparison
uses the index \(2n\); an explicit polynomial example shows
why one fixed additive shift need not suffice.

The proofs follow six steps.
\begin{enumerate}
\item The free divided-power algebra records integral factorial
identities. Its universal property separates membership in a specified
ideal from membership in the ambient ring.
\item Base-\(p\) digits express every divided power in terms of prime
power degrees. Legendre's formula then gives the exact integrality,
convergence and weight bounds.
\item Truncation gives a finite monomial basis. After translating the
generators, a descending induction on the variable being multiplied
proves that the proposed coefficient conditions form an ideal.
\item Divided-power degree bounds make exponential and logarithm
finite. A calculation over a free integral model proves their inverse
identities even when the target has torsion.
\item The square-zero kernel of multiplication on two copies of a
PD algebra gives the ordinary differential module its additional
operations. The full section identity detects incorrect
simplifications of those operations and a presentation sign.
\item Successive diagonal differences give Hasse operators and their
iterativity. Commutators explain the order shift of prolongation;
an extra vertex supplies an explicit contraction at every truncation.
Comparing a power of a sum of ideals with the sum of their powers
then proves the cartesian assertion and isolates its category.
\end{enumerate}

\section{Divided powers and their free algebra}
\label{subsec:pd-foundations}
\sourceplace{5}{21--27, 32--35, 39--43}

All rings in the first four sections are commutative and unital.
A \emph{PD pair} is a ring \(A\), an ideal \(I\subset A\), and maps
\(\gamma_n:I\to I\), \(n\geq1\). With \(\gamma_0(x)=1\) in \(A\), their
axioms are
\begin{align}
\gamma_1(x)&=x,&
\gamma_n(ax)&=a^n\gamma_n(x),\notag\\
\gamma_n(x+y)&=\sum_{i+j=n}\gamma_i(x)\gamma_j(y),&
\gamma_m(x)\gamma_n(x)&=\binom{m+n}{m}\gamma_{m+n}(x),\label{eq:pd-axioms}\\
\gamma_m(\gamma_n(x))
&=\frac{(mn)!}{m!(n!)^m}\gamma_{mn}(x).\notag
\end{align}
Here \(a\in A\) and \(x,y\in I\). The coefficients in these formulas
are integers: the last one counts partitions into \(m\) unordered
blocks of size \(n\). A PD morphism preserves both the specified ideal
and all its operations.

\begin{correction}[The divided-power axioms]
\label{rem:pd-historical-axiom-corrections}
At cote~129, scan~113 \cite{GrothCote129}, lines 25--67, ideal membership must be
restricted to positive indices: \(\gamma_0(x)=1\) belongs to the
ambient ring. For a proper ideal it does not belong to the ideal.
The second factor in the addition formula on that page must be
\(\gamma_j(y)\), as in \eqref{eq:pd-axioms}.
Both distinctions are detected by
\(J=(\epsilon)\subset\QQ[\epsilon]/(\epsilon^2)\):
\(1\notin J\), while setting \(x=0,y=\epsilon,n=1\)
disproves the formula with \(x\) in both factors.

In the envelope presentation at cote~5, scan~32 \cite{GrothCote5}, lines 2--14, generators
are indexed by the source ideal \(I\); \(J\) denotes the target
PD ideal they generate. The scalar relation on line 9 is defined
with \(a\in A,x\in I\), and reads
\(\gamma_n(ax)=a^n\gamma_n(x)\).
These are mathematical corrections to the formulas.
\end{correction}

\begin{corollary}[Multinomial and integer-scalar identities]
\label{cor:pd-multinomial}
For a finite family \(x_1,\ldots,x_r\in I\), \(a_i\in A\),
and nonnegative integers \(n_i\), one has
\begin{align}
\gamma_n\left(\sum_{i=1}^r a_ix_i\right)
 &=\sum_{\alpha_1+\cdots+\alpha_r=n}
       \prod_{i=1}^r a_i^{\alpha_i}\gamma_{\alpha_i}(x_i),
       \label{eq:pd-multinomial-addition}\\
\prod_{i=1}^r\gamma_{n_i}(x)
 &=\frac{(n_1+\cdots+n_r)!}{\prod_i n_i!}
       \gamma_{n_1+\cdots+n_r}(x).\notag
\end{align}
In particular \(\gamma_n(kx)=k^n\gamma_n(x)\) for \(k\in\ZZ\).
The integer-scalar identity already follows from the addition
and product axioms on a nonunital commutative PD algebra.
For an ideal in an ambient ring, compatibility with all scalars
of that ring is the additional scalar axiom.
\end{corollary}

The first two identities follow by induction on the number of
summands and factors. For positive \(k\), applying them to
\(k\) copies of \(x\) gives \(k^n\). The addition identity at
\(x+(-x)=0\), inductively in \(n\), gives
\(\gamma_n(-x)=(-1)^n\gamma_n(x)\), proving the claim for
negative integers as well. In the nonunital case, the degree-zero
terms are interpreted in the usual unitization \(\ZZ\oplus I\).

Repeatedly using the product identity gives
\begin{equation}
n!\gamma_n(x)=x^n.
\label{eq:pd-factorial}
\end{equation}
This equation does not define the operations in a ring with torsion.
It does give the following classical criterion
\citep[Lemma 23.2.2]{TomeAPDStacksBasics}.

\begin{proposition}[The torsion-free criterion]
\label{prop:pd-torsion-free}
Suppose \(A\) is torsion free over \(\ZZ\). A PD structure on \(I\)
exists precisely when \(x^n/n!\in I\subset A\otimes_{\ZZ}\QQ\) for
every \(x\in I\) and \(n\geq1\). It is then unique. In particular,
every ideal of a \(\QQ\)-algebra has its rational PD structure.
\end{proposition}

Indeed, \eqref{eq:pd-factorial} forces the values. If these values lie
in \(I\), the axioms hold in the rational extension and descend by
injectivity. The condition concerns \(I\), rather than merely \(A\).

\begin{proposition}[A principal ideal with torsion]
\label{prop:pd-principal-sequence}
Let \(\pi\in A\), and choose \(d_0=1,d_1=\pi\) and
\(d_n\in\pi A\) for \(n\geq1\). Choose \(b_n\in A\) with
\(d_n=\pi b_n\). There is a PD structure on \(\pi A\) with
\(\gamma_n(\pi)=d_n\) if and only if
\begin{align}
d_md_n&=\binom{m+n}{m}d_{m+n},\label{eq:pd-principal-product}\\
d_m b_n^m&=\frac{(mn)!}{m!(n!)^m}d_{mn}
\qquad(m,n\geq1).\label{eq:pd-principal-iteration}
\end{align}
The first identity includes \(m=0\) or \(n=0\). The second
does not depend on the choices of \(b_n\).
The structure is unique and is given by
\(\gamma_n(\pi a)=d_n a^n\).
\end{proposition}

\begin{proof}
If \(\pi(a-a')=0\), the difference \(a^n-(a')^n\) is a multiple
of \(a-a'\); multiplication by \(d_n\in\pi A\) kills it.
This proves well-definedness, and the same argument with \(d_m\)
proves independence of \(b_n\).
Necessity follows by evaluating the product and iteration axioms
at \(\pi\). Conversely, the binomial expansion and
\eqref{eq:pd-principal-product} give the addition and product
axioms, while scalar homogeneity is built into the formula.
Finally
\[
\gamma_m(\gamma_n(\pi a))
=d_m(b_na^n)^m
=\frac{(mn)!}{m!(n!)^m}d_{mn}a^{mn}.
\]
All values lie in \(\pi A\). This verifies every axiom without
cancelling \(\pi\), an integer, or any zero divisor.
\end{proof}

These are the normalized identities of cote~5, scan~45 \cite{GrothCote5},
lines 21--56. The ideal-membership hypothesis in that formulation
is essential.

\begin{proposition}[Free algebras and scalar extension]
\label{prop:pd-free}
For an arbitrary \(R\)-module \(M\), the graded algebra
\(\Gamma_R(M)=\bigoplus_{n\geq0}\Gamma_R^n(M)\) has a canonical PD
structure on its positive-degree ideal \(\Gamma_R^+(M)\), and
\begin{equation}
\Hom_{\mathrm{PD}/R}\bigl((\Gamma_R(M),\Gamma_R^+(M)),(B,J)\bigr)
\simeq\Hom_R(M,J).
\label{eq:pd-free-adjunction}
\end{equation}
If \(M\) is free on \(x_i\), the finite products
\(\prod_i x_i^{[a_i]}\) form an \(R\)-basis. For every \(R\)-algebra
\(S\), without a flatness assumption,
\[
S\otimes_R\Gamma_R(M)\simeq\Gamma_S(S\otimes_R M).
\]
If \(L\twoheadrightarrow M\) has kernel \(N\), then
\(\ker(\Gamma_R(L)\to\Gamma_R(M))\) is the ordinary ideal generated by
\(z^{[n]}\), for \(z\in N\), \(n\geq1\). This ideal is PD-stable.
\end{proposition}

The free PD construction is Roby's
\citep[Theorem 6, pp.~110--111]{TomeAPDRoby1968}.
Base change and the module quotient are proved in
\citep[Theorem III.3, pp.~261--262; Proposition IV.8,
pp.~284--285]{TomeAPDRoby1963}; the latter is also stated with its
explicit kernel in \citep[Proposition 3.5, p.~82]{TomeAPDCLF2026}.
For a free module the basis and arbitrary sets of variables are also
covered by \citep[Lemma 23.5.1 and Remark 23.5.2]{TomeAPDStacksFree}.
These statements refer to scalar extension \(S\otimes_R M\); replacing
it by the same set \(M\) with an unspecified \(S\)-module structure
would change the assertion.
There is also a natural graded direct-sum formula
\begin{equation}
\Gamma_R^d(M\oplus N)\simeq
\bigoplus_{a+b=d}\Gamma_R^a(M)\otimes_R\Gamma_R^b(N).
\label{eq:pd-direct-sum}
\end{equation}
It requires no flatness hypothesis
\citep[Theorem III.4, pp.~262--264]{TomeAPDRoby1963}.
The algebra isomorphism sends \((x,y)^{[n]}\) to
\(\sum_{i+j=n}x^{[i]}\otimes y^{[j]}\).

\begin{proposition}[Polynomial laws]
\label{prop:pd-polynomial-laws}
Let \(M,N\) be \(R\)-modules. A homogeneous polynomial law of degree
\(d\) consists of maps
\[
f_S:S\otimes_R M\longrightarrow S\otimes_R N
\]
natural for every commutative \(R\)-algebra \(S\), with
\(f_S(sm)=s^d f_S(m)\). There is a natural bijection between such laws
and \(\Hom_R(\Gamma_R^d(M),N)\); the universal law is \(m\mapsto m^{[d]}\).
\end{proposition}

This is \citep[Theorem IV.1, pp.~265--267]{TomeAPDRoby1963}.
The requirement of naturality after every scalar extension is part
of the result. For \(M=Rx\oplus Ry\), a quadratic law has arbitrary
coefficients \(a,b,c\in N\) and the form
\[
f_S(sx+ty)=s^2a+stb+t^2c.
\]
In characteristic two its polarization retains the middle coefficient
and loses the two square coefficients.

\begin{proposition}[Coefficient laws and finite refinements]
\label{prop:pd-coefficient-refinement}
Let \(\Phi\) be a homogeneous polynomial law of degree \(d\)
between arbitrary \(R\)-modules \(M,N\). For every \(R\)-algebra
\(B\), every finite tuple \(x_i\in B\otimes_R M\), and every
multi-index \(\alpha\) of total degree \(d\), define
\(\Phi_{\alpha,B}\) by
\begin{equation}
\Phi_{B[t_1,\ldots,t_r]}\left(\sum_i t_ix_i\right)
 =\sum_{|\alpha|=d}\Phi_{\alpha,B}(x_1,\ldots,x_r)t^\alpha.
\label{eq:pd-law-coefficients}
\end{equation}
These coefficient laws are natural in \(B\), multihomogeneous
of multidegree \(\alpha\), and unchanged by simultaneous
permutation of the indices and arguments. Their refinement rule is
\begin{equation}
\Phi_{\alpha,B}\left(\sum_jx_{1j},\ldots,\sum_jx_{rj}\right)
 =\sum_{\substack{q_{ij}\geq0\ \sum_jq_{ij}=\alpha_i\ (1\leq i\leq r)}}
      \Phi_{(q_{ij}),B}\bigl((x_{ij})\bigr),
\label{eq:pd-law-refinement}
\end{equation}
where any fixed ordering of the pairs \((i,j)\) is used on
both indices and arguments. Binary refinements generate every
finite refinement. If \(u:\Gamma_R^d(M)\to N\) represents
\(\Phi\), then
\[
\Phi_{\alpha,B}(x_1,\ldots,x_r)
 =u_B\left(\prod_i\gamma_{\alpha_i}(x_i)\right).
\]
Here \(u_B\) uses the arbitrary-base-change identification in
Proposition~\ref{prop:pd-free}.
\end{proposition}

The last formula is Roby's explicit coefficient formula
\citep[Theorem IV.1, p.~266]{TomeAPDRoby1963}.
It also explains the refinement rule without any characteristic
or projectivity assumption. More directly, expand with independent
variables \(t_{ij}\), and then substitute \(t_{ij}=t_i\).
Uniqueness of polynomial coefficients groups precisely the terms
whose row sums are \(\alpha_i\). Renaming variables gives
symmetry, and substituting \(t_i\mapsto b_it_i\) gives
multihomogeneity. Repeated splitting of one sum into two gives
the general finite rule.

\begin{proposition}[A precise reconstruction criterion]
\label{prop:pd-law-reconstruction}
Put \(E=R[T_1,T_2,\ldots]\). A map of sets
\(F:E\otimes_R M\to E\otimes_R N\) is the value at \(E\)
of a unique polynomial law if and only if it commutes with
\(\sigma\otimes1\) for every \(R\)-algebra endomorphism
\(\sigma:E\to E\).
At fixed homogeneous degree \(d\), the equivalent complete
datum is an \(R\)-linear map \(\Gamma_R^d(M)\to N\).
\end{proposition}

This is \citep[Proposition IV.4, pp.~270--271; Theorem IV.1,
pp.~266--267]{TomeAPDRoby1963}. It supplies an exact converse to
the abbreviated question at cote~5, scan~43 \cite{GrothCote5}: all polynomial substitutions,
and consequently every scalar extension, are part of the
criterion. The suggested small-sum tests on that page are not a
substitute for this complete hypothesis. Formula
\eqref{eq:pd-law-refinement} fixes the summation indices; it does
not decide between the possible readings of the page.

\begin{example}[A torsion coefficient]
\label{ex:pd-gamma-two}
There are natural identifications
\[
\Gamma_{\ZZ}^2(\ZZ/2)\simeq\ZZ/4,\qquad
\bigl((\ZZ/2)\otimes_{\ZZ}(\ZZ/2)\bigr)^{\mathfrak S_2}\simeq\ZZ/2.
\]
To see the first, present \(\ZZ/2\) by \(\ZZ x/(2x)\).
In degree two the quotient ideal of
Proposition~\ref{prop:pd-free} is generated by
\((2x)^{[2]}=4x^{[2]}\) and \((2x)x=4x^{[2]}\).
Thus \(x^{[2]}\) has order four. The natural map to the symmetric
invariant tensor sends it to \(x\otimes x\), so its kernel is generated
by \(2x^{[2]}\). Divided powers cannot in general be replaced by
symmetric invariant tensors.
\end{example}

If a module is generated by \(u\), a proposed sequence \(d_n=u^{[n]}\)
must obey
\begin{equation}
(a-b)u=0\quad\Longrightarrow\quad (a^n-b^n)d_n=0.
\label{eq:pd-cyclic-relations}
\end{equation}
It need not be true that every annihilator of \(u\) annihilates \(d_n\).
The preceding example already separates these two requirements.

\begin{proposition}[Quotients, envelopes and sums]
\label{prop:pd-quotients}
Let \((B,J,\gamma)\) be a PD pair and \(K\subset B\) an ordinary
ideal. The operations descend to the image of \(J\) in \(B/K\) if
and only if \(\gamma_n(K\cap J)\subset K\cap J\) for all \(n\geq1\).
Every ring-ideal pair \((A,I)\) has a PD envelope: an initial PD pair
receiving a ring map from \(A\) carrying \(I\) into its PD ideal.
Finally, PD structures on two ideals of one ring extend uniquely
to their sum if they agree on the intersection.
\end{proposition}

The precise references are
\citep[Lemma 23.4.3]{TomeAPDStacksQuotient},
\citep[Lemma 60.2.1 and Definition 60.2.2]{TomeAPDStacksEnvelope},
and \citep[Lemma 23.2.5]{TomeAPDStacksBasics}.
The sum is given by the addition formula in \eqref{eq:pd-axioms}.
For a quotient, applying that formula to two lifts differing by
an element of \(K\cap J\) proves sufficiency; applying the quotient
map to its elements proves necessity.
Compatibility with a PD structure already fixed on a base ideal is
an additional requirement on the envelope category.

\begin{corollary}[Generated PD ideals and a symmetric-algebra envelope]
\label{cor:pd-generated-envelope}
For any family \(x_i\in J\), the smallest PD-stable ordinary ideal
containing the \(x_i\) is generated by all \(\gamma_n(x_i)\),
\(n\geq1\). For any \(R\)-module \(M\), the PD envelope of
\((\operatorname{Sym}_R(M),\operatorname{Sym}_R^+(M))\) is
\((\Gamma_R(M),\Gamma_R^+(M))\), under the map \(m\mapsto m^{[1]}\).
\end{corollary}

\begin{proof}
For a generator of the first ideal the scalar and composition
identities give
\[
\gamma_m(b\gamma_n(x_i))
 =b^m\frac{(mn)!}{m!(n!)^m}\gamma_{mn}(x_i).
\]
The addition identity proves stability for sums; minimality follows
by applying divided powers to each \(x_i\).
For the second assertion, a map from the symmetric algebra carrying
its augmentation ideal into a PD ideal \(J\) is exactly an
\(R\)-linear map \(M\to J\). Equation~\eqref{eq:pd-free-adjunction}
is the same universal property with its unique PD extension.
\end{proof}

\section{Prime operations, digits and valuations}
\label{subsec:pd-prime-valuation}
\sourceplace{5}{11--13, 39--47}

\begin{proposition}[A single prime operation]
\label{prop:pd-single-operation}
Let \(A\) be a \(\ZZ_{(p)}\)-algebra and \(I\subset A\) an ideal.
A map \(\pi:I\to I\) is the \(p\)-th operation of a unique PD
structure if and only if
\begin{align}
\pi(ax)&=a^p\pi(x),\notag\\
\pi(x+y)&=\pi(x)+\pi(y)+
 \sum_{i=1}^{p-1}\frac{x^iy^{p-i}}{i!(p-i)!}.
\label{eq:pd-p-operation}
\end{align}
For \(n=\sum_i a_i p^i\), \(0\leq a_i<p\), that structure is
\begin{equation}
\gamma_n(x)=\frac{(p!)^{v_p(n!)}}{n!}
             \prod_i\bigl(\pi^{\circ i}(x)\bigr)^{a_i}.
\label{eq:pd-p-reconstruction}
\end{equation}
The coefficient belongs to \(\ZZ_{(p)}^\times\).
\end{proposition}

Existence and the complete axiom verification are the classical
single-operation criterion
\citep[Lemma 23.5.3 and Remark 23.5.4]{TomeAPDStacksPOperation}.
The sometimes separately listed equation \(p!\pi(x)=x^p\) follows
from \eqref{eq:pd-p-operation}. Indeed, compare scalar homogeneity
at \(px\) with the addition identity applied \(p\) times:
\[
(p^p-p)\pi(x)=\frac{p^p-p}{p!}\,x^p.
\]
The number \((p^{p-1}-1)/(p-1)!\) is a unit of \(\ZZ_{(p)}\);
cancelling that unit gives the equation without cancelling \(p\).
Iteration of the composition axiom then forces
\eqref{eq:pd-p-reconstruction}. The coefficient is a
\(\ZZ_{(p)}\)-unit, and is not asserted to be an integer.

\begin{proposition}[A finite detector at every prime]
\label{prop:pd-all-prime-detector}
\label{prop:pd-binary-detector}
For any prime \(p\), put
\[
B=\FF_p[x,y,u,v]/
(x^3,x^2y,xy^2,y^3,xu,yu,xv,yv,u^2,v^2),
\qquad K=(x^2,xy,y^2,u,v).
\]
The monomials \(1,x,y,x^2,xy,y^2,u,v,uv\) form a basis.
For
\(z=ax^2+bxy+cy^2+du+ev+fuv\in K\), there is a PD structure
with the complete generating polynomial
\begin{equation}
\begin{split}
\sum_{n\geq0}\gamma_n(z)T^n
={}&1+zT+de\,uvT^2+(au+cv)T^p\\
 &+(ae+cd)uvT^{p+1}+ac\,uvT^{2p}.
\end{split}
\label{eq:pd-detector-polynomial}
\end{equation}
Terms of coincident degree are added. In particular at \(p=2\),
\(\gamma_2(z)=au+cv+de\,uv\),
\(\gamma_3(z)=(ae+cd)uv\), \(\gamma_4(z)=ac\,uv\),
and all higher operations vanish. With the total-weight convention
of Section~\ref{subsec:pd-nilpotence},
\begin{gather*}
K^{[2p+1]}=0,\qquad \gamma_p(xy)=0,\\
\gamma_p(x^2)\gamma_p(y^2)=uv\neq0=\gamma_p(xy)^2.
\end{gather*}
\end{proposition}

\proofidea
The monomial basis makes \(K^3=0\). For odd primes this kills
every mixed term in the prime-operation identity. At the prime
two one quadratic correction is required. The digit formula then
gives all remaining operations and their uniform weight bound.

\begin{proof}
The monomial ideal gives the stated basis; within \(K\), the
only nonzero product of distinct listed basis vectors is
\(u v=uv\), and every basis vector has square zero.
Thus \(K^3=0\), and \(uv\) annihilates \(K\).
For odd \(p\), put \(\pi(z)=au+cv\). It is additive,
and every mixed term of total degree \(p\) in \(K\) vanishes.
If \(r\in B\) has constant term \(\alpha\in\FF_p\), then
\(rz=\alpha z+\beta uv\) for some \(\beta\), while
\(r^p=\alpha\). Consequently
\(\pi(rz)=\alpha\pi(z)=r^p\pi(z)\).
These are exactly the single-operation conditions.

For \(p=2\), put \(\pi(z)=au+cv+de\,uv\).
For another element with primed coefficients,
\[
\pi(z+z')-\pi(z)-\pi(z')
=(de'+d'e)uv=zz'.
\]
The same description of \(rz\) gives
\(\pi(rz)=\alpha^2\pi(z)=r^2\pi(z)\):
the nonconstant terms of \(r^2\) annihilate \(u,v,uv\).
Proposition~\ref{prop:pd-single-operation} supplies all the PD
axioms in both cases.

For odd \(p\), the only possible further positive degrees in
the digit formula are \(2,p+1,2p\): the corresponding values
are \(z^2/2=de\,uv\), \(z\pi(z)=(ae+cd)uv\), and
\(\pi(z)^2/2=ac\,uv\). Every other term contains three
factors from \(K\), a factor \(uv\) multiplied by \(K\),
or the zero iterate \(\pi(\pi(z))\).
For \(p=2\), reconstruction instead gives
\(\gamma_3(z)=z\pi(z)\),
\(\gamma_4(z)=\pi(\pi(z))=ac\,uv\), and zero thereafter.
This proves \eqref{eq:pd-detector-polynomial}.

For uniform PD nilpotence, a product of three positive divided
values is zero. In a nonzero product of two such values, each
factor must have divided degree \(1\) or \(p\), since all
other positive values are multiples of \(uv\).
Its total weight is at most \(2p\). Individual operations
above that degree vanish as well, proving \(K^{[2p+1]}=0\).
Finally \(\gamma_p(x^2)=u\), \(\gamma_p(y^2)=v\), and
\(\gamma_p(xy)=0\), as the formula shows.
\end{proof}

The odd-prime construction is the one in
\citep[Example 60.22.1, Tag 07LJ]{TomeAStacksPDDetector};
the formula above supplies all operations and their exact finite
bound. The characteristic-two specialization of the operation printed in
\citep[Example 60.22.1, Tag 07LJ]{TomeAStacksPDDetector}
sets its value on \(u+v\) to zero. The addition axiom requires
\(\gamma_2(u+v)=uv\neq0\), which is the correction above.
Moreover \(\gamma_4(x^2+y^2)=uv\), so correcting only the
second operation and setting all higher ones to zero would fail.
This proves the finite algebra statement at every prime.
The subsequent crystalline and Dieudonn\'e application has its
own hypotheses and is not part of this algebra calculation.

\begin{proposition}[The digit coefficient]
\label{prop:pd-digit}
For \(n=\sum_i a_i p^i\) as above, every PD ideal in a
\(\ZZ_{(p)}\)-algebra satisfies
\begin{equation}
\gamma_n(x)=u_n\prod_i\gamma_{p^i}(x)^{a_i},\qquad
u_n=\frac{\prod_i((p^i)!)^{a_i}}{n!},\qquad
\overline{u_n}=\prod_i(a_i!)^{-1}\ \text{in }\FF_p.
\label{eq:pd-digit}
\end{equation}
In particular \(u_n\) is a unit of \(\ZZ_{(p)}\).
\end{proposition}

\begin{proof}
The product axiom gives the factorial ratio. Legendre's identity
\[
v_p(n!)=\sum_{j\geq1}\left\lfloor n/p^j\right\rfloor
       =\frac{n-s_p(n)}{p-1}
\]
shows that numerator and denominator have the same valuation.
For completeness, write \(F(n)=n!/p^{v_p(n!)}\).
The product of the nonmultiples of \(p\) up to \(n\), followed by
recursion on \(\lfloor n/p\rfloor\), gives
\[
F(n)\equiv
(-1)^{v_p(n!)}\prod_i a_i!\pmod p.
\]
Wilson's identity supplies the sign in each full block, also for
\(p=2\). Applying the same formula to each \(p^i\) cancels the signs
in the ratio and gives the stated residue.
\end{proof}

Roby's digit description and prime-power generator theorem are
stated over a field of characteristic \(p\)
\citep[Appendix I, Propositions 1--2, pp.~343--344]{TomeAPDRoby1963}.
The formula proved here retains the rational unit \(u_n\) over
every \(p\)-local coefficient ring.
The historical question at cote~5, scan~41 \cite{GrothCote5}, lines 17--31, concerns instead
\(c_n=(p!)^{v_p(n!)}/n!\), the coefficient in
\eqref{eq:pd-p-reconstruction}. These rational coefficients
need not be equal, but their residues agree:
\[
\overline{c_n}
=\frac{\overline{(p-1)!}^{\,v_p(n!)}}{\overline{F(n)}}
=\prod_i(a_i!)^{-1}.
\]
For \(p=3,n=2\), both coefficients are \(1/2\), with residue
\(2\), answering the coefficient-one question negatively.

For \(p^\ell\leq n<p^{\ell+1}\), the elementary bounds are
\begin{equation}
1\leq s_p(n)\leq(p-1)(\ell+1),\qquad
\frac{s_p(n)}{n}\longrightarrow0\quad(n\longrightarrow\infty).
\label{eq:pd-digit-bound}
\end{equation}
There are \(\ell+1\) digits, each at most \(p-1\).
These bounds supply the correct directions and the extra digit
in the estimates at cote~5, scan~13 \cite{GrothCote5}, lines 19 and 32--34.

\input{his/pd-digit-question.tex}

\begin{example}[One free variable in characteristic \(p\)]
\label{ex:pd-free-characteristic-p}
There is an isomorphism
\[
\FF_p[u_0,u_1,\ldots]/(u_0^p,u_1^p,\ldots)
\longrightarrow\Gamma_{\FF_p}(\FF_p x),\qquad
u_i\longmapsto x^{[p^i]}.
\]
Every divided monomial is a unit times the corresponding digit
monomial, and the coefficient in
\((x^{[p^i]})^p=((p^{i+1})!/(p^i!)^p)x^{[p^{i+1}]}\)
has valuation one. The two displayed bases therefore match.
In particular \(x^p=0\) while \(x^{[p]}\neq0\);
for \(p=2\), \(u_0u_2=x^{[5]}\).
\end{example}

\subsection{The complete ordinary ring of a PD envelope}

The envelope and a PD structure on an already fixed ideal are
different universal problems. We first construct the envelope over
an arbitrary coefficient ring, then give its ordinary ring relations
using only prime-power addition and adjacent powers.
The envelope is classical: its complete generator-and-relation
construction is \citep[Lemma 60.2.4, Tag 07HC]{TomeAStacksPDPresentation}.
The module form below uses Roby's quotient construction and records
the short intersection argument needed for torsion coefficients.

\begin{proposition}[The module construction of the envelope]
\label{prop:pd-envelope-presentation-1}
Let \(I\) be an ideal of a commutative ring \(A\). Put
\[
F=\Gamma_A(I),\qquad J=\Gamma_A^+(I),\qquad
K=(j(x)-x:x\in I),
\]
where \(j:I\to J\) is the degree-one \(A\)-linear map and the
second \(x\) is a coefficient in \(A\subset F\).
Then \(K\cap J=KJ\). Divided powers descend to the image of
\(J\) in \(F/K\), and this pair is the PD envelope of \((A,I)\).
There is no preassigned base PD structure, flatness, Noetherian
or torsion-freeness hypothesis.
\end{proposition}

\proofidea
The augmentation \(F=A\oplus J\) detects the constant part of a
relation. Linearity of \(j\) makes that constant part cancel
already before quotienting. The resulting exact intersection
is a product ideal, whose PD stability follows from homogeneity.

\begin{proof}
Write an element of \(K\cap J\) as
\[
z=\sum_\ell(j(x_\ell)-x_\ell)(a_\ell+b_\ell),
\qquad a_\ell\in A,\quad b_\ell\in J.
\]
Its augmentation gives \(\sum_\ell a_\ell x_\ell=0\).
Linearity of \(j\) then gives
\(\sum_\ell a_\ell(j(x_\ell)-x_\ell)=0\), so
\(z=\sum_\ell(j(x_\ell)-x_\ell)b_\ell\in KJ\).
The opposite inclusion is immediate.
For \(k\in K,b\in J\),
\(\gamma_n(kb)=k^n\gamma_n(b)\in KJ\); the addition formula
handles finite sums of products. Thus \(K\cap J\) is PD-stable,
and Proposition~\ref{prop:pd-quotients} gives the quotient.

If a PD \(A\)-algebra \((B,L)\) contains the image of \(I\) in
\(L\), the map \(I\to L\) is \(A\)-linear. The free property
extends it uniquely to a PD map \(F\to B\), which kills \(K\).
Conversely the image of \(I\) in \(F/K\) lies in the image of \(J\).
This proves precisely the envelope's initial property.
\end{proof}

\begin{proposition}[Prime-power relations suffice for the ring]
\label{prop:pd-envelope-presentation-2}
Let \(A\) be a \(\ZZ_{(p)}\)-algebra and \(I\subset A\) an ideal.
For \(x\in I\) and \(i\geq1\), take variables \(T_i(x)\), and
put \(T_0(x)=x\) in the coefficient ring. Set
\[
c_i=\frac{(p^{i+1})!}{((p^i)!)^p},\qquad E_0(x)=1,
\]
and, for \(n=\sum_i a_ip^i\), \(0\leq a_i<p\), set
\[
E_n(x)=u_n\prod_iT_i(x)^{a_i},
\]
with \(u_n\) as in \eqref{eq:pd-digit}.
The following ordinary relations present the underlying ring
of the PD envelope of \((A,I)\):
\begin{align}
T_i(ax)&=a^{p^i}T_i(x)
 &&(a\in A,\ i\geq1),\notag\\
T_i(x+y)&=\sum_{r=0}^{p^i}E_r(x)E_{p^i-r}(y)
 &&(i\geq1),\label{eq:pd-envelope-ring-relations}\\
T_i(x)^p&=c_iT_{i+1}(x)
 &&(i\geq0).\notag
\end{align}
The distinguished ideal is generated by all \(E_n(x)\), \(n\geq1\).
It has its canonical divided powers, with
\(\gamma_n(x)=E_n(x)\). The last relation at \(i=0\) reads
\(x^p=p!T_1(x)\).
\end{proposition}

\proofidea
Present the free PD algebra on independent symbols by digit
monomials. Then impose the linear relations presenting the
module \(I\). Strong induction shows that imposing their
prime-power divided differences already imposes all their
divided powers. Finally identify degree one with \(I\subset A\)
using Proposition~\ref{prop:pd-envelope-presentation-1}.

\begin{proof}
For a free \(A\)-module \(L\) with basis \(e_s\), its free PD
algebra has ordinary presentation
\[
A[Z_i(s):i\geq0,s]\big/
\bigl(Z_i(s)^p-c_iZ_{i+1}(s)\bigr),
\qquad Z_i(s)\longmapsto\gamma_{p^i}(e_s).
\]
Carries reduce monomials to boxes with each exponent below \(p\).
They terminate because a monomial has finite weight.
The images of the boxes are unit multiples of distinct free
divided monomials, by Proposition~\ref{prop:pd-digit};
they are therefore independent over every \(A\).
This proves the ordinary presentation, without cancelling \(p\).

Suppose the module quotient of \(L\) has chosen linear relations
\(h=v-w\). By Proposition~\ref{prop:pd-free}, its PD relation
ideal is generated by all \(\gamma_n(h)\). It suffices to use
a module-generating list of \(h\)'s: the ideal generated by their
divided powers is PD-stable and contains their \(A\)-span.
We claim that the ordinary ideal generated by
\[
q_i(h)=\gamma_{p^i}(v)-\gamma_{p^i}(w),\qquad i\geq0,
\]
is the same ideal. Each \(q_i(h)\) belongs to the PD relation
ideal by addition. Conversely, use strong induction on \(n\).
At \(n=1\), the assertion is \(h=q_0(h)\).
For \(n=p^i\), expansion of \(v=w+h\) gives
\[
q_i(h)=\gamma_{p^i}(h)+
\sum_{k=1}^{p^i-1}\gamma_k(h)\gamma_{p^i-k}(w);
\]
the sum is already in the ordinary ideal by induction.
At other \(n>1\), the digit formula expresses \(\gamma_n(h)\)
through prime-power indices strictly smaller than \(n\).
This proves the claim.

Now let \(L\) be free on \(e_x\) for the underlying set of \(I\).
Its module relations are
\[
e_{ax}-ae_x,\qquad e_{x+y}-e_x-e_y,
\]
including \(e_0=0\). The prime-power differences just examined
are exactly the scalar and addition relations of
\eqref{eq:pd-envelope-ring-relations}, initially with the
degree-one symbols \(Z_0(x)\) still free.
They present \(\Gamma_A(I)\).
Proposition~\ref{prop:pd-envelope-presentation-1} then imposes
\(Z_0(x)=x\). The degree-one scalar and addition identities
become tautologies in \(A\); the remaining relations are precisely
the displayed list. The positive ideal maps to the ideal generated
by the \(E_n(x)\), with the asserted operations.
\end{proof}

This answers the clean ring-presentation question on cote~5, scans~32--33 \cite{GrothCote5} with its full scalar and prime-power addition families.
The construction takes place in a universal envelope with an
enlarged distinguished ideal.

\begin{proposition}[The principal-ideal presentation]
\label{prop:pd-envelope-presentation-3}
For \(\lambda\in A\), the PD envelope of \((\lambda)\) has
underlying ring
\[
A\langle t\rangle/
\bigl(t-\lambda,\ a^nt^{[n]}:
       a\in\operatorname{Ann}_A(\lambda),\ n\geq1\bigr).
\]
The second family can equivalently be replaced by
\((a^n-b^n)t^{[n]}\) for \((a-b)\lambda=0\).
If \(A\) is \(p\)-local, its underlying ring is
\(A[T_1,T_2,\ldots]/L_\lambda\), where \(L_\lambda\) is generated by
\begin{align*}
\lambda^p-p!T_1,&\qquad T_i^p-c_iT_{i+1} &&(i\geq1),\\
a^{p^i}T_i&&&(i\geq1,\ a\lambda=0).
\end{align*}
Its distinguished ideal is generated by \(\lambda,T_1,T_2,\ldots\).
The power-annihilator relations cannot in general be replaced by
\(aT_i=0\).
\end{proposition}

The first presentation is the one-generator, zero-base-PD
specialization of
\citep[Lemma 60.2.4, Tag 07HC]{TomeAStacksPDPresentation}:
its linear relations are \(a\lambda=0\), and their divided
powers are \(\gamma_n(at)=a^nt^{[n]}\).
The two useful rewritings follow directly.
If \(h=a-b\) annihilates \(\lambda\), then
\[
(a^n-b^n)t^{[n]}
=\sum_{j=1}^n(h^jt^{[j]})(b^{n-j}t^{[n-j]}),
\]
by the product formula. This proves one containment of relation
ideals; taking \(b=0\) proves the other.
Over a \(p\)-local ring,
\[
a^nt^{[n]}=
u_n\prod_i\bigl(a^{p^i}t^{[p^i]}\bigr)^{a_i}
\quad\left(n=\sum_i a_ip^i\right).
\]
Thus the prime-power annihilator relations generate all of them.
Eliminating \(T_0=t=\lambda\) gives the claimed presentation.

For the warning, take
\(A=\FF_p[\epsilon]/(\epsilon^2)\), \(\lambda=\epsilon\).
The presentation becomes
\[
A[T_1,T_2,\ldots]/(T_i^p:i\geq1),
\]
because every annihilator is a multiple of \(\epsilon\), whose
\(p\)-th power is zero. Its box basis over \(A\) gives
\(\epsilon T_1\neq0\). The stronger linear-annihilator relation
would change this envelope.

This also settles the unambiguous scalar-relation portion of
cote~5, scan~35 \cite{GrothCote5}. The exponent in the overwritten final box on that page can be read
in several ways; the theorem does not depend on the reading.

\begin{counterexample}[Ordinary relations on a fixed ideal]
\label{ex:pd-weaker-operation-list}
On \(I=(\epsilon)\subset A=\FF_p[\epsilon]/(\epsilon^2)\),
put \(g_0=\mathrm{id}\), \(g_1=0\), \(g_2=\mathrm{id}\), and
\(g_i=0\) for \(i\geq3\). These maps are additive and
\(p^i\)-semilinear, and satisfy
\[
g_i(x)^p=c_i g_{i+1}(x).
\]
They satisfy the prime-power addition formulas with all mixed
positive terms zero. They nevertheless fail the PD iteration axiom:
\[
g_1(g_1(\epsilon))=0,\qquad
\frac{(p^2)!}{p!(p!)^p}g_2(\epsilon)=\epsilon\neq0.
\]
The coefficient in the second expression is one modulo \(p\),
by the unit-factorial calculation.
\end{counterexample}

The relations give an ordinary map from this envelope to \(A\).
Its kernel contains \(T_1(\epsilon)\). In the PD ideal, however,
\[
\gamma_p(T_1(\epsilon))
=\frac{(p^2)!}{p!(p!)^p}T_2(\epsilon)
\]
has nonzero image \(\epsilon\). Thus the kernel is not PD-stable,
and the operations do not descend to the prescribed ideal.
This distinguishes an ordinary presentation of the envelope from
operations already required to act on a fixed ideal.

\begin{proposition}[The valuation boundary without discreteness]
\label{prop:pd-valuation-general}
\label{prop:pd-valuation-boundary}
Let \(K\) be a characteristic-zero field with a real-valued
nonarchimedean additive valuation \(v\), normalized by
\(v(p)=1\) for a prime \(p\). For \(0\neq u\in K\),
put \(a=v(u)\). Then
\begin{equation}
v(u^n/n!)=n\left(a-\frac1{p-1}\right)+\frac{s_p(n)}{p-1}.
\label{eq:pd-valuations}
\end{equation}
The following conditions are equivalent:
\begin{gather*}
v(u^n/n!)\geq0\ \text{for every }n\geq1;\qquad
v(u^n/n!)>0\ \text{for every }n\geq1;\\
a\geq\frac1{p-1}.
\end{gather*}
If \(V\) is the valuation ring and \(u\) lies in its maximal
ideal, then \(uV\) has divided powers precisely at this same
weak threshold. The terms \(u^n/n!\) tend to zero in the
valuation topology precisely when \(a>1/(p-1)\).
At equality the subsequence \(n=p^j\) has constant valuation
\(1/(p-1)\).
\end{proposition}

\proofidea
Legendre's formula separates a linear term from the digit sum.
Prime-power indices test the boundary sharply; subtracting the
valuation of the generator gives exact membership in its ideal.

\begin{proof}
An integer prime to \(p\) has valuation zero: all integers have
nonnegative valuation, and B\'ezout with \(p\) excludes positive
valuation for such an integer. Thus \(v\) restricts to the
usual \(p\)-adic valuation on \(\QQ\), and Legendre's identity
gives \eqref{eq:pd-valuations}.
At the weak threshold its right side is strictly positive.
Below the threshold, the values for \(n=p^j\) eventually
become negative. This proves the three-way equivalence.
Subtracting \(a\) from the right side gives
\[
(n-1)\left(a-\frac1{p-1}\right)+\frac{s_p(n)-1}{p-1}.
\]
It is nonnegative under the weak inequality, so the torsion-free
criterion applies to every multiple of \(u\). Conversely, membership
of \(u^p/p!\) in \((u)\) gives \((p-1)a\geq1\).
The strict inequality makes the linear term in
\eqref{eq:pd-valuations} tend to infinity. At or below the boundary,
the subsequence \(p^j\) proves failure of convergence to zero.
\end{proof}

The nondiscrete threshold answers the question on cote~5, scans~11--13 \cite{GrothCote5}.
The uniformizer reformulation at cote~5, scan~47 \cite{GrothCote5} has its separate DVR
hypothesis: if \(\varpi\) is a uniformizer and
\(v_\varpi(p)=e\), the conditions for \(u=\varpi\) are
respectively \(e\leq p-1\) and \(e<p-1\).
Evaluating infinite sums additionally requires completeness and
separatedness of the receiving ring.

\begin{corollary}[Nilpotence in finite valuation quotients]
\label{cor:pd-dvr-quotient}
Let \(V\) be a mixed-characteristic DVR with uniformizer
\(\varpi\), residue characteristic \(p\), and
\(e=v_\varpi(p)\leq p-1\). The rational divided powers on
\((\varpi)\) descend to its image in \(V/(\varpi^m)\), for every
integer \(m>1\). This PD ideal has a uniform bound on the total
weight of nonzero PD monomials if and only if \(e<p-1\).
\end{corollary}

\begin{proof}
For \(x\in(\varpi^m)\),
\[
v_\varpi(\gamma_n(x))
\geq nm-e\,v_p(n!)
\geq m+(n-1)(m-1)\geq m .
\]
Thus \((\varpi^m)\) is PD-stable. If \(e<p-1\), a product of divided
powers of total weight \(w\), on elements of \((\varpi)\), has
valuation at least \((1-e/(p-1))w\), which is at least \(m\) for
all sufficiently large \(w\). At \(e=p-1\), however,
\(\gamma_{p^j}(\varpi)\) has valuation one for every \(j\).
It remains nonzero in the indicated quotient, disproving any
uniform bound.
\end{proof}

\begin{counterexample}[Integrality in the wrong ring]
\label{ex:pd-nonnormal}
In \(A=\ZZ_{(2)}[t^2,2t]\subset\QQ[t]\), put \(I=(2t)A\).
Every \((2t)^n/n!\) lies in \(A\), but \(I\) has no PD structure.
\end{counterexample}

\begin{proof}
An element of \(A\) has arbitrary even-degree coefficients in
\(\ZZ_{(2)}\), while its odd-degree coefficients are even.
The coefficient \(2^n/n!\) has valuation \(s_2(n)\geq1\), proving
ambient integrality. The coefficient of \(t^2\) in any element of
\((2t)A\) is divisible by four; the forced value
\(\gamma_2(2t)=2t^2\) is therefore outside \(I\).
\end{proof}

\begin{example}[A torsion-free ring with the same membership failure]
\label{ex:pd-three-generator-ring}
Let \(A\) be free over \(\ZZ\) on \(1,x,y\), with
\(x^2=2y\) and \(xy=y^2=0\). Then
\((x)=\ZZ x\oplus2\ZZ y\).
All rational powers \(x^n/n!\) belong to \(A\): their values are
\(x,y,0,0,\ldots\). The value \(y\) is outside \((x)\), so this
ideal also has no PD structure. This is a separate example from
the domain in Counterexample~\ref{ex:pd-nonnormal}.
\end{example}

\section[Finite coefficient rings]{Finite coefficient rings and their exact normal forms}
\label{subsec:pd-coefficient-rings}
\sourceplace{5}{5--9}

Fix a prime \(p\), a characteristic-zero integral domain \(W\) which
is a \(\ZZ_{(p)}\)-algebra, and assume that \(p\) is not invertible
in \(W\). Let \(\nu\geq0\), \(N=p^{\nu+1}\), and
\[
c_i=\frac{(p^{i+1})!}{((p^i)!)^p}=p u_i,
\qquad u_i\in\ZZ_{(p)}^\times .
\]
The assumptions on \(W\) are used explicitly in the descent and
annihilator arguments below. A discrete valuation hypothesis is
needed only for the length statement.

\begin{theorem}[Truncation and the initial coefficient ring]
\label{thm:pd-finite-initial}
The algebra
\begin{equation}
A_\nu=
W[\Lambda_0,\ldots,\Lambda_\nu]/
\bigl(\Lambda_i^p-c_i\Lambda_{i+1}\ (i<\nu),\
      \Lambda_\nu^p\bigr)
\label{eq:pd-finite-algebra}
\end{equation}
is free over \(W\) on the box monomials \(\Lambda^a\),
\(0\leq a_i<p\). It is the free PD algebra on \(X\) truncated in
weights \(n\geq N\), with \(\Lambda_i=X^{[p^i]}\).
Its positive-weight ideal \(J_\nu\) is a PD ideal.
Every \(\Lambda\)-monomial of weight at least \(N\), where
\(\operatorname{wt}(\Lambda_i)=p^i\), is zero.

The operations descend to the image of \(J_\nu\) in
\[
W^{(\nu)}=A_\nu/(\Lambda_0-p).
\]
This pair is initial among \(W\)-algebras \(B\) with a PD ideal
containing \(p\) and satisfying \(\gamma_n(p)=0\) for \(n\geq N\).
The initial map sends \(\Lambda_i\) to \(\gamma_{p^i}(p)\).
\end{theorem}

\proofidea
The homogeneous basis of the free algebra proves freeness and
truncation. For the nonhomogeneous quotient, the augmentation shows
exactly which multiples of \(\Lambda_0-p\) lie in the PD ideal;
the quotient criterion can then be applied.

\begin{proof}
Let \(e_n=X^{[n]}\) in \(\Gamma_W(WX)\).
The span of the \(e_n\) with \(n\geq N\) is an ordinary ideal and
is PD-stable: products add weights, and an \(m\)-th divided power
multiplies a positive weight by \(m\). The addition formula gives
the assertion for sums of homogeneous elements. Its quotient is
free on \(e_0,\ldots,e_{N-1}\).

For \(n=\sum_i a_i p^i<N\),
\[
\prod_i e_{p^i}^{a_i}
 =\frac{n!}{\prod_i((p^i)!)^{a_i}}\,e_n,
\]
and the coefficient is a \(\ZZ_{(p)}\)-unit by
Proposition~\ref{prop:pd-digit}. The displayed relations in
\eqref{eq:pd-finite-algebra} therefore hold, and reduce every monomial
to the box. Mapping the resulting spanning set to the independent
\(e_n\) proves the presentation and basis. Weight is preserved by
each carry, giving the vanishing assertion.

Set \(t=\Lambda_0-p\), and let
\(\epsilon:A_\nu\to W\) be the augmentation.
If \(tb\in J_\nu\), then \(0=\epsilon(tb)=-p\epsilon(b)\).
Since \(p\) is a nonzerodivisor in \(W\), \(\epsilon(b)=0\).
Thus
\[
(t)\cap J_\nu=tJ_\nu.
\]
For \(b\in J_\nu\), the scalar axiom gives
\(\gamma_m(tb)=t^m\gamma_m(b)\in(t)\cap J_\nu\).
Proposition~\ref{prop:pd-quotients} proves descent.

Finally the free PD universal property evaluates \(e_n\) as
\(\gamma_n(p)\) in a target pair. The stated cutoff kills the
truncated span, and \(t\) maps to zero. Conversely any PD map must
have these values. This proves existence and uniqueness.
\end{proof}

The cutoff is on the distinguished element \(p\). There is no
condition here that every element of the target ideal have the
same cutoff, and no compatibility is imposed with a previously
chosen PD structure on \(pW\).

Grothendieck states the initial Witt coefficient ring at cote~5, scan~5 \cite{GrothCote5}, its basic normal form at cote~5, scans~6--7 \cite{GrothCote5}, and the general quotient
lemma at cote~5, scan~8 \cite{GrothCote5}. The weight reduction is given at cote~5, scan~9 \cite{GrothCote5}.
The proof below supplies the ideal-stability verification left to
the reader at cote~5, scan~7 \cite{GrothCote5} and proves these coefficient formulas under
the broader domain hypotheses fixed above.
An earlier treatment of these statements is Hua's
\citep[part 17, finite coefficient-ring statements]{TomeAHua2026PD};
the statements are Grothendieck's. The calculation determines the exact coefficient
ideals, rather than recovering them from total length.

\begin{theorem}[All translated coefficient ideals]
\label{thm:pd-normal-form}
Put
\[
\lambda_i=\frac{p^{p^i}}{(p^i)!},\qquad
m_i=p^i-\frac{p^i-1}{p-1},\qquad
\Theta_i=\Lambda_i-\lambda_i,\qquad C_\nu=\nu+p m_\nu .
\]
Then \(\lambda_i\in pW\), its rational \(p\)-adic valuation is
\(m_i\), and \(\lambda_i^p=c_i\lambda_{i+1}\) for \(i<\nu\).
The box monomials \(\Theta^a\), \(0\leq a_i<p\), form a \(W\)-basis
of \(A_\nu\).

For \(0\leq r\leq\nu\), set \(I_r=(\Theta_0,\ldots,\Theta_r)\).
For nonzero \(a\), let \(i(a)\) be its least nonzero index. In the
\(\Theta\)-basis, \(I_r\) has the following coefficient ideals:
\[
\begin{cases}
W,&a\neq0,\ i(a)\leq r,\\
(p^{\,i(a)-r}),&a\neq0,\ i(a)>r,\\
(p^{\,C_\nu-r}),&a=0.
\end{cases}
\]
Consequently, as \(W\)-modules,
\begin{equation}
A_\nu/I_r\simeq W/(p^{C_\nu-r})\ \oplus\
\bigoplus_{\substack{0\leq a_i<p,\ a\neq0\\a_0=\cdots=a_r=0}}
 W/(p^{i(a)-r})\,\Theta^a .
\label{eq:pd-all-r-normal-form}
\end{equation}
These are additive decompositions; their summands are not asserted
to be subrings or PD summands.
\end{theorem}

\proofidea
Translation changes the finite basis by a triangular matrix with
diagonal one. The relations give one inclusion of coefficient
ideals. For the reverse inclusion, a strengthened induction controls
every multiplication and every subsequent carry, including the final
carry into the constant term.

\begin{proof}
Legendre's formula gives \(m_i\geq1\), and the identity among the
\(\lambda_i\) follows directly from their factorial formulas.
Expanding \(\prod_i(\Lambda_i-\lambda_i)^{a_i}\) only lowers
exponents within the box; hence the change-of-basis matrix is
triangular with diagonal one.

The translated relations are
\begin{align}
\Theta_j^p
 &=p u_j\Theta_{j+1}
   -\sum_{k=1}^{p-1}\binom pk\lambda_j^{p-k}\Theta_j^k
       &&(j<\nu),\notag\\
\Theta_\nu^p
 &=-\lambda_\nu^p
   -\sum_{k=1}^{p-1}\binom pk\lambda_\nu^{p-k}\Theta_\nu^k.
\label{eq:pd-translated-relations}
\end{align}
The cancellation of the constant term in the first line is essential.

Define \(w(a)=0\) if \(a\neq0\) and \(i(a)\leq r\),
\(w(a)=i(a)-r\) if \(i(a)>r\), and \(w(0)=C_\nu-r\).
Let
\[
D_r=\bigoplus_{0\leq a_i<p}p^{w(a)}W\Theta^a .
\]
First \(D_r\subset I_r\). The weight-zero generators are multiples
of a \(\Theta_i\) with \(i\leq r\).
Starting with \(\Theta_r\in I_r\), the first line of
\eqref{eq:pd-translated-relations}, successively multiplied by
\(p^{j-r}\), gives
\[
p^{j-r}\Theta_j\in I_r\qquad(r<j\leq\nu).
\]
The last line then gives
\(p^{\nu-r}\lambda_\nu^p\in I_r\), that is,
\(p^{C_\nu-r}\in I_r\), since the remaining factor is a unit.
Multiplication by box monomials proves the inclusion.

We prove that \(D_r\) is an ideal. Put \(v_j=\max(j-r,0)\).
The strengthened assertion, proved by descending induction on \(j\),
is
\begin{equation}
p^{\min(w(a),v_j)}\Theta_j\Theta^a\in D_r
\quad\text{for every box index }a.
\label{eq:pd-carry-induction}
\end{equation}
If \(a_j<p-1\), multiplication stays in the box and its new weight
is \(\min(w(a),v_j)\). Suppose \(a_j=p-1\), and replace that exponent
by zero to obtain \(a'\). Then
\[
w(a)=\min(w(a'),v_j).
\]
Each mixed term \(\Theta_j^k\Theta^{a'}\), \(1\leq k<p\), in
\eqref{eq:pd-translated-relations} has weight \(w(a)\).
If \(j<\nu\), the carry term acquires the factor \(p\), and
\[
\min(w(a'),v_{j+1})\leq \min(w(a'),v_j)+1=w(a)+1.
\]
The induction assertion at \(j+1\) therefore puts that carry term
in \(D_r\), even if it causes further carries.
For \(j=\nu\), the terminal term is
\(-p^{w(a)}\lambda_\nu^p\Theta^{a'}\).
If \(a'\neq0\), its earlier nonzero index gives
\(w(a')\leq w(a)\). If \(a'=0\), its coefficient has valuation
\[
v_\nu+p m_\nu=C_\nu-r=w(0).
\]
This proves \eqref{eq:pd-carry-induction} in the terminal case and
completes the descending induction.

Multiplying a generator \(p^{w(a)}\Theta^a\) of \(D_r\) by any
\(\Theta_j\) now preserves \(D_r\). Hence \(D_r\) is an ideal.
It contains \(\Theta_0,\ldots,\Theta_r\), so \(I_r\subset D_r\).
Equality and the basis already established prove the coefficient
description and \eqref{eq:pd-all-r-normal-form}.
\end{proof}

\begin{corollary}[Scalar annihilator and length]
\label{cor:pd-annihilator-length}
The kernel of \(W\to W^{(\nu)}\) is exactly \((p^{C_\nu})\).
If \(W\) is a DVR with uniformizer \(p\), then
\[
\operatorname{length}_W W^{(\nu)}
 =C_\nu+\sum_{i=1}^{\nu}i(p-1)p^{\nu-i}
 =p^{\nu+1}.
\]
\end{corollary}

\begin{proof}
Take \(r=0\) in Theorem~\ref{thm:pd-normal-form}, noting
\(\lambda_0=p\). There are \((p-1)p^{\nu-i}\) box monomials with
least nonzero index \(i\). Summing their lengths gives the first
formula. The sum without \(C_\nu\) equals
\(p+\cdots+p^\nu-\nu\); inserting the value of \(m_\nu\) gives the
second. The constant coefficient description gives the kernel
directly, independently of this count.
\end{proof}

\begin{corollary}[The local Artinian Witt specialization]
\label{cor:pd-witt-artinian}
Let \(W=W(k)\) for a perfect field \(k\) of characteristic
\(p\). Then \(W^{(\nu)}\) is local Artinian of residue
field \(k\), with maximal ideal
\[
J=(p,\Lambda_1,\ldots,\Lambda_\nu),\qquad
J^{[p^{\nu+1}]}=0,
\]
and length \(p^{\nu+1}\) over \(W\).
It is initial among local Artinian \(W(k)\)-algebras with
residue field identified with \(k\), compatibly with the
coefficient map \(W(k)\to k\), with divided powers on the
maximal ideal and the displayed total-weight cutoff.
Morphisms preserve the \(W(k)\)-structure, the residue
identification and the divided powers.
\end{corollary}

\begin{proof}
The normal form makes the ring a finite-length \(W\)-module.
The image of the positive ideal has zero PD monomials of weight
at least \(p^{\nu+1}\): before quotienting, each positive
factor has at least its divided weight in the truncated free
algebra. In particular this ideal is nilpotent, and its quotient
is \(W/(p)=k\), so it is the unique maximal ideal.
The length is Corollary~\ref{cor:pd-annihilator-length}.
Every object of the specified category contains \(p\) in
its maximal PD ideal and kills its divided powers past the
cutoff. Theorem~\ref{thm:pd-finite-initial} therefore gives
the unique map; it is local and induces the identity on \(k\).
\end{proof}

This is the Artinian and residue-field formulation at cote~5, scan~5 \cite{GrothCote5},
with its specified Witt coefficient structure. It does not impose
compatibility with the canonical divided powers on \(pW(k)\).

\begin{example}[The first binary and ternary rings]
\label{ex:pd-small-coefficients}
For \(p=2,\nu=1\), let \(\theta=\Lambda_1-2\). Then
\[
W^{(1)}=W[\theta]/(8,2\theta,\theta^2-4),
\qquad W^{(1)}\simeq W/8\oplus(W/2)\theta.
\]
Indeed \(\Lambda_0=2\) gives \(2\Lambda_1=4\), and
\(\Lambda_1^2=0\) gives the displayed relation for \(\theta^2\).
The coefficient theorem shows that there are no additional
additive relations. For \(p=3,\nu=1\), it gives
\[
W^{(1)}\simeq W/p^7\oplus(W/p)\Theta_1
                         \oplus(W/p)\Theta_1^2 ,
\]
of length nine when \(p\) is a uniformizer.
\end{example}

\begin{counterexample}[An ordinary quotient without PD descent]
\label{ex:pd-theta-quotient}
In the binary example the ideal \((\theta)\) is not PD-stable.
Its ordinary quotient is \(W/4\), and the image of
\(\gamma_2(\theta)\) in that quotient is \(-2\neq0\).
\end{counterexample}

\begin{proof}
In the truncated free algebra,
\(\gamma_2(\Lambda_1)=3X^{[4]}=0\) and
\(\gamma_2(\Lambda_0)=\Lambda_1\).
Since \(\theta=\Lambda_1-\Lambda_0\) after the first quotient,
\[
\gamma_2(\theta)=\Lambda_1-\Lambda_0\Lambda_1=-\Lambda_1.
\]
Modulo \(\theta\), this is \(-2\). It is nonzero modulo four
because \(W\) is a domain and \(2\) is not a unit.
\end{proof}

\begin{example}[A different initial problem from canonical base PD]
\label{ex:pd-base-compatibility}
At \(\nu=0\), the coefficient ring is \(W/(p^p)\) and its cutoff
structure has \(\gamma_p(p)=0\). The canonical divided power on
\(pW\) has
\[
\gamma_p(p)=\frac{p^{p-1}}{(p-1)!},
\]
which is nonzero in \(W/(p^p)\): cancelling the nonzerodivisor
\(p^{p-1}\) in a hypothetical divisibility would make \(p\) a unit.
Thus this canonical base structure is incompatible with the
cutoff structure. The universal category in
Theorem~\ref{thm:pd-finite-initial} deliberately specifies its own
PD data.
\end{example}

\input{his/pd-coefficient-necessity.tex}

\section{Nilpotence, exponential and exact weight bounds}
\label{subsec:pd-nilpotence}
\sourceplace{5}{26--27}

For a PD ideal \(J\), its divided-power filtration \(J^{[n]}\) is
the ordinary ideal generated by all products
\(\prod_j\gamma_{n_j}(x_j)\), \(x_j\in J\), with
\(\sum_j n_j\geq n\). In particular \(J^n\subset J^{[n]}\).
The inequality on total weight is part of the definition.

\begin{proposition}[Bounds from finitely many generators]
\label{prop:pd-generator-cutoff}
If \(J=(x_1,\ldots,x_r)\) and
\(\gamma_n(x_i)=0\) for \(n>N_i\), then
\[
J^{[1+\sum_i N_i]}=0 .
\]
For an ordinary ideal \(J=(x_1,\ldots,x_r)\), without PD data,
the hypotheses \(x_i^{n+1}=0\) imply \(J^{rn+1}=0\).
\end{proposition}

\begin{proof}
Expand each divided power of a linear combination of the \(x_i\)
by the scalar and addition identities. Combine factors with the
same generator using the product identity. In a term of total
weight greater than \(\sum_iN_i\), some generator has divided
degree greater than its bound, so the term is zero.
For the ordinary assertion, expand products in the ideal generators;
a monomial of degree \(rn+1\) has an exponent at least \(n+1\).
\end{proof}

Pointwise cutoffs need not give a uniform cutoff for an infinitely
generated ideal. For example, in
\(\QQ[x_1,x_2,\ldots]/(x_1^2,x_2^2,\ldots)\), every element of
the ideal \((x_1,x_2,\ldots)\) is nilpotent and hence has terminating
rational divided powers. Products of arbitrarily many distinct
variables remain nonzero.

\begin{theorem}[Finite exponential and logarithm]
\label{thm:pd-exp-log}
Suppose that, for every \(x\in J\), the values \(\gamma_n(x)\)
vanish for all sufficiently large \(n\), with a bound allowed to
depend on \(x\). Then the finite formulas
\begin{align}
\operatorname{Exp}(x)&=\sum_{n\geq0}\gamma_n(x),\notag\\
\operatorname{Log}(1+y)&=\sum_{n\geq1}
                (-1)^{n-1}(n-1)!\gamma_n(y)
\label{eq:pd-exp-log-finite}
\end{align}
are mutually inverse group isomorphisms from \((J,+)\) to the
multiplicative group \(1+J\).
\end{theorem}

This is the classical pointwise statement of
\citep[Chapter IV, Section 1.2, pp.~68--69]{TomeAGrothBT1974}.
Its mechanism also explains the torsion-safe formulas.
The addition axiom gives multiplicativity of the exponential.
For each fixed cutoff, the free integral PD algebra truncated
above that degree embeds in its rational polynomial algebra.
The rational inverse identities therefore hold in the integral
model, and its universal PD map evaluates them in the target.
No factorial is cancelled there. In particular the logarithm
has linear term \(+y\).

\input{his/pd-exponential-logarithm.tex}

\begin{counterexample}[A finite logarithm without an inverse]
\label{ex:pd-weak-logarithm}
The weaker condition
\[
(n-1)!\,J^{[n]}=0\quad\text{for all sufficiently large }n
\]
makes the displayed logarithm finite, but need not make the
exponential finite or the logarithm injective.
For the canonical PD structure on \((2)\subset\ZZ/4\),
\(\gamma_{2^j}(2)=2\) for every \(j\geq0\), while
\(\operatorname{Log}(3)=0\).
\end{counterexample}

\begin{proof}
The canonical value is \(2^n/n!\), of valuation \(s_2(n)\).
It equals \(2\) modulo four exactly when \(n\) is a power of two.
Thus \(J^{[n]}=J\) for all \(n\), but \((n-1)!J=0\) for \(n\geq3\).
The logarithm at \(3\) starts with \(2-\gamma_2(2)=0\);
its later terms are the images of \(2^n/n\), of valuation
\(n-v_2(n)\geq2\). The exponential has infinitely many nonzero
terms. On the same ideal, the square-zero structure with
\(\gamma_n=0\) for \(n\geq2\) instead has
\(\operatorname{Exp}(2)=3\) and \(\operatorname{Log}(3)=2\).
\end{proof}

The distinction and its characteristic-two Witt-vector failure
are already explicit in
\citep[Chapter IV, Section 1.2, p.~69; Section 1.3, Example 3,
pp.~70--71]{TomeAGrothBT1974}.
The displayed \(\ZZ/4\) calculation makes that classical
failure concrete. It compares the weaker weighted convention at
cote~129, scan~113 \cite{GrothCote129} with the terminating hypothesis at cote~5, scan~27 \cite{GrothCote5}.

\begin{theorem}[Optimal canonical bounds by exact weight]
\label{thm:pd-canonical-weight}
Let \(A\) be any \(\ZZ_{(p)}\)-algebra and \(t,N\geq1\).
The canonical operations
\[
\gamma_m(pa)=\frac{p^m}{m!}a^m
\]
on \(pA\) restrict to \(p^tA\) and descend modulo \(p^NA\).
Every PD monomial of exact weight \(m\geq1\) on elements of \(p^tA\)
belongs to
\[
p^{e_{p,t}(m)}A,\qquad e_{p,t}(m)=tm-v_p(m!).
\]
This exponent is optimal uniformly in \(A\), attained by
\(\gamma_m(p^t)\) in \(\ZZ_p\).

The least uniform positive cutoff modulo \(p^N\), if finite, is
\begin{equation}
1+\max\bigl(\{0\}\cup
       \{m\geq1:e_{p,t}(m)<N\}\bigr).
\label{eq:pd-least-cutoff}
\end{equation}
The sole unbounded case is \(p=2,t=1,N\geq2\).
In particular \(2N\) is a sufficient cutoff for \(p\geq3,t=1\),
and \(N\) is a sufficient cutoff for \(p=2,t=2\).
\end{theorem}

\proofidea
The factorial coefficients are integral over \(\ZZ_{(p)}\), even
when the target has \(p\)-torsion. A multinomial coefficient
compares a product of any given total weight with one divided
power of that weight. The final question is therefore exactly
whether the last exponent below \(N\) exists.

\begin{proof}
The canonical structure is
\citep[Example 23.2.3]{TomeAPDStacksBasics}.
Its well-definedness is also direct. If \(pa=pb\), then
\(p(a-b)=0\); since \(p^m/m!\in p\ZZ_{(p)}\), the factorization
of \(a^m-b^m\) proves equality of the two proposed values.
All axioms are integral identities over \(\ZZ_{(p)}\), evaluated
on finitely many elements. They hold without a torsion-freeness
assumption on \(A\).

For \(m\geq1\), \(tm-v_p(m!)\geq t\), so the structure restricts.
The intersection of \(p^tA\) with \(p^NA\) is \(p^{\max(t,N)}A\);
the same inequality proves its PD stability and hence descent.
If \(\sum_j m_j=m\), a product on inputs \(p^ta_j\) has coefficient
\(p^{tm}/\prod_jm_j!\).
Integrality of the multinomial coefficient gives
\[
tm-\sum_jv_p(m_j!)\geq tm-v_p(m!).
\]
Taking one input \(p^t\) over \(\ZZ_p\) attains equality.

Legendre's formula rewrites the exponent as
\[
e_{p,t}(m)
=m\left(t-\frac1{p-1}\right)+\frac{s_p(m)}{p-1}.
\]
The coefficient of \(m\) is positive except at \(p=2,t=1\).
In the positive cases the set in \eqref{eq:pd-least-cutoff} is
bounded. Its greatest member obstructs each smaller cutoff, and
all subsequent weights vanish, which proves minimality.
For \(p=2,t=1\), the exponent is \(s_2(m)\).
It equals one at every \(m=2^j\), so there is no cutoff when
\(N\geq2\); when \(N=1\), the ideal already vanishes.
Finally \(e_{p,1}(m)\geq m/2\) for \(p\geq3\), and
\(e_{2,2}(m)=m+s_2(m)\geq m\), proving the sufficient bounds.
\end{proof}

\begin{corollary}[The full tail ideal]
\label{cor:pd-tail-ideal}
For the canonical powers of \(p\) in \(\ZZ_p\), put
\[
a_p(n)=n-v_p(n!)
      =\frac{(p-2)n+s_p(n)}{p-1}.
\]
The ideal generated by \(p^n/n!\), \(n\geq i\), is
\[
p^{b_p(i)}\ZZ_p,\qquad b_p(i)=\min_{n\geq i}a_p(n).
\]
It is also the \(i\)-th divided-power filtration ideal of \(p\ZZ_p\).
\end{corollary}

\begin{proof}
The nonempty set of positive integer valuations has a minimum;
a generator attaining it generates the whole ideal. The exact-weight
bound in Theorem~\ref{thm:pd-canonical-weight} puts every PD monomial
of weight at least \(i\) in this ideal, and each listed generator
is itself such a monomial.
\end{proof}

An exact-weight exponent need not be monotone:
\(a_2(3)=2\) but \(a_2(4)=1\).
Thus \(J^{[3]}\) contains \(\gamma_4(2)\), and its valuation cannot
be replaced by the exact-weight value \(a_2(3)\).

\section{Ordinary and PD-compatible differential modules}
\label{subsec:pd-beck-differentials}

In this section a PD \(R\)-algebra \(A\) is commutative and
possibly nonunital, with divided powers on all of \(A\).
Its unitalization is \(A_+=R\oplus A\), with
\[
(r,a)(s,b)=(rs,rb+sa+ab).
\]
Write \(\Omega_{A/R}=\Omega_{A_+/R}\). It represents ordinary
\(R\)-linear derivations from \(A\) to \(A_+\)-modules.

\begin{proposition}[Zero-product algebras]
\label{prop:pd-zero-product}
A PD structure on an \(R\)-module \(M\) with zero multiplication
is equivalent to additive maps \(\phi_p:M\to M\), indexed by the
primes, such that
\[
p\phi_p=0,\qquad \phi_p(rm)=r^p\phi_p(m),\qquad
\phi_p\phi_q=0\quad(p\neq q).
\]
The operations are
\(\gamma_1=\mathrm{id}\), \(\gamma_{p^e}=\phi_p^e\), and
\(\gamma_n=0\) for \(n>1\) not a prime power.
\end{proposition}

This is the classification in
\citep[Proposition 3.1 and Lemma 3.2, pp.~4--5]{TomeAPDKmail2025}.
It has a short arithmetic verification. The product axiom makes
\(\binom ni\gamma_n=0\) for \(0<i<n\).
The gcd of these binomial coefficients is \(p\) when \(n=p^e\),
and one otherwise: reduction of \((1+T)^n\) modulo a prime
detects exactly prime powers, and
\(v_p\binom{p^e}{p^{e-1}}=1\).
The composition coefficient for two powers of the same prime is
one modulo that prime, by the unit-factorial calculation in
Proposition~\ref{prop:pd-digit}. Thus the composition axiom is
precisely iteration of \(\phi_p\). Different-prime composites
vanish. These observations verify both directions.

\begin{example}[A square-zero ideal need not have terminating powers]
\label{ex:pd-square-zero}
For a square-zero ideal \(I\) in an \(\FF_p\)-algebra, the preceding
proposition, with scalar ring the ambient algebra, leaves exactly
one additive Frobenius-semilinear operation \(\phi\).
In \(\FF_p[\epsilon]/(\epsilon^2)\), both
\(\phi=0\) and \(\phi(c\epsilon)=c^p\epsilon\) give PD structures
on \((\epsilon)\). In the second,
\(\gamma_{p^e}(\epsilon)=\epsilon\) for every \(e\geq0\).
\end{example}

A \emph{Beck module} over \(A\) is an abelian group object in the
category of PD algebras over \(A\). Let \(U(0)\) be the ring
generated by \(R\) and symbols \(\phi_p\), with
\[
p\phi_p=0,\qquad \phi_p r=r^p\phi_p,\qquad
\phi_p\phi_q=0\quad(p\neq q).
\]
The coefficient ring \(R\) need not be central.
Let \(U(A)\) have underlying left \(A_+\)-module
\(A_+\otimes_R U(0)\), with the further multiplication relations
\(\phi_p a=0\), \(a\in A\).
Equivalently, if \(\epsilon:A_+\to R\) is the augmentation, its
normal forms and right coefficient rule are
\begin{equation}
U(A)=A_+\ \oplus\
\bigoplus_{\substack{p\ {\rm prime}\\e\geq1}}(A_+/p)\phi_p^e,
\qquad
\phi_p^e b=\epsilon(b)^{p^e}\phi_p^e.
\label{eq:pd-operator-ring}
\end{equation}
The Frobenius maps on \(R/p\) make this multiplication associative.

\begin{proposition}[Beck modules and sections]
\label{prop:pd-beck-module}
Beck modules over \(A\) are precisely left \(U(A)\)-modules.
For such a module \(M\), set
\(\phi_1=\mathrm{id}\), \(\phi_{p^e}=\phi_p^e\), and
\(\phi_n=0\) at other \(n>1\). Its split PD extension has
\begin{align}
(a,m)(b,n)&=(ab,an+bm),\notag\\
\gamma_k(a,m)
 &=\left(\gamma_k(a),\
      \sum_{j=1}^k\gamma_{k-j}(a)\phi_j(m)\right),
\qquad \gamma_0(a)=1.
\label{eq:pd-semidirect}
\end{align}
An \(R\)-linear map \(s:A\to M\) defines a PD section
\(a\mapsto(a,s(a))\) if and only if
\begin{align}
s(ab)&=a s(b)+b s(a),\notag\\
s(\gamma_n(a))
 &=\sum_{j=1}^n\gamma_{n-j}(a)\phi_j(s(a)).
\label{eq:pd-full-derivation}
\end{align}
\end{proposition}

The equivalence and the full section identity are
\citep[Proposition 4.2 and Lemma 5.2, pp.~5--7]{TomeAPDKmail2025}.
The kernel of an internal additive group object has zero
multiplication; its divided powers give
Proposition~\ref{prop:pd-zero-product}.
For \(a\in A\), scalar homogeneity gives
\[
\phi_p(am)=a^p\phi_p(m)=p!\gamma_p(a)\phi_p(m)=0.
\]
Expansion of \((a,m)=(a,0)+(0,m)\) forces
\eqref{eq:pd-semidirect}, and comparing a section with this formula
gives \eqref{eq:pd-full-derivation}.
These are operations on a module with its \(U(A)\)-structure;
an arbitrary ordinary module has to be equipped with such operations
before the term PD derivation has this meaning.

\begin{counterexample}[The missing product term]
\label{ex:pd-derivation-term}
Over a \(\ZZ_{(p)}\)-algebra,
\eqref{eq:pd-full-derivation} at degree \(p\) is
\[
s(\gamma_p(a))=\gamma_{p-1}(a)s(a)+\phi_p(s(a)).
\]
The first summand cannot be omitted. For
\(A=x\QQ[x]\), \(M=\QQ[x]\dd x\), and ordinary differentiation,
every prime operation on \(M\) is zero, but
\[
\dd\gamma_p(x)=\frac{x^{p-1}}{(p-1)!}\dd x\neq0.
\]
\end{counterexample}

This corrects the degree-\(p\) specialization immediately following
Lemma 5.2 on printed p.~7 of the specified arXiv v2
\citep{TomeAPDKmail2025}. The full lemma is
\eqref{eq:pd-full-derivation}. No assertion is made about an
unexamined publisher revision.

\begin{counterexample}[The sign in the displayed presentation]
\label{ex:pd-presentation-sign}
In the same version, the displayed generators of \(S\) immediately
before Theorem 5.4, printed p.~7, have a plus sign before the mixed
sum. The relation compatible with
\eqref{eq:pd-full-derivation} is
\[
1\otimes\gamma_n(a)-\phi_n\otimes a
-\sum_{\substack{i+j=n\\i,j>0}}\gamma_i(a)\phi_j\otimes a.
\]
For \(A=x\QQ[x]\), \(n=2\), the printed plus-sign expression
maps under ordinary differentiation to
\(\dd(x^2/2)+x\dd x=2x\dd x\neq0\).
The corrected expression maps to zero.
This tests that particular displayed presentation; the diagonal
description of the differential module in the following theorem
is unaffected.
\end{counterexample}

\begin{theorem}[The canonical operations on ordinary differentials]
\label{thm:pd-beck-differentials}
The ordinary module \(\Omega_{A/R}\) has a canonical
\(U(A)\)-module structure for which its universal derivation
\(\dd\) is a PD derivation. For every Beck module \(M\),
\[
\Hom_{U(A)}(\Omega_{A/R},M)
\simeq\operatorname{Der}_{\mathrm{PD}/R}(A,M).
\]
If \(A=\Gamma_R^+(V)\), for an arbitrary \(R\)-module \(V\), then
\[
\Omega_{A/R}\simeq U(A)\otimes_R V
\]
as left \(U(A)\)-modules. The tensor product uses the right
\(R\)-action of \(U(A)\); no centrality or flatness is assumed.
\end{theorem}

This is the classical theorem of
\citep[Theorem 5.4, Lemma 6.1 and Corollary 6.2,
pp.~7--9]{TomeAPDKmail2025}. Its mechanism can be seen directly
on the diagonal. In \(C=A_+\otimes_R A_+\), the two augmentation
ideals have compatible scalar-extended PD structures. Their
intersection is \(A\otimes_R A\), since \(A_+=R\oplus A\), and
compatibility follows from
\[
\gamma_n(a)\otimes b^n
=n!\gamma_n(a)\otimes\gamma_n(b)
=a^n\otimes\gamma_n(b).
\]
The kernel \(K_\Delta\) of multiplication is PD-stable, as is
\(K_\Delta^2\). Hence the ordinary differential module
\(K_\Delta/K_\Delta^2\) is a zero-product PD algebra. Expanding
the divided powers of
\(1\otimes a=a\otimes1+\dd a\) gives
\eqref{eq:pd-full-derivation}. A PD section into \(A\ltimes M\)
then induces the unique \(U(A)\)-linear map from this quotient.
The operations are determined on its ordinary generators by
inverting the divided-power series:
\begin{equation}
\phi_n(\dd a)
=\sum_{i=0}^{n-1}(-1)^i\gamma_i(a)\dd\gamma_{n-i}(a).
\label{eq:pd-inverse-differential}
\end{equation}
Finally, a section over the free algebra is specified by its
arbitrary \(R\)-linear values on \(V\), giving
\(U(A)\otimes_RV\). The cited theorem supplies the general classical result.

\begin{corollary}[One variable and the restricted differential module]
\label{cor:pd-free-differentials}
For \(A=\Gamma_R^+(Rx)\), as an \(A_+\)-module,
\[
\Omega_{A/R}
=A_+\dd x\ \oplus\
\bigoplus_{\substack{p\ {\rm prime}\\e\geq1}}
      (A_+/p)\phi_p^e(\dd x).
\]
The forward formula \eqref{eq:pd-full-derivation} and its inverse
\eqref{eq:pd-inverse-differential} hold for \(x\).
For general \(A\), quotienting \(\Omega_{A/R}\) by the
\(U(A)\)-submodule generated by all images of the \(\phi_p\)
represents ordinary derivations satisfying
\[
s(\gamma_n(a))=\gamma_{n-1}(a)s(a).
\]
For a free PD algebra on a free module, this quotient is free over
\(A_+\) on the differentials of the basis variables.
Over a \(\QQ\)-algebra it equals the ordinary differential module.
\end{corollary}

\begin{proof}
The first assertion follows from \eqref{eq:pd-operator-ring}
and Theorem~\ref{thm:pd-beck-differentials}; it is also
\citep[Example 6.3, pp.~9--10]{TomeAPDKmail2025}.
Give an ordinary \(A_+\)-module zero prime operations.
Equation~\eqref{eq:pd-full-derivation} becomes precisely the
restricted identity. Its representing object is the stated
quotient. In the free case only the identity operator summand
remains; over \(\QQ\), \(p\phi_p=0\) already kills all prime
operations.
\end{proof}

\begin{counterexample}[PD indecomposables lose essential data]
\label{ex:pd-indecomposables}
Let \(A=\Gamma_{\FF_p}^+(\FF_p x)\), and let \(Q_{\mathrm{PD}}(A)\)
be the quotient by the subspace generated by products and all
\(\gamma_n(a)\), \(n\geq2\). The function
\(a\mapsto\phi_p(\dd a)\) does not factor through
\(Q_{\mathrm{PD}}(A)\).
It does factor, additively and Frobenius-semilinearly, through
the ordinary quotient \(A/A^2\).
\end{counterexample}

\begin{proof}
The degree-\(p\) identity gives
\[
\phi_p(\dd\gamma_p(x))=\phi_p^2(\dd x)\neq0:
\]
the product term is killed by \(\phi_p A=0\), and nonvanishing
follows from the displayed free summand in
Corollary~\ref{cor:pd-free-differentials}.
But \(\gamma_p(x)\) is zero in \(Q_{\mathrm{PD}}(A)\).
For ordinary products,
\(\phi_p(\dd(ab))=\phi_p(a\,\dd b+b\,\dd a)=0\), proving the
remaining assertion.
\end{proof}

This corrects the factorization through PD indecomposables in
Remark 6.4, printed p.~10, of \citep{TomeAPDKmail2025}.
It preserves the factorization through ordinary indecomposables
and does not turn Frobenius semilinearity into ordinary linearity.

\paragraph{Reported formalization.}
The mathematical theorems above are distinct from claims about
particular formalization versions. The 2025 report treats ideals,
quotients and sums
\citep[Sections 2.4--2.5 and 3.5]{TomeAPDCLF2025}.

The 2026 report says its formal proof of Proposition 3.6 is
incomplete. It uses the free-basis Proposition 3.7 as an axiom
in that construction
\citep[Sections 3.4--3.5, pp.~82--83]{TomeAPDCLF2026}.

Version~3 of Hua's text reports formal verification of its basic
finite normal form and scalar annihilator. It explicitly excludes
the arbitrary-\(r\) quotients from that verification
\citep[part 17, lines 67--74]{TomeAHua2026PD}.

Theorem~\ref{thm:pd-normal-form} gives the complete mathematical
proof for every \(r\).

\section{Principal parts and infinitesimal transport}
\label{subsec:principal-transport}
\sourceplace{7}{3--9, 59}

Let \(R\to A\) be a ring map, and put
\[
I_\Delta=\ker(A\otimes_R A\longrightarrow A),\qquad
P^n_{A/R}=(A\otimes_R A)/I_\Delta^{n+1}.
\]
The two \(A\)-actions are part of the notation. For an \(A\)-module
\(M\), set \(P^n(M)=P^n_{A/R}\otimes_{A,\mathrm{right}}M\), with
its remaining left action, and let \(j_n(m)=1\otimes m\).
For an \(R\)-linear map \(D:M\to N\), put
\([D,a](m)=D(am)-aD(m)\). Order at most zero means \(A\)-linear;
recursively, order at most \(n\) means that every \([D,a]\) has
order at most \(n-1\).

\begin{proposition}[The representing module]
\label{prop:pp-universal}
For arbitrary \(A\)-modules \(M,N\), composition with \(j_n\) gives
\[
\Hom_A(P^n(M),N)
\simeq\operatorname{Diff}^{\leq n}_{A/R}(M,N).
\]
The composite of operators of orders at most \(r\) and \(s\)
has order at most \(r+s\).
\end{proposition}

The principal-parts universal property is developed in
\citep[16.7.2--16.7.5, pp.~37--38]{TomeAEGAIV4}.
Differential operators are treated in
\citep[16.8.1--16.8.4, pp.~39--41]{TomeAEGAIV4}.
The recursive definition, composition and representing property are also
\citep[Definition 10.133.1 and Lemmas 10.133.2--10.133.3]
{TomeAStacksPrincipalParts}.
Its elementary mechanism fixes the scalar convention.
Associate to \(D\) the left-linear map
\(F_D(a\otimes m)=aD(m)\). For
\(\delta(b)=1\otimes b-b\otimes1\),
\[
F_D(\delta(b)z)=F_{[D,b]}(z).
\]
The \(\delta(b)\) generate \(I_\Delta\), so iterating this identity
proves that \(F_D\) kills \(I_\Delta^{n+1}(A\otimes_RM)\)
exactly when \(D\) has order at most \(n\).
Likewise
\([ED,a]=E[D,a]+[E,a]D\) proves the order bound for composition.
No flatness or finiteness of the modules is needed.

\begin{example}[Hasse operators on the affine line]
\label{ex:pp-line}
For \(A=R[x]\), put \(u=y-x\). Then
\[
P^n_{A/R}=A[u]/(u^{n+1}),\qquad
j_n(x^r)=\sum_{m=0}^{\min(n,r)}\binom rm x^{r-m}u^m
\quad(r\geq0).
\]
The coefficient operators \(\partial^{[m]}\) satisfy
\[
\partial^{[m]}x^r=\binom rm x^{r-m}\quad(m\leq r),
\qquad m!\partial^{[m]}=\partial^m.
\]
For \(m>r\), \(\partial^{[m]}x^r=0\).
In characteristic \(p\),
\(\partial^{[p]}(x^p)=1\) while \(\partial^p(x^p)=0\).
Thus the higher operator cannot be recovered by cancelling \(p!\).
\end{example}

For a smooth morphism \(X\to S\), write \(P_X^n\) for the
order-\(n\) diagonal neighborhood in \(X\times_SX\).
An ordinary stratification on an \(\OO_X\)-module \(E\) is a
compatible family
\[
\epsilon_n:p_2^*E\longrightarrow p_1^*E
\quad\hbox{on }P_X^n
\]
of isomorphisms, with identity on the diagonal and the cocycle
identity on the finite triple-diagonal neighborhoods.
The module \(E\) need not be quasi-coherent.

\begin{proposition}[Coefficients of a stratification]
\label{prop:transport-coefficients}
Choose local étale coordinates \(x_1,\ldots,x_d\) on a smooth
\(X/S\), and set \(u_i=y_i-x_i\).
Stratifications on any \(\OO_X\)-module \(E\) are equivalently
families of additive relative operators \(D_\alpha:E\to E\),
\(\alpha\in\mathbb N^d\), satisfying
\begin{align}
D_0&=\mathrm{id},\notag\\
D_\alpha(ae)&=\sum_{\beta+\gamma=\alpha}
       \partial^{[\beta]}(a)D_\gamma(e),\label{eq:transport-leibniz}\\
D_\alpha D_\beta&=\binom{\alpha+\beta}{\alpha}
       D_{\alpha+\beta}.\label{eq:transport-iteration}
\end{align}
The corresponding transport is
\(\epsilon_n(1\otimes e)=
\sum_{|\alpha|\leq n}u^\alpha D_\alpha(e)\).
It induces the integrable connection
\[
\nabla(e)=\sum_iD_{\mathbf e_i}(e)\otimes\dd x_i.
\]
\end{proposition}

The coordinate description is
\citep[16.11.1--16.11.3, pp.~53--55]{TomeAEGAIV4}.
For arbitrary coefficient modules, the equivalence with a compatible
action of the ring of relative differential operators is
\citep[Proposition 2.11, pp.~2.13--2.16]{TomeABerthelotOgus1978}.
Here that action is an \(\OO_X\)-linear ring map from
relative differential operators on \(\OO_X\) to those on \(E\),
extending the given scalar action.

\proofidea
At each finite order, principal parts have a finite free monomial
basis in the differences \(u_i\). Scalar compatibility and the
triple-diagonal cocycle can therefore be compared coefficient by
coefficient, even for an arbitrary module. The cocycle also gives
an inverse by reversing the two vertices.

\begin{proof}
Formal étaleness identifies each finite diagonal neighborhood
with the truncated coordinate algebra in the \(u_i\).
Tensoring its finite free basis with \(E\) is a finite direct sum
of copies of \(E\); no flatness of \(E\) is used.
The balancing relation for \(a e\), together with the Hasse
expansion of \(a(y)\), gives \eqref{eq:transport-leibniz}.
On three vertices use \(u=y-x\) and \(v=z-y\).
Composition of the two transports has coefficients
\(D_\alpha D_\beta\) at \(u^\alpha v^\beta\), whereas direct
transport expands \((u+v)^{\alpha+\beta}\).
Comparing coefficients gives \eqref{eq:transport-iteration}.

Conversely the first identity makes the finite transport maps
well-defined over the appropriate scalar actions; the second gives
their cocycle. Pull that cocycle back to \((x,y,x)\).
Direct transport is then diagonal transport, so reverse transport
is an inverse. Interchanging \(x,y\) gives the other composite.
This argument proves invertibility for every \(E\).
At first order \eqref{eq:transport-leibniz} is the connection
Leibniz rule. Equation~\eqref{eq:transport-iteration} makes its
coordinate operators commute; hence its curvature is zero.
\end{proof}

\begin{theorem}[Rational transport for arbitrary modules]
\label{thm:transport-rational}
Let \(S\) be a \(\QQ\)-scheme and \(X\to S\) smooth.
Ordinary stratifications and integrable relative connections form
equivalent categories on all \(\OO_X\)-modules. In local étale
coordinates the connection determines its unique stratification by
\[
D_\alpha=
\frac{\nabla_1^{\alpha_1}\cdots\nabla_d^{\alpha_d}}
     {\alpha_1!\cdots\alpha_d!}.
\]
Morphisms on the connection side are horizontal maps.
There is no quasi-coherence, projectivity or local-freeness
assumption on the coefficient module.
\end{theorem}

This is
\citep[Theorem 2.15, p.~2.20]{TomeABerthelotOgus1978};
the arbitrary-module formulation also appears in the appendix to
\citep[p.~357]{TomeAGrothCrystals1968}.
Integrability makes the \(\nabla_i\) commute. Iterating their
Leibniz rules and dividing by the available factorials gives
\eqref{eq:transport-leibniz}; multiplication of commuting powers
gives \eqref{eq:transport-iteration}.
Proposition~\ref{prop:transport-coefficients} then constructs
transport. Conversely that iterativity forces
\(\alpha!D_\alpha=\prod_iD_{\mathbf e_i}^{\alpha_i}\), proving
uniqueness. Uniqueness glues the coordinate constructions, and a
horizontal map commutes with every displayed \(D_\alpha\).
The hypothesis means that all positive integers are invertible
on \(S\). Merely having a ring of characteristic zero would not
suffice: on \(\ZZ[x]\), the line connection \(\dd+\dd x\) would
force \(2D_2(1)=1\).

\begin{counterexample}[Higher transport invisible to a connection]
\label{ex:transport-higher}
Let \(A=\FF_p[x]\), \(E=A^2\), and let \(N\neq0\) be a constant
matrix with \(N^2=0\). On constant basis vectors the formula
\[
T(u)=1+u^pN
\]
defines a stratification. Indeed,
\(T(u)T(v)=T(u+v)\), and \(T(-u)\) is its inverse.
Its degree-one operator on constant vectors is zero, so it
induces the standard connection on \(E\).
The identity map from this object to the trivial stratified object
is horizontal but fails the transport identity. This proves failure of fullness of the forgetful functor in characteristic
\(p\). The two stratified objects are nevertheless isomorphic. Indeed,
put \(g(x)=1+x^pN\), with inverse \(1-x^pN\). Then
\[
 g(x)T(y-x)
  =(1+x^pN)(1+(y^p-x^p)N)=1+y^pN=g(y).
\]
Thus \(g\) intertwines the displayed transport with the trivial one.
The identity map still does not intertwine them.
\end{counterexample}

\begin{counterexample}[An integrable connection without transport]
\label{ex:transport-obstructed}
On the line module over \(\FF_p[x]\), the connection
\(\dd+\dd x\) is integrable. Its operator in the \(x\)-direction
is \(L=\partial_x+1\), and \(L^p=1\).
For a stratification,
\eqref{eq:transport-iteration} would instead give
\(D_1^p=p!D_p=0\). Hence this connection admits no ordinary
stratification.
\end{counterexample}

\section{Order shifts, contraction and inverse systems}
\label{subsec:transport-systems}

We continue to distinguish the ordinary left scalar action from
the final coefficient action. This distinction is already explicit
in the manuscript's infinitesimal construction.

\input{his/transport-surviving-scalars.tex}

\begin{proposition}[Prolongation with a bounded order shift]
\label{prop:transport-prolongation}
Let \(R\to A\) be arbitrary and let \(D:M\to N\) be an
\(R\)-linear differential operator of order at most \(r\).
Acting in the final coefficient factor gives compatible left
\(A\)-linear maps
\[
P^{n+r}(M)\longrightarrow P^n(N)\qquad(n\geq0).
\]
The same assertion holds with any fixed finite number of
additional ordinary vertices, for their total diagonal-ideal
filtration. Each unchanged vertex action is preserved.
The maps give a continuous map of completed inverse limits and a
morphism of inverse systems after the fixed shift \(r\).
Increasing the order bound gives the same shifted morphism, and
composition adds the bounds.
\end{proposition}

\begin{proof}
Before quotienting, act by the identity on the ordinary tensor
factors and by \(D\) on the final module.
Commute this map past a product of \(n+r+1\) diagonal differences.
Each term of the repeated commutator expansion either retains
at least \(n+1\) such factors or contains an iterated commutator
of length \(r+1\), which is zero. Thus the image lies in the
\((n+1)\)-st target diagonal-ideal power.
Differences between unchanged vertices commute outright;
differences involving the coefficient vertex produce precisely
the commutators \([D,a]\).
This proves the assertion at every truncation, compatibly with
the transition maps. The same construction proves independence
of an increased bound and the composition formula.
\end{proof}

For \(A=R[x]\), differentiation in the final coordinate induces
\[
A[u]/(u^{n+2})\longrightarrow A[u]/(u^{n+1}),
\qquad \partial_y=\partial_u.
\]
It is linear for the unchanged \(x\)-action, but
\([\partial_y,y]=1\). Thus it is not linear for the final action
and does not preserve a fixed truncation. These precise order
shifts are the formalization used in
\citep[Definition 5.9 and Lemmas 5.11--5.13,
pp.~18--20]{TomeALiu2025AR}.

For \(q\geq0\), let
\[
J_q=\ker(A^{\otimes_R(q+1)}\longrightarrow A),\qquad
P^q_n=A^{\otimes_R(q+1)}/J_q^{n+1}.
\]
Use an extra, final vertex for the coefficient module and put
\[
Q^q_n(M)=P^{q+1}_n\otimes_{A,\mathrm{last}}M .
\]
On unreduced tensors this has \(q+1\) ordinary factors followed
by \(M\). Its cofaces \(\delta^i\), \(0\leq i\leq q+1\),
insert \(1\) among those ordinary factors, leaving the coefficient
vertex last. Write \(d_q=\sum_i(-1)^i\delta^i\), and augment by
\(\eta(m)=1\otimes m\).

\begin{proposition}[The extra-vertex contraction]
\label{prop:transport-contraction}
At every order \(n\), the augmented complex
\[
0\longrightarrow M\xrightarrow{\eta}Q^0_n(M)
\xrightarrow{d_0}Q^1_n(M)\xrightarrow{d_1}\cdots
\]
is contractible by maps compatible with truncation.
Explicitly, on representatives put
\[
h_q(a_0\otimes\cdots\otimes a_q\otimes m)
=a_0\otimes\cdots\otimes a_{q-1}\otimes a_qm,
\qquad s_q=(-1)^qh_q,
\]
where \(h_0(a\otimes m)=am\). Then
\[
d_{q-1}s_q+s_{q+1}d_q=\mathrm{id},\qquad h_0\eta=\mathrm{id}.
\]
These are identities for the final \(A\)-action.
They remain true as inverse systems and on actual inverse limits.
In particular the equalizer of the two cofaces from \(Q^0_n(M)\)
is exactly the image of \(M\).
\end{proposition}

\proofidea
Multiplying the last ordinary vertex into the coefficient
identifies two adjacent vertices and preserves every diagonal
power. All cofaces commute with this operation except the last;
the last supplies the identity term in the contraction.

\begin{proof}
Identifying the last two vertices sends their differences to zero
and every other diagonal difference to a diagonal difference.
It therefore preserves \(J^{n+1}\) and defines \(h_q\) at every
order, for any module.
Directly on unreduced tensors,
\[
h_{q+1}\delta^i=\delta^i h_q\quad(0\leq i\leq q),
\qquad h_{q+1}\delta^{q+1}=\mathrm{id}.
\]
The first set of terms cancels after inserting the signs of \(d\)
and \(s\); the last gives the identity.
At degree zero, the remaining term is \(\eta h_0\);
the augmentation identity follows by multiplying \(1\).
These maps are compatible at every level, so the very same
identities hold in the inverse system and its limit. Exactness
follows from the displayed contraction, with no assertion that
inverse limits are exact in general.
For a stationary element \(z\in Q^0_n(M)\), \(d_0z=0\);
the degree-zero identity gives \(z=\eta h_0(z)\), which proves
the equalizer assertion.
\end{proof}

\input{his/transport-extra-vertex.tex}

The cofaces do not preserve one common ordinary left \(A\)-action:
inserting a first vertex changes which vertex carries that action.
The final action does make the displayed augmented complex linear.
A differential operator in the final factor instead gives,
by Proposition~\ref{prop:transport-prolongation}, a shifted chain
map in \(R\)-modules; it need not commute with the particular
homotopy \(h_q\).

\subsection{The bounded-shift quotient}

Let \(\mathcal C\) be an abelian category and
\(\operatorname{Seq}(\mathcal C)\) its category of inverse sequences,
indexed by nonnegative integers. Write \(X[r]_n=X_{n+r}\).
Define the bounded-shift category by
\begin{equation}
\Hom_{\operatorname{AR}(\mathcal C)}(X,Y)
=\mathop{\mathrm{colim}}_{r\geq0}
  \Hom_{\operatorname{Seq}(\mathcal C)}(X[r],Y).
\label{eq:ar-morphisms}
\end{equation}
A sequence is \emph{AR-zero} if one integer \(r\) makes every
transition \(X_{n+r}\to X_n\) zero.

\begin{proposition}[The exact quotient interpretation]
\label{prop:ar-quotient}
The AR-zero sequences form a Serre subcategory of
\(\operatorname{Seq}(\mathcal C)\).
The category in \eqref{eq:ar-morphisms} is its Serre quotient.
In particular it is abelian, and the natural functor from sequences
is exact.
\end{proposition}

This is the convention and quotient statement of
\citep[Definition 5.1 and Remark 5.3, p.~16]{TomeALiu2025AR}.
The uniform bound is essential.

\proofidea
The natural shift maps have AR-zero kernels and cokernels.
After making those maps invertible, every arrow is an ordinary
sequence map with a shifted source. Kernels and cokernels can
then be checked at ordinary sequence level.

\begin{proof}
Subobjects and quotients inherit an AR-zero bound. In an extension
of objects with bounds \(r,s\), a transition of length \(s\)
lands in the subobject, and the following transition of length
\(r\) kills it. Thus the zero class is Serre.
Let \(\sigma_X^r:X[r]\to X\) be the transition map.
Its kernel and cokernel have zero transitions at distance \(r\).
In \eqref{eq:ar-morphisms} its inverse is represented by the
identity of \(X[r]\), viewed as a map with shifted source \(X\).
Every functor inverting all \(\sigma_X^r\) therefore factors
uniquely through this category.

For an ordinary sequence map \(f:X\to Y\), its levelwise kernel
is still a kernel in the bounded-shift category: a composite
which is zero there becomes zero after one further uniform shift,
and then factors through that ordinary kernel.
For the cokernel, represent a map out of \(Y\) by
\(g:Y[s]\to Z\). If its composite with \(f\) vanishes after a
further shift \(t\), naturality of transitions rewrites this as
\[
(g\sigma_{Y[s]}^t)f[s+t]=0.
\]
It factors through \((\coker f)[s+t]\), uniquely after passing
to the colimit. Hence the ordinary cokernel also has the required
property. The ordinary coimage-to-image isomorphism persists.
Every bounded-shift arrow is an ordinary arrow after inverting a
source shift, so this proves abelianness and exactness of the
natural functor.
Its zero objects are exactly those for which some \(\sigma_X^r\)
vanishes. Finally every exact functor killing this Serre class
inverts shifts, factors uniquely as above, and stays exact by
the kernel and cokernel descriptions. This is the defining
property of the Serre quotient.
\end{proof}

\begin{proposition}[Faithful bounded-shift formalization]
\label{prop:transport-formalization}
For a fixed ring map \(R\to A\), prolongation is a faithful functor
from \(A\)-modules with finite-order \(R\)-linear differential
operators to \(\operatorname{AR}(A\text{-}\mathrm{Mod})\), sending
\(M\) to \(\{P^n(M)\}_n\).
With the additional ordinary vertices it gives shifted chain maps
of the augmented extra-vertex complexes in
\(\operatorname{AR}(R\text{-}\mathrm{Mod})\), with augmentation map
\(D\). The coefficient category of that chain-map assertion is
\(R\)-modules, without an assertion of linearity for one common
\(A\)-action or of commutation with the chosen contraction.
\end{proposition}

\begin{proof}
Proposition~\ref{prop:transport-prolongation} gives functoriality
and independence of an increased order bound.
The level-zero map, evaluated at \(1\otimes m\), is \(D(m)\)
after every further shift; hence a zero shifted map implies
\(D=0\). Inserting an ordinary unit commutes with applying \(D\)
in the final factor, so all cofaces commute with the prolonged
maps before quotienting and therefore after the stated shifts.
\end{proof}

In the geometric formulation, these
principal-part systems have their canonical stratification and
the prolonged maps are horizontal
\citep[Lemmas 5.11--5.13, pp.~19--20]{TomeALiu2025AR}.
The target is the category of stratified objects in
\(\operatorname{AR}(\OO_Y)\); it need not be the same as
\(\operatorname{AR}\) of the category of individually stratified
modules \citep[Remark 5.10, p.~19]{TomeALiu2025AR}.

There is a different classical setting in
\citep[Sections 2--3, Theorems 5.6 and 6.2,
pp.~2--7, 12--15]{TomeAFiorot2007Arxiv}.
There \(X\) is smooth, separated and of finite type over \(\mathbb C\),
the coefficient category is the usual
\(\operatorname{Pro}(\operatorname{Coh}(X))\), and its morphisms
use \(\lim_j\operatorname{colim}_i\Hom(X_i,Y_j)\).
Its comparison of bounded differential complexes uses the specified
\(Q^0\)-localization; its crystal comparison concerns stratified
ordinary pro-coherent modules. These statements do not identify
that category with \eqref{eq:ar-morphisms}, or transfer the same
theorems to arbitrary bases and coefficient modules.

\subsection{The cartesian comparison and its category}

For inverse systems in a category \(\mathcal C\), ordinary
pro-morphisms are given by
\[
\Hom_{\operatorname{Pro}(\mathcal C)}(X,Y)
 =\lim_n\mathop{\mathrm{colim}}_m\Hom_{\mathcal C}(X_m,Y_n).
\]
The source index may depend on the target index. This is the
category needed for the following precisely directed comparison.
It makes explicit the classical cartesian formalization of
\citep[Sections 6.2--6.3, pp.~345--348]{TomeAGrothCrystals1968}
and the assertion in cote~7, scans~6--9 \cite{GrothCote7}.

Write \(C_q=A^{\otimes_R(q+1)}\), retaining the diagonal ideal
\(J_q\) and systems \(P^q_n,Q^q_n(M)\) defined above.
A nondecreasing map \(\alpha:[i]\to[j]\) sends each tensor
factor to its indicated vertex, multiplies factors in the same
fiber, and inserts \(1\) in an empty fiber. Its extension
\(\alpha^+:[i+1]\to[j+1]\) sends the final coefficient
vertex to the final coefficient vertex. Appending a unit defines
\(P^q_n\to P^{q+1}_n\).

\begin{theorem}[Cartesian formalization in ordinary pro modules]
\label{thm:transport-cartesian}
For every ring map \(R\to A\), every \(A\)-module \(M\),
and every \(\alpha:[i]\to[j]\), the canonical maps
\begin{equation}
\beta_{\alpha,n}:
P^j_n\otimes_{P^i_n}Q^i_n(M)\longrightarrow Q^j_n(M)
\label{eq:transport-cartesian-map}
\end{equation}
give an isomorphism of ordinary pro \(R\)-modules compatible
with the pro-ring \(P^j\)-actions. For fixed target degree
\(j\), it is also an isomorphism of pro \(A\)-modules for
the vertex-zero action on both sides. These comparisons are
natural in \(M\), and satisfy the identity and composition
conditions for a cartesian cosimplicial module.
No flatness, characteristic, finite-generation or smoothness
hypothesis is required.
\end{theorem}

\proofidea
The source and target impose two filtrations on the same tensor
module. Their ideals are respectively a sum of two powers and
the power of their sum. The two filtrations become cofinal with
the uniform index change \(n\mapsto2n\), which constructs
the inverse and makes its compatibility with all vertices explicit.

\begin{proof}
Before quotienting, tensor associativity gives
\[
C_j\otimes_{C_i}C_{i+1}
 =C_j\otimes_R A=C_{j+1}.
\]
Put \(C=C_{j+1}\), let \(H=J_jC\), let \(L\) be the
ideal generated by the image of \(J_{i+1}\) under
\(\alpha^+\), and put \(J=J_{j+1}\).
Tensor products of quotient algebras and right exactness give
\begin{align*}
B_n(M)&:=P^j_n\otimes_{P^i_n}Q^i_n(M)
   =\bigl(C/(H^{n+1}+L^{n+1})\bigr)
          \otimes_{A,\mathrm{last}}M,\\
T_n(M)&:=Q^j_n(M)
   =(C/J^{n+1})\otimes_{A,\mathrm{last}}M.
\end{align*}
Indeed both factors are already annihilated by
\(J_i^{n+1}\), so tensoring over \(P^i_n\) imposes no
further relation beyond tensoring over \(C_i\).
No tensor product of a kernel inclusion has been used.

The small-diagonal ideal is generated by differences between
the copies of each \(a\in A\) in its vertices: quotienting
by those differences identifies all factor maps, and multiplication
then gives the inverse identification with \(A\).
Thus \(H\) supplies all differences among the ordinary vertices.
The ideal \(L\) supplies the difference between the final
vertex and \(\alpha(0)\). Since \([i]\) is nonempty,
\[
J=H+L,\qquad
J^{2n+1}\subset H^{n+1}+L^{n+1}\subset J^{n+1}.
\]
For the first containment, a term in \((H+L)^{2n+1}\)
has at least \(n+1\) factors in one of the two ideals.

These are actual ideal containments. After tensoring with \(M\)
they give compatible maps
\[
T_{2n}(M)\longrightarrow B_n(M)
 \xrightarrow{\beta_{\alpha,n}}T_n(M).
\]
The composite is the transition of \(T\). The other composite
\(B_{2n}\to T_{2n}\to B_n\) is the transition of \(B\).
All maps descend from the identity on
\(C\otimes_{A,\mathrm{last}}M\); hence the first maps
represent the inverse to \(\beta_\alpha\) in the ordinary
pro-category.

These maps preserve the \(C_j\)-action, and therefore the
stated pro-ring and fixed-target vertex-zero actions. A general
\(\alpha\) may move vertex zero; the whole cosimplicial
family is a module over the varying rings \(P^\bullet\),
not an assertion that all its maps preserve one common left
\(A\)-action. Naturality in \(M\) is tensor functoriality.
For composable vertex maps, the two base-change comparisons
agree already on unquotiented tensors, and hence at every finite
level after tensor associativity. The identity map gives the
identity comparison. These are precisely the cartesian identities.
\end{proof}

\begin{corollary}[Arbitrary coefficient sheaves]
\label{cor:transport-cartesian-sheaves}
Let \(X\to S\) be any morphism of schemes, and let \(M\)
be any sheaf of \(\OO_X\)-modules. Define \(P^q_n\) by
the finite small-diagonal neighborhoods, viewed as ring sheaves
on \(X\), and tensor with \(M\) using the final action.
Then \eqref{eq:transport-cartesian-map} is an isomorphism in
the ordinary pro-category of sheaves of abelian groups on \(X\),
with the stated ring actions and all simplicial compatibilities.
Neither quasi-coherence of \(M\), quasi-compactness of \(X\),
nor separatedness of \(X/S\) is required.
\end{corollary}

\proofidea
Construct the ring-sheaf maps first, using the same ideal
containment on every affine chart, and only then tensor with
the actual coefficient sheaf. The common index \(2n\)
provides a global pro inverse even without a finite affine cover.

\begin{proof}
The diagonal is an immersion for every scheme morphism
\citep[Lemma 26.21.2, Tag 01KJ]{TomeAStacksDiagonalImmersion}.
Explicitly, the products \(U^{q+1}_V\), where \(U\subset X\)
and \(V\subset S\) are affine and \(U\to V\), cover an
open neighborhood of the small diagonal on which it is closed.
Its finite thickenings have underlying space \(X\); shrinking
that neighborhood does not change their ring sheaves on \(X\).

On these charts the preceding tensor and quotient identities
give canonical ring-sheaf maps
\[
P^{j+1}_{2n}\longrightarrow
 P^j_n\otimes_{P^i_n}P^{i+1}_n
 \longrightarrow P^{j+1}_n.
\]
The maps are induced by the same ambient tensor maps and ideal
containments, so they agree on overlaps. Restriction is compatible
with the vertex actions: different copies of an element differ
by a nilpotent in every finite thickening, and inverting one
therefore inverts the others. Equivalently, the tensor stalks
have nilpotent ideal and quotient \(\OO_{X,x}\), so they
are already local; no additional localization changes them.

Tensor these ring-sheaf maps over the final action with the
given sheaf \(M\). This does not identify \(M\) with a
module of affine global sections and uses no quasi-coherence.
The two composites are the transition maps, checked on the
charts. The same index \(2n\) works on all charts at once,
so this is a global ordinary-pro inverse. Ring actions and
simplicial compatibilities are equalities of these canonical
sheaf maps and therefore glue as well.
\end{proof}

\begin{counterexample}[The canonical comparison has no bounded-shift inverse]
\label{ex:transport-cartesian-ar}
For a field \(k\), let \(A=k[x]\), \(M=A\), and take
\(\alpha:[0]\to[1]\) with \(\alpha(0)=0\).
In coordinates \(u=x_1-x_0,v=x_2-x_0\), the source and
target in \eqref{eq:transport-cartesian-map} are
\[
B_n=A[u,v]/(u^{n+1},v^{n+1}),\qquad
T_n=A[u,v]/(u,v)^{n+1}.
\]
The canonical quotient \(\beta:B\to T\) is an ordinary-pro
isomorphism, but is not an isomorphism in
\(\operatorname{AR}(A\text{-}\mathrm{Mod})\).
This assertion concerns the specified canonical map.
\end{counterexample}

\begin{proof}
The kernel \(K_n\) has the free \(A\)-basis
\(u^av^b\) with \(a,b\leq n\) and \(a+b\geq n+1\).
For any proposed shift \(r\geq0\), set \(n=r+1\).
The monomial \(u^nv^n\) belongs to \(K_{n+r}\) and
has nonzero image in \(K_n\). Thus \(K\) is not AR-zero,
and Proposition~\ref{prop:ar-quotient} shows that \(\beta\)
cannot be an AR isomorphism. In contrast, the transition
\(K_{2n}\to K_n\) is zero: a monomial of total degree
at least \(2n+1\) cannot survive with both exponents at
most \(n\). This is consistent with the ordinary-pro inverse.
\end{proof}

\begin{corollary}[Differential compatibility with cartesian comparison]
\label{cor:transport-cartesian-differentials}
An \(R\)-linear differential operator \(D:M\to N\) of
order at most \(r\) induces a morphism between the cartesian
cosimplicial ordinary-pro families of
Theorem~\ref{thm:transport-cartesian}. Its maps
\(Q^q_{n+r}(M)\to Q^q_n(N)\) use the fixed shift \(r\)
in every degree and commute with every canonical comparison
\(\beta_\alpha\). They preserve the augmentation and recover
\(D\) on stationary sections. The same statement holds for
sheaves when one global finite order bound \(r\) is given.
\end{corollary}

\proofidea
The differential operator acts only on the final coefficient
factor, and the vertex maps act on the other factors. Their
commutation before quotienting, together with the established
order bound, proves every comparison square at once.

\begin{proof}
The unquotiented map is \(1_{C_q}\otimes D\) on
\(C_q\otimes_R M\). It commutes with every tensor-factor
map \(f_\alpha\otimes1\), because those maps affect only
ordinary vertices. Proposition~\ref{prop:transport-prolongation}
gives its precise order shift and its linearity for
\(P^q_{n+r}\to P^q_n\). Hence the map on the base-change
sources is well defined by
\[
\Lambda_{\alpha,n}(p\otimes z)
 =\overline p\otimes D^i_n(z),
\]
from the source of \(\beta^M_{\alpha,n+r}\) to the source
of \(\beta^N_{\alpha,n}\). Linearity for the quotient
ring map is exactly its balancing condition. Commutation on
unquotiented tensors gives
\[
D^j_n\beta^M_{\alpha,n+r}
 =\beta^N_{\alpha,n}\Lambda_{\alpha,n}.
\]
Thus the canonical cartesian identifications intertwine the
differential maps. The same tensor equality proves compatibility
with all cofaces, codegeneracies and augmentations, so the
stationary-section identification of
Proposition~\ref{prop:transport-contraction} gives the original
\(D\). The identities are local and glue with the given global
order bound. No commutation with the chosen contraction is needed.
\end{proof}

\begin{remark}[The historical categories]
\label{rem:transport-cartesian-scope}
The ordinary-pro assertion at cote~7, scans~3--6 \cite{GrothCote7} and the finite-order
morphisms at cote~7, scans~7--9 \cite{GrothCote7} are now specified by the preceding
theorem and corollaries. Their classical published antecedent is
\citep[Sections 6.2--6.3, pp.~345--348]{TomeAGrothCrystals1968}.
The cartesian inverse uses a cofinal reindexing \(2n\), whereas
a differential operator uses a fixed shift \(r\).
Counterexample~\ref{ex:transport-cartesian-ar} prevents replacing
the former by the latter for the simultaneous total-diagonal
truncations used here. In Liu's stratification, the external
neighborhood order is fixed while the pro-index varies; its
shift may depend on that fixed order
\citep[Definition 5.4 and Lemma 5.11, pp.~17--19]{TomeALiu2025AR}.
That construction, the ordinary-pro cartesian theorem, and the
displayed obstruction therefore have distinct precise scopes.
\end{remark}

\subsection{A precise recovery statement}

\begin{proposition}[Recovery for finitely generated adic ideals]
\label{prop:adic-recovery}
Let \(A\) be any ring, \(I\subset A\) a finitely generated ideal,
and \(M\) any \(A\)-module. Put
\(\widehat M=\lim_n M/I^nM\). Then, for every \(n\geq1\),
\[
\widehat M/I^n\widehat M\simeq M/I^nM.
\]
The module \(\widehat M\) is \(I\)-adically complete.
No Noetherian hypothesis or finite generation of \(M\) is needed.
\end{proposition}

This is \citep[Lemma 10.96.3, Tag 05GG]{TomeAStacksAdicCompletion}.
One can see the finiteness requirement directly. Choose generators
\(a_1,\ldots,a_h\) of \(I^n\). For an element in the kernel of
\(\widehat M\to M/I^nM\), compatible representatives can be chosen
with successive differences \(w_j\in I^jM\), \(j\geq n\).
Write \(w_j=\sum_\ell a_\ell u_{\ell j}\), with
\(u_{\ell j}\in I^{j-n}M\).
Each sum \(\sum_{j\geq n}u_{\ell j}\) defines an element of
\(\widehat M\). Telescoping represents the kernel element in
\(I^n\widehat M\). Projection is surjective, so the quotient
isomorphism follows; taking limits proves completeness.

This statement applies to adic systems under its explicit
finiteness hypothesis. For a general inverse system, neither
recovery from the limit nor exactness of the limit follows.
\begin{counterexample}[A zero limit does not give an AR-zero object]
\label{ex:transport-zero-limit}
The inverse sequence \(\ZZ\) with every transition multiplication
by \(p\) has zero limit: every coordinate of a compatible family
is divisible by all powers of \(p\), hence zero.
It is not AR-zero, since every transition at a fixed distance
\(r\) is multiplication by the nonzero integer \(p^r\).
\end{counterexample}

\begin{counterexample}[Inverse limits need not preserve surjections]
\label{ex:transport-limit-exactness}
The exact systems
\[
0\longrightarrow p^n\ZZ\longrightarrow\ZZ
\longrightarrow\ZZ/p^n\ZZ\longrightarrow0
\]
have inclusion, identity and quotient transitions respectively.
Their inverse limits contain the nonsurjective map
\(\ZZ\to\ZZ_p\); the first limit is \(\bigcap_n p^n\ZZ=0\).
Thus the limit sequence fails right exactness.
\end{counterexample}
Consequently the contraction above is the reason its particular
limit complex is exact. The coefficient, descent and acyclicity
hypotheses needed for a cohomological realization belong to the
next chapter, and are not supplied by an unqualified limit argument.

%% file: chapters/03_infinitesimal_sites.tex
\chapter[Infinitesimal sites and de Rham comparisons]{Infinitesimal sites, crystals and de Rham comparisons}
\label{sec:infinitesimal-sites}

\noindent\textit{Methods:} Completed graph invariants; finite test models; nilpotent filtrations; Frobenius division; completed diagonal resolutions.

An ordinary infinitesimal crystal transports coefficients across
nilpotent thickenings. This chapter compares it with ordinary
stratification for coherent modules and for arbitrary flat modules
over a flat finitely presented morphism to a locally Noetherian base.
Completed graph invariants reconstruct the coefficient on a test;
nilpotent filtrations and actual finite-type test models extend the
construction to every nilpotent thickening. In characteristic \(p\),
Frobenius division supplies a second description and precise descent
results for universal homeomorphisms.

The coefficient category and the cohomology of its site are different
constructions. For cohomology we use actual completed diagonal
complexes. Their rows contract, while a spectral sequence expressed
through stratified cohomology requires explicit finite-order comparison
data. Over a smooth rational base the continuous formal Poincaré
homotopy proves the wedge comparison without a factorial.
A finite free first-order complex on the smooth rational line
shows that even flat completed terms and flat cohomology do not
supply the missing completed comparison.
The final comparisons distinguish ordinary, PD and derived coefficients.
Singular rings and a characteristic-three elliptic family show the
limits of the hypotheses.

The arguments have six steps.
\begin{enumerate}
\item Specify the small and big nilpotent-test sites and their ordinary
tensor pullbacks. Polynomial test models and local smooth lifts give
the initial coefficient comparisons.
\item Prolong an operator of order \(r\) from diagonal order \(n+r\)
to order \(n\). The compatible extra-vertex contraction and bounded
total diagonals give an actual completed resolution.
\item State the comparison and completeness data needed on vertical
cohomology. An infinite family of distinct poles disproves
flatness-only sufficiency for actual sheaves. Ordered universal
differentials and the rational Euler homotopy identify the specific
wedge quasi-isomorphism.
\item Complete the graph of a test map. A finite nilpotent filtration
proves exactness of its invariant functor; the finite and flat
arguments give effective reconstruction and all-test compatibility.
\item Use finite free Frobenius neighborhoods, pure module descent
and a finite list of Frobenius factorization relations to compare
ordinary crystals, divided systems and universal homeomorphisms.
\item Keep the classical PD and derived operator categories at their
precise scope. Compute the singular and elliptic examples directly,
then state the unresolved cohomology and historical questions.
\end{enumerate}

\section{Ordinary tests and their coefficients}
\label{subsec:ordinary-tests}

\begin{definition}[Ordinary infinitesimal site]
\label{def:ordinary-infinitesimal-site}
Let \(X\to S\) be a morphism of schemes.
A small ordinary infinitesimal test is a nilpotent closed immersion
\(U\hookrightarrow T\) of \(S\)-schemes, with \(U\) open in \(X\).
A big test allows an arbitrary \(X\)-scheme \(U\).
A morphism of tests is a compatible pair of maps on the closed
parts and on their thickenings. Coverings are induced by open
coverings of \(T\). The structure sheaf has value
\(\Gamma(T,\OO_T)\) on a test.
\end{definition}

Nilpotence is local on \(T\). We may therefore work on affine
opens where one exponent kills the test ideal.
A test carries no divided-power structure unless one is specified.

\begin{definition}[Ordinary crystal]
\label{def:ordinary-crystal}
A quasi-coherent ordinary crystal assigns a quasi-coherent
\(\OO_T\)-module \(E_T\) to each test, with ordinary tensor
pullback isomorphisms \(h^*E_T\simeq E_{T'}\).
They satisfy identity and composition and agree with restriction
to open sets.
Coherence on \(X\) means coherence of \(E_X\); flatness on \(X\)
means flatness of \(E_X\). A flat-valued crystal is flat on every
test. These last two conditions are not identified by definition.
\end{definition}

\begin{definition}[Ordinary stratification]
\label{def:ordinary-stratification}
For \(R\to A\), put
\[
 P_n^a=A^{\otimes_R(a+1)}/J_a^{\,n+1},\qquad
 J_a=\ker\bigl(A^{\otimes_R(a+1)}\longrightarrow A\bigr).
\]
Vertices are numbered \(0,\ldots,a\).
An ordinary stratification on \(M\) is a compatible family
\[
 \epsilon_{01}:P_n^1\otimes_{A,1}M
       \xrightarrow{\sim}P_n^1\otimes_{A,0}M
\]
which is the identity on the diagonal and satisfies
\(\epsilon_{01}\epsilon_{12}=\epsilon_{02}\) on \(P_n^2\).
A horizontal map commutes with every transport.
On a nonseparated scheme we use affine charts and their compatible
restrictions. Every crystal restricts to a stratification by
evaluating on these finite neighborhoods.
\end{definition}

\begin{proposition}[A closed immersion as a system of coefficients]
\label{prop:closed-immersion-crystals}
Let \(I\subset R\), \(X=\Spec(R/I)\), and \(S=\Spec R\).
On either ordinary site, quasi-coherent crystals are equivalent to
systems of \(R/I^n\)-modules \(M_n\), \(n\geq1\), with compatible
isomorphisms
\[
 M_{n+1}\otimes_{R/I^{n+1}}R/I^n\simeq M_n.
\]
If \(R\) is Noetherian and the \(M_n\) are finite, this category
is the category of finite modules over \(\widehat R_I\).
\end{proposition}

\begin{proof}
On a test \(U\hookrightarrow T\), the image of \(I\) lies in its
nilpotent ideal. Locally \(I^n\OO_T=0\) for some \(n\), so its
structural map factors through \(\Spec(R/I^n)\).
The value is therefore the ordinary pullback of \(M_n\).
Compatibility removes the choice of \(n\) and gives the transition
maps and open gluing. Conversely, evaluation on the canonical
tests gives precisely this system. This also identifies morphisms.

For finite modules over a Noetherian ring, compatible quotients
are recovered from their inverse limit by
\cite[Lemma 10.98.2, Tag 09B8]{TomeACh02StacksCompatibleModules};
the separated limit is finite by
\cite[Lemma 10.96.12, Tag 031D]{TomeACh02StacksCompleteFinite}.
Noetherian completion is Noetherian, so these assertions apply
over \(\widehat R_I\).
\end{proof}

For a perfect field \(k\) of characteristic \(p\), this proposition
over \(W(k)\) gives finite \(W(k)\)-modules. Both \(W(k)\) and
\(W(k)/p\) have value \(k\) on the identity test, but their values
on \(W_2(k)\) differ. Multiplication by \(p\) on the structure
crystal is nonzero there and zero on \(k\).
The base here is \(\Spec W(k)\).

\begin{proposition}[Unramified transport and constant coefficients]
\label{prop:unramified-ordinary-stratification}
If \(X/S\) is formally unramified, its finite diagonal
neighborhoods are the diagonal, and every \(\OO_X\)-module has a
unique ordinary stratification.
For every quasi-coherent \(\OO_S\)-module \(N\), independently of
this hypothesis, the modules \(\OO_T\otimes_{\OO_S}N\) form a crystal.
\end{proposition}

\begin{proof}
The projections of a finite diagonal neighborhood to \(X\)
agree on the diagonal. Formal unramifiedness makes their
extensions equal. On affine charts every tensor factor has
the same image, so multiplication to \(A\) and the diagonal
section are inverse. This also applies to higher neighborhoods.
The identity condition leaves only the identity transport.
For the second assertion, associativity of ordinary tensor
product supplies the crystal isomorphisms and their composition.
\end{proof}

Thus \(N=\ZZ/p\) over \(X=S=\Spec\ZZ\) gives a coherent
nonflat crystal. The crystal identity alone does not impose flatness.

\begin{proposition}[Enlarging tests and smooth lifting]
\label{prop:crystal-test-enlargement}

If \(X/S\) is locally of finite presentation, restriction from big
to small quasi-coherent ordinary crystals is an equivalence.
Values on tests finitely presented over \(S\) determine the crystal
locally. If \(S\) is locally Noetherian and these values are finite,
all values are locally finitely presented.
If \(X/S\) is formally smooth, restriction from ordinary crystals
to ordinary stratified quasi-coherent modules is an equivalence.
\end{proposition}

\proofidea
An arbitrary nilpotent test uses finitely many lifts of coordinates.
Products of choices compare their values and give the cocycle.
In the smooth case a local lift to \(X\) itself replaces the
enlargement. This is the ordinary-test mechanism of
\cite[\S4.2, pp.~332--334]{TomeAGrothCrystals1968}; we specify its
arbitrary-test use.

\begin{proof}
Work with \(A=R[x_1,\ldots,x_d]/J\).
For a test with ring \(B\), nilpotent ideal \(H\), and map
\(A\to B/H\), lift the images of the \(x_i\) to \(B\).
The map from the polynomial ring sends \(J\) into \(H\).
If \(H^N=0\), it factors through
\(R[x_1,\ldots,x_d]/J^N\), a finitely presented thickening of
\(\Spec A\). Pullback of its value therefore determines the value
on the original test.

More generally, let two finitely presented receiving tests have rings
\(B_1,B_2\), reductions \(B_i\twoheadrightarrow A\), and compatible
maps \(B_i\to B\). Put
\[
 D_0=B_1\otimes_RB_2,\qquad
 L=\ker(D_0\longrightarrow A).
\]
The map to \(A\) uses the two reductions and multiplication.
The ideal \(L\) is finitely generated, since \(D_0\) and \(A\)
are finitely presented over \(R\). If \(H^e=0\) for the ideal
of the original test, the induced map \(D_0\to B\) kills
\(L^e\). Thus \(D_0/L^e\) is a finitely presented receiving
test with maps to both chosen tests. The same construction with
three or more factors compares all finite collections of choices.

Parallel compatible ring maps \(f,g:B_2\to B_1\) can also be
equalized among receiving tests. Their differences generate an
ideal \(K\subset\ker(B_1\to A)\) which maps to zero in \(B\).
It suffices to take the differences on a finite set of
\(R\)-algebra generators of \(B_2\), so \(K\) is finitely
generated. The quotient \(B_1/K\) is again a finitely presented
nilpotent thickening of \(A\) receiving the original test.
It equalizes \(f\) and \(g\).

Pullback from a receiving test now gives a value independent of
the choice of receiver and of the comparison refinement.
The three-factor construction gives the cocycle, and applying
the same comparisons to a morphism of tests gives its Cartesian
transition. Identities, composition, morphisms of crystals and
open restrictions follow from the same uniqueness. These values
therefore glue, extend to big tests, and recover the original
crystal on the small tests. Over a Noetherian base the receiving
test rings are Noetherian; finite modules on them are finitely
presented, and ordinary pullback preserves finite presentation.

If \(X/S\) is formally smooth, locally lift \(T\to X\).
Pull back the stratified module along this lift.
Two lifts agree on \(U\); their pair factors through a finite
diagonal neighborhood, whose transport identifies their pullbacks.
The triple cocycle glues them independently of the lift.
This constructs the inverse functor on objects and morphisms.
\end{proof}

\begin{proposition}[Fixed-base nilpotent invariance of coefficients]
\label{prop:nilpotent-crystal-invariance}
A nilpotent closed immersion \(X_0\hookrightarrow X\) of
\(S\)-schemes induces an equivalence of quasi-coherent ordinary
crystal categories, for either site. It preserves finite locally
free crystals. The base \(S\) stays fixed.
\end{proposition}

\proofidea
Replace the closed part of a test by its nilpotent reduction.
On the small site a nilpotent pushout restores the required open
subset of \(X\).

\begin{proof}
For a big test \(U\hookrightarrow T\), put \(U_0=U\times_X X_0\).
Evaluation on \(U_0\hookrightarrow T\) extends a crystal on \(X_0\)
to \(X\); restriction uses \(U_0\to X_0\to X\).
The identity on \(T\) in the map \((U_0,T)\to(U,T)\) identifies
both composites by the crystal condition.

On the small site let \(U\subset X\) correspond to \(U_0\subset X_0\).
For \(U_0\hookrightarrow T\) form \(T'=T\amalg_{U_0}U\).
Locally its ring is the fiber product of the two surjections to
\(\OO_{U_0}\). Both \(T\) and \(U\) embed nilpotently in \(T'\).
These local constructions glue on their common underlying topology.
Evaluate on \(U\hookrightarrow T'\), then pull back to \(T\).
The universal maps of these pushouts and the crystal identities
identify both composites and their morphisms. Ordinary pullback
preserves finite local freeness.
\end{proof}

This is a coefficient equivalence. Cohomological invariance
requires a separate comparison theorem.

\begin{proposition}[A conservative family of ordinary-topos points]
\label{prop:ordinary-topos-points}
For each small test \((U,T)\) and \(t\in T\), the functor
\(F\mapsto(F_T)_t\) is the inverse image of a point of the
ordinary infinitesimal topos. These points are conservative.
\end{proposition}

This conservative family is also stated in Liu,
Remark~2.2, p.~5 \cite{TomeACh02Liu2025Comparisons}.

\begin{proof}
This is the filtered colimit of evaluations on open neighborhoods
of \(t\) in \(T\), so it preserves finite limits.
Sheafification restricted to these subtests is Zariski
sheafification. Stalks ignore it and commute with arbitrary
colimits. The resulting accessible, colimit-preserving functor
has a right adjoint and, being left exact, defines a point.
If a map is an isomorphism at all these stalks, its restriction
to each \(T\) is an isomorphism of Zariski sheaves, hence it is
an isomorphism on every site object.
\end{proof}

\begin{proposition}[Comparison of lifts]
\label{prop:ordinary-lift-transport}
Let \(f,g:T\to X\) agree on a nilpotent closed subscheme
\(U\subset T\), and let \(E\) be an ordinary crystal on \(X/S\).
There is a canonical, functorial isomorphism \(g^*E_X\simeq f^*E_X\).
It is the identity for \(f=g\) and transitive for three lifts.
\end{proposition}

\begin{proof}
The pair \((f,g)\) sends the diagonal ideal into the nilpotent
ideal of \(U\). Pull back transport from a sufficiently high
finite diagonal neighborhood. Compatibility removes the order
choice. The diagonal normalization and triple identity give
identity and transitivity.
\end{proof}

\section{An actual completed resolution}
\label{subsec:actual-completed-resolution}
\sourceplace{7}{12--13}

All limits here are limits of sheaves of modules on \(X\), viewed
as additive sheaves when taking cohomology. They are not limits
in quasi-coherent modules. For an \(\OO_X\)-module \(N\), define
\begin{equation}
 Q_n^a(N)=P_n^{a+1}\otimes_{\OO_X,a+1}N,\qquad
 \widehat Q^a(N)=\varprojlim_nQ_n^a(N).
 \label{eq:completed-formalization-terms}
\end{equation}
Vertices \(0,\ldots,a\) are ordinary vertices; \(a+1\) carries
the coefficient.

\begin{theorem}[Completed formalization]
\label{thm:completed-formalization}
Let \(M^\bullet\) be a bounded-below complex of \(\OO_X\)-modules
whose differentials are \(S\)-linear differential operators of
finite order. Completed prolongation makes
\(\widehat Q^a(M^q)\) a bicomplex, with total differential
\[
 d_{\mathrm{tot}}=\delta+(-1)^a\widehat D
 \quad\text{in bidegree }(a,q).
\]
Here \(\delta\) is the alternating sum of unit insertions in the
ordinary vertices. The augmentation is a natural
quasi-isomorphism of additive-sheaf complexes
\begin{equation}
 M^\bullet\xrightarrow{\sim}
       \operatorname{Tot}\widehat Q^\bullet(M^\bullet).
 \label{eq:completed-formalization-comparison}
\end{equation}
No smoothness, Noetherianity or flatness is required.
\end{theorem}

\proofidea
An operator's order controls its loss of diagonal order.
The finite-order rows have compatible contracting maps, so
their inverse limit is split exact. The contracting maps need
not commute with the vertical operator.

\begin{proof}
For an order-\(r\) operator \(D:N\to N'\),
Proposition~\ref{prop:transport-prolongation} gives
\(Q_{n+r}^a(N)\to Q_n^a(N')\).
Apply \(D\) in the final coefficient factor and leave the other
factors unchanged. Evaluating its \(n\)-th component at source
index \(n+r\) defines \(\widehat D\).
Increasing \(r\) does not change it, so local order bounds glue.
Two consecutive differentials are computed at the sum of their
order bounds and compose to zero. Unit insertions commute with
them, proving the bicomplex identities.

Augment a fixed horizontal row by \(Q_n^{-1}(N)=N\).
On elementary tensors put
\[
 h^a(a_0\otimes\cdots\otimes a_a\otimes m)
   =(-1)^a a_0\otimes\cdots\otimes a_{a-1}\otimes a_am .
\]
This merges the last ordinary vertex with the coefficient vertex.
It preserves the diagonal ideal, descends to every order, and
commutes with transitions. Unit-insertion identities give
\(\delta h+h\delta=1\) on the augmented row, including
\(h^0\eta=1\). These identities remain true in the inverse limit.
We have used an explicit split identity, not exactness of
arbitrary inverse limits.

The map \(\eta(m)=1\otimes m\) commutes with the vertical
differential and has horizontal coboundary zero.
Its augmented total cone has exact horizontal rows.
Because \(M^\bullet\) is bounded below, each total diagonal is
finite. The row filtration proves the cone acyclic.
\end{proof}

There need not be a vertical complex at a fixed order \(n\).
Even on the line, \(d(u^{n+1})=(n+1)u^n\,du\) need not lie
in the same ideal power. The order shift is part of the construction.

\begin{theorem}[The vertical-cohomology spectral sequence]
\label{thm:completed-cohomology-spectral-sequence}
Put \(W^{a,q}=\mathcal H^q(\widehat Q^a(M^\bullet))\).
There is a convergent spectral sequence
\begin{equation}
 E_2^{i,q}=\mathbb H^i(X,W^{\bullet,q})
       \ \Longrightarrow\ \mathbb H^{i+q}(X,M^\bullet).
 \label{eq:completed-cohomology-spectral-sequence}
\end{equation}
Suppose \(V^q=W^{0,q}\) has an ordinary stratification and
specified cosimplicial isomorphisms
\[
 \alpha^{a,q}:
 \varprojlim_n(P_n^a\otimes_{\OO_X,0}V^q)
       \xrightarrow{\sim}W^{a,q},\qquad \alpha^{0,q}=1.
\]
Then \(E_2^{i,q}=H^i_{\mathrm{str}}(X/S,V^q)\), where the latter
denotes hypercohomology of the displayed completed stratification
complex. If only \(V^{q_0}\) is nonzero, then
\[
 \mathbb H^m(X,M^\bullet)
       \simeq H^{m-q_0}_{\mathrm{str}}(X/S,V^{q_0}).
\]
\end{theorem}

\proofidea
Take cohomology of the actual completed vertical complexes.
An exact sheaf resolution supplies hypercohomology in the
remaining directions. The additional isomorphisms identify the
resulting cosimplicial sheaves with stratified coefficients.

\begin{proof}
Use the functorial Godement resolution \(G^\bullet\) of additive
sheaves. Its functors \(G^b\) and \(\Gamma(X,G^b(-))\) are exact:
the first is a product of stalk functors, and the successive
cokernel functors remain exact by their defining short exact
sequences. Applied to the bicomplex, vertical cohomology gives
\[
 E_1^{i,q}=
 \bigoplus_{a+b=i}\Gamma(X,G^b(W^{a,q})).
\]
The next differential combines the cosimplicial and Godement
differentials; its cohomology is the asserted second page.
Every total diagonal in \((a,b,q)\) is finite.
Theorem~\ref{thm:completed-formalization} identifies the abutment.
The \(\alpha^{a,q}\) give the specified second-page identification.
With one nonzero row the spectral sequence gives the shifted
isomorphism.
\end{proof}

\begin{proposition}[An explicit coefficient comparison criterion]
\label{prop:cohomology-stratification-criterion}
Write \(\widehat P^a=\varprojlim_nP_n^a\) and
\(\mathfrak a_n^a=\ker(\widehat P^a\to P_n^a)\).
Each vertex \(k\) defines a cohomology map \(V^q\to W^{a,q}\)
and hence a map
\[
 \rho_{a,k,n}^q:
 P_n^a\otimes_{\OO_X,k}V^q
       \longrightarrow W^{a,q}/\mathfrak a_n^aW^{a,q}.
\]
Suppose these maps are isomorphisms for all \(a,k,n,q\), and
\begin{equation}
 W^{a,q}\xrightarrow{\sim}
 \varprojlim_n W^{a,q}/\mathfrak a_n^aW^{a,q}.
 \label{eq:cohomology-completeness}
\end{equation}
They then canonically supply the stratifications and
\(\alpha^{a,q}\) in
Theorem~\ref{thm:completed-cohomology-spectral-sequence}.
\end{proposition}

\begin{proof}
The finite projections \(\widehat P^a\to P_n^a\) are surjective
as sheaves: a section locally lifts to the ambient tensor algebra
and thus to every order. Their quotients have the indicated
\(P_n^a\)-actions.
For \(a=1\), compare \(\rho_{1,1,n}^q\) and \(\rho_{1,0,n}^q\).
Their ratio is transport from vertex one to zero.
The degeneracy gives identity on the diagonal.
On a triple neighborhood all three vertex pullbacks identify
with the same quotient of \(W^{2,q}\). Ordinary tensor
associativity identifies the edge comparisons; their composition
is the cocycle. The maps are compatible in \(n\).
Taking the inverse limit of \(\rho_{a,0,n}^q\), and then using
\eqref{eq:cohomology-completeness}, gives \(\alpha^{a,q}\).
Construction by vertex maps proves compatibility with every
coface and codegeneracy.
\end{proof}

The ideal \(\mathfrak a_n^a\) is the actual kernel of the finite
projection. We have not replaced it by an ideal power without
proving equality. The target of \(\rho_{a,k,n}^q\) is a quotient
of cohomology, not cohomology after an underived tensor product.
Flatness alone does not supply these data for actual sheaf limits:
Propositions~\ref{prop:ci-actual-sheaf-counterexample}
and~\ref{prop:ci-actual-sheaf-kernel} give the obstruction.
Question~\ref{question:cohomology-base-change} retains the
remaining classification problem.

\input{his/infinitesimal-cohomology-criterion.tex}

\subsection{The actual-sheaf flatness boundary}
\label{subsec:ci-actual-sheaf-boundary}

On cote~7, scans~11--12, the comparison is first assumed;
a proposed sufficient condition then asks for flat completed
terms and flat cohomology. The next two propositions disprove
that sufficiency for actual inverse limits of sheaves. They do
not alter the conditional comparison above.
Grothendieck's published formalization uses Artin--Riesz
pro-modules \citep[\S\S6.2--6.3, pp.~345--348]{TomeAGrothCrystals1968};
that realization must be distinguished from the one here.
Liu discusses failures of exactness and pullback for inverse
limits, and gives a different example involving a closed-point
direct image and an infinite square-zero thickening
\citep[Introduction, p.~3; Example~7.6, p.~29]{TomeACh02Liu2025Comparisons}.
The example below instead uses a finite free first-order complex
on the smooth affine line.

\begin{proposition}[Actual sheaf completion need not commute with vertical cohomology]
\label{prop:ci-actual-sheaf-counterexample}
Let $X=\operatorname{Spec}\mathbb Q[t]$, and put
\[
 M^\bullet=
 [\mathcal O_X\xrightarrow{D}\mathcal O_X],
 \qquad D=t\frac{d}{dt}+1,
\]
in degrees $0,1$. Use actual inverse limits of Zariski sheaves in the
completed formalizations. Set
\[
 V=\mathcal H^1(\widehat Q^0(M^\bullet)),
 \qquad W=\mathcal H^1(\widehat Q^1(M^\bullet)).
\]
Then the canonical map induced by finite outer-diagonal reductions,
\[
 \beta:W\longrightarrow
 \varprojlim_{N\geq1}
 \bigl(P^1_{N-1}\otimes_{\mathcal O_X,0}V\bigr),
\]
is not injective. Moreover, its source is not separated for the outer
diagonal-adic filtration, whereas its target is separated as a sheaf.
Consequently the two are not isomorphic as modules over the completed
outer principal-parts algebra. In particular, flatness, even smoothness
with finite locally free terms and first-order differentials, does not
imply the canonical completed-diagonal cohomology identification.
\end{proposition}

\proofidea
There are four steps. First write the prolonged operator as
$\partial_u\circ m_{x+u}$. Next choose infinitely many rational
right-hand sides, each with primitives on two opens covering $X$.
A primitive near zero forces a prescribed pole in its constant
coefficient, so the whole family cannot have a primitive on one
neighborhood. Finally, finite initial sums are boundaries, placing
the nonzero class in every outer ideal power.

\begin{proof}
Write $x=t^{(0)}$. At horizontal degree zero put
$u=t^{(1)}-x$; at horizontal degree one put
$v=t^{(1)}-x$ and $u=t^{(2)}-x$, with the coefficient on the last
vertex. Let
\[
 \mathcal B=\mathcal O_X[[u]]
 =\varprojlim_n\mathcal O_X[u]/(u^{n+1}).
\]
For every principal affine open $D(h)$ this sheaf has sections
$\mathbb Q[x]_h[[u]]$. This follows by taking sections of the finite
diagonal neighborhoods and then the sheaf inverse limit; it does not
replace $\mathcal B$ by a quasi-coherent sheaf associated to a completed
global module. The prolonged differential is
\[
 \mathscr Df=(x+u)\partial_uf+f
 =\partial_u((x+u)f).
\]
The definitions therefore give
\[
 \widehat Q^0(M^\bullet)=[\mathcal B\xrightarrow{\mathscr D}\mathcal B],
 \qquad
 \widehat Q^1(M^\bullet)=
 [\mathcal B[[v]]\xrightarrow{\mathscr D}\mathcal B[[v]]],
\]
where $\mathscr D$ acts coefficientwise in $v$. The total $(u,v)$-adic
and the separate $(u)$- and $(v)$-adic filtrations are cofinal, so this
is an identity of the actual completed sheaves.

Reduction modulo $v^N$ is a chain map to the finite direct sum of
$N$ copies of the first complex. Its degree-one cohomology is
$\bigoplus_{j<N}Vv^j=P^1_{N-1}\otimes_{\mathcal O_X,0}V$.
These reductions define
\[
 \beta:W\longrightarrow V[[v]]
 =\prod_{j\geq0}Vv^j.
\]
Thus the direction and meaning of the comparison are fixed without
interchanging cohomology with an inverse limit.

Choose pairwise distinct nonzero rationals $a_j$, $j\geq0$. For
$a\ne0$, set
\[
 g_a(u)=\frac{a}{(u+a)^2}\in\mathbb Q[[u]],
 \qquad G_a(u)=\frac{u}{u+a},
 \qquad \partial_uG_a=g_a.
\]
All rational expressions in $u$ are expanded at $u=0$. The section
$g_a\in\mathcal B(X)$ is a sheaf boundary. Indeed, on $D(x-a)$ use
\[
 f_a=\frac{a}{(a-x)(u+a)},
\]
and on $D(x)$ use
\[
 f_x=\frac{u}{(u+a)(x+u)}.
\]
These are valid sections on the indicated opens, and
\[
 (x+u)f_a=G_a(u)+\frac{x}{a-x},
 \qquad (x+u)f_x=G_a(u).
\]
Consequently $\mathscr Df_a=g_a=\mathscr Df_x$. The two opens cover
$X$, so $[g_a]=0$ in the sheaf cokernel $V(X)$.

We next check the obstruction to a simultaneous primitive. If $U$ is
an open neighborhood of zero and $f\in\mathcal B(U)$ satisfies
$\mathscr Df=g_a$, integration in $u$ gives
\[
 (x+u)f=G_a(u)+c(x),\qquad c(x)=xf(x,0).
\]
On a principal neighborhood $D(h)\subseteq U$, with $h(0)\ne0$,
expand the coefficient functions at zero and substitute $u=-x$.
This is a well-defined homomorphism
$\mathbb Q[x]_h[[u]]\to\mathbb Q[[x]]$, since its $n$th summand
is divisible by $x^n$. It gives
\[
 0=\frac{x}{x-a}+xf(x,0),
 \qquad f(x,0)=\frac1{a-x}.
\]
The coefficient ring embeds into $\mathbb Q[[x]]$, so this is an
equality of rational functions. In particular, $f$ cannot exist on an
open containing both zero and the point $a$.

Now take
\[
 g(u,v)=\sum_{j\geq0}v^jg_{a_j}(u)
 \in\mathcal B[[v]](X),\qquad w=[g]\in W(X).
\]
Each coefficient has zero class in $V(X)$, so $\beta(w)=0$.
If the germ of $w$ at zero vanished, there would be a common
neighborhood $U$ and a primitive
$f=\sum_{j\geq0}v^jf_j\in\mathcal B[[v]](U)$.
Comparing coefficients would force
\[
 \mathscr Df_j=g_{a_j},\qquad f_j(x,0)=\frac1{a_j-x}
 \quad\text{for all }j.
\]
Thus $U$ would have to exclude all the $a_j$. Every neighborhood of
zero contains a principal neighborhood $D(h)$ with $h(0)\ne0$, and
a nonzero polynomial has only finitely many roots. This is impossible.
Hence $w$ is nonzero at zero and $\beta$ is not injective.

Finally, every finite initial sum $\sum_{j<N}v^jg_{a_j}$ is a
sheaf boundary: finitely many local primitives admit a common
refinement of their covers. Therefore
\[
 w=v^N\left[\sum_{j\geq0}v^jg_{a_{j+N}}\right]
 \quad\text{for every }N.
\]
The intersection of the image subsheaves $v^NW$ is nonzero. On the
other hand $V[[v]]$ is separated as a sheaf, since on every open
membership in $v^N V[[v]]$ means that the first $N$ coefficients
vanish. An isomorphism respecting the completed principal-parts action
would preserve these image subsheaves and their intersection, and is
therefore impossible.
\end{proof}

\begin{remark}[Scope of the failure]
\label{rem:ci-actual-sheaf-counterexample-scope}
The operator in the proposition has order one because
$D(hf)-hD(f)=t h'f$. The two original coefficient modules are finite free of rank one.
Every finite outer-diagonal comparison works, and the smooth affine
module calculation before sheafification also works, because products
of modules are exact. The failure concerns actual sheaf cohomology
followed by actual completed pullback. Finite locally free diagonal
pullbacks still induce an ordinary stratification on $V$ if arbitrary
module sheaves are allowed; they do not justify the infinite completed
comparison. The proposition excludes the canonical reduction map and
any isomorphism preserving the completed outer principal-parts action.
It makes no claim about arbitrary unstructured additive-sheaf
isomorphisms.
\end{remark}

\begin{proposition}[The kernel and the flatness boundary]
\label{prop:ci-actual-sheaf-kernel}
In Proposition~\ref{prop:ci-actual-sheaf-counterexample}, put
\[
 A=\QQ[x],\quad R=A_{(x)},\quad \widehat R=\QQ[[x]],
 \qquad T=\bigcup_{h(0)\ne0}A_h[[v]]
       \subset R[[v]].
\]
Both $V$ and $W$ are supported at the origin. Their stalks there are
\[
 V_0\simeq\widehat R/R,\qquad
 W_0\simeq\widehat R[[v]]/T,
\]
and the comparison has the exact sequence of $T$-modules
\begin{equation}
 0\longrightarrow R[[v]]/T\longrightarrow W_0
 \xrightarrow{\beta_0}(\widehat R/R)[[v]]
 \longrightarrow0.
 \label{eq:ci-actual-sheaf-kernel}
\end{equation}
Multiplication by $v$ is bijective on its nonzero kernel.
Both terms and both cohomology sheaves of
$K=\widehat Q^0(M^\bullet)$ are flat over $\OO_X$.
Thus flatness of the completed terms and of their cohomology
does not repair the comparison.
\end{proposition}

\proofidea
Compute the affine cokernel before taking its stalk.
Integration followed by the convergent substitution $u=-x$
identifies that cokernel with a quotient of $\QQ[[x]]$.
The stalk then takes a union of rings with one common set of poles;
it does not replace that union by all series over the local ring.

\begin{proof}
Fix $h$ with $h(0)\ne0$ and write $B_h=A_h[[u]]$.
Substitution gives a surjective homomorphism
\[
 q_h:B_h\longrightarrow\widehat R,\qquad
 q_h\left(\sum f_nu^n\right)=\sum f_n(-x)^n.
\]
It is onto because $F(-u)$ maps to $F(x)$ for every
$F\in\QQ[[x]]$. Its kernel is $(x+u)B_h$.
To prove the latter assertion, suppose $q_h(f)=0$.
Reduction modulo $x$ gives $f_0\in xA_h$, so set
$b_0=f_0/x$. If $b_0,\ldots,b_{n-1}$ have been chosen,
the next coefficient of $q_h(f)=0$ gives
$f_n-b_{n-1}\in xA_h$. Hence
\[
 b_n=(f_n-b_{n-1})/x\in A_h.
\]
The resulting series satisfies $f=(x+u)\sum b_nu^n$.
The reverse inclusion follows directly from substitution.

The map $\partial_u:B_h\to B_h$ is surjective, with kernel
$A_h$. For $g\in B_h$, let $G\in uB_h$ be its unique
primitive with constant term zero. Since
$\mathscr D=\partial_u\circ m_{x+u}$, the class of $g$
vanishes exactly when $G+c\in(x+u)B_h$ for some $c\in A_h$.
This gives compatible identifications
\[
 H^1([B_h\xrightarrow{\mathscr D}B_h])
 \simeq B_h/\bigl((x+u)B_h+A_h\bigr)
 \simeq\widehat R/A_h.
\]
Products of modules are exact, so on this fixed open the
corresponding two-variable cokernel is
$\widehat R[[v]]/A_h[[v]]$.
Stalks commute with sheaf cokernels and filtered colimits are
exact. Taking the colimit over these principal neighborhoods
therefore gives the two displayed stalks: the unions in the
denominators are $R$ and $T$, respectively.

On $D(x)$, integration in $u$ followed by division by the
formal unit $x+u$ proves surjectivity of $\mathscr D$, with
or without $v$. Thus $V$ and $W$ vanish off the origin.
Any sheaf supported at one closed point is isomorphic to the
skyscraper sheaf of its stalk: the natural map is an isomorphism
on every stalk. In this particular situation the stalk of
$V[[v]]$ is consequently $(\widehat R/R)[[v]]$.
This is not a general interchange of stalks with products.
The finite coefficient projections give exactly the quotient
map in~\eqref{eq:ci-actual-sheaf-kernel}, proving exactness.

The series $\sum_{j\ge0}x/(x-a_j)v^j$ belongs to $R[[v]]$
and not to $T$, because its distinct poles cannot all be
zeros of one nonzero polynomial. Multiplication by $v$ on
$R[[v]]/T$ is injective: $vF\in A_h[[v]]$ implies
$F\in A_h[[v]]$. It is surjective because the constant
coefficient of $F\in R[[v]]$ belongs to some $A_h$; subtract
that constant and divide by $v$.

It remains to check flatness. A stalk of $\OO_X[[u]]$
embeds, coefficientwise, in $\QQ(x)[[u]]$, so it is
torsion-free over the corresponding local ring of $X$.
That ring is either a field or a discrete valuation ring.
Torsion-free modules over a valuation ring are flat
\citep[Lemma~15.22.10, Tag~0539]{TomeACh02StacksTorsionFreeFlat}.
This proves flatness of the two terms.

On $D(x)$ the degree-zero kernel is free of rank one,
generated by $(x+u)^{-1}$. Its stalk at zero is zero:
if $(x+u)f=c(x)$, substitution gives $c=0$, and then
$f=0$ in the domain $B_h$. Thus $\mathcal H^0(K)$ is
flat at every stalk. The only possible nonzero stalk of
$\mathcal H^1(K)$ is $\widehat R/R$. This module is
torsion-free over $R$: if $0\ne q\in R$ and
$qF\in R$ for $F\in\widehat R$, then
\[
 F\in\QQ(x)\cap\QQ[[x]]=R.
\]
The same valuation-ring criterion proves its flatness.
Neither cohomology sheaf is thereby asserted to be
quasi-coherent.
\end{proof}

\paragraph{A coefficient recurrence for the same local cokernel.}
There is a second direct calculation. For $S=A_h$ with $h(0)\ne0$,
write $g=\sum g_nu^n$ and set
\[
 \Phi_S(g)=\sum_{n\ge0}(-x)^n\frac{g_n}{n+1}\in\widehat R.
\]
The coefficient identity
$[u^n]\mathscr Df=(n+1)(f_n+xf_{n+1})$
telescopes to $\Phi_S(\mathscr Df)=f_0$.
Conversely, if $r=\Phi_S(g)$ belongs to $S$, define
\[
 f_n=\frac{(-1)^n}{x^n}
 \left(r-\sum_{k<n}(-x)^k\frac{g_k}{k+1}\right).
\]
The numerator lies in $S\cap x^n\widehat R=x^nS$:
a denominator nonvanishing at zero does not change its
$x$-adic order. Thus every $f_n$ lies in the same ring $S$,
and the coefficient identity gives $\mathscr Df=g$.
The map $\Phi_S$ is onto, since the series with coefficients
$g_n=(n+1)(-1)^nc_n$ maps to $\sum c_nx^n$.
This proves the same affine cokernel formula directly from
coefficients and also works coefficientwise in $v$.
If $G$ is the zero-constant-term primitive of $g$, then
$q_h(G)=-x\Phi_S(g)$. Multiplication by $x$ is an automorphism
of $\widehat R/S$: injectivity follows from
$S\cap x\widehat R=xS$, and surjectivity follows by subtracting
a constant before division by $x$. Therefore the two local
identifications differ by an invertible normalization and
induce the same completed comparison and exact kernel.
All quotients in~\eqref{eq:ci-actual-sheaf-kernel} use the
actual scalar ring $T=(\OO_X[[v]])_0$; no quotient-module
structure over all of $R[[v]]$ is asserted.

\begin{proposition}[Two positive realizations and a local lifting criterion]
\label{prop:ci-positive-realizations}
The following comparisons have distinct hypotheses.
\begin{enumerate}
\item Let $A$ be étale over $R[t_1,\ldots,t_d]$, and let
$M^\bullet$ be a bounded-below complex of $A$-modules with
finite-order $R$-linear differentials. If both completion
and cohomology are taken in modules on this affine chart,
the completed higher-diagonal comparison is an isomorphism.
The resulting modules carry ordinary stratifications.
No finiteness hypothesis on the coefficient modules is needed.
\item Let $X/S$ be smooth and let $M^\bullet$ have
quasi-coherent terms and $\OO_X$-linear differentials.
For actual sheaf completions there are natural isomorphisms
\[
 \mathcal H^q(\widehat Q^a(M^\bullet))
 \simeq\widehat Q^a(\mathcal H^q(M^\bullet)).
\]
They identify the left side with the completed stratification
complex of $\widehat Q^0(\mathcal H^q(M^\bullet))$.
Here the stratified coefficient is an arbitrary module sheaf;
it need not be quasi-coherent.
\item For positive-order differentials in the smooth
actual-sheaf setting, a sufficient condition is that, on
each coordinate chart, the required products preserve both
short exact sequences
\[
 0\to\mathcal Z^{q-1}\to K^{q-1}\to\mathcal B^q\to0,
 \qquad
 0\to\mathcal B^q\to\mathcal Z^q\to\mathcal V^q\to0,
\]
where $K^\bullet=\widehat Q^0(M^\bullet)$ and
$\mathcal Z^q,\mathcal B^q,\mathcal V^q$ are its cycle,
boundary and cohomology sheaves. It suffices that both
epimorphisms be surjective on sections on a common affine
basis. A specified local chain contraction onto its graded
cohomology sheaf with zero differential also suffices.
\end{enumerate}
\end{proposition}

\proofidea
Coordinates separate the ordinary vertices from the coefficient
vertex. In modules the resulting products are exact. For order-zero
quasi-coherent complexes, affine sections supply all coefficient
lifts on one fixed open. The final criterion isolates exactly the
two lifting properties required in the positive-order sheaf case.

\begin{proof}
On an étale coordinate chart, formal étaleness identifies
the finite diagonal neighborhoods with truncated polynomial
algebras in the coordinate differences. Separate the variables
$v$ of the ordinary vertices from the variables $u$ of the
coefficient vertex. The ideals $(u,v)^n$ and $(u)^r+(v)^s$
give cofinal filtrations: the latter contains
$(u,v)^{r+s-1}$, whereas
$(u)^n+(v)^n\subseteq(u,v)^n$.
For a fixed outer order, the outer algebra is finite free,
so tensoring with it commutes with the inner inverse limit.
Taking both limits gives an identity of complexes
\[
 \widehat Q^a(M^\bullet)\simeq
 \prod_{\nu\in\mathbb N^{ad}}K^\bullet v^\nu.
\]
The differential acts on the coefficient vertex. Agreement
with the coefficientwise differential is checked at each
target order from a sufficiently high source order; this
uses the finite order of that differential.
In modules, products are exact. Taking cohomology proves
the first comparison.

The stratification uses only finite outer neighborhoods.
Changing the chosen ordinary center identifies two
completions of the same coefficient-vertex object.
The outer algebra is finite free over either center, so
these are invertible chain maps and induce isomorphisms
on cohomology. Identity on the diagonal and the triple
cocycle are the two reidentifications of that same object.
This also proves compatibility with all cofaces and
codegeneracies. It does not identify a module cokernel
with sections of a sheaf cokernel.

For the second assertion, center coordinates at the final
coefficient vertex. As an additive sheaf,
$\widehat Q^a(N)$ is a product of copies of $N$.
An $\OO_X$-linear differential acts coefficientwise.
Products preserve an exact sequence of quasi-coherent
sheaves on this chart: on every affine subopen its
sections form an exact sequence of modules, and products
preserve that exactness. An affine basis verifies exactness
of the resulting sheaf sequence. The cycles, boundaries
and cohomology of the original order-zero complex are
quasi-coherent. Applying this argument to their two short
exact sequences proves the asserted cohomology formula.
The finite-free, cofinal-filtration comparison above gives
\[
 C^a_{\mathrm{str}}(\widehat Q^0(N))
 \simeq\widehat Q^a(N).
\]
Its vertex construction is intrinsic, so the coordinate
calculations agree on overlaps and glue.

For the third assertion, products preserve kernels.
The first assumed exact sequence identifies the image
of the product differential with the product of the
boundary sheaves. The second identifies the quotient
of product cycles by those boundaries with the product
of $\mathcal V^q$. This proves the comparison.
Surjectivity on an affine basis implies the required
product surjectivity there. Finally, products preserve
the explicit identities of a chain contraction, which
prove the same assertion whenever that stronger datum
has been supplied.
\end{proof}

\section{The wedge comparison and its rational inverse}
\label{subsec:completed-wedge}

For a stratified module \(E\), let
\[
 C^a_{\mathrm{str}}(E)
       =\varprojlim_n(P_n^a\otimes_{\OO_X,0}E).
\]
Its first coface transports the coefficient from the new vertex
one to zero; its other cofaces insert units.
This defines its alternating differential \(\delta\).
The first-order part of transport, with
\(1\otimes a-a\otimes1\mapsto da\), gives
\[
 \nabla e=[\epsilon_{01}(e_1)-e_0].
\]

\begin{proposition}[The factorial-free wedge map]
\label{prop:factor-free-wedge}
For \(X/S\) arbitrary and \(E\) finite locally free and stratified,
the connection is integrable and
\begin{equation}
 \phi_a:
 (a_0\otimes\cdots\otimes a_a)\otimes e
 \longmapsto
 a_0e\otimes da_1\wedge\cdots\wedge da_a
 \label{eq:factor-free-wedge}
\end{equation}
defines a natural continuous cochain map
\[
 C^\bullet_{\mathrm{str}}(E)
       \longrightarrow(E\otimes\Omega^\bullet_{X/S},d_\nabla).
\]
The target in each degree has the discrete topology.
There is no factorial factor. No general injectivity or
surjectivity is asserted.
\end{proposition}

\proofidea
The formula uses one universal derivation in each nonzero vertex.
More diagonal-ideal factors than derivations force vanishing.
Only the transported first coface survives, and its linear term
is exactly the connection.

\begin{proof}
The formula is balanced for the vertex-zero \(A\)-action.
Apply one universal derivation in each of slots \(1,\ldots,a\),
restrict to the diagonal, and wedge.
On a product of \(a+1\) diagonal-ideal factors, the product rule
leaves at least one factor undifferentiated in each summand.
It vanishes on the diagonal. Thus \(\phi_a\) kills \(J_a^{a+1}\)
and factors through \(P_a^a\otimes E\); this defines its
continuous extension and proves gluing.

Every coface except the first inserts a unit into a differentiated
slot and has image zero. In the first coface only the linear
part of transport in the new \((0,1)\)-difference contributes:
only one derivative is taken in that slot. Its value is
\[
 \nabla(a_0e)\wedge da_1\wedge\cdots\wedge da_a
 =d_\nabla\phi_a((a_0\otimes\cdots\otimes a_a)\otimes e).
\]
The identity holds on the completion because both sides factor
through finite order. Therefore \(\phi\delta=d_\nabla\phi\).
As \(\phi_0=1\) and \(\delta^2=0\), it follows that
\(d_\nabla^2e=0\); the graded Leibniz rule proves integrability
on the full complex.
\end{proof}

\begin{proposition}[Continuous formal Poincaré homotopy]
\label{prop:formal-poincare-continuous}
Let \(A\) be a \(\QQ\)-algebra and \(E\) a finite projective
\(A\)-module. The continuous relative de Rham complex of
\(A[[u_1,\ldots,u_d]]\), with coefficients \(E\), has cohomology
\(E\) in degree zero and zero above it.
\end{proposition}

\begin{proof}
Give \(u^\alpha du_{i_1}\wedge\cdots\wedge du_{i_q}\) weight
\(w=|\alpha|+q\). For the Euler vector field
\(\mathcal E=\sum u_i\partial_{u_i}\), Cartan's identity gives
\(d\iota_{\mathcal E}+\iota_{\mathcal E}d=w\).
On positive weight use \(h=w^{-1}\iota_{\mathcal E}\), and put
\(h=0\) on constants. Then \(dh+hd=1-\pi\), where \(\pi\)
retains the constant coefficient in degree zero.
Contraction raises coefficient degree by one, so this is a
continuous operation on formal series. All positive integers
are invertible in \(A\). Finite projectivity identifies the
completed coefficient modules with the displayed formal series.
\end{proof}

This is the formal Poincaré mechanism of
\cite[\S6.5, pp.~349--350]{TomeAGrothCrystals1968}.
The following statement specifies both the completed realization
and the actual comparison map.

\begin{theorem}[The smooth rational comparison map]
\label{thm:completed-wedge-comparison}
Suppose \(S\) is locally Noetherian over \(\QQ\), \(X/S\) is smooth,
and \(E\) is finite locally free with its full ordinary
stratification. The map \(\phi\) of
Proposition~\ref{prop:factor-free-wedge} is a quasi-isomorphism.
The vertical complex
\(\widehat Q^a(E\otimes\Omega^\bullet_{X/S})\) has cohomology
\(C^a_{\mathrm{str}}(E)\) in degree zero and no other cohomology,
compatibly with every cosimplicial map.
\end{theorem}

\proofidea
Transport trivializes the coefficient in the final formal
variable. The Euler homotopy then computes the vertical
cohomology. A direct map from the total complex back to the
de Rham complex identifies the induced isomorphism with
the specified wedge map.

\begin{proof}
Set \(B^{a,q}=\widehat Q^a(E\otimes\Omega^q)\), with total
differential \(\delta+(-1)^a\widehat d_\nabla\).
Theorem~\ref{thm:completed-formalization} makes
\(\eta:\operatorname{DR}(E)\to\operatorname{Tot}B\)
a quasi-isomorphism. Define
\[
 \Phi_{a,q}(a_0\otimes\cdots\otimes a_a\otimes(e\otimes\omega))
 =a_0e\otimes da_1\wedge\cdots\wedge da_a\wedge\omega.
\]
The derivation count from the preceding proof shows that this
kills the \((a+1)\)-st power of the diagonal ideal of all
\(a+2\) vertices. It therefore defines a continuous map.

Write \(\alpha=da_1\wedge\cdots\wedge da_a\).
The horizontal differential contributes only
\(e\otimes da_0\wedge\alpha\wedge\omega\).
The signed vertical contribution is
\((-1)^a a_0\alpha\wedge d_\nabla(e\otimes\omega)\).
Moving the connection one-form past the \(a\) factors of
\(\alpha\) gives precisely
\(d_\nabla(a_0e\otimes\alpha\wedge\omega)\).
Thus \(\Phi\) is a cochain map, and \(\Phi\eta=1\).
It is a quasi-isomorphism.

Transport the coefficient of \(C^a_{\mathrm{str}}(E)\)
from vertex zero to the final vertex by
\(\epsilon_{0,a+1}^{-1}\). This defines
\(j_a:C^a_{\mathrm{str}}(E)\to B^{a,0}\).
The cocycle identity, applied to two final vertices, says this
section is horizontal in that variable. It also proves
compatibility with cofaces. Hence \(j\) is a cochain map.
The transport depends only on vertex zero and the final vertex.
None of the derivatives in ordinary slots \(1,\ldots,a\)
hits it, and its diagonal value is the identity. Consequently
\(\Phi j=\phi\).

Choose local étale coordinates of relative dimension \(d\).
The infinitesimal lifting property identifies the completed
\(a+2\)-vertex diagonal with
\[
 A[[u_{1,1},\ldots,u_{a,d},v_1,\ldots,v_d]] .
\]
Here the \(u\)'s record ordinary vertices and \(v\) the final
coefficient vertex. Transport to vertex zero makes the vertical
complex the continuous de Rham complex in \(v\), with coefficients
\(E\otimes_A A[[u_{1,1},\ldots,u_{a,d}]]\).
The Euler homotopy acts only in \(v\) and is continuous also
for total \((u,v)\)-adic order. It proves that its only cohomology
is the horizontal module, identified by \(j_a\).
These identifications are compatible with all cosimplicial maps
because \(j\) was intrinsic. They recover the original
stratification and verify the criterion of
Proposition~\ref{prop:cohomology-stratification-criterion}.
Thus \(j\) is a quasi-isomorphism, and \(\Phi j=\phi\) finishes
the proof.
\end{proof}

\begin{example}[Denominators and positive characteristic]
\label{ex:formal-poincare-denominators}
Over \(\FF_p[[u]]\), the nonconstant function \(u^p\) is
horizontal and \(u^{p-1}du\) is not exact.
Over \(\ZZ[[u]]\), this one-form defines a nonzero class killed
by \(p\). Indeed, its coefficient would require the coefficient
\(1/p\) in a primitive, whereas \(d(u^p)=p u^{p-1}du\).
Coefficientwise differentiation on the polynomial line gives
\[
 H^0_{\mathrm{dR}}(\FF_p[t]/\FF_p)=\FF_p[t^p],
 \qquad
 H^1_{\mathrm{dR}}(\FF_p[t]/\FF_p)
       =\FF_p[t^p]\,t^{p-1}dt .
\]
The proof is the coefficient identity \(d(t^m)=m t^{m-1}dt\);
it identifies both the kernel and each missing image coefficient.
\end{example}

\section{Four tests of the comparison conventions}
\label{subsec:infinitesimal-comparison-tests}

\begin{counterexample}[Ordinary completion and a scaled differential]
\label{counterexample:scaled-derived-de-rham}
Let \(A=\QQ[[t]]\), \(R=A[x]/(t)=\QQ[x]\), and
\(B=\QQ[x][[t]]\). The underlying Hodge-completed derived
de Rham complex of \(R/A\) is
\[
 \widehat{\mathrm{dR}}_{R/A}
       \simeq[B\xrightarrow{\partial_x}B\,dx].
\]
Its cohomology is \(A\) in degree zero and zero otherwise.
The complex with differential \(t\partial_x\) instead has
\[
 H^0=A,\qquad H^1=\QQ[x]\,dx.
\]
The two underlying \(A\)-complexes are not quasi-isomorphic.
\end{counterexample}

\begin{proof}
Bhatt's comparison theorem applies to a finite-type map of
Noetherian \(\QQ\)-algebras, without a flatness hypothesis
\cite[Theorem 4.10, p.~8; proof p.~11]{TomeACh02Bhatt2012CompletionsV1}.
For the presentation \(A[x]\to R\), its kernel is \((t)\).
The corresponding completed ambient de Rham complex is therefore
the displayed complex. The completion is \(B=\QQ[x][[t]]\);
it allows polynomial degrees in \(x\) to grow with the
coefficient of \(t\).

Write an element of \(B\) as \(\sum_{n\geq0}p_n(x)t^n\).
Integrate each polynomial \(p_n\), choosing zero constant term.
The resulting series still belongs to \(B\), so
\(\partial_x:B\to B\) is surjective. Its kernel is \(A\).
Multiplication by \(t\) is injective on \(B\); hence
\(\ker(t\partial_x)=A\) and \(\im(t\partial_x)=tB\).
Its cokernel is \(B/tB\,dx=\QQ[x]\,dx\), with nonzero witness
\(dx\).
\end{proof}

This addresses the identification in Antieau's
\emph{Filtrations and cohomology II}, version 1,
Theorem 10.3 and its proof on p.~25
\cite{TomeACh02Antieau2025GMV1}.
The preceding definition permits precisely \(A=k[[t]]\) and
\(R\) smooth over \(k=A/t\), so this example is within its scope.
A filtration condition
\(\nabla(t^nB)\subset t^{n-1}B\,dx\) does not imply divisibility
of \(\nabla\) by \(t\): ordinary \(\partial_x\) satisfies this
condition and sends \(x\) to \(dx\).
The calculation isolates that identification; it does not
compute the prismatic site appearing in the preceding theorem.
No replacement filtration is asserted here.

In Bhatt's Construction 4.7, p.~8, the completion ideal is the
kernel of the polynomial presentation to the target algebra.
The displayed target there has a typographical mismatch;
the presentation and the proof of Theorem 4.10, p.~11, determine
the kernel used above.

\begin{counterexample}[Unbounded relative derived operators]
\label{counterexample:derived-operators-unbounded}
Let \(K\) be any field, \(k=R=K[\epsilon]/(\epsilon^2)\),
and \(M=R/(\epsilon)\). For the relative identity map,
\[
 \mathsf RD_{R\mid R}(M,M)
       \simeq\mathsf R\Hom_R(M,M),\qquad
 \operatorname{Ext}^n_R(M,M)=K\quad(n\geq0).
\]
Thus this derived differential-operator complex is unbounded
above, although \(k\to R\) is smooth and flat, \(R\) is
Noetherian, and \(M\) is finite with full support.
\end{counterexample}

\begin{proof}
For the identity base every relative differential operator
is \(R\)-linear and has order zero. The definition using
semiprojective and semi-injective resolutions therefore reduces
to derived \(\Hom\)
\cite[definition of derived differential operators;
Theorem A, normalization clause]{TomeACh02JeffriesEtAl2026DDOSuppliedV2}.
The free resolution
\[
 \cdots\xrightarrow{\epsilon}R\xrightarrow{\epsilon}R
       \xrightarrow{\epsilon}R\longrightarrow K\longrightarrow0
\]
is exact, since the kernel and image of multiplication by
\(\epsilon\) are both \((\epsilon)\).
Applying \(\Hom_R(-,K)\) gives one \(K\) in every nonnegative
degree and zero differentials. This proves every stated Ext
group, not only a bounded sample. The only prime of \(R\)
is \((\epsilon)\), at which \(M\) is nonzero.
\end{proof}

The unrestricted boundedness clause in the introduction's
Theorem A of the cited text consequently fails at its stated
general-base scope. The body theorem, Theorem 6.3, requires
a perfect complex over the smooth ambient algebra.
Here \(M\) is not perfect over the allowed ambient algebra
\(R\): perfection would force the displayed Ext groups to
vanish in high degrees. The degree-zero operator identification
is unaffected by this example.

\begin{example}[The full de Rham complex of a cusp]
\label{ex:cusp-full-de-rham}
Put \(A=\QQ[u,v]/(v^2-u^3)\).
For the full exterior algebra of Kähler differentials,
\[
 H^0(\Omega^\bullet_{A/\QQ})=\QQ,\qquad
 H^i(\Omega^\bullet_{A/\QQ})=0\quad(i>0).
\]
On the other hand, the two-term complex
\([A\to\Omega^1_{A/\QQ}]\) has two-dimensional degree-one
cohomology.
\end{example}
\input{his/infinitesimal-full-exterior.tex}

\proofidea
Positive weights contract the full exterior complex, including
its torsion forms. The torsion representatives survive only
when their outgoing differential is removed.

\begin{proof}
The differential presentation and its exterior square are
\[
 \Omega^1_{A/\QQ}
 =\frac{A\,du\oplus A\,dv}{A(-3u^2du+2v\,dv)},\qquad
 \Omega^2_{A/\QQ}=(A/(u^2,v))\,du\wedge dv.
\]
Thus \(\Omega^2\) has basis \(du\wedge dv,u\,du\wedge dv\)
over \(\QQ\), and \(\Omega^i=0\) for \(i\geq3\).

Give \(u,v,du,dv\) weights \(2,3,2,3\).
The Euler derivation \(E=2u\partial_u+3v\partial_v\) descends
to \(A\). Contraction respects the differential relation,
since it sends it to \(-6u^3+6v^2=0\).
Cartan's identity gives \(d\iota_E+\iota_Ed=w\) on weight \(w\).
Division by positive weights contracts every such component.
Every polynomial form has finitely many components, and
weight zero consists precisely of constants. This proves the
full-complex assertion, including its torsion.

For \(\tau=3v\,du-2u\,dv\), pullback under
\(u=s^2,v=s^3\) is zero, but
\[
 d\tau=-5\,du\wedge dv,\qquad
 d(u\tau)=-7u\,du\wedge dv.
\]
These images form a basis of \(\Omega^2\).
Full \(H^1=0\) says \(\ker(d:\Omega^1\to\Omega^2)=dA\);
hence \(d\) induces an isomorphism of \(\QQ\)-vector spaces
\(\Omega^1/dA\simeq\Omega^2\).
Its basis is \([\tau],[u\tau]\), proving the truncated claim.
This is a vector-space quotient; \(dA\) is not asserted to
be an \(A\)-submodule.
\end{proof}

\sourceplace{7}{36}
The definition on this page uses the full exterior algebra.
The cusp calculation separates that convention from the
different two-term truncation; the page itself does not
state a cusp counterexample.

\subsection{The Legendre family}
\label{subsec:legendre-site-boundary}

Let \(k\) have characteristic different from \(2\), let
\(K=k(\lambda)\), and let \(E/K\) be the smooth projective
curve
\[
 y^2=x(x-1)(x-\lambda),\qquad \lambda\ne0,1.
\]
Write \(\omega=dx/y\), \(\eta=x\,dx/y\), and
\(\partial=\partial_\lambda\).
The Gauss--Manin connection uses the local-lift construction
of \cite[Theorem 2, pp.~209--210]{TomeACh02KatzOda1968}.
Matrices below have columns equal to the derivatives of the
listed basis vectors.

\begin{proposition}[A first-order Legendre calculation]
\label{prop:legendre-first-order}
The classes \((\omega,\eta)\) form a basis of
\(H^1_{\mathrm{dR}}(E/K)\), and
\begin{equation}
 \nabla_\partial
 \begin{pmatrix}\omega&\eta\end{pmatrix}
 =
 \begin{pmatrix}\omega&\eta\end{pmatrix}
 \begin{pmatrix}a&a\\ b&-a\end{pmatrix},
 \qquad
 a=\frac1{2(1-\lambda)},\quad
 b=-\frac1{2\lambda(1-\lambda)}.
 \label{eq:legendre-first-order}
\end{equation}
In the basis \((\omega,\nabla_\partial\omega)\) the matrix is
\begin{equation}
 A=
 \begin{pmatrix}
 0&\dfrac1{4\lambda(1-\lambda)}\\
 1&-\dfrac{1-2\lambda}{\lambda(1-\lambda)}
 \end{pmatrix}.
 \label{eq:legendre-companion}
\end{equation}
These formulas hold also in characteristic three.
\end{proposition}

\proofidea
A rational differential identity in characteristic zero alone
does not justify reduction of its de Rham class in characteristic
three. We use \((\omega,\eta)\) first and primitives with only
simple poles. Their local principal-part complex is exact in
every characteristic, so the first-order calculation computes
the actual proper-curve connection.

\begin{proof}
At infinity put \(u=1/x\), \(z=y/x^2\). The equation is
\(z^2=u(1-u)(1-\lambda u)\), so
\(u=z^2+O(z^4)\). Consequently
\[
 \omega=-2\,dz+O(z^2)\,dz,\qquad
 \eta=-2z^{-2}dz+\text{regular terms}.
\]
The form \(\omega\) spans holomorphic differentials.
Subtract \(d(2/z)\) from \(\eta\) near infinity and use \(2/z\)
as its Cech transition function. Its image in \(H^1(\OO_E)\)
is nonzero: otherwise that principal part would be represented
by a function with only one simple pole.
Riemann--Roch excludes such a nonconstant function on a
genus-one curve
\cite[Lemma 53.5.2, Tag 0BS6]{TomeAStacksRiemannRoch}.
The curve Hodge exact sequence, with one-dimensional ends,
then proves the basis assertion; see
Theorem~\ref{thm:c-trace-curve-sequences}.

Allowing simple-pole functions and residue-free double-pole
forms does not change de Rham hypercohomology.
Indeed, their extra principal parts at a parameter \(z\)
form the exact complex
\[
 Kz^{-1}\xrightarrow{d}Kz^{-2}dz,\qquad
 c z^{-1}\longmapsto-cz^{-2}dz .
\]
This is the only pole-removal operation needed below.

Let \(F=x(x-1)(x-\lambda)\).
The \(x\)-fixed parameter lift has
\(\partial y=-x(x-1)/(2y)\), and hence
\[
 \nu:=\partial\omega=\frac{\omega}{2(x-\lambda)}.
\]
Near \(x=\lambda\) take instead a regular lift keeping \(y\)
fixed, with derivative of \(x\) equal to \(x(x-1)/F_x\).
Contraction of the difference of these lifts with \(\omega\)
is \(-x(x-1)/(F_xy)\), a simple-pole function.
Its differential is the Cech correction making the local
derivative regular. Thus \(\nu\) represents
\(\nabla_\partial\omega\) in proper-curve de Rham cohomology.
Its leading term at this branch point is \(dy/y^2\), with
primitive \(-1/y\).

Set \(r=y/(x-\lambda)\). Direct differentiation gives
\[
 d_xr=\tfrac12\eta-\tfrac{\lambda}{2}\omega
                   +\lambda(1-\lambda)\nu .
\]
The poles of \(r\) at the branch point and at infinity are
simple, so its derivative is exact in the preceding enlarged
complex. This yields \(\nabla_\partial\omega=a\omega+b\eta\).
Also \(x\nu=\tfrac12\omega+\lambda\nu\).
At infinity the derivative of the primitive \(2/z\) is
\(1/[z(x-\lambda)]\), which is regular. It follows that
\(\nabla_\partial\eta=a\omega-a\eta\), proving the first matrix.

The basis change
\(P=\begin{psmallmatrix}1&a\\0&b\end{psmallmatrix}\)
is invertible. Substitution in
\(P^{-1}(GP+\partial P)\), with
\(G=\begin{psmallmatrix}a&a\\b&-a\end{psmallmatrix}\),
gives \eqref{eq:legendre-companion}.
Every denominator used in this argument is a product of
\(2,\lambda,1-\lambda\); no division by three occurred.
\end{proof}

In characteristic zero the familiar second-order identity is
\begin{equation}
 \bigl[\lambda(1-\lambda)\partial^2+
       (1-2\lambda)\partial-\tfrac14\bigr]\omega
 =d_x\left(\frac{x(x-1)}{2(x-\lambda)y}\right).
 \label{eq:legendre-rational-identity}
\end{equation}
Indeed \(\partial\omega=\omega/[2(x-\lambda)]\) and
\(\partial^2\omega=3\omega/[4(x-\lambda)^2]\).
The coefficient on the left has numerator
\(-x^2+2(1-\lambda)x+\lambda\) over \(4(x-\lambda)^2\).
The right side has the same coefficient because the primitive
is \(y/[2(x-\lambda)^2]\) and
\(F_x-4x(x-1)=-x^2+2(1-\lambda)x+\lambda\).
Its pole of order three explains why the first-order argument
above was needed before passage to characteristic three.

\begin{proposition}[Nonzero square-zero curvature in characteristic three]
\label{prop:legendre-pcurvature-three}

For the smooth proper Legendre family over
\(\FF_3[\lambda,1/(\lambda(\lambda-1))]\), its generic
\(p\)-curvature in the basis of
\eqref{eq:legendre-companion} is
\[
 \psi(\partial)=
 \frac1{\lambda^2(\lambda-1)^2}
 \begin{pmatrix}
 \lambda+1&1\\
 -(\lambda+1)^2&-(\lambda+1)
 \end{pmatrix}.
\]
It is nonzero, has rank one and square zero.
The connection does not underlie an ordinary stratification.
\end{proposition}

\proofidea
The first-order calculation already defines the connection
in characteristic three. Repeated application to the constant
coordinate columns now computes its curvature; a rank-one
factorization gives nilpotence.

\begin{proof}
Put \(q=\lambda(\lambda-1)\) and \(h=\lambda+1\).
Then \(q'=-h\), \(h'=1\), \(h^2=q+1\), and
\(A=\begin{psmallmatrix}0&-1/q\\1&h/q\end{psmallmatrix}\).
For \(D=\partial+A\), the matrices on the constant columns
satisfy \(M_1=A\), \(M_{n+1}=M_n'+AM_n\). Thus
\[
 M_2=
 \begin{pmatrix}
 -1/q&h/q^2\\ h/q&-h^2/q^2
 \end{pmatrix},
 \qquad
 M_3=q^{-2}
 \begin{pmatrix}h&1\\-h^2&-h\end{pmatrix}.
\]
These identities follow by differentiating the four entries
and using the three displayed identities for \(q,h\).
The third iterate \(\partial^3\) is a derivation in
characteristic three. It kills \(\lambda\) and the constants,
so it is zero on \(\FF_3(\lambda)\).
The terms of positive differential-operator order in
\((\partial+A)^3-\partial^3\) have coefficients divisible by
three. Hence \(\psi(\partial)=M_3\).

Its numerator is
\(\binom{1}{-h}(h\ \ 1)\).
The opposite product is \(h-h=0\), while the upper-right
entry is nonzero. This proves the rank and square assertions.
An ordinary stratification gives Taylor operators with
\(T_iT_j=\binom{i+j}{i}T_{i+j}\) and \(T_1=\nabla_\partial\);
therefore \(T_1^3=3!T_3=0\). Its curvature would vanish,
contrary to the matrix.

Finally the cubic has distinct roots \(0,1,\lambda\);
with \(2\) invertible its projective model is smooth, including
the point at infinity. It is projective of genus one.
The example is thus an actual smooth proper family.
\end{proof}

\section[Coherent and flat comparison]{Ordinary comparison with\\coherent or flat coefficients}
\label{subsec:ordinary-coefficient-comparison}

\sourceplace{6}{6--7}
The comparison proposed on these pages retains a locally
Noetherian base and coherent coefficients when the morphism
is merely flat and locally of finite presentation.
The first part of the following theorem proves that assertion.
The flat coefficient statement has a separate effectivity
argument. The failures of faithfulness below concern the
broader coefficient or base categories, so they do not
contradict the qualified historical assertion.

\begin{theorem}[Coherent and arbitrary-rank flat comparison]
\label{thm:ordinary-coefficient-comparison}

Let \(S\) be locally Noetherian and \(X/S\) flat and locally of
finite presentation. On either ordinary infinitesimal site,
restriction is an equivalence in each of the following categories:
\begin{enumerate}
\item quasi-coherent crystals whose value on \(X\) is coherent,
and coherent ordinary stratified \(\OO_X\)-modules;
\item quasi-coherent crystals whose value on \(X\) is flat,
and flat ordinary stratified \(\OO_X\)-modules.
\end{enumerate}
In the first case every value on a Noetherian test is coherent,
and every value on an arbitrary test is locally finitely presented.
In the second case every value on every test is flat, with no
rank or generation bound. The second equivalence restricts to
finite locally free coefficients. No separatedness hypothesis
is imposed on \(X/S\).
\end{theorem}

The construction is ordinary throughout: its transition maps are
tensor pullbacks on the actual tests. Completed rings are
auxiliary devices for finding their coefficient modules.
The two coefficient cases have distinct effectivity arguments.

\subsection{The completed graph of a test}

Work with \(R\) Noetherian, \(A/R\) flat and finitely presented,
and a Noetherian test ring \(B\), with nilpotent ideal \(I\),
\(D=B/I\), and \(a:A\to D\). Put
\[
\begin{aligned}
 H^q&=B\otimes_R A^{\otimes_R(q+1)},&
 J_q&=\ker(H^q\to D),\\
 K_n^q&=H^q/J_q^n,&
 C^q&=\varprojlim_nK_n^q,\qquad C=C^0 .
\end{aligned}
\]
The graph map uses \(a\) on every \(A\)-factor.
Ordinary strata identify the pullbacks of a coefficient module
along those factors at each finite order.

\begin{lemma}[Graph flatness and augmented exactness]
\label{lem:ordinary-graph-cech}

Each \(C^q\) is Noetherian and \(B\)-flat; every vertex map
\(C\to C^q\) is flat, and \(B\to C\) is faithfully flat.
For every \(B\)-module \(V\), the alternating augmented complex
\[
 0\longrightarrow V\longrightarrow C^0\otimes_BV
       \longrightarrow C^1\otimes_BV\longrightarrow\cdots
\]
is exact.
\end{lemma}

\proofidea
Noetherian completion supplies flatness. After reduction by
\(I\), the graph has the actual section \(a\), so substitution
gives a contraction. A finite \(I\)-filtration lifts its exactness.

\begin{proof}
The rings \(H^q\) are Noetherian and \(B\)-flat.
Noetherian completion is Noetherian and flat
\cite[Lemmas 10.97.1--10.97.2 and 10.97.6]{TomeACh02StacksNoetherianCompletion}.
For a fixed vertex,
\(C\otimes_{H^0}H^q=C\otimes_R A^{\otimes_Rq}\)
is Noetherian and \(C\)-flat. Its graph-adic completion is
\(C^q\): its quotient at order \(n\) is \(K_n^q\), since
\(J_0^nK_n^q=0\). Completion proves vertex flatness.
The surjection \(C\to D\) and nilpotence of \(I\) show that
every prime of \(B\) is the contraction of a prime of \(C\).
Thus the \(B\)-flat ring \(C\) is faithfully flat.

Reduction modulo \(I\) commutes with these Noetherian
completions. On the reduced graph, substituting \(a\) in the
first \(A\)-factor gives an extra codegeneracy. Its unit-insertion
identities contract
\[
 D\longrightarrow C^0/IC^0\longrightarrow C^1/IC^1
       \longrightarrow\cdots
\]
as a complex of \(D\)-modules.
The contraction persists after tensoring by any \(D\)-module.
Filter \(V\) by the finite filtration \(I^jV\).
Termwise \(B\)-flatness makes the associated graded complexes
exactly those tensor products of the reduced augmented complex.
The long exact cohomology sequences of the finite filtration
prove the assertion.
\end{proof}

For a stratified \(A\)-module \(M\), form the actual limit
\begin{equation}
 L^q(M)=\varprojlim_n(K_n^q\otimes_{A,0}M),\qquad
 N_B(M)=\ker(L^0(M)\longrightarrow L^1(M)).
 \label{eq:ordinary-graph-invariants}
\end{equation}
For \(i\geq1\), the \(i\)-th coface inserts a unit and preserves
the coefficient vertex. The zeroth coface first inserts a unit
and then transports the old coefficient from the new vertex one
to zero. The triple-stratification identity proves all
cosimplicial identities before taking the limit.

When \(I=0\), compare the variable map \(A\to K_n^q\) with the
constant map through \(D\). Their difference is nilpotent, so
the given stratification supplies that comparison.
Evaluate the first variable at \(a\), then transport the
coefficient to the new first variable. With \(h^0\) equal to
evaluation, these maps satisfy
\begin{equation}
 h^0\eta=1,\quad h^{q+1}\delta^0=1,\quad
 h^{q+1}\delta^i=\delta^{i-1}h^q\quad(i\geq1).
 \label{eq:graph-coefficient-contraction}
\end{equation}
For \(q=0\), the last identity reads \(h^1\delta^1=\eta h^0\).
The only coefficient issue is a pair of successive transports
with the same endpoints; the cocycle identifies their composite.
Thus the alternating complex is contracted, including after
tensoring by any \(D\)-module. Every map is defined compatibly
at finite order.

\subsection{Finite coefficients}

\begin{lemma}[Finite completed graph descent]
\label{lem:finite-completed-graph-descent}
Finite \(C\)-modules with an ordinary descent isomorphism over
\(C^1\), normalized on the diagonal and satisfying the cocycle
over \(C^2\), are equivalent to finite \(B\)-modules.
The functor from \(B\) is \(V\mapsto C\otimes_BV\);
its inverse takes degree-zero invariants.
\end{lemma}

\proofidea
The projection maps are flat, so finite descent objects form
an abelian category. Their finite nilpotent filtration reduces
to a split graph. Exactness and conservativity of invariants
then prove effectivity, including the counit.

\begin{proof}
Kernels, images and cokernels remain descent objects by vertex
flatness, and remain finite because \(C\) is Noetherian.
Their coefficient-cochain functors are exact.
If \(I=0\), evaluate a descent object \(L\) at the section
\(C\to D\), obtaining \(V=D\otimes_CL\).
Substitution in its descent isomorphism identifies
\(L\simeq C\otimes_DV\); the cocycle identifies all cochains
with \(C^q\otimes_DV\). The graph contraction proves vanishing
of positive cohomology.

For general nilpotent \(I\), filter \(L\) by \(I^jL\).
The graded objects are killed by \(I\), so the preceding
argument gives positive-degree acyclicity of every graded
cochain complex. The finite filtration gives it for \(L\).
Consequently invariants, denoted \(\mathcal H(L)\), are exact.

Choose finite generators of \(I\) in \(B\).
Then \(IL\) is the image of the corresponding map from a
finite direct sum of \(L\)'s to \(L\). Exactness gives
\[
 \mathcal H(IL)=I\mathcal H(L),\qquad
 \mathcal H(L)/I\mathcal H(L)=\mathcal H(L/IL).
\]
The right side is finite over \(D\), by split descent.
Lifting its generators and using nilpotence makes
\(\mathcal H(L)\) finite over \(B\).
If \(\mathcal H(L)=0\), split descent gives \(L/IL=0\),
hence \(L=0\). Exactness then makes \(\mathcal H\) conservative.

Lemma~\ref{lem:ordinary-graph-cech} proves the unit
\(V\simeq\mathcal H(C\otimes_BV)\).
The inclusion of invariants gives the counit
\(C\otimes_B\mathcal H(L)\to L\).
It respects descent, and applying \(\mathcal H\) makes it
an isomorphism by the unit identity.
Conservativity proves the counit is an isomorphism.
Both constructions are natural, proving the equivalence.
\end{proof}

For finite stratified \(M\), exactness of finite completion gives
\(L^q(M)=C^q\otimes_{A,0}M\).
The lemma therefore makes \(N_B(M)\) finite and supplies
\begin{equation}
 K_n^q\otimes_BN_B(M)\xrightarrow{\sim}
       K_n^q\otimes_{A,0}M
 \label{eq:ordinary-finite-graph-comparison}
\end{equation}
for every \(n,q\), compatibly with all maps of the graph nerve.
No coefficient flatness has been used.

\subsection{Flat coefficients of arbitrary rank}

We use the following exact classical scope:
if \(H\) is Noetherian, \(J\subset H\), and \(V_n\) is a
surjective system of flat \(H/J^n\)-modules, then
\(\varprojlim V_n\) is \(H\)-flat, and tensoring that limit
by a finite \(H\)-module commutes with the limit
\cite[Lemma 15.28.4, Tag 0912]{TomeACh02StacksFlatLimit}.
The \(V_n\) need not be finite.

\begin{lemma}[Nilpotent filtration with flat terms]
\label{lem:ordinary-flat-invariants}
Let \(I\subset B\) be nilpotent, and let \(Z^\bullet\) be a
nonnegative complex of flat \(B\)-modules.
Suppose \(Z^\bullet/IZ^\bullet\) is augmented by a
\(B/I\)-module \(V\) to a split exact complex.
Then \(N=H^0(Z^\bullet)\) is flat and, for every \(B\)-module \(Q\),
\[
 Q\otimes_BN\xrightarrow{\sim}
       H^0(Q\otimes_BZ^\bullet).
\]
In particular \(N/IN\simeq V\).
If \(f:U\to P\) is an isomorphism modulo a nilpotent ideal
and \(P\) is flat, then \(f\) is an isomorphism; no hypothesis
on \(U\) is needed.
\end{lemma}

\begin{proof}
Filter \(Q\) by \(I^jQ\). Flatness of the terms makes its
associated graded complexes tensor products of the split
reduced complex. Their positive cohomology vanishes.
The finite filtration gives
\(H^i(Q\otimes_BZ^\bullet)=0\) for \(i>0\).
Thus \(Q\mapsto H^0(Q\otimes_BZ^\bullet)\) is exact.
It commutes with direct sums. A free presentation of \(Q\)
identifies its value with \(Q\otimes_BN\), proving flatness
and the asserted formula.

For the last assertion, the cokernel of \(f\) has zero
reduction, hence is zero by nilpotence.
With \(K=\ker f\), flatness of \(P\) gives
\(0\to K/IK\to U/IU\to P/IP\to0\).
Thus \(K/IK=0\), and nilpotence kills \(K\).
\end{proof}

For flat \(M\), each \(K_n^q\otimes_AM\) is flat over \(K_n^q\)
and the transitions are surjective.
The cited limit theorem makes \(L^q(M)\) flat over \(H^q\),
hence over \(B\). Its finite-tensor assertion, applied to
\(H^q/IH^q\), identifies its reduction with the completed
coefficient graph over \(D\).
The contraction \eqref{eq:graph-coefficient-contraction}
then applies. Lemma~\ref{lem:ordinary-flat-invariants} proves
\begin{equation}
 N_B(M)\text{ is \(B\)-flat},\qquad
 N_B(M)/IN_B(M)\simeq D\otimes_AM .
 \label{eq:ordinary-flat-reduction}
\end{equation}
The map in \eqref{eq:ordinary-finite-graph-comparison}, defined
by projection of an invariant family, is an isomorphism
also in this case. Modulo \(I K_n^q\) it is the split graph
identification. Its target is \(K_n^q\)-flat, so the last
assertion of the lemma proves the result.
We have never identified a completed infinite tensor module
with its uncompleted tensor product.

\subsection{Transitions, recovery and arbitrary tests}

\proofidea
The remaining steps turn graph invariants into coefficients
on every test. In the finite case completed faithful flatness
detects the transition maps. In the flat case their reductions
and flat targets detect them. Actual polynomial model maps
then extend them to all tests.

\begin{proof}[Proof of Theorem~\ref{thm:ordinary-coefficient-comparison}]
For a map of Noetherian tests \(B\to B'\), \(I B'\subset I'\),
the graph maps induce a natural candidate
\[
 \beta:B'\otimes_BN_B(M)\longrightarrow N_{B'}(M).
\]
Every finite graph pullback identifies it with the identity
of \(K_n^{\prime q}\otimes_AM\).
For finite \(M\), both modules are finite; their completions
are isomorphic, and \(C'\) is faithfully flat over \(B'\).
Thus \(\beta\) is an isomorphism.
For flat \(M\), reduction modulo \(I'\) identifies \(\beta\)
with the identity on \(D'\otimes_AM\); its target is flat,
so Lemma~\ref{lem:ordinary-flat-invariants} applies.
The ring maps already compose, so these transitions obey
identity and composition. Localization is a particular
transition, giving quasi-coherent gluing.

If \(b:A\to B\) lifts \(a\), substitution and coefficient
transport give the contraction over \(B\) itself and identify
\(N_B(M)\simeq B\otimes_{A,b}M\).
In degree zero evaluation at finite graph order lands in
\(B/I^n\); its limit is \(B\), since \(I\) is nilpotent.
For two lifts \(b,c\), their comparisons differ by
\(\epsilon_{b,c}\), by the triple cocycle.
Applied to the two projections of each finite diagonal
neighborhood, this recovers exactly the original stratification.

Now let \(E\) be an existing crystal and \(M=E_X\).
Its graph identities give
\[
 K_n^q\otimes_BE_T\simeq K_n^q\otimes_{A,0}M,\qquad
 E_T/IE_T\simeq D\otimes_AM .
\]
If \(M\) is finite, the latter formula and nilpotence make
\(E_T\) finite: lift a finite family of generators and iterate
the nilpotent ideal on the cokernel.
Finite completion then identifies its coefficient graph
complex with \(C^\bullet\otimes_BE_T\).
Lemma~\ref{lem:ordinary-graph-cech} recovers \(E_T=N_B(M)\).
If \(M\) is flat, the graph maps give a canonical
\(E_T\to N_B(M)\). Modulo \(I\) it is the identity of
\(D\otimes_AM\), and its target is already flat.
The flat-target lemma proves it is an isomorphism.
This proves automatic flatness without assuming that
\(E_T\) equals any completion.

To remove Noetherianity from the tests, choose
\(A=R[x_1,\ldots,x_d]/J\).
For an arbitrary affine test \((B,I,a)\), lift the images of
the \(x_i\) to \(B\). If \(I^r=0\), these lifts give an
actual test morphism to
\[
 X\hookrightarrow W_r
       :=\Spec(R[x_1,\ldots,x_d]/J^r).
\]
Define its value by ordinary pullback from \(W_r\).
For two choices \(W,W'\), their product map sends the closed
part into the simultaneous copy of \(X\) in \(W\times_SW'\).
A finite power of its ideal dies in \(B\).
The corresponding finite neighborhood is a Noetherian small
test mapping to both \(W,W'\), so its crystal transitions
compare the two definitions. Enlarging the order does not
change the comparison. A triple product proves its cocycle.
For a map \(T\to T'\), compare a model for \(T\) with the
composite of this map and a model for \(T'\).
This gives every ordinary tensor transition, with its identity
and composition law. The construction glues on open covers.

An existing crystal is necessarily this extension, because
the map from the arbitrary test to \(W_r\) is an actual
morphism of tests. Pullback preserves finite presentation
and flatness, so the asserted properties hold on all tests.
This argument also treats the big site, where its closed
part may be any \(X\)-scheme.

Horizontal maps induce maps of the graph complexes and
invariants. Recovery proves full faithfulness in each
coefficient class. Covering \(X,S\) by affine charts and
using this uniqueness on affine refinements of overlaps
glues the equivalences. No overlap needs to be affine and
no global diagonal needs to be closed; separatedness was
not used.

Finally, if \(M\) is finite locally free, every test value
is flat and its reduction modulo the test ideal is finite
locally free. Locally lift a finite basis of that reduction.
The resulting map \(B^r\to E_T\) is an isomorphism modulo
the nilpotent ideal and has flat target. The same lemma
makes it an isomorphism. This proves the finite locally
free restriction even on non-Noetherian tests.
\end{proof}

\begin{corollary}[Horizontal maps with an arbitrary source]
\label{cor:ordinary-horizontal-hom}

Under the hypotheses of Theorem~\ref{thm:ordinary-coefficient-comparison},
let \(E,F\) be ordinary quasi-coherent crystals.
If \(F_X\) is coherent or flat, restriction gives a bijection
\[
 \Hom_{\mathrm{Crys}}(E,F)
       \xrightarrow{\sim}
 \Hom_{\mathrm{Strat}}(E_X,F_X).
\]
No condition is imposed on the source \(E\).
\end{corollary}

\begin{proof}
For a horizontal \(u:E_X\to F_X\), map \(E_T\) to each finite
graph pullback, identify it with the pullback of \(E_X\),
and apply \(u\). Horizontality makes the resulting compatible
family invariant. It defines
\(E_T\to N_B(F_X)=F_T\) on Noetherian tests.
It is natural in their maps.
A putative extension has exactly these finite projections;
the inclusion of invariants in their actual inverse limit
proves uniqueness, without completeness of the source.
On arbitrary tests pull back along the polynomial model maps
used above. Common models and uniqueness prove independence,
composition and gluing.
\end{proof}

\begin{corollary}[Coherent coefficients over any field]
\label{cor:ordinary-coherent-field}

For a scheme locally of finite type over any field \(k\),
ordinary coherent crystals and ordinary coherent stratified
modules are equivalent. All their coefficients are locally
free of finite rank. Smoothness and reducedness are unnecessary.
\end{corollary}

\noindent The coefficient convention is coherent evaluation
on \(X\), finite presentation on arbitrary tests and coherence
on Noetherian tests; see
Counterexample~\ref{ex:ordinary-all-test-coherence}.\par

Tonini--Zhang's Theorem 6.8(3),(4) supplies the local-freeness
assertions \cite{TomeACh02ToniniZhang}.
For stratifications, the fpqc cover obtained by extending to
\(k^{\mathrm{perf}}\) satisfies their adic-separation condition;
for crystals their assertion applies to every locally finite-type
algebraic stack over \(k\).
The equivalence itself follows from
Theorem~\ref{thm:ordinary-coefficient-comparison}.
These are separate uses of local freeness and comparison.

\begin{counterexample}[Finite presentation does not imply all-test coherence]
\label{ex:ordinary-all-test-coherence}
Coherent evaluation on \(X\) gives finite presentation on arbitrary
ordinary tests and coherence on Noetherian tests. It does not give
coherence on every arbitrary test. Let \(X=S=\Spec k\), let \(V\)
be an infinite-dimensional \(k\)-vector space, and give
\(B=k\oplus V\) the square-zero multiplication \(V^2=0\).
The structural crystal evaluates to the rank-one free module \(B\)
on the test \(\Spec k\hookrightarrow\Spec B\).
For nonzero \(v\in V\), the cyclic ideal \(Bv\) has the presentation
\[
 B\longrightarrow Bv,\qquad b\longmapsto bv,
 \qquad \ker=V.
\]
Every finite set of elements of \(V\) generates only its finite
\(k\)-linear span as a \(B\)-submodule. Thus \(V\) is not finitely
generated, \(Bv\) is not finitely presented, and \(B\) is not a
coherent \(B\)-module. Consequently the coefficient convention in
Corollary~\ref{cor:ordinary-coherent-field} cannot be replaced by
coherence on every nilpotent test.
\end{counterexample}

\subsection{The derived completion boundary}

\begin{proposition}[A completed graph Tor calculation]
\label{prop:completed-graph-tor}

Let \(R\) be Noetherian, \(P=R[t_1,\ldots,t_d]\), and
\(A=P/I\) flat over \(R\). Put \(Q=\widehat P_I\), and let
\(C\) be the completion of \(P\otimes_RP\) along the
diagonal copy of \(\Spec A\).
If a finite \(Q\)-module \(N\) has an isomorphism
\[
 C\otimes_{Q,p_1}N\simeq C\otimes_{Q,p_2}N,
\]
then \(A\otimes_Q^{\mathbf L}N\) is concentrated in degree
zero and equals \(N/IN\). No cocycle is required.
\end{proposition}

\proofidea
The two actions on the reduced graph have different uses.
One is faithfully flat over \(A\), the other is flat over \(Q\).
Transport compares their Tor groups.

\begin{proof}
For a flat finite-type map \(P_0\to B_0\) of Noetherian rings,
with \(I_0B_0\subset J_0\), the \(J_0\)-completion of \(B_0\)
is flat over \(\widehat{P_0}_{I_0}\).
Indeed \(\widehat{P_0}_{I_0}\otimes_{P_0}B_0\) is Noetherian
and flat over the first factor, and its quotients by \(J_0^n\)
are \(B_0/J_0^n\), since \(I_0^n\) annihilates these quotients.
Complete and use flatness of Noetherian completion.

With \(z_i=t_i^{(2)}-t_i^{(1)}\), we have
\(C=Q[[z_1,\ldots,z_d]]\); both vertex maps are flat.
Put \(D=C/I_{p_1}C=A[[z_1,\ldots,z_d]]\).
Its first action is faithfully flat over \(A\).
For its second action it is the graph completion of
\(A\otimes_RP\). The map \(P\to A\otimes_RP\) is flat
because \(A/R\) is flat. The preceding calculation makes
\(D\) flat over \(Q\) through \(p_2\).
Derived tensoring the given transport by \(D\) gives
\[
 D\otimes_A^{\mathbf L}(A\otimes_Q^{\mathbf L}N)
       \simeq D\otimes_{Q,p_2}^{\mathbf L}N .
\]
The right side is a module. Faithful flatness of \(D/A\)
detects vanishing of negative cohomology on the left;
positive cohomology is already zero for derived tensor
of modules. Its zeroth cohomology is \(N/IN\).
\end{proof}

\begin{proposition}[Lifting ordinary strata to derived completion]
\label{prop:derived-completed-stratification}

Let \(R\) be Noetherian and \(A/R\) flat and finitely presented.
An ordinary stratification on a finite \(A\)-module, or on an
arbitrary flat \(A\)-module, defines compatible derived-complete
data on the intrinsic completed diagonal nerve.
For finite \(M\), its value on
\(Q_a=\widehat{A^{\otimes_R(a+1)}}_{J_a}\) is
\(Q_a\otimes_AM\) in degree zero.
For flat \(M\), use the derived-complete object associated
to the system \(P_n^a\otimes_AM\).
Ordinary reduction recovers the original finite-order
stratification, including its morphisms.
\end{proposition}

\begin{proof}
Each \(Q_a\) is flat over each vertex copy of \(A\), by the
completion calculation used above.
For finite \(M\), the module \(Q_a\otimes_AM\) is finite and
complete. It is derived complete
\cite[Proposition 15.93.5, Tag 091T]{TomeACh02StacksDerivedCompletion}.
For a map of vertices, associativity identifies the derived
pullback with \(Q_b\otimes_A^{\mathbf L}M\), which is discrete
by \(A\)-flatness. Thus the given transports extend to the
completed derived diagram. Their finite ordinary reductions
are \(P_n^a\otimes_AM\).
These reductions need not equal discrete derived reductions.

For flat \(M\), the finite-level coefficient modules are flat
over their diagonal rings. Their ordinary pullbacks agree
with their derived pullbacks and satisfy the given cocycle.
They therefore define an object on the formal neighborhood.
The formal-spectrum interpretation of derived complete
modules is
\cite[Proposition 96.26.5, Tag 0H0L]{TomeACh02StacksFormalQCoh}.
Alternatively their surjective inverse limits are flat,
and the finite-quotient comparisons follow directly from
\cite[Lemma 15.28.4, Tag 0912]{TomeACh02StacksFlatLimit}. In either description the finite-order data are
the stated ones. Mapping spaces between these discrete
modules have no positive homotopy groups, so the ordinary
cocycle and compatibility identities supply all the coherent
identifications. The same construction applies to horizontal
morphisms.
\end{proof}

This proposition specifies completed derived data.
The category comparison with the relative de Rham prestack,
stated in Theorem~\ref{thm:jiang-derived-crystals}, has its
own derived and finite-type test conventions.
In particular, no assertion that every nonflat coefficient
has discrete derived pullbacks is being made.

\input{chapters/ch02_derived_alternative_proofs}

\section{Frobenius division and arbitrary coefficients}
\label{subsec:ordinary-frobenius}

For an \(S\)-scheme in characteristic \(p\), write
\(X^{(n)}=X\times_{S,F_S^n}S\) and
\(F_n:X^{(n)}\to X^{(n+1)}\) for relative Frobenius.
An \(F\)-divided module is a sequence of quasi-coherent modules
\(M_n\) with isomorphisms \(F_n^*M_{n+1}\simeq M_n\).
A ring map \(A\to B\) is \emph{pure} if
\(V\to B\otimes_AV\) is injective for every \(A\)-module \(V\).
We use effective descent for arbitrary modules along pure maps
\cite[Theorem 35.4.22, Tag 08XA]{TomeACh02StacksPureDescent}.
Scheme-theoretic universal injectivity is a different condition.

\begin{theorem}[Relative Frobenius and ordinary crystals]
\label{thm:ordinary-frobenius-division}

Let \(S\) have characteristic \(p\), and let \(X/S\) be locally
of finite presentation. On either ordinary site, quasi-coherent
crystals are equivalent to \(F\)-divided quasi-coherent modules.
If every relative Frobenius \(F_n\) is pure, restriction also
identifies these categories with ordinary stratified
quasi-coherent modules.
The base and the tests may be non-Noetherian; \(X/S\) and
the coefficients need not be flat.
\end{theorem}

\proofidea
Relative Frobenius of affine space supplies a finite faithfully
flat cover of every twist, with a nilpotent thickening of \(X\)
as its source. Conversely, a high power of Frobenius factors
through the closed part of any test. These two explicit
constructions compare on a faithfully flat test cover.

\begin{proof}
Locally embed \(X\) into \(Y=\Affine_R^d\), with ideal
\((f_1,\ldots,f_s)\).
The iterated relative Frobenius of \(Y\) is finite free, with
basis the monomials whose exponents are less than \(p^n\).
Put \(Y_n=Y\times_{Y^{(n)}}X^{(n)}\).
Its ideal in \(Y\) is \((f_1^{p^n},\ldots,f_s^{p^n})\).
This formula uses the image of the base-changed ideal and
does not require flatness of Frobenius on \(R\).
Thus \(X\hookrightarrow Y_n\) is nilpotent and
\(Y_n\to X^{(n)}\) is finite faithfully flat.
Its double and triple fiber products are nilpotent
thickenings of the simultaneous copy of \(X\): their finitely
many coordinate differences have \(p^n\)-th power zero,
besides the displayed nilpotent ideal.
The crystal maps give ordinary descent data and descend
\(E_{Y_n}\) to \(M_n\).
The inclusions \(Y_n\hookrightarrow Y_{n+1}\) and their
products descend the isomorphisms \(F_n^*M_{n+1}\simeq M_n\).

Conversely, on a test \(U\hookrightarrow T\) with ideal \(J\),
choose \(n\) such that every element of \(J\) has
\(p^n\)-th power zero. The rule
\[
 (\OO_T/J)\otimes_{\OO_S,F_S^n}\OO_S\longrightarrow\OO_T,
 \qquad \bar b\otimes r\longmapsto b^{p^n}r
\]
is independent of the lift \(b\).
It defines \(\rho_n:T\to U^{(n)}\).
Set \(E_T=\rho_n^*(M_n|_{U^{(n)}})\).
The divided-system isomorphisms remove the choice of sufficiently
large \(n\), and functoriality gives all crystal transitions.

Compare these constructions after
\(Z=Y_n\times_{X^{(n)},\rho_n}T\to T\).
This is finite faithfully flat.
The diagonal immersion \(U\hookrightarrow Z\) is nilpotent:
its ideal is generated by \(J\) and finitely many coordinate
differences whose \(p^n\)-th powers vanish modulo \(J\).
For \(d\) such generators the power \(d(p^n-1)+1\) vanishes
modulo \(J\); adding a nilpotent ideal preserves nilpotence.
The two maps from this test to \(Y_n\) and \(T\) induce
the same closed-part map to \(X\). The crystal identities
therefore identify their coefficient pullbacks, and descent
identifies the constructions on \(T\), including morphisms.
The comparisons on double products prove compatibility.
The same comparison removes the local embedding choice
and gives gluing.

For the last assertion, let \(D\) be the diagonal ideal,
locally generated by \(s\) elements. The relations for
\(X\to X^{(n)}\) have ideal \(D^{[p^n]}\), and
\[
 D^{s(p^n-1)+1}\subset D^{[p^n]}\subset D^{p^n}.
\]
The corresponding triple-diagonal bounds are the same
generator-count argument. These relations are cofinal
among finite diagonal neighborhoods.
A stratification is consequently compatible descent data
for all iterated Frobenii. If these maps are pure, effective
module descent produces \(M_n\), and its full faithfulness
gives the transition isomorphisms.
Conversely an \(F\)-divided system supplies these transports.
Purity is preserved by base change and composition, so
purity of the first relative Frobenius already implies
the condition on all twists and iterates.
\end{proof}

\begin{proposition}[Pure universal homeomorphisms]
\label{prop:pure-homeomorphism-stratification}

Let \(h:V\to W\) be a finite universal homeomorphism over \(S\),
pure on affine rings, with \(V,W\) locally of finite type
over \(S\). Pullback is an equivalence on ordinary stratified
quasi-coherent modules of arbitrary rank.
\end{proposition}

\proofidea
The kernel pair lies inside a finite diagonal neighborhood.
Transport is therefore ordinary descent data. Purity also
descends transport over every target diagonal neighborhood.

\begin{proof}
Work affinely. The diagonal ideal is generated by differences
of finitely many algebra generators of \(V/S\).
On \(V\times_WV\) these generators are nilpotent because the
diagonal is the whole underlying space.
If their nilpotence exponents are \(n_i\), the ideal has
zero power \(1+\sum(n_i-1)\).
The same applies to the triple product. A stratification on
\(M\) thus gives actual module descent data for \(h\);
pure descent yields \(N\) on \(W\).

For a finite diagonal neighborhood \(D\) of \(W\), put
\(D'=D\times_{W\times_SW}(V\times_SV)\).
Its map to \(D\) is pure, as a composite of base changes
of \(h\). Its underlying space is the diagonal of \(V\).
The same finite differences put \(D'\) inside a finite
diagonal neighborhood of \(V\), so transport compares
the two pullbacks of \(N\) there.
On \(D'\times_DD'\) the two pairs lie over the same pair on
\(W\). This quadruple space is again contained in a finite
neighborhood of the small diagonal of \(V\).
Applying the triple-transport identity twice proves that
the comparison respects descent data.
Full faithfulness of pure descent descends it to \(D\).
Identity, order compatibility and the cocycle descend in
the same way. This constructs a stratification on \(N\).

Every finite source diagonal neighborhood maps into a
finite target neighborhood and then into the corresponding
\(D'\). Pullback therefore recovers its original transport.
Full faithfulness also descends all horizontal maps.
Affine-local constructions glue by this uniqueness.
\end{proof}

\begin{proposition}[Universal homeomorphisms and \(F\)-division]
\label{prop:universal-homeomorphism-fdivision}

In characteristic \(p\), a finite universal homeomorphism
\(f:Y\to X\) between locally finitely presented \(S\)-schemes
induces an equivalence on relative \(F\)-divided
quasi-coherent modules, without coefficient hypotheses.
Locally there is a reverse map \(g:X\to Y^{(N)}\) such that
\begin{equation}
 gf=F_{Y/S}^N,\qquad f^{(N)}g=F_{X/S}^N .
 \label{eq:bounded-relative-frobenius-factor}
\end{equation}
\end{proposition}

\proofidea
The power criterion gives lifts of finitely many generators.
Only finitely many relation values must then be killed.
No uniform nilpotence exponent for the entire kernel is needed.

\begin{proof}
Write \(A\to B\) over \(R\), with kernel \(K\).
The universal-homeomorphism criterion makes \(K\) a nil ideal
and puts some \(p\)-power of each element of \(B\) in the image
of \(A\)
\cite[Lemma 29.47.9, Tag 0CNF]{TomeACh02StacksUniversalHomeomorphism}.
Choose \(R\)-generators \(x_l\) of \(A\), a finite presentation
\(B=R[y_1,\ldots,y_u]/(r_1,\ldots,r_w)\), and polynomials
\(P_l(y)\) representing the images of \(x_l\).
Choose \(q=p^n\) and \(a_i\in A\) mapping to \(y_i^q\).
If \(P^{[q]}\) raises coefficients to their \(q\)-th powers,
the finite list
\[
 r_j^{[q]}(a_1,\ldots,a_u),\qquad
 P_l^{[q]}(a_1,\ldots,a_u)-x_l^q
\]
lies in \(K\). Choose \(p^m\) killing every member by that
power, and put \(N=n+m\).
The rule
\[
 B\otimes_{R,F_R^N}R\longrightarrow A,\qquad
 y_i\otimes1\mapsto a_i^{p^m},\quad1\otimes r\mapsto r
\]
respects the relations by the first list. The second list
and the chosen lifts prove the two identities
\eqref{eq:bounded-relative-frobenius-factor} on all generators
and base scalars.

For a divided system \(L_\bullet\) on \(Y\), define
\(Q(L)_r=(g^{(r)})^*L_{r+N}\).
The two factorization identities and the system's transition
maps give \(f^*Q(L)\simeq L\) and \(Q(f^*M)\simeq M\),
compatibly with all maps. This is a local inverse equivalence.
Its full faithfulness gives unique comparisons on overlaps,
so it glues.
\end{proof}

Langer--Zhang establish invariance under finite universal
homeomorphisms for absolute \(F\)-divided vector bundles on
locally Noetherian \(\mathbb F_p\)-algebraic stacks
\cite[Lemma~2.3, p.~7]{TomeACh02LangerZhang2025FDividedV1}.
Proposition~\ref{prop:universal-homeomorphism-fdivision}
concerns relative \(F\)-divided systems over an arbitrary
characteristic-\(p\) base \(S\), with arbitrary quasi-coherent
coefficients on locally finitely presented \(S\)-schemes.

For the field case, Ben-Zvi--Nevins identify good
Cohen--Macaulay cusp quotients in Proposition~2.11.
Their Theorem~3.11 compares stratifications with operator
modules in this setting, and Theorem~4.3 gives cusp
Morita equivalence
\cite{TomeACh02BenZviNevins2004}.
The theorem below spells out the relative
characteristic-\(p\) hypotheses using purity
and Frobenius division.
\par\begingroup
\dimen0=\pagegoal \advance\dimen0 by -\pagetotal
\ifdim\dimen0<10\baselineskip\newpage\fi
\endgroup
\begin{theorem}[A cuspidal criterion]
\label{thm:cuspidal-ordinary-comparison}

Let \(S\) have characteristic \(p\), and let \(f:Y\to X\)
be a finite universal homeomorphism between locally finitely
presented \(S\)-schemes. If \(F_{Y/S}\) is pure, ordinary
crystals and ordinary stratified modules on \(X/S\) are
equivalent for arbitrary quasi-coherent coefficients,
on either site.
\end{theorem}

\begin{proof}
Choose the reverse factor \(g\) above.
Relative Frobenius is finite for locally finite-type morphisms
\cite[Lemmas 33.36.6 and 33.36.8]{TomeACh02StacksRelativeFrobenius}.
The algebra image defining \(g\) contains the image defining
\(F_{X/S}^N\), so its finite module generators also prove
that \(g\) is finite. Since \(f\) and \(gf\) are universal
homeomorphisms, \(g\) is universally bijective and hence
a universal homeomorphism.
It is pure: on every module the map for the pure composite
\(gf\) factors through the map for \(g\), so the latter
is injective.

Proposition~\ref{prop:pure-homeomorphism-stratification}
makes \(g^*\) an equivalence on strata.
Theorems~\ref{thm:ordinary-frobenius-division} and
Proposition~\ref{prop:universal-homeomorphism-fdivision}
make it an equivalence on crystals.
The ordinary comparison holds on \(Y^{(N)}\) by purity
of its relative Frobenius, which is a base change of that
of \(Y\). The comparison commutes with these pullbacks;
it therefore holds on \(X\). Local equivalences glue by
full faithfulness.
\end{proof}

\begin{example}[Cusps, nonreduced bases and a nonflat reverse map]
\label{ex:relative-cusp-crystals}
Over every characteristic-\(p\) field \(k\), the cusp
\(A=k[t^2,t^3]\) satisfies the arbitrary-coefficient comparison.
Its finite normalization \(k[t]\) is a universal homeomorphism
and the line has faithfully flat relative Frobenius.
Yet cusp Frobenius is not pure:
\[
 t^3\notin(t^2),\qquad t^{3p}\in(t^{2p}),
\]
since \(t^p\in A\) for \(p\geq2\).
The class of \(t^3\) therefore witnesses failure of injectivity
after the Frobenius base change of \(A/(t^2)\).

Over the imperfect field \(k=\FF_p(u)\), the same criterion
applies to
\(A=k[t^2,t^3,\epsilon]/(\epsilon^2)\).
The reverse map \(k[z]\to A\), \(z\mapsto t^p\), is free of
rank \(2p\): a basis of the reduced cusp over \(k[t^p]\) is
\[
 1,\ t^{p+1},\ t^2,\ldots,t^{p-1},
\]
with the middle range empty for \(p=2\), and adjoining their
products with \(\epsilon\) gives the claimed basis.
These are the smallest exponents in each residue class
modulo \(p\) of the cusp semigroup.

There is also a pure nonflat reverse map. Take
\(A=k[t,\epsilon]/(\epsilon^2,t\epsilon)\), again with
\(z\mapsto t^p\).
A \(k[z]\)-linear retraction kills \(\epsilon\), retains
exactly the powers \(t^{pj}\), and sends them to \(z^j\).
Thus the map is pure. It is not flat, since the nonzero
\(\epsilon\) is killed by \(z\).
At the origin \(\epsilon\) is killed by the maximal ideal,
so this one-dimensional local ring has depth zero.
The finite map from the smooth line is a universal
homeomorphism; the theorem applies to all coefficients.
\end{example}

\begin{example}[Nodal families over an arbitrary base]
\label{ex:node-frobenius}

For every \(\FF_p\)-algebra \(R\),
\(R[x,y]/(xy)\) is free over \(R\) on
\(1,x,x^2,\ldots,y,y^2,\ldots\).
Relative Frobenius has a linear retraction retaining monomials
whose exponent is divisible by \(p\) and dividing that exponent
by \(p\). Products on different branches are zero, which
verifies linearity over the twisted ring.
Thus Frobenius is pure and ordinary crystals and
stratifications agree for arbitrary coefficients,
including nonreduced or non-Noetherian \(R\).
\end{example}

\begin{example}[One division is insufficient]
\label{ex:one-frobenius-division}
Over a perfect field \(k\), \(\OO_{\PP^1_k}(p)\) has an
integrable connection with zero \(p\)-curvature but no ordinary
stratification. Its transition \(t^p\) has zero derivative,
so the trivial connections glue and have zero curvature.
A stratification would give a second Frobenius descent
\(L_2\) by Theorem~\ref{thm:ordinary-frobenius-division}.
Faithfully flat descent makes \(L_2\) a line bundle.
Its integer degree \(d\) would satisfy \(p=p^2d\),
which is impossible. Here we use
\(\Pic(\PP^1_k)=\ZZ\)
\cite[Lemma 31.29.5, Tag 0BXJ]{TomeACh02StacksProjectivePicard}.
\end{example}

\subsection{Morphisms invisible on the underlying scheme}
\label{subsec:ordinary-faithfulness-boundaries}

\begin{lemma}[An all-test family of invisible maps]
\label{lem:ordinary-invisible-family}
Let \(R\) be an \(\FF_p\)-algebra, \(t\in R\), and \(V\)
an \(R\)-module with elements \(b_n\), \(n\geq0\), such that
\[
 b_0=0,\qquad t^{p^n}b_{n+1}=b_n.
\]
Put \(A=R[x]/(x^p-tx)\). There is a crystal morphism
\(\OO_{\mathrm{inf}}\to(\OO_{\mathrm{inf}}\otimes_RV)\)
which is zero on \(X=\Spec A\).
If \(b_1\ne0\), the morphism is nonzero.
\end{lemma}

\begin{proof}
On a test with ideal \(J\), choose \(n\) with \(J^{[p^n]}=0\)
and a lift \(z\) of the function \(x\) on its closed part.
The value is \(z^{p^n}\otimes b_n\).
Changing the lift does not change it. Since \(z^p-tz\in J\),
\[
 z^{p^{n+1}}\otimes b_{n+1}
       -z^{p^n}\otimes b_n
       =(z^p-tz)^{p^n}\otimes b_{n+1}=0 .
\]
Thus it is independent of every sufficiently large \(n\).
These formulas prove open gluing and naturality under every
test map by taking a common bound. On \(X\) one may take
\(n=0\), giving zero.
On \(B=R[x]/(x^p-tx)^2\), the test ideal is square zero,
so \(n=1\) works and the value is \(x^p\otimes b_1\).
The monic basis \(1,x,\ldots,x^{2p-1}\) makes it nonzero.
\end{proof}

\begin{example}[A non-Noetherian base and a rank-one ghost]
\label{ex:ordinary-ghost-nonnoetherian}

Let
\[
 R_0=\FF_p[t],\quad V=\FF_p[t,t^{-1}]/\FF_p[t],\quad
 R=R_0\ltimes V,\quad A=R[x]/(x^p-tx).
\]
The extension \(R_0\ltimes V\) has square-zero ideal \(V\).
It is not Noetherian: finitely many Laurent classes have
bounded pole order, which multiplication by \(R_0\) cannot
increase, and hence cannot generate \(V\).
For \(s_n=(p^n-1)/(p-1)\), put
\(b_n=(0,[t^{-s_n}])\).
Then \(b_0=0\), \(b_1\ne0\), and
\(t^{p^n}b_{n+1}=b_n\).
The lemma, now with coefficient module \(R\), gives a nonzero
endomorphism \(\delta\) of the structure crystal whose
evaluation on \(X\) is zero.
Its values lie in the square-zero ideal, so \(1+\delta\)
is an automorphism with inverse \(1-\delta\).
It restricts to the identity stratified module map.

The morphism \(X/R\) is finite free of rank \(p\).
Its monic equation is a non-zero-divisor in \(R[x]\);
each fiber is a zero-dimensional hypersurface and hence
Cohen--Macaulay. Thus these properties do not restore
faithfulness over this base.
\end{example}

\begin{example}[A regular base and an unrestricted target]
\label{ex:ordinary-ghost-coherent-boundary}

Use instead \(R=\FF_p[t]\), \(V=R[t^{-1}]/R\), and the same
\(A\). The elements \(b_n=[t^{-s_n}]\) give a nonzero
morphism from the structure crystal to the constant-base
crystal \(\OO_T\otimes_RV\), again zero on \(X\).
The target on \(X\) is neither finite nor flat.
If \(A\otimes_RV\) were finite over \(A\), it would be finite
over \(R\), and so would its direct summand \(V\), a
contradiction. The nonzero \(1\otimes[t^{-1}]\) is killed
by \(t\), although multiplication by \(t\) is injective on
\(A\), disproving flatness.
Thus even a regular Noetherian base does not remove the
target condition in Corollary~\ref{cor:ordinary-horizontal-hom}.
\end{example}

These examples also have an \(F\)-divided description.
The \(n\)-th twist is
\(A_n=R[x_n]/(x_n^p-t^{p^n}x_n)\), and the sections
\(b_nx_n\), or \(x_n\otimes b_n\), obey
\[
 b_{n+1}x_n^p=b_{n+1}t^{p^n}x_n=b_nx_n .
\]
They define the same nonzero compatible map, with zero
level-zero component. This gives a second construction
through Theorem~\ref{thm:ordinary-frobenius-division}.

\begin{example}[An imperfect-field boundary]
\label{ex:imperfect-field-crystal-ghost}
Tonini--Zhang's Example 6.16
\cite{TomeACh02ToniniZhang} takes
\(k=\FF_p(z)\), \(L=k^{\mathrm{perf}}\).
On \((\Spec L/k)_{\mathrm{inf}}\) there is a nonzero
endomorphism of the structure crystal with zero restricted
stratification. For a test \(L\to B/J\), the unique
\(\FF_p\)-algebra lift \(\phi:L\to B\) gives the section
\(\phi(z)-z\). It vanishes on \(L\).
For \(B=L[x]/(x^2)\) with \(k\)-structure \(z\mapsto z-x\),
its value is \(x\ne0\).
Its pointwise finitely presented cokernel is not locally
free on this test. The morphism \(\Spec L\to\Spec k\)
is not locally of finite presentation, so this does not
contradict Corollary~\ref{cor:ordinary-coherent-field}.
\end{example}

\begin{theorem}[Lifted Frobenius in the smooth case]
\label{thm:lifted-frobenius-crystals}
Let \(S\) have a quasi-coherent nilpotent ideal \(\mathfrak a\)
containing \(p\), and an endomorphism \(\sigma\) lifting
absolute Frobenius of \(S_0=V(\mathfrak a)\).
Let \(X/S\) be smooth, with an \(S\)-map
\(F:X\to X^{(1)}\) lifting relative Frobenius on \(X_0\).
Then \(F\)-divided \(\OO_X\)-modules, ordinary stratified
\(\OO_X\)-modules and ordinary quasi-coherent crystals
are equivalent.
The equivalence preserves the underlying level-zero module,
is exact and \(S\)-linear, respects tensor products, and
has the compatible base-change property for maps of these
Frobenius-lifted bases.
\end{theorem}

Berthelot's Theorem 2.4 gives the equivalence with
\(\mathcal D^{(\infty)}_{X/S}\)-modules
\cite[\S1.1; \S1.5; Theorem 2.4]{TomeACh02Berthelot2010}.
His ordinary-stratification description in \S1.5 and
Proposition~\ref{prop:crystal-test-enlargement} give the stated
form. The map \(F\) is finite locally free.
Remark 2.2 describes the mechanism: transport produces
descent along \(F\), and its finite-neighborhood comparisons
descend the transports and their cocycle.
The theorem uses the entire divided sequence.

\section{Witt points, formal lifts and classical cohomology}
\label{subsec:witt-and-cohomology}

\begin{proposition}[The absolute perfect-field point]
\label{prop:absolute-witt-crystals}
Let \(k\) be perfect of characteristic \(p\).
On the small ordinary site
\((\Spec k/\Spec\ZZ)_{\mathrm{inf}}\), quasi-coherent crystals
with finite values on the canonical Witt tests are equivalent
to finite \(W(k)\)-modules. Their value on \(k\) is reduction
modulo \(p\).
\end{proposition}

\proofidea
Every nilpotent absolute test receives a canonical map from
a finite Witt ring. The target need not be Noetherian or
torsion free. This is the step that distinguishes the
absolute assertion from the closed-immersion result over
\(W(k)\).

\begin{proof}
A nonempty test has ring \(B\) with nilpotent kernel \(J\)
in \(B\to k\). Since \(p\in J\), the ring \(B\) is
\(p\)-adically complete.
There is a unique map \(k\to B/pB\) lifting the residue
identification. To see the required perfect-ring lifting
in characteristic \(p\), choose \(p^r\) killing a nilpotent
kernel and define the lift of \(a\in k\) by taking the
\(p^r\)-th power of any lift of \(a^{1/p^r}\).
Independence, addition and multiplication follow from
Frobenius, and increasing \(r\) does not change the result.
Any ring lift must have this value, proving uniqueness.

The Witt universal property now gives a unique
\(W(k)\to B\)
\cite[\S3.3, Lemma 3.3.5]{TomeACh02KedlayaWitt}.
It factors through \(W_n(k)\) for sufficiently large \(n\).
The construction is natural in \(B\).
Thus the crystal is exactly a compatible system of
\(W_n(k)\)-modules, and every such system defines a crystal
on all these tests by ordinary pullback.
With finite modules, adic module existence identifies these
systems with finite \(W(k)\)-modules, as in
Proposition~\ref{prop:closed-immersion-crystals}.
\end{proof}

\begin{remark}[The specified absolute convention]
\label{rem:absolute-point-scope}
The preceding assertion fixes the absolute base to \(\Spec\ZZ\)
and specifies finiteness on the Witt tests.
Finiteness on \(k\) already implies this condition: lift a
finite generating set through each nilpotent quotient and
iterate the test ideal on the cokernel.
The assertion over the different base \(\Spec W(k)\)
is Proposition~\ref{prop:closed-immersion-crystals}.
Their coincidence of coefficient descriptions does not
identify their sites by notation alone.
\end{remark}

\begin{proposition}[Affine formal Frobenius lifts]
\label{prop:formal-frobenius-lift}
Let \(R\) be Noetherian and complete for an ideal \(I\)
containing \(p\), and let \(\sigma:R\to R\) preserve \(I\)
and induce Frobenius on \(R/I\).
Let \(\mathfrak X=\operatorname{Spf}A\) be affine, smooth
and topologically of finite presentation over
\(\operatorname{Spf}R\).
The relative Frobenius of its reduction has a formal lift
\(\mathfrak X\to\mathfrak X^{(\sigma)}\).
For a compatible system of ordinary stratified modules
on the reductions of \(\mathfrak X^{(\sigma)}\), two such
lifts have canonically isomorphic pullback systems,
with identity and transitivity.
\end{proposition}

\begin{proof}
Formal smoothness of \(A^{(\sigma)}\) lifts its map
successively to \(A/I^n\). Choose these lifts compatibly
and take the inverse limit. Affineness removes a gluing
obstruction, and completeness gives the continuous map.
Two lifts agree modulo \(I\).
At every finite reduction their pair factors through a
finite diagonal neighborhood. Pull back transport as in
Proposition~\ref{prop:ordinary-lift-transport}.
Order compatibility gives a compatible system, and the
triple cocycle gives transitivity.
There is no preferred choice of the lift itself.
\end{proof}

\begin{proposition}[A cover of the terminal sheaf]
\label{prop:infinitesimal-terminal-cover}
Let \(X\hookrightarrow Y\) be a closed immersion over \(S\),
with \(Y/S\) smooth, and let \(Y_n\) be its finite
neighborhoods. The sheaf of maps from a test to some
\(Y_n\), compatible with its closed part, covers the
terminal sheaf of the ordinary infinitesimal topos.
Its \((q+1)\)-fold product is represented by the filtered
system of neighborhoods of the simultaneous copy of \(X\)
in \(Y^{q+1}_S\).

If finite-neighborhood evaluations of a coefficient sheaf
are acyclic on affine charts and their inverse systems have
vanishing higher derived inverse limits there, the completed
Cech--Alexander complex computes its infinitesimal cohomology.
These are additional cohomological hypotheses.
\end{proposition}

\begin{proof}
Smoothness lifts the map from the closed part locally to
\(Y\). The defining ideal of \(X\) then maps into the
nilpotent test ideal, so a finite power is zero.
This is the asserted local section of the cover.
A tuple of \(q+1\) lifts is exactly a map to the product
with closed part in simultaneous \(X\); the same nilpotence
argument gives its finite neighborhood.
The augmented nerve of a cover resolves the terminal sheaf.
Applying the sheaf-cohomology descent complex, the stated
acyclicity removes its local derived section functors and
the stated limit vanishing replaces derived limits by
ordinary limits. The resulting complex is the displayed
completed nerve. No final object of the test category was
asserted.
\end{proof}

\begin{theorem}[Smooth ambient computation with crystal coefficients]
\label{thm:smooth-ambient-crystal-cohomology}
Let \(Y/S\) be smooth, \(i:X\hookrightarrow Y\) a closed
immersion, and \(X\) a scheme of characteristic zero.
For a quasi-coherent ordinary crystal \(F\), put
\(\widehat F=\varprojlim_nF_{Y_n}\) as a sheaf limit.
There is a canonical isomorphism
\[
 R\Gamma_{\mathrm{inf}}(X/S,F)\simeq
 R\Gamma\bigl(Y,\widehat F\otimes_{\OO_Y}
                        \Omega^\bullet_{Y/S}\bigr).
\]
Transport supplies the differential on the right.
\end{theorem}

This is Liu's Corollary 11.13, p.~51
\cite{TomeACh02Liu2025Comparisons}.
Its quasi-coherent coefficient convention means a locally
quasi-coherent crystal.
The earlier Theorem 11.2(b), p.~45, concerns coefficients
induced from an ambient stratified module; Corollary 11.13
supplies the general-crystal form.
The proof uses the completed Cech--Alexander resolution
and the formal Poincaré comparison, with the necessary
derived-limit vanishing established for these coefficients.

\begin{theorem}[Smooth rational infinitesimal cohomology]
\label{thm:smooth-infinitesimal-de-rham}
If \(S\) is locally Noetherian over \(\QQ\), \(X/S\) is
smooth separated of finite type, and \(E\) is a finite
locally free ordinary crystal, then
\[
 H^i((X/S)_{\mathrm{inf}},E)
 \simeq H^i_{\mathrm{str}}(X/S,E_X)
 \simeq\mathbb H^i(X,E_X\otimes\Omega^\bullet_{X/S}).
\]
Properness is not required.
\end{theorem}

Grothendieck's Theorem 4.1, p.~334, gives the structure-sheaf
statement; \S6.5, pp.~349--350, gives the stratified-coefficient
comparison \cite{TomeAGrothCrystals1968}.
The second map here is the factorial-free map of
Theorem~\ref{thm:completed-wedge-comparison}.
The smooth ambient theorem gives the same cohomological
comparison for the crystal coefficients at its stated scope.

\begin{theorem}[Complex singular cohomology]
\label{thm:complex-infinitesimal-singular}
For every scheme \(X\) locally of finite type over \(\mathbb C\),
\[
 R\Gamma_{\mathrm{inf}}(X/\mathbb C,\OO)
       \simeq R\Gamma(X^{\mathrm{an}},\mathbb C).
\]
No smoothness or properness is required.
\end{theorem}

This is Liu's Theorem 14.1, p.~58
\cite{TomeACh02Liu2025Comparisons}; its comparison passes
through the analytic infinitesimal site.

\begin{proposition}[Rational nilpotent invariance at a fixed base]
\label{prop:rational-nilpotent-cohomology}
Let \(S\) be Noetherian of characteristic zero, and let
\(X_0\hookrightarrow X\) be a nilpotent closed immersion
of finite-type \(S\)-schemes. Assume locally smooth ambient
embeddings over \(S\).
Ordinary infinitesimal cohomology of a quasi-coherent
crystal and its pullback is unchanged, with the natural
comparison maps. In particular this holds for the
structure sheaf.
\end{proposition}

\begin{proof}
Use a common smooth ambient scheme \(Y\) locally.
If \(J\subset J_0\) are the defining ideals of \(X,X_0\),
nilpotence gives \(J_0^r\subset J\), hence
\(J_0^{rn}\subset J^n\subset J_0^n\).
The neighborhood systems are cofinal.
The crystal comparison of
Proposition~\ref{prop:nilpotent-crystal-invariance} identifies
the coefficients on these common thickenings.
Their sheaf limits, connections and completed de Rham
complexes agree. Apply
Theorem~\ref{thm:smooth-ambient-crystal-cohomology}.
The constructions are natural on overlaps, so descent
gives the global assertion.
\end{proof}

For \(\Spec\QQ[\epsilon]/(\epsilon^2)\), the ambient complex
is \(\QQ[[z]]\xrightarrow d\QQ[[z]]\,dz\), with cohomology
\(\QQ\) in degree zero only, by coefficientwise integration.
Liu's Corollary 11.9, p.~50, states the different smooth
lifting situation \(X_0=X\times_SS_0\) for a nilpotent
\(S_0\hookrightarrow S\): its comparison computes
\(Ru_{X_0/S*}\OO\) by \(\Omega^\bullet_{X/S}\).
It should be used with that base and that smooth lift.

\begin{theorem}[Hodge completion and the ambient complex]
\label{thm:bhatt-completed-comparison}
For a finite-type map of Noetherian \(\QQ\)-algebras \(R\to A\),
choose a finite polynomial presentation \(P\to A\) with
kernel \(I\). Then
\[
 \widehat{\mathrm{dR}}_{A/R}
       \simeq\widehat{\Omega^\bullet_{P/R}}_I
\]
as underlying derived \(R\)-algebras.
Its Hodge graded terms are
\(\bigwedge^jL_{A/R}[-j]\); the two filtrations are not
thereby identified.
\end{theorem}

This is \cite[Construction 4.7 and Theorem 4.10, p.~8]{TomeACh02Bhatt2012CompletionsV1}.

\begin{theorem}[The ordinary completed tensor nerve]
\label{thm:ordinary-completed-nerve}
For a flat finitely presented map \(R\to A\) of Noetherian
\(\QQ\)-algebras, ordinary infinitesimal structure cohomology
is computed by the totalization
\[
 A\longrightarrow\widehat{A\otimes_RA}
 \longrightarrow\widehat{A\otimes_RA\otimes_RA}
 \longrightarrow\cdots ,
\]
where each completion is along multiplication to \(A\),
and the differential alternates insertions of \(1\).
\end{theorem}

This is the ambient/infinitesimal form of
\cite[Corollary 4.19, p.~11]{TomeACh02Bhatt2012CompletionsV1}.
Flatness makes the tensor powers here ordinary tensor powers.

\begin{example}[Two completed nerves]
\label{ex:bhatt-completed-nerves}
Bhatt's Remark 4.22, p.~12, gives the finite étale example:
for faithfully flat finite étale \(A/R\), the uncompleted
nerve totalizes to \(R\), but its completed nerve is constant
with value \(A\). The diagonal is open and closed, so its
ideal is idempotent and completion is its quotient.

For \(A=\mathbb C[t,t^{-1}]\), the introduction, pp.~1--2,
gives the cocycle
\[
 \log(t_1/t_0)=
 \sum_{n\geq1}\frac{(-1)^{n+1}}n
       \left(\frac{t_1-t_0}{t_0}\right)^n .
\]
The logarithm identity on the triple product is its
cocycle equation. Its linear term maps to \(dt/t\)
under \(\phi_1\).
Laurent-polynomial derivatives have no \(t^{-1}dt\)
coefficient, and every other monomial form has a primitive.
Thus this class generates the one-dimensional degree-one
cohomology.
\end{example}

\begin{theorem}[Finite Witt coefficients]
\label{thm:ogus-finite-witt}
Let \(k\) be algebraically closed of characteristic \(p\),
and let \(Y/k\) be proper and embeddable in a smooth
\(W_n(k)\)-scheme. Then
\[
 H^i_{\mathrm{et}}(Y,\ZZ/p^n)\otimes_{\ZZ/p^n}W_n(k)
 \xrightarrow{\sim}H^i_{\mathrm{et}}(Y,\underline{W_n(k)})
 \xrightarrow{\sim}
 H^i((Y/W_n(k))_{\mathrm{inf}},\OO).
\]
The middle coefficient sheaf is constant.
\end{theorem}

Ogus proves this in Corollary 4.7, p.~314
\cite{TomeACh02Ogus1975}.
His Theorem 4.6, p.~313, first compares a coherent ordinary
crystal on a Noetherian scheme embedded in a smooth ambient
scheme with the differential-module complex on its formal
completion. The passage to all Witt lengths and an integral
limit uses the global descent comparison in
Theorem~\ref{thm:integral-witt-comparison}.

\begin{theorem}[Integral ordinary infinitesimal comparison]
\label{thm:integral-witt-comparison}

\label{question:integral-witt-comparison}
Let \(k\) be algebraically closed of characteristic
\(p>0\), \(W=W(k)\), and \(X/k\) smooth and proper.
For the ordinary site of nilpotent thickenings over
\(\Spec W\), there are natural \(W\)-linear isomorphisms
\[
 H^i((X/W)_{\mathrm{inf}},\OO)
 \simeq H^i_{\mathrm{et}}(X,\ZZ_p)\otimes_{\ZZ_p}W,
 \qquad
 R\Gamma_{\mathrm{et}}(X,\ZZ_p)
 =R\varprojlim_nR\Gamma_{\mathrm{et}}(X,\ZZ/p^n).
\]
The tensor product is ordinary, and the assertion
retains \(p\)-power torsion.
\end{theorem}

This is the integral ordinary comparison in the
Ogus tradition. Ogus's §§4.10--4.11, p.~315,
explain the integral passage at the inherited
embedding scope; the global smooth-proper descent
formulation is Grammatica, Theorems~3.3.2--3.3.3
and Remark~4.6
\cite{TomeACh02Ogus1975,TomeACh02Grammatica2026V2}.
The latter proof requires the following precise
ordinary-site and limit conventions. They also
explain why the finite-level theorem alone does
not remove the global embedding hypothesis.

\paragraph{Actual nilpotent tests.}
On the finite-variable elementary semiperfect
rings in the perfection nerve, write
\[
 C=B[x_1^{1/p^\infty},\ldots,x_m^{1/p^\infty}]
                  /(x_1,\ldots,x_m),
 \qquad B\ \text{perfect},
\]
and \(A_n=W_n(C^\flat)\), with
\(J=\ker(A_n\to C)\).
The ordinary tests are
\(\Spec(A_n/J^r)\); \(\Spec A_n\) itself generally
has no nilpotent defining ideal.
The local tilt and Witt series descriptions are
those of Drinfeld, §§2.5.2--2.5.4, p.~5
\cite{TomeACh02Drinfeld2020V3}.
They give a finitely generated \(J\), completeness,
and
\[
 R\Gamma(C/W_n,\OO)
 \simeq R\varprojlim_r A_n/J^r \simeq A_n.
\]
The cohomology uses the derived limit of the actual
quotients. This replaces the literal initial-test
claim in Grammatica's Lemma~3.3.5.

\paragraph{The topology and the covering sheaf.}
The perfection cover is faithfully flat and may
have infinite presentation, so one uses fpqc
coverings in the auxiliary big site.
For \(Y=X^{\mathrm{perf}}\), its covering sheaf is
\[
 h_Y(V,T)=\Hom_X(V,Y).
\]
It is defined on the closed part \(V\), not by an
ambient map \(T\to Y\). Its slice is the big ordinary
site of \(Y\), and its products give the perfection
Čech nerve. Faithfully flat Amitsur exactness and
the local affine acyclicity criterion compare this
calculation with the small Zariski site for the
structure sheaf
\cite{TomeACh02StacksWittInputs}.
No equivalence of topoi for arbitrary sheaves is
being used.

\paragraph{Derived Frobenius limits and integral scalars.}
The functorial local envelope maps, followed by
descent, define the comparison and commute with
Witt reduction. Finite-level factorial valuations
give stabilization of Frobenius images and the
higher-limit vanishing on the local PD models.
At integral level, finite \(W\)-modules split by
the compatible finite-length Fitting decompositions
into a bijective-Frobenius part and a topologically
nilpotent part. Completeness, rather than discrete
Mittag--Leffler, kills the latter's derived limit.
Frobenius is \(\sigma\)-semilinear: its tower is
formed in \(D(\ZZ_p)\), with scalar action on
compatible sequences
\[
 a\cdot(m_r)_r=(\sigma^{-r}(a)m_r)_r.
\]
Evaluation at \(r=0\) gives the ordinary \(W\)-action
on the bijective part.

Finally the Artin--Schreier--Witt fiber is taken
as a derived fiber of étale sheaves.
Pointwise surjectivity of \(F-1\) on every perfect
ring is false, already on \(W(\FF_p)\).
Étale descent and integral semilinear fixed-point
descent over the algebraically closed field identify
the bijective part with
\(H^i_{\mathrm{et}}(X,\ZZ_p)\otimes_{\ZZ_p}W\).
Finite generation and completeness, including the
finite \(p\)-torsion part, justify this ordinary
tensor product. Thus no rational slope projection
or arbitrary tensor/limit interchange is substituted
for the integral theorem.

\begin{corollary}[Vanishing above dimension over a perfect field]
\label{cor:ordinary-witt-dimension}
Let \(k\) be a perfect field of characteristic \(p>0\),
put \(W=W(k)\), and let \(X/k\) be smooth and proper
of dimension \(d\). On the ordinary infinitesimal site
of nilpotent thickenings over \(\Spec W\),
\[
 H^i((X/\Spec W)_{\mathrm{inf}},\OO)=0
 \qquad(i>d).
\]
In particular the vanishing above \(g\) holds for every
abelian variety of dimension \(g\); ordinarity is unnecessary.
\end{corollary}

This is a consequence of the ordinary comparison and
classical cohomological dimension. We use its perfect-field
formulation in \cite[Theorems 3.3.2--3.3.3]{TomeACh02Grammatica2026V2}:
if \(M_i=H^i_{\mathrm{crys}}(X/W)\), then
\[
 H^i((X/W)_{\mathrm{inf}},\OO)\simeq M_i^0,
\]
where \(M_i^0\) is the integral summand on which crystalline
Frobenius is bijective. The ordinary-site and limit
conventions above apply before algebraic closure is imposed.
In particular this formulation retains torsion.

\proofidea
Over an algebraically closed field, Artin--Schreier and
coherent cohomological dimension give the finite-coefficient
vanishing; the top transition maps also kill the possible
extra degree from a derived limit. For a general perfect
field, first verify crystalline base change at every Witt
length and reconstruct the perfect integral complex.
Finite-length images and kernels then show that its
bijective Frobenius summands commute with this faithfully
flat extension. This descends the vanishing without
assuming an ordinary infinitesimal base-change theorem.

\begin{proof}
\emph{The algebraically closed case.}
Suppose first that \(k\) is algebraically closed.
Grothendieck's cohomological-dimension theorem gives
\(H^q(X,\OO_X)=0\) for \(q>d\)
\cite[Proposition 20.20.7, Tag 02UZ]{TomeACh02StacksCohomologicalDimension}.
The Artin--Schreier short exact sequence on cohomology,
proved in Stacks Lemma~59.63.6 using Lemma~59.63.2,
therefore gives
\[
 H^q_{\mathrm{et}}(X,\FF_p)=0\qquad(q>d)
\]
\cite{TomeACh02StacksArtinSchreier}.
Write \(E_n^q=H^q_{\mathrm{et}}(X,\ZZ/p^n)\).
The exact sequence of constant étale sheaves
\[
 0\longrightarrow\FF_p
 \xrightarrow{\,p^n\,}\ZZ/p^{n+1}
 \longrightarrow\ZZ/p^n\longrightarrow0
\]
proves inductively that \(E_n^q=0\) for \(q>d\).
Its long exact sequence also proves that
\(E_{n+1}^d\to E_n^d\) is surjective, because the next
term is \(H^{d+1}_{\mathrm{et}}(X,\FF_p)=0\).

The derived-limit exact sequence, Stacks
Lemma~15.88.10, Tag~\texttt{07KY}, expresses continuous
\(H^i_{\mathrm{et}}(X,\ZZ_p)\) as an extension of
\(\varprojlim_nE_n^i\) by
\(\varprojlim_n{}^1E_n^{i-1}\).
For \(i>d+1\) both terms vanish. For \(i=d+1\),
the first is zero and the second is zero because the
\(E_n^d\)-tower is surjective; see also
Lemma~15.88.1 in Tag~\texttt{07KV}
\cite{TomeACh02StacksWittInputs}.
Theorem~\ref{thm:integral-witt-comparison} now gives
the required ordinary infinitesimal vanishing.

\emph{Crystalline base change over a perfect field.}
Now let \(k\) be any perfect field, let \(K\) be an
algebraic closure, and write
\[
 W'=W(K),\qquad W_n=W/p^n,
 \qquad W'_n=W'/p^n,
 \qquad X'=X\times_kK.
\]
The map \(W\to W'\) is faithfully flat: \(W\) is a
discrete valuation ring, \(W'\) is \(p\)-torsion free,
and its residue field \(K\) is a nonzero extension of \(k\).
Put
\[
 C=R\Gamma_{\mathrm{crys}}(X/W),\qquad
 C_n=R\Gamma_{\mathrm{crys}}(X/W_n).
\]
The complex \(C\) is perfect by Stacks
Remark~60.24.13, Tag~\texttt{07MY}, applied to the
structure crystal on the proper smooth \(X/k\)
\cite{TomeACh02StacksWittInputs}.

At each finite Witt length, apply the base-change map
of equation~60.24.8.1 and Remark~60.24.9, Tags
\texttt{07MT} and \texttt{07MU}.
The source PD base is \(W_n\), so \(p\) is nilpotent.
The structure crystal is quasi-coherent and flat over
its structure sheaf. Properness makes \(X/k\)
quasi-compact and quasi-separated; smoothness makes
it a local complete intersection. The scheme change
is cartesian, and the flat extension \(K/k\) gives
Tor independence. Every hypothesis of that
base-change statement is therefore satisfied, giving
\[
 C_n\otimes_{W_n}^{L}W'_n
 \simeq R\Gamma_{\mathrm{crys}}(X'/W'_n).
\]
The same result for \(W_{n+1}\to W_n\) gives
\(C_{n+1}\otimes_{W_{n+1}}^LW_n\simeq C_n\);
Tor independence there holds on the unchanged
smooth special fiber.

Remark~60.24.10, Tag~\texttt{07MV}, identifies
\(C\) with \(R\varprojlim_nC_n\).
Each \(C_n\) is perfect by Remark~60.24.12,
Tag~\texttt{07MX}, with the same proper smooth
hypotheses and the finite locally free structure crystal.
Lemma~15.99.4, Tag~\texttt{09AW}, applied to the
compatible perfect reductions, then gives
\(C\otimes_W^LW_n\simeq C_n\)
\cite{TomeACh02StacksWittInputs}.
Choose a bounded finite projective complex representing
\(C\). Its tensor product with \(W'\) is again such a
complex and is derived \(p\)-complete. Its reductions
are the displayed crystalline complexes for \(X'\).
Taking their derived limit, again using Tag~\texttt{07MV},
proves
\begin{equation}
\label{eq:witt-crystalline-base-change}
 C\otimes_W^LW'
 \simeq R\Gamma_{\mathrm{crys}}(X'/W').
\end{equation}
Flatness therefore identifies
\(M_i\otimes_WW'\) with
\(H^i_{\mathrm{crys}}(X'/W')\).
The construction is functorial and commutes with the
semilinear Frobenius operators and their Witt-base
Frobenius automorphisms.

\emph{Fitting summands and torsion.}
We verify the needed compatibility on an arbitrary
finite \(W\)-module \(M\) with semilinear Frobenius \(F\).
At length \(n\), apply Fitting decomposition to the
module quotient \(M_n=M/p^nM\).
The images and kernels of \(F^r\) are submodules,
because Witt Frobenius is an automorphism.
They stabilize since \(M_n\) has finite length.
Choose \(r\) so that both stabilize between \(r\)
and \(2r\), and set
\[
 V_n=\im(F^r:M_n\to M_n),\qquad
 N_n=\ker(F^r:M_n\to M_n).
\]
If \(x=F^ry\) belongs to their intersection, then
\(y\in\ker F^{2r}=\ker F^r\), so \(x=0\).
Linearizing \(F^r\) on its Frobenius twist gives
\(\operatorname{length}V_n+
\operatorname{length}N_n=\operatorname{length}M_n\).
Consequently \(M_n=V_n\oplus N_n\), with \(F\)
bijective on \(V_n\) and nilpotent on \(N_n\).

A Frobenius-compatible map preserves these two
summands: elements of \(V_n\) have arbitrarily deep
Frobenius preimages, and elements of \(N_n\) are
killed by a Frobenius power. A surjective such map
is surjective on each summand, by decomposing a
preimage into its two components. Thus reduction
\(M_{n+1}\to M_n\) gives compatible surjections on
\(V_n\) and \(N_n\). Taking inverse limits splits the
complete module as
\[
 M=V\oplus N,\qquad V/p^nV=V_n,
 \qquad N/p^nN=N_n.
\]
Here \(V\) and \(N\) are finite \(W\)-modules,
\(F\) is bijective on \(V\), and each quotient
\(N/p^nN\) is killed by a sufficiently high Frobenius
power. In particular \(V=M^0\): any submodule with
bijective Frobenius has zero image in every \(N_n\).

After the flat extension \(W_n\to W'_n\), the
linearized maps on the Frobenius twists identify
with those for the extended module. Flatness
therefore gives
\[
\begin{aligned}
 (\im F^r)\otimes_{W_n}W'_n
     &=\im(F'^r),\\
 (\ker F^r)\otimes_{W_n}W'_n
     &=\ker(F'^r).
\end{aligned}
\]
The same stabilized exponent \(r\) works after
extension. Hence its bijective summand is
\(V_n\otimes_{W_n}W'_n\).
This argument uses stabilized finite images and
kernels. The module \(V\otimes_WW'\) is finite over
the complete discrete valuation ring \(W'\), so
its reductions recover it. The compatible finite-level
identifications yield
\[
 M^0\otimes_WW'\simeq(M\otimes_WW')^0.
\]
Every step applies also to the finite \(p\)-torsion
part of \(M\).

Apply this equality to \(M=M_i\) and use
\eqref{eq:witt-crystalline-base-change}.
The algebraically closed case and the known
ordinary comparison make the right-hand summand
zero for \(i>d\). Faithful flatness forces
\(M_i^0=0\), which proves the corollary over \(k\).
\end{proof}

\begin{remark}[The Witt-base vanishing assertion]
\label{rem:witt-historical-vanishing}
\label{question:witt-base-vanishing}
The base on cote~7, scan~17 is best read as
\(\Spec W(k)\). Its faint joined terminal strokes
account for the alternative \(\operatorname{Spf}\)
reading; comparison with the same handwriting's
other spectrum symbols supports \(\Spec\).
The page starts with a perfect field and explicitly
uses the structure sheaf. Its ordinary abelian
example asserts vanishing above the dimension.
Corollary~\ref{cor:ordinary-witt-dimension} proves
that assertion with this base and also removes
ordinarity. All its tests are ordinary nilpotent
thickenings over the affine Witt spectrum.
The historical symbol \(\mathrm{cris}\) here has
that ordinary meaning; modern PD crystalline
cohomology is a different coefficient theory.

The page's preceding inverse system over \(W_n(k)\)
is retained. A later formulation referring to an
Artin base is a distinct statement. The field
calculation in Example~\ref{ex:ordinary-elliptic-cohomology}
and the finite-Witt comparison have their stated
bases; the integral corollary includes the derived-limit
and perfect-field descent arguments needed over \(W(k)\).
\end{remark}
\sourceplace{7}{17}

\input{his/infinitesimal-witt-vanishing.tex}

\begin{example}[Elliptic and ordinary abelian varieties]
\label{ex:ordinary-elliptic-cohomology}
At Witt length \(n=1\), Theorem~\ref{thm:ogus-finite-witt} gives
\(H^i_{\mathrm{inf}}(Y/k,\OO)
 =H^i_{\mathrm{et}}(Y,\FF_p)\otimes_{\FF_p}k\).
For an elliptic curve, the dimensions are \(1\) in degree
zero, \(1\) or \(0\) in degree one according as the curve
is ordinary or supersingular, and zero above degree one.
Its de Rham dimensions are \(1,2,1\) in both cases.
For an ordinary abelian variety of dimension \(g\), the
infinitesimal dimensions are \(\binom gi\) for
\(0\leq i\leq g\), and zero above \(g\).
\end{example}
\begin{proof}
By the Artin--Schreier sequence, as in Stacks
Lemma~59.63.6, Tag~\texttt{0A3P}, we have
\[
 0\longrightarrow H^i_{\mathrm{et}}(Y,\FF_p)
 \longrightarrow H^i(Y,\OO_Y)
 \xrightarrow{F-1}H^i(Y,\OO_Y)\longrightarrow0
\]
for proper \(Y\) over the algebraically closed field.
Lemma~59.63.2 proves the surjectivity and gives a
kernel of \(\FF_p\)-dimension \(\dim_k V\) when the
semilinear Frobenius on the finite-dimensional
space \(V\) is bijective
\cite{TomeACh02StacksArtinSchreier}.

For an elliptic curve, \(H^1(\OO)=k\).
In the ordinary case \(F-1\) is
\(z\mapsto az^p-z\), with \(a\ne0\), whose kernel
has \(p\) elements; in the supersingular case it
is \(-1\), hence has zero kernel.
There is no higher coherent cohomology.
The de Rham dimensions follow from the
smooth proper curve Hodge sequence in
Theorem~\ref{thm:c-trace-curve-sequences}.

For an abelian variety \(A\) of dimension \(g\),
cup product gives
\(H^i(A,\OO_A)=\bigwedge^i H^1(A,\OO_A)\), with
\(\dim H^1(A,\OO_A)=g\).
This classical result is recalled on p.~1 of
Brion and included in his Theorem~1.1
\cite{TomeACh02Brion2012v2}.
Ordinarity is equivalent to invertibility of
Frobenius on \(H^1(\OO_A)\)
\cite[§2]{TomeACh02Deligne1969Ordinary}.
Functoriality of cup product makes it invertible
on each exterior power. The Artin--Schreier
calculation therefore gives the stated binomial
dimensions and the vanishing above \(g\).
\end{proof}

\subsection{Algebraization on an existing proper scheme}

\begin{proposition}[Algebraization of all finite transports]
\label{prop:proper-stratification-algebraization}
Let \(R\) be Noetherian and complete and separated for an
ideal \(I\), and let \(X\) be proper over \(\Spec R\).
Put \(X_n=X\times_R R/I^{n+1}\).
Reduction induces an equivalence between coherent
ordinary stratified modules on \(X/R\) and compatible
systems of coherent ordinary stratified modules on
\(X_n/(R/I^{n+1})\).
The equivalence includes horizontal morphisms and every
finite-order transport.
\end{proposition}

\begin{proof}
The coherent existence and full-faithfulness theorems
are EGA~III, Corollary~5.1.3, Theorem~5.1.4,
Corollary~5.1.6 and Scholium~5.1.7, pp.~149--150
\cite{TomeACh02EGAIII1961Existence}.
They algebraise the compatible underlying modules to
a unique coherent \(E\) on the stipulated \(X\).
Fix an order \(r\). The \(r\)-th diagonal neighborhood
\(P_X^r\) is a closed subscheme of the proper scheme
\(X\times_R X\), hence is proper over \(R\).
Its reduction modulo \(I^{n+1}\) is \(P_{X_n}^r\).
Apply full faithfulness on \(P_X^r\) to the two
pullbacks of \(E\). It algebrises both the compatible
transport maps and their inverses. Their composites
are identities by faithfulness.

The same argument on each proper finite neighborhood
of the small diagonal in \(X\times_R X\times_R X\)
proves the cocycle identity. Faithfulness on the
twofold neighborhoods proves compatibility in \(r\),
and on the diagonal proves normalization.
Finally, full faithfulness on \(X\), followed by
faithfulness on each \(P_X^r\), algebrises precisely
the horizontal morphisms.
\end{proof}

The existence of the proper scheme \(X\) is part of the
hypothesis. This proposition does not construct an
algebraization of an arbitrary formal scheme.

\section{Divided powers and their coefficient categories}

\begin{proposition}[Restricted nilpotent PD tests]
\label{prop:restricted-pd-topoi}
Consider nilpotent thickenings \(U\hookrightarrow T\)
of opens of \(X/S\), endowed with divided powers on
the ideal which vanish above some finite
divided-power order. Coverings are Zariski coverings
of \(T\), and morphisms preserve the divided powers.
Let the restricted full subsite consist of tests
which locally admit an \(S\)-retraction \(T\to U\);
the retraction is not additional data.
If \(X/S\) is formally smooth, restriction to this
subsite induces an equivalence of topoi.
If \(X\) is a \(\QQ\)-scheme, forgetting divided
powers identifies these topoi with their ordinary
nilpotent-test counterparts.
\end{proposition}

\begin{proof}
Formal smoothness lifts \(U\to X\) locally across the
nilpotent immersion \(U\hookrightarrow T\).
The lift factors through the open \(U\), because the
two spaces have the same underlying topological
space. Thus every test has a covering by objects
of the full restricted subsite.
Sheaves and their descent data are therefore
recovered from that subsite: extend a sheaf by
compatible sections on such coverings; the sheaf
axiom makes the extension independent of the
covering and makes restriction and extension
mutually inverse.

If \(U\) is rational, then so is its nilpotent
thickening \(T\): every nonzero integer is a unit
modulo the nilpotent ideal, hence a unit on \(T\).
The unique possible divided powers are
\(\gamma_n(x)=x^n/n!\). They exist, preserve every
morphism of nilpotent thickenings, and are truncated
since the ideal is nilpotent. Forgetting them is
consequently an isomorphism of the specified sites.
\end{proof}

\sourceplace{5}{28--31}
The truncation and the topology above are part of the
statement. The further two-index nerve and acyclicity
assertions are proved at the precise scopes in
Section~\ref{sec:ch03-restricted-pd-tests};
Question~\ref{question:two-index-pd-nerve} records their boundaries.

The next theorem uses the full crystalline convention.
On an affine test, the ambient ring has nilpotent \(p\)
and a PD ideal \(J\) compatible with the base divided
powers, but no power of the whole ideal \(J\) is required
to vanish. Thus this convention allows more tests than
the ordinary-nilpotent subsite in the preceding proposition;
see Stacks Definition~60.5.2, Tag~\texttt{07HM}
\cite{TomeACh02StacksPDConnections2026}.

\begin{theorem}[Classical smooth PD coefficient comparison]
\label{thm:pd-quasinilpotent-comparison}
Let \((S,I,\gamma)\) be a PD base on which \(p\) is
locally nilpotent, and let \(Y/S\) be a smooth lifting
of \(X/S_0\), where \(S_0=V(I)\).
Quasi-coherent crystals on the PD crystalline site
of \(X/(S,I,\gamma)\) are equivalent to
quasi-coherent modules on \(Y\) with integrable
quasi-nilpotent connection, and to modules with the
corresponding hyper-PD stratification.
In étale coordinates, quasi-nilpotence says that
each local section is killed by all sufficiently
high mixed iterates of the commuting connection
operators. For a closed immersion into a smooth
ambient scheme, the coefficient module is on its
PD envelope.
\end{theorem}

This is Berthelot--Ogus, Theorem~6.6 and
Corollary~6.8; the latter is on p.~6.10.
Definition~4.10, Theorem~4.12 and Corollary~4.13
supply the quasi-nilpotence and hyper-PD formulation
\cite{TomeACh02BerthelotOgus1978Crystals}.
For the completed affine version, Stacks
Proposition~60.17.4 and Lemma~60.17.5, Tags
\texttt{07JH} and \texttt{07L5}, use a \(p\)-complete
module on the completed PD envelope and a
topologically quasi-nilpotent connection, under
Situation~60.5.1, Tag~\texttt{07MD}
\cite{TomeACh02StacksPDConnections2026}.
The locally \(p\)-nilpotent lifting case above
requires no additional completion.

Literal forgetting gives a restriction functor from ordinary
crystals only to PD tests whose underlying immersion is
nilpotent, such as the restricted subsite above.
A full crystalline test whose PD ideal has no vanishing
power need not be an ordinary test. The preceding theorem
classifies the full PD category under its stated convention;
it does not assert an equivalence or essential surjectivity
for the restriction to ordinary-nilpotent PD tests.
The distinction is essential to the cohomology and
Chern-class questions.

\begin{theorem}[Integral crystalline Chern vanishing]
\label{thm:pd-crystal-chern-vanishing}
Let \(k\) be perfect of characteristic \(p>0\),
\(W=W(k)\), and \(X\) a smooth \(k\)-variety.
For every finite locally free crystal \(E\) on
the PD crystalline site of \(X/W\),
\[
 c_i^{\mathrm{crys}}(E_X)=0
 \quad\text{in }H^{2i}_{\mathrm{crys}}(X/W)
 \qquad(i\geq1).
\]
No properness assumption or inversion of \(p\) is made.
\end{theorem}

This is Esnault--Shiho, Theorem~1.1, p.~2, with
the integral cohomology and finite-presentation
crystal conventions on p.~1
\cite{TomeACh02EsnaultShiho2015ChernV1}.
It is a necessary condition on a line bundle coming
from such a crystal. The unidentified coefficient
group and converse in the historical question are
kept separate in
Question~\ref{question:first-chern-converse}.

\section{Differential operators and singular support}

\begin{theorem}[Differential smoothness and ordinary operators]
\label{thm:differential-smooth-operators}
Suppose \(X/S\) is locally of finite type,
\(\Omega^1_{X/S}\) is locally projective, and the
canonical diagonal map is an isomorphism
\[
 \operatorname{Sym}_{\OO_X}\Omega^1_{X/S}
 \ \xrightarrow{\sim}\
 \bigoplus_{n\geq0}\mathcal J^n/\mathcal J^{n+1}.
\]
Then every finite principal-parts module
\(\mathcal P^n_{X/S}\) is finite locally free.
Writing
\[
 \mathcal D_{X/S}
 =\varinjlim_n
 \mathcal H\!om_{\OO_X}(\mathcal P^n_{X/S},\OO_X),
\]
with its usual composition product, ordinary
stratifications on an arbitrary \(\OO_X\)-module
are equivalent to left \(\mathcal D_{X/S}\)-actions
extending the given scalar action.
\end{theorem}

We use EGA~IV, Definition~16.10.1 and
Proposition~16.10.2, pp.~51--52, for differential
smoothness, and Proposition~16.8.4, p.~41, for
principal-parts representation \cite{TomeAEGAIV4}.
The following finite-duality argument explains the
arbitrary coefficient scope. The smooth version is
Berthelot--Ogus, Proposition~2.11, pp.~2.13--2.16;
its reverse construction uses precisely finite locally
free principal parts \cite{TomeABerthelotOgus1978}.

\begin{proof}
Finite duality is the mechanism: the locally free
principal-parts quotients identify transport maps
with actions of their duals. Composition of operators
is dual to composition of the threefold principal
parts, so associativity is precisely the cocycle
identity. The diagonal is the unit. Conversely, an associative
unital operator action yields these compatible transport
maps. Pulling the cocycle to the triple \((x,y,x)\)
makes the transport with the vertices reversed its inverse.
Thus they are the isomorphisms required in a stratification.
The finite filtration of \(\mathcal P^n\) has locally
free graded pieces \(\operatorname{Sym}^i\Omega^1\);
it is locally split, proving the asserted finite
local freeness. No finiteness of the coefficient
module is needed in this duality.
\end{proof}
Formal smoothness implies differential smoothness;
a converse or a lifting property for all infinitesimal
tests is not asserted.

\begin{theorem}[Hasse--Schmidt integrability and symbols]
\label{thm:hasse-symbol-algebra}
Let \(A\) be a \(k\)-algebra. An integral of a
derivation \(\delta\) is a sequence of \(k\)-linear
maps \(D_n:A\to A\), with \(D_0=1\), \(D_1=\delta\),
and
\[
 D_n(ab)=\sum_{i+j=n}D_i(a)D_j(b).
\]
Write \(\operatorname{IDer}_k(A)\) for the
integrable derivations. If
\(\operatorname{Der}_k(A)\) is finite projective,
the following conditions are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item The iterated-commutator symbol map
\(\theta:\operatorname{gr}\operatorname{Diff}_{A/k}
 \to(\operatorname{Sym}\Omega_{A/k})^*_{\mathrm{gr}}\)
is an isomorphism.
\item The canonical map
\(\vartheta:\Gamma_A\operatorname{IDer}_k(A)
 \to\operatorname{gr}\operatorname{Diff}_{A/k}\)
is an isomorphism.
\item Every derivation is integrable.
\end{enumerate}
Here \(\vartheta(\gamma_n(\delta))\) is the
order-\(n\) symbol of \(D_n\) for any integral of
\(\delta\). If \(\Omega_{A/k}\) is finite projective
and \(A/k\) is differentially smooth, all three
conditions hold.
\end{theorem}

This is Narváez-Macarro, Theorem~2.14 and
Corollary~2.16, pp.~3008--3009
\cite{TomeACh02Narvaez2009}.
Its integrable derivations and divided-power symbol
algebra are different data from an arbitrary
connection on a singular scheme.

\begin{definition}[Uniform finite order in a derived operator]
\label{def:derived-differential-operators}
For complexes \(M,N\) over a \(k\)-algebra \(R\),
choose a semiprojective resolution \(F\to M\) and
a semiinjective resolution \(N\to J\).
The complex of operators of order at most \(r\)
from \(F\) to \(J\) uses the same bound \(r\) in
every cochain degree, with differential
\[
 f\longmapsto d_Jf-(-1)^{|f|}fd_F.
\]
The union over finite \(r\) defines
\(\mathsf RD_{R\mid k}(M,N)\).
For endomorphism algebras we fix a compatible
differential graded algebra model. Support of a
complex means support of all its cohomology modules.
\end{definition}

These are the conventions of §§2--3 in
\cite{TomeACh02JeffriesEtAl2026DDOSuppliedV2}.
Allowing an unrelated order bound in every degree
would define a different complex.

\begin{theorem}[A compact generator on a complex affine singularity]
\label{thm:yang-supported-generator}
Let \(R=S/I\) be a reduced finite-type
\(\mathbb C\)-algebra with \(S\) smooth over
\(\mathbb C\), and put \(D=D_{S/\mathbb C}\),
\(P=R\otimes_S D\). Regard \(P\) as a right
\(D\)-module and set
\(\mathcal E=R\operatorname{End}_D(P)\), with
composition multiplication.
Then \(P\) is a compact generator of the unbounded
derived category of right \(D\)-modules with
cohomology supported on \(V(I)\).
The equivalence with derived right
\(\mathcal E\)-modules is
\[
 R\operatorname{Hom}_D(P,-),
 \qquad\text{with inverse }-\otimes_{\mathcal E}^{\mathbf L}P.
\]
Moreover \(H^0(\mathcal E)\) is canonically the
ordinary ring of differential operators of \(R\).
\end{theorem}

The generator and endomorphism description are
classical. Yang's Theorem~1.1, Convention~1.6,
and Theorem~2.10 give the stated affine,
right-module and degree-zero conventions.
His Theorem~2.2 and Corollary~2.8 are written for
bounded categories; Proposition~2.6 and
Remark~2.7 state the unbounded Morita theorem
\cite{TomeACh02Yang2022DerivedOperatorsV2}.
The unbounded generator also follows from
Gaitsgory--Rozenblyum, Proposition~4.6.4,
Lemmas~4.6.5 and 4.6.8, Corollary~4.6.9,
and the right-\(D\)-module comparison in §5.5
\cite{TomeACh02GaitsgoryRozenblyum2014CrystalsV4}.
For clarity, the following verifies the unbounded
quantifier directly.

\proofidea
Compactness comes from the regular ambient ring.
Generation is detected by derived \(I\)-torsion,
which has a finite Čech realization even for an
unbounded complex; no unbounded spectral sequence
is needed.

\begin{proof}[Classical mechanism at the unbounded scope]
The order filtration shows that the class of an
order-\(r\) operator in \(D/ID\) is killed on the
right by \(I^{r+1}\), so \(P\) has the required support.
A finite projective \(S\)-resolution of \(S/I\),
tensored with the \(S\)-flat ring \(D\), proves
compactness. If
\(R\operatorname{Hom}_D(P,M)=0\), derived adjunction
gives \(R\operatorname{Hom}_S(S/I,M)=0\).
Restriction and coinduction give the same vanishing
for every \(S/I\)-module. The finite filtration of
\(S/I^n\) then gives
\(R\operatorname{Hom}_S(S/I^n,M)=0\) for every \(n\),
hence \(R\Gamma_I(M)=0\).
For \(I\)-torsion cohomology the finite Čech
localization realization gives \(R\Gamma_I(M)=M\),
without a boundedness hypothesis. Thus \(P\) generates.
Apply the cited unbounded Morita theorem.
Precomposition fixes the right \(\mathcal E\)-action;
the degree-zero assertion is the cited classical
filtered endomorphism theorem.
\end{proof}

\begin{proposition}[The hypersurface endomorphism complex]
\label{prop:hypersurface-derived-endomorphisms}
Let \(S\) be smooth over a characteristic-zero
field \(k\), let \(D=D_{S/k}\), and let \(f\in S\)
be a non-zero-divisor. Put \(P=D/fD\) as a right
\(D\)-module. For every right \(D\)-module \(N\),
\[
 R\operatorname{Hom}_D(P,N)
 \simeq [N\xrightarrow{\cdot f}N]
\]
in degrees zero and one.
A differential graded endomorphism model of \(P\)
has terms \(D,D\oplus D,D\) in degrees \(-1,0,1\),
and differentials
\[
 a\longmapsto(fa,af),\qquad
 (\alpha,\beta)\longmapsto\alpha f-f\beta.
\]
With the composition product described below,
\[
 H^1R\operatorname{End}_D(P)=D/(fD+Df).
\]
The last expression is an additive quotient,
not a quotient algebra.
\end{proposition}

\begin{proof}
The filtration of \(D\) by order is locally split
over \(S\), with locally free graded pieces.
Thus \(D\) is left \(S\)-flat, and
\[
 K=[D\xrightarrow{-L_f}D]
\]
in degrees \(-1,0\) is a free right
\(D\)-resolution of \(P\).
The usual Hom differential on
\(\operatorname{Hom}_D(K,N)\) sends \(n\) to
\(nf\), which proves the first assertion.

In \(\operatorname{End}_D(K)\), use the following
coordinates. A degree-\(-1\) element \(a\) is
the map \(-L_a:K^0\to K^{-1}\).
A degree-zero element \((\alpha,\beta)\) acts by
\(L_\alpha\) on \(K^0\) and \(L_\beta\) on \(K^{-1}\).
A degree-one element \(c\) is \(L_c:K^{-1}\to K^0\).
The differential
\(u\mapsto d_Ku-(-1)^{|u|}ud_K\) is then exactly
\[
 a\mapsto(fa,af),\qquad
 (\alpha,\beta)\mapsto\alpha f-f\beta.
\]
The product is actual composition with these
coordinates and therefore satisfies the differential
graded algebra identities automatically.
The image in degree one is \(Df+fD\).
These choices also explain why changing the sign
of the differential in \(K\) without changing the
degree-one coordinate would reverse the second
displayed differential.
\end{proof}

\begin{example}[A nodal Ext group]
\label{ex:node-derived-ext}
Take \(S=\mathbb C[x,y]\), \(f=xy\), and
\(N=\mathbb C[x,v]\). Give \(N\) the right
\(D_{S/\mathbb C}\)-actions
\[
 x:x,\qquad \partial_x:-\partial_x,\qquad
 y:\partial_v,\qquad \partial_y:v.
\]
They satisfy the two Weyl relations and the
cross-commutations: for example
\((n\partial_x)x-(nx)\partial_x=n\).
Right multiplication by \(xy\) is \(x\partial_v\).
Since differentiation in \(v\) is surjective in
characteristic zero, its kernel is \(\mathbb C[x]\)
and its image after multiplying by \(x\) is
\(x\mathbb C[x,v]\). Thus
\[
 \operatorname{Ext}^0_D(P,N)=\mathbb C[x],\qquad
 \operatorname{Ext}^1_D(P,N)=\mathbb C[v],\qquad
 \operatorname{Ext}^j_D(P,N)=0\quad(j>1).
\]
\end{example}

\begin{theorem}[The relative derived de Rham category]
\label{thm:jiang-derived-crystals}
Let \(S\) be underived and Noetherian, and let
\(X\to Y\) be a separated finite-Tor-amplitude
morphism between underived finite-type separated
\(S\)-schemes. On the site of underived finite-type
separated \(S\)-schemes define
\[
 (X/Y)_{\mathrm{dR}}(T)=
 \Hom(T_{\mathrm{red}},X)
 \mathbin{\times_{\Hom(T_{\mathrm{red}},Y)}}
 \Hom(T,Y).
\]
Define quasi-coherent complexes on this presheaf
as the limit, with derived pullbacks, over its
test maps. This category is equivalent to the
category of modules for the intrinsic derived
differential-operator monad \(D_{X/Y}\).
For a closed immersion, it is the limit over
finite thickenings, equivalently the local
derived-complete category, and is equivalent
to the supported category by completion and torsion.
\end{theorem}

These are Jiang's Definition~6.1,
Proposition~6.2 and Theorem~6.3
\cite{TomeACh02Jiang2023}.
The test schemes and derived pullback convention
in this theorem are part of its scope.
It supplies neither an identification with
every classical module-crystal category nor an
unstated extension to spectral tests.

\begin{theorem}[Perfect supported generators in arbitrary characteristic]
\label{thm:perfect-supported-generator}
Let \(k\) be Noetherian and \(S\) Noetherian and
essentially smooth over \(k\). Let \(M\) be a
perfect \(S\)-complex with support \(V(I)\), and
fix a differential graded algebra model
\(\mathcal E_M=\mathsf RD_{S\mid k}(M,M)\).
There are equivalences
\[
 D_I(D_{S/k}\text{-}\mathrm{Mod})
 \simeq D(\mathcal E_M\text{-}\mathrm{Mod}),
 \qquad
 D_I(\mathrm{Mod}\text{-}D_{S/k})
 \simeq D(\mathrm{Mod}\text{-}\mathcal E_M),
\]
restricting to the perfect subcategories.
The left functor is
\(\mathsf RD_{S\mid k}(S,M)\otimes_{D_{S/k}}^{\mathbf L}-\);
the right functor is
\(-\otimes_{D_{S/k}}^{\mathbf L}
       \mathsf RD_{S\mid k}(M,S)\).
A Koszul complex on finitely many generators of
\(I\) is an admissible \(M\), without a regular
sequence assumption.
\end{theorem}

This is Theorem~6.3 in
\cite{TomeACh02JeffriesEtAl2026DDOSuppliedV2}.
The perfect-object hypothesis is explicit;
Counterexample~\ref{counterexample:derived-operators-unbounded}
does not remove it.

\begin{corollary}[The bounded coherent category over a regular rational base]
\label{cor:bounded-coherent-supported}
In the preceding theorem, suppose additionally
that \(k\) is regular and contains \(\QQ\).
Then the bounded derived categories of finitely
generated left, respectively right,
\(D_{S/k}\)-modules supported on \(V(I)\)
correspond to the perfect left, respectively
right, \(\mathcal E_M\)-modules.
\end{corollary}

This is Corollary~6.13 of the same source.
It uses the regular rational base and does not
assert boundedness of derived differential
operators for an arbitrary finite module over a
singular base.

\begin{theorem}[The derived Frobenius formula]
\label{thm:derived-frobenius-operators}
Let \(R\) be Noetherian and \(F\)-finite of
characteristic \(p>0\), with a perfect subfield
\(k\). Write \(R_e=R\) with map \(R_e\to R\)
given by \(r\mapsto r^{p^e}\).
If \(M\) has bounded finitely generated cohomology
and \(N\in D(R)\) is arbitrary, then
\[
 \mathsf RD_{R\mid k}(M,N)
 \simeq
 \operatorname*{hocolim}_{e}
 R\operatorname{Hom}_{R_e}(M,N).
\]
Consequently, as graded \((R,R)\)-bimodules,
\[
 H^*(\mathsf RD_{R\mid k}(M,N))
 \simeq\varinjlim_e\operatorname{Ext}^*_{R_e}(M,N).
\]
\end{theorem}

This is Theorem~7.1, with the bounded finite
source convention of paragraph~2.7, in
\cite{TomeACh02JeffriesEtAl2026DDOSuppliedV2}.
The comparison uses restricted scalars along
Frobenius and its derived Hom transition maps;
the bounded finite source condition remains
part of the assertion.

\input{chapters/ch02_ordinary_stratifying_cech}

\unresolvedpart

The questions below preserve the precise outstanding
assertions. A proved result with a different coefficient
category, base or completion does not answer them.

\begin{question}[Further criteria for cohomology and diagonal pullback]
\label{question:cohomology-base-change}
Which geometric conditions supply the completed comparison for
positive-order differential complexes, beyond the explicit criteria
in Propositions~\ref{prop:cohomology-stratification-criterion}
and~\ref{prop:ci-positive-realizations}?
The flatness-only proposal is false for actual sheaf limits,
even when the morphism is smooth and both the completed terms
and their cohomology are flat, by
Propositions~\ref{prop:ci-actual-sheaf-counterexample}
and~\ref{prop:ci-actual-sheaf-kernel}.
The finite-order stratifications survive; the obstruction is
the infinite completed comparison. The smooth affine-module
realization and the smooth order-zero quasi-coherent sheaf
case are proved in Proposition~\ref{prop:ci-positive-realizations}.
The broader singular module problem remains separate.
\end{question}

\begin{question}[The first-Chern converse]
\label{question:first-chern-converse}
The question on cote~5, scan~3 asks whether
vanishing of the displayed first Chern class
characterizes the invertible modules coming from
the indicated crystalline or stratification topos.
Its superscript, coefficient group and precise
topos remain unidentified.
Theorem~\ref{thm:pd-crystal-chern-vanishing} gives a
precise necessary condition for a finite locally
free integral PD crystal. A converse requires the
three missing choices and cannot be inferred by
switching to an ordinary crystal or an isocrystal.
\end{question}
\sourceplace{5}{3}

\input{his/infinitesimal-chern-converse.tex}

\begin{question}[Broader nilpotent and lifting-site comparisons]
\label{question:broader-nilpotent-comparison}
Determine nilpotent invariance of infinitesimal
cohomology beyond the rational ambient-completion
statement of
Proposition~\ref{prop:rational-nilpotent-cohomology},
and compare the proposed lifting sites with their
bases, coefficient classes, topologies and comparison
maps specified. Integral, torsion and rational
coefficients require separate assertions.
The fixed-base coefficient equivalence
in Proposition~\ref{prop:nilpotent-crystal-invariance}
does not by itself identify cohomology.
Weak-formal constructions belong to Chapter~13.
\end{question}

\begin{question}[Integral models of generic-fiber connections]
\label{question:integral-model-connections}
Characterize the generic-fiber connections or higher
ordinary stratifications which arise from integral
crystals, with the base, finiteness, completion and
Frobenius conditions specified.
Counterexample~\ref{ex:ch03-no-integral-lattice} excludes
unrestricted essential surjectivity.
Its remaining mixed-characteristic forms belong
to Chapter~3.
\end{question}

\begin{question}[Beyond the verified coefficient categories]
\label{question:broader-coefficient-categories}
Does an appropriate comparison extend to the proposed
arbitrary fiber categories? Which hypotheses permit
a connection-only description without smoothness?
The coherent and flat module theorem proved here
and the differential-smooth operator theorem do not
assert an equivalence for every fiber category or
for every integrable connection on a singular scheme.
\end{question}

\begin{question}[Classification of topos points]
\label{question:classification-topos-points}
Classify the points of the connection, stratification,
ordinary infinitesimal and PD topoi in the historical
comparison diagram, and determine the effect of
the comparison morphisms on those points.
Proposition~\ref{prop:ordinary-topos-points} supplies
a conservative family for the specified ordinary
site. It is not a classification of all these points
or an identification with Zariski points.
\end{question}
\sourceplace{5}{3}

\begin{question}[Scope of the two-index PD nerve]
\label{question:two-index-pd-nerve}
On the restricted PD site of
Proposition~\ref{prop:restricted-pd-topoi}, let
\(\widetilde X\) be the sheaf represented by the
trivial thickening. In simplicial degree \(a\),
take the finite ordinary diagonal neighborhoods
in \(X^{a+1}\), indexed by \(n\), and their
universal augmented PD algebras with finite
PD truncation indexed by \(m\).
The recorded assertions identify
\(\widetilde X^{a+1}\) with the filtered colimit of
these represented objects; identify slice cohomology
on a represented test with its Zariski cohomology;
and, for affine \(X\), assert positive-degree
acyclicity of \(\widetilde X^{a+1}\) and identify
degree zero with the double inverse limit over
\((n,m)\). The resulting cosimplicial ring is
then claimed to compute the site's cohomology.

Section~\ref{sec:ch03-restricted-pd-tests} supplies these
constructions and proofs with explicit hypotheses.
For separated \(X/S\),
Proposition~\ref{prop:ch03-drst-diagonal} proves the
filtered-colimit diagonal presentation, and
Theorem~\ref{thm:ch03-drst-global} gives global cohomology
using the actual inverse-limit sheaves.
Proposition~\ref{prop:ch03-drst-one-test} proves the
one-test comparison for every abelian sheaf.
For affine \(X\), Theorem~\ref{thm:ch03-drst-affine}
proves the asserted acyclicity and ordinary-limit
formula for the structure sheaf, over an arbitrary base.
The remaining question concerns extensions beyond these
specified hypotheses. No arbitrary-coefficient acyclicity
or ordinary-limit replacement for noncrystals is asserted;
Counterexample~\ref{ex:ch03-pd-sheaf-derived-limit}
shows the need for the latter distinction.
\end{question}
\sourceplace{5}{30--31}

\subsection{Assertions whose principal setting lies later}

The ordinary coefficient results in this chapter
also occur beside statements with different primary
settings. Their destinations are as follows.

Constructing the expected absolute crystal on
\(Rf_*\Omega^\bullet\) requires a cohomological comparison
and base-change theorems beyond the coefficient comparison
between two given Frobenius lifts.

The general Gauss--Manin connection, its coherent
base-change limitations, Katz's nilpotent
\(p\)-curvature theorem and the complete derived
Gauss--Manin filtration belong to Chapter~11.
The elementary complex
\([k[t]\xrightarrow{t}k[t]]\) already shows why
individual cohomology need not commute with
derived base change: its degree-zero cohomology
is zero, whereas after tensoring with \(k[t]/(t)\)
it is \(k\). The Legendre calculation above gives
the separate obstruction to ordinary stratification.
In the derived filtration formula, the relative
de Rham factor is \(A/R\); replacing it by \(A/k\)
changes the assertion.

The proposed functorial ordinary stratification on
the de Rham cohomology of every deformation of an
abelian variety, with \(F,V\)-compatibility and an
ordinarity criterion, requires a specified deformation
category and scalar twists. It remains a Chapter~11
question, with its deformation theory in Chapter~5.
The withdrawn lifting-independence and purity/gluing
extensions are retained there as questions and source
history; they are not consequences of the canonical
comparison between two already given lifts.

The integral degree-one comparison for a separately
defined weak-formal complex belongs to Chapter~13.
Its definition is not replaced here by the ordinary
infinitesimal site.

The full-faithfulness and closure questions for the
contravariant crystalline Dieudonné functor on
Barsotti--Tate groups belong to Chapter~4.
They use the PD crystalline site relative to the
canonical divided powers on \((p)\), together with
\(F,V\). The literal union of the proposed
quasisyntomic and reduced PD-torsion-free classes
and its étale-local closure are distinct assertions.

Finally, the pro-coherent differential-complex
comparison in Chapter~1 keeps its ordinary
pro-category and localization of bounded complexes.
Logarithmic infinitesimal coefficients, completed
mixed-characteristic operator algebras, convergent
isocrystals and their PD cohomology comparisons
belong to Chapter~3. Their finiteness, topology and
inversion-of-\(p\) hypotheses remain in force;
none supplies an unspecified ordinary comparison.

%% file: chapters/ch02_derived_alternative_proofs.tex
\subsection{Alternative proofs through derived crystals}
\label{subsec:ordinary-derived-alternative-proofs}

The completed-graph proof of
Theorem~\ref{thm:ordinary-coefficient-comparison} constructs
ordinary coefficients directly. There are also derived proofs
of its essential-surjectivity assertions. They use
Proposition~\ref{prop:derived-completed-stratification} and
Jiang's comparison, followed by different arguments for coherent
and flat coefficients. We give those arguments, and then the
characteristic-zero proof through Gaitsgory--Rozenblyum.
The distinction between derived and ordinary pullback is
essential throughout.

\begin{lemma}[Nilpotent reduction of derived coefficients]
\label{lem:ordinary-derived-nilpotent-reduction}
Let \(B\) be a ring, \(I\subset B\) an ideal with \(I^N=0\),
\(C=B/I\), and \(K\in D(B)\), with no boundedness hypothesis.
\begin{enumerate}
\item If \(K\otimes_B^{\mathbf L}C\in D^{\leq0}(C)\), then
\(K\in D^{\leq0}(B)\). For a ring map \(B\to B'\),
\[
 H^0(B'\otimes_B^{\mathbf L}K)
       =B'\otimes_B H^0(K).
\]
\item If \(K\otimes_B^{\mathbf L}C=P[0]\), where \(P\) is
a flat \(C\)-module, then \(K\) is a flat \(B\)-module in
degree zero. No finite-generation assumption is required.
\item If \(P\) in the preceding assertion is finite locally
free, then \(K\) is finite locally free. In particular,
\(K\otimes_B^{\mathbf L}C\simeq C^r[0]\) implies
\(K\simeq B^r[0]\).
\end{enumerate}
\end{lemma}

\begin{proof}
For every \(C\)-module \(Q\), tensor associativity gives
\[
 K\otimes_B^{\mathbf L}Q
   \simeq (K\otimes_B^{\mathbf L}C)
                         \otimes_C^{\mathbf L}Q.
\]
In the first case this lies in \(D^{\leq0}\), by right
\(t\)-exactness of derived tensor. The finite filtration
\(B\supset I\supset\cdots\supset I^N=0\) has successive
quotients which are \(C\)-modules. Its exact triangles imply
\(K=K\otimes_B^{\mathbf L}B\in D^{\leq0}(B)\).
This uses a finite filtration and does not use a truncation
below any fixed degree. Applying derived tensor by \(B'\)
to the triangle
\(\tau^{\leq-1}K\to K\to H^0(K)[0]\) proves the displayed
formula, since its first term remains in \(D^{\leq-1}\).

For the second assertion the displayed tensor product is
\((P\otimes_CQ)[0]\). Filter an arbitrary \(B\)-module
\(Q'\) by the finite sequence \(I^jQ'\). All the tensor
products of its successive quotients with \(K\) are discrete;
the exact triangles show that \(K\otimes_B^{\mathbf L}Q'\)
is discrete. Taking \(Q'=B\) makes \(K\) a module, and
varying \(Q'\) proves its flatness.

For the last assertion work locally where \(P=C^r\), and
lift a basis to obtain \(B^r\to K\). Its cokernel \(L\)
satisfies \(L/IL=0\), whence \(L=I^NL=0\). If \(H\)
is the kernel, flatness of \(K\) makes reduction of
\(0\to H\to B^r\to K\to0\) left exact. The chosen basis
therefore gives \(H/IH=0\), and again \(H=0\). Local
trivializations of \(P\) lift to open sets of \(\Spec B\),
because a nilpotent thickening has the same underlying space.
\end{proof}

\paragraph{The characteristic-free derived comparison.}
Work locally with \(S=\Spec R\), \(X=\Spec A\), where
\(R\) is Noetherian and \(A/R\) is flat and finitely
presented. Jiang's Theorem~2.1 and Remark~2.4 identify the
derived stratifying category on the intrinsic formal diagonal
nerve; his Proposition~6.2 identifies its formal terms with
derived-complete modules, equivalently with the corresponding
supported categories. His Theorem~6.3 identifies this category
with derived quasi-coherent crystals, compatibly with evaluation
on \(X\)
\cite[pp.~16--17, 32--34]{TomeACh02Jiang2023}.
The hypotheses are satisfied: the chosen map is separated,
finite type and of Tor-amplitude zero. Its iterated products
over \(R\) are ordinary products because \(A/R\) is flat.

Here a formal term with coordinate ring \(D\) and diagonal
ideal \(J\) means
\[
 \varprojlim_n D(D/J^n)
\]
with derived pullback transitions. Passing between supported
and complete modules uses local cohomology and derived
completion. It does not replace that category by modules with
uncompleted tensor pullback. This is the interpretation of
Jiang's supported pullbacks used in the comparison.

The tests in Jiang's Section~6 are classical schemes of finite
type, separated over the underived Noetherian base. His
Appendix~B, Theorem~B.5 supplies the small/big comparison in
that setting \cite[pp.~43--45]{TomeACh02Jiang2023}.
Arbitrary classical tests will be added below by
Proposition~\ref{prop:crystal-test-enlargement}.
No assertion about a category of arbitrary spectral tests is
used; the source itself separates that question in Remark~6.4.

\paragraph{Coherent coefficients: connectivity followed by \(H^0\).}
Let \(M\) be a finite ordinary stratified \(A\)-module,
with no flatness hypothesis on \(M\).
Proposition~\ref{prop:derived-completed-stratification}
gives its derived formal-diagonal data, and the preceding
comparison gives a derived crystal \(K\) with \(K_X=M[0]\).
In particular, on a finite-type affine test
\(\Spec C\hookrightarrow\Spec B\), with nilpotent kernel
\(I\) and a map \(A\to C\),
\[
 K_B\otimes_B^{\mathbf L}C
     \simeq C\otimes_A^{\mathbf L}M\in D^{\leq0}(C).
\]
Lemma~\ref{lem:ordinary-derived-nilpotent-reduction}(1)
implies \(K_B\in D^{\leq0}(B)\).
Set \(G_B=H^0(K_B)\). For every morphism of tests its
derived Cartesian isomorphism gives the ordinary isomorphism
\[
 H^0(B'\otimes_B^{\mathbf L}K_B)
       =B'\otimes_BG_B.
\]
The functoriality of truncation preserves identities and
composition. Thus the \(G_B\) form an ordinary
quasi-coherent crystal on these tests.

Its reduction is
\[
 G_B/IG_B=H^0(K_B\otimes_B^{\mathbf L}C)
                  =C\otimes_AM.
\]
Lift a finite set of generators of the right side. The
cokernel of the resulting finite free module mapping to
\(G_B\) vanishes by nilpotence of \(I\), so \(G_B\) is
finite. Since \(B\) is Noetherian it is coherent. On \(X\)
its value is \(M\). On each finite intrinsic diagonal
neighborhood, zeroth cohomology of the derived reduction of
the completed transport is its ordinary reduction. Therefore
its ordinary stratification is the prescribed one.

This proves essential surjectivity on finite-type tests.
The ordinary full-faithfulness argument already proved by
completed graphs applies unchanged. No claim has been made
that \(K_B\) itself is discrete for a nonflat coefficient.
Its negative cohomology is precisely why taking \(H^0\)
requires the preceding argument.

\paragraph{Flat coefficients: nilpotence detects flatness.}
Now let \(M\) be flat, with arbitrary rank and no generation
bound. On every finite diagonal neighborhood the pulled-back
module is flat over its coordinate ring. Its derived
pullbacks are therefore its ordinary pullbacks. These
finite-level modules, with their transports, give an object
of the formal derived category, as in
Proposition~\ref{prop:derived-completed-stratification}.
One must retain this finite-level description: for an
infinite-rank \(M\), an ordinary tensor product with a
completed ring is not being asserted to be complete.
At every affine finite level the mapping spaces between the
discrete modules have no positive homotopy groups. The
ordinary compatibility and cocycle identities consequently
supply the required coherent derived identifications.

Let \(K\) be the resulting derived crystal. On the above
test its derived reduction is the flat \(C\)-module
\(C\otimes_AM\) in degree zero.
Lemma~\ref{lem:ordinary-derived-nilpotent-reduction}(2)
makes \(K_B\) an ordinary flat \(B\)-module. All its
derived Cartesian transitions are consequently ordinary
tensor transitions. We have obtained the desired ordinary
flat crystal.

For the converse, the completed-graph argument used in
Theorem~\ref{thm:ordinary-coefficient-comparison} proves
that an existing ordinary crystal flat on \(X\) is flat
on every test. Such a crystal has derived Cartesian
transitions. The derived comparison therefore identifies
its inverse image with its prescribed formal stratification.
It also identifies coefficient morphisms: the relevant
mapping spaces of discrete modules are zero-truncated.
This proves the inverse assertions without a finite-rank
restriction. If \(M\) is finite locally free, part~(3) of
the lemma proves finite local freeness of every test value.

\paragraph{Arbitrary tests and local gluing.}
Both derived arguments initially construct the coefficients
on finite-type classical tests. Write
\(A=R[z_1,\ldots,z_d]/J\). For any test ring \(B\),
with \(I^N=0\) and a map \(A\to B/I\), lift the images of
the \(z_i\). The resulting map sends \(J\) into \(I\),
so factors through \(R[z_1,\ldots,z_d]/J^N\).
This gives a finite-type receiving thickening of \(X\).
The products and closed equalizers in
Proposition~\ref{prop:crystal-test-enlargement} compare
receivers, parallel maps and morphisms of tests. Their
pullbacks therefore give a unique ordinary extension to
arbitrary tests, on objects and morphisms.

Flatness is preserved by these pullbacks. Finite modules on
the Noetherian receivers are finitely presented; their
pullbacks are finitely presented on all tests and coherent
on Noetherian tests. Ordinary full faithfulness identifies
the constructions on overlaps and makes their cocycles
hold. Zariski gluing in \(X\) and \(S\) removes the
separatedness of the chosen affine charts from the final
statement. This completes the two alternative proofs in
the full scope of
Theorem~\ref{thm:ordinary-coefficient-comparison}.

\paragraph{A separate characteristic-zero proof.}
Let \(k\) have characteristic zero and let \(X/k\) be
locally of finite type. There is also a proof of
Corollary~\ref{cor:ordinary-coherent-field} using
Gaitsgory--Rozenblyum's derived crystals. Their
Proposition~3.4.3 applies to an eventually coconnective
DG scheme, with the local almost-finite-type convention
of their Section~3; a classical locally finite-type
scheme satisfies these hypotheses. It identifies
\[
 \operatorname{QCoh}(X_{\mathrm{dR}})
  \simeq
 \operatorname{Tot}\!\left(
   \operatorname{QCoh}(X^{\bullet+1}_{\widehat\Delta})
                    \right),
 \qquad X_{\mathrm{dR}}(T)=X(T_{\mathrm{red}}).
\]
We use the exact arXiv version~4 of the source, with
Proposition~3.4.3 on p.~29, Corollary~2.2.2 on p.~17,
and the characteristic-zero ground-field convention in
Section~0.6.1 on p.~10
\cite{TomeACh02GaitsgoryRozenblyum2014CrystalsV4}.

First, a coherent stratified module \(M\) is locally free.
After the faithfully flat extension \(k\subset\bar k\),
take a closed point \(x\) of an affine open. Its residue
field is \(\bar k\). Restricting the two factors of the
stratification to the infinitesimal neighborhood of \(x\)
and the constant point \(x\) gives compatible isomorphisms
\[
 M_x/\mathfrak m_x^{n+1}M_x
 \simeq
 (\OO_{X,x}/\mathfrak m_x^{n+1})
                   \otimes_{\bar k}M(x).
\]
Hence \(\widehat M_x\) is finite free. Faithful flatness
of Noetherian completion makes \(M_x\) free. The nonfree
locus is closed and, if nonempty on a finite-type affine
scheme over \(\bar k\), contains a closed point. It is
therefore empty, and finite local freeness descends to \(k\).
This elementary local-freeness argument itself does not
use characteristic zero; that restriction belongs to the
Gaitsgory--Rozenblyum comparison used here.

For a vector bundle all the finite-level pullbacks are
Tor-free. Its ordinary transports and cocycle give derived
formal-diagonal data, without higher coherence choices,
because the local mapping spaces are zero-truncated.
Proposition~3.4.3 supplies a derived crystal \(K\) with
value \(M\) on \(X\). For each classical test its derived
reduction is the pullback of that vector bundle.
Lemma~\ref{lem:ordinary-derived-nilpotent-reduction}(3)
therefore makes its value an ordinary vector bundle.
The Cartesian transitions are ordinary pullbacks, giving
an ordinary finite locally free crystal.

We also specify the converse, rather than infer it from
flatness of a reduction alone. For an ordinary crystal
with coherent evaluation on \(X\), nilpotence first makes
its values on Noetherian receiving tests finite, and
Proposition~\ref{prop:crystal-test-enlargement} makes its
values on all tests finitely presented. Tonini--Zhang's
Theorem~6.8(4), together with Axiom~A in their 5.2, says
that such a crystal over a locally finite-type \(k\)-scheme
has vector-bundle values
\cite[arXiv v2, pp.~13, 22, proof on p.~25]{TomeACh02ToniniZhang}.

To place it in the displayed derived category, work locally
with a closed immersion \(X\hookrightarrow Y\) into a
smooth affine \(k\)-scheme. Its values on
\(X\hookrightarrow Y_n\) are vector bundles. For a
classical finite-type affine \(T\) and a map
\(T_{\mathrm{red}}\to X\), formal smoothness lifts the
map to \(Y\). The ideal of \(X\) then maps into the
nilradical of the Noetherian ring of \(T\), so the lift
factors through some \(Y_n\). Pull back the vector
bundle there. Two lifts determine a map into a sufficiently
high neighborhood of the diagonal copy of \(X\) in
\(Y\times_kY\); the crystal identifies the two pullbacks.
The triple neighborhood gives their cocycle, and the same
construction compares morphisms of tests and of crystals.

We have thus obtained compatible vector bundles on every
classical finite-type affine test of \(X_{\mathrm{dR}}\).
Corollary~2.2.2 of Gaitsgory--Rozenblyum identifies such
derived Cartesian data with a derived crystal. Restriction
recovers the original ordinary crystal, since every
ordinary finite-type test is compared with the receiving
\(Y_n\) by its Cartesian map. The receiver argument
then recovers arbitrary classical tests as well.
Proposition~3.4.3 proves full faithfulness and the inverse
assertions. Local constructions glue by this uniqueness.

This gives the distinct characteristic-zero proof without
smoothness or reducedness of \(X\). Its coefficient
convention remains coherent evaluation on \(X\), finite
presentation on arbitrary tests, and coherence on
Noetherian tests, as in
Counterexample~\ref{ex:ordinary-all-test-coherence}.
The characteristic-free results above use Jiang's
comparison; this final argument does not extend the
ground-field scope of Gaitsgory--Rozenblyum's source.

%% file: chapters/ch02_ordinary_stratifying_cech.tex
\section[Ordinary stratifying cover]{The ordinary stratifying cover and its diagonal nerve}
\label{subsec:ch02-ordinary-stratifying-cech}

For a morphism of schemes \(X\to S\), let
\(\operatorname{Strat}(X/S)\) be the full subsite of the ordinary
nilpotent infinitesimal site whose objects \((U,T)\), with
\(U\subset X\) open and \(U\hookrightarrow T\) a nilpotent
closed immersion over \(S\), admit locally on \(T\) an
\(S\)-map \(T\to X\) extending \(U\hookrightarrow X\).
Its coverings are Zariski open coverings of \(T\).
No retraction is chosen as part of the object. Denote its sheaf
topos by \(\mathcal T\), and write \(h_T\) for the sheaf
represented by a test. In particular, \(h_X\) is represented by
\((X,X)\). This is the ordinary locally liftable site of
\cite[Section~4.2, p.~332]{TomeAGrothCrystals1968}.

\begin{proposition}[The ordinary stratifying nerve]
\label{prop:ch02-stratifying-terminal-cover}
For every morphism of schemes \(X\to S\), the map
\(h_X\to1\) in \(\mathcal T\) is an epimorphism.
For \(a,m\geq0\), let \(D_{a,m}\) be the order-\(m\)
ordinary neighborhood of the small diagonal in \(X^{a+1}_S\).
If the diagonal is not closed in the whole product, form this
neighborhood in an open neighborhood in which it is closed;
the resulting nilpotent thickening is independent of that choice.
Then
\[
 h_X^{a+1}\simeq\varinjlim_{m\geq0}h_{D_{a,m}}.
\]
The transitions \(D_{a,m}\hookrightarrow D_{a,m+1}\) are
closed immersions. The presentation is compatible with all faces
and degeneracies of the nerve.

For every abelian sheaf \(F\) on \(\mathcal T\), there is a
first-quadrant spectral sequence
\[
 E_1^{a,b}=H^b(\mathcal T/h_X^{a+1},F)
       \ \Longrightarrow\ H^{a+b}(\mathcal T,F).
\]
The first differential is the alternating sum of the cofaces.
Consequently its \(E_2^{a,b}\) term is the degree-\(a\)
cohomology of the cosimplicial groups
\(H^b(\mathcal T/h_X^{\bullet+1},F)\).
Moreover,
\[
 R\Gamma(\mathcal T/h_X^{a+1},F)
   \simeq R\!\varprojlim_m
             R\Gamma(\mathcal T/h_{D_{a,m}},F).
\]
In particular, there are natural short exact sequences
\[
\begin{split}
 0\longrightarrow\varprojlim_m{}^1
      H^{b-1}(\mathcal T/h_{D_{a,m}},F)
 &\longrightarrow H^b(\mathcal T/h_X^{a+1},F)\\
 &\longrightarrow\varprojlim_m
      H^b(\mathcal T/h_{D_{a,m}},F)\longrightarrow0,
\end{split}
\]
where negative cohomology is zero. Ordinary inverse limits of the
cohomology groups suffice only when the indicated derived-limit
term vanishes.
\end{proposition}

\begin{proof}
The defining local extension property of a test gives a local
section of \(h_X\) over it, proving the epimorphism. Smoothness
of \(X/S\) is unnecessary for this restricted site.

Here are details ensuring that the finite neighborhoods require
no additional separatedness assumption. Choose affine opens
\(V\subset S\) and \(U\subset X\) with \(U\to V\).
The opens \(U^{a+1}_V\) form an open neighborhood \(W_a\)
of the small diagonal in \(X^{a+1}_S\). Its intersection with
the diagonal is \(U\), a closed subscheme of \(U^{a+1}_V\)
by the surjectivity of the multiplication map on coordinate rings.
The diagonal is therefore closed in \(W_a\). This is also the
usual proof that a scheme diagonal is an immersion
(Stacks Project, Lemma~26.21.2, Tag~01KJ).
Let \(J_a\) be its ideal there and set
\(D_{a,m}=V(J_a^{m+1})\). Its underlying space is \(X\).
Every other such open neighborhood restricts to the whole of
\(D_{a,m}\); restriction to the intersection identifies both
constructions canonically. A vertex projection gives the retraction
\(D_{a,m}\to X\), so this is a test in the stated site.

A section of \(h_X^{a+1}\) over \((U,T)\) is a tuple of lifts
\(T\to X\) agreeing with \(U\hookrightarrow X\). Their product
map sends the underlying space into the diagonal, hence factors
through \(W_a\). It pulls \(J_a\) into the nilpotent ideal of
\(U\) in \(T\), so it factors through \(D_{a,m}\) for some
\(m\). Conversely, such a factorization is the tuple of vertex
maps. These factorizations are unique at any fixed sufficiently
large index, because the neighborhoods are subobjects of \(W_a\).
If nilpotence is specified only locally, the argument applies on
an open cover and proves the same identity of sheaves after
sheafification. This proves the colimit statement and its
injectivity. Forgetting or repeating a vertex pulls the diagonal
ideal into the diagonal ideal; it induces maps of the same order
neighborhoods. Uniqueness gives all simplicial identities.

For completeness, the descent argument does not use divided powers.
For an epimorphism \(V\to1\) in a Grothendieck topos, the
augmented complex of free abelian sheaves on \(V^{a+1}\) is
exact: after the epimorphic base change to \(V\), a section of
the cover supplies a contracting homotopy. Applying Hom into an
injective resolution of \(F\) gives a first-quadrant double
complex computing \(R\Gamma(F)\). Evaluation of that resolution
at \(V^{a+1}\) computes the cohomology of the slice topos.
Indeed, restriction to a slice has an exact left adjoint on
abelian sheaves, formed by direct sums over its sections, and
therefore preserves injectives. The vertical filtration gives
the stated spectral sequence with \(V=h_X\).

For the inverse limit, let \(F\to I^\bullet\) be an injective
resolution. The monomorphisms of representable sheaves induce
monomorphisms of their free abelian sheaves. Thus every transition
\(I^j(D_{a,m+1})\to I^j(D_{a,m})\) is surjective.
Evaluation on the colimit is the ordinary inverse limit of these
complexes. The degreewise surjective towers are acyclic for
inverse limit, so this also computes the displayed derived
inverse limit. Equivalently it is the homotopy kernel of
\(1-\mathrm{shift}\) on the product of the evaluation complexes.
The Milnor sequences are exactly
Lemma~\ref{lem:ch03-drst-telescope}, which
applies to every Grothendieck topos. This is the general
construction of Bhatt--de Jong, Construction~2.3 and Remark~2.5;
only those general topos arguments are used here.
\end{proof}

\begin{lemma}[A test and its open subtests]
\label{lem:ch02-stratifying-one-test-cohomology}
Let \((U,T)\) be a test of the ordinary stratifying site, and
let \(F\) be an abelian sheaf on the slice over \(h_T\).
Write \(F_T\) for its restriction to the Zariski open subtests.
Then naturally for every \(b\geq0\),
\[
 H^b(\mathcal T/h_T,F)=H^b(T_{\rm Zar},F_T).
\]
\end{lemma}

\begin{proof}
Restriction to open subtests preserves kernels and epimorphisms:
every covering of an open subtest is a Zariski open covering,
so the sheaf-local lifting criterion for an epimorphism is the
same on the two sites. Thus restriction is exact. If \(I\)
is injective on the slice, its restriction is flabby. Indeed,
for opens \(V\subset W\subset T\), the injection
\(\mathbb Z[h_V]\hookrightarrow\mathbb Z[h_W]\) gives a
surjection \(I(W)\to I(V)\). An injective resolution therefore
restricts to a flabby resolution, and both complexes of sections
over \(T\) agree. Flabby sheaves are acyclic for sections, which
proves the assertion.
\end{proof}

\begin{corollary}[Affine compatible coefficients]
\label{cor:ch02-stratifying-affine-cech}
Suppose \(X\) is affine, with no affineness hypothesis on \(S\).
Let \(F\) be a sheaf of modules over the structure sheaf of
\(\mathcal T\). Assume, for every \(a,m\), that
\(F_{D_{a,m}}\) is quasi-coherent and that the canonical
restriction comparison for
\(j_m:D_{a,m}\hookrightarrow D_{a,m+1}\) is an isomorphism
\[
 j_m^*F_{D_{a,m+1}}\xrightarrow{\sim} F_{D_{a,m}}.
\]
Then
\[
 H^b(\mathcal T/h_X^{a+1},F)=0\quad(b>0),\qquad
 H^0(\mathcal T/h_X^{a+1},F)
       =\varprojlim_m\Gamma(D_{a,m},F_{D_{a,m}}),
\]
and the cosimplicial abelian group on the right computes
\(R\Gamma(\mathcal T,F)\) by its alternating coface complex.
\end{corollary}

\begin{proof}
A finite order thickening of an affine scheme is affine
(Stacks Project, Lemma~37.2.3, Tag~06AD), so every
\(D_{a,m}\) is affine. One may check this in the present
finite-order case directly by filtering a quasi-coherent module
by powers of the nilpotent ideal; the quotients are pushed
forward from quasi-coherent modules on affine \(X\), hence
have zero positive cohomology. Serre's criterion gives affineness.
The preceding lemma now gives zero positive cohomology at
each finite test. On these affine schemes the canonical
pullback isomorphism identifies the transition of sections
with the quotient map of a module, hence makes it surjective.
The countable tower consequently has zero \(\varprojlim^1\).
The Milnor sequences give the displayed assertions, and the
cover spectral sequence collapses to its degree-zero row.
\end{proof}

\sourcecredit{The representable cover and formal-diagonal presentation occur
on cote~7, scan~60 (his p.~59), with the locally liftable
site explained on scan~54. The continuation on scan~61
explicitly adds both quasi-coherence and mutual induction of
the finite-neighborhood coefficients. The same distinction is
present in \cite[Section~5.1, pp.~335--337]{TomeAGrothCrystals1968}.
The sheaf nerve is a filtered colimit, while evaluation of a
coefficient on it is an inverse limit. The general derived-limit
formula above remains necessary without the stated vanishing.}

This proposition does not assert that \(h_X\) covers the full
ordinary infinitesimal site for arbitrary \(X/S\). For example,
\(\operatorname{Spec}k[t]/(t^2)\) has no retraction from its
thickening \(\operatorname{Spec}k[t]/(t^3)\): every possible
image \(t+a t^2\) has nonzero square \(t^2\). The one-point
topology cannot repair this locally. Nor are ordinary finite
neighborhoods identified here with the divided-power tests of
Propositions~\ref{prop:ch03-drst-cover}--\ref{prop:ch03-drst-one-test}.

%% file: chapters/04_crystals_cartier.tex
\chapter[Frobenius, Cartier descent and crystals]{Frobenius, Cartier descent and crystalline realizations}
\label{sec:crystals-cartier}

\noindent\textit{Methods:} Cartier cohomology; finite matrix units and horizontal projectors; divided-power Poincaré contraction; derived inverse limits and topos descent.

Frobenius turns a differential calculation in characteristic \(p\)
into a descent theorem. A finite \(p\)-basis makes the coordinate
operators into a full matrix algebra over the ring of constants.
Its constant-coefficient projector recovers horizontal sections,
including for coefficient modules of arbitrary rank. Before using
that theorem, we distinguish the scalar twist from the original
scheme and the image of relative Frobenius from its possibly larger
source ring.

Divided powers lead to a different realization. Their integral
Poincar\'e contraction replaces division by factorials, but the
coefficient category still matters: completeness, quasi-nilpotence,
coherence and flatness are separate conditions. The weighted and
restricted test sites require their own diagonal constructions and
inverse-limit arguments. The last part treats a category equipped
with an operator as a topos, and identifies the additional hypothesis
behind its direct-image formula.

The chapter has five principal conclusions. Each is followed here
by the steps that its complete argument below uses.

\subsection*{Cartier cohomology and descent}

With a \(p\)-basis, the inverse Cartier map is an isomorphism over
\(\Lambda=A[B^p]\), even if relative Frobenius has a kernel. For a
finite basis, integrable connections with zero \(p\)-curvature are
exactly descents of arbitrary modules from \(\Lambda\). The mechanism is the split monomial
complex and its finite matrix algebra
(Theorems~\ref{thm:ch03-ct-inverse-cartier} and
\ref{thm:ch03-ct-image-descent}).
\begin{enumerate}
\item Present \(B\) by \(X_i^p-a_i\). The bounded monomials give
the basis, and differentiation pairs every exponent between one
and \(p-1\) with a unit coefficient.
\item Pass from the chosen basis to the intrinsic inverse Cartier
map. The derivative of the integral polynomial
\(((X+Y)^p-X^p-Y^p)/p\) accounts for its additive defect before
cohomology.
\item Subtract the restricted-power identities for derivations
and connection operators. Integrability cancels the universal Lie
terms and proves intrinsic Frobenius semilinearity of \(p\)-curvature.
\item Use the finite Taylor projector to construct every matrix
unit. Its image is the horizontal module, and the same matrix
identities give both inverses to \(B\otimes_\Lambda M^\nabla\to M\).
\end{enumerate}

\subsection*{Local logarithms and their global obstruction}

Under the finite \(p\)-basis hypothesis, a closed one-form is locally
logarithmic exactly when its Cartier
value equals its Frobenius-pulled-back value. On a smooth proper
geometrically connected scheme over a perfect field, the global
fixed forms are \(\Pic(X)[p]\). A horizontal line module gives the
local unit; its transition functions give the global obstruction
(Corollary~\ref{cor:ch03-ct-local-logarithms} and
Theorem~\ref{thm:ch03-ct-picard-p}).
\begin{enumerate}
\item Compute the change in line \(p\)-curvature as
\(\iota(\kappa\omega-C\omega)\), keeping the reference connection
and its own \(p\)-curvature explicit.
\item Descend \((B,\dd-\omega)\). Its horizontal module is a
finite projective module of rank one, so a local generator is a
unit with logarithmic differential \(\omega\). Matrix innerness
gives a second proof.
\item Identify the unit kernel with \(\Lambda^\times\), or with
local \(p\)-th powers over a perfect field. Unique roots of the
ratios of local logarithms form the Picard cocycle.
\item Compute Cartier on two characteristic-five elliptic curves.
The resulting groups of fixed forms differ, while the independently
computed full kernel group schemes both have rank \(25\).
\end{enumerate}

\subsection*{Crystalline realizations and their coefficient boundaries}

The classical complete crystalline and rational operator comparisons
hold with their stated coefficient hypotheses. An actual torsion crystal defeats integral fullness, and
an actual noncrystal sheaf needs a derived inverse limit. A separate
rational connection has no finite stable integral lattice. The
decisive examples are
\ref{ex:ch03-pd-sheaf-derived-limit},
\ref{ex:ch03-integral-inf-pd-torsion} and
\ref{ex:ch03-no-integral-lattice}.
\begin{enumerate}
\item Impose the PD differential relations and integrate
\(t^{[n]}\dd t\) as \(t^{[n+1]}\). This contraction is integral
and continuous for the completed comparison.
\item Use actual quotient differential modules in a weighted
system. A first-order square-zero PD extension preserves the
cutoff after one shift; same-level coordinate operators need not.
\item Construct a sheaf on every weighted PD test whose tower is
\((\FF_p[t],\times t)\). A projective telescope, or exact left Kan
extension, computes its nonzero derived limit explicitly.
\item On the actual crystal \(\OO/p\), the \(p\)-th power of a
coordinate lift defines a PD endomorphism. The ordinary test
\(k[x,u]/(u^{p+1})\) forces incompatible values for that map.
\item For \(\dd+\dd t/p\), clear the bounded denominators of a
proposed finite stable submodule. An element of least \(p\)-adic
valuation contradicts stability under \(\partial_t+1/p\).
\end{enumerate}

\subsection*{Restricted sites and their cohomology}

Uniformly truncated divided-power tests with local retractions have
an affine diagonal calculation with structural coefficients over an
arbitrary base and, for separated \(X/S\), a global Zariski
hypercohomology description with those coefficients. The
crucial input is acyclicity of affine diagonal tests followed by a
surjective countable system,
as in Theorems~\ref{thm:ch03-drst-affine} and
\ref{thm:ch03-drst-global}.
\begin{enumerate}
\item Form products and equalizers using the PD-stable closure
of the required relations. Polarization converts a uniform
operation bound into ordinary nilpotence.
\item Cover the terminal sheaf by the identity test. Its higher
intersections are represented by ordinary diagonal thickenings
followed by PD envelopes and a uniform operation cutoff.
\item Restrict an injective sheaf to the open subtests. It becomes
flabby, so one-test cohomology is Zariski cohomology on that test.
\item Apply the representable telescope to the countable diagonal
system. Affineness and surjective ring transitions remove its
higher and derived-limit terms; the actual limit sheaves then
give the global formula.
\end{enumerate}

\subsection*{Operator topoi and direct images}

Objects with a map \(\alpha^*E\to\beta^*E\), including its
invertible variant, form a Grothendieck topos. A single operator
has an exact free-object construction that proves the derived
direct-image comparison. Two independent operators can fail the
underlying comparison already in degree zero
(Theorems~\ref{thm:ch03-ft-existence} and
\ref{thm:ch03-ft-single-derived},
Counterexample~\ref{ex:ch03-ft-coinduction}).
\begin{enumerate}
\item Construct a small generating family by closing bounded
sections under the required finite witnesses. Giraud's theorem
then applies to the limits, colimits and effective equivalence
relations created by the forgetful functor.
\item Orient the universal property by inverse-image functors.
The ordinary adjunction gives the direct-image mate with its
target forgetful functor on the left.
\item For one operator, identify the free abelian object with
\(\bigoplus_{n\geq0}(f^*)^n A\). Its exactness makes the
forgetful functor preserve injectives and yields the derived formula.
\item For two operators, compute coinduction from the free
one-generator monoid to the free two-generator monoid. The mate
is evaluation at one coordinate of a product and has an explicit
nonzero kernel. The group version gives the invertible example.
\end{enumerate}

\input{chapters/ch03_frobenius_geometry}
\input{chapters/ch03_cartier_connections}
\input{chapters/ch03_crystalline_boundaries}
\input{chapters/ch03_restricted_sites_topoi}

\input{chapters/ch03_stable_torsion_defect}

\unresolvedpart
\label{sec:ch03-unresolved}

\input{chapters/ch03_crystalline_open}

The global line-connection obstruction in
Proposition~\ref{prop:ch03-line-obstruction} uses the specified
characteristic-zero group
\(\mathbb H^2(F^1\Omega^\bullet)\). It does not settle the
unidentified historical Chern-class converse in
Question~\ref{question:first-chern-converse}. Likewise,
Theorem~\ref{thm:ch03-ct-picard-p} identifies the global
Cartier-fixed forms over a perfect field; a relative statement
about connections on every algebraically trivial line bundle over
an arbitrary smooth proper family requires its own hypotheses.
The Picard and Gauss--Manin discussion takes up that separate
question. No conclusion about a nonreduced Picard group scheme
is inferred from its group of rational points.

%% file: chapters/ch03_frobenius_geometry.tex
\section{Frobenius and its scalar twist}
\label{sec:ch03-frobenius-geometry}
\sourceplace{46}{11--19}

Let \(S\) have characteristic \(p>0\). We use the conventions
\[
 X^{(p/S)}=X\times_{S,F_S}S,
 \qquad F_{X/S}:X\longrightarrow X^{(p/S)},
 \qquad \operatorname{pr}_1F_{X/S}=F_X.
\]
For an \(R\)-algebra \(A\), the corresponding homomorphism is
\[
 A\otimes_{R,F_R}R\longrightarrow A,
 \qquad a\otimes r\longmapsto a^p r.
\]
Thus \(F_{X/S}\) is an \(S\)-morphism, whereas
\(\operatorname{pr}_1\) lies over \(F_S\). These constructions commute
with base change and with products. Their iteration gives
\(F^n_{X/S}:X\to X^{(p^n/S)}\).

\begin{theorem}[Classical properties of relative Frobenius]
\label{thm:ch03-frobenius-classical}
Relative Frobenius is integral, surjective and radicial, hence a
universal homeomorphism. If \(X/S\) is locally of finite presentation,
the following conditions are equivalent:
\[
 \begin{split}
 X/S\text{ is unramified}
 &\ \Longleftrightarrow\ F_{X/S}\text{ is unramified}
 \ \Longleftrightarrow\ F_{X/S}\text{ is a monomorphism},\\
 X/S\text{ is \emph{\'etale}}
 &\ \Longleftrightarrow\ F_{X/S}\text{ is \emph{\'etale}}
 \ \Longleftrightarrow\ F_{X/S}\text{ is an isomorphism}.
 \end{split}
\]
If \(X/S\) is smooth of relative dimension \(d\), then
\(F_{X/S}\) is finite locally free of rank \(p^d\), and is
faithfully flat. The base \(S\) need not be reduced.
\end{theorem}

\resultstatus{Known. The first two assertions are Houzel,
\cite[Expos\'e~XV, \S1, Proposition~2, pp.~445--447]{TomeACh03SGA5Houzel}.
For smooth relative Frobenius, see Stacks,
\cite[Lemma~50.19.5, Tag~0FW2]{TomeACh03StacksSmoothFrobenius};
its \emph{étale} localization is
\cite[Lemma~41.14.3, Tag~0EBS]{TomeACh03StacksEtaleFrobenius}.}

\proofidea
Relative differentials identify
\(\Omega^1_{X/X^{(p/S)}}\) with \(\Omega^1_{X/S}\).
Local finite presentation makes this a criterion for unramifiedness;
the converse \emph{étale} implication reduces to a finitely generated
ideal equal to the ideal generated by its \(p\)-th powers, where
Nakayama's lemma applies. For a smooth morphism, \emph{étale}
coordinates reduce the rank to the basis
\(x_1^{e_1}\cdots x_d^{e_d}\), \(0\leq e_i<p\), of a polynomial ring
over its relative Frobenius image. Surjectivity then gives faithful
flatness.

Over a perfect field \(k\), the projection
\(X^{(p/k)}\to X\) is an isomorphism of schemes, since it is a base
change of the automorphism \(F_k\). Its scalar action is still
Frobenius. The schemes need not be isomorphic over \(k\): for example,
over the perfect closure of \(\FF_5(t)\), choose an elliptic curve
with \(j\)-invariant \(t\). Its twist has invariant \(t^5\), which is
different. The existence of such a curve and invariance of \(j\)
under isomorphism are the classical statements in
\cite[III, Proposition~1.4(b)--(c), pp.~45--47]{TomeACh03Silverman2009}.
For \(k=\FF_q\), \(q=p^h\), the map \(F_X^h\) is a
\(k\)-endomorphism. The single absolute Frobenius generally is not.

For an invertible sheaf \(L\), one has
\[
 F_X^*L\simeq L^{\otimes p}.
\]
In projective space this gives
\[
 F_{\PP(E)/S}^*\OO_{\PP(E)^{(p/S)}}(1)
       \simeq\OO_{\PP(E)}(p).
\]
Relative spectra and relative projective schemes also commute with
the scalar twist. These are the constructions of
\cite[Expos\'e~XV, \S1, no.~3, pp.~448--450]{TomeACh03SGA5Houzel}:
transition functions are raised to their \(p\)-th powers, and the
homogeneous coordinate map multiplies degrees by \(p\).

\begin{counterexample}[Frobenius pullback need not preserve an injection]
\label{ex:ch03-frobenius-not-exact}
Let \(R=\FF_p[\epsilon]/(\epsilon^2)\).
The pullback of \((\epsilon)\hookrightarrow R\) along \(F_R\) is the
zero map from a nonzero free \(R\)-module of rank one to \(R\).
\end{counterexample}

\begin{proof}
Multiplication by \(\epsilon\) identifies \((\epsilon)\) with
\(R/(\epsilon)\). Since \(F_R(\epsilon)=0\), extension of scalars
along \(F_R\) identifies its source with
\(R/(F_R(\epsilon))=R\). The image of its generator under the
pulled-back inclusion is \(\epsilon^p=0\). Thus the map is zero,
whereas its domain is not.
\end{proof}

\begin{counterexample}[Invertible Frobenius without finite presentation]
\label{ex:ch03-perfect-not-etale}
The perfect ring
\[
 A=\bigcup_{n\geq0}\FF_p[t^{1/p^n}]
\]
has invertible Frobenius, but \(\Spec A\to\Spec\FF_p\) is not
\emph{étale}.
\end{counterexample}

\begin{proof}
The ring is a domain, and every element has a \(p\)-th root in the
next member of the union. Hence Frobenius is bijective. Let
\(\mathfrak m\) be the ideal generated by all \(t^{1/p^n}\).
For \(f\notin\mathfrak m\), every finite set of elements of \(A_f\)
lies in \(\FF_p(t^{1/p^N})\) for some \(N\). The element
\(t^{1/p^{N+1}}\) does not belong to this field: the indeterminate
\(t^{1/p^N}\) has no \(p\)-th root in its rational function field,
as its order at zero is one. Thus \(A_f\) is never a finitely
generated \(\FF_p\)-algebra. An \emph{étale} neighborhood of
\(\mathfrak m\) would contain a distinguished neighborhood with
finite presentation over \(\FF_p\), giving a contradiction.
\end{proof}

\subsection{The ideal of a Frobenius kernel}
\label{subsec:ch03-frobenius-kernel-ideal}

For an ideal \(I\) in characteristic \(p\), write
\[
 I^{\langle p^n\rangle}=(a^{p^n}:a\in I).
\]
We reserve \(I^m\) for an ordinary ideal power and \(I^{[m]}\) for
a divided-power filtration when one is specified.
The group construction is classical; see
\cite[Expos\'e~VII\textsubscript{A}, 4.1.3--4.1.4,
original pp.~436--438]{TomeASGA3VIIA}.
The following calculation resolves the neighborhood terminology on
scan~19.

\begin{proposition}[Frobenius kernels and ordinary neighborhoods]
\label{prop:ch03-frobenius-kernel-ideal}
Let \(G=\Spec A\) be an affine group scheme over a
characteristic-\(p\) ring \(R\), with augmentation ideal
\(I=\ker(A\to R)\), and let \(n\geq1\). Then
\[
 \ker(F^n_{G/R})=\Spec\bigl(A/I^{\langle p^n\rangle}\bigr).
\]
For \(G=\GG_{a,R}^{r}\), its coordinate ring is free over \(R\)
of rank \(p^{nr}\). For \(r\geq2\), its ideal generally differs
from \(I^{p^n}\).
\end{proposition}

\begin{proof}
The augmentation has the unit section as an \(R\)-linear splitting,
so \(A=R\oplus I\). After twisting by \(F_R^n\), its kernel is
\(I\otimes_{R,F_R^n}R\). Pullback along relative Frobenius sends
\(a\otimes r\) to \(a^{p^n}r\). The fiber over the identity is
therefore defined by exactly the displayed ideal. No flatness of
\(F_R\) is used.

For the additive group, the quotient is
\[
 R[x_1,\ldots,x_r]/(x_1^{p^n},\ldots,x_r^{p^n});
\]
its basis consists of the monomials with each exponent smaller than
\(p^n\). If \(R\ne0\) and \(r\geq2\), the monomial
\(x_1^{p^n-1}x_2\) lies in \(I^{p^n}\) and survives in this
quotient. For \(r=2\) and \(n=1\) over a field, the two quotients
have dimensions \(p^2\) and \(p(p+1)/2\), respectively: the latter
counts monomials of total degree smaller than \(p\).
\end{proof}

\input{his/frobenius-kernel-neighborhood.tex}

\begin{corollary}[Affineness when an iterate vanishes]
\label{cor:ch03-frobenius-killed-affine}
Let \(G/S\) be a group scheme in characteristic \(p\). If
\(F^n_{G/S}\) factors through the identity section, then \(G\to S\)
is affine. On each affine part of \(S\), this condition says that
every element of the augmentation ideal has zero \(p^n\)-th power.
\end{corollary}

\begin{proof}
Write \(f:G\to S\) and \(e:S\to G\). The factorization of
\(F^n_{G/S}\), followed by the projection to \(G\), gives
\(F_G^n=eF_S^nf\). Absolute Frobenius is the identity on points,
so the continuous maps underlying \(e\) and \(f\) are inverse.
A scheme morphism that is a homeomorphism onto a closed subset is
affine by \cite[Lemma~29.46.4, Tag~04DE]{TomeACh03Stacks04DE}.
Apply this to \(f\), then use
Proposition~\ref{prop:ch03-frobenius-kernel-ideal} on affine parts
of \(S\). This also proves the converse of the last assertion.
\end{proof}

Thus the elementwise condition on scan~19 is valid over an arbitrary
base of characteristic \(p\). Its identification with an ordinary
infinitesimal neighborhood requires the correction of the ideal
displayed above. The distinction already occurs for a smooth
two-dimensional additive group.

%% file: chapters/ch03_cartier_connections.tex
\section{Cartier cohomology over the image of Frobenius}
\label{sec:ch03-ct-image}
\sourceplace{93}{169--177, 215}

The local calculation behind Cartier's theorem has two ingredients.
Powers below \(p\) give a basis over the ring of constants, and
differentiation pairs all but the constant and top differential terms.
We first carry out that calculation over a general coefficient ring.
This makes the coefficient module of the Cartier map explicit, including
cases in which relative Frobenius has a nonzero kernel.

The finite field calculation is classical
\citep[Proposition~6 and \S6, pp.~197--204]{TomeACh03Cartier1958}.
The smooth relative theorem is
\citet[Theorem~7.2, pp.~200--202]{TomeAKatz1970}.
The formulation below permits an arbitrary ring of constants and, for
de Rham cohomology, an infinite \(p\)-basis. The operator algebra and
the dual tensor description of \(p\)-curvature will subsequently use
a finite \(p\)-basis.

\subsection{The coefficient rings}

Fix a prime \(p\) and a homomorphism \(A\to B\) of commutative rings
annihilated by \(p\). Whenever \(A\) occurs as a subring of \(B\), its
image is intended. Put
\begin{equation}
 \begin{gathered}
 B'=B\otimes_{A,F_A}A,\qquad i(b)=b\otimes1,\\
 F:B'\longrightarrow B,\qquad F(b\otimes a)=b^pa,\qquad
 \Lambda=\im(F)=A[B^p]\subset B .
 \end{gathered}
 \label{eq:ch03-ct-rings}
\end{equation}
The \(A\)-algebra structure on \(B'\) is \(a\mapsto1\otimes a\).
Thus \(i(a)=1\otimes a^p\), and \(i\) generally does not preserve
the displayed \(A\)-algebra structures.

For a \(B\)-module \(V\), write
\[
 F_B^*V=B\otimes_{B,F_B}V.
\]
We shall use the graded \(\Lambda\)-algebra
\begin{equation}
 E_\Lambda^\bullet
   =\Omega^\bullet_{B'/A}\otimes_{B',F}\Lambda
   =\bigwedge\nolimits_\Lambda^\bullet E_\Lambda^1 .
 \label{eq:ch03-ct-cartier-source}
\end{equation}

\begin{lemma}[Changes of coefficients]
\label{lem:ch03-ct-coefficients}
There are canonical identifications
\begin{align}
 \Omega^\bullet_{B/A}
   &\simeq\Omega^\bullet_{B/\Lambda},
       &&\text{as de Rham complexes}, \label{eq:ch03-ct-constants-complex}\\
 \Omega^1_{B'/A}
   &\simeq B'\otimes_{B,i}\Omega^1_{B/A}, \label{eq:ch03-ct-ordinary-base-change}\\
 E_\Lambda^1
   &\simeq\Lambda\otimes_{B,F_B}\Omega^1_{B/A}, \label{eq:ch03-ct-image-base-change}\\
 B\otimes_\Lambda E_\Lambda^1
   &\simeq F_B^*\Omega^1_{B/A}
    \simeq B\otimes_{B',F}\Omega^1_{B'/A}.
       \label{eq:ch03-ct-frobenius-base-change}
\end{align}
Here the \(B\)-action on \(\Lambda\) in
\eqref{eq:ch03-ct-image-base-change} is \(b\mapsto b^p\).
\end{lemma}

\begin{proof}
Every \(A\)-derivation of \(B\), with values in any \(B\)-module,
kills \(B^p\) and hence \(\Lambda\). The universal problems defining
\(\Omega^1_{B/A}\) and \(\Omega^1_{B/\Lambda}\) are therefore identical.
The induced identifications preserve exterior multiplication and the
universal derivation, which proves
\eqref{eq:ch03-ct-constants-complex} in every degree.

The square defining \(B'\) is a pushout of rings. The universal property
of differentials for that pushout gives
\eqref{eq:ch03-ct-ordinary-base-change}. Tensoring it with \(\Lambda\)
through \(F\), and then with \(B\), gives the remaining formulas.
\end{proof}

The module in \eqref{eq:ch03-ct-ordinary-base-change} is an ordinary
cotangent base change. The last line is a Frobenius pullback of a
module. These constructions have different scalar actions.
Moreover, \(E_\Lambda^\bullet\) is being used as a graded algebra:
the de Rham differential of \(B'/A\) need not descend through
\(\ker F\). The map on differentials induced by the ring homomorphism
\(F\) itself is zero, since
\(\dd(b^pa)=0\) relative to \(A\). That zero map is not the Cartier map.

\begin{definition}
\label{def:ch03-ct-p-basis}
A \(p\)-basis of \(B\) over \(\Lambda\) is a family
\((x_i)_{i\in I}\) such that the monomials
\[
 x^\alpha=\prod_{i\in I}x_i^{\alpha_i},
 \qquad 0\leq\alpha_i<p,\qquad
 \#\{i:\alpha_i\ne0\}<\infty,
\]
form a \(\Lambda\)-module basis of \(B\). All statements allowing an
infinite \(I\) use these finite-support monomials.
\end{definition}

Set \(a_i=x_i^p\in\Lambda\). The definition gives an isomorphism
\begin{equation}
 B\simeq
 \Lambda[X_i:i\in I]/(X_i^p-a_i:i\in I).
 \label{eq:ch03-ct-presentation}
\end{equation}
Indeed, monic division gives the same bounded-monomial basis on the
right side of the proposed presentation, and its images form the
specified basis of \(B\). Consequently
\begin{equation}
 \Omega^1_{B/A}=\bigoplus_{i\in I}B\,\dd x_i,\qquad
 E_\Lambda^1=\bigoplus_{i\in I}\Lambda\,\dd x_i',
 \qquad \dd x_i'=\dd i(x_i)\otimes1 .
 \label{eq:ch03-ct-differential-bases}
\end{equation}
There are coordinate derivations
\[
 D_i(x_j)=\delta_{ij},\qquad D_i(\Lambda)=0,\qquad
 [D_i,D_j]=0,\qquad D_i^p=0.
\]
The relations in \eqref{eq:ch03-ct-presentation} have zero derivative,
so these derivations are well defined. Their commutation and
\(p\)-nilpotence can be checked on the bounded monomials.

For finite \(I=\{1,\ldots,n\}\), \(B\) is finite free of rank \(p^n\)
over \(\Lambda\), and \(\operatorname{Der}_A(B)\) is free on
\(D_1,\ldots,D_n\). For infinite \(I\),
\(\Omega^1_{B/A}\) is the displayed direct sum, whereas
\[
 \operatorname{Der}_A(B)
   =\Hom_B(\Omega^1_{B/A},B)\simeq\prod_{i\in I}B .
\]
An arbitrary derivation may therefore involve infinitely many
coordinate values.

\subsection{The split de Rham calculation}

Write \(H^q_{\mathrm{dR}}(B/A)=H^q(\Omega^\bullet_{B/A})\).
The following proof works without a reducedness or Noetherian
hypothesis on \(\Lambda\).

\begin{theorem}[Cohomology of a \(p\)-basis]
\label{thm:ch03-ct-p-basis-cohomology}
If \(B\) has a \(p\)-basis \((x_i)_{i\in I}\) over \(\Lambda\), then
\begin{equation}
 H^\bullet_{\mathrm{dR}}(B/A)
 \simeq
 \bigwedge\nolimits_\Lambda^\bullet
 \left(\bigoplus_{i\in I}
       \Lambda[\,x_i^{p-1}\dd x_i\,]\right).
 \label{eq:ch03-ct-cohomology}
\end{equation}
In particular,
\[
 \ker(\dd:B\longrightarrow\Omega^1_{B/A})=\Lambda.
\]
The assertion holds for finite and infinite \(I\).
\end{theorem}

\proofidea
In one variable, every derivative coefficient between \(1\) and
\(p-1\) is a unit. The corresponding terms form contractible pairs.
Tensor products retain precisely the constant and top differential
terms, and an infinite family is handled by finite subsets.

\begin{proof}
For \(B_1=\Lambda[x]/(x^p-a)\), the de Rham complex is
\[
 \bigoplus_{e=0}^{p-1}\Lambda x^e
 \xrightarrow{\ \dd\ }
 \bigoplus_{e=0}^{p-1}\Lambda x^e\dd x,
 \qquad \dd(x^e)=e x^{e-1}\dd x .
\]
For \(1\leq e<p\), the map
\(\Lambda x^e\to\Lambda x^{e-1}\dd x\) is an isomorphism.
Each such pair is a contractible direct summand, with contracting
map \(x^{e-1}\dd x\mapsto e^{-1}x^e\).
The two remaining summands are \(\Lambda\) in degree zero and
\(\Lambda x^{p-1}\dd x\) in degree one, both with zero differential.

For finitely many variables, the presentation
\eqref{eq:ch03-ct-presentation} identifies the de Rham complex with
the tensor product over \(\Lambda\) of these one-variable complexes.
Distributing their direct-sum decompositions, every term containing
a contractible factor is contractible. The remaining terms have
zero differential and are generated by exterior products of
\(x_i^{p-1}\dd x_i\). Their multiplication gives
\eqref{eq:ch03-ct-cohomology}. This is an explicit splitting of
complexes; no flatness assumption is needed to invoke a separate
Künneth theorem. In characteristic two the algebra is still exterior:
the square of each one-form is zero by the definition of exterior
powers.

For arbitrary \(I\), let \(J\) range over finite subsets and put
\(B_J=\Lambda[x_j:j\in J]\). Every polynomial coefficient and every
differential form has finite support, so
\[
 \Omega^\bullet_{B/\Lambda}
   =\varinjlim_J\Omega^\bullet_{B_J/\Lambda}.
\]
Filtered colimits of modules are exact. Taking cohomology of this
identity and applying the finite calculation proves the assertion.
Its degree-zero part is the stated kernel.
\end{proof}

\subsection{The canonical inverse Cartier map}

The generators in \eqref{eq:ch03-ct-cohomology} depend on a chosen
basis. The isomorphism itself has an intrinsic description.

\begin{theorem}[Inverse Cartier through the image ring]
\label{thm:ch03-ct-inverse-cartier}
Under the \(p\)-basis hypothesis, there is a canonical graded
\(\Lambda\)-algebra isomorphism
\begin{equation}
 C^{-1}:E_\Lambda^\bullet
       \xrightarrow{\ \sim\ }H^\bullet_{\mathrm{dR}}(B/A).
 \label{eq:ch03-ct-inverse-cartier}
\end{equation}
It is determined in degrees zero and one by
\[
 b\otimes a\longmapsto[ab^p],
 \qquad
 \dd i(b)\otimes1\longmapsto[\,b^{p-1}\dd b\,].
\]
The first rule factors through \(\Lambda\). The construction is
independent of a \(p\)-basis.
\end{theorem}

\begin{proof}
For \(b\in B\), the form \(b^{p-1}\dd b\) is closed. Put
\(q(b)=[b^{p-1}\dd b]\). Multiplication gives
\[
 q(bc)=b^p q(c)+c^p q(b).
\]
For additivity, use the integral polynomial
\[
 Q_p(X,Y)=
 \frac{(X+Y)^p-X^p-Y^p}{p}
 =\sum_{j=1}^{p-1}\frac{\binom pj}{p}X^jY^{p-j}
 \in\ZZ[X,Y].
\]
Its derivative, reduced modulo \(p\), gives
\begin{equation}
 \begin{split}
 &(b+c)^{p-1}\dd(b+c)
       -b^{p-1}\dd b-c^{p-1}\dd c\\
 &\hspace{35mm}=\dd Q_p(b,c).
 \end{split}
 \label{eq:ch03-ct-additive-defect}
\end{equation}
Thus \(q\) is additive. It vanishes on \(A\) and satisfies the
Frobenius Leibniz rule above.

Equivalently,
\[
 \delta:B'\longrightarrow H^1_{\mathrm{dR}}(B/A),
 \qquad
 \delta(b\otimes a)=a\,q(b),
\]
is an \(A\)-derivation when the \(B'\)-action on the target is
through \(F\). The tensor relation is respected because
\(q(ab)=a^p q(b)\) for \(a\in A\).
The universal property of differentials therefore yields a
\(\Lambda\)-linear map \(E_\Lambda^1\to H^1_{\mathrm{dR}}(B/A)\).
Exterior multiplication extends it to a graded map as in
\eqref{eq:ch03-ct-inverse-cartier}; its degree-one images have
square zero, also in characteristic two.

With a \(p\)-basis, the map takes \(\dd x_i'\) to
\([x_i^{p-1}\dd x_i]\). These are the bases in
\eqref{eq:ch03-ct-differential-bases} and
\eqref{eq:ch03-ct-cohomology}, so the map is an isomorphism.
The basis has proved bijectivity of a construction defined without it.
\end{proof}

The cohomological construction and the exact correction
\eqref{eq:ch03-ct-additive-defect} also occur in
\citet[Theorem~7.2, especially (7.2.9)--(7.2.10),
pp.~200--201]{TomeAKatz1970}.
Here they have been expressed with the source
\(E_\Lambda^\bullet\), allowing a noninjective map \(B'\to B\).

Let \(Z^\bullet\) denote closed forms. Quotienting by exact forms
and applying the inverse of \eqref{eq:ch03-ct-inverse-cartier}
defines
\[
 C:Z^\bullet\longrightarrow E_\Lambda^\bullet .
\]
It is multiplicative, and its kernel is exactly the exact forms.
Indeed, exact forms form an ideal in \(Z^\bullet\), since for
closed \(z\) one has
\((\dd\beta)\wedge z=\dd(\beta\wedge z)\).
For a unit \(u\in B^\times\),
\begin{equation}
 C(\dd\log u)
   =\frac{\dd i(u)}{i(u)}\otimes1,
 \qquad \dd\log u=u^{-1}\dd u .
 \label{eq:ch03-ct-log-rule}
\end{equation}
To verify the formula, apply \(C^{-1}\): its right side maps to
\(u^{-p}[u^{p-1}\dd u]=[\dd\log u]\).

A chosen \(p\)-basis also gives a multiplicative section of the
quotient map from cycles to cohomology: send \(\dd x_i'\) to
\(x_i^{p-1}\dd x_i\) and
extend by exterior multiplication. This selected section need not
satisfy that representative rule for every \(b\in B\) simultaneously.
For example, over \(\FF_2\), the rules for \(x\) and \(x+1\) would
send the equal differentials \(\dd i(x)=\dd i(x+1)\) to the unequal
forms \(x\dd x\) and \((x+1)\dd x\).
Their difference is the exact form \(\dd x\).
More generally \eqref{eq:ch03-ct-additive-defect} gives the defect
before passage to cohomology. It does not prevent the
basis-dependent multiplicative section just constructed.

\input{his/cartier-image-target.tex}

\subsection{Localization, functoriality, and the nilpotent boundary}

\begin{lemma}
\label{lem:ch03-ct-nil-kernel}
Every \(z\in\ker(F:B'\to B)\) satisfies \(z^p=0\).
Consequently \(F\) is injective if \(B'\) is reduced.
\end{lemma}

\begin{proof}
Writing \(z=\sum_j b_j\otimes a_j\), the tensor relations give
\[
 z^p=\sum_j b_j^p\otimes a_j^p
     =\sum_j b_j^pa_j\otimes1=i(F(z)).
\]
\end{proof}

This is an elementwise assertion. For
\[
 B=\FF_p[\epsilon_1,\ldots,\epsilon_p]/
       (\epsilon_1^p,\ldots,\epsilon_p^p),
\]
the Frobenius kernel contains every \(\epsilon_i\), and
\(\epsilon_1\cdots\epsilon_p\ne0\). Its ordinary \(p\)-th ideal
power is therefore nonzero. With infinitely many such variables
there is no uniform bound on the ordinary powers of the ideal,
although every element has \(p\)-th power zero.

\begin{counterexample}[Universal openness and reducedness]
\label{ex:ch03-ct-nonreduced}
Let \(A=\FF_p\) and \(B=\FF_p[\epsilon]/(\epsilon^p)\).
The morphism \(\Spec B\to\Spec\FF_p\) is finite free and
universally open, but
\[
 B'=\FF_p[\epsilon']/(\epsilon'^p)
\]
is nonreduced. Relative Frobenius has kernel \((\epsilon')\)
and image \(\Lambda=\FF_p\).
\end{counterexample}

\begin{proof}
The basis \(1,\epsilon,\ldots,\epsilon^{p-1}\) proves finite
freeness. After base change to any \(\FF_p\)-algebra \(R\),
the map
\(\Spec R[\epsilon]/(\epsilon^p)\to\Spec R\) is a homeomorphism:
the nilpotent ideal \((\epsilon)\) lies in every prime, and the
quotient is \(R\). It is therefore an open map after every base
change.

The element \(\epsilon\) is a \(p\)-basis over \(\Lambda=\FF_p\).
The cohomology calculation gives
\[
 H^0_{\mathrm{dR}}(B/\FF_p)=\FF_p,\qquad
 H^1_{\mathrm{dR}}(B/\FF_p)
    =\FF_p[\,\epsilon^{p-1}\dd\epsilon\,].
\]
On the other hand,
\(\Omega^1_{B'/\FF_p}=B'\dd\epsilon'\) has dimension \(p\),
whereas \(E_\Lambda^1=\FF_p\dd\epsilon'\) has dimension one.
Thus \(\Omega^1_{B'/\FF_p}\) itself is too large to be the
Cartier source in this example. Also \(\epsilon'\) vanishes in
\(\Lambda\) while its differential survives in \(E_\Lambda^1\);
the differential of \(B'/\FF_p\) does not descend to that quotient.
\end{proof}

\begin{proposition}[The common space and naturality]
\label{prop:ch03-ct-localization}
Assume the \(p\)-basis hypothesis. The map
\(\Spec B\to\Spec\Lambda\) is a universal homeomorphism. For
\(b\in B\),
\[
 B_b=B_{b^p},\qquad A[(B_b)^p]=\Lambda_{b^p}.
\]
The \(p\)-basis calculation and the canonical inverse Cartier map
commute with these localizations. They are also natural for every
commutative square of characteristic-\(p\) base and total rings.
\end{proposition}

\begin{proof}
For a prime \(\mathfrak q\) of \(\Lambda\), its unique prime
above it in \(B\) is
\[
 \mathfrak q_B=\{b\in B:b^p\in\mathfrak q\}.
\]
Frobenius additivity makes this an ideal; the primality of
\(\mathfrak q\) makes it prime. Its contraction is \(\mathfrak q\),
and any prime above \(\mathfrak q\) must have this description.
Basic opens correspond by
\(D_B(b)\leftrightarrow D_\Lambda(b^p)\), proving the
homeomorphism.

The same argument works after every base change \(\Lambda\to R\).
Indeed, the bounded monomials make \(B\) free over \(\Lambda\)
with \(1\) among its basis vectors, so
\(R\to R\otimes_\Lambda B\) is injective; the \(p\)-th power of
every element of \(R\otimes_\Lambda B\) lies in \(R\).
This proves universality.

Inverting \(b\) is equivalent to inverting \(b^p\), and the
\(p\)-th powers in \(B_b\) generate exactly \(\Lambda_{b^p}\)
together with \(A\). The bounded basis remains a basis after
this localization. The differential modules, the split complexes,
and the formula for \(C^{-1}\) all localize accordingly.

A commutative square \(A\to B\), \(\widetilde A\to\widetilde B\)
induces \(B'\to\widetilde B'\), \(b\otimes a\mapsto
\widetilde b\otimes\widetilde a\), compatible with the Frobenius
maps and their image rings. The induced differential and
cohomology maps commute with the defining scalar and degree-one
formulas for \(C^{-1}\), hence with the entire graded map.
Where both inverse Cartier maps are isomorphisms, their inverses
commute as well.
\end{proof}

Naturality here concerns the induced maps on differentials and
cohomology. It does not assert that every base change preserves a
\(p\)-basis, or that tensor product with an arbitrary algebra
commutes with cohomology.

For a smooth morphism in characteristic \(p\), relative Frobenius
is locally finite faithfully flat. In an étale coordinate chart
this follows from
\[
 A[x_1',\ldots,x_n']\longrightarrow A[x_1,\ldots,x_n],
 \qquad x_i'\longmapsto x_i^p,
\]
whose bounded monomials form a basis, and from the Cartesian
Frobenius square for an étale map. Thus \(B'\to B\) is injective
in the smooth setting and identifies \(B'\) with \(\Lambda\).
There is no reduced-base hypothesis in this argument.
Theorem~\ref{thm:ch03-ct-inverse-cartier} then sheafifies to the
usual smooth relative Cartier isomorphism
\begin{equation}
 \Omega^\bullet_{X^{(p/S)}/S}
   \xrightarrow{\ \sim\ }
 \mathcal H^\bullet(F_{X/S,*}\Omega^\bullet_{X/S}).
 \label{eq:ch03-ct-smooth-cartier}
\end{equation}
The top-degree coefficient functional associated with this map
will be used for the trace and pairings in
Chapter~\ref{sec:cartier-trace-pairing}.

\section{Connections and the restricted-power defect}
\label{sec:ch03-ct-p-curvature}
\sourceplace{93}{175, 215}

For the operator and tensor statements in this section, fix a finite
\(p\)-basis \(x_1,\ldots,x_n\) over \(\Lambda\). The coefficient
module \(M\) is an arbitrary \(B\)-module. No finite-generation or
local-freeness condition on \(M\) is imposed.

An \(A\)-connection is an additive map
\[
 \nabla:M\longrightarrow M\otimes_B\Omega^1_{B/A},
 \qquad
 \nabla(bm)=b\nabla(m)+m\otimes\dd b.
\]
For \(\xi\in T_{B/A}:=\operatorname{Der}_A(B)\), contraction
gives an \(A\)-linear operator \(\nabla_\xi\) satisfying
\[
 [\nabla_\xi,b]=\xi(b).
\]
Here and below a scalar also denotes its multiplication operator.
The curvature is
\begin{equation}
 R_\nabla(\xi,\eta)
   =[\nabla_\xi,\nabla_\eta]-\nabla_{[\xi,\eta]}.
 \label{eq:ch03-ct-curvature}
\end{equation}
The connection is integrable, or flat, when this curvature is zero.
Thus an integrable connection gives a Lie-algebra representation of
\(T_{B/A}\) by operators satisfying the Leibniz rule.

\subsection{The classical operator identities}

We use the following identities at their full ring-theoretic scope.
Let \(R\) be a commutative characteristic-\(p\) ring, let
\(\delta\) be a derivation, and let \(R[T;\delta]\) be the Ore
algebra with relation \(Tr-rT=\delta(r)\). Then
\begin{align}
 (aT)^p
   &=a^pT^p+(a\delta)^{p-1}(a)T, \label{eq:ch03-ct-scaled-ore}\\
 (T+c)^p
   &=T^p+c^p+\delta^{p-1}(c). \label{eq:ch03-ct-shifted-ore}
\end{align}

The correction coefficient in \eqref{eq:ch03-ct-scaled-ore}
can also be written
\[
 (a\delta)^{p-1}(a)
   =-a\,\delta^{p-1}(a^{p-1}).
\]
The scaled formula is the Hochschild--Deligne identity; see
\citet[formula~(43), p.~203]{TomeACh03Cartier1958} and
\citet[Proposition~5.3, pp.~192--193]{TomeAKatz1970},
with the sign corrected as in \citet{TomeACh03KatzErratum}.
The general associative-ring form in that proposition applies
because the elements
\((\operatorname{ad}T)^j(a)=\delta^j(a)\) commute.

The shifted formula is the commutative-ring operator identity in
\citet[corollary to Proposition~4, p.~6-06]{TomeACh03Seshadri1959}.
Its abstract Ore form can be seen by extending \(\delta\) to \(R[z]\)
with \(\delta(z)=0\), and letting \(T\) act as \(\delta+z\).
This action is faithful, since \(T^j(1)=z^j\).
Applying the operator identity to \(z+c\) and to \(z\) gives
\eqref{eq:ch03-ct-shifted-ore}.
We will also use Hochschild's derivation identity
\begin{equation}
 \delta^{p-1}(u^{p-1}\delta u)
   =-(\delta u)^p+u^{p-1}\delta^p u,
 \label{eq:ch03-ct-hochschild}
\end{equation}
which is stated for arbitrary commutative rings in
\citet[Lemma~2, pp.~6-04--6-05]{TomeACh03Seshadri1959}.

In an arbitrary associative ring annihilated by \(p\), Jacobson's
identity has the form
\begin{equation}
 (u+v)^p=u^p+v^p+\sum_{j=1}^{p-1}s_j(u,v),
 \label{eq:ch03-ct-jacobson}
\end{equation}
where the \(s_j\) are universal Lie polynomials, characterized by
\[
 j\,s_j(u,v)
   =[t^{j-1}]
       \bigl(\operatorname{ad}(tu+v)\bigr)^{p-1}(u).
\]
The brackets on the right mean coefficient extraction in a central
indeterminate \(t\). This full associative-ring statement is
\citet[Lemma~2, pp.~199--200]{TomeACh03Cartier1958};
see also \citet[Proposition~4, pp.~6-05--6-06]
{TomeACh03Seshadri1959}.
Because each \(s_j\) is a Lie polynomial, every Lie-algebra
homomorphism preserves it.

\subsection{Intrinsic \(p\)-curvature}

The binomial Leibniz formula shows that \(\xi^p\), the \(p\)-fold
composition of a derivation with itself, is again a derivation.
We write \(\xi^{[p]}=\xi^p\) for this restricted power.
It is generally not \(B\)-linear in \(\xi\):
\eqref{eq:ch03-ct-scaled-ore} gives
\[
 (a\xi)^{[p]}
   =a^p\xi^{[p]}+(a\xi)^{p-1}(a)\xi.
\]
For example, on \(k[x]\),
\(\partial_x^{[p]}=0\) while
\((x\partial_x)^{[p]}=x\partial_x\), as is seen on every monomial.

\begin{definition}
\label{def:ch03-ct-p-curvature}
For a connection \(\nabla\), its \(p\)-curvature on \(\xi\) is
\begin{equation}
 \psi_\nabla(\xi)
    =\nabla_\xi^p-\nabla_{\xi^{[p]}}.
 \label{eq:ch03-ct-p-curvature-definition}
\end{equation}
\end{definition}

The correction term in
\eqref{eq:ch03-ct-p-curvature-definition} compares the two
restricted-power operations: composition of operators on \(M\)
and restricted powers of derivations on \(B\).

\begin{theorem}[Linearity and commutation of \(p\)-curvature]
\label{thm:ch03-ct-intrinsic-p-curvature}
Let \(M\) be any \(B\)-module with an integrable \(A\)-connection.
Then \(\psi_\nabla(\xi)\) is a \(B\)-linear endomorphism, and
\begin{equation}
 \psi_\nabla(\xi+\eta)
    =\psi_\nabla(\xi)+\psi_\nabla(\eta),\qquad
 \psi_\nabla(a\xi)=a^p\psi_\nabla(\xi).
 \label{eq:ch03-ct-p-linearity}
\end{equation}
Moreover,
\begin{equation}
 [\psi_\nabla(\xi),\nabla_\eta]=0,\qquad
 [\psi_\nabla(\xi),\psi_\nabla(\eta)]=0
 \label{eq:ch03-ct-horizontal-commutation}
\end{equation}
for every \(\xi,\eta\).
Thus the \(p\)-curvature values are horizontal endomorphisms and
commute with one another.
\end{theorem}

\proofidea
The connection respects Lie brackets. Universal restricted-power
identities can therefore be applied once to derivations and once
to connection operators. Their lower-order Lie terms agree and
cancel.

\begin{proof}
In any associative characteristic-\(p\) ring,
\[
 (\operatorname{ad}U)^p=\operatorname{ad}(U^p);
\]
left and right multiplication by \(U\) commute, so this is the
binomial formula. Consequently
\[
 [\nabla_\xi^p,b]=\xi^p(b)
       =[\nabla_{\xi^{[p]}},b].
\]
Their difference is \(B\)-linear.

Apply \eqref{eq:ch03-ct-jacobson} to \(\xi,\eta\) and to
\(\nabla_\xi,\nabla_\eta\).
Integrability carries each \(s_j(\xi,\eta)\) to
\(s_j(\nabla_\xi,\nabla_\eta)\). Subtracting the two identities
proves additivity.

For \(a\in B\), set \(h=(a\xi)^{p-1}(a)\).
The scaled Ore identity, applied to the Leibniz operator
\(\nabla_\xi\), gives
\[
 (a\nabla_\xi)^p=a^p\nabla_\xi^p+h\nabla_\xi.
\]
The same identity for the derivation gives
\((a\xi)^p=a^p\xi^p+h\xi\).
Since contraction is \(B\)-linear in the derivation, subtracting
the two formulas proves the second equality in
\eqref{eq:ch03-ct-p-linearity}.

Finally, integrability and the identity for adjoint operators give
\[
 [\nabla_\xi^p,\nabla_\eta]
   =(\operatorname{ad}\nabla_\xi)^p(\nabla_\eta)
   =\nabla_{(\operatorname{ad}\xi)^p(\eta)}
   =\nabla_{[\xi^{[p]},\eta]}.
\]
Subtracting
\([\nabla_{\xi^{[p]}},\nabla_\eta]\) proves the first commutation
identity. It implies that \(\psi_\nabla(\xi)\) commutes both with
\(\nabla_\eta^p\) and with \(\nabla_{\eta^{[p]}}\), proving the second.
\end{proof}

For smooth relative schemes and arbitrary quasi-coherent modules,
these are the classical assertions of
\citet[Proposition~5.2, pp.~191--194]{TomeAKatz1970}.
The proof above uses only the displayed algebraic hypotheses, so
also applies in the present image-ring setting.

The \(p\)-linearity in \eqref{eq:ch03-ct-p-linearity} yields a
\(B\)-linear map
\begin{equation}
 F_B^*T_{B/A}\longrightarrow\End_B(M),
 \qquad b\otimes\xi\longmapsto b\,\psi_\nabla(\xi).
 \label{eq:ch03-ct-linearized-p-curvature}
\end{equation}
Since the \(p\)-basis is finite, \(T_{B/A}\) is finite free and
dual to \(\Omega^1_{B/A}\). We may therefore write
\begin{equation}
 \begin{split}
 \psi_\nabla
 &\in F_B^*\Omega^1_{B/A}\otimes_B\End_B(M)\\
 &\simeq
 \bigl(B\otimes_{B',F}\Omega^1_{B'/A}\bigr)
       \otimes_B\End_B(M).
 \end{split}
 \label{eq:ch03-ct-curvature-target}
\end{equation}
If \((\dd x_i)^{[p]}\) denotes the image of
\(1\otimes\dd x_i\) in \(F_B^*\Omega^1_{B/A}\), then
\begin{equation}
 \psi_\nabla
   =\sum_{i=1}^n(\dd x_i)^{[p]}\otimes\nabla_{D_i}^p,
 \qquad
 \psi_\nabla\left(\sum_i a_iD_i\right)
   =\sum_i a_i^p\nabla_{D_i}^p .
 \label{eq:ch03-ct-coordinate-p-curvature}
\end{equation}
Here \(D_i^{[p]}=0\). In particular,
\begin{equation}
 \psi_\nabla=0
 \quad\Longleftrightarrow\quad
 \nabla_{D_i}^p=0\ \text{for every }i .
 \label{eq:ch03-ct-coordinate-test}
\end{equation}

The superscript on \((\dd x_i)^{[p]}\) denotes Frobenius pullback,
not an ordinary tensor power. For example, over \(\FF_2[x,y]\),
\[
 (\dd x+\dd y)^{[2]}
     =(\dd x)^{[2]}+(\dd y)^{[2]},
\]
whereas in the ordinary tensor square the difference between
\((\dd x+\dd y)\otimes(\dd x+\dd y)\) and
\(\dd x\otimes\dd x+\dd y\otimes\dd y\) is the nonzero element
\[
 \dd x\otimes\dd y+\dd y\otimes\dd x.
\]
The infinite-basis limitation on
\eqref{eq:ch03-ct-curvature-target} will be made explicit in
Section~\ref{subsec:ch03-ct-infinite-boundary}.

\subsection{Changing a connection}

\begin{proposition}[The affine space of connections]
\label{prop:ch03-ct-connection-affine}
Once a connection \(\nabla_0\) on a line bundle \(L\) is given,
every other connection is uniquely \(\nabla_0+\omega\), with
\(\omega\in\Omega^1_{B/A}\). Their curvatures satisfy
\begin{equation}
 R_{\nabla_0+\omega}=R_{\nabla_0}+\dd\omega.
 \label{eq:ch03-ct-line-curvature-change}
\end{equation}
Thus a flat reference connection identifies flat line connections
with the additive torsor of closed one-forms.

For a vector bundle \(V\) and an
\(\End_B(V)\)-valued one-form \(\eta\),
\begin{equation}
 R_{\nabla+\eta}
   =R_\nabla+\dd_\nabla\eta+\eta\wedge\eta .
 \label{eq:ch03-ct-matrix-curvature-change}
\end{equation}
The last term is defined by
\[
 (\eta\wedge\eta)(\xi,\zeta)
      =[\eta(\xi),\eta(\zeta)].
\]
\end{proposition}

\begin{proof}
The Leibniz terms cancel in the difference of two connections,
making the difference \(B\)-linear.
For an invertible module,
\(\Hom_B(L,L\otimes_B\Omega^1_{B/A})\simeq\Omega^1_{B/A}\).
In a local frame, a line connection is \(\dd+\alpha\).
Its curvature is \(\dd\alpha\), since
\(\alpha\wedge\alpha=0\), which proves
\eqref{eq:ch03-ct-line-curvature-change}.

In higher rank, expand the commutator of
\(\nabla_\xi+\eta(\xi)\) and
\(\nabla_\zeta+\eta(\zeta)\), then subtract the operator at
\([\xi,\zeta]\). The terms linear in \(\eta\) are
\[
 (\dd_\nabla\eta)(\xi,\zeta)
  =[\nabla_\xi,\eta(\zeta)]
    -[\nabla_\zeta,\eta(\xi)]-\eta([\xi,\zeta]),
\]
and the quadratic term is the displayed commutator. This proves
\eqref{eq:ch03-ct-matrix-curvature-change}. In a frame with
connection matrix \(A\), the linear term is
\(\dd\eta+A\wedge\eta+\eta\wedge A\).
No division by two occurs, so the formula has the same meaning in
characteristic two.
\end{proof}

\input{his/cartier-curvature-target.tex}

\section{Matrix operators and Frobenius descent}
\label{sec:ch03-ct-matrix-descent}
\sourceplace{93}{174--177, 215}

The coordinate test detects zero \(p\)-curvature. The corresponding
operator algebra explains why that condition produces descent and
gives an explicit inverse to pullback. This is the matrix method
appearing in the proof of
\citet[Theorem~1, pp.~6-08--6-09]{TomeACh03Seshadri1959}.
We give it over the arbitrary coefficient ring \(\Lambda\).

\subsection{The full matrix algebra}

Continue to assume \(I=\{1,\ldots,n\}\), and put \(q=p^n\).
Let \(\mathscr D_0\) be the associative \(\Lambda\)-algebra with
generators \(X_i,T_i\), \(1\leq i\leq n\), and relations
\begin{equation}
 \begin{gathered}
 [X_i,X_j]=[T_i,T_j]=0,\qquad [T_i,X_j]=\delta_{ij},\\
 X_i^p=a_i,\qquad T_i^p=0 .
 \end{gathered}
 \label{eq:ch03-ct-operator-algebra}
\end{equation}

\begin{theorem}[The finite \(p\)-basis operator algebra]
\label{thm:ch03-ct-matrix-algebra}
Multiplication by \(x_i\) and differentiation by \(D_i\) induce
an isomorphism
\begin{equation}
 \mathscr D_0
   \xrightarrow{\ \sim\ }\End_\Lambda(B)
   \simeq\operatorname{Mat}_{q}(\Lambda).
 \label{eq:ch03-ct-full-matrix-algebra}
\end{equation}
\end{theorem}

\proofidea
A finite Taylor operator extracts the coefficient of the constant
monomial. Composing that projector with multiplication and
differentiation gives every matrix unit.

\begin{proof}
The proposed operators satisfy
\eqref{eq:ch03-ct-operator-algebra}, giving a homomorphism
\(\rho:\mathscr D_0\to\End_\Lambda(B)\).
Moving every \(T_i\) to the right of every \(X_j\), then reducing
\(p\)-th powers, shows that the \(q^2\) elements
\[
 X^\alpha T^\beta,\qquad
 0\leq\alpha_i,\beta_i<p,
\]
span \(\mathscr D_0\) over \(\Lambda\).

Inside \(\mathscr D_0\), define
\begin{equation}
 P_i=\sum_{j=0}^{p-1}\frac{(-1)^j}{j!}X_i^jT_i^j,\qquad
 P=\prod_{i=1}^nP_i,\qquad
 E_{\alpha\beta}=\frac{1}{\beta!}X^\alpha P T^\beta,
 \label{eq:ch03-ct-matrix-units}
\end{equation}
where \(\beta!=\prod_i\beta_i!\). These factorials are units in
every characteristic-\(p\) ring. On a bounded monomial in one
variable,
\[
 \rho(P_i)(x_i^e)
   =\left(\sum_{j=0}^e(-1)^j\binom ej\right)x_i^e
   =
   \begin{cases}
     1,&e=0,\\
     0,&1\leq e<p.
   \end{cases}
\]
It follows that \(\rho(P)\) extracts the constant coefficient.
Consequently
\begin{equation}
 \rho(E_{\alpha\beta})(x^\gamma)
      =\delta_{\beta\gamma}x^\alpha.
 \label{eq:ch03-ct-matrix-unit-action}
\end{equation}
Thus \(\rho\) is surjective.

The spanning normal words give a surjection
\(\Lambda^{q^2}\to\mathscr D_0\). Composing with \(\rho\)
gives a surjection onto the free module
\(\End_\Lambda(B)\) of the same rank \(q^2\).
A surjective map between finite free modules of equal rank over a
commutative ring is invertible: choose a right inverse and take
determinants. Hence the composite is injective, which forces
\(\rho\) to be injective as well.
\end{proof}

After this identification the elements \(E_{\alpha\beta}\)
satisfy all matrix-unit relations inside \(\mathscr D_0\).
In particular,
\[
 \sum_\alpha E_{\alpha\alpha}=1,\qquad
 E_{\alpha\beta}E_{\gamma\delta}
     =\delta_{\beta\gamma}E_{\alpha\delta}.
\]
The endomorphism \(P=E_{00}\) will be the horizontal projector.

\subsection{Descent for arbitrary modules}

\begin{theorem}[Descent over the constants ring]
\label{thm:ch03-ct-image-descent}
The functor
\begin{equation}
 N\longmapsto
 \left(B\otimes_\Lambda N,\nabla^{\mathrm{can}}\right),
 \qquad
 \nabla^{\mathrm{can}}(b\otimes n)
       =(1\otimes n)\otimes\dd b,
 \label{eq:ch03-ct-image-pullback}
\end{equation}
is an equivalence from all \(\Lambda\)-modules to all \(B\)-modules
with integrable \(A\)-connection and zero \(p\)-curvature.
Its inverse is the module of horizontal elements.
\end{theorem}

\begin{proof}
The canonical connection in
\eqref{eq:ch03-ct-image-pullback} is integrable.
Its operator on a derivation \(\xi\) acts by
\(\xi\otimes1\), so its \(p\)-th power is
\(\xi^{[p]}\otimes1\). Its \(p\)-curvature is zero.

Conversely, let \(M\) have an integrable connection with zero
\(p\)-curvature, and write \(N_i=\nabla_{D_i}\).
The relations
\[
 [N_i,N_j]=0,\qquad [N_i,x_j]=\delta_{ij},\qquad N_i^p=0
\]
make \(M\) a \(\mathscr D_0\)-module. Apply the operators in
\eqref{eq:ch03-ct-matrix-units} to \(M\), using \(X_i=x_i\)
and \(T_i=N_i\). Then
\begin{equation}
 N:=PM=\bigcap_i\ker N_i=M^\nabla .
 \label{eq:ch03-ct-horizontal-projector}
\end{equation}
Indeed, \(T_iP=0\) in \(\mathscr D_0\), while \(Pm=m\) if
every \(T_i\) kills \(m\).

Multiplication gives
\[
 \mu:B\otimes_\Lambda N\longrightarrow M,\qquad
 b\otimes n\longmapsto bn.
\]
Its inverse is the finite Taylor expression
\begin{equation}
 m\longmapsto
 \sum_{0\leq\alpha_i<p}
 x^\alpha\otimes\frac{1}{\alpha!}P N_1^{\alpha_1}
                                     \cdots N_n^{\alpha_n}m.
 \label{eq:ch03-ct-finite-taylor}
\end{equation}
Composing with \(\mu\) gives
\(\sum_\alpha E_{\alpha\alpha}m=m\).
For the other composition, expand
\(b=\sum_\gamma b_\gamma x^\gamma\) with
\(b_\gamma\in\Lambda\), and take \(n\in N\).
The Leibniz rule gives
\[
 \frac{1}{\alpha!}P N^\alpha(bn)=b_\alpha n.
\]
Thus \eqref{eq:ch03-ct-finite-taylor} sends \(bn\) back to
\(b\otimes n\). It follows that \(\mu\) is an isomorphism.
Since \(N\) is horizontal, this isomorphism respects the
canonical connection.

For a \(\Lambda\)-module \(N\), the bounded-monomial expansion
also shows that the horizontal elements of \(B\otimes_\Lambda N\)
are exactly \(1\otimes N\): each positive exponent is detected
by a coordinate derivative with an invertible coefficient.
Finally, a horizontal \(B\)-linear map preserves horizontal
elements, and its restriction determines the whole map through
\(\mu\). Conversely, every \(\Lambda\)-linear map extends by
\(B\)-linearity to a horizontal map. This proves the equivalence.
\end{proof}

The proof also gives a second explanation of
\eqref{eq:ch03-ct-coordinate-test}. If an integrable connection
has \(N_i^p=0\) for the coordinate operators, the same
\(\mathscr D_0\)-action and Taylor formula express it as a
canonical pullback. Its \(p\)-curvature therefore vanishes on
every derivation. No assumption that \(M\) is free or finitely
generated enters either argument.

\begin{theorem}[Smooth Cartier descent]
\label{thm:ch03-ct-smooth-descent}
Let \(f:X\to S\) be smooth in characteristic \(p\), and let
\(F=F_{X/S}:X\to X^{(p/S)}\).
Pullback with its canonical connection is an equivalence
\[
 \operatorname{QCoh}(X^{(p/S)})
 \xrightarrow{\ \sim\ }
 \left\{\begin{array}{c}
  \text{quasi-coherent modules on }X\\
  \text{with integrable relative connection}\\
  \text{and zero }p\text{-curvature}
 \end{array}\right\}.
\]
The inverse sends a connection to its sheaf of horizontal
sections, regarded as an \(\OO_{X^{(p/S)}}\)-module.
\end{theorem}

This is \citet[Theorem~5.1, pp.~190--191]
{TomeAKatz1970}, at its stated arbitrary quasi-coherent scope.
It also follows from the preceding proof: in an étale coordinate
chart, \(B'\) identifies with \(\Lambda\) and the bounded
monomials give the finite \(p\)-basis.
Formula~\eqref{eq:ch03-ct-finite-taylor} proves the assertion
locally. The horizontal sheaf is intrinsic, and the multiplication
map \(F^*(\mathcal E^\nabla)\to\mathcal E\) is intrinsic, so these
local inverses glue. On an affine chart the horizontal module is
the image of a \(\Lambda\)-linear projector, and its construction
commutes with localization; hence it is quasi-coherent.

This is descent through one relative Frobenius. Iterating such
descents requires compatible further data; this theorem alone
does not supply an ordinary stratification.

\begin{remark}[Fixed-level operators]
\label{rem:ch03-ct-fixed-level-operators}
Fix \(m\geq0\), and let \(X\to S\) be a smooth morphism of
\(\ZZ_{(p)}\)-schemes. For any \(\OO_X\)-module \(E\), a left
\(\mathcal D^{(m)}_{X/S}\)-action extending its scalar action is
equivalent to an \(m\)-PD-stratification: compatible isomorphisms
\[
 \epsilon_n:\mathcal P^n_{X/S,(m)}\otimes_{\OO_X}E
       \xrightarrow{\sim}
       E\otimes_{\OO_X}\mathcal P^n_{X/S,(m)}
       \qquad(n\geq0),
\]
normalized at order zero and satisfying the cocycle condition.
Here \(\mathcal P^n_{X/S,(m)}\) denotes the order-\(n\), level-\(m\)
partial-PD principal parts; its right scalar structure is used
in the source tensor product and its left structure in the target.
Horizontal maps are precisely the
\(\mathcal D^{(m)}_{X/S}\)-linear maps
\cite[Definition~2.3.1 and Proposition~2.3.2,
pp.~221--223]{TomeACh03Berthelot1996}.
The equivalence uses finite locally free duality between principal
parts and finite-order operators; associativity becomes the
stratification cocycle.
There is no finiteness, flatness or quasi-nilpotence hypothesis on
\(E\) in this assertion. The level \(m\) is fixed, but all finite
orders \(n\) occur. This datum uses partial-PD diagonal envelopes
and must be distinguished from an ordinary stratification.
When \(p\) is locally nilpotent on the base, quasi-nilpotence is
the additional condition for extension to the untruncated
level-\(m\) PD envelope
\cite[Proposition~2.3.7 and the following definitions,
pp.~226--227]{TomeACh03Berthelot1996}.
\end{remark}

\subsection{What changes for an infinite \(p\)-basis}
\label{subsec:ch03-ct-infinite-boundary}

The infinite-basis cohomology theorem uses filtered colimits of
finite-support forms. The full matrix-algebra and tensor
arguments above use finite duality and a finite projector.
Two examples show why those conclusions require their separate
hypotheses.

First, let
\[
 B=\FF_p[x_1,x_2,\ldots],\qquad
 \Lambda=\FF_p[x_1^p,x_2^p,\ldots].
\]
The algebra generated by all multiplication operators \(x_i\)
and all coordinate derivatives \(D_i\), using finite sums and
finite words, is a proper subalgebra of \(\End_\Lambda(B)\).
Indeed, let \(Q:B\to\Lambda\subset B\) extract the coefficient of
the constant bounded monomial. Any finite expression in the
generators uses only finitely many indices and therefore commutes
with multiplication by some unused \(x_j\).
But
\[
 Q(x_j)=0,\qquad x_jQ(1)=x_j\ne0.
\]
Thus \(Q\) is not in that operator algebra.

Second, put
\[
 M=\bigoplus_{i\geq1}B e_i,\qquad
 \nabla(e_i)=e_i\otimes\dd x_i.
\]
This defines a connection, since every section of \(M\) has finite
support. It is integrable: on each summand the connection form is
the closed form \(\dd x_i\).
The operator at \(D_j\) is \(D_j\) on coefficients plus the
projection onto \(B e_j\). The two operators commute, and
\(D_j^p=0\), so
\[
 \psi_\nabla(D_j)
      =\text{projection onto }B e_j .
\]
Every one of these endomorphisms is nonzero.
An element of
\[
 F_B^*\Omega^1_{B/\FF_p}\otimes_B\End_B(M)
   =\left(\bigoplus_{i\geq1}B(\dd x_i)^{[p]}\right)
         \otimes_B\End_B(M)
\]
has only finitely many coordinate components.
It cannot represent this \(p\)-curvature.
The semilinear map from derivations still makes sense, but the
finite-rank dual tensor description
\eqref{eq:ch03-ct-curvature-target} cannot be used without its
finiteness hypothesis.

\section{Line connections and logarithmic differentials}
\label{sec:ch03-ct-logarithms}
\sourceplace{93}{174--177, 215}

The Cartier operator compares two contributions to the
\(p\)-curvature of a line connection: a Frobenius power of its
connection form and a term coming from repeated differentiation.
Their equality is the local logarithmic condition.

\subsection{Cartier coefficients and change of \(p\)-curvature}

\begin{lemma}[The coefficient formula]
\label{lem:ch03-ct-cartier-coefficients}
If \(\omega=\sum_i c_i\dd x_i\) is closed, then
\(D_i^{p-1}(c_i)\in\Lambda\), and
\begin{equation}
 C\omega=-\sum_iD_i^{p-1}(c_i)\,\dd x_i'.
 \label{eq:ch03-ct-cartier-coefficients}
\end{equation}
This assertion also holds for an infinite \(p\)-basis, with
finite-support forms.
\end{lemma}

\begin{proof}
Closedness says \(D_jc_i=D_ic_j\). Therefore
\[
 D_jD_i^{p-1}c_i=
 \begin{cases}
  D_i^pc_i,&j=i,\\
  D_i^{p-1}D_jc_i=D_i^pc_j,&j\ne i,
 \end{cases}
\]
and both expressions vanish. The kernel statement in
Theorem~\ref{thm:ch03-ct-p-basis-cohomology} puts
\(D_i^{p-1}c_i\) in \(\Lambda\).

By the same theorem, write
\[
 \omega=\dd f+\sum_i\lambda_i x_i^{p-1}\dd x_i,
 \qquad \lambda_i\in\Lambda,
\]
with finitely many nonzero \(\lambda_i\).
Applying \(D_i^{p-1}\) to the \(i\)-th coefficient kills the
contribution \(D_if\), because \(D_i^p=0\), and gives
\((p-1)!\lambda_i=-\lambda_i\) on the other term.
The identity \((p-1)!=-1\) holds in \(\FF_p\), including \(p=2\).
Since \(C\omega=\sum_i\lambda_i\dd x_i'\), the result follows.
\end{proof}

Define an additive Frobenius-semilinear map
\begin{equation}
 \kappa:\Omega^1_{B/A}\longrightarrow E_\Lambda^1,\qquad
 \kappa(b\,\dd c)=b^p\,\dd i(c)\otimes1.
 \label{eq:ch03-ct-kappa}
\end{equation}
It is the map \(\omega\mapsto1\otimes\omega\) under
\eqref{eq:ch03-ct-image-base-change}, so is intrinsic.
In coordinates,
\[
 \kappa\left(\sum_i c_i\dd x_i\right)
      =\sum_i c_i^p\dd x_i'.
\]
Let
\[
 \iota:E_\Lambda^1\longrightarrow
       B\otimes_\Lambda E_\Lambda^1
       \simeq F_B^*\Omega^1_{B/A}
\]
be scalar extension, and write
\(\omega^{[p]}=\iota(\kappa\omega)\).
The map \(\iota\) is injective: \(E_\Lambda^1\) is free and
\(\Lambda\subset B\).

\begin{theorem}[Variation for a flat line connection]
\label{thm:ch03-ct-line-variation}
Assume the \(p\)-basis is finite. Let \(L\) be an invertible
\(B\)-module, let \(\nabla_0\) be a flat connection on \(L\),
and let \(\omega\) be closed.
Using \(\End_B(L)=B\), the \(p\)-curvatures satisfy
\begin{equation}
 \psi_{\nabla_0+\omega}-\psi_{\nabla_0}
       =\iota(\kappa\omega-C\omega)
       =\omega^{[p]}-\iota(C\omega).
 \label{eq:ch03-ct-line-variation}
\end{equation}
For every \(\xi\in T_{B/A}\), the scalar difference is
\begin{equation}
 \begin{split}
 \psi_{\nabla_0+\omega}(\xi)-\psi_{\nabla_0}(\xi)
  ={}&\omega(\xi)^p+\xi^{p-1}\bigl(\omega(\xi)\bigr)\\
    &-\omega(\xi^{[p]}).
 \end{split}
 \label{eq:ch03-ct-line-evaluation}
\end{equation}
No vanishing assumption on \(\psi_{\nabla_0}\) is required.
\end{theorem}

\begin{proof}
The new connection is flat by
\eqref{eq:ch03-ct-line-curvature-change}.
Write \(\omega=\sum_i c_i\dd x_i\).
The shifted Ore identity applied to \((\nabla_0)_{D_i}\)
gives
\[
 \psi_{\nabla_0+\omega}(D_i)-\psi_{\nabla_0}(D_i)
       =c_i^p+D_i^{p-1}c_i .
\]
There is no correction at \(D_i^{[p]}\), since this derivation
is zero. Formula~\eqref{eq:ch03-ct-cartier-coefficients}
identifies these coefficients with those of
\(\iota(\kappa\omega-C\omega)\).
The intrinsic \(p\)-linearity in
Theorem~\ref{thm:ch03-ct-intrinsic-p-curvature} extends the
equality from the coordinate derivations to every derivation,
proving \eqref{eq:ch03-ct-line-variation}.

For the direct evaluation formula, apply
\eqref{eq:ch03-ct-shifted-ore} to
\((\nabla_0)_\xi\) and the scalar \(\omega(\xi)\).
The change in the operator at \(\xi^{[p]}\) is
\(\omega(\xi^{[p]})\). Subtracting it gives
\eqref{eq:ch03-ct-line-evaluation}.
\end{proof}

Combining the two formulas yields the restricted Cartier identity
\begin{equation}
 \left\langle\iota(C\omega),1\otimes\xi\right\rangle
   =\omega(\xi^{[p]})
          -\xi^{p-1}\bigl(\omega(\xi)\bigr),
 \label{eq:ch03-ct-restricted-cartier}
\end{equation}
where the pairing is with \(F_B^*T_{B/A}\).
This equality also has a direct differential proof.
Write
\(\omega=\dd f+\sum_i\lambda_i x_i^{p-1}\dd x_i\)
as in Lemma~\ref{lem:ch03-ct-cartier-coefficients}.
The right side vanishes on \(\dd f\).
On the \(i\)-th remaining summand,
\eqref{eq:ch03-ct-hochschild}, applied to \(u=x_i\) and
\(\delta=\xi\), gives
\[
 \lambda_i\left(
 x_i^{p-1}\xi^p(x_i)
 -\xi^{p-1}\bigl(x_i^{p-1}\xi(x_i)\bigr)\right)
       =\lambda_i\,\xi(x_i)^p.
\]
The coefficients \(\lambda_i\) are killed by \(\xi\).
Summing gives exactly the left side of
\eqref{eq:ch03-ct-restricted-cartier}.
This is the ring-theoretic form of the classical evaluation
formula
\citep[(29), p.~200]{TomeACh03Cartier1958}
\citep[Proposition~3, p.~6-05]{TomeACh03Seshadri1959}.

On a smooth scheme over a perfect field \(k\), one may identify
the scalar twist and use the absolute Cartier operator
\(C_{\mathrm{abs}}\) on closed one-forms.
It satisfies
\[
 C_{\mathrm{abs}}(b^p\omega)=b\,C_{\mathrm{abs}}(\omega),
 \qquad
 C_{\mathrm{abs}}(\lambda\omega)
      =\lambda^{1/p}C_{\mathrm{abs}}(\omega)
      \quad(\lambda\in k).
\]
Here \(\Lambda=B^p\) on a reduced affine chart, so the coefficients
of \(C\omega\) have unique \(p\)-th roots in \(B\).
Taking those roots is precisely the passage from \(C\omega\)
to \(C_{\mathrm{abs}}\omega\).
Accordingly \eqref{eq:ch03-ct-restricted-cartier} becomes
\begin{equation}
 \bigl(C_{\mathrm{abs}}\omega(\xi)\bigr)^p
     =\omega(\xi^{[p]})
           -\xi^{p-1}\bigl(\omega(\xi)\bigr).
 \label{eq:ch03-ct-absolute-restricted}
\end{equation}
Over a general coefficient ring the formulation with
\(\kappa\), \(E_\Lambda^1\), and \(\iota\) avoids taking roots.

If \(\psi_{\nabla_0}=0\), equation
\eqref{eq:ch03-ct-line-variation} gives
\[
 \psi_{\nabla_0+\omega}=0
       \quad\Longleftrightarrow\quad C\omega=\kappa\omega.
\]
The reference hypothesis is needed.
The choice \(\omega=0\) always satisfies the Cartier equation
and leaves any nonzero reference \(p\)-curvature unchanged.

\subsection{Local logarithms by descent}

\begin{corollary}[The local logarithmic criterion]
\label{cor:ch03-ct-local-logarithms}
Assume a finite \(p\)-basis over \(\Lambda\).
A one-form \(\omega\) is locally of the form
\(\dd\log v\), with \(v\) a unit, if and only if
\begin{equation}
 \dd\omega=0,\qquad C\omega=\kappa\omega.
 \label{eq:ch03-ct-logarithmic-condition}
\end{equation}
Locality may be taken on \(\Spec\Lambda\), equivalently on the
common topological space of \(\Spec B\).
\end{corollary}

\proofidea
The connection \(\dd-\omega\) has zero curvature and
\(p\)-curvature exactly under
\eqref{eq:ch03-ct-logarithmic-condition}. Its horizontal module
descends to an invertible \(\Lambda\)-module. A local generator
pulls back to a generator of \(B\), hence to a unit.

\begin{proof}
If \(\omega=\dd\log v\), it is closed. Equation
\eqref{eq:ch03-ct-log-rule} gives
\[
 C\omega=v^{-p}\dd i(v)\otimes1=\kappa\omega.
\]

Conversely, put the connection \(\nabla=\dd-\omega\) on \(B\).
It is flat by closedness, and
Theorem~\ref{thm:ch03-ct-line-variation}, with reference \(\dd\),
gives zero \(p\)-curvature.
Let \(N=B^\nabla\). By
Theorem~\ref{thm:ch03-ct-image-descent},
\[
 B\otimes_\Lambda N\simeq B .
\]
Moreover \(N=PB\) for the corresponding horizontal projector,
so \(N\) is a direct summand of the finite free \(\Lambda\)-module
\(B\). It is therefore finite projective.

For a prime \(\mathfrak q\) of \(\Lambda\), reduce the displayed
isomorphism modulo \(\mathfrak q\).
The algebra \(B\otimes_\Lambda k(\mathfrak q)\) has
\(k(\mathfrak q)\)-dimension \(p^n\). Hence
\[
 p^n\dim_{k(\mathfrak q)}
       (N\otimes_\Lambda k(\mathfrak q))=p^n.
\]
Thus \(N\) has rank one everywhere and is locally free of rank
one. On an open where \(N\) is generated by \(v\), the
multiplication isomorphism \(B\otimes_\Lambda N\simeq B\)
sends \(1\otimes v\) to \(v\). It is an isomorphism of free
rank-one \(B\)-modules, so \(v\) is a unit.
Horizontality says \(\dd v-v\omega=0\), giving
\(\omega=\dd\log v\).
\end{proof}

For the convention \(\nabla=\dd+\omega\), a horizontal unit
\(u\) instead satisfies
\[
 \omega=-\dd\log u=\dd\log(u^{-1}).
\]
The positive logarithm is the inverse of that horizontal
generator.

\begin{proposition}[The relative unit kernel]
\label{prop:ch03-ct-unit-kernel}
Under the \(p\)-basis hypothesis,
\begin{equation}
 \ker\bigl(\dd\log:B^\times\to\Omega^1_{B/A}\bigr)
      =\Lambda^\times.
 \label{eq:ch03-ct-unit-kernel}
\end{equation}
This kernel assertion permits an infinite \(p\)-basis.
With a finite \(p\)-basis, on the common topological space there
is an exact sequence of sheaves of abelian groups
\begin{equation}
 1\longrightarrow\OO_\Lambda^\times
  \longrightarrow\OO_B^\times
  \xrightarrow{\ \dd\log\ }\nu_\Lambda^1
  \longrightarrow0,
 \qquad
 \nu_\Lambda^1=\{\omega:\dd\omega=0,\ C\omega=\kappa\omega\}.
 \label{eq:ch03-ct-relative-log-sequence}
\end{equation}
\end{proposition}

\begin{proof}
For a unit \(u\), the condition \(\dd\log u=0\) is equivalent
to \(\dd u=0\), hence to \(u\in\Lambda\).
Its inverse also has zero differential, so belongs to
\(\Lambda\). This proves the kernel identity.
It commutes with localization. The local logarithmic criterion
proves the sheaf surjectivity in the finite-basis case.
\end{proof}

\input{his/cartier-local-logarithms.tex}

\subsection{The matrix-innerness proof}

There is another proof of the local logarithmic criterion.
It explains the use of the full endomorphism algebra in
\citet[Proposition~5 and Theorem~1, pp.~6-07--6-10]
{TomeACh03Seshadri1959}.

\begin{lemma}[Innerness over a local coefficient ring]
\label{lem:ch03-ct-innerness}
Let \(R\) be a commutative local ring and \(V\) a finite free
\(R\)-module of positive rank. Every unital \(R\)-algebra
endomorphism of \(\End_R(V)\) is conjugation by an automorphism
of \(V\).
\end{lemma}

\begin{proof}
Choose matrix units \(e_{ij}\), and let \(\Phi\) be the
endomorphism. The images of the diagonal idempotents decompose
\[
 V=\bigoplus_i V_i,\qquad V_i=\Phi(e_{ii})V.
\]
Each \(V_i\) is finite projective and hence free over the local
ring. The maps \(\Phi(e_{ij})\) identify all the \(V_i\).
If \(r=\rank V\) and their common rank is \(s\), then
\(rs=r\), so \(s=1\).
Choose a basis vector \(v_1\) of \(V_1\), and set
\(v_i=\Phi(e_{i1})v_1\).
These vectors form a basis of \(V\), and
\(\Phi(e_{ij})v_\ell=\delta_{j\ell}v_i\).
The change-of-basis matrix therefore conjugates every \(e_{ij}\)
to \(\Phi(e_{ij})\), proving the claim.
\end{proof}

To apply the lemma, localize \(\Lambda\), write
\(\omega=\sum_i c_i\dd x_i\), and assume
\eqref{eq:ch03-ct-logarithmic-condition}.
Closedness and
\eqref{eq:ch03-ct-cartier-coefficients} give
\[
 D_i(c_j)=D_j(c_i),\qquad
 c_i^p+D_i^{p-1}(c_i)=0.
\]
The operators \(D_i-c_i\), together with multiplication by the
\(x_i\), satisfy all the defining relations
\eqref{eq:ch03-ct-operator-algebra}.
They therefore define a \(\Lambda\)-algebra endomorphism
\[
 \Phi:\End_\Lambda(B)\longrightarrow\End_\Lambda(B),
 \qquad
 \Phi(b)=b,\qquad\Phi(D_i)=D_i-c_i.
\]
By Lemma~\ref{lem:ch03-ct-innerness},
\(\Phi(Q)=SQS^{-1}\) for some
\(S\in\operatorname{Aut}_\Lambda(B)\).
Since \(\Phi\) fixes all multiplication operators, \(S\)
commutes with them and is \(B\)-linear.
Thus \(S\) is multiplication by a unit \(v\in B^\times\).
Comparing the conjugates of \(D_i\),
\[
 D_i-c_i=vD_iv^{-1}
          =D_i-v^{-1}D_i(v),
\]
gives \(c_i=v^{-1}D_i(v)\), hence \(\omega=\dd\log v\).
Localizing at each prime of \(\Lambda\), and then shrinking to a
basic open on which \(v\), its inverse, and these finitely many
equalities are defined, proves the Zariski-local assertion.
The projector proof and this conjugation proof express the same
local line module in two different ways.

\subsection{Rational logarithms and normal unit kernels}
\label{subsec:ch03-ct-rational-normal}

We now specialize to a perfect ground field \(k\).
The relative constants then admit a useful field description.

\begin{lemma}
\label{lem:ch03-ct-field-constants}
For every field extension \(K/k\) in characteristic \(p\),
with \(k\) perfect,
\[
 \ker(\dd:K\to\Omega^1_{K/k})=K^p.
\]
Consequently \(\dd\log f=0\) in \(\Omega^1_{K/k}\) if and only
if \(f\in K^{\times p}\).
\end{lemma}

\begin{proof}
Perfectness gives \(k\subset K^p\), so derivations over \(k\)
and over \(K^p\) are the same. Extend a \(p\)-independent family
maximally. The subalgebra generated by such a family over \(K^p\)
is a field: every nonzero element \(u\) in it has \(u^p\in K^p\),
and \(u^{-1}=u^{p-1}/u^p\) belongs to the same subalgebra.
If this field were smaller than \(K\), adjoining any element
outside it would have degree \(p\), since that element's
\(p\)-th power is already in \(K^p\). This would enlarge the
\(p\)-independent family, a contradiction.
The maximal family is therefore a \(p\)-basis of \(K\) over
\(K^p\), possibly infinite.
The degree-zero calculation in
Theorem~\ref{thm:ch03-ct-p-basis-cohomology} gives the result.
\end{proof}

\begin{proposition}[The rational logarithmic quotient]
\label{prop:ch03-ct-rational-kernel}
Let \(R\) be a local ring of a smooth integral \(k\)-scheme,
where \(k\) is perfect, and let \(K=\operatorname{Frac}(R)\).
Then
\begin{equation}
 \ker\left[
 K^\times\xrightarrow{\ \dd\log\ }
       \Omega^1_{K/k}/\Omega^1_{R/k}
 \right]=K^{\times p}R^\times.
 \label{eq:ch03-ct-rational-kernel}
\end{equation}
Equivalently, \(\dd\log\) induces an injection
\[
 K^\times/(K^{\times p}R^\times)
       \hookrightarrow\Omega^1_{K/k}/\Omega^1_{R/k}.
\]
\end{proposition}

\begin{proof}
Smoothness makes \(\Omega^1_{R/k}\) and its exterior powers
locally free, so they embed in their generic fibers.
Suppose \(\omega=\dd\log f\) belongs to \(\Omega^1_{R/k}\).
It is closed: \(\dd\omega\) vanishes in
\(\Omega^2_{K/k}\), hence already in \(\Omega^2_{R/k}\).

Consider \(\nabla=\dd-\omega\) on \(R\).
After extension to \(K\), the element \(f\) is a horizontal
basis vector. The connection is therefore isomorphic there to
the canonical connection, whose \(p\)-curvature is zero.
For every \(k\)-derivation of \(R\), its \(p\)-curvature is a
scalar in \(R\); that scalar vanishes in \(K\) and hence in \(R\).
Thus the connection on \(R\) is flat with zero \(p\)-curvature.

The smooth local logarithmic criterion now gives units locally
on \(\Spec R\) with logarithmic differential \(\omega\).
An open neighborhood of the closed point of a local spectrum
contains \(D(g)\) with \(g\) outside the maximal ideal.
Such a \(g\) is a unit, so \(D(g)=\Spec R\).
There is therefore a unit \(v\in R^\times\) with
\(\omega=\dd\log v\).
Lemma~\ref{lem:ch03-ct-field-constants} gives
\(f/v\in K^{\times p}\).

Conversely, \(\dd\log(h^pv)=\dd\log v\) is regular for
\(h\in K^\times\) and \(v\in R^\times\).
\end{proof}

\begin{proposition}[Units on a normal integral scheme]
\label{prop:ch03-ct-normal-unit-kernel}
Let \(X\) be a normal integral scheme over a perfect field \(k\).
The logarithmic differential induces an injection of sheaves
\begin{equation}
 \OO_X^\times/\OO_X^{\times p}
          \hookrightarrow\Omega^1_{X/k}.
 \label{eq:ch03-ct-normal-unit-injection}
\end{equation}
\end{proposition}

\begin{proof}
Work in a normal local domain \(R\) of \(X\), with fraction
field \(K\), and suppose \(u\in R^\times\) has
\(\dd\log u=0\) in the ordinary Kähler module.
Its image in \(\Omega^1_{K/k}\) is zero.
By Lemma~\ref{lem:ch03-ct-field-constants}, \(u=v^p\) for some
\(v\in K^\times\).
The equations
\[
 v^p-u=0,\qquad (v^{-1})^p-u^{-1}=0
\]
show that both \(v\) and \(v^{-1}\) are integral over \(R\).
Normality puts both in \(R\), so \(v\) is a unit.
The converse is immediate, and the local kernel calculation
gives the sheaf injection.
\end{proof}

The proof of \eqref{eq:ch03-ct-normal-unit-injection} does not
assume that \(\Omega^1_{X/k}\) embeds in its generic fiber:
only a differential already zero in the Kähler module is
mapped to the function field.
The result is a unit-kernel statement. It supplies no
local-surjectivity theorem for an arbitrarily chosen sheaf of
reflexive forms on a normal singular scheme.
Likewise, \eqref{eq:ch03-ct-rational-kernel} retains both the
smooth local hypothesis and the factor \(K^{\times p}\);
on the affine line \(f=x^p\) already shows why that factor is
necessary.

\section{Global logarithms and Picard torsion}
\label{sec:ch03-ct-picard}
\sourceplace{46}{20--22}

Let \(k\) be a perfect field of characteristic \(p\), and let
\(X\) be smooth over \(k\).
In this section Cartier is written in its absolute,
\(p^{-1}\)-semilinear convention \(C_{\mathrm{abs}}\).
Define a sheaf of abelian groups on the Zariski site by
\[
 \nu^1_X
 =
 \{\,\omega\in Z^1_{X/k}:C_{\mathrm{abs}}\omega=\omega\,\}.
\]
It is generally not an \(\OO_X\)-submodule of
\(\Omega^1_{X/k}\).
Corollary~\ref{cor:ch03-ct-local-logarithms} and
Proposition~\ref{prop:ch03-ct-unit-kernel} give the exact sequence
of abelian sheaves
\begin{equation}
 \label{eq:ch03-ct-absolute-log-sequence}
 1\longrightarrow\OO_X^\times
 \xrightarrow{\,u\mapsto u^p\,}\OO_X^\times
 \xrightarrow{\ \dd\log\ }\nu^1_X
 \longrightarrow0.
\end{equation}
For the kernel, the image of the relative Frobenius over a
perfect field is the subring of \(p\)-th powers, and a
\(p\)-th root of a unit is a unit.
The first arrow is injective because \(X\) is reduced.
Thus \eqref{eq:ch03-ct-absolute-log-sequence} uses actual local
units and the Zariski topology.

\begin{theorem}[The global obstruction is Picard torsion]
 \label{thm:ch03-ct-picard-p}
 Suppose that \(X\) is smooth, proper, and geometrically
 connected over a perfect field \(k\) of characteristic \(p\).
 There is a canonical isomorphism of abelian groups
 \begin{equation}
  \label{eq:ch03-ct-picard-p}
  \Gamma(X,\nu^1_X)\ \simeq\ \Pic(X)[p].
 \end{equation}
 A nonzero global Cartier-fixed form therefore need not be
 the logarithmic differential of a single global unit.
\end{theorem}

\begin{proof}
Since \(X\) is proper, geometrically connected and
geometrically reduced, we have
\(\Gamma(X,\OO_X)=k\).
Indeed, after passage to an algebraic closure, a regular
function on the proper connected reduced scheme has finite
connected image in the affine line and hence is constant;
descent of constants gives the assertion over \(k\).
Consequently
\(\Gamma(X,\OO_X^\times)=k^\times\).
The relevant part of the long exact sequence of
\eqref{eq:ch03-ct-absolute-log-sequence} is
\[
 0\longrightarrow k^\times/(k^\times)^p
 \longrightarrow\Gamma(X,\nu^1_X)
 \longrightarrow\Pic(X)[p]\longrightarrow0.
\]
Perfectness makes the term on the left zero.

Here is an explicit description that also records the
choices involved in the isomorphism.
Given a line bundle \(L\) and a trivialization
\(\phi:L^{\otimes p}\xrightarrow{\sim}\OO_X\), choose local
frames \(e_i\) of \(L\), and set
\[
 u_i=\phi(e_i^{\otimes p})\in\OO_X(U_i)^\times.
\]
With the convention \(e_i=g_{ij}e_j\), one has
\(u_i=g_{ij}^p u_j\).
Hence \(\dd\log u_i=\dd\log u_j\) on overlaps, and these
forms define a global element of \(\nu^1_X\).
Changing the frames multiplies \(u_i\) by local \(p\)-th
powers and does not change the form.
Changing \(\phi\) multiplies all \(u_i\) by the same element
of \(k^\times\), whose differential is zero.
The resulting form therefore depends only on the class of
\(L\), and tensor product of line bundles adds the forms.

Conversely, let \(\omega\in\Gamma(X,\nu^1_X)\).
Choose local units \(u_i\) with
\(\omega|_{U_i}=\dd\log u_i\).
On \(U_i\cap U_j\), the logarithmic derivative of \(u_i/u_j\)
is zero.
The kernel statement in
\eqref{eq:ch03-ct-absolute-log-sequence} supplies a unit
\(g_{ij}\) with \(g_{ij}^p=u_i/u_j\).
This root is unique because the scheme is reduced.
The unique local roots consequently glue on each overlap,
and their uniqueness also gives
\(g_{ij}g_{jk}=g_{ik}\).
The \(g_{ij}\) are transition functions for a line bundle
\(L\), whose \(p\)-th tensor power is trivialized by the
\(u_i\).
A different choice of local logarithms changes this cocycle
by a coboundary.
These two constructions are inverse.
\end{proof}

The right side of \eqref{eq:ch03-ct-picard-p} is the group
of line-bundle classes killed by \(p\).
This description alone does not determine the nonreduced
structure of a Picard torsion group scheme.
The following pair of curves makes the distinction concrete.

\begin{example}[Two elliptic curves in characteristic five]
 \label{ex:ch03-ct-elliptic-five}
 Let \(k=\overline{\FF}_5\), and consider the projective
 Weierstrass curves
 \[
  E_1:\ y^2=x^3+x+1,
  \qquad
  E_0:\ y^2=x^3+1,
 \]
 with origin \(O=[0:1:0]\).
 Their global regular one-forms are generated by
 \(\omega=\dd x/y\), and
 \begin{equation}
  \label{eq:ch03-ct-elliptic-cartier}
  C_{\mathrm{abs}}\omega=
  \begin{cases}
   2\omega,&E_1,\\
   0,&E_0.
  \end{cases}
 \end{equation}
 Consequently \(\Pic(E_1)[5]\) has five elements and
 \(\Pic(E_0)[5]\) has one element.
 Nevertheless, each of the full kernel group schemes
 \(E_1[5]\) and \(E_0[5]\) has rank \(25\).
\end{example}

\begin{proof}
We first check the geometry and the differential explicitly.
For
\[
 F(X,Y,Z)=Y^2Z-X^3-aXZ^2-bZ^3,
\]
an affine singular point would satisfy
\(y=0\), \(x^3+ax+b=0\), and \(3x^2+a=0\).
For \(E_1\) the last equation gives \(x^2=3\).
The equation of the curve would then give \(4x+1=0\), hence
\(x=1\), contradicting \(x^2=3\).
For \(E_0\) the derivative condition gives \(x=0\), which
does not satisfy \(x^3+1=0\).
At infinity the only point is \(O\), and
\(\partial F/\partial Z(O)=1\).
Both projective cubics are smooth.
Their affine equations are integral: a polynomial of degree
three in \(x\) cannot be a square in \(k(x)\), since its order
at infinity is odd.
The cubics are therefore smooth, proper, and geometrically
connected, and the smooth plane cubic with its indicated
point has the elliptic-curve structure.

On the affine open where \(y\ne0\), the coordinate \(x\)
is a local parameter and \(\dd x/y\) is a local generator
of the differential module.
At a branch point \(y=0\), smoothness makes
\(3x^2+a\) a unit, and differentiating the equation gives
\[
 \frac{\dd x}{y}=\frac{2\,\dd y}{3x^2+a}.
\]
This is again a local generator.
Near infinity use \(u=X/Y\), \(v=Z/Y\).
The equation becomes
\[
 v=u^3+a u v^2+bv^3,
 \qquad
 v=u^3h,\quad
 h=(1-a u v-bv^2)^{-1}.
\]
Here \(h\) is a unit and \(u\) is a uniformizer, because the
derivative of this equation with respect to \(v\) is a unit
at \(O\).
Since \(x=u/v\) and \(y=1/v\), one obtains, in the function
field,
\[
 \frac{\dd x}{y}
 =\dd u-u\,\frac{\dd v}{v}
 =-2\,\dd u-u\,\frac{\dd h}{h}.
\]
The right side is regular at \(O\) and its coefficient at
\(O\) is \(-2\ne0\).
Thus \(\omega\) is everywhere regular and nowhere vanishing.
It trivializes \(\Omega^1_{E_i/k}\), and properness gives
\[
 \Gamma(E_i,\Omega^1_{E_i/k})=k\omega.
\]
Every one-form on either smooth curve is closed.

Write \(f(x)=x^3+ax+b\).
In the function field \(K=k(x,y)\) one has
\[
 y=\frac{y^5}{f(x)^2},
 \qquad
 \frac{\dd x}{y}
 =\left(\frac1y\right)^5 f(x)^2\,\dd x.
\]
The first formula shows \(K=K^5(x)\).
Moreover \(x\notin K^5\), since \(\dd x=y\omega\ne0\).
Thus \(x\) is a \(5\)-basis of \(K/K^5\).
The Cartier rules
\[
 C_{\mathrm{abs}}(g^5\eta)=g\,C_{\mathrm{abs}}(\eta),
 \qquad
 C_{\mathrm{abs}}(x^r\dd x)=
 \begin{cases}
  \dd x,&r=4,\\
  0,&0\le r\le6,\ r\ne4
 \end{cases}
\]
now apply. For \(r=5,6\), the second formula follows by
factoring \(x^5\) and applying Cartier to \(\dd x\) or
\(x\dd x\).
The required polynomial products are
\[
 (x^3+x+1)^2=x^6+2x^4+2x^3+x^2+2x+1,
 \qquad
 (x^3+1)^2=x^6+2x^3+1.
\]
The coefficients lie in \(\FF_5\), where the fifth-root map
is the identity.
Only the coefficient of \(x^4\) contributes, proving
\eqref{eq:ch03-ct-elliptic-cartier} in the function field and
hence for the regular forms.

On \(E_1\), a scalar multiple \(\lambda\omega\) is fixed
exactly when
\[
 \lambda=2\lambda^{1/5},
 \qquad\text{equivalently}\qquad
 \lambda^5=2\lambda.
\]
The polynomial \(T^5-2T\) has derivative \(-2\), so over
\(k\) it has five distinct roots.
Choose \(\alpha\in k\) with \(\alpha^4=2\).
The roots are exactly
\[
 0,\ \alpha,\ 2\alpha,\ 3\alpha,\ 4\alpha.
\]
The fixed forms constitute the additive group
\(\alpha\FF_5\,\omega\), and
Theorem~\ref{thm:ch03-ct-picard-p} identifies it with
\(\Pic(E_1)[5]\).
On \(E_0\), Cartier is zero on all global one-forms, so its
fixed subgroup is zero and \(\Pic(E_0)[5]=0\).
In particular, on \(E_1\) the displayed generator
\(\omega\) itself is not fixed; a nonzero fixed form is
\(\alpha\omega\).
The algebraically closed coefficient field matters: over
\(\FF_5\), the equation \(\lambda^5=2\lambda\) has only
\(\lambda=0\).

Finally, the degree theorem for multiplication on an
elliptic curve gives
\(\deg[5]=5^2=25\);
see \citet[III, Theorem~6.2(d), p.~83, and
Corollary~6.4(a), p.~86]{TomeACh03Silverman2009}.
This is an independent scheme-theoretic calculation.
A nonconstant map of smooth projective integral curves is
finite.
For such a map, its finite module over a local discrete
valuation ring on the target is torsion-free, hence free.
Thus \([5]:E_i\to E_i\) is finite flat of constant rank
\(25\), and its fiber over \(O\), the kernel group scheme
\(E_i[5]\), has length \(25\).
Its number of geometric points need not equal that length.
\end{proof}

On both curves every global unit belongs to \(k^\times\);
its logarithmic differential is zero.
The nonzero Cartier-fixed forms on \(E_1\) therefore exhibit
a global obstruction even though each has a logarithmic
primitive on a Zariski open covering.
Their obstruction is precisely the corresponding nontrivial
class in \(\Pic(E_1)[5]\).

\begin{example}[A Cartier-fixed form in characteristic two]
\label{ex:ch03-ct-elliptic-two}
The projective cubic over \(\FF_2\) with affine equation
\[
 E:\quad y^2+xy=x^3+1
\]
is smooth. Its rational form \(\eta=\dd x/x\) extends
to a nonzero everywhere regular form and is fixed by
absolute Cartier. It is not the logarithmic differential
of a global unit on \(E\).
\end{example}

\begin{proof}
The affine partial derivatives are \(y+x^2\) and \(x\).
Their common zero does not lie on the curve. At the unique
point at infinity \(O=[0:1:0]\), the partial derivative
with respect to the homogeneous coordinate \(Z\) is \(1\).
This also checks smoothness after extension of the field.

Where \(x\) is invertible, the derivative with respect
to \(y\) is invertible, so \(\dd x/x\) is a local basis
of the differential module. At the point \((0,1)\), put
\(s=y+1\). The equation becomes
\[
 x(1+s+x^2)=s^2,
 \qquad \frac{\dd x}{x}=\frac{\dd s}{1+s+x^2}.
\]
The denominator is a unit and \(s\) is a local parameter.
At \(O\), put \(u=X/Y\), \(v=Z/Y\). Then
\[
 v(1+u+v^2)=u^3,
 \qquad x=u^{-2}(1+u+v^2),
 \qquad \frac{\dd x}{x}=\frac{\dd u}{1+u+v^2}.
\]
Again the denominator is a unit and \(u\) is a local
parameter. This proves regularity and nonvanishing everywhere.

In the function field, \(\eta=\dd\log x\), so the
logarithmic Cartier rule fixes it. Equality extends to
the regular forms on the integral smooth curve.
The smooth projective cubic is geometrically connected;
its global regular functions are \(\FF_2\), and its global
units are therefore constants. Their relative logarithmic
differentials are zero, while \(\eta\ne0\).
\end{proof}

\section{Polynomial and logarithmic calculations}
\label{sec:ch03-ct-examples}

The following computations keep the coefficient field and the
sign of the connection explicit.
They also distinguish ordinary flatness from vanishing
\(p\)-curvature.

\subsection{Polynomial line connections}

\begin{computation}
 \label{comp:ch03-ct-polynomial}
 Let \(k\) be a field of characteristic \(p\),
 \(B=k[x]\), \(\Lambda=k[x^p]\), and \(D=\partial/\partial x\).
 For the line connection \(\nabla=\dd+f\,\dd x\),
 \begin{equation}
  \label{eq:ch03-ct-polynomial}
  \psi_\nabla(D)=f^p+D^{p-1}(f).
 \end{equation}
 In particular,
 \[
  \psi_{\dd+\dd x}(D)=1,
  \qquad
  \psi_{\dd+x^{p-1}\dd x}(D)=x^{p(p-1)}-1.
 \]
\end{computation}

\begin{proof}
Every such connection is flat because
\(\Omega^2_{B/k}=0\).
The \(p\)-basis \(x\) gives \(D^{[p]}=0\).
The shifted Ore identity therefore gives
\[
 (D+f)^p=D^p+f^p+D^{p-1}(f)
          =f^p+D^{p-1}(f),
\]
where the final expression acts by multiplication.
For \(f=1\) the derivative term is zero.
For \(f=x^{p-1}\) it is
\((p-1)!=-1\).
\end{proof}

The first example already has an exact connection form,
\(\dd x\), but nonzero \(p\)-curvature.
Exactness of the form does not supply an algebraic
exponential that trivializes the connection.

In characteristic \(3\), the second example can be seen as
a matrix over the constants.
Put \(s=x^3\) and use the \(\Lambda=k[s]\)-basis
\(1,x,x^2\) of \(B\).
The operator \(N=D+x^2\) satisfies
\[
 N(1)=x^2,\qquad
 N(x)=s+1,\qquad
 N(x^2)=(s-1)x.
\]
Its matrix and its cube are
\begin{equation}
 \label{eq:ch03-ct-polynomial-matrix}
 [N]=
 \begin{pmatrix}
  0&s+1&0\\
  0&0&s-1\\
  1&0&0
 \end{pmatrix},
 \qquad
 [N]^3=(s^2-1)I_3.
\end{equation}
Indeed, three successive applications return each displayed
basis vector to itself, multiplied by
\((s+1)(s-1)\).
This is precisely the scalar
\(x^6-1\) in \eqref{eq:ch03-ct-polynomial}.

More generally, still in characteristic \(3\), let
\(f=a x^2+b x+c\) with \(a,b,c\in k\).
Then
\begin{equation}
 \label{eq:ch03-ct-quadratic}
 \psi_{\dd+f\,\dd x}(D)
   =a^3x^6+b^3x^3+c^3-a.
\end{equation}
Here \(D^2f=2a=-a\).
If this polynomial is zero, comparison of the coefficients
of \(x^6\) and \(x^3\) gives \(a=b=0\), and the constant
coefficient then gives \(c=0\).
Conversely these three equalities make the curvature zero.
The use of a field in this conclusion is substantive:
over a nonreduced coefficient ring, a nonzero constant
\(c\) with \(c^p=0\) gives zero \(p\)-curvature for
\(\dd+c\,\dd x\).

\subsection{A logarithmic connection on the punctured line}

\begin{computation}
 \label{comp:ch03-ct-laurent}
 Let \(k\) be a field of characteristic \(p\), let
 \(B=k[x,x^{-1}]\), and let
 \[
  \nabla=\dd+\lambda\,\frac{\dd x}{x},
  \qquad \lambda\in k.
 \]
 Then
 \begin{equation}
  \label{eq:ch03-ct-laurent}
  \psi_\nabla(D)=(\lambda^p-\lambda)x^{-p},
  \qquad D=\partial/\partial x.
 \end{equation}
 Thus \(\psi_\nabla=0\) exactly when
 \(\lambda\in\FF_p\subset k\).
 If \(\lambda\) is represented by an integer
 \(r\in\{0,\ldots,p-1\}\), the unit \(x^{-r}\) is a
 horizontal frame, and the connection form is
 \(\dd\log(x^r)\).
\end{computation}

\begin{proof}
The \(p\)-basis is again \(x\), over
\(\Lambda=k[x^p,x^{-p}]\), and \(D^{[p]}=0\).
For \(0\le j<p\),
\[
 D^j(x^{-1})=(-1)^j j!\,x^{-j-1}.
\]
In particular \(D^{p-1}(x^{-1})=-x^{-p}\);
this includes \(p=2\).
Applying the shifted identity to
\(D+\lambda x^{-1}\) proves
\eqref{eq:ch03-ct-laurent}.
The roots of \(T^p-T\) in a field are exactly the \(p\)
elements of its prime field.
Finally,
\[
 \nabla(x^{-r})
   =(-r+\lambda)x^{-r-1}\dd x=0,
 \qquad
 \dd\log(x^r)=r\,\frac{\dd x}{x}.
\]
\end{proof}

One can also read the same calculation in the relative
Cartier target, without assuming that \(k\) is perfect.
If \(x'=i(x)\), then
\[
 C\left(\lambda\,\frac{\dd x}{x}\right)
      =\lambda\,\frac{\dd x'}{x'},
 \qquad
 \kappa\left(\lambda\,\frac{\dd x}{x}\right)
      =\lambda^p\,\frac{\dd x'}{x'}.
\]
Their equality is the scalar equation
\(\lambda^p=\lambda\).
Over a general coefficient ring this equation should be
retained in that form: in
\(\FF_p\times\FF_p\), for example, the element \((0,1)\)
is Frobenius-fixed but does not belong to the diagonal
prime field.

\begin{example}[Relative constants over an imperfect field]
 \label{ex:ch03-ct-imperfect}
 For any field \(k\), every unit of \(k[x,x^{-1}]\) is
 \(c x^m\) with \(c\in k^\times\) and \(m\in\ZZ\).
 Therefore
 \begin{equation}
  \label{eq:ch03-ct-laurent-unit-kernel}
  \ker(\dd\log:B^\times\to\Omega^1_{B/k})
    =k^\times x^{p\ZZ}
    =\Lambda^\times,
 \end{equation}
 whereas
 \[
  B^{\times p}=(k^\times)^p x^{p\ZZ}.
 \]
 Take \(k=\FF_p(a)\), with \(a\) transcendental.
 The unit \(a\) has zero relative logarithmic differential
 but is not a \(p\)-th power in \(B^\times\).
\end{example}

\begin{proof}
If a Laurent polynomial and its inverse are Laurent
polynomials, the largest and smallest exponents in their
product show that each has only one nonzero monomial.
This proves the assertion about units.
Their logarithmic derivatives are
\[
 \dd\log(c x^m)=m\,\frac{\dd x}{x},
\]
so the kernel is exactly
\eqref{eq:ch03-ct-laurent-unit-kernel}.

If \(a=(c x^m)^p\), comparison of exponents gives \(m=0\),
hence \(a=c^p\) in \(\FF_p(a)\).
The valuation at the prime \(a=0\) has value \(1\) on \(a\)
and a value divisible by \(p\) on every \(p\)-th power.
This is impossible.
\end{proof}

\subsection{An exact form in two variables}

\begin{computation}
 \label{comp:ch03-ct-two-variables}
 Let \(B=k[x,y]\), where \(k\) is a field of characteristic
 \(p\), and put
 \[
  \omega=\dd(xy)=y\,\dd x+x\,\dd y,
  \qquad
  \nabla=\dd+\omega.
 \]
 Then \(\nabla\) is flat, but
 \begin{equation}
  \label{eq:ch03-ct-two-variables}
  \psi_\nabla
    =y^p(\dd x)^{[p]}+x^p(\dd y)^{[p]}
    \ne0.
 \end{equation}
\end{computation}

\begin{proof}
The form \(\omega\) is exact, so \(\dd\omega=0\).
Equivalently, the coordinate connection operators commute:
\[
 [\partial_x+y,\partial_y+x]
      =[\partial_x,x]+[y,\partial_y]=1-1=0.
\]
The shifted operator identity, using
\(\partial_x(y)=0=\partial_y(x)\), gives
\[
 (\partial_x+y)^p=y^p,
 \qquad
 (\partial_y+x)^p=x^p.
\]
Since both coordinate restricted powers vanish,
\eqref{eq:ch03-ct-coordinate-p-curvature} gives
\eqref{eq:ch03-ct-two-variables}.
The two Frobenius-pulled-back differentials form a basis,
so this tensor is nonzero.
\end{proof}

\section[Horizontal frames and local triviality]{Horizontal frames and the scope of local triviality}
\label{sec:ch03-ct-triviality}
\sourceplace{93}{188--189, 194}

Let \(f:X\to S\) be smooth in characteristic \(p\), and let
\((E,\nabla)\) be a quasi-coherent module with a relative
connection.
Four descriptions require separate meanings: ordinary
flatness; flatness together with zero \(p\)-curvature;
descent, with the canonical connection, from \(X^{(p/S)}\);
and local pullback, with the canonical connection, from the
original base \(S\).
Theorem~\ref{thm:ch03-ct-smooth-descent} identifies the
middle two descriptions.

Here local pullback from the original base means that on
an open covering \(U_\alpha\) of \(X\) there are modules
\(N_\alpha\) on open subschemes \(V_\alpha\subset S\),
with \(f(U_\alpha)\subset V_\alpha\), and isomorphisms of
modules with connection
\[
 (E,\nabla)|_{U_\alpha}
   \simeq
 \bigl((f|_{U_\alpha})^*N_\alpha,\nabla_{\mathrm{can}}\bigr).
\]
The canonical connection differentiates only the
\(\OO_{U_\alpha}\)-factor.
Such a connection is flat and has zero \(p\)-curvature,
whether or not \(N_\alpha\) is locally free.
Indeed, on a tensor \(b\otimes n\), the operator for a
relative derivation \(\xi\) is
\(\xi(b)\otimes n\); both the commutator identity and
\(\nabla_\xi^p=\nabla_{\xi^{[p]}}\) follow directly.

Thus the implications are
\begin{equation}
 \label{eq:ch03-ct-four-conditions}
 \begin{gathered}
 \text{local pullback from \(S\) with canonical connection}\\
 \Longrightarrow
 \bigl(\text{flat and zero \(p\)-curvature}\bigr)
 \Longleftrightarrow
 \text{Cartier descent from \(X^{(p/S)}\)}
 \Longrightarrow \text{flat}.
 \end{gathered}
\end{equation}
For arbitrary modules the first implication cannot be
reversed.
In contrast, an assertion about the underlying module
alone says nothing about a particular chosen connection
on it.

\begin{proposition}[Horizontal frames for vector bundles]
 \label{prop:ch03-ct-horizontal-frames}
 For a finite locally free \(E\) on a smooth \(X/S\), the
 following conditions are equivalent:
 \begin{enumerate}
  \item \(\nabla\) is flat and has zero \(p\)-curvature;
  \item \(E\) has a basis of horizontal sections Zariski
        locally on \(X\);
  \item \(E\) has a basis of horizontal sections étale
        locally on \(X\).
 \end{enumerate}
 In particular these conditions are also equivalent to
 Zariski-local pullback of a free module on the original
 base, equipped with its canonical connection.
\end{proposition}

\begin{proof}
Assume the first condition.
Work on a smooth coordinate neighborhood
\(B/A\), with finite \(p\)-basis of cardinality \(n\), and
write \(q=p^n\).
Relative Frobenius identifies \(B'\) with its image
\(\Lambda\subset B\).
After further localization, assume \(E\) is free of rank
\(r\) over \(B\).
Such localization preserves the \(p\)-basis presentation,
because inverting \(b\in B\) is the same as inverting
\(b^p\in\Lambda\).

The horizontal module \(N=E^\nabla\) is the image of the
\(\Lambda\)-linear idempotent \(P\) in
\eqref{eq:ch03-ct-horizontal-projector}.
The underlying \(\Lambda\)-module of \(E\) is finite free
of rank \(qr\).
Thus \(N\) is finite projective over \(\Lambda\).
Descent gives \(B\otimes_\Lambda N\simeq E\).
For a residue field \(\kappa(\mathfrak q)\) of \(\Lambda\),
the \(\kappa(\mathfrak q)\)-dimension of this identity is
\[
 q\,\dim_{\kappa(\mathfrak q)}
       (N\otimes_\Lambda\kappa(\mathfrak q))=qr.
\]
It follows that \(N\) is locally free of rank \(r\).
A local frame of \(N\) pulls back to a horizontal frame of
\(E\).
The universal homeomorphism
\(\Spec B\to\Spec\Lambda\) carries the resulting open
covering to an open covering of \(\Spec B\).
This proves the second condition without a noetherian
hypothesis.

The second condition implies the third.
For the converse, a horizontal frame makes the connection
the canonical one on a free module, so its curvature and
\(p\)-curvature vanish on the étale covering.
Both vanishings descend.
For ordinary curvature this is descent of a tensor under
a faithfully flat covering.
For \(p\)-curvature, smoothness makes the cotangent module
finite locally free, and its Frobenius pullback commutes
with the étale base changes in question.
Equivalently, on coordinate neighborhoods the equations
\([\,\nabla_{D_i},\nabla_{D_j}\,]=0\) and
\(\nabla_{D_i}^p=0\) descend by faithful flatness.
Thus the first condition holds.

Finally, a horizontal frame identifies the connection
with the canonical connection on \(\OO_U^r\), which is
the pullback of \(\OO_V^r\) from any suitable open
\(V\subset S\).
The reverse implication was proved immediately before
the proposition.
\end{proof}

\begin{counterexample}[A descended module without local base pullback]
 \label{ex:ch03-ct-torsion-module}
 Let \(k\) be a field of characteristic \(p\), and let
 \[
  B=k[x],\qquad M=B/(x^p).
 \]
 The formula
 \begin{equation}
  \label{eq:ch03-ct-torsion-connection}
  \nabla(\overline f)=\overline{f'}\,\dd x
 \end{equation}
 defines a flat connection of zero \(p\)-curvature.
 It is a Cartier pullback from the Frobenius twist.
 Nevertheless, in an étale neighborhood of the origin,
 even the underlying module is not a pullback of a
 \(k\)-vector space.
\end{counterexample}

\begin{proof}
The ideal \((x^p)\) is preserved by differentiation, so
\eqref{eq:ch03-ct-torsion-connection} is well defined.
The curve has no two-forms, and the coordinate operator
has \(p\)-th power zero.
The connection is therefore flat, and the coordinate
criterion \eqref{eq:ch03-ct-coordinate-test} gives zero
\(p\)-curvature for every derivation.

More explicitly, identify the relative Frobenius twist
with \(B'=k[y]\), using its \(k\)-algebra structure for
which relative Frobenius sends \(y\) to \(x^p\).
Then
\[
 M
  \simeq B\otimes_{k[y]}k[y]/(y),
\]
and the connection in
\eqref{eq:ch03-ct-torsion-connection} is exactly the
canonical connection on this tensor product.
This description remains valid when \(k\) is imperfect.

Let \(C\) be the local ring at a point above the origin
in an étale neighborhood of \(\Spec B\).
The local map \(B_{(x)}\to C\) is flat and faithfully
flat.
Multiplication by \(x^p\) is injective on \(B_{(x)}\);
flatness makes it injective on \(C\).
Moreover \(x^p\) belongs to the maximal ideal of \(C\),
so \(C/(x^p)\) is nonzero.
The module \(M\otimes_B C=C/(x^p)\) is annihilated by
\(x^p\).
For any \(k\)-vector space \(V\), a choice of basis gives
\[
 C\otimes_k V\simeq\bigoplus_{\text{a basis of }V}C.
\]
Multiplication by \(x^p\) is injective on this direct sum,
including when \(V\) is infinite dimensional.
It cannot be isomorphic to the nonzero module
\(C/(x^p)\).
\end{proof}

\begin{remark}[The smooth coefficient kernel]
 \label{rem:ch03-ct-smooth-kernel}
 On a smooth \(X/S\), relative Frobenius is faithfully
 flat, including when \(S\) is nonreduced.
 Consequently
 \[
  \OO_{X^{(p/S)}}\longrightarrow F_{X/S*}\OO_X
 \]
 is injective.
 In affine notation the kernel
 \(J=\ker(B'\to B)\) is therefore zero.
 The image-ring construction of
 Section~\ref{sec:ch03-ct-image} also permits nonzero
 \(J\), but its cohomology and descent theorems use their
 stated \(p\)-basis hypotheses.
 Counterexample~\ref{ex:ch03-ct-nonreduced} belongs to
 that wider ring setting.
 It does not weaken the smooth Cartier equivalence.
\end{remark}

\begin{example}[A trivial line bundle with nonzero \(p\)-curvature]
 \label{ex:ch03-ct-minus-dx}
 On \(\Affine^1_k\), for every characteristic \(p>0\),
 the connection
 \[
  \nabla=\dd-\dd x
 \]
 on \(\OO_{\Affine^1_k}\) is flat and satisfies
 \begin{equation}
  \label{eq:ch03-ct-minus-dx}
  \psi_\nabla(\partial_x)
      =(\partial_x-1)^p=-1.
 \end{equation}
 The constant scalar \(-1\) commutes with \(\partial_x\),
 and \(\partial_x^p=0\), which proves the equality.
 It is nonzero at every point; in characteristic two
 it is \(1\).
 Thus this connection has no étale-local horizontal
 frame, although its underlying line bundle is the
 pullback of a one-dimensional vector space from \(k\).
\end{example}

%% file: chapters/ch03_crystalline_boundaries.tex
\section{Divided-power tests and completed realizations}
\label{sec:ch03-pd-realization}

Divided powers change both the differential complex and the class of
admissible coefficients.  We first fix these conventions, then state
the completed crystalline comparison.  The examples that follow
separate completeness, quasi-nilpotence, ordinary nilpotence and
termination of divided powers.  Later sections treat singular
differentials, weighted completions and the extra choices involved
in a Frobenius lift.

\begin{definition}[PD-compatible differentials]
\label{def:ch03-pd-differentials}
Let \((A,I_0,\gamma_0)\) be a PD ring and let \((B,J,\gamma)\) be a
compatible PD \(A\)-algebra.  Set
\[
 \Omega^1_{B/A,\gamma}
 =
 \Omega^1_{B/A}\big/
 \bigl(\dd\gamma_n(x)-\gamma_{n-1}(x)\dd x:
                    x\in J,\ n\geq1\bigr).
\]
Its full exterior algebra, with the induced differential, is the
PD-compatible de Rham complex.
\end{definition}

The quotient represents derivations \(D:B\to M\) satisfying
\(D\gamma_n(x)=\gamma_{n-1}(x)D(x)\), for every \(B\)-module \(M\).
The exterior differential is well defined: differentiating a defining
relation gives
\(-\dd\gamma_{n-1}(x)\wedge\dd x=0\) in the quotient.  This argument
uses no flatness or torsion-freeness.

\begin{remark}[Three different nilpotence conventions]
\label{rem:ch03-three-pd-sites}
In the usual crystalline site over a prime-adic base, \(p\) is locally
nilpotent on the ambient test and the immersion has a compatible
PD ideal.  A vanishing ordinary power of the whole PD ideal is
not part of this convention.  The subcategory in which the underlying
immersion is ordinarily nilpotent is smaller; a condition requiring
the higher divided powers to terminate is different again.
A restricted test category may also require a local retraction to
exist.  Such an existence condition does not include a chosen
retraction as object data.  Smoothness supplies local lifts across
the relevant nilpotent immersions.

Over a \(\QQ\)-algebra, \(n!\gamma_n(x)=x^n\) forces
\(\gamma_n(x)=x^n/n!\).  At a bounded nilpotent order the corresponding
PD construction therefore agrees with the ordinary infinitesimal
one.  This rational observation does not identify the three integral
test categories.
\end{remark}

\begin{example}[A square-zero ideal with persistent divided powers]
\label{ex:ch03-pd-nontermination}
The canonical PD ideal \((2)\subset\ZZ/4\) has square zero, but
\[
 \gamma_{2^r}(2)=2\qquad(r\geq0).
\]
Indeed, the integer \(2^{2^r}/(2^r)!\) has \(2\)-adic valuation one,
so its image modulo four is two.
\end{example}

\begin{proposition}[PD integration and two curvature tests]
\label{prop:ch03-pd-contraction-curvature}
The PD-compatible de Rham complex of
\(A\langle t_1,\ldots,t_d\rangle\) contracts to \(A\).
The contraction extends to its \(p\)-adic completion.
For the ordinary polynomial line in characteristic \(p\), instead,
\[
 H^0_{\mathrm{dR}}(\FF_p[x])=\FF_p[x^p],\qquad
 H^1_{\mathrm{dR}}(\FF_p[x])
       =\FF_p[x^p]x^{p-1}\dd x .
\]
The connection \(\dd+\dd x\) is not quasi-nilpotent.  If \(N\) is the
nilpotent Jordan block of size \(p+1\), then \(\dd+N\dd x\) is
quasi-nilpotent and has nonzero square-zero \(p\)-curvature.
\end{proposition}

\begin{proof}
In one PD variable define
\[
 h(t^{[n]}\dd t)=t^{[n+1]},\qquad h|_{A\langle t\rangle}=0.
\]
The identity \(\dd t^{[n+1]}=t^{[n]}\dd t\) gives
\(\dd h+h\dd=1-\mathrm{augmentation}\).
Tensoring these contractions with the usual graded signs gives the
multivariable assertion.  On the \(p\)-adic completion the coefficients
of a PD series tend to zero; shifting the index preserves that
condition.  This is the integral PD Poincaré contraction
\cite[Lemma~2.13, p.~5]{TomeACh03BhattDeJong2011}.

In the ordinary polynomial complex, sort the monomials by their
exponents modulo \(p\).  Differentiation kills precisely the powers
of \(x^p\), and its cokernel is represented by the displayed forms.
Since \(\partial_x^p=0\) on \(\FF_p[x]\),
\[
 (\partial_x+1)^p=1,\qquad
 (\partial_x+N)^p=N^p\ne0,\qquad
 (\partial_x+N)^{2p}=0.
\]
The last equality uses \(2p\geq p+1\).  It proves quasi-nilpotence
of the second connection, while its \(p\)-curvature is \(N^p\).
\end{proof}

\begin{theorem}[Completed crystalline realization]
\label{thm:ch03-completed-crystalline}
Let \(R\) be a \(\ZZ_p\)-algebra killed by \(p^N\), let
\(P\twoheadrightarrow R\) be a smooth finitely presented
\(\ZZ_p\)-algebra presentation, and let \(D\) be the \(p\)-adic
completion of the compatible PD envelope of its kernel.
Quasi-coherent crystals on the crystalline site of
\(\Spec R/\ZZ_p\) correspond to \(p\)-adically separated complete
\(D\)-modules \(M\) with an integrable, topologically quasi-nilpotent
connection
\[
 \nabla:M\longrightarrow
 M\widehat\otimes_D\Omega^1_D .
\]
Here \(\Omega^1_D\) is the completed PD-compatible differential
module induced from \(P\).  In local étale coordinates, topological
quasi-nilpotence means that, for every \(m\in M\) and \(e\), all
sufficiently high total iterated coordinate covariant derivatives
of \(m\) vanish modulo \(p^e\).

Morphisms are horizontal maps.  The equivalence is independent of
the smooth presentation, and crystalline cohomology is computed by
the completed de Rham complex of \(M\).  For a closed embedding
into a smooth finitely presented \(\ZZ_p\)-scheme, the local
description globalizes to completed de Rham hypercohomology.
No finiteness, flatness or torsion-freeness of \(M\) is required.
\end{theorem}

\proofidea
Evaluation on \(D/p^eD\), for \(e\geq N\), gives a Cartesian
reduction system.  Its limit is the complete module.
The PD diagonal cocycle gives the commuting coordinate operators;
their Taylor series converges by topological quasi-nilpotence.
Smooth local lifts and this cocycle reconstruct values on all
crystalline tests.  For cohomology, the actual coefficient
reductions have surjective transition maps.  The completed
cosimplicial resolution can therefore be compared with de Rham
by the PD contraction above.  These are the coefficient and
cohomology statements of
\cite[Lemma~2.8, Remark~2.9, Theorems~2.12 and~3.6,
pp.~4--8]{TomeACh03BhattDeJong2011}.
The direction of Taylor transport is fixed explicitly below.
Properness enters only when one subsequently compares a proper
algebraic lift with its formal completion.

\begin{lemma}[Recovering a complete module with torsion]
\label{lem:ch03-complete-cartesian-system}
Suppose \(M_n\) is killed by \(p^n\) and
\(M_{n+1}/p^nM_{n+1}\simeq M_n\) compatibly.
Then \(M=\varprojlim_n M_n\) satisfies \(M/p^nM\simeq M_n\).
\end{lemma}

\begin{proof}
The transition maps are surjective, so \(M\to M_n\) is surjective.
If \(x\) maps to zero in \(M_e\), choose \(a_r\in M\) inductively
so that
\[
 x-p^e\sum_{i<r}p^i a_i
\]
vanishes in \(M_{e+r}\).  Its next component is divisible by
\(p^{e+r}\); lift the coefficient to \(M\) to choose \(a_r\).
The series \(y=\sum_{r\geq0}p^r a_r\) converges componentwise,
and \(x=p^e y\).  Thus the kernel is exactly \(p^eM\).
No cancellation of \(p\) has been used.
\end{proof}

\begin{counterexample}[The direction of Taylor displacement]
\label{ex:ch03-taylor-sign}
For transport \(\phi_1^*M\to\phi_2^*M\), with the positive
Leibniz convention for \(\nabla\), the Taylor formula is
\[
 1\otimes m\longmapsto
 \sum_{\alpha}
   \bigl(\phi_1(t)-\phi_2(t)\bigr)^{[\alpha]}
       (1\otimes\nabla^\alpha m).
\]
The opposite displacement with this same arrow need not define a
balanced map.
\end{counterexample}

\begin{proof}
Take \(p=3\), \(M=D\) with connection \(\dd\), and
\[
 B=\FF_3[x,\varepsilon]/(\varepsilon^2),\qquad
 \phi_1(x)=x,\quad \phi_2(x)=x+\varepsilon .
\]
Give \((\varepsilon)\) the square-zero PD structure with zero
higher divided powers.  In \(\phi_1^*M\) the elements
\(1\otimes x\) and \(x\otimes1\) agree.
The formula using \(+\varepsilon\) sends the first to
\(x+2\varepsilon\) and the second to \(x\).
With displacement \(-\varepsilon\), both images are \(x\).
In general the required scalar identity is Taylor expansion of
\(\phi_1(a)\) about \(\phi_2(a)\).
\end{proof}

This corrects the displacement for the displayed arrow in
\cite[Lemma~2.8, p.~4]{TomeACh03BhattDeJong2011}; reversing that
arrow is the other way to fix the sign.  The completed
coefficient equivalence is unchanged.

\begin{theorem}[Flat finite-level base change]
\label{thm:ch03-flat-crystalline-base-change}
Put \(\Sigma=\Spec\ZZ_p\) and
\(\Sigma_e=\Spec(\ZZ/p^e)\), with their canonical base divided
powers.  Let \(S/\Sigma\) be killed by \(p^N\) and admit a closed
immersion into a finitely presented smooth \(\Sigma\)-scheme \(Y\).
For \(e\geq N\), let \(T_e\) be the compatible PD envelope
thickening over \(\Sigma_e\).
Let \(\mathcal F\) be a quasi-coherent crystal, and assume every
\(\mathcal F_{T_e}\) is flat over \(\ZZ/p^e\).
Then
\[
 (\ZZ/p^e)\otimes_{\ZZ}^{\mathbf L}
 R\Gamma((S/\Sigma)_{\mathrm{cris}},\mathcal F)
 \simeq
 R\Gamma((S/\Sigma_e)_{\mathrm{cris}},
                         \mathcal F|_{\Sigma_e})
 \qquad(e\geq N).
\]
\end{theorem}

\proofidea
This is \cite[Notation~3.5 and Corollary~3.10,
pp.~8--9]{TomeACh03BhattDeJong2011}.
The finite-level de Rham coefficient terms are flat and form
Cartesian reduction systems.  If \(L=\varprojlim L_n\) for such
a system, then \(L/p^n=L_n\) by
Lemma~\ref{lem:ch03-complete-cartesian-system}.
Flatness gives
\(\operatorname{ann}_{L_n}(p)=p^{n-1}L_n\), hence \(pL=0\)
only for the zero element.  The two-term resolution
\([\ZZ\xrightarrow{p^e}\ZZ]\), in degrees \(-1,0\), therefore
computes reduction of the complete cochain model.
Descent gives the stated global comparison.
Flatness of the cohomology groups is neither assumed nor concluded.

\begin{corollary}[Coherent realization on a proper smooth lift]
\label{cor:ch03-proper-coherent-realization}
Let \(Y\) be proper and smooth over \(\Spec\ZZ_p\), let
\(X=Y\times_{\ZZ_p}\FF_p\), and put \(Y_n=Y/p^n\).
A quasi-coherent crystalline coefficient \(\mathcal F\) whose
values on all \(Y_n\) are coherent has a unique coherent
algebraic realization \((M,\nabla)\) on \(Y\).
Its connection is integrable and its completion is topologically
quasi-nilpotent. Conversely, every coherent module with an
integrable connection having that completed quasi-nilpotence
property arises in this way. Morphisms are horizontal, and
\[
 R\Gamma((X/\ZZ_p)_{\mathrm{cris}},\mathcal F)
   \simeq R\Gamma(Y,M\otimes_{\OO_Y}\Omega^\bullet_{Y/\ZZ_p}).
\]
For structure coefficients this is the proper smooth comparison
of \cite[Corollary~3.8, p.~9]{TomeACh03BhattDeJong2011}.
\end{corollary}

\proofidea
The complete coefficient comparison gives the coherent Cartesian
system on \(Y_n\), its connection and its cohomology on the formal
completion. Coherent existence and full faithfulness on the
stipulated proper scheme algebraize the module:
EGA~III, 5.1.3--5.1.7, pp.~149--150
\cite{TomeACh02EGAIII1961Existence}.
A first-order connection is an \(\OO_Y\)-linear map from the
first principal-parts module of \(M\) to
\(M\otimes\Omega^1_{Y/\ZZ_p}\), with the prescribed symbol.
Both modules are coherent. Full faithfulness algebraizes that
map, and faithfulness verifies its symbol and the curvature
identity. It also algebraizes precisely the horizontal maps.
This proves the claimed coefficient equivalence with the stated
completed quasi-nilpotence condition.

For cohomology, apply EGA~III, Theorem~4.1.5 and
Corollary~4.1.7, pp.~125--126, to each coherent term
\(M\otimes\Omega^q\). Completion commutes with these tensor
products because \(\Omega^q\) is finite locally free.
The resulting cohomology isomorphisms respect the differential;
the bounded de Rham spectral sequences give the total
comparison. This explains the coherent proper algebraization
clause without extending it to unrestricted ordinary
quasi-coherent modules.

\begin{counterexample}[Ordinary quasi-coherent coefficients can disappear]
\label{ex:ch03-qcoh-algebraization}
Even on the proper smooth identity scheme \(\Spec\ZZ_p\), reduction
to all finite crystalline levels is not faithful on unrestricted
ordinary quasi-coherent modules with connection.
Indeed, \(\QQ_p\) has its unique relative connection, is nonzero,
and satisfies
\[
 \QQ_p\otimes_{\ZZ_p}\ZZ/p^e=0
 \quad\text{for every }e.
\]
Its identity morphism becomes zero at every level.
Thus the unrestricted coefficient formulation in
\cite[Remark~3.9, p.~9]{TomeACh03BhattDeJong2011}
requires a completeness qualification.
The complete comparison and coherent proper algebraization do
not have this defect.
\end{counterexample}

\section{Singular rings and finite-target differentials}
\label{sec:ch03-singular-differentials}

\begin{proposition}[Euler contraction and a cubic bound]
\label{prop:ch03-euler-local-cube}
Let \(k\) be a field of characteristic zero.
If \(B=\bigoplus_{w\geq0}B_w\), with \(B_0=k\), is positively
graded, its full ordinary Kähler de Rham complex has \(H^0=k\)
and \(H^q=0\) for \(q>0\).
Separately, for any local \(k\)-algebra \((C,\mathfrak m)\) with
residue field \(k\),
\[
 x\in\mathfrak m,\quad \dd x=0
 \quad\Longrightarrow\quad x\in\mathfrak m^3.
\]
The second assertion does not require Noetherianity.
\end{proposition}

\begin{proof}
Give \(\dd b\) the weight of \(b\).  For the Euler derivation \(E\),
Cartan's identity on weight \(w\) is
\[
 \dd\iota_E+\iota_E\dd=w.
\]
Division by \(w>0\) contracts every positive-weight part.  Weight
zero consists of \(k\) in degree zero.
This works for the full exterior complex, including nilpotents
and zero divisors.

For the local assertion, the derivation to
\(\mathfrak m/\mathfrak m^2\) induced by the residue-field splitting
first shows \(x\in\mathfrak m^2\).
Choose a \(k\)-linear splitting in \(C/\mathfrak m^3\), and write
\[
 C/\mathfrak m^3=k\oplus V\oplus W,\qquad
 V=\mathfrak m/\mathfrak m^2,\quad
 W=\mathfrak m^2/\mathfrak m^3.
\]
Multiplication has \(VV\subset W\) and \(VW=W^2=0\).
The map equal to one on \(V\) and two on \(W\) is a derivation.
It sends the image of \(x\) to \(2x\), which must vanish.
Hence \(x\in\mathfrak m^3\).
\end{proof}

Examples covered by the first assertion include
\[
 \begin{gathered}
 k[x_1,\ldots,x_r]/(x_1^{a_1},\ldots,x_r^{a_r}),
       \qquad k[x,y]/(x,y)^2,\\
 k[u,v]/(u^3,v^2,u^2v),
       \qquad k[r,s]/(r^3,s^2,rs).
 \end{gathered}
\]
A nonhomogeneous finite algebra behaves differently.

\begin{counterexample}[A sixteen-dimensional algebra with an extra constant]
\label{ex:ch03-artin-sixteen}
Put
\[
 f=x^5+y^5+x^3y^3,\qquad
 A=\QQ[x,y]/(5x^4+3x^2y^3,\ 5y^4+3x^3y^2,\ (x,y)^7).
\]
Then \(A\) is local Artinian of dimension sixteen over \(\QQ\),
and
\[
 \dd f=0,\qquad f=\tfrac13 y^5\ne0.
\]
Thus its ordinary de Rham \(H^0\) contains more than the ground
field.
\end{counterexample}

\begin{proof}
We reduce monomials, prove independence by a cyclic representation,
and then compute \(f\).
The maximal ideal is nilpotent with residue field \(\QQ\).
The relations give
\[
 x^4=-\tfrac35x^2y^3,\quad
 y^4=-\tfrac35x^3y^2,\quad
 x^4y=xy^4=0,\quad
 x^5=y^5=-\tfrac35x^3y^3.
\]
For instance,
\(x^4y=-\frac35x^2y^4=\frac9{25}x^5y^2=0\).
Also \(x^6=y^6=0\).  Hence the sixteen monomials
\(x^iy^j\), \(0\leq i,j\leq3\), span.

On a vector space with basis \(e_{ij}\), \(0\leq i,j\leq3\),
define \(X,Y\) by ordinary index increment away from the boundary
and by
\[
 Xe_{30}=-\tfrac35e_{23},\quad Xe_{3j}=0\ (j\geq1),\qquad
 Ye_{03}=-\tfrac35e_{32},\quad Ye_{i3}=0\ (i\geq1).
\]
The two boundary strips show \(XY=YX\).
Moreover
\(5X^4+3X^2Y^3=5Y^4+3X^3Y^2=0\), and every word of total
degree seven vanishes.  To check the first two relations it
suffices to apply them to the cyclic vector \(e_{00}\), since
they commute with \(X,Y\).  Their values there are zero.
The displayed reduction rules show the degree-seven vanishing.
Thus \(A\) acts on this space and
\(X^iY^je_{00}=e_{ij}\).  The sixteen proposed monomials are
independent.

There is also a direct relation count.  Modulo \((x,y)^7\) there
are twenty-eight monomials.  Multiplying the two Jacobian
relations by monomials of degree at most two gives twelve
independent relations: their respective lowest-degree monomials
are the twelve distinct monomials divisible by \(x^4\) or \(y^4\)
of total degree at most six.  These are all the relations,
since higher multiples vanish.  This again gives \(28-12=16\).

The Jacobian relations imply \(\dd f=0\), while reduction gives
\[
 f=-\tfrac15x^3y^3=\tfrac13y^5.
\]
The basis proves this class is nonzero.
\end{proof}

\begin{counterexample}[A reduced projective curve]
\label{ex:ch03-reduced-curve-betti}
For the integral projective plane curve
\[
 C:\quad F(X,Y,Z)=X^5+Y^5+X^2Y^2Z=0
 \quad\text{over }\mathbb C,
\]
the full algebraic K\"ahler de Rham complex satisfies
\[
 \dim_{\mathbb C}\mathbb H^1(C,\Omega^\bullet_{C/\mathbb C})
 \geq
 \dim_{\mathbb C}H^1(C(\mathbb C),\mathbb C)+1.
\]
In particular, ordinary K\"ahler de Rham hypercohomology can fail
to recover Betti cohomology even for a reduced complex curve.
Here the full exterior complex includes \(\Omega^2_{C/\mathbb C}\).

Indeed, its homogeneous equation is primitive and linear in \(Z\)
over \(\mathbb C[X,Y]\), because \(X^2Y^2\) and \(X^5+Y^5\)
are coprime.  Gauss's lemma proves irreducibility.
On \(Z=1\), put \(f=x^5+y^5+x^2y^2\).
The identity
\[
 5f-xf_x-yf_y=x^2y^2
\]
forces \(xy=0\) at a singular point; substitution in \(f=0\)
then gives \(x=y=0\). The origin is indeed singular.
At infinity both \(X\) and \(Y\) are nonzero and
\(\partial F/\partial Z=X^2Y^2\ne0\), so no further singularity
is introduced.
Arapura--Kang compute the Milnor and Tjurina numbers of this
local equation as \(\mu=11\) and \(\tau=10\)
\cite[Example~4.4, p.~1165]{TomeACh03ArapuraKang2011}.
Their projective inequality is
\(\dim H^1_{\mathrm{KD}}\geq b_1+\mu-\tau\)
\cite[Corollary~4.3, p.~1164]{TomeACh03ArapuraKang2011}.
It uses the full exterior holomorphic K\"ahler complex; for
this projective curve its hypercohomology agrees with that of
the algebraic complex by the GAGA comparison stated in
\cite[Section~1, p.~1154]{TomeACh03ArapuraKang2011}.
This gives the displayed inequality.
\end{counterexample}

\begin{definition}[Finite-target differentials]
\label{def:ch03-finite-target}
For \(A\to B\), let \(K\) be the intersection of the kernels of
all \(B\)-linear maps from \(\Omega^1_{B/A}\) to finite
\(B\)-modules, and put
\(\Omega^f_{B/A}=\Omega^1_{B/A}/K\).
Then
\[
 \Hom_B(\Omega^f_{B/A},M)=\operatorname{Der}_A(B,M)
 \quad\text{for every finite }B\text{-module }M.
\]
Finiteness of \(\Omega^f_{B/A}\) is an additional condition.
This definition is a kernel-intersection quotient, not an
adic completion by definition.
\end{definition}

\begin{proposition}[Continuity and the formal line]
\label{prop:ch03-finite-target-line}
Let \(B\) be semilocal Noetherian, with radical \(\mathfrak r\)
and its \(\mathfrak r\)-adic topology.
Every derivation into a finite \(B\)-module is continuous for
the corresponding topology.  Completeness of \(B\) is unnecessary.
For \(B=k[[t]]\),
\[
 \Omega^f_{B/k}=B\,\dd t,\qquad D(g)=g'(t)D(t).
\]
Nevertheless, \(\Omega^1_{\QQ[[t]]/\QQ}\) is strictly larger than
\(\QQ[[t]]\,\dd t\).
\end{proposition}

\begin{proof}
Leibniz gives
\(D(\mathfrak r^n)\subset\mathfrak r^{n-1}M\).
Over \(k[[t]]\), a finite module is complete and separated.
Apply \(D\) to polynomial truncations of \(g\) and pass to the
limit to obtain \(D(g)=g'D(t)\).
The formal derivative into \(B\) itself shows that the resulting
universal finite-target module is exactly \(B\,\dd t\).

The field \(\QQ((t))\) is uncountable, whereas the set of its
elements algebraic over the countable field \(\QQ(t)\) is
countable.  It therefore contains an element transcendental
over \(\QQ(t)\).
A transcendence basis and separability in characteristic zero
give
\(\dim_{\QQ((t))}\Omega^1_{\QQ((t))/\QQ}\geq2\).
Localization would give dimension one if the algebraic
differential module of \(\QQ[[t]]\) were generated by \(\dd t\).
\end{proof}

\begin{proposition}[Two finite-target transitivity statements]
\label{prop:ch03-finite-target-transitivity}
Let \(A\to B\to C\).
If \(\Omega^f_{C/A}\) is finite, its quotient by the \(C\)-span
of \(\dd b\), \(b\in B\), is \(\Omega^f_{C/B}\).
In particular,
\[
 C\otimes_B\Omega^f_{B/A}\longrightarrow
 \Omega^f_{C/A}\longrightarrow\Omega^f_{C/B}\longrightarrow0
 \tag{\(*\)}
\]
is exact under either of the following hypotheses:
\begin{enumerate}
\item \(C\) is finite over \(B\) and \(\Omega^f_{B/A}\) is finite;
\item \(\Omega^f_{C/A}\) and the ordinary module
      \(\Omega^1_{B/A}\) are finite.
\end{enumerate}
In the first case all the differential modules in \((*)\) are
finite.
\end{proposition}

\begin{proof}
If \(\Omega^f_{C/A}\) is finite, the indicated quotient is
finite and represents \(B\)-derivations into finite \(C\)-modules.
Its identity is itself an admissible finite-target test; thus the
kernel-intersection construction identifies it with
\(\Omega^f_{C/B}\).

For the first alternative, choose finitely many \(B\)-algebra
generators \(c_i\) of \(C\).
Every finite \(C\)-module is finite over \(B\).  Start with
\[
 (C\otimes_B\Omega^f_{B/A})\oplus\bigoplus_i C\,\dd c_i
\]
and impose the differentials of all algebra relations.
The resulting finite module represents the finite-target
\(A\)-derivations of \(C\), so it is \(\Omega^f_{C/A}\).
The first assertion now proves exactness.
Also the finite module \(\Omega^1_{C/B}\) equals
\(\Omega^f_{C/B}\).

For the second alternative the identity of the finite module
\(\Omega^1_{B/A}\) is an admissible test, so
\(\Omega^1_{B/A}=\Omega^f_{B/A}\).
Ordinary transitivity supplies the first arrow, and the first
assertion identifies its cokernel.  This argument does not
require \(C\) finite over \(B\).
\end{proof}

\begin{proposition}[Continuous de Rham complexes of formal branches]
\label{prop:ch03-formal-branches}
Let \(k\) be a field of characteristic zero and \(a,b>0\).  The full
continuous de Rham complex of
\[
 A=k[[x]][y]/(y^a-x^b)
\]
has \(H^0=k\) and \(H^q=0\) for \(q>0\).
For \(k[[x]][y]/(y^2+P(x)y+Q(x))\), put \(f=P^2/4-Q\).
The same conclusion holds if \(f=0\) or \(f\) has positive
order.  If \(f\) is a unit with constant term \(c\), the
degree-zero cohomology is instead
\[
 k'=k[z]/(z^2-c),
\]
and the higher cohomology vanishes.
Here continuous differentials mean the finite-target
differentials and their full exterior complex.
\end{proposition}

\begin{proof}
Give \(x\) weight \(a\) and \(y\) weight \(b\).
The relation is homogeneous and the positive-weight filtration
is cofinal with the \(x\)-adic one: reduce every power of \(y\)
to exponent less than \(a\).
The finite differential modules are the completions of the
graded ones.  The Euler contraction preserves weights, hence
is continuous and extends to the completion.
Only the constant term has weight zero.

For the quadratic algebra, put \(z=y+P/2\), so \(z^2=f\).
If \(f=cx^m u(x)\), \(m>0\), with \(u(0)=1\), the formal
binomial square root of \(u\) exists.  Rescale \(z\) to obtain
\(z^2=cx^m\) and apply the same positive-weight contraction.
If \(f=0\), take any positive weight on \(z\).
If \(f\) is a unit, rescaling gives \(z^2=c\) and
\(A\simeq k'[[x]]\).  Since \(k'/k\) is finite étale,
its relative differentials vanish; formal integration in \(x\)
gives \(H^0=k'\) and no higher cohomology.
These are not assertions about unrestricted algebraic
differentials of power-series rings.
\end{proof}

\section{Line connections and the projective line}
\label{sec:ch03-line-connections}

\begin{proposition}[The precise flat line-connection obstruction]
\label{prop:ch03-line-obstruction}
Let \(X/k\) be smooth in characteristic zero.
A line bundle \(L\), with transition functions \(g_{ij}\), admits
an integrable connection if and only if
\[
 [\dd\log g_{ij}]=0
 \quad\text{in}\quad
 \mathbb H^2(X,F^1\Omega^\bullet_{X/k}),
 \qquad F^1\Omega^\bullet=[0\to\Omega^1\to\Omega^2\to\cdots].
\]
Its image in \(H^2_{\mathrm{dR}}(X/k)\) is
\(c_1^{\mathrm{dR}}(L)\).
Vanishing of this latter class is sufficient whenever the map
from the displayed obstruction group to de Rham cohomology
is injective, in particular when \(H^1(X,\OO_X)=0\), and hence
on an affine \(X\).
\end{proposition}

\begin{proof}
Use the complex of abelian sheaves
\[
 \mathcal D=[\OO_X^\times\xrightarrow{\dd\log}
                 \Omega^1_{X/k}\xrightarrow{\dd}\Omega^2_{X/k}
                 \to\cdots],
\]
with \(\OO_X^\times\) in degree zero.
Its degree-one hypercohomology describes transition functions
and local closed connection forms with their compatibility
identities; it therefore classifies line bundles with integrable
connection.
The exact sequence of complexes
\[
 0\longrightarrow F^1\Omega^\bullet
 \longrightarrow\mathcal D
 \longrightarrow\OO_X^\times[0]\longrightarrow0
\]
gives the obstruction and its necessity and sufficiency.
The map to full de Rham cohomology gives the usual first Chern
class.  Finally the sequence
\(F^1\Omega^\bullet\to\Omega^\bullet\to\OO_X[0]\)
shows that the kernel of this map is the image of
\(H^1(X,\OO_X)\).
\end{proof}

\begin{computation}[Integral crystalline cohomology of \(\PP^1\)]
\label{comp:ch03-p1}
Let \(k\) be perfect of characteristic \(p\), and \(W=W(k)\).
Then
\[
 H^0_{\mathrm{cris}}(\PP^1_k/W)=W,\qquad
 H^1_{\mathrm{cris}}(\PP^1_k/W)=0,\qquad
 H^2_{\mathrm{cris}}(\PP^1_k/W)=W\eta,
\]
where \(\eta=c_1(\OO(1))\).
Moreover
\[
 c_1(\OO(d))=d\eta,\qquad
 F(a\eta)=p\,\sigma_W(a)\eta.
\]
\end{computation}

\begin{proof}
The two standard affine charts of the proper lift \(\PP^1_W\)
give
\[
 H^0(\OO)=W,\quad H^1(\OO)=0,\quad
 H^0(\Omega^1)=0,\quad
 H^1(\Omega^1)=W[t^{-1}\dd t].
\]
For the last equality, quotient the Laurent differentials by
\(W[t]\dd t+t^{-2}W[t^{-1}]\dd t\); precisely the coefficient
of \(t^{-1}\dd t\) remains.
The hypercohomology spectral sequence consequently has only
the terms \((0,0)\) and \((1,1)\).
To justify the comparison over this \(W\), use
Theorem~\ref{thm:ch03-general-pd-structure}.
The base-compatible PD envelope of \(\PP^1_k\) in
\(\PP^1_W\) is \(\PP^1_W\) itself, since \((p)\) already
has the prescribed divided powers. Its weighted filtration is
cofinal with the \(p\)-adic filtration by
\eqref{eq:ch03-weighted-p-bounds}.
The complex in that theorem is therefore the completed
relative de Rham complex of this proper lift.

Formal functions identifies the cohomology of each completed
coherent differential sheaf with its algebraic cohomology:
EGA~III, Theorem~4.1.5 and Corollary~4.1.7,
pp.~125--126 \cite{TomeACh02EGAIII1961Existence}.
These algebraic cohomology modules are finite over the complete
DVR \(W\), hence already complete. The bounded de Rham spectral
sequences give the same comparison for the total complex.
Equivalently, the same two-chart calculation over each \(W/p^n\)
gives \(W/p^n,0,W/p^n\); its transition maps on the nonzero
cohomology groups are surjective, so no derived-limit term is
lost in passing to \(W\).
This proves the required \(W(k)\)-scope comparison.
The transition for \(\OO(d)\) gives
\(\dd\log(t^d)=d\,t^{-1}\dd t\).
The semilinear Frobenius lift \(t\mapsto t^p\) sends
\(t^{-1}\dd t\) to \(p\,t^{-1}\dd t\), proving the last formula.
This is a global hypercohomology calculation; it asserts no
ordinary affine de Rham acyclicity over \(W\).
\end{proof}

\section{Weighted PD completion and its limits}
\label{sec:ch03-weighted-completion}

\begin{definition}[Weighted PD tests]
\label{def:ch03-weighted-tests}
For a PD ideal \(J\), write \(J^{[r]}\) for the ideal generated
by products of divided powers whose total weight is at least \(r\).
A weighted PD cutoff is a condition
\(mJ^{[r]}=0\) for some positive integers \(m,r\).
Equivalently, \(N!J^{[N]}=0\) for some \(N\):
choose \(N\geq r\) with \(m\mid N!\).

For a PD base \((S,I_0,\gamma_0)\), assume its divided powers
extend to \(I_0\OO_X\).  The weighted crystalline site has tests
\(U\hookrightarrow T\), \(U\subset X\) open, with compatible
PD ideal \(J\), locally satisfying this cutoff, and Zariski
coverings of \(T\).  This is the site of
\cite[Definition~6.1.1, p.~29]{TomeACh03Masullo2020}.
\end{definition}

If \(D\) is a compatible ambient PD envelope with ideal \(J\), put
\[
 K_N=N!J^{[N]},\qquad D_N=D/K_N.
\]
Over a \(\QQ\)-base this is the ordinary ideal-adic system.
For the canonical PD ideal \(J=(p)\subset W(k)\),
\[
 (p^N)\subset N!J^{[N]}
              \subset(p^{v_p(N!)+1}).
 \label{eq:ch03-weighted-p-bounds}
 \tag{\(\dagger\)}
\]
The left inclusion follows from \(p^N=N!\gamma_N(p)\);
the right follows because every positive divided power lies
in \((p)\).  Thus these filtrations are cofinal with the
\(p\)-adic filtration.  Equality at a fixed index is a stronger
and generally false assertion.

\begin{counterexample}[Same-level coordinate operators need not descend]
\label{ex:ch03-quotient-differentials}
Let \(D_n=M_n=\QQ[x]/(x^n)\).
The Cartesian system carries its actual compatible connections
\[
 \dd:M_n\longrightarrow\Omega^1_{D_n/\QQ}
     =(\QQ[x]/(x^{n-1}))\,\dd x.
\]
Its limit is the continuous differential on \(\QQ[[x]]\).
But \(\partial_x\) does not give an endomorphism \(M_n\to M_n\):
it sends the zero class \(x^n\) to \(nx^{n-1}\ne0\).
The shifted map \(D_{n+1}\to D_n\) does exist.
\end{counterexample}

Consequently, a Cartesian system with actual quotient
differentials is not the same datum as a system of unshifted
coordinate endomorphisms at each quotient.  This corrects that
identification after Definition~3.2.5 in
\cite[p.~12]{TomeACh03Masullo2020}.
In general
\[
 \dd J^{[N]}\subset J^{[N-1]}\Omega^1_{D/S,\gamma},
 \qquad
 \dd K_N\subset (N-1)!J^{[N-1]}\Omega^1_{D/S,\gamma}.
\]
Completed complexes must use the actual quotient differentials,
or equivalent differential-degree shifted filtrations.

\begin{counterexample}[A principal square-zero PD ideal without a weighted cutoff]
\label{ex:ch03-pd-product}
Let
\[
 B=\prod_{\substack{q\ {\rm prime}\\q\ {\rm odd}}}
       \FF_q[\varepsilon_q]/(\varepsilon_q^2),\qquad
 J=\prod_q\FF_q\varepsilon_q.
\]
The ideal \(J=(\varepsilon_q)_qB\) is principal and square-zero.
It admits a PD structure with \(\gamma_2=0\), but
\[
 M J^{[N]}\ne0\qquad\text{for all }M,N\geq1.
\]
\end{counterexample}

\begin{proof}
We verify all PD identities on one prime component and then
compute the product filtration.
For any prime \(q\), set, for \(n\geq1\),
\[
 \gamma_n(a\varepsilon_q)=
 \begin{cases}
 a\varepsilon_q,& n=q^r,\ r\geq0,\\
 0,&\text{otherwise}.
 \end{cases}
\]
The mixed products in the addition identity vanish because
the ideal is square-zero.  Scalar compatibility follows from
\(b^{q^r}=b\) on the residue field \(\FF_q\).
For the product identity, the only possible nonzero right side
has \(m+n=q^r\); then
\(q\mid\binom{q^r}{m}\) for \(0<m<q^r\), so it too vanishes.

For iteration, only \(m=q^a,n=q^b\) can be nontrivial.
Its required coefficient is
\[
 c=\frac{(q^{a+b})!}{(q^a)!\,((q^b)!)^{q^a}} .
\]
Legendre's formula gives \(v_q(c)=0\).
If \(u_r\) is the unit part of \((q^r)!\), grouping the
nonmultiples of \(q\) into residue blocks gives
\(u_r\equiv(-1)^r\pmod q\) for odd \(q\), by Wilson's
identity.  Hence \(c\equiv1\pmod q\).
For \(q=2\), every unit is one modulo two, giving the same
conclusion.  If \(mn\) is a \(q\)-power, both factors are
\(q\)-powers; in all other cases both sides of the iteration
identity are zero.  This proves the full PD structure, including
iteration, for every prime.

Use the odd prime components in \(B\).  No odd prime power
equals two, so \(\gamma_2=0\) on \(J\).
Given \(M,N\), choose an odd prime \(q\nmid M\) and a power
\(q^r\geq N\).  The element supported only at \(q\) with value
\(\varepsilon_q\) is its own \(\gamma_{q^r}\), so lies in
\(J^{[N]}\).  Multiplication by \(M\) does not kill it.
\end{proof}

Thus a uniform relation \(m\gamma_n(x)=0\) at one divided-power
index, even for a principal square-zero ideal, need not imply
a weighted cutoff.  The auxiliary implication in
\cite[Remark~2.2.4, p.~8]{TomeACh03Masullo2020}
cannot be used in that generality.

\begin{counterexample}[The weighted completion can be larger]
\label{ex:ch03-weighted-noncompletion}
For the ring and ideal of Counterexample~\ref{ex:ch03-pd-product},
the natural map
\[
 B\longrightarrow\varprojlim_N B/(N!J^{[N]})
\]
is injective and not surjective, although the ordinary
\(J\)-adic completion is \(B\).
Even in \(\ZZ_2\) the canonical PD ideal \(J=(2)\) satisfies
\[
 3!J^{[3]}=(4)\ne(8)=J^3.
\]
\end{counterexample}

\begin{proof}
For \(N\geq2\), products of two positive divided powers vanish.
A single divided power of index at least two is supported at
at most one prime.  Conversely, the supported element
\(\varepsilon_q\) is a divided power of arbitrarily high
index.  Therefore
\[
 J^{[N]}=\bigoplus_q\FF_q\varepsilon_q,\qquad
 K_N=N!J^{[N]}=\bigoplus_{q>N}\FF_q\varepsilon_q .
\]
The intersection of the \(K_N\) is zero.
The finite sums \(b_N=\sum_{q\leq N}\varepsilon_q\) give
compatible classes in \(B/K_N\).
Any lift \(b\in B\) would have every coordinate equal to
\(\varepsilon_q\), by choosing \(N\geq q\).
But the difference between this element and \(b_2=0\) has
infinite support and is not in \(K_2\).
This proves non-surjectivity.  Ordinary completion is \(B\)
because \(J^2=0\).

For the final assertion,
\[
 v_2\bigl(\gamma_n(2)\bigr)=n-v_2(n!)=s_2(n).
 \]
Arbitrarily high powers of two have binary digit sum one,
so \(J^{[N]}=(2)\) for every \(N\).  Taking \(N=3\) gives
the stated unequal ideals.
\end{proof}

These are, respectively, failures of the unrestricted
completion and fixed-index ideal identifications in
\cite[Section~1.2, p.~2]{TomeACh03Masullo2020}.
The prime-adic cofinality in \((\dagger)\) remains valid.

\begin{proposition}[A first-order weighted-cutoff repair]
\label{prop:ch03-first-order-pd-cutoff}
Let \((B,I,\gamma)\) be a PD \(A\)-algebra with
\(mI^{[r]}=0\), and put \(\Omega=\Omega^1_{B/A,\gamma}\).
The square-zero algebra
\[
 C=B\oplus\Omega,\qquad
 (b,\omega)(c,\nu)=(bc,b\nu+c\omega)
\]
has a PD ideal \(J=I\oplus\Omega\) with
\[
 \gamma_n(b,\omega)
       =(\gamma_n(b),\gamma_{n-1}(b)\omega)
       \qquad(n\geq1).
\]
Both \(b\mapsto(b,0)\) and \(b\mapsto(b,\dd b)\) are PD maps,
and
\[
 J^{[N]}\subset I^{[N]}\oplus I^{[N-1]}\Omega,\qquad
 mJ^{[r+1]}=0.
\]
\end{proposition}

\begin{proof}
We check the extension of divided powers, then estimate its
filtration.  Addition follows from the PD addition identity
after retaining at most one \(\Omega\)-factor.
For scalar multiplication, the second components agree by
\[
 \gamma_{n-1}(ab)(a\omega+b\nu)
 =a^n\gamma_{n-1}(b)\omega
       +na^{n-1}\gamma_n(b)\nu.
\]
Here \(b\gamma_{n-1}(b)=n\gamma_n(b)\).
For the product identity, Pascal's identity combines the
two possible \(\Omega\)-terms.
For iteration the coefficient of \(\omega\) is
\[
 \frac{(mn-1)!}{(m-1)!(n!)^{m-1}(n-1)!}
       =\frac{(mn)!}{m!(n!)^m},
\]
exactly the coefficient in the PD iteration identity.
These are integral identities; the displayed fractions
denote their integer combinatorial coefficients.
No integer is being inverted in \(B\).

The relation defining \(\Omega\) makes the second map PD,
and the first map plainly is.
Their differences represent PD-compatible derivations,
which is the relevant first-order universal property.
In a product of divided powers of total weight at least
\(N\), the first component has PD weight at least \(N\).
Each nonzero second component uses exactly one
\(\Omega\)-factor and has remaining PD weight at least
\(N-1\).  This gives the inclusion and the cutoff.
\end{proof}

This construction supplies the required first-order test
directly.  It does not identify an arbitrary ordinary
tensor-product envelope with a PD coproduct, and it does
not require the false implication excluded above.

\begin{theorem}[Structure coefficients over a general PD base]
\label{thm:ch03-general-pd-structure}
Use the compatible PD base and weighted site of
Definition~\ref{def:ch03-weighted-tests}.
Assume a closed immersion \(X\hookrightarrow Y\) with \(Y/S\)
smooth; in the affine setup take \(X\) of finite type over
the base.  Let \(D_Y(X)\) be the compatible PD envelope and
\(D_N=D_Y(X)/(N!J^{[N]})\).
Then the structure-sheaf comparison has the form
\[
 R\Gamma((X/S)_{\mathrm{cris}},\OO_{X/S})
 \simeq
 R\Gamma\left(X_{\mathrm{Zar}},
       \varprojlim_N\Omega^\bullet_{D_N/S,\gamma}\right).
\]
The terms on the right are the actual PD-compatible
differential modules of the quotients, viewed on their
common underlying space \(X\).
\end{theorem}

\proofidea
This is the structure-coefficient scope of
\cite[Theorem~6.2.1, p.~31]{TomeACh03Masullo2020}.
One uses the compatible ambient PD envelopes, the
cosimplicial resolution and PD integration.
Differentiation lowers the PD filtration, so either the
actual quotient modules or their cofinal shifted
filtrations are used.  Structure coefficients have
surjective transitions; this supplies the inverse-limit
acyclicity in the descent argument.
Proposition~\ref{prop:ch03-first-order-pd-cutoff}
provides the first-order cutoff in the genuine
PD-compatible construction.
For other coefficients the data must retain the full
Cartesian system with its actual differential quotients.
Neither arbitrary modules over the completed ring nor
unshifted coordinate operators may be substituted for it.

\begin{counterexample}[An actual sheaf with a missing derived limit]
\label{ex:ch03-pd-sheaf-derived-limit}
On the weighted PD site of \(X=\Spec\FF_p\) over
\(\ZZ_p\), there is an objectwise quasi-coherent sheaf
\(\mathcal F\) with
\[
 H^0(\mathcal F)=0,\qquad
 H^1(\mathcal F)=\FF_p[[t]]/\FF_p[t],\qquad
 H^i(\mathcal F)=0\quad(i>1),
\]
although every term of the ordinary-limit ambient Čech
complex for the presentation \(\ZZ_p\to\FF_p\) is zero.
The sheaf is not a crystal.
\end{counterexample}

\begin{proof}
The proof constructs the sheaf on all tests, computes its
cohomology with a projective resolution of the terminal
abelian sheaf, and then compares the ordinary inverse limit.

An affine test has a compatible PD surjection \(B\to\FF_p\)
with kernel \(J\) and \(N!J^{[N]}=0\) for some \(N\).
Every \(x\in J\) satisfies \(x^N=N!\gamma_N(x)=0\).
Consequently the test has one underlying point; its
Zariski coverings are trivial.
In particular \(p\) is nilpotent.  Write \(e(B)\) for the
least positive \(e\) such that \(p^eB=0\), and set
\[
 \mathcal F(B)=(B/pB)[t].
\]
For a PD base map \(B\to C\), use coefficient extension
followed by multiplication by \(t^{e(B)-e(C)}\).
The exponent is nonnegative and is additive under
composition.  These rules define a sheaf on all the
nonempty tests.  Each value is quasi-coherent on its test.
The restriction from \(\ZZ/p^2\) to \(\FF_p\) is
multiplication by \(t\), so it is not Cartesian.

Let \(D_n=\Spec(\ZZ/p^n)\), with canonical divided powers,
and \(P_n=\ZZ[h_{D_n}]\), the free abelian presheaf on its
representable sheaf.
A test \(T=\Spec B\) has a unique map \(T\to D_n\)
exactly when \(n\geq e(B)\).  Hence
\(\varinjlim h_{D_n}=1\), the terminal sheaf.
Evaluation is exact on this trivial-topology site, so
Yoneda makes every \(P_n\) projective.
The countable telescope sequence is exact:
\[
 0\longrightarrow\bigoplus_{n\geq1}P_n
 \xrightarrow{\,1-s\,}\bigoplus_{n\geq1}P_n
 \longrightarrow\ZZ[1]\longrightarrow0.
\]
Pointwise injectivity follows from finite support, and
its cokernel is the direct limit.
Applying \(\Hom(-,\mathcal F)\) therefore computes the
ordinary abelian-sheaf cohomology by
\[
 \prod_{n\geq1}\FF_p[t]\xrightarrow{\Delta}
 \prod_{n\geq1}\FF_p[t],\qquad
 \Delta(a)_n=a_n-ta_{n+1}.
\]
Its kernel is zero because every \(a_n\) would be
divisible by arbitrarily high powers of \(t\).

Define \(\Phi(b)=\sum_{n\geq1}t^{n-1}b_n\).
The sum is well defined in \(\FF_p[[t]]\);
each coefficient receives only finitely many contributions.
It is surjective, and
\(\Phi(\Delta a)=a_1\) is a polynomial.
Conversely, if \(\Phi(b)=P\) is polynomial, set
\[
 a_n=t^{-(n-1)}
       \left(P-\sum_{j<n}t^{j-1}b_j\right).
\]
The numerator is a polynomial divisible by \(t^{n-1}\),
so \(a_n\) is a polynomial, and
\(a_n-ta_{n+1}=b_n\).
This computes the cokernel exactly as
\(\FF_p[[t]]/\FF_p[t]\); the resolution has length one.

There is a second way to justify the derived-limit step.
In the category of test rings, let \(i(n)=\ZZ/p^n\) and
give the positive integers arrows \(n\to m\) for \(n\geq m\).
The unique-map calculation gives \(i\dashv e\).
Left Kan extension of a covariant abelian functor along
\(i\) is evaluation at \(e(B)\), so it is exact.
Restriction therefore preserves injectives, and the
derived global limit agrees with the derived limit of
the tower \((\FF_p[t],\times t)\) just computed.

Finally every repeated ambient tensor product for
\(\ZZ_p\to\FF_p\) is again \(\ZZ_p\).
Its weighted quotient tower is cofinal with the
\(p\)-power quotients by \((\dagger)\).
The restrictions on \(\mathcal F\) multiply by the
corresponding positive powers of \(t\); their ordinary
inverse limit is zero.  Thus the proposed ordinary-limit
Čech complex is zero in every degree, whereas the actual
first cohomology is nonzero.
\end{proof}

The ordinary-limit assertion of
\cite[Proposition~5.2.1, pp.~27--29]{TomeACh03Masullo2020}
therefore fails for this objectwise quasi-coherent sheaf.
It also explains why reductions to that proposition for
arbitrary complexes require an additional hypothesis.
For a crystal, the Cartesian quotient transitions are
surjective, which is exactly the missing condition in
this example.

\section{Frobenius maps, lifts and ordinary operators}
\label{sec:ch03-frobenius-lifts}

\begin{proposition}[Frobenius chain maps]
\label{prop:ch03-frobenius-chain}
In characteristic \(p\), the maps
\[
 \OO_X[0]\xrightarrow{\,a\mapsto a^p\,}\Omega^\bullet_X,
 \qquad
 \Omega^\bullet_X\longrightarrow\OO_X[0]
\]
are maps of complexes of \(\FF_p\)-sheaves, and their
composite is Frobenius.  The first map lands in closed
functions.  Its relative \(\OO\)-linear form uses relative
Frobenius and the corresponding scalar twist.
These maps do not in general give cohomological comparison
isomorphisms.
\end{proposition}

\begin{proof}
The first assertion is \(\dd(a^p)=0\); the second map is
the identity in degree zero and zero in positive degrees.
Their composite in degree zero is \(a\mapsto a^p\).

On \(X=\Affine^1_{\FF_p}\), the Artin--Schreier sequence
identifies the class of \(t\) with a nonzero element of
\(H^1_{\text{ét}}(X,\FF_p)\).
It is nonzero because \(h^p-h=t\) has no polynomial
solution: a nonconstant left side has degree divisible
by \(p\), and a constant left side is zero.
The map from the constant sheaf \(\FF_p\) to the de Rham
complex factors through \(\OO_X[0]\) by the first displayed
map.  Since \(H^1_{\text{ét}}(X,\OO_X)=0\),
this nonzero class maps to zero in de Rham cohomology.
Étale and Zariski hypercohomology agree here for the
quasi-coherent de Rham terms.

There is a separate singular boundary.  For \(p>2\), let
\(A=\FF_p[\varepsilon]/(\varepsilon^2)\).
Then
\[
 \Omega^1_{A/\FF_p}=\FF_p\,\dd\varepsilon,\qquad
 \dd(a+b\varepsilon)=b\,\dd\varepsilon,
\]
so \(H^0_{\mathrm{dR}}(A)=\FF_p\).
Frobenius on \(A\) kills the nonzero element \(\varepsilon\).
Thus the smooth closed-function identification cannot be
extended to this singular ring by the same formula.
\end{proof}

\begin{proposition}[Affine formal Frobenius lifting]
\label{prop:ch03-formal-frobenius-lift}
Let \(A\) be \(p\)-adically complete, with a continuous
endomorphism \(\sigma\) reducing to Frobenius modulo \(p\).
Let \(B\) be a \(p\)-adically complete, formally smooth
\(A\)-algebra in the \(p\)-adic lifting sense; a smooth
affine formal algebra of finite presentation suffices.
Put
\[
 B^{(\sigma)}=B\widehat\otimes_{A,\sigma}A.
\]
The relative Frobenius of the special fiber admits a
continuous \(A\)-algebra lift \(B^{(\sigma)}\to B\).
An ordinary stratification identifies the completed
pullbacks along two such lifts, compatibly with composition.
The completion in this last assertion is the inverse
limit of the specified finite-level pullbacks.
\end{proposition}

\begin{proof}
Completed base change preserves the formal lifting
property.  The map
\[
 B^{(\sigma)}\longrightarrow B/pB,\qquad
 b\otimes a\longmapsto b^pa
\]
is well defined because \(\sigma(a)\equiv a^p\pmod p\).
Inductively lift it through \(B/p^{n+1}\to B/p^n\).
The kernel \(p^nB/p^{n+1}B\) is square-zero for \(n\geq1\),
so formal smoothness supplies a compatible lift at each
step.  Taking the inverse limit gives the continuous map.
This proof does not divide by \(p\) or assume that \(B\)
is \(p\)-torsion-free.

Two lifts have coordinate differences in \(pB\).
Modulo \(p^e\), the evaluated diagonal ideal therefore
has \(e\)-th power zero.  The order-\((e-1)\) ordinary
stratification gives the pullback isomorphism at that
level.  Its cocycle gives compatibility for three lifts,
and its restriction identities give compatibility as
\(e\) varies.  Taking the inverse limit proves the
assertion about completed pullbacks.
\end{proof}

This is an affine existence theorem.  It does not choose
a global lift on an arbitrary scheme, or give an integral
lattice for an arbitrary rational connection.

\begin{theorem}[Specified-lift Frobenius division]
\label{thm:ch03-berthelot-finite}
Let \(S\) carry a quasi-coherent nilpotent ideal
\(\mathfrak a\) containing \(p\), put \(S_0=V(\mathfrak a)\),
and fix \(\sigma:S\to S\) lifting absolute Frobenius on
\(S_0\).  Let \(X/S\) be smooth and fix
\(F:X\to X^{(1)}\) lifting relative Frobenius, where
\(X^{(i)}=X\times_{S,\sigma^i}S\).
There is an equivalence
\[
 \{(E_i,\alpha_i:F^*E_{i+1}\simeq E_i)_{i\geq0}\}
 \simeq
 \mathcal D^{(\infty)}_{X/S}\text{-}\mathrm{Mod}.
\]
The \(E_i\) are arbitrary \(\OO_{X^{(i)}}\)-modules, and
\(\mathcal D^{(\infty)}\) is the full ordinary ring of
finite-order differential operators.
The underlying module of the image is \(E_0\).
The equivalence is exact, \(\OO_S\)-linear, respects
tensor products, and respects base change preserving the
ideals and commuting with the specified Frobenius lifts.
Over a perfect field it agrees with Gieseker's equivalence.
\end{theorem}

This is \cite[Section~1.1 and Theorem~2.4,
pp.~3 and~13]{TomeACh03Berthelot2010}.
Frobenius descent gives the unique compatible operator
structures on the divided system and reconstructs the
system from its zeroth term.
Neither coherence nor local freeness is a coefficient
hypothesis.  The maps \(\sigma,F\) are part of the input.

\begin{theorem}[The formal complete version]
\label{thm:ch03-berthelot-formal}
Let \(\mathfrak S\) be locally Noetherian adic, with ideal
of definition \(\mathfrak a\) containing \(p\), and let
\(\sigma\) lift Frobenius of \(\mathfrak S_0\).
Let \(\mathfrak X/\mathfrak S\) be \(\mathfrak a\)-adic
and smooth, so every \(X_r/S_r\) is smooth for
\(S_r=\mathfrak S/\mathfrak a^{r+1}\).
Fix a relative Frobenius lift \(F\).
Set
\[
 \mathcal D^{(\infty)}_{\mathfrak X/\mathfrak S}
   =\bigcup_{d\geq0}\varprojlim_r
       \mathcal D^{(\infty)}_{X_r/S_r,\leq d}.
\]
There is an equivalence between \(F\)-divided modules whose
terms are separated and \(\mathfrak a\)-adically complete
and modules over this algebra whose underlying modules
are separated and complete.
It has underlying module \(E_0\), is \(\OO_{\mathfrak S}\)-linear,
preserves exact sequences of complete modules, respects
completed tensor products, and recovers
Theorem~\ref{thm:ch03-berthelot-finite} on objects killed
by a fixed power of \(\mathfrak a\).
\end{theorem}

This is \cite[Section~2.5 and Theorem~2.6,
pp.~13--14]{TomeACh03Berthelot2010}.
The operator order bound precedes the inverse limit.
Exactness here concerns sequences whose terms already
belong to the complete category.

\begin{example}[The two orders of completion differ]
\label{ex:ch03-uniform-operator-order}
On \(B=\ZZ_p\langle t\rangle\), let \(\partial^{[n]}\)
be the ordinary Hasse operator of order \(n\).
The finite-level operators
\[
 T_r=\sum_{0\leq n<r}p^n\partial^{[n]}
       \quad\text{on }B/p^rB
\]
are compatible.  Thus they give an element of
\(\varprojlim_r\bigcup_d\mathcal D_{\leq d}(B/p^rB)\).
They do not belong to
\(\bigcup_d\varprojlim_r\mathcal D_{\leq d}(B/p^rB)\).
Indeed, for any bound \(d\), take \(r>n>d\).
The coefficient \(p^n\) of the independent Hasse basis
element \(\partial^{[n]}\) is nonzero modulo \(p^r\),
so \(T_r\) has order exceeding \(d\).
\end{example}

\section{Logarithmic and rational coefficient categories}
\label{sec:ch03-log-rational}

\begin{theorem}[Logarithmic infinitesimal comparisons]
\label{thm:ch03-shiho-log}
Let \((X,M)\to(S,N)\) be a log-smooth morphism of fine
log schemes over \(\QQ\).
Coherent integrable log connections, coherent log
stratifications, and coherent crystals on the log
infinitesimal site are equivalent categories.
Here a test is an exact nilpotent closed log immersion
\((U,M_U)\hookrightarrow(T,M_T)\), with \(U\) étale over
\(X\), and coverings come from étale covers of \(T\).

For the formal version, let \(V\) be a complete DVR of
mixed characteristic \((0,p)\), with fraction field \(K\).
Use Noetherian \(p\)-adic formal \(V\)-schemes topologically
of finite type, formally log-smooth over the base, and
isocoherent coefficients: modules isomorphic to
\(K\otimes_V E\) for a coherent integral module \(E\).
Formal log connections, formal log stratifications and
log infinitesimal isocrystals are then equivalent.
Formal tensor products are completed.

If \(X\to(\Spec V,N)\) is proper log smooth, coherent
integrable log connections on the generic fiber \(X_K\)
are equivalent to log infinitesimal isocrystals on its
\(p\)-adic completion.
\end{theorem}

These are \cite[Conventions p.~516, Definitions~3.2.12--13,
Theorem~3.2.15 and Corollary~3.2.16,
pp.~578--581]{TomeACh03Shiho2000}.
The crystal-to-stratification functor evaluates on log
diagonal neighborhoods.
In the reverse direction, log smoothness gives lifts
étale locally across exact nilpotent immersions; the
stratification cocycle glues their pullbacks.
The connection description uses the rational Taylor
correspondence.
The proper generic-fiber assertion is an isocoherent,
rational equivalence.  It does not say that the
connection preserves a coherent integral lattice.

\begin{theorem}[Ordinary, crystalline and convergent operator realizations]
\label{thm:ch03-rational-operators}
Let \(k\) be algebraically closed of characteristic \(p\),
\(W=W(k)\), \(K=W[1/p]\), and let \(X/k\) be a smooth variety with
a chosen \(p\)-adic smooth formal Witt lift \(\mathfrak X\).
Put \(X_n=\mathfrak X/p^n\) and
\[
 \widehat{\mathcal D}=\varprojlim_n\mathcal D_{X_n/W_n},
 \qquad
 \widehat{\mathcal D}^{(m)}
       =\varprojlim_n\mathcal D^{(m)}_{X_n/W_n},
 \qquad
 \mathcal D^\dagger_{\QQ}
       =\varinjlim_m\widehat{\mathcal D}^{(m)}[1/p].
\]
The first finite-level ring is the full ordinary
differential-operator ring; the superscript \(m\) denotes
the level-\(m\) PD operator ring.
Use finite-presentation crystals and their
\(\QQ\)-linearizations.  Then:
\begin{enumerate}
\item \(\operatorname{Inf}(X/W_n)\) is equivalent to
      \(\OO_{X_n}\)-coherent left
      \(\mathcal D_{X_n/W_n}\)-modules.
\item \(\operatorname{Inf}(X/W)\) is equivalent to
      \(\OO_{\mathfrak X}\)-coherent modules with
      continuous \(\widehat{\mathcal D}\)-action.
\item \(\operatorname{Crys}(X/W)_{\QQ}\) fully embeds in
      the \(\OO_{\mathfrak X}[1/p]\)-coherent left
      \(\widehat{\mathcal D}^{(0)}[1/p]\)-modules.
      Similarly, \(\operatorname{Inf}(X/W)_{\QQ}\)
      fully embeds in the \(\OO_{\mathfrak X}[1/p]\)-coherent
      modules with continuous \(\widehat{\mathcal D}[1/p]\)-action.
\item \(\operatorname{Conv}(X/K)\) is equivalent to
      \(\OO_{\mathfrak X}[1/p]\)-coherent left
      \(\mathcal D^\dagger_{\QQ}\)-modules.
      Its fully faithful functor to
      \(\operatorname{Crys}(X/W)_{\QQ}\) corresponds to
      restriction of scalars along
      \(\widehat{\mathcal D}^{(0)}[1/p]
         \to\mathcal D^\dagger_{\QQ}\);
      the convergent and crystalline cohomology groups
      of such coefficients agree.
\end{enumerate}
The ordinary-to-PD comparison points from
\(\operatorname{Inf}(X/W)\) to
\(\operatorname{Crys}(X/W)\); on the lift it restricts
the full ordinary completed action to its level-zero
PD subalgebra.  Its rationalization is fully faithful.
The rational full embeddings in (3) are not asserted
to be equivalences onto all modules over the displayed
rational operator rings.
\end{theorem}

\proofidea
The exact coefficient realizations and functor directions
are \cite[Section~1, (1.13), (1.17)--(1.18),
(1.23)--(1.28), pp.~2117--2122]{TomeACh03EsnaultShiho2018}.
Finite-level ordinary stratifications yield the full
operator action; compatible reductions yield the stated
continuous completed action.
For rational full faithfulness of ordinary-to-PD
restriction, the level-zero rational algebra contains
every finite-order divided differential operator after
the factorial denominators have been inverted.
A map commuting with that algebra therefore commutes
with all finite-order ordinary operators.
These operators are dense in the completed action,
and continuity extends the equality.
Maps between coherent formal rational modules are
continuous locally, since their denominators are
bounded on a finite set of generators.
This rational argument uses no assertion that every
integral crystal is locally free.

The meaning of \(\QQ\)-linearization here includes an
integral object of origin.  It does not solve the
essential-image problem for arbitrary rational
connections.  Also, \(\widehat{\mathcal D}\) takes an
inverse limit of full finite-level rings; it is different
from the uniform-order algebra in
Theorem~\ref{thm:ch03-berthelot-formal}.

\begin{counterexample}[Torsion prevents integral fullness]
\label{ex:ch03-integral-inf-pd-torsion}
On \(X=\Affine^1_k\), with \(k\) algebraically closed of
characteristic \(p\), the ordinary-to-PD comparison is
not full on all finite-presentation infinitesimal
crystals.  The single crystal \(\OO/p\) already gives
a counterexample.  Its values need not be locally free.
\end{counterexample}

\begin{proof}
We construct the crystal on all tests, exhibit a PD
endomorphism, and use two ordinary test maps to rule
out an ordinary lift.
On every ordinary nilpotent test \(U\hookrightarrow T\)
over some \(W_n\), set \(E_T=\OO_T/p\OO_T\).
This is finitely presented, and
\[
 h^*(\OO_T/p)=\OO_{T'}/p
\]
for every test map \(h:T'\to T\).
These canonical identifications compose and satisfy
Zariski descent, so \(E\) is a genuine infinitesimal
crystal of finite presentation.
On the test \(\Spec W_2[x]\), with its canonical compatible
PD ideal \((p)\), its value \(k[x]\) is
nonzero and killed by \(p\), hence is not locally free
over \(W_2[x]\), although \(E_X=\OO_X\) is locally free.

The same values define its PD realization.
On any PD test with ideal \(J\), choose a local lift
\(a\) of the coordinate \(x\), and let \(\alpha_T\)
multiply \(E_T\) by \(a^p\bmod p\).
Changing the lift by \(j\in J\) changes this multiplier
by
\[
 (a+j)^p-a^p=j^p=p!\gamma_p(j)=0\pmod p.
\]
Thus the local maps glue and commute with every PD
test map.  This construction works on the full PD
site, with no ordinary nilpotence assumption on its
whole ideal.  Its value on \(X\) is multiplication
by \(x^p\).

Now use the ordinary nilpotent test
\[
 T=\Spec k[x,u]/(u^{p+1}),\qquad X\hookrightarrow T:
 u=0 .
\]
It has two maps to the identity test \(X\hookrightarrow X\),
given on rings by \(x\mapsto x\) and \(x\mapsto x+u\).
An ordinary crystal endomorphism whose value on \(X\)
is multiplication by \(x^p\) would, by naturality,
have value on \(T\) simultaneously multiplication
by \(x^p\) and by \((x+u)^p=x^p+u^p\).
This is impossible because \(u^p\ne0\).
\end{proof}

Under the finite-presentation definitions on
pp.~2114 and~2118 of \cite{TomeACh03EsnaultShiho2018},
this corrects three unqualified assertions: local
freeness detected on \(E_X\) on p.~2117, local freeness
of every infinitesimal value on p.~2120, and integral
full faithfulness on p.~2122.
The object becomes zero after inverting \(p\), so the
rational assertions in
Theorem~\ref{thm:ch03-rational-operators} are unaffected.
The loss of higher transport is also visible in
Counterexample~\ref{ex:transport-higher}.

\begin{proposition}[The exact endomorphism rings]
\label{prop:ch03-integral-inf-pd-endomorphisms}
In Counterexample~\ref{ex:ch03-integral-inf-pd-torsion}, write
\(Q\) for the actual crystal \(Q_T=\OO_T/p\). Then
\[
 \End_{\operatorname{Inf}(X/W)}(Q)=k,
 \qquad
 \End_{\operatorname{Crys}(X/W)}(Q)=k[x^p].
\]
The comparison induces the inclusion of constants.
\end{proposition}

\begin{proof}
First we prove that an endomorphism is determined by its component
on \(X\), in both categories. For an arbitrary test \(T\), put
\(T_0=T\times_W k\). It is again an admissible test.
In the ordinary case the defining ideal stays nilpotent under
quotient. In the PD case the ideal \(p\OO_T\) is PD-stable,
since base compatibility gives
\[
 \gamma_n(pa)=a^n\gamma_n(p)\in p\OO_T.
\]
Indeed, the canonical coefficient \(p^n/n!\) belongs to \(pW\)
for every positive \(n\). Thus the PD structure descends to
\(T_0\).

An \(\OO_T\)-linear endomorphism of the cyclic module
\(Q_T=\OO_T/p\) is locally multiplication by a unique section
of \(\OO_T/p\). Pullback to \(T_0\) therefore loses no
information about it. On an open covering of \(T_0\), lift the
coordinate \(x\) from the closed part to a section \(y\).
It defines a \(k\)-morphism to \(\Affine^1_k=X\) restricting
to the prescribed map on the closed part, hence a morphism to
the identity test. In the PD category its compatibility with
the target's zero ideal is automatic.
If the component on \(X\) is multiplication by \(f(x)\),
with \(f\in k[x]\), naturality forces multiplication by
\(f(y)\) on these open tests. Consequently it determines the
endomorphism everywhere. No global retraction was required.

Suppose first that the endomorphism is infinitesimal and
\(f\) has positive degree \(d\), with leading coefficient
\(a_d\ne0\). Use the ordinary test
\[
 k[x,u]/(u^{d+1})
\]
and its two maps from \(k[x]\), given by \(x\mapsto x\) and
\(x\mapsto x+u\). The coefficient of \(u^d\) in
\(f(x+u)-f(x)\) is \(a_d\), so the two required values differ.
Thus \(f\) is constant. Every constant does define an all-test
endomorphism through the canonical scalars \(k=W/p\), giving
the first ring.

For the crystalline category, use the square-zero test
\(k[x,u]/(u^2)\) with all divided powers of index at least two
zero on \((u)\). This is compatible with the base and satisfies
the PD identities, since every product of two elements of the
ideal is zero. Its two coordinate maps require
\[
 f(x+u)-f(x)=f'(x)u=0.
\]
Hence \(f'=0\), or equivalently \(f\in k[x^p]\).
Conversely, the preceding counterexample constructs the
endomorphism with component \(x^p\) on every PD test.
Polynomials in that endomorphism with coefficients in \(k\)
construct every element of \(k[x^p]\). The determination already
proved shows that there are no other endomorphisms and that the
ring operations have their displayed meaning.
The comparison retains the component on \(X\), so is the stated
inclusion. All these coefficients vanish after inverting \(p\).
\end{proof}

\begin{counterexample}[A rational connection with no finite integral lattice]
\label{ex:ch03-no-integral-lattice}
Let \(B=\ZZ_p\langle t\rangle\) and
\[
 E=B[1/p]e,\qquad \nabla(e)=p^{-1}e\,\dd t.
\]
There is no nonzero finite \(B\)-submodule of \(E\)
stable under \(\nabla\).  In particular this rational
connection has no finite integral connection lattice.
\end{counterexample}

\begin{proof}
Write the coordinate covariant derivative as
\(D=\partial_t+p^{-1}\).
If a nonzero finite stable submodule \(L\) existed,
multiply it by a power of \(p\) so that
\(L\subset B e\) and \(L\not\subset pB e\).
This is possible by taking the minimum \(p\)-adic
valuation of a finite generating set.
Choose \(a e\in L\) with \(a\notin pB\).
Stability gives \(D(a)\in B\), while
\(\partial_ta\in B\).
Hence \(a/p=D(a)-\partial_ta\in B\), a contradiction.

For a full lattice there is also a direct iteration
argument.  Finite generation gives
\(L\subset p^{-m}Be\), while \(L[1/p]=E\) gives
\(p^ne\in L\) for some \(n\).
Stability would imply
\[
 D^r(p^ne)=p^{n-r}e\in L\qquad(r\geq0),
\]
contradicting the common denominator bound as soon
as \(r>n+m\).
\end{proof}

\section{The specified-Frobenius transform}
\label{sec:ch03-f-transform}

\begin{theorem}[From a \(p\)-connection to a connection]
\label{thm:ch03-ogus-transform}
Let \(Y/S\) be a \(p\)-completely smooth morphism of
crystalline prisms, with the specified compatible
Frobenius lifts and relative lift \(F:Y\to Y^{(p)}\).
Thus the formal bases here are \(p\)-torsion-free and
\(p\)-adically complete, with prism ideal \((p)\).
Let \(E'\) be \(p\)-completely quasi-coherent on \(Y^{(p)}\),
with an integrable \(p\)-connection
\[
 \nabla'(ae')=a\nabla'e'+p e'\otimes\dd a.
\]
Put \(\zeta=\dd F/p\) and \(E=F^*E'\), with completed
pullback.  There is a unique integrable ordinary
connection satisfying
\[
 \nabla(1\otimes e')=(1\otimes\zeta)(\nabla'e').
\]
If \(\eta:E'\to F_*E\) is the pullback map, then
\[
 \eta\otimes\bigwedge\nolimits^q\zeta:
 \operatorname{DR}_p(E')\longrightarrow
 F_*\operatorname{DR}(E)
\]
is a map of complexes.

On quasi-nilpotent integrable \(p\)-connections, the
transform is an equivalence with quasi-nilpotent
integrable ordinary connections.  For such \(E'\)
the displayed map is a strict quasi-isomorphism:
its ordinary reduction modulo \(p^n\) is a
quasi-isomorphism for every \(n\geq1\).
\end{theorem}

This is \cite[Proposition~5.1.1 and Theorems~5.1.4,
5.1.6, pp.~146--148]{TomeACh03Ogus2026};
Theorem~5.1.4 is credited there to Shiho.
The coefficient convention is
\cite[Definition~7.4.1, p.~225]{TomeACh03Ogus2026}:
on the \(p\)-completely flat site, affine values are
separated complete modules satisfying completed flat
base change, equivalently quasi-coherence of each
reduction.  No finite generation or coefficient
flatness is required.
Strict quasi-isomorphism has the finite-level meaning
of \cite[Definition~7.2.2, p.~216]{TomeACh03Ogus2026};
it is a statement about \(p\)-adic systems, not a
replacement of the coefficient category by arbitrary
derived-complete complexes.

\proofidea
The formula is balanced because
\(p\zeta(\dd a)=\dd F(a)\).
The corresponding identity on exterior forms proves
the chain-map assertion, and integrability is
preserved.  The strict comparison uses the
quasi-nilpotent Higgs filtration modulo \(p\), Cartier
comparison on its successive quotients, and the
finite \(p\)-adic filtrations for higher reductions.
The source's hypotheses on coefficients and
quasi-nilpotence are retained in this argument.

The chosen \(F\) is essential:
\cite[Remark~5.1.3, p.~148]{TomeACh03Ogus2026}
explains that a \(p\)-connection alone does not identify
the pullbacks along two different lifts.
Nor is the transform fully faithful on all integrable
\(p\)-connections
\cite[Remark~5.1.5, p.~148]{TomeACh03Ogus2026}.

\begin{computation}[The line transform and a different isogeny]
\label{comp:ch03-line-f-transform}
Let
\[
 B'=\ZZ_p\langle t'\rangle,\quad B=\ZZ_p\langle t\rangle,
 \quad F(t')=t^p,
\]
and give \(B'\) the \(p\)-connection \(p\,\dd\).
Its transform is \((B,\dd)\), and the complex map is
\[
 f(t')\longmapsto f(t^p),\qquad
 g(t')\dd t'\longmapsto g(t^p)t^{p-1}\dd t.
\]
It is a quasi-isomorphism modulo every \(p^n\).
Separately, for a differential complex in degrees
\(0,\ldots,d\), multiplication by \(p^q\) in degree \(q\)
maps its differential \(\dd_\nabla\) to \(p\dd_\nabla\);
multiplication by \(p^{d-q}\) gives a reverse map.
Their composites are \(p^d\), so this second comparison
is an isogeny and becomes an isomorphism after inverting
\(p\).  It does not by itself give an integral
quasi-isomorphism.
\end{computation}

\begin{proof}
Since \(\zeta(\dd t')=t^{p-1}\dd t\), the displayed
formula follows directly.  It respects differentials
because
\(\dd f(t^p)=p f'(t^p)t^{p-1}\dd t\).
Modulo \(p^n\), the restricted series rings are
polynomial rings.
Split the target complex by function exponent modulo
\(p\).  For \(1\leq r<p\), its pairs are
\[
 t^{pk+r}\longmapsto(pk+r)t^{pk+r-1}\dd t,
 \qquad k\geq0.
\]
The scalar \(pk+r\) is a unit modulo every \(p^n\);
its inverse contracts this summand.
The remaining summand consists of functions with
exponents divisible by \(p\) and forms with exponents
congruent to \(p-1\).  It is exactly the image of the
source \(p\)-de Rham complex.
This proves the finite-level quasi-isomorphisms.
Division by the indicated units preserves restricted
convergence, so the same contraction works on the
completed rings.

For the second assertion, in degree \(q\) the
chain-map identity is
\((p\dd_\nabla)p^q=p^{q+1}\dd_\nabla\).
The reverse identity is
\(\dd_\nabla p^{d-q}=p^{d-q-1}(p\dd_\nabla)\).
The composites are \(p^d\) degreewise.
This is the bounded-degree isogeny mechanism also
used in \cite[Example~1.2.2,
pp.~15--16]{TomeACh03Ogus2026}.
\end{proof}

\section{A mixed-uniformizer evaluation obstruction}
\label{sec:ch03-mixed-uniformizer}

\begin{example}[Two lifts and restricted convergence]
\label{ex:ch03-two-frobenius-lifts}
Let \(B'=\ZZ_2\langle t'\rangle\), \(B=\ZZ_2\langle t\rangle\),
and give \(B'e'\) the \(2\)-connection
\(\nabla'=2\dd+2\dd t'\).
The lifts
\[
 F_0(t')=t^2,\qquad F_1(t')=t^2+2t
\]
give the two ordinary connections
\[
 \nabla_0=\dd+2t\,\dd t,
 \qquad \nabla_1=\dd+(2t+2)\,\dd t
\]
on the fixed base \(B\).
There is no nonzero \(B\)-linear horizontal map in either
direction, although the coordinate operator of \(\nabla'\)
has iterates tending to zero uniformly on \(B'\).
Here that last assertion means the explicit estimate below;
we do not identify it with a stronger quasi-nilpotence convention.
\end{example}

\begin{proof}
Differentiation preserves the restricted series ring and each
ideal \(2^aB'\). Thus
\[
 T=2(\partial_{t'}+1),\qquad T^n(B')\subseteq2^nB'.
\]
Both substitutions extend continuously from polynomials to
restricted series, and reduce modulo \(2\) to the same
Frobenius. The divided differentials are
\[
 \zeta_0(\dd t')=t\,\dd t,
 \qquad \zeta_1(\dd t')=(t+1)\,\dd t.
\]
Applying them to the form \(2\dd t'\) gives the displayed
transformed connections. They are integrable since the
relative differential module has rank one.

A horizontal map from \(\nabla_0\) to \(\nabla_1\) is
multiplication by \(h\in B\) satisfying \(h'+2h=0\);
the reverse direction gives \(h'-2h=0\).
If \(h=\sum_{n\geq0}a_nt^n\), either equation forces
\[
 a_n=a_0\frac{(\pm2)^n}{n!}.
\]
For \(n=2^r\), counting multiples of successive powers of
\(2\) in \(n!\) gives
\[
 v_2((2^r)!)=2^r-1,
 \qquad v_2(a_{2^r})=v_2(a_0)+1
 \quad\text{if }a_0\ne0.
\]
These coefficients do not tend to zero, contrary to
\(h\in\ZZ_2\langle t\rangle\).
If \(a_0=0\), the recurrence
\((n+1)a_{n+1}=\pm2a_n\) and torsion-freeness force every
coefficient to vanish. Both horizontal Hom groups are zero.

The completion is decisive. Counting factors also gives
\(v_2(2^n/n!)\geq0\) for all \(n\).
Consequently \(\exp(\pm2t)\) is an invertible element of
\(\ZZ_2[[t]]\), although it is not a restricted series.
The iterate estimate supplies no factorial-decay estimate.
This example concerns two different specified lifts and
\(B\)-linear maps; it makes no assertion about transport
that changes the base coordinate.
\end{proof}

\begin{counterexample}[An ordinary evaluation map need not exist]
\label{ex:ch03-mixed-uniformizer}
Let
\[
 \OO_K=\ZZ_2[\pi]/(\pi^4-2),\qquad
 \pi'=\pi+\pi^2.
\]
In a \(\delta\)-ring at \(p=2\), let
\(\phi(u)=u^2,\ \phi(v)=v^2\), and put
\[
 E=u^4-2,\qquad f=v-u-u^2.
\]
Suppose the ring contains \(z\) with \(Ez=f\), as does
the mixed \(\delta\)-envelope obtained by adjoining the
simultaneous evaluation ideal divided by \(E\).
There is no ordinary ring map from this ring to
\(\OO_K\) extending \(u\mapsto\pi,\ v\mapsto\pi'\).
In particular there is no such map from its completed
mixed envelope.
\end{counterexample}

\begin{proof}
The proof uses an identity already inside the source
ring; the putative map need not preserve \(\delta\).
The product identity gives
\[
 \delta(Ez)=\delta(E)z^2+\phi(E)\delta(z)=\delta(f).
\]
Direct computation in the polynomial \(\delta\)-ring
gives
\[
 \delta(E)=2u^4-3,\qquad \phi(E)=u^8-2,\qquad
 \delta(f)=uv+u^2v-u^2-u^3-u^4.
\]
Under the two stipulated evaluations these become
\(1,2,\pi^3\), respectively.
Hence the images \(\bar z,\bar w\) of \(z,\delta(z)\)
would satisfy
\[
 \pi^3=\bar z^{\,2}+2\bar w.
\]
But
\(\OO_K/(2)=\FF_2[\pi]/(\pi^4)\), and a square in this
ring has only a constant term and a \(\pi^2\)-term.
It cannot be \(\pi^3\).

Equivalently, apply \(\phi\) to \(Ez=f\).
The same evaluations give
\(2\overline{\phi(z)}=2\pi^3\).
The target is \(2\)-torsion-free, so
\(\overline{\phi(z)}=\pi^3\).
Reducing \(\phi(z)=z^2+2\delta(z)\) modulo two gives
the same contradiction.
\end{proof}

The ordinary evaluation arrow in
\cite[diagram~(3.9) and Construction~3.18,
p.~18]{TomeACh03AbhinandanYoucis2026}
has precisely this obstruction for the displayed
uniformizers.  It concerns that mixed tensor/evaluation
construction.  It does not refute the intrinsic
comparison in Theorem~3.12 of that source, and no
general prismatic comparison is asserted here.

%% file: chapters/ch03_restricted_sites_topoi.tex
\section{Restricted divided-power sites}
\label{sec:ch03-restricted-pd-tests}

Uniform truncation of divided-power operations gives a category of actual
nilpotent thickenings. Its local retractions provide a cover of the final
sheaf, even though the category of tests need not have a final object.
The associated diagonal presentation then computes structural cohomology.
The distinction between the category of tests and its topos, and the
distinction between an ordinary inverse limit and a derived inverse
limit, are essential in this construction.
\sourceplace{5}{26--31}

\subsection{Uniform operation bounds and actual limits of tests}

\begin{definition}[Bounded divided-power tests]
\label{def:ch03-dr-tests}
Let $X\to S$ be a morphism of schemes. A \emph{bounded divided-power test}
is a closed immersion $i:U\hookrightarrow T$ of $S$-schemes, where $U$ is
an open subscheme of $X$, together with divided powers $\gamma$ on its
ideal $J$. We require $i$ to be an ordinary nilpotent immersion and
require a uniform integer $N\geq0$ such that
\begin{equation}
 \gamma_m(z)=0\qquad
 \text{for every local section }z\in J\text{ and every }m>N.
 \label{eq:ch03-uniform-operation-bound}
\end{equation}
A morphism $(U,T,\gamma)\to(V,T',\gamma')$ consists of the inclusion
$U\subset V$ and an $S$-morphism $T\to T'$ commuting with the closed
immersions and respecting divided powers. Write $\mathrm{DR}(X/S)$ for
this category. Its full subcategory $\mathrm{DR}^{\mathrm{st}}(X/S)$
consists of tests which admit an $S$-retraction $T\to U$ locally on $T$;
a retraction is not part of the chosen data. Coverings are Zariski open
coverings of $T$, with the induced tests.
\end{definition}

The subscheme $U$ in this definition retains its full structure sheaf
and may be nonreduced. No divided-power ideal on $S$ is specified.
Compatibility with a chosen base divided-power structure would define
an additional variant. We choose universes so that the test categories
are sites and take sheaves in the corresponding larger universe.
We use $h_T$ for the representable sheaf of a test, and write
$\mathcal T_{\mathrm{st}}$ for the topos of the restricted site.
Representables are sheaves: scheme morphisms glue on Zariski covers,
and the conditions on the closed subscheme and divided powers are
local conditions. The structural sheaf has value
$\mathcal O(U,T)=\Gamma(T,\mathcal O_T)$.

\begin{lemma}[Bounds under polarization and scalar extension]
\label{lem:ch03-pd-operation-bound}
Let $(A,I,\gamma)$ be a divided-power ring satisfying
\eqref{eq:ch03-uniform-operation-bound} with bound $N$.
Then $I^{N+1}=0$. More generally, suppose $I^r=0$, and let $A\to B$
be a ring map into a divided-power ring whose divided powers agree
with $\gamma$ on the image of $I$. If $IB$ lies in its divided-power
ideal, then the divided powers on $IB$ vanish in degrees greater than
$(r-1)N$.
\end{lemma}

\begin{proof}
For $z_1,\ldots,z_q\in I$, repeated use of the divided-power addition
formula gives the integral polarization identity
\begin{equation}
 z_1\cdots z_q
 =\sum_{A\subset\{1,\ldots,q\}}
       (-1)^{q-|A|}\gamma_q\!\left(\sum_{a\in A}z_a\right).
 \label{eq:ch03-pd-polarization}
\end{equation}
Indeed, expand each summand by the multinomial addition formula.
Inclusion--exclusion cancels a monomial unless every $z_i$ occurs with
positive divided-power degree. The total degree is $q$, so the only
surviving monomial is $\gamma_1(z_1)\cdots\gamma_1(z_q)$. Taking
$q=N+1$ proves the first assertion without division by a factorial.

A local element of $IB$ has the form $z=\sum_{a=1}^t b_a x_a$, with
$x_a\in I$. In the expansion
\[
 \gamma_m(z)=\sum_{m_1+\cdots+m_t=m}
          \prod_{a=1}^t b_a^{m_a}\gamma_{m_a}(x_a),
\]
a nonzero term has $m_a\leq N$ for every $a$. It also has fewer than
$r$ positive $m_a$: every positive-degree factor belongs to $IB$, and
$(IB)^r=0$. Thus its degree is at most $(r-1)N$. The bound is independent
of the expression for $z$ and of the number of its summands.
\end{proof}

The lemma explains why the ordinary nilpotence condition in the
historical definition follows from its uniform operation bound. It
does not identify that bound with a divided-power filtration cutoff.
In particular, the universal quotient killing all operations
$\gamma_m(z)$ for $m>N$ must be formed as a divided-power quotient.

\begin{proposition}[Fiber products of tests]
\label{prop:ch03-dr-fibre-products}
The categories $\mathrm{DR}(X/S)$ and
$\mathrm{DR}^{\mathrm{st}}(X/S)$ have fiber products of two objects
over a third. The operation bound of a fiber product may be larger
than the bounds of its factors.
\end{proposition}

\begin{proof}
Consider tests $T_1\to T_0\leftarrow T_2$, with prescribed opens
$U_1,U_0,U_2$. Their common closed open is
$U=U_1\times_{U_0}U_2=U_1\cap U_2$. Begin with the ordinary scheme
fiber product $P=T_1\times_{T_0}T_2$. On affine charts its ring is
$R=B_1\otimes_{B_0}B_2$, and the ideal of $U$ is generated by the
images of the ideals $I_1,I_2$ of the two tests. This ideal is nilpotent:
if $I_i^{r_i}=0$, its $(r_1+r_2-1)$-st power is zero.

Take the divided-power envelope of this ideal. Impose the
divided-power-stable relations which identify the operations on each
image of $I_i$ with its prescribed operations. The universal
divided-power quotient construction of
Proposition~\ref{prop:pd-quotients} produces a ring $B$ with a
divided-power ideal $J$ and an augmentation $B\to\mathcal O_U$.
This augmentation survives all the relations because the trivial
divided powers on the zero ideal of $\mathcal O_U$ satisfy them.

The ring map $R\to B$ is surjective. To see this, the ideal of the
envelope is generated as a divided-power ideal by the two image
ideals. The divided powers of a finite sum of scalar multiples of
their sections expand into products of the prescribed operations.
After imposing the relations, every such operation therefore belongs
to the image of $R$. That image, together with the sum of the two image
ideals, is already closed under all the divided-power operations that
generate the envelope. No additional ring generators remain.
Consequently $J=I_1B+I_2B$, and
$B/J=\mathcal O_U$.

Let $N_i$ be operation bounds for the inputs. By
Lemma~\ref{lem:ch03-pd-operation-bound}, the operations on $I_iB$
vanish above $(r_i-1)N_i$. The addition formula then makes the
operations on their sum vanish above
\[
 (r_1-1)N_1+(r_2-1)N_2.
\]
One may take $r_i=N_i+1$, giving the explicit bound $N_1^2+N_2^2$.
Thus $\Spec B$ is an actual bounded test, with ordinary nilpotent
closed subscheme $U$.

These constructions commute with localization: their defining
envelope and quotient universal properties commute with restricting
to open subsets. They therefore glue over $P$. A map from a test to
$T_1$ and $T_2$ agreeing over $T_0$ first gives the ordinary map to
$P$. Its divided powers extend that map through the envelope, and
compatibility with the two original divided-power structures kills
the imposed relations. The factorization is unique. This proves the
fiber-product universal property in $\mathrm{DR}(X/S)$.

If the inputs admit local retractions, restrict to a neighborhood
where $T_1\to U_1$ is a retraction and compose it with the projection
from the constructed test. Its underlying topological image is in
$U\subset U_1$, so it factors through that open subscheme and is a
retraction onto $U$. Such neighborhoods cover the fiber product.
Hence it belongs to $\mathrm{DR}^{\mathrm{st}}(X/S)$ as well.
\end{proof}

\begin{proposition}[Equalizers of tests]
\label{prop:ch03-dr-equalizers}
Both test categories have equalizers. If $f,g:T\rightrightarrows T'$
are parallel arrows and $N$ is their ordinary difference ideal on $T$,
their equalizer is the quotient by the smallest divided-power-stable
ideal containing $N$.
\end{proposition}

\begin{proof}
The two maps agree on the prescribed open $U$ of the source. Since
$U\hookrightarrow T$ and the corresponding immersion in $T'$ are
homeomorphisms on their underlying spaces, $f$ and $g$ have the same
underlying topological map. This also constructs their ordinary
equalizer when $T'$ is not separated. Cover $T'$ by affine opens.
The inverse images under $f$ and $g$ are the same opens of $T$; on each
of them the differences of pullbacks of functions generate an ideal.
These ideals agree on overlaps by the equalizer universal property
and glue to $N$. They lie in the nilpotent ideal $J$ of $U$.

Let $\overline N$ be the divided-power-stable closure of $N$.
It remains contained in $J$, because $J$ itself is stable and contains
$N$. The quotient has closed subscheme $U$, inherits the original
operation bound, and is an ordinary nilpotent thickening. A
divided-power map equalizing $f$ and $g$ annihilates $N$, hence all its
divided-power closure, and therefore factors uniquely through this
quotient. This proves the universal property. Local retractions of
$T$ restrict to its quotient, proving the assertion for the restricted
subcategory.
\end{proof}

\begin{example}[Why the divided-power closure and larger bounds matter]
\label{ex:ch03-dr-equalizer-control}
Over $R=\mathbb F_2[x]$ put
$A=R\oplus Re_1\oplus Re_2$, with square-zero ideal
$J=Re_1\oplus Re_2$, and define
\[
 \gamma_2(ae_1+be_2)=a^2e_2,
 \qquad \gamma_m=0\quad(m>2).
\]
These operations satisfy the divided-power identities: addition and
scalar multiplication follow from Frobenius in characteristic two;
products of two positive-degree values vanish; and the only
potentially nonzero iteration $\gamma_2\gamma_2$ is zero because
$\gamma_2(e_2)=0$. The two retractions $\Spec A\to\Spec R$ defined by
$x\mapsto x$ and $x\mapsto x+e_1$ have ordinary equalizer $A/(e_1)$.
That quotient cannot inherit these divided powers, since it kills
$e_1$ and retains $\gamma_2(e_1)=e_2$. Its divided-power equalizer
kills both $e_1$ and $e_2$.

For enlargement of bounds, take the two square-zero thickenings
$\mathbb Q[\epsilon]/\epsilon^2$ and
$\mathbb Q[\eta]/\eta^2$. Both have operation bound one. Their product
over $\mathbb Q$ has its canonical divided powers and
\[
 \gamma_2(\epsilon+\eta)=\epsilon\eta\ne0.
\]
Thus a fiber product need not retain the common input bound.
\end{example}

\begin{example}[There need not be a terminal test]
\label{ex:ch03-dr-no-terminal}
Take $X=\mathbb A^1_{\mathbb Q}$ and its square-zero thickening
$T=\Spec\mathbb Q[x,\epsilon]/\epsilon^2$. The maps
$x\mapsto x$ and $x\mapsto x+\epsilon$ give two distinct morphisms
$T\rightrightarrows X$ in either test category. If a terminal test
$T_*$ existed, its prescribed open would have to contain all of $X$,
because there is a map $X\to T_*$. This map is its closed immersion
of $X$, hence is a monomorphism. The two composites $T\rightrightarrows
X\to T_*$ would remain distinct, contradicting terminality.
The preceding propositions assert fiber products over a third test
and equalizers; they do not supply a terminal test.
\end{example}

\subsection{A terminal cover and its diagonal presentation}

\begin{proposition}[The local-retraction cover]
\label{prop:ch03-drst-cover}
On $\mathcal T_{\mathrm{st}}$, the representable sheaf of the trivial
test $X\hookrightarrow X$ is an epimorphism $h_X\to1$.
\end{proposition}

\begin{proof}
A section of $h_X$ over $(U,T)$ is precisely an $S$-retraction
$T\to U$, followed by $U\hookrightarrow X$. Such retractions exist
on a Zariski covering by the definition of the restricted site.
Thus every test is covered by tests admitting a section of $h_X$,
which is exactly the epimorphism assertion.
\end{proof}

Assume now that $X/S$ is separated. For $\nu,i\geq0$ let
\[
 P_i^\nu=V(I_\Delta^{\,i+1})\subset X^{\nu+1}_S
\]
be the ordinary $i$-th neighborhood of the diagonal. Let
$D_i^\nu\to\mathcal O_X$ be its augmented divided-power envelope,
with augmentation ideal $J_i^\nu$. Define $K_{i,j}^\nu$ to be the
smallest divided-power-stable ideal containing all local sections
\[
 \gamma_m(z),\qquad z\in J_i^\nu,\quad m>j,
\]
and write $T_{i,j}^\nu$ for the scheme with ring sheaf
$D_i^\nu/K_{i,j}^\nu$. This is the universal operation truncation;
it is specified by its quotient property, without replacing
$K_{i,j}^\nu$ by a different filtration ideal. Its augmentation ideal
has $(j+1)$-st power zero by
Lemma~\ref{lem:ch03-pd-operation-bound}. Its maps to the $\nu+1$
vertices of the product are retractions onto $X$, so it is a test of
the restricted site. The envelope construction glues because its
universal property commutes with localization.

\begin{proposition}[The diagonal ind-presentation]
\label{prop:ch03-drst-diagonal}
For separated $X/S$ and $\nu\geq0$ there is a canonical isomorphism
of sheaves
\begin{equation}
 h_X^{\nu+1}\simeq
       \varinjlim_{i,j\geq0}h_{T_{i,j}^\nu}.
 \label{eq:ch03-drst-diagonal-presentation}
\end{equation}
The transition maps of tests are closed immersions. The sequence
$(i,j)=(n,n)$ is cofinal. These presentations respect the faces and
degeneracies of the Čech nerve of $h_X\to1$.
\end{proposition}

\begin{proof}
A section of the left side over $(U,T)$ is a tuple of retractions
$r_0,\ldots,r_\nu:T\to X$ agreeing with $U\hookrightarrow X$.
The resulting map $r:T\to X^{\nu+1}_S$ sends the diagonal ideal into
the nilpotent ideal $J_T$. If $J_T^{i+1}=0$, it factors through
$P_i^\nu$. The divided powers on $J_T$ then give a unique factorization
through the divided-power envelope. An operation bound $j$ on $T$
kills every generator of $K_{i,j}^\nu$, and hence its stable closure.
The map therefore factors through $T_{i,j}^\nu$.

Conversely, a morphism to $T_{i,j}^\nu$ gives its tuple of vertex
retractions. If two such factorizations give the same tuple, pass to
an index greater than both of their indices. The universal property
of the envelope and of its quotient makes the two factorizations
equal there. This proves both surjectivity and injectivity in
\eqref{eq:ch03-drst-diagonal-presentation}. The argument also works
after restriction to every open test, so it is an assertion about
the actual representable sheaves.

Increasing either bound removes relations. The reverse ring maps
are surjective, by the envelope quotient property, so the maps of
tests are closed immersions. Any pair $(i,j)$ is dominated by
$(n,n)$ for $n\geq\max(i,j)$. Finally, deleting or repeating a vertex
preserves the diagonal ideals, their ordinary powers and the imposed
divided-power relations. The resulting maps satisfy the simplicial
identities by uniqueness, proving compatibility with the Čech nerve.
\end{proof}

In the diagonal construction on scan~30, we use $\nu+1$ factors
for the $\nu$-th Čech power, as required by the definition of the
nerve. Separatedness is used to form the displayed global ordinary
diagonal neighborhoods; the terminal cover itself required no such
hypothesis.

\begin{proposition}[Čech-to-cohomology spectral sequence]
\label{prop:ch03-drst-cech}
For every abelian sheaf $F$ on the restricted topos there is a
first-quadrant spectral sequence
\begin{equation}
 E_1^{a,b}=H^b(\mathcal T_{\mathrm{st}}/h_X^{a+1},F)
 \quad\Longrightarrow\quad H^{a+b}(\mathcal T_{\mathrm{st}},F),
 \label{eq:ch03-drst-cech-ss}
\end{equation}
whose first differential is the alternating sum of the Čech faces.
Equivalently, its $E_2$ term is the cohomology of this cosimplicial
family of slice cohomology groups.
\end{proposition}

\begin{proof}
For any epimorphism $V\to1$ of a topos, the augmented chain complex
\[
 \cdots\longrightarrow\mathbb Z[V^3]
 \longrightarrow\mathbb Z[V^2]
 \longrightarrow\mathbb Z[V]
 \longrightarrow\mathbb Z\longrightarrow0
\]
is exact. Exactness may be checked after the epimorphic base change
to $V$. There the cover has a section, and inserting that section
gives a contracting homotopy for the augmented Čech complex. Take an
injective resolution $F\to I^\bullet$ and apply Hom to this complex.
For each fixed injective $I^b$, the augmented row is exact. The total
double complex therefore computes $R\Gamma(F)$. Its vertical
cohomology is $H^b(V^{a+1},F)$. Indeed, for the projection from the
topos localized at an object $W$, restriction has an exact left
adjoint on abelian sheaves, formed by extension by direct sums over
the sections of $W$. Exactness follows locally from finite support
in a direct sum: finitely many local lifts admit a common covering.
Restriction therefore preserves injectives. Since sections of the
restriction are $\Hom(\mathbb Z[W],F)$, their derived functors are
exactly the cohomology of the localized topos. The first-quadrant
filtration yields the spectral sequence. Apply this to $V=h_X$ using
Proposition~\ref{prop:ch03-drst-cover}. This is the general Čech
construction also used in \cite[Remark~2.5]{TomeACh03BhattDeJong2011}.
\end{proof}

\input{his/restricted-pd-cohomology.tex}

\subsection{One-test cohomology and the countable limit}

\begin{proposition}[Restriction to the open subtests]
\label{prop:ch03-drst-one-test}
Let $T=(U,T)$ be a restricted test and let $F$ be any abelian sheaf
on its localized site. Denote by $F_T$ the sheaf on $T_{\mathrm{Zar}}$
obtained by restriction to open subtests. Then, naturally in $F$,
\begin{equation}
 H^q(\mathcal T_{\mathrm{st}}/h_T,F)
       \simeq H^q(T_{\mathrm{Zar}},F_T)\qquad(q\geq0).
 \label{eq:ch03-one-test-cohomology}
\end{equation}
For the structural sheaf, $F_T=\mathcal O_T$.
\end{proposition}

\begin{proof}
Restriction is left exact because limits of sheaves are computed on
sections. It also preserves epimorphisms. Indeed, a section of the
target over an open subtest lifts locally for the topology of the
localized site; a covering of that subtest is exactly a Zariski open
cover of its ambient scheme. The local lifts are therefore the local
lifts required for an epimorphism of Zariski sheaves. Restriction is
thus exact.

If $I$ is injective on the localized site, its restriction is flabby.
For open subtests $V\subset W\subset T$, the open immersion induces
a monomorphism $h_V\hookrightarrow h_W$. The free abelian sheaf
functor preserves this monomorphism: on presheaves free abelian groups
preserve injections, and abelian sheafification is exact. Hence
$\mathbb Z[h_V]\hookrightarrow\mathbb Z[h_W]$ is a monomorphism.
Injectivity gives a surjection
\[
 I(W)=\Hom(\mathbb Z[h_W],I)
       \longrightarrow\Hom(\mathbb Z[h_V],I)=I(V).
\]
An injective resolution therefore restricts to a flabby resolution
of $F_T$. The complexes of sections over the final test $T$ coincide.
Since flabby Zariski sheaves are acyclic for global sections, their
cohomology gives \eqref{eq:ch03-one-test-cohomology}.
\end{proof}

\begin{lemma}[The countable telescope]
\label{lem:ch03-drst-telescope}
Let $V_0\hookrightarrow V_1\hookrightarrow\cdots$ be an increasing
sequence of objects of a Grothendieck topos, and put
$V=\varinjlim_nV_n$. For any abelian sheaf $F$, there are natural
short exact sequences
\begin{equation}
 0\longrightarrow\varprojlim{}^1_n H^{q-1}(V_n,F)
 \longrightarrow H^q(V,F)
 \longrightarrow\varprojlim_n H^q(V_n,F)\longrightarrow0.
 \label{eq:ch03-milnor}
\end{equation}
Here negative cohomology is zero. For a countable inverse system of
groups $A_n$ with maps $r_n:A_{n+1}\to A_n$, the two limit groups are
the kernel and cokernel of
\[
 1-\mathrm{shift}:\prod_nA_n\longrightarrow\prod_nA_n,
 \qquad (a_n)\longmapsto(a_n-r_n(a_{n+1})).
\]
In particular $\varprojlim{}^1 A_n=0$ if every $r_n$ is surjective.
\end{lemma}

\begin{proof}
There is an exact telescope sequence of abelian sheaves
\[
 0\longrightarrow\bigoplus_n\mathbb Z[V_n]
 \xrightarrow{\,1-\mathrm{shift}\,}
 \bigoplus_n\mathbb Z[V_n]
 \longrightarrow\mathbb Z[V]\longrightarrow0.
\]
Its last cokernel is the filtered colimit, because the free abelian
sheaf functor preserves colimits. Injectivity of the first map follows
locally by starting with the smallest index in a finite sum. Apply
Hom into an injective resolution of $F$. This expresses the complex
computing $H^*(V,F)$ as the homotopy kernel of $1-\mathrm{shift}$ on
the product of the complexes computing $H^*(V_n,F)$. Products of
abelian groups are exact. Consequently cohomology of that product
is the product of the cohomology groups, and the long exact sequence
of a homotopy kernel gives \eqref{eq:ch03-milnor}. This is a calculation
with products of groups, without an assertion of exactness for
products of sheaves; compare
\cite[Construction~2.3 and Lemma~2.4]{TomeACh03BhattDeJong2011}.

If $r_n$ is surjective, solve $a_n-r_n(a_{n+1})=b_n$ recursively:
choose $a_0$, and, after choosing $a_n$, lift $a_n-b_n$ to $a_{n+1}$.
Thus $1-\mathrm{shift}$ is surjective and its cokernel is zero.
\end{proof}

\begin{theorem}[Affine structural cohomology over an arbitrary base]
\label{thm:ch03-drst-affine}
Suppose $X$ is affine; no affineness assumption on $S$ is needed.
For every $\nu\geq0$,
\begin{align}
 H^q(h_X^{\nu+1},\mathcal O)&=0 &&(q>0),\\
 H^0(h_X^{\nu+1},\mathcal O)
     &=\varprojlim_{i,j}\Gamma(T_{i,j}^\nu,\mathcal O).
 \label{eq:ch03-affine-pd-limit}
\end{align}
If $A^\nu$ denotes this inverse limit, then
\begin{equation}
 H^*(\mathcal T_{\mathrm{st}},\mathcal O)
       \simeq H^*(A^\bullet),
 \label{eq:ch03-affine-cosimplicial}
\end{equation}
where the differential of $A^\bullet$ is the alternating sum of its
cosimplicial cofaces.
\end{theorem}

\begin{proof}
An affine scheme is separated over any scheme to which it maps:
its relative diagonal is a base change of its absolute diagonal.
Thus the global construction above applies. Every
$T_n=T_{n,n}^\nu$ is a nilpotent thickening of $X$ and has a vertex
retraction $\pi_0:T_n\to X$. Its underlying map is a homeomorphism.
A morphism which is a homeomorphism onto a closed subset is affine
\cite[Lemma~29.46.4, tag~04DE]{TomeACh03Stacks04DE}; hence $T_n$ is
affine. The mechanism is that the homeomorphism lets one shrink
affine target neighborhoods until their inverse images are principal
opens in affine source neighborhoods; it does not require reducing
$X$.

Proposition~\ref{prop:ch03-drst-one-test} and affine
quasi-coherent acyclicity give $H^{q>0}(h_{T_n},\mathcal O)=0$.
The maps $T_n\hookrightarrow T_{n+1}$ are closed immersions of
affine schemes, so
\[
 \Gamma(T_{n+1},\mathcal O)\longrightarrow
 \Gamma(T_n,\mathcal O)
\]
is surjective. Apply Lemma~\ref{lem:ch03-drst-telescope} to the
cofinal presentation of $h_X^{\nu+1}$. In degree one the possible
$\varprojlim^1$ vanishes by this surjectivity; in higher degrees both
neighboring terms vanish. Degree zero is the ordinary inverse limit.
This proves \eqref{eq:ch03-affine-pd-limit}. The spectral sequence
\eqref{eq:ch03-drst-cech-ss} now has only its bottom row, giving
\eqref{eq:ch03-affine-cosimplicial}.
\end{proof}

\subsection{The actual inverse-limit sheaves and the global formula}

For separated $X/S$, use a vertex retraction
$\pi_0:T_{n,n}^\nu\to X$ and form the actual inverse limit in sheaves
of abelian groups on $X_{\mathrm{Zar}}$,
\begin{equation}
 E^\nu=\varprojlim_n(\pi_0)_*\mathcal O_{T_{n,n}^\nu}.
 \label{eq:ch03-actual-pd-limit-sheaf}
\end{equation}
Its value on an open $V\subset X$ is the inverse limit of the sections
on the restricted tests. The simplicial maps give a cosimplicial
abelian sheaf $E^\bullet$, with $E^0=\mathcal O_X$. The first-vertex
module structures need not make all cofaces $\mathcal O_X$-linear;
we take the resulting complex in abelian sheaves. No assertion that
the sheaves $E^\nu$ are quasi-coherent is part of their definition.

\begin{theorem}[Global Zariski hypercohomology]
\label{thm:ch03-drst-global}
Let $X/S$ be separated. Let
$u:\mathcal T_{\mathrm{st}}\to X_{\mathrm{Zar}}$ be the morphism
which records the prescribed open of a test. Then
\begin{equation}
 Ru_*\mathcal O\simeq\operatorname{Tot}(E^\bullet),
 \qquad
 R\Gamma(\mathcal T_{\mathrm{st}},\mathcal O)
 \simeq R\Gamma(X_{\mathrm{Zar}},\operatorname{Tot}(E^\bullet)).
 \label{eq:ch03-global-pd-hypercohomology}
\end{equation}
In particular, site cohomology is the Zariski hypercohomology of this
actual inverse-limit cosimplicial sheaf.
\end{theorem}

\begin{proof}
For an open $V\subset X$, the tests with prescribed open contained in
$V$ form the open localization of the site. These localizations give
$u$; equivalently, inverse image sends a Zariski sheaf to the sheaf
associated with its values on the prescribed opens. This functor
preserves finite limits and colimits and has the usual section right
adjoint. Its direct image satisfies
\[
 (u_*F)(V)=\Gamma(\mathrm{DR}^{\mathrm{st}}(V/S),F).
\]
The same construction from the slice over $h_X^{\nu+1}$ gives
$g_\nu:\mathcal T_{\mathrm{st}}/h_X^{\nu+1}\to X_{\mathrm{Zar}}$.

On every affine open $V\subset X$, the restricted diagonal tests
are exactly those obtained by applying the construction to $V/S$:
localizing the diagonal along its closed copy of $V$ commutes with
the envelope and quotient properties. Theorem~\ref{thm:ch03-drst-affine}
therefore gives
\[
 (g_\nu)_*\mathcal O=E^\nu,
 \qquad R^q(g_\nu)_*\mathcal O=0\quad(q>0).
\]
The second assertion is a statement about sheaves: the presheaves of
slice cohomology vanish on an affine basis, so their associated
higher-direct-image sheaves vanish. It does not assert surjectivity
of global transition maps on a nonaffine $X$.

To see explicitly how these calculations assemble, take an injective
resolution $\mathcal O\to I^\bullet$ on the restricted topos. Apply
the Čech construction of Proposition~\ref{prop:ch03-drst-cech} over
each open localization $V$. The resulting double complex of
Zariski sheaves has terms
\[
 V\longmapsto
 \Hom\bigl(\mathbb Z[h_X^{a+1}\times u^*V],I^b\bigr).
\]
For fixed $b$, its augmented row is exact: the epimorphic Čech
resolution of $\mathbb Z[u^*V]$ is exact, and $I^b$ is injective.
Its total complex consequently represents $Ru_*\mathcal O$.
For fixed $a$, its cohomology sheaves are those of
$R(g_a)_*(\mathcal O)$, just computed. They are $E^a$ in degree zero
and zero otherwise. The other first-quadrant filtration therefore
identifies that total complex with $\operatorname{Tot}(E^\bullet)$.

Finally $u_*$ preserves injectives because its left adjoint $u^*$ is
exact. Applying derived global sections to the first isomorphism
thus gives the second one. All inverse limits in this argument were
formed as sheaf limits in \eqref{eq:ch03-actual-pd-limit-sheaf}; their
cohomological use was justified on affine opens by the telescope.
\end{proof}

\begin{remark}[The coefficient boundary]
\label{rem:ch03-drst-noncrystal-boundary}
The one-test comparison holds for every abelian sheaf. The structural
inverse-limit calculation additionally uses surjective coordinate
maps of affine closed immersions. An arbitrary coefficient sheaf
which is quasi-coherent on each test need not have surjective
transition maps, and its $\varprojlim^1$ term need not vanish. Thus
the theorem does not replace a derived inverse limit by an ordinary
one for every objectwise quasi-coherent noncrystal.
\end{remark}

\section[Parallel-arrow topoi]{Parallel-arrow topoi and single operators}
\label{sec:ch03-frobenius-topoi}

A sheaf equipped with a map between two inverse images is an object
of a new topos. For one endomorphism, its direct image and derived
direct image can be read on the underlying sheaf. For two unrelated
arrows that conclusion can fail already in degree zero. We establish
the existence and universal property of these topoi before examining
that difference.
\sourceplace{5}{15--20}

\subsection{Existence, including a small generating family}

Work in a fixed universe of Grothendieck topoi. Let
$\alpha,\beta:\mathcal X'\to\mathcal X$ be geometric morphisms.
Define $L(\alpha,\beta)$ to have objects
\[
 (E,\theta),\qquad E\in\mathcal X,\quad
 \theta:\alpha^*E\longrightarrow\beta^*E,
\]
and morphisms $h:(E,\theta)\to(E',\theta')$ satisfying
$\beta^*h\circ\theta=\theta'\circ\alpha^*h$.
Let $L^\times(\alpha,\beta)$ be its full subcategory where $\theta$
is invertible. Write $U$ for either forgetful functor to $\mathcal X$.

\begin{theorem}[The parallel-arrow topoi]
\label{thm:ch03-ft-existence}
Both $L(\alpha,\beta)$ and $L^\times(\alpha,\beta)$ are Grothendieck
topoi. Their forgetful functors create all small colimits and finite
limits. Each is the inverse-image functor of a geometric morphism
\[
 \omega:\mathcal X\longrightarrow L,
 \qquad \omega^*=U.
\]
\end{theorem}

\begin{proof}
For a diagram $(E_i,\theta_i)$, form its colimit $E$ in $\mathcal X$.
Both inverse-image functors preserve colimits, so its structure is
the induced map
\[
 \alpha^*E\simeq\varinjlim_i\alpha^*E_i
 \longrightarrow\varinjlim_i\beta^*E_i\simeq\beta^*E.
\]
The universal property in $\mathcal X$ is precisely the required
structured universal property. Finite limits are obtained in the same
way, using finite left exactness. Limits and colimits of the diagram
of isomorphisms are isomorphisms, so these assertions also hold in
$L^\times$. The functor $U$ is faithful and conservative: the inverse
of an underlying isomorphism satisfies the structural equation after
multiplying that equation by its inverses.

We supply a small generating family rather than assuming it follows
from these limit and colimit properties. The cardinal-filtration
facts needed below are those of
\cite[Expos\'e~I, 9.11--9.17]{TomeACh03SGA4}. The construction adapts
the bounded-section proof in Expos\'e~I, 9.21.13--9.21.21, keeping
track of exactly which structural arrows are required to be
invertible.

Consider the finite category with objects $0,1$ and two parallel
arrows $a,b:0\to1$. Put the fiber $\mathcal X'$ at $0$ and
$\mathcal X$ at $1$, with transition functors
$T_a=\alpha^*$ and $T_b=\beta^*$. A section is
\[
 (M,E,r_a:M\to T_aE,r_b:M\to T_bE).
\]
For a selected subset $\Sigma\subset\{a,b\}$, let
$\mathcal S_\Sigma$ consist of sections with $r_s$ invertible for
$s\in\Sigma$. If $\Sigma=\{a\}$, the functor
\[
 (M,E,r_a,r_b)\longmapsto(E,r_b r_a^{-1})
\]
is an equivalence with $L(\alpha,\beta)$; its inverse sends
$(E,\theta)$ to $(T_aE,E,1,\theta)$. A morphism on $M$ is forced by
its component on $E$ and the $r_a$ isomorphisms. Selecting both arrows
gives $L^\times(\alpha,\beta)$.

Choose small generating families for the two fibers and their
cardinal filtrations. A bounded object in such a filtration is a
quotient of a coproduct of at most the specified number of generators.
The cited results give one sufficiently large infinite cardinal
$c=2^\kappa$ with all the following properties. The bounded full
subcategories $\mathcal C\subset\mathcal X$ and
$\mathcal C'\subset\mathcal X'$ are essentially small. Each bounded
object is $c$-accessible, meaning that Hom from it commutes with
colimits indexed by a poset in which every subset of cardinal at most
$c$ has an upper bound. Each $T_s$ takes $\mathcal C$ into
$\mathcal C'$. Every object of either fiber is a colimit of bounded
objects over a small such poset. Finally, a colimit of a diagram of
at most $c$ bounded objects is bounded.

Here one bound is chosen before the section is chosen. Proposition
I.9.14 bounds both transition functors at all sufficiently large
cardinals $2^\kappa$, and I.9.17 makes the bounded objects accessible
at that bound. There are only two functors and two fibers, so the
thresholds have a common upper bound. The last property also follows
directly from the description by generators: the coproduct of at
most $c$ objects, each a quotient of at most $c$ generators, is a
quotient of at most $c\cdot c=c$ generators, as is its further
quotient to the colimit. No regularity of $c$ is asserted; the
directedness condition is the one usually called $c^+$-directedness.

Fix a section $S\in\mathcal S_\Sigma$. After taking a product of two
indexing posets, write
\[
 E=\varinjlim_{i\in I}E_i,
 \qquad M=\varinjlim_{i\in I}M_i,
 \qquad E_i\in\mathcal C,\quad M_i\in\mathcal C',
\]
with $I$ a small $c^+$-directed poset. The transition functors
preserve these colimits. Accessibility of $M_i$ factors the composite
$M_i\to M\xrightarrow{r_s}T_sE$ through some $T_sE_j$.
For selected $s$, accessibility of $T_sE_i$ similarly factors the
composite $T_sE_i\to T_sE\xrightarrow{r_s^{-1}}M$ through some $M_j$.
Choose a common stage $\phi(i)\geq i$ for these finitely many maps,
giving
\[
 \lambda_i^s:M_i\longrightarrow T_sE_{\phi(i)}
       \quad(s=a,b),
 \qquad
 \mu_i^s:T_sE_i\longrightarrow M_{\phi(i)}
       \quad(s\in\Sigma).
\]
Their maps into the final colimits are the original structures and
the selected inverses. The bound on $T_sE_i$ is used here: preservation
of filtered colimits alone would not have justified the inverse
factorization.

Write $e_{ij}$ and $m_{ij}$ for transition maps. For each comparable
pair $i\leq j$ and each $s$, choose a stage $k$ at which the two
representatives of the same map from $M_i$ agree:
\begin{equation}
 T_s(e_{\phi(i),k})\lambda_i^s
 =T_s(e_{\phi(j),k})\lambda_j^s m_{ij}.
 \label{eq:ch03-ft-lambda-witness}
\end{equation}
For selected $s$, choose a stage at which
\begin{equation}
 m_{\phi(i),k}\mu_i^s
 =m_{\phi(j),k}\mu_j^s T_s(e_{ij}).
 \label{eq:ch03-ft-mu-witness}
\end{equation}
These stages exist because the domains are $c$-accessible and the
maps agree in the final filtered colimit of Hom sets. For each $i$
and selected $s$, choose a stage $k\geq\phi^2(i)$ witnessing the two
inverse identities:
\begin{align}
 m_{\phi^2(i),k}\mu_{\phi(i)}^s\lambda_i^s
       &=m_{i,k},
       \label{eq:ch03-ft-first-inverse-witness}\\
 T_s(e_{\phi^2(i),k})\lambda_{\phi(i)}^s\mu_i^s
       &=T_s(e_{i,k}).
       \label{eq:ch03-ft-second-inverse-witness}
\end{align}
They exist for the same reason, since the maps in the final colimits
are inverse. Fix also a function $h(i,j)\geq i,j$ choosing upper
bounds.

Given a subset of $I$ of cardinal at most $c$, close it under $\phi$,
$h$, all the compatibility witnesses
\eqref{eq:ch03-ft-lambda-witness}--\eqref{eq:ch03-ft-mu-witness},
and the two inverse witnesses. Repeating this finitary closure
countably many times produces a subset $J$ of cardinal at most $c$.
It is filtered because it is closed under $h$, and all the chosen
relations hold at stages in $J$. Form
\[
 E_J=\varinjlim_{i\in J}E_i,
 \qquad M_J=\varinjlim_{i\in J}M_i.
\]
They are bounded. The $\lambda_i^s$ induce maps
$r_{s,J}:M_J\to T_sE_J$: their targets occur in $J$, and the
compatibility witnesses make them maps of colimits. The selected
$\mu_i^s$ induce inverses. The two displayed inverse identities
show that these are two-sided inverses. Thus they define a bounded
section $S_J\in\mathcal S_\Sigma$. No inverse was introduced for
an unselected arrow.

Let $\mathcal K$ be the set of all subsets $J\subset I$ of cardinal
at most $c$ closed under these operations. It is $c^+$-directed:
close the union of at most $c$ of its members. Its union is $I$,
because every singleton belongs to some such closure. All choices of
factorizations and witnesses were fixed in advance, so inclusion
$J\subset J'$ gives a canonical structural map $S_J\to S_{J'}$.
Every index and every original transition occurs in some $J$.
Consequently, in both fibers and on their structural arrows,
\begin{equation}
 S\simeq\varinjlim_{J\in\mathcal K}S_J.
 \label{eq:ch03-ft-bounded-section-colimit}
\end{equation}

Choose small skeletons of $\mathcal C$ and $\mathcal C'$.
For each pair of representatives $(E_0,M_0)$ the possible structural
maps $M_0\to T_aE_0$ and $M_0\to T_bE_0$ form a set. Restricting to
the selected invertibility conditions still gives a set. Thus the
bounded structured objects have a small family of representatives
$\mathcal G_\Sigma$. Equation~\eqref{eq:ch03-ft-bounded-section-colimit}
expresses every section as a colimit of objects isomorphic to its
members. This family generates: two morphisms agreeing after all maps
from its members agree on every colimit cocone and are equal.
This completes the smallness argument for both choices of $\Sigma$.

The remaining Giraud conditions transfer along $U$. Coproducts are
disjoint because coproducts and their intersection pullbacks are
created in $\mathcal X$. Colimits are universal because the
pullback-of-colimit comparison is an isomorphism after $U$, hence
before it by conservativity. An internal equivalence relation is
effective: take its created coequalizer and its created kernel pair;
the comparison with the given relation is an isomorphism in
$\mathcal X$, hence in $L$. The same arguments apply after pullback.
Together with the small generator these are the hypotheses of
Giraud's theorem
\cite[Expos\'e~IV, 1.1.2 and Theorem~1.2]{TomeACh03SGA4}.
Both categories are therefore Grothendieck topoi.

Finally, the colimit-preserving functor $U$ has a right adjoint by
\cite[Expos\'e~IV, Corollary~1.5]{TomeACh03SGA4}. Its finite left
exactness, already proved, makes it an inverse-image functor.
Inverse images reverse the geometric arrow, giving
$\omega:\mathcal X\to L$ as stated.
\end{proof}

For $\mathcal X=\mathcal X'=\mathbf{Set}$ and
$\alpha^*=\beta^*=1$, these are the topoi of sets with an
$\mathbb N$-action and a $\mathbb Z$-action, respectively: iteration
of the structure map supplies the action, and equivariance is exactly
the structural morphism equation.

\subsection{The outgoing universal property and functoriality}

\begin{theorem}[Outgoing morphisms]
\label{thm:ch03-ft-outgoing}
For a Grothendieck topos $\mathcal Y$, giving a geometric morphism
$L(\alpha,\beta)\to\mathcal Y$ is equivalent to giving a geometric
morphism $\varphi:\mathcal X\to\mathcal Y$ and a natural transformation
\begin{equation}
 \tau:\alpha^*\varphi^*\longrightarrow\beta^*\varphi^*.
 \label{eq:ch03-ft-outgoing-transformation}
\end{equation}
The equivalence includes transformations compatible with the indicated
structure maps. For $L^\times$, require $\tau$ to be invertible.
\end{theorem}

\begin{proof}
A geometric morphism $h:L\to\mathcal Y$ gives an inverse image
$h^*:\mathcal Y\to L$. Composing with $U$ gives
$\varphi^*=Uh^*$; the structures of the objects $h^*A$ give the
natural transformation $\tau$. Conversely, the proposed data define
\[
 H:\mathcal Y\longrightarrow L,
 \qquad A\longmapsto(\varphi^*A,\tau_A).
\]
Naturality makes this a functor. The forgetful functor creates finite
limits and colimits, so their comparison morphisms for $H$ have the
underlying isomorphisms supplied by $\varphi^*$. Conservativity of
$U$ makes them isomorphisms. Hence $H$ preserves these constructions,
has a right adjoint by the cited SGA adjoint criterion, and is the
inverse image of a geometric morphism $L\to\mathcal Y$.

The constructions are mutually inverse up to canonical isomorphism.
A morphism between the lifted inverse images is a natural
transformation $\eta:\varphi^*\to\varphi_1^*$ satisfying
\[
 \beta^*(\eta)\circ\tau=\tau_1\circ\alpha^*(\eta).
\]
This proves the assertion on compatible morphisms. Requiring every
$\tau_A$ to be invertible is exactly the condition that $H$ land in
$L^\times$.
\end{proof}

This is an outgoing property because $L\to\mathcal Y$ has inverse
image $\mathcal Y\to L$. The displayed transformation fixes the
variance without a convention for geometric $2$-cells. If those
$2$-cells are defined in the direction opposite to their
inverse-image transformations, it corresponds to
$\varphi\beta\to\varphi\alpha$.

\begin{proposition}[A compatible pair of squares]
\label{prop:ch03-ft-square}
Let $\lambda,\mu:\mathcal Y'\to\mathcal Y$ be another pair and let
$g_0:\mathcal X\to\mathcal Y$, $g_1:\mathcal X'\to\mathcal Y'$
be geometric morphisms with specified coherent isomorphisms
\[
 c_\alpha:\alpha^*g_0^*\simeq g_1^*\lambda^*,
 \qquad
 c_\beta:\beta^*g_0^*\simeq g_1^*\mu^*.
\]
They induce a geometric morphism
\[
 v:L(\alpha,\beta)\longrightarrow L(\lambda,\mu),
 \qquad U_Xv^*\simeq g_0^*U_Y,
\]
and likewise for the invertible-structure categories. Its underlying
direct-image comparison is the natural map
\begin{equation}
 U_Yv_*E\longrightarrow g_{0*}U_XE.
 \label{eq:ch03-ft-general-direct-image-mate}
\end{equation}
\end{proposition}

\begin{proof}
For $(A,\theta:\lambda^*A\to\mu^*A)$, give $g_0^*A$ the map
\[
 \alpha^*g_0^*A\xrightarrow{c_\alpha}g_1^*\lambda^*A
 \xrightarrow{g_1^*\theta}g_1^*\mu^*A
 \xrightarrow{c_\beta^{-1}}\beta^*g_0^*A.
\]
This defines $v^*$ and preserves invertibility. It preserves finite
limits and colimits because these are created by the forgetful
functors and $g_0^*$ preserves them. The adjoint criterion therefore
makes it an inverse-image functor. For $E$ in the source structured
topos, apply $U_X$ to the counit $v^*v_*E\to E$. It becomes
\[
 g_0^*U_Yv_*E\longrightarrow U_XE.
\]
Its adjunct is \eqref{eq:ch03-ft-general-direct-image-mate}.
In particular, the forgetful functor on the left belongs to the
target structured topos. Nothing in this adjunction makes the mate
an isomorphism.
\end{proof}

\subsection{One operator: direct images and their derived functors}

For an endomorphism $f:\mathcal X\to\mathcal X$, put
$L_f=L(f,1)$. Its objects are $(E,\theta:f^*E\to E)$.
Let $f_X,f_Y$ be endomorphisms of $\mathcal X,\mathcal Y$, and let
$g:\mathcal X\to\mathcal Y$ have a specified commuting isomorphism
\[
 c:g^*f_Y^*\xrightarrow{\sim}f_X^*g^*.
\]
It induces $v:L_{f_X}\to L_{f_Y}$ by the preceding proposition.

\begin{theorem}[The single-operator direct image]
\label{thm:ch03-ft-single-direct}
The direct image of $(E,\theta)$ has underlying object $g_*E$ and
structure
\begin{equation}
 f_Y^*g_*E\xrightarrow{m_E}g_*f_X^*E
       \xrightarrow{g_*\theta}g_*E,
 \label{eq:ch03-ft-single-structure}
\end{equation}
where $m_E$ is the adjoint of
\[
 g^*f_Y^*g_*E\xrightarrow{c}f_X^*g^*g_*E
       \xrightarrow{f_X^*\epsilon_E}f_X^*E.
\]
Thus \eqref{eq:ch03-ft-general-direct-image-mate} is an isomorphism
in this single-operator setting.
\end{theorem}

\begin{proof}
For $(A,w:f_Y^*A\to A)$, an underlying map $h:A\to g_*E$
corresponds to $h^\#=\epsilon_E g^*h:g^*A\to E$. The condition that
$h$ respect the proposed structure is
\[
 h w=(g_*\theta)m_E f_Y^*h.
\]
Taking its adjunct and using the definition and naturality of $m$
turns this equality into
\[
 h^\#g^*w=\theta f_X^*h^\# c_A.
\]
After composing with $c_A^{-1}$ this is precisely the structural
equation for $h^\#$ from $v^*(A,w)$ to $(E,\theta)$. The underlying
adjunction therefore restricts to the structured Hom sets, proving
that \eqref{eq:ch03-ft-single-structure} is the right adjoint.
\end{proof}

\begin{proposition}[The exact free operator]
\label{prop:ch03-ft-free-exact}
On abelian sheaves, the forgetful functor
$U:\operatorname{Ab}(L_f)\to\operatorname{Ab}(\mathcal X)$ is exact
and has the exact left adjoint
\begin{equation}
 \mathcal F(A)=\bigoplus_{n\geq0}(f^*)^n A.
 \label{eq:ch03-ft-free-operator}
\end{equation}
Its structure is the inclusion of the positive-index summands in
$f^*\mathcal F(A)\to\mathcal F(A)$. Consequently $U$ preserves
injective objects.
\end{proposition}

\begin{proof}
A structured map $\mathcal F(A)\to(M,\theta)$ is determined by its
degree-zero component $h_0:A\to M$. Its other components are forced
by the recurrence $h_{n+1}=\theta f^*h_n$, and the recurrence always
defines such a map. This proves the adjunction. Each iterate of
$f^*$ is exact on abelian sheaves, and direct sums are exact in their
Grothendieck abelian category. Since kernels and cokernels of
structured maps are created by $U$, both $U$ and $\mathcal F$ are
exact. If $I$ is injective, then
\[
 \Hom_{\mathcal X}(-,UI)
 \simeq\Hom_{L_f}(\mathcal F(-),I)
\]
is exact, proving injectivity of $UI$.
\end{proof}

\begin{theorem}[The derived single-operator comparison]
\label{thm:ch03-ft-single-derived}
For every abelian object $E$ of $L_{f_X}$ and every $q\geq0$,
\begin{equation}
 U_Y R^qv_*E\simeq R^qg_*U_XE.
 \label{eq:ch03-ft-derived-single}
\end{equation}
\end{theorem}

\begin{proof}
Take an injective resolution $E\to I^\bullet$ in the structured
abelian category. By Proposition~\ref{prop:ch03-ft-free-exact},
$U_XI^\bullet$ is an injective resolution of $U_XE$. The underived
formula identifies the complexes
\[
 U_Yv_*I^\bullet\simeq g_*U_XI^\bullet.
\]
Exactness of $U_Y$ lets it commute with cohomology. The two sides
therefore give respectively $U_YR^qv_*E$ and $R^qg_*U_XE$.
\end{proof}

\begin{proposition}[Invertible structures and the mate condition]
\label{prop:ch03-ft-invertible}
If $\theta$ is invertible, the structure
\eqref{eq:ch03-ft-single-structure} is invertible exactly when $m_E$
is invertible. When $f^*$ is an equivalence, the forgetful functor
from $\operatorname{Ab}(L_f^\times)$ has the exact left adjoint
\begin{equation}
 \mathcal F_{\mathbb Z}(A)
       =\bigoplus_{n\in\mathbb Z}(f^*)^n A,
 \label{eq:ch03-ft-free-invertible}
\end{equation}
with structure the index-shift isomorphism. Consequently the derived
comparison holds in the invertible categories whenever the
single-operator direct-image formula lands there and $U_X$ preserves
injectives; the latter condition holds if $f_X^*$ is an equivalence.
More generally it suffices that $U_X$ take injectives to
$g_*$-acyclic objects.
\end{proposition}

\begin{proof}
The map $g_*\theta$ is an isomorphism when $\theta$ is, so its
composite with $m_E$ is invertible exactly when $m_E$ is. If this
condition holds on the invertible objects under consideration, the
Hom-set calculation in Theorem~\ref{thm:ch03-ft-single-direct}
restricts to the invertible categories.

When $f^*$ is an equivalence, choose coherent positive and negative
iterates. Shifting the integer index identifies
$f^*\mathcal F_{\mathbb Z}(A)$ with
$\mathcal F_{\mathbb Z}(A)$. A map out is again determined by its
degree-zero component. The recurrence for positive indices uses
$\theta$, and the recurrence for negative indices uses its inverse.
This proves the adjunction. Every iterate is an exact equivalence,
so the direct sum is exact and the forgetful functor preserves
injectives. The proof of
Theorem~\ref{thm:ch03-ft-single-derived} now applies. The same proof
works with an underlying acyclic resolution in place of an injective
one, giving the last assertion.
\end{proof}

The existence of a left adjoint alone would not prove the derived
assertion. For example, the forgetful functor from
$\mathbb F_p$-vector spaces to abelian groups has left adjoint
$\mathbb F_p\otimes_{\mathbb Z}-$, but that left adjoint is not exact.
The injective $\mathbb F_p$-module $\mathbb F_p$ is not an injective
abelian group: a homomorphism $p\mathbb Z\to\mathbb F_p$ sending
$p$ to $1$ cannot extend to $\mathbb Z$. Exactness in
Proposition~\ref{prop:ch03-ft-free-exact} supplies the needed step.

\subsection{A degree-zero failure for two independent operators}

\begin{counterexample}[The general direct-image comparison]
\label{ex:ch03-ft-coinduction}
The mate \eqref{eq:ch03-ft-general-direct-image-mate} need not be an
isomorphism, even if all the displayed inverse-image functors
preserve arbitrary products and have left adjoints, and both
comparison squares commute strictly. The failure occurs for abelian
objects, and also for invertible structures.
\end{counterexample}

\begin{proof}
Take
\[
 \mathcal X=\mathcal Y=\mathcal X'=\mathbf{Set},
 \qquad \mathcal Y'=\mathbf{Set}^2,
\]
and inverse images
\[
 \alpha^*=\beta^*=1,
 \qquad \lambda^*=\mu^*=\Delta,
 \qquad g_0^*=1,
 \qquad g_1^*=\operatorname{pr}_1.
\]
Identity, the diagonal $\Delta$ and the first projection preserve
arbitrary products. Their left adjoints are, respectively, identity,
coproduct, and $A\mapsto(A,\varnothing)$. They are inverse-image
functors: the right adjoints of $\Delta$ and $\operatorname{pr}_1$
are product and $A\mapsto(A,1)$. Both specified squares are identities.

The source structured category has a single endomorphism $a$ of a
set. The target has two independent endomorphisms $a,b$, since a map
$\Delta E\to\Delta E$ in $\mathbf{Set}^2$ is a pair of maps of $E$.
Let $H=\langle a\rangle$ and $G=\langle a,b\rangle$ be the free
monoids. Thus the source and target categories are $H$-sets and
$G$-sets, with left actions, and $v^*$ is restriction along $H\to G$.

Its right adjoint is coinduction
\[
 v_*E=\Hom_H({}_H G,E),
 \qquad (g\cdot\phi)(x)=\phi(xg).
\]
Right translation of the argument defines a left $G$-action because
$g_1\cdot(g_2\cdot\phi)$ takes $x$ to $\phi(xg_1g_2)$.
For an $H$-equivariant map $f:\operatorname{Res}M\to E$, its adjunct
is
\[
 M\longrightarrow\Hom_H(G,E),
 \qquad m\longmapsto\bigl[g\longmapsto f(gm)\bigr].
\]
Conversely, evaluate a $G$-equivariant map at the identity of $G$.
These formulas are mutually inverse and verify the adjunction
directly. They also work for abelian objects with pointwise group
operations.

Use the abelian object $E=\mathbb F_2$ with trivial $a$-action.
Every word of $G$ is uniquely $a^n w$, where $w$ is empty or begins
with $b$. If $W$ is the set of these $w$, $H$-equivariance is exactly
$\phi(a^n w)=\phi(w)$. Therefore
\[
 U_Yv_*E=\prod_{w\in W}E.
\]
The underlying counit, and hence the mate in the proposition, is
\begin{equation}
 \prod_{w\in W}E\longrightarrow E,
 \qquad(e_w)\longmapsto e_{\varnothing}.
 \label{eq:ch03-ft-evaluation-counterexample}
\end{equation}
Its kernel contains the nonzero element whose $b$-coordinate is $1$
and whose other coordinates are zero. This disproves the claimed
general isomorphism in degree zero, with all the extra conditions
already verified.

For invertible structures use the infinite cyclic group
$H=\langle a\rangle\simeq\mathbb Z$ and the free group
$G=\langle a,b\rangle$. The same adjunction gives, for the trivial
$H$-module $E$,
\[
 U_Yv_*E=\prod_{H\backslash G}E\longrightarrow E
\]
by evaluation at the identity coset. The coset $Hb$ differs from $H$,
so its indicator function is again a nonzero kernel element.
This is an actual group-action calculation and does not rely on
transferring coinduction through group completion.
\end{proof}

\subsection{Cohomology of the operator point}

\begin{proposition}[The fixed-point complex]
\label{prop:ch03-ft-point}
Let $M$ be an abelian group with an endomorphism $F$, regarded as an
abelian sheaf on the one-operator topos over $\mathbf{Set}$. Then
\[
 H^0=\ker(F-1),\qquad
 H^1=\coker(F-1),\qquad
 H^q=0\quad(q>1).
\]
The same formulas hold in the invertible-operator topos when $F$ is
invertible. In particular $M=\mathbb F_2$, $F=1$ has
$H^0=H^1=\mathbb F_2$.
\end{proposition}

\begin{proof}
Abelian objects of the one-operator topos are modules over
$R=\mathbb Z[t]$, with $t$ acting as $F$. Global sections are the
fixed elements, or equivalently
$\Hom_R(\mathbb Z,M)$ for the augmentation $t\mapsto1$.
The augmentation module has the free resolution
\[
 0\longrightarrow R\xrightarrow{\,t-1\,}R
 \xrightarrow{\,t\mapsto1\,}\mathbb Z\longrightarrow0.
\]
Multiplication by $t-1$ is injective by comparison of the highest
nonzero coefficient. A polynomial vanishing at $1$ is divisible by
the monic polynomial $t-1$, proving exactness at the middle term.
Applying $\Hom_R(-,M)$ gives the two-term complex
$M\xrightarrow{F-1}M$ in degrees zero and one. It computes the
derived fixed sections and gives the formulas.

For invertible $F$ use $R=\mathbb Z[t,t^{-1}]$. Multiplying a Laurent
polynomial by a sufficiently large power of $t$ reduces the same
injectivity and divisibility assertions to the polynomial case.
The identical resolution therefore applies. With $F=1$ on
$\mathbb F_2$, the two-term differential is zero, giving the last
assertion.
\end{proof}

%% file: chapters/ch03_stable_torsion_defect.tex
\section{The two stable torsion defects}
\label{subsec:ch03-stable-torsion-defect-correction}

The comparison in cote~4, scan~11 (his p.~10), uses two
different dimension defects. Keeping them separate gives the following
algebraic correction. The proposition proves an implication between the displayed algebraic
data. Realizing those data by the geometric sequence (8.5.1) is a
separate question; scan~6 itself leaves its geometric ingredients
as hypotheses.

\begin{proposition}[Stable torsion and the comparison kernel]
\label{prop:ch03-stable-torsion-defect-correction}
Let \(k\) be a perfect field of characteristic \(p>0\), let
\(W=W(k)\), and let \(M,N\) be finite \(W\)-modules with
compatible Frobenius-semilinear operators. Put
\(T=M_{\rm tor}\) and \(L=M/T\). Suppose there is a
Frobenius-compatible exact sequence of finite-dimensional \(k\)-spaces
\[
 0\longrightarrow M/pM\longrightarrow D
   \longrightarrow N[p]\longrightarrow0,
\]
and a specified identification \(D_{\rm st}\simeq A_{\rm st}\),
where \(A\) is a finite-dimensional Frobenius-semilinear
\(k\)-space.
Here \(V_{\rm st}\) denotes the eventual image of Frobenius on a
finite-dimensional semilinear space \(V\).

Suppose also that finite-dimensional \(k\)-spaces \(E,Q\), a map
\(v\), and a surjection \(\varphi:E\to Q\) fit into an exact
sequence
\[
 0\longrightarrow\ker v\longrightarrow N[p]_{\rm st}
   \longrightarrow E\xrightarrow{\varphi}Q\longrightarrow0.
\]
Define
\[
 b=\dim_k(T/pT)_{\rm st},\qquad
 c=\dim_kN[p]_{\rm st},\qquad
 k_0=\dim_k\ker v.
\]
Then
\begin{align*}
 \dim_k A_{\rm st}-\dim_k(L/pL)_{\rm st}&=b+c,\\
 \dim_k\ker\varphi&=c-k_0.
\end{align*}
Consequently equality in the first dimension comparison is equivalent
to \(b=c=0\), whereas bijectivity of \(\varphi\) is equivalent
to \(c=k_0\). Equality implies bijectivity. The converse follows
under the additional hypotheses \(b=0\) and \(k_0=0\), but is not
an implication of these exact sequences alone.
\end{proposition}

\begin{proof}
For a finite-dimensional semilinear space over a perfect field,
Frobenius has a stable-image summand on which it is bijective and
a complementary nilpotent summand. Stable images form an exact
functor. To check surjectivity explicitly in an exact sequence
\(0\to U\to V\to Z\to0\), choose an exponent at which the
images in \(V\) and \(Z\) have stabilized. A preimage of a suitable
inverse Frobenius iterate of a vector of \(Z_{\rm st}\), followed
by that Frobenius power, is a preimage in \(V_{\rm st}\).
Moreover, \(U\cap V_{\rm st}\) is a finite-dimensional invariant
subspace on which Frobenius is injective, hence bijective by
perfection; thus it equals \(U_{\rm st}\). This proves exactness.

The module \(L\) is finite free over the discrete valuation ring
\(W\), so reducing \(0\to T\to M\to L\to0\) modulo \(p\)
gives an exact sequence
\[
 0\longrightarrow T/pT\longrightarrow M/pM
   \longrightarrow L/pL\longrightarrow0.
\]
Taking stable parts and using the first displayed exact sequence
therefore gives
\[
 \dim_k D_{\rm st}
  =\dim_k(L/pL)_{\rm st}+b+c.
\]
The identification with \(A_{\rm st}\) proves the first formula.
Exactness of the second displayed sequence gives
\(0\to\ker v\to N[p]_{\rm st}\to\ker\varphi\to0\), proving
the second formula and \(0\leq k_0\leq c\).

All three integers are nonnegative. Thus \(b+c=0\) means
\(b=c=0\), which also forces \(k_0=0\). Since \(\varphi\)
is already surjective, it is bijective exactly when \(c-k_0=0\).
The conclusions, including the sufficient hypotheses for the converse,
follow.

For a countermodel to the unrestricted formal implication, take
\(M=W/pW\), \(N=0\), and \(D=A=k\), with the usual bijective
semilinear operator on \(k\). Let \(v:k\to k^2\) be the first
coordinate inclusion; identify its cokernel with \(Q=k\), and take
\(E=k\) and \(\varphi=\operatorname{id}_k\). Both displayed
exact sequences then exist, with \((b,c,k_0)=(1,0,0)\).
The comparison is bijective while the first defect equals one.
This is an example of the algebraic hypotheses of this proposition,
not a claimed realization by a smooth proper variety or a complete
geometric restriction diagram.
\end{proof}

\paragraph{Binding to the manuscript.}
In the notation on cote~4, scans~3, 6, 7 and 11, the
specialization is
\[
 \begin{gathered}
 M=H^{n-1}_{\rm cris}(X/W),\qquad N=H^n_{\rm cris}(X/W),\\
 D=H^{n-1}_{\rm dR}(X/k),\qquad
 A=H^{n-1}(X,\mathcal O_X),\\
 E=(E(Y)\otimes_W k)_{\rm st},\qquad
 Q=E(Y,\mathcal O_Y)_{\rm st}=\operatorname{coker}v,\\
 v:H^{n-1}(X,\mathcal O_X)_{\rm st}
       \longrightarrow H^{n-1}(Y,\mathcal O_Y)_{\rm st}.
 \end{gathered}
\]
The first exact sequence is (8.1.2), while the identification of
stable parts is the augmentation in Lemma~8.4.3. The second exact
sequence is the corrected, uncanceled (8.5.1) on scan~7, where its last
map \(\varphi\) is surjective. It is a comparison map between
different spaces, not the Frobenius operator defining their stable
parts. The cancelled torsion map (8.5.3) supplies no additional
hypothesis.

The formulas prove the stated implication for these algebraic data.
The corresponding geometric assertion remains open until the exact
sequence (8.5.1) and its crystalline comparison ingredients are
established at the intended hypotheses. The algebraic countermodel
is not a geometric counterexample to that assertion. The
imperfect-field extension is a separate question.

%% file: chapters/ch03_crystalline_open.tex
\begin{question}[The essential image of integral realization]
\label{question:ch03-generic-integral-image}
For a specified ordinary infinitesimal, quasi-nilpotent
PD, or logarithmic crystal category, which connections
on the generic fiber lie in the image of its rational
realization?  The answer must specify the coefficient
lattice, completeness and convergence conditions.
The known equivalences above describe particular
categories; Counterexample~\ref{ex:ch03-no-integral-lattice}
excludes unrestricted essential surjectivity for finite
integral connection lattices.  A classification for an
unspecified generic-fiber category is not asserted.
\end{question}

%% file: chapters/05_finite_groups_dieudonne.tex
\chapter[Finite groups and Dieudonn\'e theory]{Finite group schemes,
Barsotti--Tate groups and Dieudonn\'e crystals}
\label{ch:finite-groups-dieudonne}

\noindent\textit{Methods:} Cartier duality; universal Witt polynomials;
normal forms and coefficient pairings for the Dieudonn\'e ring;
restricted Lie algebras; cotangent transitivity;
Postnikov obstructions and torsor descent; divided-power
envelopes and faithfully flat descent.

Finite group schemes retain infinitesimal information that is absent
from their geometric points. Frobenius and Verschiebung organize this
information over a perfect field; their relations also indicate the
extra hypotheses needed over a general base. The first sections
establish the finite and formal conventions used throughout the
chapter, including the scalar action on Witt covectors and the
distinction between a sheaf extension and an extension over a field.

There are three principal comparisons. Finite reconstruction uses
nilpotent Frobenius and Verschiebung to recover group laws from
Dieudonn\'e modules. The degree-one comparison identifies the finite
$p$-torsion of an abelian variety with its Hodge extension, in Oda's
normalization. The co-Lie calculation uses a different, classical
covector normalization: the right quotient $D/FD$, its scalar twist,
and the cohomological shift determine exactly which derived object
is obtained. The comparison formulas state these choices explicitly.

The enriched height-one comparison then separates the constructed
split category from the actual global derived object. Its affine
comparison is canonical, while explicit character local systems on
smooth projective threefolds give nonzero global splitting obstructions.

Over a reduced base, the integral crystalline functor can admit
morphisms that do not come from group schemes. The mechanism is a
nonzero scalar on all divided-power tests which is annihilated both
by $p$ and by Frobenius. A finite divided-power detector proves its
nonvanishing; tests only on Witt thickenings would miss it.
The final sections contrast this obstruction with positive classes
defined by torsion-freeness of the appropriate divided-power
envelopes, and distinguish those classes from the geometric
conditions that they might at first resemble.

\input{chapters/ch04_frobenius_finite_groups}
\input{chapters/ch04_finite_classical}
\input{chapters/ch04_witt_covectors}
\input{chapters/ch04_witt_ext}
\input{chapters/ch04_finite_dictionary}
\input{chapters/ch04_coefficient_duality}
\input{chapters/ch04_cote43_completion}

\input{chapters/ch04_components_and_subquotients}
\input{chapters/ch04_bt_levels}
\input{chapters/ch04_frobenius_neighbourhoods}
\input{chapters/ch04_level_two_degeneration}
\input{chapters/ch04_level_two_general_base}
\input{chapters/ch04_rank_one}
\input{chapters/ch04_degree_one}
\input{chapters/ch04_bt_foundations}
\input{chapters/ch04_square_zero_rigidity}
\input{chapters/ch04_integral_duality}
\input{chapters/ch04_geometric_bounds}
\input{chapters/ch04_colie_complex}
\input{chapters/ch04_enriched_colie}
\input{chapters/ch04_colie_global_obstructions}
\input{chapters/ch04_colie_characteristic_two}
\input{chapters/ch04_formal_classical}
\input{chapters/ch04_reduced_dieudonne}
\input{chapters/ch04_two_generator_pd_torsion}
\input{chapters/ch04_positive_classes}

%% file: chapters/ch04_frobenius_finite_groups.tex
\section{Height one and restricted Lie algebras}
\label{sec:ch04-height-one}

Infinitesimal group schemes retain information that their ordinary Lie
brackets do not record.  In characteristic $p$, the additional operation is
the restricted power $x\mapsto x^{[p]}$.  It distinguishes $\alpha_p$ from
$\mu_p$, and it enters both the reconstruction of a group of height one and
the calculation of augmentation indecomposables.  We first recall the
classical reconstruction theorem, with its flatness hypothesis, and then
make these two roles of the restricted power explicit.

Throughout this section, $p$ is prime.  If $S$ has characteristic $p$, put
\[
 X^{(p/S)}=X\times_{S,F_S}S,
 \qquad F_{X/S}:X\longrightarrow X^{(p/S)}.
\]
For an $R$-algebra $A$, where $pR=0$, the corresponding conventions are
\[
 A^{(p/R)}=A\otimes_{R,F_R}R,
 \qquad F_{A/R}^{\#}(a\otimes r)=r a^p.
\]
We omit the base from the superscript when it is fixed.  A group has
\emph{height at most one} if its relative Frobenius is the zero group
homomorphism, namely the composite through the identity section.

\begin{definition}[Restricted enveloping algebra]
\label{def:ch04-restricted-envelope}
A restricted Lie algebra over a commutative ring $R$ of characteristic $p$
is an $R$-Lie algebra $L$ with a power operation $x\mapsto x^{[p]}$ satisfying
\[
 (a x)^{[p]}=a^p x^{[p]},\qquad
 \operatorname{ad}(x^{[p]})=\operatorname{ad}(x)^p,
\]
and the Jacobson addition identity.  In the convention
$\operatorname{ad}(x)(y)=[x,y]$, that identity is
\[
 (x+y)^{[p]}=x^{[p]}+y^{[p]}+
 \sum_{i=1}^{p-1}s_i(x,y),
 \qquad
 i s_i(x,y)=[T^{i-1}]
       \bigl(\operatorname{ad}(Tx+y)\bigr)^{p-1}(x).
\]
Morphisms preserve the bracket and the restricted power.  The restricted
enveloping algebra is
\[
 U_p(L)=U_R(L)/(x^p-x^{[p]}:x\in L).
\]
Its universal property identifies algebra maps $U_p(L)\to B$ with
restricted Lie maps from $L$ to the commutator Lie algebra of $B$, endowed
with the power $b\mapsto b^p$.
\end{definition}

These definitions, including scalar extension over an arbitrary
characteristic-$p$ ring, are those of
\citet[\S\S5.2--5.3]{TomeASGA3VIIA}.

\begin{theorem}[Restricted PBW and the associated group]
\label{thm:ch04-restricted-pbw}
Let $L$ be a finite locally free restricted $R$-Lie algebra.  On an open
set where $L$ has basis $e_1,\ldots,e_d$, the ordered monomials
\[
 e_1^{i_1}\cdots e_d^{i_d},\qquad 0\leq i_j<p,
\]
form a basis of $U_p(L)$.  With every element of $L$ primitive, $U_p(L)$ is
a finite locally free cocommutative Hopf algebra of rank $p^d$.  Its
primitive elements are precisely $L$.

Consequently
\[
 G_L=\Spec\bigl(U_p(L)^\vee\bigr)
\]
is a finite locally free group scheme, its relative Frobenius is zero, and
the canonical map $L\to\Lie(G_L)$ is an isomorphism of restricted Lie
algebras.  No commutativity of $L$ or of $G_L$ is assumed.
\end{theorem}

This is the restricted PBW theorem and the group construction of
\citet[Prop.~5.3.3, p.~477; Prop.~5.5.3, p.~481;
\S7.3, p.~491]{TomeASGA3VIIA}.  The basis is local: no global trivialization
of $L$ enters the statement.

\paragraph{The local coalgebra.}
The shape of the theorem can be seen in one formula.  For an ordered
restricted monomial $e^\alpha$, its coproduct is
\begin{equation}
\label{eq:ch04-restricted-coproduct}
 \Delta(e^\alpha)=
 \sum_{\beta+\gamma=\alpha}
 \left(\prod_i\binom{\alpha_i}{\beta_i}\right)
 e^\beta\otimes e^\gamma,
 \qquad 0\leq\alpha_i<p.
\end{equation}
The order in each tensor factor remains the chosen order, even when $L$
is noncommutative.  A nonlinear coefficient of a primitive element is
detected by splitting its multi-index into two nonzero parts; the displayed
binomial coefficient is a unit.  Dualizing the same formula, with the
units $\alpha_i!$, gives the local augmented-algebra description
\begin{equation}
\label{eq:ch04-height-one-local-algebra}
 \OO(G_L)\simeq R[z_1,\ldots,z_d]/(z_1^p,\ldots,z_d^p).
\end{equation}
This describes the underlying algebra.  The multiplication of $U_p(L)$,
and hence the group law on $G_L$, still records the bracket and the
restricted power.

\begin{theorem}[Height-one correspondence]
\label{thm:ch04-height-one-correspondence}
Let $S$ be any scheme of characteristic $p$.  The functors
\[
 G\longmapsto\Lie(G),\qquad
 L\longmapsto G_L
\]
are inverse equivalences between the following categories:
\begin{enumerate}
\item group schemes flat and locally of finite presentation over $S$
      whose relative Frobenius is zero;
\item finite locally free restricted Lie algebras over $\OO_S$.
\end{enumerate}
Every group in the first category is finite locally free.  Where its Lie
algebra has rank $d$, the group has rank $p^d$.  Its underlying augmented
algebra is locally the symmetric algebra on its invariant cotangent
module, divided by the $p$th powers of local sections.
\end{theorem}

The theorem is the general-base characterization and equivalence in
\citet[Th.~7.4, pp.~492--494; Rem.~7.5, p.~494]{TomeASGA3VIIA}.
The invariant cotangent module here is the ordinary module
$\omega_{G/S}=I/I^2$ along the identity.  For $G_L$ it is $L^\vee$.
The hypotheses include local finite presentation and flatness over the
possibly non-Noetherian base.  They also allow noncommutative groups.

\begin{example}[The additive and multiplicative rank-one cases]
\label{ex:ch04-alpha-mu}
Let $k$ be a field of characteristic $p$ and let $L=ke$.
If $e^{[p]}=0$, then $G_L=\alpha_p$; if $e^{[p]}=e$, then
$G_L=\mu_p$.
\end{example}

\begin{proof}
In the first case $U_p(L)=k[e]/(e^p)$, with $e$ primitive.  If $\gamma_i$
is dual to $e^i$, then $t=\gamma_1$ satisfies
$t^i=i!\gamma_i$ for $0\leq i<p$.  Thus the dual algebra is
$k[t]/(t^p)$.  The multiplication of $k[e]/(e^p)$ makes $t$ primitive in
the dual Hopf algebra, giving $\alpha_p$.

In the second case
\[
 U_p(L)=k[e]/(e^p-e)\simeq\prod_{c\in\FF_p}k.
\]
Evaluation at $c$ identifies this Hopf algebra with the coordinate
algebra of the constant additive group $\ZZ/p\ZZ$.  Its dual is the group
algebra $k[\ZZ/p\ZZ]=k[z]/(z^p-1)$, with $z$ grouplike.  This gives
$\mu_p$.
\end{proof}

These two calculations distinguish the displayed groups; they do not
exhaust the forms over an arbitrary field.  If $e^{[p]}=\lambda e$, the
change $e\mapsto ce$ changes $\lambda$ to $c^{p-1}\lambda$.  Over $\FF_3$,
for example, $\lambda=2$ cannot be changed to either $0$ or $1$.

\begin{proposition}[Restricted augmentation indecomposables]
\label{prop:ch04-restricted-indecomposables}
Let $L$ be any restricted Lie algebra over a commutative ring $R$ of
characteristic $p$, and let $J$ be the augmentation ideal of $U_p(L)$.
There is a natural isomorphism
\begin{equation}
\label{eq:ch04-restricted-indecomposables}
 J/J^2\simeq
 L\big/\left([L,L]+\langle x^{[p]}:x\in L\rangle_R\right).
\end{equation}
No projectivity or finiteness of $L$ is required.  Both summands in the
denominator denote $R$-submodules generated by the indicated elements.
\end{proposition}

\proofidea
The defining relations show what must vanish in $J/J^2$.  A square-zero
algebra on the proposed quotient then supplies the inverse map, so the
argument does not need a PBW basis.

\begin{proof}
Write
\[
 Q=L/\left([L,L]+\langle x^{[p]}:x\in L\rangle_R\right).
\]
The algebra $U_p(L)$ is generated by the image of $L$, so $J/J^2$ is
generated as an $R$-module by that image.  Its relations include
\[
 [x,y]=xy-yx\in J^2,
 \qquad x^{[p]}=x^p\in J^p\subseteq J^2.
\]
They give a surjection $Q\to J/J^2$.

Endow $R\oplus Q$ with its square-zero augmented algebra structure:
$(r,q)(s,q')=(rs,rq'+sq)$.  Its ideal $Q$ has zero bracket and zero
restricted power.  The map $L\to Q\subseteq R\oplus Q$ is therefore a
restricted Lie map.  The universal property gives an augmented algebra
map
\[
 U_p(L)\longrightarrow R\oplus Q,
\]
and hence $J/J^2\to Q$.  Its composite with $Q\to J/J^2$ is the identity
on the image of $L$, which generates $Q$.  The reverse composite is the
identity for the same reason.  The two maps are inverse and natural in
$L$.
\end{proof}

For the toral restricted Lie algebra $L=Re$ with $e^{[p]}=e$, this gives
\[
 U_p(L)=R[t]/(t^p-t),\qquad J=(t)=J^2.
\]
Indeed $t=t^p\in J^2$.  The ordinary Lie abelianization is $L$ in this
example, whereas the augmentation indecomposables vanish.  The restricted
powers are essential in \eqref{eq:ch04-restricted-indecomposables}.

\begin{counterexample}[The flatness boundary]
\label{ex:ch04-nonflat-height-one}
Let $R=k[\epsilon]/(\epsilon^2)$, where $k$ has characteristic $p$.
The Hopf algebra
\[
 A=R[x]/(x^p,\epsilon x),\qquad
 \Delta(x)=x\otimes1+1\otimes x,
\]
defines a group of height at most one that is not flat over $R$.
Its invariant cotangent module is $R/(\epsilon)$.
\end{counterexample}

This is a specialization of the counterexample attributed to Gabber in
\citet[\S7.4, note~71, p.~492]{TomeASGA3VIIA}.

\begin{proof}
The displayed relations form a Hopf ideal, and $x^p=0$ makes relative
Frobenius zero.  As an $R$-module,
\[
 A=R\cdot1\ \oplus\ \bigoplus_{i=1}^{p-1}k\cdot x^i.
\]
Tensor the injection $(\epsilon)\hookrightarrow R$ with $A$.
Since $(\epsilon)\simeq R/(\epsilon)$, the resulting map is
\[
 A/\epsilon A\longrightarrow A,\qquad \overline a\longmapsto\epsilon a.
\]
The nonzero class of $x$ maps to zero, proving nonflatness.  For the
augmentation ideal $I=(x)$, reduction modulo $I^2$ leaves exactly the
relation $\epsilon x=0$.  Hence $I/I^2\simeq R/(\epsilon)$, which is not
locally free over the local ring $R$.
\end{proof}

\section{Invariant tensors, Verschiebung, and finite duality}
\label{sec:ch04-norm-verschiebung}

\sourceplace{46}{24--27}

Verschiebung reverses the direction of relative Frobenius.  Its
construction for a flat commutative group uses a quotient of invariant
tensors by the full symmetric-group norm.  Keeping this quotient separate
from symmetric coinvariants makes the construction work over an arbitrary
base and explains the formulas on additive and multiplicative groups.

\begin{theorem}[The invariant-tensor norm quotient]
\label{thm:ch04-norm-quotient}
Let $R$ be a commutative ring of characteristic $p$, and let $A$ be a
commutative $R$-algebra flat as an $R$-module.  Put
\[
 \operatorname{TS}^p_R(A)=(A^{\otimes_Rp})^{\mathfrak S_p},
 \qquad
 N(t)=\sum_{\sigma\in\mathfrak S_p}\sigma(t).
\]
The image of $N$ is an ideal of the invariant algebra.  There is a natural
isomorphism of $R$-algebras
\begin{equation}
\label{eq:ch04-norm-quotient}
 A^{(p/R)}\xrightarrow{\ \sim\ }
 \operatorname{TS}^p_R(A)/\im(N),
 \qquad a\otimes r\longmapsto r[a^{\otimes p}].
\end{equation}
Write
$r_A:\operatorname{TS}^p_R(A)\to A^{(p/R)}$
for the quotient map followed by the inverse of this isomorphism.
No finite generation of $A$ as a module or as an algebra is required.
\end{theorem}

This is the arbitrary-flat theorem of
\citet[\S4.2.1, p.~470]{TomeASGA3VIIA}.  The norm is taken over all of
$\mathfrak S_p$.  For an invariant $z$, the identity $zN(t)=N(zt)$ explains
the ideal assertion.  On a free module, invariant orbit sums reduce
modulo the norm to the pure tensors $a^{\otimes p}$; the flat case follows
by passage through filtered finite free presentations.  In particular,
flatness here is a module hypothesis, not a finite-presentation hypothesis.

\begin{proposition}[Invariant and coinvariant tensors over a field]
\label{prop:ch04-invariant-coinvariant}
Let $A$ be a commutative algebra over a field $k$ of characteristic $p$,
with no dimension bound.  Let $i$ be the inclusion of invariant tensors,
let $q$ be the coinvariant quotient, and define $j$ by
\[
 \begin{split}
 i&:\operatorname{TS}^p_k(A)\longrightarrow A^{\otimes_kp},\\
 q&:A^{\otimes_kp}\longrightarrow\operatorname{Sym}^p_k(A),\\
 j&:A^{(p/k)}\longrightarrow\operatorname{Sym}^p_k(A),
       \qquad a\otimes c\longmapsto c a^p.
 \end{split}
\]
Then $j$ is injective and
\begin{equation}
\label{eq:ch04-invariant-coinvariant}
 qi=j r_A.
\end{equation}
Here $\operatorname{Sym}^p_k(A)$ is the degree-$p$ coinvariant module.
It is a different construction from the invariant algebra
$\operatorname{TS}^p_k(A)$.
\end{proposition}

\proofidea
A basis separates pure tensor orbits from mixed ones.  The mixed orbit
sizes vanish in characteristic $p$, while each pure orbit has size one.
Every tensor has finite support, so the calculation also applies to an
infinite basis.

\begin{proof}
Choose a vector-space basis $(e_b)_{b\in B}$ of $A$.
The tensors $e_{b_1}\otimes\cdots\otimes e_{b_p}$ form a basis of
$A^{\otimes p}$.  The invariants have as a basis the sums over their
$\mathfrak S_p$-orbits.  For an orbit with multiplicities $(n_b)$,
$\sum n_b=p$, its size is
\[
 \frac{p!}{\prod_b n_b!}.
\]
If the orbit is mixed, every nonzero $n_b$ is less than $p$, so its size is
zero in $k$.  Its stabilizer has order $\prod_b n_b!$, a unit in $k$.
Consequently the full norm of a representative is a unit times the orbit
sum.  The map $q$ sends that sum to zero, and $r_A$ also sends it to zero.

For a pure orbit $e_b^{\otimes p}$, the norm is $p!e_b^{\otimes p}=0$,
whereas $q$ sends its invariant tensor to $e_b^p$.  The isomorphism
\eqref{eq:ch04-norm-quotient} sends its class to $e_b\otimes1$ in the
opposite direction.  Thus $qi=j r_A$ on the orbit basis.

The elements $e_b\otimes1$ form a basis of $A^{(p/k)}$, and the pure
monomials $e_b^p$ are distinct members of the monomial basis of
$\operatorname{Sym}^p_k(A)$.  This proves that $j$ is injective.  The
argument uses only finitely many basis vectors for each individual tensor
and requires neither finite dimension nor perfection of $k$.
\end{proof}

The finite locally free Hopf-algebra instance of
\eqref{eq:ch04-invariant-coinvariant} also occurs in the duality calculation
of \citet[\S4.3.3, pp.~472--473]{TomeASGA3VIIA}.

\begin{counterexample}[The norm quotient without flatness]
\label{ex:ch04-norm-nonflat}
Take $R=\FF_p[t]$ and $A=R/(t)$.  Then
$A^{\otimes_Rp}=A$, the symmetric action is trivial, and $N=0$.
The natural map in \eqref{eq:ch04-norm-quotient} is
\[
 R/(t^p)=A^{(p/R)}\longrightarrow
 \operatorname{TS}^p_R(A)/\im N=R/(t),
\]
which is not injective.  This is the closed-subscheme counterfamily of
\citet[\S4.2.1, p.~470]{TomeASGA3VIIA} in its simplest principal-ideal
case.
\end{counterexample}

\begin{theorem}[Verschiebung with its Frobenius twists]
\label{thm:ch04-verschiebung}
Let $G$ be a flat commutative group scheme over a scheme $S$ of
characteristic $p$.  There is a functorial group homomorphism
\[
 V_G:G^{(p/S)}\longrightarrow G
\]
satisfying
\begin{equation}
\label{eq:ch04-fv-identities}
 V_GF_G=[p]_G,
 \qquad F_GV_G=[p]_{G^{(p/S)}}.
\end{equation}
If $S=\Spec R$ and $G=\Spec A$ are affine, its comorphism is
\begin{equation}
\label{eq:ch04-verschiebung-comorphism}
 A\xrightarrow{\Delta_p}\operatorname{TS}^p_R(A)
   \xrightarrow{r_A}A^{(p/R)}.
\end{equation}
The theorem includes nonaffine flat groups.
\end{theorem}

This is the construction of
\citet[\S\S4.2--4.3.2, pp.~469--472]{TomeASGA3VIIA}.
In \eqref{eq:ch04-verschiebung-comorphism}, commutativity of the group
means cocommutativity of its coordinate Hopf algebra, so the iterated
coproduct has invariant image.  Multiplication of the $p$ tensor factors
kills the norm, since it takes $N(t)$ to $p!$ times the product of $t$.
On a pure tensor it gives $a^p$.  These observations yield the first
identity in \eqref{eq:ch04-fv-identities}.

For the second identity, functoriality applied to $F_G$ gives the typed
calculation
\[
 F_GV_G=V_{G^{(p/S)}}(F_G)^{(p/S)}
      =V_{G^{(p/S)}}F_{G^{(p/S)}}
      =[p]_{G^{(p/S)}}.
\]
The middle equality uses the canonical identification of the iterated
twists.  It requires no invertibility of Frobenius.

\paragraph{The nonaffine construction.}
The global construction uses a symmetric neighborhood of the diagonal.
For an $S$-scheme $X$, take in $X^p$ the open subset consisting locally of
tuples whose entries lie in a common affine open.  Its symmetric quotient
contains the closed subscheme obtained by the norm quotient.  When $X$ is
flat over $S$, \eqref{eq:ch04-norm-quotient} identifies this closed
subscheme with $X^{(p/S)}$.  For $X=G$, the commutative group multiplication
on $G^p$ descends to that quotient and restricts to $V_G$.
This is the global part of the cited construction; it does not require
affine open subsets of $G$ to be subgroup schemes.

\begin{theorem}[Finite locally free Cartier duality]
\label{thm:ch04-finite-cartier-duality}
Over any base scheme $S$, a finite locally free commutative group scheme
$G$ has a Cartier dual $G^D$ representing
$\underline{\Hom}_{S\text{-groups}}(G,\GG_m)$.
For $G=\Spec A$ over an affine base, its coordinate Hopf algebra is
$A^\vee$.  Evaluation gives a canonical isomorphism
\[
 G\xrightarrow{\ \sim\ }G^{DD}.
\]
If $S$ has characteristic $p$, use the canonical identification
$(G^{(p/S)})^D\simeq(G^D)^{(p/S)}$.  Then
\begin{equation}
\label{eq:ch04-cartier-fv}
 (F_G)^D=V_{G^D},\qquad (V_G)^D=F_{G^D}.
\end{equation}
\end{theorem}

The representation and biduality statements are
\citet[\S\S3.3--3.3.1, p.~463]{TomeASGA3VIIA}; the exchange of the
operators is \citep[\S4.3.3, pp.~472--473]{TomeASGA3VIIA}.
Finite local freeness permits the multiplication and comultiplication to
be dualized as ordinary tensor maps.  An infinite dual will require a
topology, as in \S\ref{sec:ch04-formal-additive-dual} below.

\section{Characters and elementary operator calculations}
\label{sec:ch04-characters-table}

The character construction makes the multiplicative examples transparent
and also identifies the point at which an infinite character group leaves
the category of tori of finite type.  We then calculate Frobenius and
Verschiebung on eight basic groups.

\begin{theorem}[Characters of a diagonalizable group]
\label{thm:ch04-diagonalizable-characters}
Let $k$ be a field and let $M$ be any abelian group.  The group algebra
\[
 k[M]=\bigoplus_{m\in M}k e_m,
 \qquad e_me_n=e_{m+n},\quad
 \Delta(e_m)=e_m\otimes e_m
\]
defines the diagonalizable group $D(M)=\Spec k[M]$.  Its character sheaf
is the constant sheaf $M$: characters on a test scheme are locally
constant sections of $M$.
In particular,
\[
 D(\ZZ)=\GG_m,\qquad D(\ZZ/n\ZZ)=\mu_n.
\]
There is no finite-generation assumption on $M$ in the character-sheaf
assertion.
\end{theorem}

This is the character theorem and its corollaries in
\citet[VIII, Th.~1.2 and Cors.~1.3--1.4, pp.~3--4]{TomeACh04SGA3VIII}.

\paragraph{Characters on disconnected tests.}
For clarity, the local mechanism is the following.  Over a test algebra
$B$, a grouplike element is a finite sum $u=\sum b_m e_m$ satisfying
\[
 b_m^2=b_m,\qquad b_mb_n=0\quad(m\ne n),\qquad \sum b_m=1.
\]
These are exactly finite orthogonal idempotent partitions of $\Spec B$.
On the piece defined by $b_m$, the character is $e_m$; its inverse is
$\sum b_m e_{-m}$.  The calculation glues on arbitrary test schemes and
accounts for the locally constant, rather than merely pointwise, character
group.  Equivalently, the same idempotents give the $M$-grading of the
structure sheaf used in the character theorem.

\begin{proposition}[Tori, inverse limits, and roots of unity]
\label{prop:ch04-character-limits}
A finite free character group gives a split torus.  If $M$ is an arbitrary
torsion-free abelian group, $D(M)$ is an inverse limit of split tori.
For a nonsplit form, the character group carries its induced descent
data.  Finally,
\[
 (\underline{\ZZ/\ell\ZZ})^D=\mu_\ell.
\]
When $\ell$ is prime to $\operatorname{char}k$, identifying this dual with
the constant cyclic group requires a primitive $\ell$th root of unity in
$k$ and a choice of one.
\end{proposition}

\begin{proof}
For $M=\ZZ^r$, the group algebra is
$k[z_1^{\pm1},\ldots,z_r^{\pm1}]$, giving $\GG_m^r$.
Every finitely generated subgroup $M_i$ of a torsion-free abelian group
$M$ is free of finite rank.  These subgroups form a filtered family whose
union is $M$.  Therefore
\[
 k[M]=\operatorname*{colim}_i k[M_i],
 \qquad D(M)=\varprojlim_i D(M_i).
\]
The second identity follows from the affine inverse-limit construction
and is compatible with the group laws.  This proves the claimed inverse
limit; it does not impose a finite rank on $M$.

If a group becomes diagonalizable over a splitting cover, its transition
automorphisms induce automorphisms of its character group.  Their cocycle
identity is the descent datum carried by that group.  This assertion
concerns the datum of a given form; it asserts no unrestricted
effectiveness theorem for arbitrary infinite data.

The perfect finite character pairing gives the displayed dual of the
constant cyclic group.  An isomorphism from that constant group to
$\mu_\ell$ must send a chosen generator to a primitive $\ell$th root in
$k$.  Such a choice conversely gives an isomorphism when $\ell$ is prime
to the characteristic.  Perfection alone need not supply that root.
If $\ell=p=\operatorname{char}k$, $\mu_p$ is nonreduced and cannot be
isomorphic to the étale constant group $\ZZ/p\ZZ$.
\end{proof}

For comparison, finite type of $D(M)$ is equivalent to finite generation
of $M$ \citep[VIII, Prop.~2.1, p.~8]{TomeACh04SGA3VIII}.
Thus an infinite torsion-free character group need not define a torus of
finite type.  The character theorem above also does not replace a general
internal Hom sheaf by a constant group: the stronger internal-Hom
assertion has its own finite-generation hypothesis
\citep[VIII, Cor.~1.5(a), p.~4]{TomeACh04SGA3VIII}.

\sourceplace{43}{171--174, 176--178, 180}

\begin{proposition}[The elementary Frobenius--Verschiebung table]
\label{prop:ch04-fv-table}
Let $k$ be a perfect field of characteristic $p$.  For the standard
identifications of the twists of the following groups, the operators are
as displayed.  Injectivity and surjectivity refer to their fppf sheaves;
in particular, a surjection need not be surjective on $k$-valued points.
\begin{center}
\small
\begin{tabular}{@{}p{0.20\linewidth}p{0.34\linewidth}p{0.35\linewidth}@{}}
\toprule
$G$ & $F_G$ & $V_G$\\
\midrule
$\GG_a$ & faithfully flat, not injective & zero\\
$\GG_m$ & faithfully flat, not injective & isomorphism\\
$\alpha_p$ & zero & zero\\
$\mu_p$ & zero & isomorphism\\
$\underline{\ZZ/p\ZZ}$ & isomorphism & zero\\
$\underline{\ZZ/\ell\ZZ}$, $(\ell,p)=1$
 & isomorphism & isomorphism\\
$\underline{\ZZ}$ & isomorphism & $[p]$, injective, not surjective\\
$\underline{\QQ_p/\ZZ_p}$ & isomorphism
 & $[p]$, surjective, not injective\\
\bottomrule
\end{tabular}
\end{center}
The last two constant groups are infinite.
\end{proposition}

The formulas for constant, diagonalizable, and vector groups are those of
\citet[Examples~4.3.1(a)--(c), p.~471]{TomeASGA3VIIA}.
Here are the coordinate and sheaf checks for the displayed cases.

\begin{proof}
For $\GG_a$, the relative Frobenius comorphism is $k[t']\to k[t]$,
$t'\mapsto t^p$.  Its target is free of rank $p$ over the source, with
basis $1,t,\ldots,t^{p-1}$.  Thus Frobenius is finite faithfully flat.
Its kernel is the nontrivial group scheme $\alpha_p$.
The iterated coproduct of $t$ is the sum of the $p$ tensors with one entry
$t$ and all other entries $1$.  It is a mixed orbit sum, so $r_A$ kills
it.  Hence $V_{\GG_a}=0$.

For $\GG_m$, the same free-basis argument applies to Laurent polynomials.
The Frobenius kernel is $\mu_p$, so this map too is noninjective.
The coordinate $t$ is grouplike; therefore
$\Delta_p(t)=t^{\otimes p}$ and \eqref{eq:ch04-verschiebung-comorphism}
makes $V_{\GG_m}$ the standard isomorphism from its twist.

For $\alpha_p$, the relation $t^p=0$ makes Frobenius zero and the primitive
calculation makes Verschiebung zero.  For $\mu_p$, the relation $t^p=1$
makes Frobenius zero as a group map, while the grouplike calculation makes
Verschiebung an isomorphism.

For every constant group $M$, relative Frobenius is an isomorphism on
each component.  The first identity of
\eqref{eq:ch04-fv-identities} therefore identifies $V$ with multiplication
by $p$.  This map is zero on $\ZZ/p\ZZ$ and invertible on
$\ZZ/\ell\ZZ$ when $(\ell,p)=1$.  On $\ZZ$ it is injective with nonzero
cokernel $\ZZ/p\ZZ$.  On $\QQ_p/\ZZ_p$ it is surjective with nonzero
kernel $\ZZ/p\ZZ$.  Surjections of these constant groups give
epimorphisms of their constant fppf sheaves.  These observations prove
the last four rows.
\end{proof}

The nilpotent tests in this table matter.  For example, $\mu_p(k)$ has
only its identity element although $\mu_p$ is a nontrivial group scheme.
Its occurrence as a kernel must be checked as a group scheme or sheaf.

\section{Finite groups: types and extensions}
\label{sec:ch04-finite-types}

Frobenius and Verschiebung separate the principal types of finite
commutative groups over a perfect field.  The resulting direct factors
organize the category, but their simple constituents do not determine
extensions inside a factor.

For iterated operators, nilpotent means that a sufficiently long composite
is the zero group homomorphism.  Thus an iterate of Frobenius goes from
$G$ to $G^{(p^n/k)}$, and an iterate of Verschiebung goes from
$G^{(p^n/k)}$ to $G$.  These twists remain part of the definition.

\begin{theorem}[Finite Frobenius and Verschiebung criteria]
\label{thm:ch04-finite-fv-types}
Let $G$ be a finite commutative group scheme over a perfect field $k$ of
characteristic $p$.
\begin{enumerate}
\item $F_G$ is invertible exactly when $G$ is étale.  It is nilpotent
      exactly when $G$ is connected and infinitesimal.
\item $V_G$ is invertible exactly when $G$ has multiplicative type.
      It is nilpotent exactly when $G^D$ is connected and infinitesimal,
      equivalently when $G$ is unipotent.
\item If $G$ is $p$-primary, it is canonically the product of its étale,
      multiplicative, and local-local factors.  The last factor and its
      Cartier dual are both connected.  The multiplicative factor is
      connected in this $p$-primary decomposition.
\end{enumerate}
Here $p$-primary may be expressed either by $p$-power rank or by
annihilation by a power of $p$.
\end{theorem}

The connected--étale splitting over a perfect field and its finite
specialization are in
\citet[II, \S7, pp.~33--35]{TomeACh04Demazure1972}.  The multiplicative
and unipotent criteria, the four-factor decomposition before restricting
to $p$-primary groups, and the rank--annihilator equivalence are in
\citet[II, \S\S8--9, pp.~36--40]{TomeACh04Demazure1972}.
Unipotence here has its usual representation-theoretic meaning: after a
field extension the group embeds in an upper unitriangular group.

\paragraph{Why the finite criteria have this shape.}
A finite reduced algebra over a perfect field is a product of separable
field extensions, and its relative Frobenius is invertible.  Conversely,
invertible Frobenius kills no nonzero nilpotent, so it forces a finite
algebra to be reduced.  A finite connected group has a local coordinate
algebra with residue field $k$; a sufficiently high $p$-power kills its
augmentation ideal.  Conversely, a zero Frobenius iterate forces that
ideal to be the nilradical and makes the group infinitesimal.
Finite Cartier duality transfers these assertions to Verschiebung, and
the cited multiplicative and unipotent characterizations identify the
corresponding types.

The three factors can also be displayed directly from the two classical
splittings.  Write
\[
 G\simeq G_{\mathrm{et}}\times G^0,
 \qquad (G^0)^D\simeq H_{\mathrm{et}}\times H^0.
\]
Then
\begin{equation}
\label{eq:ch04-three-factors}
 G\simeq G_{\mathrm{et}}\times
           (H_{\mathrm{et}})^D\times(H^0)^D.
\end{equation}
In the $p$-primary case, the middle factor becomes the dual of a constant
finite abelian $p$-group over a splitting field.  Every character
generator $e_m-1$ is then nilpotent, so this multiplicative factor is
connected.  The last factor is connected as a factor of $G^0$, and its
dual $H^0$ is connected.  Thus it is local-local.  Equivalently, in the
four-factor formulation the étale-multiplicative factor has order prime
to $p$ and disappears here; the diagonalizable smoothness criterion is
\citep[VIII, Prop.~2.1(e), p.~8]{TomeACh04SGA3VIII}.

\begin{example}[An extension with two additive simple constituents]
\label{ex:ch04-nonsplit-alpha-extension}
The sequence of fppf sheaves
\begin{equation}
\label{eq:ch04-alpha-extension}
 0\longrightarrow\alpha_p\longrightarrow\alpha_{p^2}
   \xrightarrow{F}\alpha_p\longrightarrow0
\end{equation}
is exact and does not split.  Here
$\alpha_{p^2}=\Spec k[t]/(t^{p^2})$ and the map to $\alpha_p$ has
comorphism $s\mapsto t^p$, using the standard twist identification.
\end{example}

\begin{proof}
The target of
\[
 k[s]/(s^p)\longrightarrow k[t]/(t^{p^2}),\qquad s\longmapsto t^p,
\]
is free of rank $p$ over its source, with basis
$1,t,\ldots,t^{p-1}$.  Hence the group map is finite faithfully flat,
and its kernel is $\alpha_p$.  This proves exactness.

A section would induce an augmented homomorphism sending $t$ to an
element $y\in(s)\subset k[s]/(s^p)$ with $y^p=s$.  Every such $y$ has
$y^p=0$, a contradiction.  Thus no section exists.

There is a second way to see the obstruction.  Frobenius is nonzero on
$\alpha_{p^2}$, because $t^p\ne0$, whereas it is zero on
$\alpha_p\times\alpha_p$.  Functoriality of relative Frobenius prevents
these groups from being isomorphic.  A splitting of
\eqref{eq:ch04-alpha-extension} would give precisely that product.
\end{proof}

\section{Infinite groups and the direction of the operators}
\label{sec:ch04-infinite-fv}

The finite criteria use finite-dimensional coordinate algebras and their
finite duals.  Once finiteness is removed, an operator can be a
monomorphism or an epimorphism without being invertible.  The first
example makes the reversal between an algebra map and its scheme map
explicit.

\begin{counterexample}[A noninvertible Frobenius monomorphism]
\label{ex:ch04-infinite-frobenius}
Let $k$ be perfect of characteristic $p$, and put
\[
 A=k[t^{1/p},t^{1/p^2},\ldots]/(t).
\]
Giving every displayed root the primitive coproduct makes $A$ a Hopf
algebra.  Its ring Frobenius is surjective and not injective.
Consequently relative Frobenius on $G=\Spec A$ is a closed immersion and
a monomorphism, but is not an isomorphism.  The group $G$ is not locally
of finite presentation over $k$.
\end{counterexample}

\proofidea
At each finite stage there is a truncated polynomial ring.  Passing to
the next stage supplies a $p$th root of every coordinate while retaining
a nonzero element whose $p$th power is zero.

\begin{proof}
Set
\[
 A_n=k[u_n]/(u_n^{p^n}),\qquad
 A_n\longrightarrow A_{n+1},\quad u_n\longmapsto u_{n+1}^p.
\]
The map sends the basis $1,u_n,\ldots,u_n^{p^n-1}$ to distinct basis
monomials in $A_{n+1}$, so it is injective.  Their colimit is $A$.
Primitive coproducts are compatible with $u_n=u_{n+1}^p$, and with the
relations $u_n^{p^n}=0$.  Together with counit $u_n\mapsto0$ and antipode
$u_n\mapsto-u_n$, they give the asserted Hopf algebra.

Every element is a polynomial in some $u_n$.  Since $k$ is perfect,
extracting $p$th roots of its coefficients gives a polynomial in
$u_{n+1}$ whose $p$th power is that element.  Frobenius is therefore
surjective.  It is not injective because $u_1\ne0$ in the injective
colimit and $u_1^p=0$.

After the coefficient twist over $k$, the relative Frobenius comorphism
$A^{(p/k)}\to A$ has the same surjectivity and noninjectivity.  A
surjective algebra map defines a closed immersion of affine schemes.
Thus the group morphism is a monomorphism, and its nonzero coordinate
kernel prevents it from being an isomorphism.

Any finite set of elements of $A$ lies in some $A_n$.  The element
$u_{n+1}$ is not in this subalgebra, as its exponent is not divisible by
$p$ in the basis of $A_{n+1}$.  Therefore $A$ is not finitely generated.
Every element of its augmentation ideal is nilpotent, and its quotient
by that ideal is $k$.  Thus $\Spec A$ has one point.  Its only nonempty
open is the entire scheme, so local finite presentation over $k$ would
imply finite presentation of $A$, a contradiction.
\end{proof}

The constant group $\underline{\QQ_p/\ZZ_p}$ in
Proposition~\ref{prop:ch04-fv-table} gives the complementary direction:
its Verschiebung is an epimorphism with kernel
$\underline{\ZZ/p\ZZ}$, and hence is not invertible.  Both examples lie
outside the finite category of
Theorem~\ref{thm:ch04-finite-fv-types}.

\section{The continuous formal dual of the additive group}
\label{sec:ch04-formal-additive-dual}

An infinite coordinate algebra has a useful dual only when the topology
and the test algebras are specified.  For the additive group, transposing
the polynomial Hopf algebra gives a completed divided-power algebra.
The construction below also shows concretely why the tensor product must
be completed.

Fix a perfect field $k$ of characteristic $p$.  Pair $k[t]$ with
\[
 D=\prod_{n\geq0}k\gamma_n,
 \qquad \langle t^m,\gamma_n\rangle=\delta_{mn}.
\]
Give $D$ the degree topology, whose neighborhoods of zero are
$D_{\geq N}=\prod_{n\geq N}k\gamma_n$.  Its completed tensor square is
\[
 D\widehat\otimes_k D
    =\prod_{i,j\geq0}k(\gamma_i\otimes\gamma_j).
\]
We use the formal functor on finite-dimensional discrete augmented
commutative $k$-algebras $B$ defined by continuous augmented algebra maps
$D\to B$.  This specifies the topology and the category of tests without
requiring a Noetherian formal scheme.

\begin{proposition}[The completed additive dual and its operators]
\label{prop:ch04-formal-additive-dual}
The multiplication and completed coproduct on $D$ are
\begin{equation}
\label{eq:ch04-formal-gamma}
 \gamma_m\gamma_n=\binom{m+n}{m}\gamma_{m+n},
 \qquad
 \Delta(\gamma_n)=\sum_{i+j=n}\gamma_i\otimes\gamma_j.
\end{equation}
Its continuous formal functor is the character functor of $\GG_a$ on the
specified tests.  Its relative Frobenius is zero.  If primes mark the
Frobenius-twisted coordinates, its Verschiebung comorphism is
\begin{equation}
\label{eq:ch04-formal-verschiebung}
 V^{\#}(\gamma_n)=
 \begin{cases}
 \gamma'_{n/p},&p\mid n,\\
 0,&p\nmid n.
 \end{cases}
\end{equation}
Verschiebung is a monomorphism of this formal functor and is not an
isomorphism.
\end{proposition}

The formal character construction is
\citet[II, \S4, Th.~(1), p.~27]{TomeACh04Demazure1972}.
The transposition convention for Frobenius and Verschiebung, with their
twists, is \citep[II, \S5, pp.~28--29]{TomeACh04Demazure1972}.
We give the complete calculation for $k[t]$, including its continuity and
test-point assertions.

\proofidea
Continuous maps into a discrete finite algebra use only finitely many
coefficients.  The divided-power multiplication then becomes the
polynomial character equation.  Frobenius kills the augmentation ideal,
while transposing $t'\mapsto t^p$ gives the formula for Verschiebung.

\begin{proof}
The coproduct on $k[t]$ sends $t$ to $t\otimes1+1\otimes t$.
Transposing it gives the multiplication in
\eqref{eq:ch04-formal-gamma}; transposing the polynomial multiplication
gives the completed coproduct.  Every coefficient of these operations
is a finite sum, so they are well-defined and continuous.  The Hopf
identities transpose from those of $k[t]$.  The unit is $\gamma_0$, the
counit is the degree-zero coefficient, and the antipode sends
$\gamma_n$ to $(-1)^n\gamma_n$.

Let $f:D\to B$ be a continuous augmented homomorphism, where $B$ is a
finite-dimensional discrete augmented algebra.  Continuity says that
$f(D_{\geq N})=0$ for some $N$.  Write $b_n=f(\gamma_n)$; thus
$b_0=1$ and $b_n=0$ for all sufficiently large $n$.  The multiplicative
relations are exactly
\[
 b_i b_j=\binom{i+j}{i}b_{i+j}.
\]
For $c(T)=\sum b_nT^n$, these are the coefficient equations for
\begin{equation}
\label{eq:ch04-polynomial-character}
 c(T+U)=c(T)c(U),\qquad c(0)=1.
\end{equation}
Substitution $U=-T$ gives the inverse $c(-T)$, so $c(T)$ is a unit of
$B[T]$ and defines a character $\GG_{a,B}\to\GG_{m,B}$.

Conversely, a character is given by a unit polynomial $c(T)$ satisfying
\eqref{eq:ch04-polynomial-character}.  Its finitely many coefficients
define $f$ by the same formulas; it kills $D_{\geq N}$ once $N$ is larger
than its degree.  Reduction along $B\to k$ gives the constant character
$1$, since the only units of $k[T]$ are nonzero constants.  Thus this
map is augmented.  The constructions are inverse.  The completed
coproduct on $D$ corresponds to multiplication of the character
polynomials, proving the character interpretation as a group functor.

For $n>0$, repeated use of the multiplication formula gives
\[
 \gamma_n^p=\frac{(pn)!}{(n!)^p}\gamma_{pn}=0.
\]
Indeed the $p$-adic valuation of the integer coefficient is the positive
sum $s_p(n)$ of the base-$p$ digits of $n$:
\[
 v_p((pn)!)-p v_p(n!)=n-(p-1)v_p(n!)=s_p(n)>0.
\]
For an arbitrary element of the augmentation ideal, reduce modulo
$D_{\geq N}$ and use the characteristic-$p$ power identity on its finite
sum.  Its $p$th power is zero modulo every $D_{\geq N}$ and hence zero
in the separated product $D$.  The relative Frobenius comorphism
therefore factors through the counit, so Frobenius is the zero group map.

The relative Frobenius of $\GG_a$ has comorphism $t'\mapsto t^p$.
Transposing it in the displayed pairing gives exactly
\eqref{eq:ch04-formal-verschiebung}.  This map is continuous, because
\[
 V^{\#}(D_{\geq pN})\subseteq D'_{\geq N}.
\]
It is a Hopf map by transposition and is surjective: a preimage of
$\sum a_n\gamma'_n$ is $\sum a_n\gamma_{pn}$.  Consequently
precomposition with $V^{\#}$ is injective on continuous augmented maps
to every permitted $B$.  This is the asserted monomorphism.

Noninvertibility is visible on the test algebra
$B=k[\epsilon]/(\epsilon^2)$.  The character $1+\epsilon T$ is represented
by $\gamma_1\mapsto\epsilon$ and $\gamma_n\mapsto0$ for $n>1$.
Every character in the image of $V$ has zero coefficient in degree one,
by \eqref{eq:ch04-formal-verschiebung}.  Thus this character is not in the
image, and $V$ is not an isomorphism.  In coordinates, the same failure
is the nonzero kernel element $\gamma_1$ of $V^{\#}$.
\end{proof}

\begin{remark}[Why the coproduct needs completion]
\label{rem:ch04-completed-tensor-required}
The completed tensor product in this construction is essential, not a
notation that can be dropped.  For $a=\sum a_n\gamma_n$, the coefficient
matrix of $\Delta(a)$ is $(a_{i+j})_{i,j\geq0}$.  Every element of the
ordinary algebraic tensor product $D\otimes_k D$ has a coefficient matrix
of finite rank, since it is a finite sum of outer products.

Take $a_n=1$ when $n=m!$ for some $m\geq2$, and $a_n=0$ otherwise.
Its matrix has infinite rank.  If it had finite rank, finitely many
columns would be linearly dependent; solving for the last column in a
nontrivial dependence would give
\[
 a_{n+r}=\sum_{j<r}c_j a_{n+j}\qquad(n\geq0)
\]
for some $r$ and scalars $c_j$.  A sufficiently long zero gap between
successive factorials would then force every subsequent term to be
zero.  This contradicts the later coefficients equal to $1$.
Thus $\Delta(a)$ belongs to $D\widehat\otimes D$ but not to
$D\otimes D$.  The degree topology and continuity in the preceding
proposition are part of the duality statement.
\end{remark}

\section{Reduction over an imperfect field}
\label{sec:ch04-imperfect-reduction}

The perfect-field hypothesis in the finite decomposition also controls
reduction.  A tensor product of reduced finite algebras can acquire
nilpotents over an imperfect field, and this obstructs the subgroup law
on the reduced subscheme.  The following example detects the obstruction
both in the coproduct and on a nonreduced test algebra.

\begin{counterexample}[A reduced subscheme that is not a subgroup]
\label{ex:ch04-imperfect-reduction}
Let $k$ have characteristic $2$, and choose a nonsquare $a\in k$.
The additive polynomial $x^4-a x^2$ defines a finite subgroup
\[
 G=\Spec A\subset\GG_a,
 \qquad A=k[x]/(x^4-a x^2).
\]
Its nilradical is generated by $q=x(x^2-a)$, with $q^2=0$, and
\[
 G_{\mathrm{red}}=\Spec\bigl(k\times k(\sqrt a)\bigr).
\]
This reduced subscheme is not a subgroup scheme of $G$.
\end{counterexample}

\proofidea
The two factors of the reduced algebra are individually fields.  The
failure occurs in the tensor square of the inseparable field factor,
where the coproduct of $q$ leaves a nonzero square-zero element.

\begin{proof}
Put $h=x^2-a$ and $K=k(\sqrt a)$.  The polynomial $x^4-a x^2$ is
additive, so its ideal is stable under the primitive Hopf coproduct.
Since $a\ne0$, the polynomials $x^2$ and $h$ are coprime.  Since $a$ is
a nonsquare, $h$ is irreducible.  The Chinese remainder theorem gives
\[
 A\simeq k[x]/(x^2)\times K.
\]
The element $q$ maps to $-a x$ in the first factor and to zero in the
second.  It therefore generates the nilradical.  Also
$q^2=x^2h^2=0$ in $A$, and
$B=A/(q)\simeq k\times K$ is the reduced algebra.

The coproduct calculation is
\begin{equation}
\label{eq:ch04-imperfect-reduction-coproduct}
 \Delta(q)=q\otimes1+1\otimes q+x^2\otimes x+x\otimes x^2.
\end{equation}
In the $K\otimes_k K$ component of $B\otimes_k B$, put $s=\sqrt a$.
The last two terms of \eqref{eq:ch04-imperfect-reduction-coproduct}
become
\[
 a(s\otimes1+1\otimes s).
\]
As a $K$-algebra,
\[
 K\otimes_k K\simeq K[z]/(z^2),
 \qquad z=s\otimes1+1\otimes s.
\]
Thus $z\ne0$, and $a z\ne0$ because $a$ is a unit.  The coproduct of
$q$ survives in $B\otimes B$, so $(q)$ is not a Hopf ideal.  This proves
the failure of the subgroup law.

For a direct test-point verification, take
$T=K[\epsilon]/(\epsilon^2)$.  The elements $s$ and $s+\epsilon$ both
satisfy $q=0$, so each gives a $T$-point of $G_{\mathrm{red}}$.
Their sum in $G(T)$ is $\epsilon$, but
\[
 q(\epsilon)=a\epsilon\ne0.
\]
The sum therefore does not lie in $G_{\mathrm{red}}(T)$.  The obstruction
uses the test algebra $T$; the set of geometric points alone does not
detect it.
\end{proof}

\begin{proposition}[Reduction of a finite group over a perfect field]
\label{prop:ch04-perfect-reduced-subgroup}
If $k$ is perfect and $G$ is a finite group scheme over $k$, its reduced
subscheme is a subgroup scheme.  Commutativity of $G$ is unnecessary.
\end{proposition}

\begin{proof}
Let $A$ be its coordinate Hopf algebra and let $N$ be its nilradical.
The reduced finite algebra $A/N$ is a product of finite separable field
extensions of $k$.  Its tensor square over $k$ is consequently reduced.
For $n\in N$, the image of $\Delta(n)$ in
$(A/N)\otimes_k(A/N)$ is nilpotent, hence zero.  This proves the coideal
condition on $N$.  The counit kills $N$ because its target is the field
$k$, and the antipode preserves $N$ because it preserves nilpotence.
Thus $N$ is a Hopf ideal, and $\Spec(A/N)$ is the required subgroup.
\end{proof}

%% file: chapters/ch04_finite_classical.tex
\section[Finite quotients and scalar extension]{Finite quotients, smooth embeddings, and scalar extension}
\label{sec:ch04-finite-classical}

The operator identities for Frobenius and Verschiebung do not by
themselves establish the existence of finite quotients or smooth
embeddings. We record those classical constructions with their base
hypotheses, and then complete the finite-length module dictionary.
All groups in this section are commutative. The first two subsections
allow an arbitrary base scheme; the module statements require a
perfect field of positive characteristic.

\subsection{Finite quotients and primary factors}
\sourceplace{129}{33--34}

\begin{proposition}[Quotients and extensions]
\label{prop:ch04-fc-quotients-extensions}
Let \(S\) be a scheme and let \(H\hookrightarrow G\) be a closed
subgroup of a finite locally free \(S\)-group, with \(H\) also
finite locally free. The quotient \(Q=G/H\) for the fppf topology
is a finite locally free \(S\)-group. The map \(G\to Q\) is an
\(H\)-torsor and is finite locally free and surjective. Formation
of this quotient commutes with arbitrary base change. Its locally
constant ranks satisfy
\[
 \operatorname{rk}(G)=\operatorname{rk}(H)\operatorname{rk}(Q).
\]
Moreover, if
\[
 0\longrightarrow H\longrightarrow E\longrightarrow Q
 \longrightarrow0
\]
is exact in commutative fppf sheaves and the two ends are finite
locally free groups, then the middle sheaf is represented by a
finite locally free group.
\end{proposition}

\begin{proof}
The equivalence relation \(H\times_SG\rightrightarrows G\)
has finite locally free projections. On an affine open of \(S\),
its objects and arrows are affine. The quotient theorem of
\citet[Exp.~V, Th.~4.1, revised p.~261, original p.~263]{TomeACh04SGA3V}
therefore gives an affine quotient and identifies
\(H\times_SG\) with \(G\times_QG\). It also gives the fppf
quotient property, finite local freeness of \(G\to Q\), and
arbitrary base change. This affine case is equivalently
Stacks Project, Proposition~39.23.9, Tag~03BM
\citep{TomeACh04Stacks03BM}.

Here is an explicit verification of the remaining finiteness over
the base. Write \(S=\Spec R\), \(G=\Spec A\), and
\(Q=\Spec C\). The algebra \(A\) is finite locally free and
faithfully flat over \(C\). Its unit is a unimodular element of
the finite projective \(C\)-module \(A\): modulo any maximal
ideal the unit is nonzero. Thus evaluation at the unit maps
\(\Hom_C(A,C)\) onto \(C\), and there is a \(C\)-linear
retraction \(A\to C\) of \(C\hookrightarrow A\). Consequently
\(C\) is a direct summand of the finite projective \(R\)-module
\(A\). This proves that \(Q\) is finite locally free over \(S\).
The torsor identity gives the rank formula.

For the assertion about extensions, \(E\to Q\) is an
\(H_Q\)-torsor. Locally for the fppf topology on \(Q\), it is
the represented finite locally free morphism \(H_Q\to Q\).
Effective descent for affine morphisms and for finite locally free
modules represents \(E\to Q\) and preserves that property.
Composing with \(Q\to S\) proves the assertion. This argument
does not assume representability of the middle sheaf in advance.
\end{proof}

\begin{proposition}[Annihilation and primary decomposition]
\label{prop:ch04-fc-primary-decomposition}
A finite locally free commutative group of constant rank \(n\)
over an arbitrary scheme is killed by \(n\). On an open set on
which an integer \(N\) kills \(G\), there is a canonical
decomposition
\begin{equation}
 G\simeq\prod_{\ell\mid N}G_{(\ell)},\qquad
 G_{(\ell)}=\ker[\ell^{v_\ell(N)}]_G .
 \label{eq:ch04-fc-primary-decomposition}
\end{equation}
The factors are finite locally free. The decomposition is
functorial, commutes with arbitrary base change, and is independent
of the choice of annihilating integer. It therefore glues as the
canonical, locally finite primary decomposition when the rank is
only locally constant.
\end{proposition}

\begin{proof}
The first assertion is Deligne's theorem, with its proof published
in \citet[\S1, pp.~4--5]{TomeACh04TateOort1970}. Their definition
of a group of order \(n\), on p.~2, is precisely a finite locally
free group of constant rank \(n\). No reducedness of the base
is assumed in the commutative theorem.

Write \(N=\prod_\ell\ell^{a_\ell}\). The Chinese remainder
idempotent \(e_\ell\in\ZZ/N\ZZ\) equals one modulo
\(\ell^{a_\ell}\) and zero modulo the other prime powers.
The endomorphisms \([e_\ell]\) are mutually orthogonal
idempotents with sum one. Their images are exactly the kernels
in \eqref{eq:ch04-fc-primary-decomposition}; addition of the
factors is inverse to the tuple of these projectors, on every
test scheme. An idempotent on an affine finite locally free
scheme has image represented by the image of its idempotent
coordinate endomorphism. That image algebra is a direct summand
of the original finite locally free module, so it is finite
locally free as well. This proves representability of each factor.
The intrinsic prime-primary description proves independence,
functoriality and the asserted gluing and base change.
\end{proof}

The finite product here is also the direct sum in commutative
fppf sheaves. It is not a disjoint union of schemes. The older
reference to SGA~3, Expos\'e~VIII, Lemma~7.3, establishes the
annihilation statement over a field. For the arbitrary-base
commutative assertion the precise input is Deligne's theorem just
cited; the distinction is explicit in the revised Expos\'e~VIII,
Remark~7.3.1 and its note~39 \citep{TomeACh04SGA3VIII}.

\subsection{The canonical smooth group containing a finite group}
\sourceplace{129}{13--14, 27--28}

\begin{proposition}[The group of units of the dual algebra]
\label{prop:ch04-fc-smooth-embedding}
Let \(G/S\) be a finite locally free commutative group and let
\(G^D\) be its Cartier dual. There is a canonical closed
immersion
\begin{equation}
 G\hookrightarrow E(G):=\operatorname{Res}_{G^D/S}\GG_m .
 \label{eq:ch04-fc-smooth-embedding}
\end{equation}
The group \(E(G)\) is affine and smooth of finite presentation
over \(S\). This construction is functorial in \(G\) and
commutes with arbitrary base change. The fppf quotient
\(E(G)/G\) is also an affine smooth group over \(S\), and
\(E(G)\to E(G)/G\) is a finite locally free surjective map.
\end{proposition}

\begin{proof}
Let \(\mathcal A\) be the finite locally free Hopf algebra of
\(G^D\). The functor \(E(G)\) sends a test scheme \(T\) to
the units of \(\mathcal A_T\). It is represented by the open
subset of \(\Spec_S\operatorname{Sym}(\mathcal A^\vee)\)
on which the determinant of multiplication by the universal
element is invertible. This description proves smoothness,
affineness and finite presentation, and commutes with base change.

By Cartier biduality, Theorem~\ref{thm:ch04-finite-cartier-duality},
the sections of \(G\) are the characters of \(G^D\). A unit
\(u\) of \(\mathcal A_T\) is such a character exactly when
\[
 \Delta(u)=u\otimes u,\qquad\epsilon(u)=1.
\]
These are closed equations in finite locally free modules. They
give the claimed closed immersion. A morphism \(G\to H\)
induces \(H^D\to G^D\); pullback of units gives the required
functorial map \(E(G)\to E(H)\).

Apply the affine finite-flat quotient theorem used in
Proposition~\ref{prop:ch04-fc-quotients-extensions} to the free
translation action of \(G\) on \(E(G)\). It represents the
quotient and makes the projection a finite locally free torsor.
Smoothness over \(S\) descends along this fppf cover.
\end{proof}

\begin{corollary}[Uniqueness of Verschiebung on a smooth group]
\label{cor:ch04-fc-smooth-v-uniqueness}
If \(S\) has characteristic \(p\) and \(H/S\) is a smooth
commutative group, the identity
\(V_{H/S}F_{H/S}=[p]_H\) determines \(V_{H/S}\) uniquely.
\end{corollary}

\begin{proof}
Relative Frobenius of a smooth \(S\)-scheme is finite locally
free and surjective. Étale locally this is the coordinate map
on affine space, whose monomial basis has exponents from zero
to \(p-1\); the assertion then descends from étale charts.
It is consequently an epimorphism of fppf sheaves, so it can
be cancelled on the right. Existence and both typed identities
are supplied by Theorem~\ref{thm:ch04-verschiebung}.
\end{proof}

\subsection{Completion of the finite Dieudonn\'e dictionary}
\sourceplace{129}{41--50}

Let \(k\) be a perfect field of characteristic \(p>0\), put
\(W=W(k)\), and write \(\sigma\) for Witt Frobenius. The
classical contravariant module of a finite commutative
\emph{\(p\)-group} is denoted by \(M(G)\). Its \(F\) and
\(V\) are respectively \(\sigma\)- and
\(\sigma^{-1}\)-semilinear, and \(FV=VF=p\).
The category is the finite-length \(W\)-module category with
these operators. The \(V\)-nilpotent part is the covector
construction of Corollary~\ref{cor:ch04-fq-quasi-inverse}; the
full classical anti-equivalence, including the multiplicative
part, is \citet[III, \S7, Th.~(a)--(b), p.~69]{TomeACh04Demazure1972}.

\begin{lemma}[Finite-length Fitting decomposition]
\label{lem:ch04-fc-v-fitting}
Every such finite-length module has a unique functorial
decomposition
\[
 M=M_{V\text{-nil}}\oplus M_{V\text{-inv}},
 \qquad
 M_{V\text{-nil}}=\ker V^N,\quad
 M_{V\text{-inv}}=\operatorname{im}V^N
\]
for sufficiently large \(N\). Both summands are stable under
\(F\) and \(V\); the indicated restrictions of \(V\) are
nilpotent and bijective.
\end{lemma}

\begin{proof}
The kernels and images are \(W\)-submodules because \(\sigma\)
is an automorphism. Their chains stabilize by finite length.
On the stable image, \(V\) is surjective, hence bijective by
the length formula applied after the scalar twist. This makes
the intersection of the stable image and stable kernel zero;
their lengths sum to \(\operatorname{length}_W M\). The
identity \(FV=VF\) preserves both summands. Every morphism
commuting with \(V\) preserves them, and any nilpotent/invertible
decomposition has precisely this kernel and image. This proves
the remaining assertions. This is the finite-length argument
also used in \cite[III, \S7, p.~69]{TomeACh04Demazure1972}.
\end{proof}

\begin{theorem}[Scalar extension, rank, and the finite torsion dual]
\label{thm:ch04-fc-finite-module-complements}
Let \(G\) be a finite commutative \(p\)-group over \(k\).
For every perfect extension \(L/k\) there is a functorial
isomorphism, compatible with \(F,V\),
\begin{equation}
 M(G_L)\simeq W(L)\otimes_{W(k)}M(G).
 \label{eq:ch04-fc-perfect-base-extension}
\end{equation}
One has
\begin{equation}
 \operatorname{rk}G=p^{\operatorname{length}_{W(k)}M(G)}.
 \label{eq:ch04-fc-rank-length}
\end{equation}
Set \(K_0=W[1/p]\). There is a functorial isomorphism
\begin{equation}
 M(G^D)\simeq M(G)^\dagger,
 \qquad M^\dagger=\Hom_W(M,K_0/W),
 \label{eq:ch04-fc-torsion-dual}
\end{equation}
where the operations on the right are
\begin{equation}
 (F\phi)(x)=\sigma\bigl(\phi(Vx)\bigr),\qquad
 (V\phi)(x)=\sigma^{-1}\bigl(\phi(Fx)\bigr).
 \label{eq:ch04-fc-torsion-adjoints}
\end{equation}
\end{theorem}

These are the classical assertions in
\citet[III, \S7, Th.~(c)--(e), p.~69]{TomeACh04Demazure1972};
the torsion dual and its operators are defined in III, \S6,
p.~66. In particular \(L\) is a perfect extension, the group
is \(p\)-primary, and the dualizing target is \(K_0/W\).
These hypotheses are part of the quoted theorem.

\paragraph{Two checks on the formulas.}
After extending to an algebraic closure, a composition series
has factors \(\alpha_p,\mu_p,\ZZ/p\), each of rank \(p\)
and module length one. Exactness, multiplicativity of rank and
additivity of length give \eqref{eq:ch04-fc-rank-length}.
For \eqref{eq:ch04-fc-torsion-adjoints}, the inverse
semilinearity of \(V\) cancels the outer \(\sigma\), so
\(F\phi\) is \(W\)-linear in \(x\); the other formula
has the same property. As operations on \(\phi\) their
semilinearities are the required ones. Substitution gives
\(FV\phi=VF\phi=p\phi\). Thus the finite torsion dual
has the same adjoint formulas as
Proposition~\ref{prop:ch04-integral-adjoints}, with its proper
dualizing target. The module \(\Hom_W(M,W)\) would be zero
for a finite-length torsion module and is not this dual.

\begin{corollary}[The forward vanishing]
\label{cor:ch04-fc-forward-vanishing}
Over any scheme, a homomorphism from a finite locally free
group with geometrically connected fibers to a finite étale
group is zero. In particular this applies to an infinitesimal
group, including a finite multiplicative \(p\)-group in
characteristic \(p\). Over the perfect field \(k\), the
corresponding contravariant module assertion is the vanishing
of a morphism from an \(F\)-bijective module to an
\(F\)-nilpotent module. Equivalently for the finite étale and
multiplicative modules, a morphism from a \(V\)-nilpotent
module to a \(V\)-bijective module is zero.
\end{corollary}

\begin{proof}
The equalizer of the homomorphism and the zero homomorphism
is an open and closed subgroup of the source, because the
target is finite étale. In each geometric fiber connectedness
puts the whole image at the identity. The equalizer therefore
contains every point and is the whole source. For the module
assertion, if \(uF=Fu\) and \(F^N\) vanishes on the target,
then \(uF^N=0\); bijectivity of \(F^N\) on the source
implies \(u=0\). The finite classification translates this
in the stated contravariant direction. For \(V\), the equality
\(V^Nu=uV^N=0\) and bijectivity on the target give the same
conclusion.
\end{proof}

The operator argument also applies in a category of crystals
with the specified Frobenius pullback \(\Phi\). Explicitly,
write \(F_X^{[N]}:\Phi^NX\to X\). If
\(u:X\to Y\) commutes with \(F\), then
\[
 uF_X^{[N]}=F_Y^{[N]}\Phi^N(u).
\]
An invertible left source operator and a zero right target
operator force \(u=0\). For \(V_X^{[N]}:X\to\Phi^NX\),
use \(V_Y^{[N]}u=\Phi^N(u)V_X^{[N]}\): nilpotence on the
source and invertibility on the target give the same result.
This assertion only needs the specified operators and their
compatibility; it does not assert an all-base classification
of the crystal category.

The reverse direction over a nonreduced base is not asserted
here. Nor does an elementwise nilpotent operator on an
unrestricted infinite target supply the single exponent used
in the last proof; the infinite coefficient examples of
Section~\ref{sec:ch04-coefficient-duality} keep that distinction.

\subsection{The complete finite-length-quotient form of Fitting}

\begin{proposition}[Compatible finite-length projectors]
\label{prop:ch04-fc-complete-fitting}
Let \(R\) be a ring with automorphism \(\sigma\), and let
\(M\) be a topological \(R\)-module with continuous
\(\sigma\)-semilinear endomorphism \(F\). Suppose that a
basis of open neighborhoods of zero consists of \(F\)-stable
submodules \(U_i\), that every \(M_i=M/U_i\) has finite
length, and that
\[
 M\xrightarrow{\sim}\varprojlim_iM_i
\]
is a topological isomorphism. Then there is a canonical
topological decomposition into closed submodules
\begin{equation}
 M=M_{\mathrm{nil}}\times M_{\mathrm{inv}}.
 \label{eq:ch04-fc-complete-fitting}
\end{equation}
The operator \(F\) on \(M_{\mathrm{inv}}\) is a continuous
automorphism with continuous inverse. For each \(i\), some
integer \(N_i\) satisfies
\[
 F^{N_i}(M_{\mathrm{nil}})\subseteq U_i.
\]
The factors have the intrinsic descriptions
\[
 M_{\mathrm{nil}}=\{m:F^nm\longrightarrow0\},\qquad
 M_{\mathrm{inv}}=\bigcap_{n\geq0}F^nM.
\]
\end{proposition}

\begin{proof}
Lemma~\ref{lem:ch04-fc-v-fitting} uses only finite length
and semilinearity relative to a ring automorphism. Twisting
preserves length. Write its canonical
decomposition of \(M_i\) as \(N_i'\oplus I_i\), with
\(F\) nilpotent on \(N_i'\) and invertible on \(I_i\).
Functoriality makes the complementary projectors commute with
all transition maps. Their inverse limits are continuous
complementary idempotents of \(M\), giving the stated
topological product with factors \(\varprojlim_iN_i'\) and
\(\varprojlim_iI_i\). The inverse operators on the \(I_i\)
are compatible, so their inverse limit is the continuous inverse
on the second factor. Nilpotence on each \(N_i'\) supplies
the integer \(N_i\).

If \(F^nm\to0\), the projection of \(m\) to every
invertible factor \(I_i\) is zero, since an invertible operator
on a discrete module cannot carry a nonzero element eventually
to zero. This proves the first intrinsic formula. The projection
of an element of \(\bigcap_nF^nM\) belongs to the stable
image \(I_i\) for every \(i\), giving one inclusion in the
second formula. The other follows from invertibility on
\(\varprojlim_iI_i\). These formulas also prove uniqueness.
\end{proof}

The finite-length quotient condition differs from requiring
only Artinian quotients. In the terminology of
\citet[I, \S3.4, p.~27; II, \S4.5, p.~93]{TomeACh04Fontaine1977},
the former is the profinite condition, with the additional
\(F\)-stable neighborhood basis. The following example tests
the larger pro-Artinian formulation in III, \S1.7,
Proposition~1.3 and Lemma~1.4, pp.~130--131.

\begin{example}[An Artinian module with overlapping factors]
\label{ex:ch04-fc-prufer-obstruction}
Take
\[
 R=W(\FF_p)=\ZZ_p,\qquad
 M=\QQ_p/\ZZ_p,\qquad F=p,\quad V=1,
\]
with the discrete topology. The operators satisfy \(FV=VF=p\).
Every proper \(\ZZ_p\)-submodule is a finite cyclic layer:
unbounded orders would force it to contain the unique subgroup
of each order \(p^n\), hence all of \(M\). Thus \(M\) is
Artinian. The \(\ZZ_p\)-action is continuous, since each
element is annihilated by an open ideal \(p^n\ZZ_p\); the
discrete topology is complete and separated, and zero is an
open \(F\)-stable submodule. Hence this is also a discrete
\(\ZZ_p[F]\)-pro-Artinian Dieudonn\'e module in the cited
definitions.

Multiplication by \(p\) is surjective, but has a nonzero
kernel. Moreover
\[
 \{m:F^nm\longrightarrow0\}=M
   =\bigcap_{n\geq0}F^nM.
\]
The two proposed factors therefore do not form a direct sum.
There is also no splitting into a uniformly nilpotent factor
and an invertible factor: surjectivity would hold on both
factors, forcing a nilpotent factor to be zero, while \(F\)
on \(M\) is not injective. This is the obstruction to using
Artinianity alone to stabilize both kernels and images.

Every finite-length quotient of \(M\) is zero, because \(M\)
is \(p\)-divisible. Thus this example does not satisfy the
separated finite-length-quotient hypothesis of
Proposition~\ref{prop:ch04-fc-complete-fitting}.
\end{example}

\subsection{A leading cochain that does not lift to a primitive}

\begin{example}[The augmentation filtration on \(\mu_{p^2}\)]
\label{ex:ch04-fc-graded-primitives}
Over \(k=\FF_p\), let \(G=\mu_{p^2}\), with
\[
 A=k[t]/(t^{p^2}-1)=k[u]/(u^{p^2}),\qquad u=t-1.
\]
Give the additive Hochschild cochain complex
\(C^\bullet(G,\widehat{\GG}_a)\), with trivial coefficient
action, its decreasing filtration by total augmentation degree.
Then
\begin{equation}
 \operatorname{gr}^p H^1(G,\widehat{\GG}_a)=0,
 \qquad
 0\ne[u^p]\in H^1\bigl(\operatorname{gr}^p
               C^\bullet(G,\widehat{\GG}_a)\bigr).
 \label{eq:ch04-fc-graded-primitives}
\end{equation}
This assertion includes \(p=2\).
\end{example}

\begin{proof}
The cochains are the nilpotent-valued regular maps on the
finite schemes \(G^q\); in positive degree their values lie
in the nilpotent total augmentation ideal. The first
cocycles are exactly the primitive elements of \(A\), and
the degree-zero coboundary is zero. Write a primitive as
\(x=\sum_{j=0}^{p^2-1}a_jt^j\). In
\[
 \Delta(x)=x\otimes1+1\otimes x,
\]
comparison in the basis \(t^i\otimes t^j\) gives \(a_j=0\)
for every \(j>0\), from the coefficient at \((j,j)\).
The coefficient at \((0,0)\) gives \(a_0=2a_0\), hence
\(a_0=0\) as well. Therefore \(H^1(G,\widehat{\GG}_a)=0\).

On the other hand,
\[
 \Delta(u)=u\otimes1+1\otimes u+u\otimes u,
 \qquad
 \delta(u^p)=-u^p\otimes u^p.
\]
The last term has total degree \(2p\), so vanishes in
\(\operatorname{gr}^pC^2\). The element \(u^p\) is
nonzero in \(\operatorname{gr}^pC^1\), because \(p<p^2\),
and cannot be a boundary. This proves
\eqref{eq:ch04-fc-graded-primitives}.
\end{proof}

The definition of the cohomology used here is
\cite[I, \S10.2, p.~64]{TomeACh04Fontaine1977}. On p.~68,
\S10.5 defines its graded cohomology as the associated graded
of the actual cohomology; the proof of Proposition~10.5(ii)
on p.~69 passes instead to the associated graded cochain
complex. The displayed example distinguishes these operations
in the literal finite connected case with coordinate exponent
two. Its leading cocycle does not lift to a genuine primitive.
The calculation of cohomology inside the graded complex is
therefore not, by itself, a calculation of the graded
cohomology of the original complex.

\subsection{What the unenriched co-Lie complex forgets}
\sourceplace{8}{12, 16, 18}

\begin{remark}[The remaining formulation boundary]
\label{rem:ch04-fc-colie-boundary}
Over a field of characteristic \(p\), the identity-point
cotangent complexes of \(\alpha_p\) and \(\mu_p\), without
additional group operations, are both
\[
 [\,k\xrightarrow{0}k\,]
 \quad\text{in degrees }-1,0.
\]
Indeed their pointed coordinate algebras are both
\(k[x]/(x^p)\), using \(x=t-1\) for \(\mu_p\), and
the differential of the defining relation is zero. Their
restricted Lie powers are different: zero for \(\alpha_p\)
and the identity on the standard generator for \(\mu_p\),
as in Example~\ref{ex:ch04-alpha-mu}. The ordinary height-one
classification is therefore the restricted-Lie classification
of Theorem~\ref{thm:ch04-height-one-correspondence}.

The manuscript also asks for a classification by enriched
derived co-Lie data with Frobenius, Verschiebung and the maps
denoted there by \(\alpha,\beta\). The cited leaves do not
fully specify that category or all its morphism compatibilities.
The ordinary theorem and the perfect-field computation in
Proposition~\ref{prop:ch04-colie-dieudonne} do not identify
that unspecified enriched target. That comparison remains a
formulation question, rather than a second assertion of the
ordinary height-one equivalence.
\end{remark}

%% file: chapters/ch04_witt_covectors.tex
\section{Witt covectors and scalar operators}
\label{sec:ch04-witt-covectors}

Witt covectors provide the coefficient object used in the Dieudonn\'e
construction.  The essential feature is a Frobenius twist that varies with
the length of a Witt vector.  This twist makes the scalar action compatible
with the length-increasing shift.  We construct that action explicitly and
distinguish its uniqueness under the prescribed finite-level formula from
uniqueness inferred only from rational points.  The latter assertion fails
over finite fields.  A second distinction concerns ghost coordinates:
their universal integral construction does not make them faithful on
arbitrary characteristic-$p$ schemes.

\sourceplace{129}{3--11, 17--25; earlier draft 80--81}

Fix a prime $p$.  We use the source's one-based coordinates and write
\[
 w_i(x)=\sum_{j=1}^{i}p^{j-1}x_j^{p^{i-j}}
 \qquad(1\leq i\leq n).
\]

\subsection{The classical construction and the scope of ghost tests}

\begin{theorem}[Integral Witt schemes]
\label{thm:ch04-witt-schemes}
There is a unique ring-scheme structure on
$W_n=\Affine^n_{\ZZ}$ for which every
$w_i:W_n\to\Affine^1_{\ZZ}$ is a ring
homomorphism.  Its operations are integral polynomials.  Truncation
$R_n:W_{n+1}\to W_n$ is a ring homomorphism, and
$W=\varprojlim_n W_n$ is the corresponding ring scheme of infinite
$p$-typical Witt vectors.
\end{theorem}

This is the classical Witt construction; see
\citet[Lemma~1 and Proposition~2, pp.~1--3]{TomeACh04HesselholtWitt},
specialized to the truncation set $\{1,p,\ldots,p^{n-1}\}$, and
\citet[II\S6, Theorems~6--7, pp.~40--42]{TomeACh04SerreLocalFields}.
The proof first constructs integral operation polynomials using Dwork's
divisibility criterion, then tests the ring identities in a polynomial
ring over $\ZZ$, where the ghosts are injective.  The resulting polynomial
identities survive every base change.  The injectivity itself need not
survive.

\input{his/ch04-witt-ghost-test.tex}

\begin{lemma}[A valid ghost-detection criterion]
\label{lem:ch04-ghost-detection-flat}
Let $Y$ be a $\ZZ$-scheme on which multiplication by $p$ is injective on
$\OO_Y$.  Two morphisms $Y\to W_n$ with the same ghost components are
equal.  Consequently, for a group or ring scheme $X$ flat over $\ZZ$, a
scheme morphism $X\to W_n$ is a group or ring homomorphism if its ghost
components are homomorphisms of the corresponding kind.
\end{lemma}

\begin{proof}
The first ghost component is the first coordinate.  If the first $i-1$
coordinates of two maps agree, equality of their $i$th ghosts gives
$p^{i-1}(x_i-y_i)=0$.  Cancellation proves equality of the $i$th
coordinates.  This argument applies on every open set of $Y$.

For the second assertion, compare the two maps from $X\times_{\ZZ}X$
that express preservation of addition, and, for rings, of multiplication.
This product is flat over $\ZZ$, so the first assertion applies.  Identity
and unit sections are compared over $\Spec\ZZ$.  These comparisons prove
all the required homomorphism identities.
\end{proof}

\begin{counterexample}[Ghost tests on a characteristic-$p$ source]
\label{cex:ch04-ghost-detection}
For every prime $p$, the Teichm\"uller morphism
\[
 f:\Affine^1_{\FF_p}\longrightarrow (W_2)_{\FF_p},
 \qquad t\longmapsto(t,0),
\]
has ring-homomorphism ghost components and is not additive.
\end{counterexample}

\begin{proof}
The ghost components $t$ and $t^p$ are unital ring homomorphisms over
$\FF_p$.  The second coordinate of
$f(t)+f(s)$, however, is the reduction modulo $p$ of the integral
polynomial
\[
 -\frac{(t+s)^p-t^p-s^p}{p}.
\]
Its coefficient of $t^{p-1}s$ is $-1$, whereas the second coordinate of
$f(t+s)$ is zero.  The two scheme morphisms differ.  Appending zero
coordinates gives the same obstruction for every $n\geq2$.
\end{proof}

The failure can also be realized by a ring scheme over $\ZZ$ itself.
Let $X$ represent the square-zero extension
\[
 X(A)=W_2(A)\oplus A[p],\qquad
 (a,t)(b,s)=(ab,w_1(a)s+w_1(b)t).
\]
Addition is the direct-sum addition and the unit is $(1,0)$.  This is
represented by $\Spec\ZZ[a_1,a_2,t]/(pt)$.  Define
\[
 f(a,t)=a+(0,t^{p+1}).
\]
Its ghosts equal those of the ring projection $X\to W_2$, since
$pt^{p+1}=0$.  Nevertheless, on the square-zero summand, its
additivity defect has second coordinate
\[
 (t+s)^{p+1}-t^{p+1}-s^{p+1}
       =t^ps+ts^p\ne0
       \quad\text{in }\FF_p[t,s].
\]
Thus the unrestricted assertion also fails if interpreted solely in
the category of ring schemes over $\ZZ$, before any change of base.

Thus the unrestricted ghost criterion in both typescripts is false.
Lemma~\ref{lem:ch04-ghost-detection-flat} supplies a sufficient hypothesis;
it does not assert that this hypothesis is necessary.  Truncation in
Theorem~\ref{thm:ch04-witt-schemes} remains valid because its defining
identities are proved over the universal integral polynomial ring.

\subsection{Shifts, Frobenius and an integral coordinate correction}
\label{subsec:ch04-witt-operators}

Keep the length-preserving and length-increasing shifts separate:
\begin{align*}
 V_n(x_1,\ldots,x_n)&=(0,x_1,\ldots,x_{n-1}),\\
 T_n(x_1,\ldots,x_n)&=(0,x_1,\ldots,x_n).
\end{align*}
Both are additive, and
$R_nT_n=V_n$, $T_nR_n=V_{n+1}$.
Their ghost formulas are $w_1(T_nx)=0$ and
$w_i(T_nx)=p\,w_{i-1}(x)$ for $i\geq2$.
These are the usual Verschiebung formulas; see
\citet[Lemma~3, p.~3]{TomeACh04HesselholtWitt} and
\citet[II\S6, pp.~42--43]{TomeACh04SerreLocalFields}.

In this section
\[
 F_n(x_1,\ldots,x_n)=(x_1^p,\ldots,x_n^p)
\]
denotes coordinate Frobenius.  It is a ring homomorphism in
characteristic $p$ and commutes with $R$ and $T$; it is not the integral
Witt Frobenius over $\ZZ$.  Already on $W_1$, its failure of additivity
over $\ZZ$ is $(x+y)^p\ne x^p+y^p$.  The characteristic-$p$ operator
identities are
\begin{equation}
\label{eq:ch04-witt-fv}
 F_nV_n=V_nF_n=[p].
\end{equation}
See \citet[II\S6, pp.~43--44]{TomeACh04SerreLocalFields}; the agreement
with coordinate Frobenius in this characteristic is also
\citet[Lemma~8, p.~6]{TomeACh04HesselholtWitt}.

The source proves \eqref{eq:ch04-witt-fv} by an integral calculation.  Its
second coordinate contains an exponent omission repeated in scans~6
and 020.  Here is the calculation with that exponent retained.

\begin{computation}[The integral difference]
\label{comp:ch04-witt-integral-coordinate}
In the universal integral Witt ring put
$h=[p]x-V_nF_n(x)$, using Witt subtraction.  Then
\[
 w_i(h)=p^i x_i,\qquad
 h_1=px_1,\qquad
 h_2=px_2-p^{p-1}x_1^p.
\]
Every coordinate $h_i$ is divisible by $p$ as an integral polynomial.
\end{computation}

\begin{proof}
In $p\,w_i(x)-w_i(V_nF_n(x))$, all terms except $p^i x_i$
cancel.  The first two ghost equations therefore give
\[
 h_1=px_1,\qquad h_1^p+ph_2=p^2x_2,
\]
which proves the displayed formula for $h_2$.  Suppose $p$ divides every
$h_j$ with $j<i$.  The $i$th ghost equation reads
\[
 p^{i-1}h_i=p^i x_i-
       \sum_{j<i}p^{j-1}h_j^{p^{i-j}}.
\]
Each term in the sum is divisible by $p^i$, because
$j-1+p^{i-j}\geq i$.  Cancellation in the integral polynomial ring
shows that $p$ divides $h_i$.  Reduction modulo $p$ recovers
$[p]=VF$; the coordinate definitions give $FV=VF$.
\end{proof}

The corrected expression is
$h_2=p(x_2-p^{p-2}x_1^p)$, not the source's
$p(x_2-p^{p-2}x_1)$.  For $p=2$, $x_1=2$, $x_2=0$, the two expressions
give $-8$ and $-4$, respectively.  A test performed only modulo $p$
would conceal this integral error.

\subsection{Two direct systems and their perfect values}

Define the ind-group
\[
 C=\varinjlim_n(W_n,T_n)
\]
over $\ZZ$.  Reversing each finite coordinate list turns $T_n$ into the
inclusion that appends a zero.  Thus the underlying ind-scheme is
finite-support affine space.  This identifies underlying schemes, not
their addition laws: in characteristic $p$, the point $(1,0)\in W_2$
has $p(1,0)=(0,1)\ne0$.

Over $\FF_p$ also put
\[
 C'=\varinjlim_n(W_n,T_nF_n).
\]
Here $C'$ denotes the filtered-colimit group functor, or equivalently
the displayed object in the category of filtered diagrams.  The
$TF$ presentation is not a presentation by closed immersions.

\begin{proposition}[Comparison on perfect rings]
\label{prop:ch04-covector-comparison}
The maps $u_n=F_n^{n-1}$ define $u:C_{\FF_p}\to C'$.  For every perfect
$\FF_p$-algebra $A$, the map $u(A)$ is an isomorphism.  This conclusion
does not extend to arbitrary $\FF_p$-algebras.
\end{proposition}

\begin{proof}
The required transition identity is
\[
 F_{n+1}^{n}T_n=(T_nF_n)F_n^{n-1},
\]
which follows from $FT=TF$.  On a perfect ring, every $F_n$ is
bijective, and the compatible inverses of $u_n$ are $F_n^{1-n}$.

For the failure on nonperfect rings, take $A=\FF_p[e]/(e^2)$.  The
nonzero class of $e\in W_1(A)$ remains nonzero in $C(A)$, since all
$T_n$ are injective.  Its image in $C'(A)$ is killed by the first
$TF$ transition, because $e^p=0$.  Thus $u(A)$ is not injective.
\end{proof}

The length-changing map $T_nF_n$ should not be written as an
endomorphism $[p]$ of $W_n$.  The precise identity is
\[
 T_nF_nR_n=[p]\quad\hbox{on }(W_{n+1})_{\FF_p}.
\]
Over $\ZZ$, $T_1F_1$ is not additive, because $T_1$ is injective and
$F_1$ is not additive.  Consequently the displayed $TF$ system does
not inherit its group structure from the integral Witt groups.  No
assertion about every conceivable group law on its underlying functor
is needed.

\subsection{Perfect coefficients and the scalar action}

\begin{theorem}[Strict Witt rings and the residue marking]
\label{thm:ch04-strict-witt-ring}
If $k$ is a perfect $\FF_p$-algebra, $W(k)$ is $p$-torsion-free and
$p$-adically separated and complete, with
$W(k)/p^nW(k)\simeq W_n(k)$.  It is the
unique such strict $p$-ring with its specified residue identification
$W(k)/pW(k)\simeq k$; isomorphisms are required to respect that
identification.  If $k$ is a field, $W(k)$ is a complete discrete
valuation ring, with uniformizer $p$ and fraction field $W(k)[1/p]$.
\end{theorem}

See \citet[II\S5, Theorem~3, p.~36, Proposition~10 and Theorem~5,
pp.~38--39; II\S6, Theorem~8, p.~43]{TomeACh04SerreLocalFields}.
A modern formulation for perfect rings is
\citet[Lemmas~3.3.2 and 3.3.5, Proposition~3.3.6]{TomeACh02KedlayaWitt}.
Serre explicitly includes the residue-identification diagram in the
meaning of uniqueness.  The source's shorter uniqueness sentence is
read in that sense.  Without the marking, Witt Frobenius on
$W(\FF_{p^2})$ is a nonidentity automorphism.  The field hypothesis in
the valuation assertion also matters: $W(\FF_p\times\FF_p)$ is
$\ZZ_p\times\ZZ_p$, which is not a domain.

Now suppose $k$ is a perfect field and write
$\mathcal W=W(k)$, $K=\mathcal W[1/p]$, and $\sigma=F$ on
$\mathcal W$.  There is a direct-limit identification
\begin{equation}
\label{eq:ch04-covector-denominators}
 \varinjlim_n(\mathcal W/p^n\mathcal W,p)
   \xrightarrow{\ \sim\ }K/\mathcal W,
 \qquad a\bmod p^n\longmapsto a/p^n\bmod\mathcal W.
\end{equation}
The map at each stage is injective; its transition is compatible with
the displayed fraction, and every element on the right has such a
denominator.  Under $\mathcal W/p^n\mathcal W=W_n(k)$ the transition
is $T_nF_n$.  Proposition~\ref{prop:ch04-covector-comparison} therefore
identifies $C(k)$ with $K/\mathcal W$ by
\begin{equation}
\label{eq:ch04-covector-field-identification}
 x\in W_n(k)\longmapsto
 \frac{\sigma^{n-1}(\widetilde x)}{p^n}\pmod{\mathcal W},
\end{equation}
where $\widetilde x\in\mathcal W$ is any lift.

\input{his/ch04-witt-scalar-uniqueness.tex}

\begin{proposition}[The prescribed scalar action]
\label{prop:ch04-covector-scalar-action}
For a perfect $\FF_p$-algebra $k$, each $\lambda\in W(k)$ acts on
$C_k$ by an additive ind-scheme endomorphism.  On the stage $W_n(A)$,
for every $k$-algebra $A$, its action is
\begin{equation}
\label{eq:ch04-covector-twisted-scalar}
 \rho_n(\lambda)x=\pi_n\bigl(\sigma^{1-n}(\lambda)\bigr)x,
 \qquad \pi_n:W(k)\longrightarrow W_n(k).
\end{equation}
These maps form a unital $W(k)$-module action, functorial in perfect
$k$.  They are uniquely determined by the stated formula at every
finite stage.  When $k$ is a field, the action on $C(k)$ is ordinary
scalar multiplication under
\eqref{eq:ch04-covector-field-identification}.
\end{proposition}

\begin{proof}
Every finite-level map in
\eqref{eq:ch04-covector-twisted-scalar} is multiplication by a fixed
Witt vector, hence is an additive morphism of $k$-schemes.  The
Verschiebung projection formula is
\[
 a\,T_n(x)=T_n\bigl(F_nR_n(a)\,x\bigr),
 \qquad a\in W_{n+1}(A),\quad x\in W_n(A).
\]
It is the $p$-typical characteristic-$p$ specialization of
\citet[Lemma~5(iii), p.~4]{TomeACh04HesselholtWitt}.
Take $a$ to be the truncation of $\sigma^{-n}(\lambda)$.
Its image under $F_nR_n$ is the truncation of
$\sigma^{1-n}(\lambda)$.  This proves
\[
 \rho_{n+1}(\lambda)T_n=T_n\rho_n(\lambda).
\]
Addition, multiplication and the unit in $W(k)$ satisfy the action
axioms at every stage, so the maps descend to $C_k$.  A morphism with
these restrictions is determined on the filtered union; this is the
asserted uniqueness.  All formulas commute with maps of perfect base
rings.  Finally, applying $\sigma^{n-1}$ to the scalar at level $n$
turns it into $\lambda$, which proves the assertion about
\eqref{eq:ch04-covector-field-identification}.
\end{proof}

This gives an action of the constant coefficient ring $W(k)$.  The
formulas do not assert an action of the varying ring scheme $W_k$.
For a perfect ring $A$, the same argument gives
\[
 C(A)\simeq W(A)[1/p]/W(A).
\]
This expression uses localization at $p$; it does not call
$W(A)[1/p]$ a fraction field.

\begin{counterexample}[Rational points do not determine the action]
\label{cex:ch04-covector-point-uniqueness}
For $k=\FF_{p^2}$ there are two different $W(k)$-module actions on
$C_k$ by additive ind-scheme endomorphisms whose actions on $C(k)$
are identical.
\end{counterexample}

\begin{proof}
The operators $F$ and $V$ induce commuting additive endomorphisms of
$C_k$.  On $W_n$, $V^n=0$.  Consequently
\[
 N=V(F^2-1),\qquad g=1+N
\]
defines an ind-group automorphism: on $W_n$ its inverse is
$\sum_{j=0}^{n-1}(-N)^j$.  These inverses agree under every $T_n$,
since the operators do.  On $C(k)$, $F^2=1$, so $g$ acts as the
identity.  If $\rho$ is the action of
Proposition~\ref{prop:ch04-covector-scalar-action}, then
\[
 \rho'(\lambda)=g\rho(\lambda)g^{-1}
\]
is another action with exactly the same effect on $C(k)$.

To see that the actions differ, put $q=p^2$, choose
$a\in k\setminus\FF_p$, and take the Teichm\"uller scalar
$\lambda=[a]$.  On $W_2$, with coordinates $(x,y)$, one has
\begin{align*}
 g(x,y)&=(x,y+x^q-x),\\
 \rho([a])(x,y)&=(a^{1/p}x,ay),\\
 \rho'([a])(x,y)&=
    \bigl(a^{1/p}x,\,ay+(a^{1/p}-a)(x^q-x)\bigr).
\end{align*}
For the first formula, $V(F^2-1)$ has first coordinate zero and second
coordinate $x^q-x$; adding a vector with first coordinate zero creates
no second-coordinate carry.  For the second, multiplication by
$[b]$ on $W_2$ is $(x,y)\mapsto(bx,b^p y)$, with $b=a^{1/p}$.
These two formulas give the third by conjugation.

The coefficient $a^{1/p}-a$ is nonzero.  Thus the two scalar maps
are different polynomial morphisms, although $x^q-x$ vanishes for
every $x\in k$.  For a concrete nonreduced point, take
$p=2$, $k=\FF_4$, $a^2+a+1=0$, and $A=k[e]/(e^2)$.
At $(e,0)$ the two second coordinates are $0$ and $e$.
The inclusion of $W_2$ in $C$ preserves this difference.
\end{proof}

The explicit formula in
Proposition~\ref{prop:ch04-covector-scalar-action} therefore gives the
valid uniqueness statement.  The stronger claim that the transported
$k$-point action alone determines its ind-scheme extension is false
when perfect finite fields are allowed.  Over an infinite field,
equality on $k$-points does determine morphisms from each affine stage
to a common finite target, by polynomial density; that observation
does not justify the assertion for all perfect fields.

The earlier handwritten draft, scans~80--81, separately replaces
``perfect field'' by ``perfect ring'' for the comparison on points,
then returns to a perfect field for the valuation-ring paragraph.
These are the two scopes retained above.  Its uncertain transition
label and incomplete final sentence do not supply a further
uniqueness assertion or an additional continuation of the argument.

%% file: chapters/ch04_witt_ext.tex
\section{Local extensions by Witt covectors}
\label{sec:ch04-witt-ext}

The methods used here are symmetric polynomial cocycles, the long exact
sequence of sheaf Ext, and Gabriel's correspondence between height-one
group schemes and restricted Lie algebras.  The last method supplies a
direct local splitting argument over an arbitrary characteristic-$p$
base.  Every statement below includes $p=2$.

Write $W_n$ for the $p$-typical Witt group with $n$ coordinates, and put
\[
 T:W_n\longrightarrow W_{n+1},\qquad
 (x_0,\ldots,x_{n-1})\longmapsto(0,x_0,\ldots,x_{n-1}),
 \qquad CW=\varinjlim_T W_n.
\]
Here $T$ denotes the length-increasing transition.  We reserve $V_G$ for
the geometric Verschiebung $G^{(p)}\to G$.  The covector sheaf in this
section is used as an additive sheaf; no perfectness or choice of Witt
scalar normalization is needed.  Put $r:W_n\to W_1=\GG_a$ for the first
coordinate.  Thus
\begin{equation}
 0\longrightarrow W_{n-1}\xrightarrow{T}W_n
   \xrightarrow{r}\GG_a\longrightarrow0
 \label{eq:ch04-we-witt-length}
\end{equation}
is exact for the fppf topology.

All Ext groups are formed in the category of abelian fppf sheaves,
including extensions whose middle term is not killed by $p$.  We write
$\mathcal E^i_S(G,H)$ for the fppf sheaf associated to
$U\mapsto\operatorname{Ext}^i_{U_{\mathrm{fppf}}}(G_U,H_U)$.
Its vanishing means that every extension splits locally on the base.
The unadorned $\operatorname{Ext}^1_{S_{\mathrm{fppf}}}(G,H)$ is the
global group and can be nonzero when $\mathcal E^1_S(G,H)=0$.

\sourceplace{6}{59--60}
The manuscript first studies extensions of subgroups of $\GG_a$ by
$W_n$, then deduces the local vanishing for $CW$.  Its Proposition~4(b)
applies this to finite radicial unipotent groups over a field explicitly
allowed to be imperfect.  The preceding part~(a), asserting smoothness
of a Hom scheme, is deleted; the ensuing paragraph on a Dieudonn\'e
module is deleted with it.  These documentary statuses are retained.
The local Ext assertion, the failure of global vanishing, and the
failure of the stated Hom smoothness have separate proofs below.

\subsection{Finite length and the additive-group argument}

\begin{lemma}[Affine torsors and finite length]
\label{lem:ch04-we-finite-length}
If $X$ is an affine scheme of characteristic $p$, then
$H^1_{\mathrm{fppf}}(X,CW)=0$.
If $G$ is an affine group scheme over an affine characteristic-$p$ base,
every extension of $G$ by $CW$ is the pushout of an extension of $G$ by
some $W_n$.
\end{lemma}

\begin{proof}
First, a section of $CW$ on an affine scheme has finite Witt length.
Indeed, locally it is represented in some $W_n$; a finite affine fppf
cover suffices because the target is quasi-compact and the images of
flat morphisms locally of finite presentation are open.  Choose a common
$n$ on this finite cover.  The transitions are monomorphisms, so the
local representatives agree already in $W_n$ and descend there.

The fppf cohomology of $\GG_a$ on an affine scheme vanishes in positive
degree: use quasi-coherent comparison
\citep[Th.~59.22.4, Tag~03P2]{TomeACh04DegreeOneQCoh}
and affine vanishing
\citep[Lem.~30.2.2, Tag~01XB]{TomeACh04WittExtAffine}.
Induction in \eqref{eq:ch04-we-witt-length} gives
$H^1(X,W_n)=0$.  A $CW$-torsor is trivialized by a finite affine fppf
cover $U\to X$.  Its cocycle on the affine scheme $U\times_XU$ belongs
to some $W_n$.  Injectivity of the transitions makes its cocycle identity
an identity in that $W_n$, so the torsor comes from a trivial $W_n$-torsor.

For the second assertion, the underlying $CW$-torsor of the extension
on $G$ is trivial by the first assertion.  Choose a section which is
zero at the identity.  Its group law is given by a normalized symmetric
two-cocycle in $CW(G\times G)$.  This section belongs to one $W_n$;
its associativity, symmetry, and identity equations already hold there.
It therefore defines the required extension on the scheme $W_n\times G$.
This proves finite-length descent directly, without commuting a derived
Ext functor with an arbitrary filtered colimit.
\end{proof}

The elementary polynomial calculation underlying the manuscript is as
follows.  Put
\[
 C_p(X,Y)=\frac{(X+Y)^p-X^p-Y^p}{p}\in\ZZ[X,Y],
\]
and use the same symbol for its reduction modulo $p$.  The law on $W_2$
is
\begin{equation}
 (x_0,x_1)+(y_0,y_1)
  =(x_0+y_0,\,x_1+y_1-C_p(x_0,y_0)).
 \label{eq:ch04-we-witt-carry}
\end{equation}

\begin{lemma}[Symmetric additive cocycles]
\label{lem:ch04-we-additive-cocycles}
For every $\FF_p$-algebra $R$, the global group
$\operatorname{Ext}^1_{R_{\mathrm{fppf}}}(\GG_a,\GG_a)$ is the free
$R$-module on the classes of
$-C_p(X^{p^j},Y^{p^j})$, $j\geq0$.
As a sheaf on the base it is generated, on the right under pullback by
endomorphisms of $\GG_a$, by the class $\epsilon_1$ of $W_2$.
\end{lemma}

The first assertion is the calculation cited in the manuscript as
\citet[II, \S3, no.~4.6]{TomeACh04WittExtDemazureGabrielLead}.
We have not checked that
passage; the proof here spells out the polynomial calculation and
the fppf passage from the left scalar action to right generation.
The latter passage matters over an imperfect field or a nonreduced base.

\begin{proof}
An extension is a trivial $\GG_a$-torsor on the affine line, so it is
described by a normalized symmetric polynomial cocycle $c(X,Y)$.
Set $a(X)=\partial_2c(X,0)$.  Differentiating the cocycle identity in
its last variable at zero gives
\begin{equation}
 \partial_Yc(X,Y)=a(X+Y)-a(Y).
 \label{eq:ch04-we-cocycle-derivative}
\end{equation}
Write $a(X)=\sum_i a_iX^i$, with $a_0=0$.
If $i\equiv p-1\pmod p$ and $i>p-1$, the coefficient of
$X^{i-p+1}Y^{p-1}$ on the right is $a_i$, since
$\binom{i}{p-1}\equiv1\pmod p$.  The same coefficient of a
$Y$-derivative is zero, so $a_i=0$.

For $p\nmid i+1$, subtract the coboundary of
$a_iX^{i+1}/(i+1)$.  For $i=p-1$, subtract $a_{p-1}C_p(X,Y)$.
Equation~\eqref{eq:ch04-we-cocycle-derivative} then gives
$\partial_Yc=0$, and symmetry gives $\partial_Xc=0$.
The remaining cocycle is uniquely $d(X^p,Y^p)$, with $d$ again a
normalized symmetric cocycle.  Repeat; the degree decreases at each
nonzero repetition.  This proves generation by the indicated classes.
They are independent: their total degrees are the distinct integers
$p^{j+1}$, whereas a coboundary in that degree is a scalar multiple of
$(X+Y)^{p^{j+1}}-X^{p^{j+1}}-Y^{p^{j+1}}=0$.

The additive polynomial $bX^{p^j}$ pulls $\epsilon_1$ back to
$b^p[-C_p(X^{p^j},Y^{p^j})]$.  Adjoin $p$th roots of the finitely
many coefficients of a class.  The resulting algebra is finite free
of positive rank, hence faithfully flat.  Additivity of pullback in
the endomorphism argument now writes the class as $P^*\epsilon_1$ for
one additive polynomial $P$.  This is the asserted right generation
by $\mathcal O_S[F]$, with $F\lambda=\lambda^pF$.
\end{proof}

We use one higher-Ext input in passing from $\GG_a$ to its subgroups:
\begin{equation}
 \mathcal E^2_S(\GG_a,\GG_a)=0
 \quad\text{for every characteristic-$p$ scheme }S.
 \label{eq:ch04-we-breen-ext-two}
\end{equation}
Over an affine base, the global vanishing is
\citet[Prop.~2, pp.~349--350]{TomeACh04WittExtBreen1975} for $p>2$;
the boundary $p=2$ is stated in the remark on p.~350.
These are Ext groups of abelian sheaves.  The groups calculated in the
category of $\FF_p$-module sheaves are different and are not substituted
here.  Applying the long exact sequence to
\eqref{eq:ch04-we-witt-length} gives, by induction,
$\mathcal E^2_S(\GG_a,W_n)=0$.

\begin{lemma}[The additive quotient polynomial]
\label{lem:ch04-we-additive-quotient}
If $H\subset\GG_{a,S}$ is a finite locally free closed subgroup,
then $\GG_a/H$ is Zariski locally isomorphic to $\GG_a$.
\end{lemma}

\begin{proof}
Work on an affine patch $\Spec R$ where $H$ has constant positive
rank $d$, and put $B=\mathcal O(H)=R[t]/I$.
Let $P(T)$ be the characteristic polynomial of multiplication by $t$
on the finite locally free module $B$.
Cayley--Hamilton gives a surjection $R[t]/(P)\to B$.
Both modules are locally free of rank $d$, so it is an isomorphism.
The identity section gives $P(0)=0$.

Since $H$ is a subgroup, $P(X+Y)$ vanishes in
$R[X,Y]/(P(X),P(Y))$.  The polynomial
$P(X+Y)-P(X)-P(Y)$ has degree less than $d$ in each variable.
The residue classes $X^iY^j$, $0\leq i,j<d$, are an $R$-basis
of this quotient, so that polynomial is zero.  Thus $P$ is additive.
The monic polynomial map $P:\GG_a\to\GG_a$ is finite free of
rank $d$, hence faithfully flat, with kernel $H$.  It represents
the required fppf quotient.
\end{proof}

\begin{proposition}[The additive-subgroup vanishing]
\label{prop:ch04-we-additive-subgroups}
Let $S$ have characteristic $p$.  Let $H=\GG_{a,S}$, or let
$H\subset\GG_{a,S}$ be a finite locally free closed subgroup.  Then
\begin{gather}
 r_*:\mathcal E^1_S(H,W_n)\xrightarrow{\sim}
          \mathcal E^1_S(H,\GG_a),
 \label{eq:ch04-we-first-coordinate-ext}\\
 T_*:\mathcal E^1_S(H,W_n)\longrightarrow
          \mathcal E^1_S(H,W_{n+1})\quad\text{is zero},
 \qquad \mathcal E^1_S(H,CW)=0.
 \label{eq:ch04-we-transition-ext}
\end{gather}
Moreover, restriction
$\mathcal E^1_S(\GG_a,W_n)\to\mathcal E^1_S(H,W_n)$ is an
epimorphism.  For $H=\GG_a$, the class $\epsilon_n$ of
$0\to W_n\xrightarrow{T}W_{n+1}\to\GG_a\to0$
generates on the right under additive-polynomial pullback.
\end{proposition}

\begin{proof}
First take $H=\GG_a$.  The case $n=1$ of right generation is
Lemma~\ref{lem:ch04-we-additive-cocycles}.  Assuming it for $n-1$,
the boundary map
\[
 \underline{\Hom}(\GG_a,\GG_a)
    \longrightarrow\mathcal E^1_S(\GG_a,W_{n-1})
\]
for \eqref{eq:ch04-we-witt-length} sends $P$ to
$P^*\epsilon_{n-1}$ and is an epimorphism.  Hence $T_*=0$ and
$r_*:\mathcal E^1_S(\GG_a,W_n)\to
\mathcal E^1_S(\GG_a,\GG_a)$ is a monomorphism.
Pushing $\epsilon_n$ out along $r$ gives $\epsilon_1$: the quotient
of $W_{n+1}$ by its last $n-1$ coordinates is $W_2$.
Thus $r_*$ contains a right generator in its image, is an isomorphism,
and right generation holds for $n$.  This argument uses no higher Ext.

For the finite subgroup case put $Q=\GG_a/H$, which is locally
$\GG_a$ by Lemma~\ref{lem:ch04-we-additive-quotient}.  The vanishing
$\mathcal E^2_S(Q,W_n)=0$ follows fppf locally from
\eqref{eq:ch04-we-breen-ext-two} and the Witt filtration.
The long exact sequence for $0\to H\to\GG_a\to Q\to0$
therefore makes restriction in degree one an epimorphism.
Consequently $T_*$ on $\mathcal E^1_S(H,W_n)$ is zero, by lifting
a local section to $\mathcal E^1_S(\GG_a,W_n)$.
Exactness of \eqref{eq:ch04-we-witt-length} now makes $r_*$ injective
for $H$.  It is surjective because a class for $(H,\GG_a)$ lifts
first to $(\GG_a,\GG_a)$, then to $(\GG_a,W_n)$, and restricts
back to $H$.

Finally work over an affine open in any base change of $S$.
Lemma~\ref{lem:ch04-we-finite-length} puts a given $CW$ extension
of $H$ at a finite level.  Its pushout by one $T$ splits fppf locally
by the just-proved zero transition map.  Its pushout to $CW$ splits
there as well.  This proves the asserted sheaf vanishing.
\end{proof}

This is the route of Lemmas~1--2 on cote~6, scan~59 \cite{GrothCote6} and Corollary~3 on cote~6, scan~60 \cite{GrothCote6},
with the sheaf convention, the right-module root cover, and the
characteristic-two Ext input made explicit.  The source also requires
the quotient to be fppf locally additive; the preceding monic-polynomial
argument shows that this condition is automatic here.  The following argument
gives a second route for the finite radicial assertion: it constructs
the splitting through the restricted Lie algebra of a Frobenius kernel.

\subsection{A height-one splitting and finite radicial groups}

We use Gabriel's height-one correspondence, with its finite locally
free hypotheses, in
\citet[Exp.~VII\textsubscript{A}, \S\S7.2--7.4,
especially Th.~7.4]{TomeASGA3VIIA}.
The restricted PBW statement is loc.~cit., Prop.~5.3.3.
In the tangent coordinate basis $u_0,\ldots,u_{n-1}$ of $W_n$,
the restricted operation is
\begin{equation}
 u_i^{[p]}=u_{i+1}\ (i<n-1),\qquad u_{n-1}^{[p]}=0.
 \label{eq:ch04-we-witt-restricted-power}
\end{equation}
Indeed, the linearization of restricted power is the differential of
geometric Verschiebung, by loc.~cit., \S6.4.2, and the latter is the
coordinate shift on $W_n$.  Equivalently, integral Witt addition of
$p$ tangent vectors with independent square-zero parameters gives the
mixed coefficient $(0,a_0^p,\ldots,a_{n-2}^p)$.

\begin{lemma}[A local splitting for $\alpha_p$]
\label{lem:ch04-we-alpha-local}
Over every characteristic-$p$ scheme $S$,
$\mathcal E^1_S(\alpha_p,CW)=0$.
More precisely, over $S=\Spec R$, an extension of $\alpha_p$ by
$W_n$ splits after its pushout to $W_{n+1}$ and a finite free root
cover of the base.
\end{lemma}

\begin{proof}
An extension $E_n$ of $\alpha_p$ by $W_n$ is a trivial $W_n$-torsor
on $\alpha_p$, by the affine argument in
Lemma~\ref{lem:ch04-we-finite-length}.
Choose a normalized section.  The Frobenius kernel $K_n=E_n[F]$
has underlying scheme
\[
 \Spec R[t,x_0,\ldots,x_{n-1}]/
              (t^p,x_0^p,\ldots,x_{n-1}^p).
\]
It is a finite locally free height-one group of rank $p^{n+1}$,
and its map to $\alpha_p$ is an fppf epimorphism.  In particular,
its tangent sequence is the exact sequence of free $R$-modules
\[
 0\longrightarrow\Lie(W_n)\longrightarrow\Lie(K_n)
     \longrightarrow R\bar e\longrightarrow0.
\]
Choose a lift $e$ of $\bar e$.  Since $\bar e^{[p]}=0$, write
$e^{[p]}=\sum_{i=0}^{n-1}c_i u_i$.

Push out by $T$.  The induced tangent map sends $u_i$ to $u_{i+1}$,
so in the new extension $e^{[p]}=\sum_i c_i u_{i+1}$.
Over
\[
 R'=R[d_0,\ldots,d_{n-1}]/(d_0^p-c_0,\ldots,d_{n-1}^p-c_{n-1}),
\]
which is finite free and faithfully flat over $R$, set
$e'=e-\sum_i d_i u_i$.
The restricted Lie algebra is abelian.  Formula
\eqref{eq:ch04-we-witt-restricted-power} therefore gives
$(e')^{[p]}=0$.  The map $\bar e\mapsto e'$ is a section of
restricted Lie algebras.  The height-one correspondence integrates
it to a section $\alpha_{p,R'}\to K_{n+1}\to E_{n+1}$.
This proves the finite-level assertion.  The $CW$ assertion follows
from finite-length descent.

All co-Lie modules used in the height-one correspondence are free,
as is visible from the displayed coordinates of $K_n$.  The proof
therefore applies also to nonreduced $R$; it does not replace $R$ by
its perfection.  In characteristic two, the same subtraction and the
abelian restricted-power identity apply unchanged.
\end{proof}

\begin{lemma}[$\alpha_p$ d\'evissage over the ground field]
\label{lem:ch04-we-alpha-filtration}
Let $k$ be any field of characteristic $p$.  A finite commutative
radicial group scheme $G/k$ with $V_G^n=0$ has a filtration by closed
subgroup schemes whose successive quotients are $\alpha_p$ over $k$.
\end{lemma}

\begin{proof}
Suppose $G\ne0$.  The augmentation ideal of $\mathcal O(G)$ is
nilpotent, so an iterate of relative Frobenius is zero.
The kernel $H=G[F]$ is nontrivial: otherwise Frobenius would be a
finite monomorphism between group schemes of the same rank, hence an
isomorphism, contradicting this nilpotence.
The height-one group $H$ inherits $V_H^n=0$.

On $L=\Lie(H)$, restricted power is nilpotent.  Here is the
finite-group explanation, which does not use a smooth formal group
in place of $H$.  Regard $L$ as the primitive subspace of the dual
Hopf algebra $\mathcal O(H)^\vee$.  Restricted power is the $p$th
algebra power there.  Cartier duality identifies $V_H$ with Frobenius
of $H^D$, so its differential is the linearization of this operation;
see \citet[Exp.~VII\textsubscript{A}, Prop.~4.3.3]{TomeASGA3VIIA}.
Thus $V_H^n=0$ implies $P^n=0$ on $L$, where $P(v)=v^{[p]}$.

The nonzero vector space $L$ contains a nonzero $v$ with $P(v)=0$:
take the last nonzero iterate of a vector under the nilpotent
semilinear map $P$.  The line $kv$ is a restricted Lie subalgebra
with zero restricted operation.  Extend $v$ to a basis of $L$.
Restricted PBW and the height-one correspondence identify its
restricted enveloping Hopf algebra with $k[v]/(v^p)$ inside that of
$H$.  Dualizing gives a closed subgroup $\alpha_p\subset H\subset G$.

The finite locally free quotient $G/\alpha_p$ exists; one may use the
affine finite-flat equivalence-relation theorem
\citep[Prop.~39.23.9, Tag~03BM]{TomeACh04WittExtQuotient}.
Its rank is $\operatorname{rk}(G)/p$.  It remains radicial and
$V$-nilpotent: the former follows after geometric base change from
the one-point property, and the latter follows from naturality of
$V$ and the fppf surjectivity of the quotient map.
Induction on rank finishes the filtration.  All subgroups and
quotients in the argument are defined over $k$ itself.
\end{proof}

\begin{theorem}[Local Ext vanishing for finite radicial groups]
\label{thm:ch04-we-finite-ext}
Let $k$ be a possibly imperfect field of characteristic $p$, and let
$G/k$ be finite, commutative, radicial and unipotent, with $V_G^n=0$.
Then
\[
 \mathcal E^1_k(G,CW)=0.
\]
Equivalently, every extension of $G_S$ by $CW_S$, for every $k$-scheme
$S$, splits after an fppf covering of $S$.
\end{theorem}

\begin{proof}
Use the filtration of Lemma~\ref{lem:ch04-we-alpha-filtration}, which
remains an exact filtration after every base change to $S$.
The long exact sheaf-Ext sequence for a short exact sequence
$0\to G'\to G\to\alpha_p\to0$ contains
\[
 \mathcal E^1_S(\alpha_p,CW)\longrightarrow
 \mathcal E^1_S(G,CW)\longrightarrow\mathcal E^1_S(G',CW).
\]
The outside terms vanish by Lemma~\ref{lem:ch04-we-alpha-local}
and induction.  This proves the theorem.
\end{proof}

The statement and its d\'evissage are Proposition~4(b) on cote~6, scan~60 \cite{GrothCote6}.
The restricted-Lie splitting above supplies the local step directly,
including characteristic two and nonreduced test bases; it does not
use the deleted assertion about Hom schemes.

\subsection{Global extensions and the deleted Hom assertion}

\begin{counterexample}[An imperfect-field global extension]
\label{cex:ch04-we-global-ext}
For every field $k$ of characteristic $p$ there is an injective map of
additive groups
\[
 k/k^p\lhook\joinrel\longrightarrow
    \operatorname{Ext}^1_{k_{\mathrm{fppf}}}(\alpha_p,CW).
\]
In particular, for $k=\FF_p(z)$ the global Ext group is nonzero,
although its associated sheaf vanishes.
\end{counterexample}

\begin{proof}
For $c\in k$, put on $\alpha_p\times\GG_a$ the law
\begin{equation}
 (x,y)+(x',y')=(x+x',\,y+y'-cC_p(x,x')).
 \label{eq:ch04-we-imperfect-extension}
\end{equation}
The integral carry identity makes this a commutative extension $E_c$
of $\alpha_p$ by $\GG_a$.  Push it out along $W_1\to CW$.
Its class depends additively on $c$.

Let $e$ lift the tangent generator of $\alpha_p$, and let $u_{-1}$
denote the tangent generator of this last-coordinate $W_1$.
Then $e^{[p]}=c u_{-1}$.  To compute the coefficient directly, add
$p$ vectors $(\varepsilon_i,0)$ in the algebra
$k[\varepsilon_1,\ldots,\varepsilon_p]/(\varepsilon_i^2)$.
The mixed coefficient in the second coordinate is
$-c(p-1)!=c$, by Wilson's congruence.  This is the symbolic-power
description of restricted power from
\citet[Exp.~VII\textsubscript{A}, \S\S6.2--6.4]{TomeASGA3VIIA}.

Write $u_{-j}$ for the finite-support tangent basis of $CW$, so
$u_{-j}^{[p]}=u_{-j+1}$ for $j\geq2$, and $u_{-1}^{[p]}=0$.
Any global section $\alpha_p\to E_c\amalg_{\GG_a}CW$ would give
a tangent lift
$e+w$, with $w=\sum_{j\geq1}a_{-j}u_{-j}$ of finite support,
whose restricted power is zero.  Its $u_{-1}$ coefficient would give
\[
 c+a_{-2}^{\,p}=0.
\]
Thus the extension can split only if $c\in k^p$.

Conversely, if $c=a^p$, its pushout to $W_2$ already splits.
In the trivialization with coordinates $(x,w)\in\alpha_p\times W_2$,
take the section $x\mapsto(x,-(ax,0))$.
On $\alpha_p$ the Witt negative of $(ax,0)$ is $(-ax,0)$, since
the possible second-coordinate correction is a multiple of $x^p$.
Equation~\eqref{eq:ch04-we-witt-carry} gives
\[
 -(ax,0)-(ax',0)-T(cC_p(x,x'))=-(a(x+x'),0),
\]
where the two initial minus signs denote the sum of the two Witt
negatives.  This is exactly the homomorphism condition for the section.
The kernel of $c\mapsto[E_c]$ is therefore $k^p$, proving injectivity.
For $k=\FF_p(z)$, the valuation of $z$ at zero is one, so $z\notin k^p$.
Adjoining a $p$th root of $z$ gives the indicated fppf local splitting.
\end{proof}

This gives an explicit representative for the negative answer written
in the margin of cote~6, scan~60 \cite{GrothCote6}.  It also shows why the underline on Ext cannot
be suppressed even when the base is affine.

\begin{counterexample}[The full Hom functor has nilpotents]
\label{cex:ch04-we-hom-nonsmooth}
For every field $k$ of characteristic $p$,
\[
 \underline{\Hom}_{\mathrm{gp}}(\alpha_p,W_2)
       \simeq\Spec k[a,b]/(a^p).
\]
In particular it is not smooth, although $V_{\alpha_p}=0$ and
$\operatorname{rk}(\alpha_p)=p$.
\end{counterexample}

\begin{proof}
Work over any $k$-algebra $R$.  A pointed scheme map
$\alpha_{p,R}\to W_{2,R}$ has coordinates $f(t),g(t)$ in the
augmentation ideal of $R[t]/(t^p)$.  The first coordinate of the
homomorphism condition makes $f$ primitive.  For $1<i<p$, the
coefficient of $t s^{i-1}$ in
$f(t+s)-f(t)-f(s)$ is $i$ times the coefficient of $t^i$.
Since $i$ is a unit, $f(t)=at$.
The second-coordinate equation is
\[
 g(t+s)-g(t)-g(s)=-a^pC_p(t,s)
       \quad\text{in }R[t,s]/(t^p,s^p).
\]
The left side has total degrees at most $p-1$, whereas the right side
has degree $p$, with a unit coefficient in $C_p$.
Thus $a^p=0$, and then $g$ is primitive, so $g(t)=bt$.
Conversely these two conditions give a homomorphism.  This calculates
the functor on all $R$ and proves the displayed representation.

Its failure of formal smoothness is explicit.  The point $a=\varepsilon$,
$b=0$ over $k[\varepsilon]/(\varepsilon^p)$ does not lift to
$k[\varepsilon]/(\varepsilon^{p+1})$: every possible lift of $a$
has $p$th power $\varepsilon^p\ne0$.
\end{proof}

The deleted part~(a) on cote~6, scan~60 \cite{GrothCote6} applies with $G=\alpha_p$, $n=2$ and
would give a smooth affine line.  Its proof asserts both that Hom into
$CW$ stabilizes at the prescribed $W_n$ and that
$\underline{\Hom}(\alpha_p,W_n)\simeq\GG_a$.
The calculation above locates the missing nilpotent parameters in
the latter step.  It also produces a map into $W_2$ which does not
factor through the last-coordinate $W_1$.

Even requiring $n$ to be the least Verschiebung-nilpotence exponent
does not repair the smoothness statement.  Take
$G=\alpha_p\times W_2[F]$.  The second factor has rank $p^2$;
its Verschiebung is nonzero and has square zero.  Hence $G$ has least
exponent two.  The functor
$\underline{\Hom}(\alpha_p,W_2)$ is a retract of
$\underline{\Hom}(G,W_2)$ by inclusion and projection of the first
factor.  Formal smoothness passes to a retract, so the latter Hom
functor cannot be smooth either.

The valid elementary replacement is
$\underline{\Hom}(\alpha_p,\GG_a)=\mathbb A^1$ and, over a field,
$\underline{\Hom}(\alpha_p,W_2)_{\mathrm{red}}=\mathbb A^1$.
Reduction changes the full fppf functor and is not made silently.
The deleted scalar-relations paragraph has a separate status: its
cancellation is not a counterexample to operator relations.  The
relations actually used in this chapter are the ones established with
their scalar convention in Section~\ref{sec:ch04-witt-covectors} and
the explicitly twisted Oda convention in
Section~\ref{sec:ch04-degree-one}.

%% file: chapters/ch04_finite_dictionary.tex
\section{Finite groups and the covector reconstruction}
\label{sec:ch04-finite-dictionary}

Finite local freeness allows group types to be tested on geometric
fibers. Over a perfect field, Witt covectors give a more explicit
description: a finite module with nilpotent Verschiebung determines
a finite group by polynomial equations. We keep the general-base
tests separate from the perfect-field reconstruction. Cartier duality
and the functorial Verschiebung used below are those of
Theorems~\ref{thm:ch04-finite-cartier-duality} and
\ref{thm:ch04-verschiebung}.

The main construction is Theorem~\ref{thm:ch04-fq-coordinate-reconstruction}.
Its proof has three steps. Nilpotence bounds every covector by one
finite Witt length; last coordinates then give the representing
equations. A finite module presentation embeds the functor in a
finite product of Witt groups. Finally, the Frobenius equations
strictly decrease a weighted polynomial degree and hence bound the
monomials in its coordinate algebra. The last step proves finiteness
without using the classification theorem. The identification of this
construction as a quasi-inverse will use that classical theorem
explicitly.

\subsection{Two elementary finite groups}
\sourceplace{129}{31}

\begin{proposition}[Constant groups and power maps]
\label{prop:ch04-fq-constant-kummer}
Let \(S\) be a scheme and \(H\) a finite abstract group.
The constant group scheme \(H_S=\coprod_{h\in H}S\) represents
locally constant \(H\)-valued functions on test schemes over \(S\).
For every positive integer \(n\), the power map
\[
 [n]:\GG_{m,S}\longrightarrow\GG_{m,S},\qquad t\longmapsto t^n,
\]
is finite faithfully flat of rank \(n\). Its kernel is
\(\mu_{n,S}\), also finite locally free of rank \(n\), and
\[
 0\longrightarrow\mu_{n,S}\longrightarrow\GG_{m,S}
 \xrightarrow{[n]}\GG_{m,S}\longrightarrow0
\]
is exact as a sequence of fppf sheaves. If \(S\) is nonempty and
\(n>1\), the power map is not an isomorphism.
\end{proposition}

\begin{proof}
A map to the displayed coproduct specifies a partition of the test
scheme into open and closed subsets indexed by \(H\). This is the
claimed locally constant function. In particular, on a disjoint
union of two nonempty connected test schemes the sections are
\(H\times H\); the fixed value \(H\) on every test scheme does not
describe the represented sheaf.

Over \(\Spec R\), the power map corresponds to
\(R[U,U^{-1}]\to R[T,T^{-1}]\), \(U\mapsto T^n\).
The elements \(1,T,\ldots,T^{n-1}\) are a basis: separate each
Laurent exponent by its residue modulo \(n\). The algebra is
therefore free of positive rank \(n\), which proves faithful
flatness as well as finiteness. Pullback along \(U=1\) gives
\(R[T]/(T^n-1)\). The rank excludes an isomorphism when \(n>1\)
and the base is nonempty. This also proves the stated sheaf
surjectivity. This is the fppf Kummer sequence; see
\cite[Lemma 59.28.3, Tag 040N]{TomeACh04FQKummer}.
\end{proof}

If \(n\) is invertible on \(S\), the derivative
\(nT^{n-1}\) is invertible on \(\mu_n\), so this kernel and the
power map are étale. In a geometric fiber whose
characteristic divides \(n\), the kernel is nonreduced. Thus the
word ``isomorphism'' cannot be used to replace the finite flat
power map, even though its image is the whole target as a sheaf.

\subsection{Types over an arbitrary base}
\sourceplace{129}{35--39}

Throughout this subsection \(G\) is a finite locally free
\emph{commutative} group over \(S\), and \(G^D\) is its finite
Cartier dual. On an affine base let \(B\) be its Hopf algebra and
\(J=\ker(B\to\OO_S)\) its augmentation ideal. We say that
\(G\) is infinitesimal if \(J\) is nilpotent locally on the base.
In this finite setting we use the following definitions:
\[
\begin{array}{c|c}
\text{type of }G&\text{condition}\\ \hline
\text{unipotent}&G^D\text{ is infinitesimal}\\
\text{multiplicative type}&G^D\text{ is \'etale}\\
\text{bi-infinitesimal}&G\text{ and }G^D\text{ are infinitesimal}.
\end{array}
\]
These are definitions in the category of finite locally free
commutative groups. We do not apply them here to general algebraic
groups or to noncommutative groups.

\begin{proposition}[Fiber criteria and exact sequences]
\label{prop:ch04-fq-fibre-types}
The following conditions on \(G\) are equivalent: its augmentation
ideal is locally nilpotent; all its fibers are connected; all its
fibers have one point; all its geometric fibers have one point.
It is étale if and only if all its fibers are étale, or
equivalently all its geometric fibers are reduced. It is also
equivalent to being locally a finite constant group for the
étale, fppf, or fpqc topology.

For an exact sequence of finite locally free commutative groups
\[
 0\longrightarrow G'\longrightarrow G\longrightarrow G''
 \longrightarrow0,
\]
each of the five properties infinitesimal, étale, unipotent,
multiplicative type, and bi-infinitesimal holds for \(G\) if and
only if it holds for both \(G'\) and \(G''\).
\end{proposition}

\begin{proof}
The counit splits \(B=R\oplus J\) over an affine base
\(\Spec R\), so \(J\) is a finite \(R\)-module and a finitely
generated ideal. If \(J\) is nilpotent, every geometric fiber
has just its identity point. Conversely, if every geometric fiber
has one point, every prime of \(B\) contains \(J\): in its
residue-field fiber the only prime is the augmentation prime.
Thus \(J\) lies in the nilradical. Its finitely many generators
are nilpotent, whence some power of \(J\) is zero.

A connected finite scheme over a field has a local Artinian
coordinate algebra. For a finite group the identity section makes
the residue field of that algebra equal to the ground field.
Its nilpotent maximal ideal therefore remains the unique prime
after every field extension. This proves the equivalence of the
ordinary and geometric fiber conditions. The identity section is
used in this argument.

A finite locally free morphism is flat and of finite presentation.
The étale fiber criterion therefore applies
\cite[Proposition 59.26.2(2), Tag 03PC]{TomeACh04FQEtale}.
A finite scheme over a field is geometrically reduced precisely
when it is étale. A finite étale group becomes constant after
an étale cover: trivialize its finite set of geometric points,
and then its finite multiplication table on open and closed
pieces. Conversely, finite étaleness descends through a
faithfully flat cover. The abstract finite group may differ on
different components of the cover.

The remaining assertions can be checked after passage to an
algebraically closed residue field. Subgroups and faithfully flat
quotients of a one-point finite group have one point. If both
ends of the exact sequence have one point, the map to \(G''\)
has one-point fibers, since these are torsors under \(G'\);
consequently \(G\) has one point. For étale groups, subgroups
are reduced and the coordinate algebra of a faithfully flat
quotient embeds in a reduced algebra. In the extension direction,
\(G\to G''\) is a torsor under the finite étale group \(G'\)
and is étale; composition with \(G''\to\Spec k\) is étale.
Exact Cartier duality gives the assertions about unipotent and
multiplicative-type groups. Applying the infinitesimal assertion
to both a sequence and its dual gives the last property.
\end{proof}

\begin{corollary}[Multiplicative type and composition factors]
\label{cor:ch04-fq-multiplicative-factors}
A finite locally free commutative group is of multiplicative type
if and only if, étale locally on the base, it has a closed
immersion into some \(\GG_m^r\). In characteristic \(p\), a
multiplicative-type group locally annihilated by a power of
\(p\) is infinitesimal.

Over an \emph{algebraically closed} field of characteristic
\(p\), the composition factors of a finite commutative
\(p\)-primary group are \(\alpha_p,\mu_p,\ZZ/p\).
The following lists characterize its type:
\[
\begin{array}{c|c}
\text{type}&\text{allowed composition factors}\\ \hline
\text{infinitesimal}&\alpha_p,\mu_p\\
\text{\'etale}&\ZZ/p\\
\text{unipotent}&\alpha_p,\ZZ/p\\
\text{multiplicative type}&\mu_p\\
\text{bi-infinitesimal}&\alpha_p.
\end{array}
\]
\end{corollary}

\begin{proof}
Trivialize the finite étale dual locally. If its value is the
finite abelian group \(H\), the original group is \(D(H)\).
A surjection \(\ZZ^r\to H\) gives a closed immersion
\(D(H)\to\GG_m^r\). For the converse it is enough to check
that the finite dual is étale on every geometric fiber.
A subgroup of a diagonalizable group over a field is
diagonalizable by SGA~3, Expos\'e~IX, Proposition~8.1
\cite{TomeACh04FQSGA3IX}. Its finite Cartier dual is a constant
group. Proposition~\ref{prop:ch04-fq-fibre-types} now gives the
assertion over the original base. If \(H\) is \(p\)-primary,
write it as a product of cyclic \(p\)-groups. The dual is a
product of groups \(\mu_{p^a}\), whose augmentation generators
satisfy \((T-1)^{p^a}=0\).

The list of simple finite commutative groups over an algebraically
closed field is the classical classification
\cite[Chapter II, \S9, Proposition (2), p.~39]{TomeACh04Demazure1972}.
The \(p\)-primary case gives the three displayed factors.
Their Cartier duals and the types are given by the elementary
table in Proposition~\ref{prop:ch04-fv-table}. The exact-sequence
criterion of Proposition~\ref{prop:ch04-fq-fibre-types} proves
the claimed restrictions on composition factors in both directions.
The classification input here is over an algebraically closed
field; the assertion does not discard that hypothesis.
\end{proof}

\begin{lemma}[Augmentation powers]
\label{lem:ch04-fq-augmentation-powers}
In a ring of characteristic \(p\), let
\(J=(a_1,\ldots,a_r)\), with \(r\geq1\), and put
\(J_n=(x^{p^n}:x\in J)\). For \(q=p^n\),
\begin{equation}
\label{eq:ch04-fq-ideal-sharp}
 J^{r(q-1)+1}\ \subseteq\ J_n=(a_1^q,\ldots,a_r^q)
 \ \subseteq\ J^q.
\end{equation}
If \(r<p^k\), then \(J^{p^{n+k}}\subseteq J_n\).
These powers and the ordinary powers of \(J\) are cofinal.
\end{lemma}

\begin{proof}
Frobenius additivity gives the displayed generators of \(J_n\)
and its containment in \(J^q\). In any monomial of total degree
\(r(q-1)+1\), at least one exponent is at least \(q\), which
gives the other inclusion. Since
\(r(q-1)+1\leq p^{n+k}\) when \(r<p^k\), the stated weaker
bound follows. Both exponents tend to infinity with \(n\).
The sharp exponent cannot be lowered uniformly: in a polynomial
ring, \(a_1^{q-1}\cdots a_r^{q-1}\) does not belong to
\((a_1^q,\ldots,a_r^q)\).
\end{proof}

The exponent \(n-k\) printed in the historical reverse inclusion
fails already for \(J=(t)\) in \(k[t]/(t^{p^2})\), the
coordinate algebra of \(\alpha_{p^2}\). With \(n=k=1\), it
would assert \(t\in(t^p)\). Equation~\eqref{eq:ch04-fq-ideal-sharp}
both corrects that bound and supplies the needed cofinality.

\begin{proposition}[Relative Frobenius and finite-group types]
\label{prop:ch04-fq-relative-types}
For a morphism \(X\to S\) locally of finite presentation in
characteristic \(p\), relative Frobenius is an isomorphism if
and only if \(X\to S\) is étale. For a finite locally free
commutative group \(G\) over an \(\FF_p\)-scheme,
\[
\begin{array}{c|c}
\text{type}&\text{relative operator condition}\\ \hline
\text{infinitesimal}&F_G\text{ locally nilpotent}\\
\text{unipotent}&V_G\text{ locally nilpotent}\\
\text{bi-infinitesimal}&F_G,V_G\text{ both locally nilpotent}\\
\text{\'etale}&F_G\text{ an isomorphism}\\
\text{multiplicative type}&V_G\text{ an isomorphism}.
\end{array}
\]
An iterate has its successive Frobenius base twists. Nilpotence
means that such an iterate is the zero group map locally on
\(S\); a uniform exponent over a non-quasi-compact base is not
part of the assertion.
\end{proposition}

\begin{proof}
An étale morphism has invertible relative Frobenius
\cite[Lemma 41.14.3, Tag 0EBS]{TomeACh04FQFrobenius}.
For the converse, work with an affine map \(A\to B\) such
that
\[
 \theta:B\otimes_{A,F_A}A\longrightarrow B,
 \qquad b\otimes a\longmapsto b^pa
\]
is an isomorphism. Given an \(A\)-map \(g:B\to C/I\),
where \(I^2=0\), the map \(C/I\to C\) sending a class to
the \(p\)-th power of any lift is well defined and is a ring
homomorphism. Hence
\[
 h:B\otimes_{A,F_A}A\longrightarrow C,
 \qquad b\otimes a\longmapsto\widetilde{g(b)}^{\,p}a
\]
is well defined. The map \(h\theta^{-1}\) lifts \(g\).
Two lifts have the same composite with \(\theta\), since
the \(p\)-th powers of two lifts modulo \(I\) agree; they
are therefore equal. The argument is local and gives formal
étaleness. Local finite presentation then gives étaleness
\cite[Theorem 41.16.1, Tag 025K]{TomeACh04FQFormalEtale}.

The \(n\)-fold relative Frobenius of a finite group is the
zero group map exactly when all \(p^n\)-th powers of
augmentation elements vanish, that is, when \(J_n=0\).
Lemma~\ref{lem:ch04-fq-augmentation-powers} identifies this
condition with nilpotence of \(J\), locally on the base.
The first assertion supplies the étale test. The duality
identities~\eqref{eq:ch04-cartier-fv} give the three remaining
tests. In particular the perfect-field dictionary of
Theorem~\ref{thm:ch04-finite-fv-types} is compatible with these
relative criteria.
\end{proof}

\subsection{The scalar convention and the representing equations}
\sourceplace{129}{24, 51--55}

Let \(k\) be perfect of characteristic \(p>0\), put
\(W=W(k)\), and let \(\sigma\) be its Witt Frobenius.
Our contravariant Dieudonn\'e ring is
\[
 \mathcal D=W\langle F,V\rangle/
 (F\lambda-\sigma(\lambda)F,
  V\lambda-\sigma^{-1}(\lambda)V,\ FV-p,\ VF-p).
\]
Let \(\operatorname{CW}=\varinjlim_T W_n\) denote the
\emph{finite-support} Witt covector sheaf. The transition \(T\)
adds an initial zero coordinate. On its length-\(n\) piece the
\(W\)-action is
\begin{equation}
\label{eq:ch04-fq-covector-scalar}
 \lambda*w=\sigma^{1-n}(\lambda)w,
 \qquad w\in W_n.
\end{equation}
Here multiplication on the right is ordinary Witt multiplication
after restriction to length \(n\). This is the convention in
\cite[Chapter III, \S5, pp.~62--64]{TomeACh04Demazure1972}.
On a \(k\)-algebra, \(F\) raises Witt coordinates to their
\(p\)-th powers, and
\[
 V(b_0,\ldots,b_{n-1})=(0,b_0,\ldots,b_{n-2}).
\]
In particular \(\ker(V^n:\operatorname{CW}\to
\operatorname{CW})=W_n\), and the operators and action make
\(\operatorname{CW}\) a left \(\mathcal D\)-module sheaf.

Fix a left \(\mathcal D\)-module \(M\) of finite \(W\)-length,
and choose \(N\geq0\) with \(V^{N+1}M=0\). Set \(n=N+1\).
Write \(S_N\) and \(P_N\) for the last-coordinate Witt
addition and multiplication polynomials of length \(N+1\).
For \(\lambda\in W\), let
\((\lambda_1,\ldots,\lambda_{N+1})\) be its first \(N+1\)
Witt coordinates, numbered here as in the historical formula.
The powers \(p^{-N}\) below act on these elements of the
perfect base field; they never ask for roots of arbitrary
elements of a test algebra.

\begin{theorem}[Finite covector reconstruction]
\label{thm:ch04-fq-coordinate-reconstruction}
The functor
\[
 E(M)(S)=\Hom_{\mathcal D}(M,\operatorname{CW}(S))
\]
is represented by a finite commutative unipotent group scheme
annihilated by \(p^{N+1}\). Its coordinate algebra is the quotient
of \(k[T_x\mid x\in M]\) by
\begin{align}
 T_{Fx}&=T_x^p,\label{eq:ch04-fq-coordinate-F}\\
 T_{x+y}&=S_N(T_{V^Nx},\ldots,T_x;
                 T_{V^Ny},\ldots,T_y),\label{eq:ch04-fq-coordinate-add}\\
 T_{\lambda x}
 &=P_N(\lambda_1^{p^{-N}},\ldots,
        \lambda_{N+1}^{p^{-N}};
        T_{V^Nx},\ldots,T_x).
 \label{eq:ch04-fq-coordinate-scalar}
\end{align}
If \(M\) has \(m\) generators over \(W\), this algebra is
spanned as a \(k\)-vector space by at most
\(p^{m(N+1)}\) monomials. The functor \(E\) is contravariant
and additive.
\end{theorem}

\begin{proof}
\emph{Recovering every coordinate.}
Any \(\mathcal D\)-linear map \(\phi\) has image in
\(W_{N+1}(S)\), since its image is killed by \(V^{N+1}\).
Let \(T_x\) be the last coordinate of \(\phi(x)\). The shift
formula for \(V\) gives
\begin{equation}
\label{eq:ch04-fq-coordinate-inverse}
 \phi(x)=(T_{V^Nx},T_{V^{N-1}x},\ldots,T_x).
\end{equation}
The three displayed relations follow by taking last coordinates
of \(F\)-linearity, additivity and \(W\)-linearity. The scalar
in length \(N+1\) is \(\sigma^{-N}(\lambda)\) by
\eqref{eq:ch04-fq-covector-scalar}, which gives exactly
\eqref{eq:ch04-fq-coordinate-scalar}.

Conversely, take an assignment satisfying the three relations.
The scalar relation at \(\lambda=0\) gives \(T_0=0\).
Define \(\phi\) by \eqref{eq:ch04-fq-coordinate-inverse}.
Then \(\phi(Vx)=V\phi(x)\): the initial coordinate of the
left side is \(T_{V^{N+1}x}=0\). Applying the addition
relation to \(V^jx,V^jy\) for \(0\leq j\leq N\)
proves equality in every coordinate of
\(\phi(x+y)=\phi(x)+\phi(y)\); initial zeros give the
shorter Witt addition laws. The \(F\) relation applied to
\(V^jx\), together with \(FV=VF\), proves
\(\phi(Fx)=F\phi(x)\).

For scalar linearity put \(a=\sigma^{-N}(\lambda)\).
For scalars from the perfect base, Witt multiplication satisfies
\(V^j(aw)=\sigma^{-j}(a)V^j(w)\). Also
\(V^j(\lambda x)=\sigma^{-j}(\lambda)V^jx\) in \(M\).
Apply the last-coordinate scalar relation to
\(\sigma^{-j}(\lambda)\) and \(V^jx\). It says that the
last coordinates of \(V^j\phi(\lambda x)\) and
\(V^j(a\phi(x))\) agree. As \(j\) ranges from zero to
\(N\), these are all coordinates. Thus
\(\phi(\lambda x)=\sigma^{-N}(\lambda)\phi(x)\), the
specified \(W\)-linearity. The two constructions are inverse
and natural. They prove representability by the asserted algebra,
including for general test schemes by the sheaf property.

\emph{A finite polynomial presentation.}
The relation \(FV=p\) and the commutation of \(F,V\) give
\(p^nM=F^nV^nM=0\). Choose \(W\)-generators
\(x_1,\ldots,x_m\). Since \(W\) is a discrete valuation
ring, \(M\) has a finite presentation over \(W\).
A \(W\)-linear map from \(M\) to the twisted \(W_n(S)\)
is specified by \(m\) Witt vectors \(y_i\). The finitely
many module relations give polynomial equations in their
coordinates. Express \(Fx_i\) and \(Vx_i\) in the chosen
generators and impose
\[
 F(y_i)=\phi(Fx_i),\qquad V(y_i)=\phi(Vx_i).
\]
These are finitely many further Witt-polynomial equations.
Semilinearity shows that equations on the generators suffice
for all of \(M\). This realizes \(E(M)\) as a closed
subgroup of \(W_n^m\). Its underlying ambient scheme is affine
space; its ambient group law is Witt addition.

\emph{The decreasing weight.}
Let \(Y_{i,r}\), \(1\leq i\leq m\), \(0\leq r<n\),
be the coordinates of \(y_i\), and give \(Y_{i,r}\) weight
\(p^r\). Witt addition is homogeneous in these weights, and
the \(r\)-th coordinate of multiplication by a fixed Witt
scalar has weighted degree at most \(p^r\). One can see both
facts directly from the ghost recursion: the \(r\)-th ghost
polynomial is homogeneous of weight \(p^r\); solving for the
\(r\)-th coordinate after subtracting the preceding ghost
terms preserves this weight. For multiplication the universal
polynomial is homogeneous of weight \(p^r\) in each of the
two sets of variables separately. Specializing the scalar set
therefore leaves weight at most \(p^r\) in the other set.

Consequently the equations for \(F\) have the form
\begin{equation}
\label{eq:ch04-fq-weight-reduction}
 Y_{i,r}^{\,p}=Q_{i,r}(Y),\qquad
 \operatorname{wt}(Q_{i,r})\leq p^r<p^{r+1}.
\end{equation}
Indeed \(Fx_i\) is a finite \(W\)-linear combination of
the \(x_j\), and the indicated bound is preserved by Witt
addition and fixed scalar multiplication. Any monomial having
an exponent at least \(p\) can now have one factor
\(Y_{i,r}^p\) replaced using
\eqref{eq:ch04-fq-weight-reduction}. Each resulting monomial
has strictly smaller nonnegative integer weight. Induction on
weight reduces every monomial to a linear combination of those
whose exponent in every variable is below \(p\). There are
\(p^{mn}\) such monomials. All other defining equations only
take a quotient. The coordinate algebra is therefore finite
dimensional over \(k\), proving finiteness.

\emph{The group and its type.}
Addition of \(\mathcal D\)-linear maps supplies a commutative
group law, and the evaluation embedding into \(W_n^m\) is a
group homomorphism. The functoriality of geometric Verschiebung
from Theorem~\ref{thm:ch04-verschiebung} identifies its restriction
to this subgroup. The \(n\)-fold Verschiebung of \(W_n^m\)
is zero by the coordinate shift. Naturality and the closed
immersion therefore imply \(V_{E(M)}^n=0\). Proposition~
\ref{prop:ch04-fq-relative-types} proves unipotence. This
argument uses the ambient Witt group and naturality; the bare
identity \(VF=p\) on a nonsmooth finite group would not
determine \(V\). Finally \(p^n\phi(x)=\phi(p^nx)=0\),
so \(p^nE(M)=0\). Precomposition makes \(E\)
contravariant, additive on morphisms, and compatible with finite
direct sums and products.
\end{proof}

\begin{example}[A scalar index test over \(\FF_4\)]
\label{ex:ch04-fq-scalar-index}
Take \(p=2\), \(k=\FF_2[u]/(u^2+u+1)\), \(M=k\),
and \(F=V=0\) on \(M\). Here \(N=0\). In
\(S=k[\epsilon]/(\epsilon^2)\), the map
\(x\mapsto x\epsilon\) is \(\mathcal D\)-linear into
the length-one covectors: its Frobenius is zero, its Verschiebung
is zero, and its scalar action is the ordinary one.
Thus \(T_u=u\epsilon\). With the historical displayed
exponent \(p^{1-N}\), the scalar relation would instead
give \(T_u=u^2\epsilon\). Their difference is the nonzero
element \(\epsilon\). The correct exponent for length
\(N+1\) is \(p^{-N}\), as in
\eqref{eq:ch04-fq-coordinate-scalar}.
\end{example}

For comparison, over \(k=\FF_p\) the module \(M=k\)
with \(F=V=0\) gives the equation \(T^p=0\) and hence
\(E(M)=\alpha_p\). With \(F=1,V=0\), it gives
\(T^p=T\) and hence the constant group \(\ZZ/p\).
These two equations test respectively a nilpotent and an
invertible Frobenius. They also show why finite type alone is
insufficient in the reconstruction proof: without its Frobenius
equation, the single coordinate would still define the affine
line.

\subsection{Twists, primitive covectors, and the quasi-inverse}

Let \(M^{(\sigma)}\) have the same additive group as \(M\),
with new scalar action \(\lambda\cdot m=\sigma^{-1}(\lambda)m\)
and the same additive operators \(F,V\). Equivalently it is
\(W\otimes_{\sigma,W}M\). There are \(\mathcal D\)-linear
maps
\[
 F_{\rm lin}:M^{(\sigma)}\longrightarrow M,\quad m\longmapsto Fm,
 \qquad
 V_{\rm lin}:M\longrightarrow M^{(\sigma)},\quad m\longmapsto Vm.
\]
Base change in the representing equations gives
\begin{equation}
\label{eq:ch04-fq-twist}
 E(M^{(\sigma)})\simeq E(M)^{(p)}.
\end{equation}
For example, the right side evaluated on a \(k\)-algebra
\(S\) uses its scalar structure precomposed with \(a\mapsto
a^p\); on \(W_n(S)\) this changes the scalar multiplier
from \(\sigma^{1-n}(\lambda)\) to
\(\sigma^{2-n}(\lambda)\). That is exactly the change in
\(W\)-linearity obtained by replacing \(M\) with
\(M^{(\sigma)}\).

\begin{proposition}[The relative operators of the reconstruction]
\label{prop:ch04-fq-operators}
Under \eqref{eq:ch04-fq-twist}, relative Frobenius and
Verschiebung are
\[
 F_{E(M)}=E(F_{\rm lin}):E(M)\longrightarrow E(M)^{(p)},
 \qquad
 V_{E(M)}=E(V_{\rm lin}):E(M)^{(p)}\longrightarrow E(M).
\]
Thus their action on covector-valued homomorphisms is
precomposition with the respective module operator, with the
displayed change of source module.
\end{proposition}

\begin{proof}
Precomposition with \(F\) sends the coordinate \(T_x\)
to \(T_{Fx}=T_x^p\), which is precisely relative Frobenius
with the indicated scalar twist. Precomposition with \(V\)
sends the evaluation vector at \(x_i\) to the Witt
Verschiebung of that vector, since a map out of
\(M^{(\sigma)}\) commutes with \(V\). This is the
restriction of the ambient Verschiebung on \(W_n^m\), and
functoriality identifies it with \(V_{E(M)}\).
\end{proof}

For a finite commutative unipotent \(k\)-group \(G\), put
\[
 D^*(G)=\Hom_{k\text{-groups}}(G,\operatorname{CW}),
\]
with the left \(\mathcal D\)-action induced on the target.
Writing \(m:G\times G\to G\) for multiplication, define
\[
 \operatorname{Prim}(G)=
 \ker\!\left(\operatorname{CW}(G)
 \xrightarrow{m^*-\operatorname{pr}_1^*-\operatorname{pr}_2^*}
 \operatorname{CW}(G\times G)\right).
\]

\begin{proposition}[Primitive covectors and evaluation adjunction]
\label{prop:ch04-fq-adjunction}
There is a natural equality \(D^*(G)=\operatorname{Prim}(G)\)
and a natural bijection
\begin{equation}
\label{eq:ch04-fq-adjunction}
 \Hom_{k\text{-groups}}(G,E(M))
 \simeq\Hom_{\mathcal D}(M,D^*(G)).
\end{equation}
\end{proposition}

\begin{proof}
By Yoneda, a covector on \(G\) is a morphism from its represented
sheaf to \(\operatorname{CW}\). The primitive identity is
exactly preservation of addition. Evaluating it at the identity
gives \(w(e)=w(e)+w(e)\), so \(w(e)=0\); inverse
compatibility then follows as well. This proves the equality.

Given \(f:G\to E(M)\), associate to \(x\in M\) the
covector-valued homomorphism
\[
 g\longmapsto f(g)(x).
\]
It is a group homomorphism because \(f\) is one, and its
dependence on \(x\) is \(\mathcal D\)-linear because
\(f(g)\) is \(\mathcal D\)-linear. Conversely a
\(\mathcal D\)-linear map \(a:M\to D^*(G)\) gives,
on every test scheme and every \(g\in G(S)\), the map
\(x\mapsto a(x)(g)\) in \(E(M)(S)\). This is natural
in \(S\) and additive in \(g\). The representing theorem
therefore makes it a group morphism \(G\to E(M)\).
The two constructions are inverse by evaluation. In coordinates
they are exactly the last-coordinate formula
\eqref{eq:ch04-fq-coordinate-inverse} and its \(V\)-iterates,
so no coordinate condition is omitted.
\end{proof}

\begin{corollary}[Classical quasi-inverse at finite unipotent scope]
\label{cor:ch04-fq-quasi-inverse}
For perfect \(k\), the functor \(E\) is a quasi-inverse
to the classical contravariant Dieudonn\'e functor \(D^*\)
between finite commutative unipotent \(k\)-groups and left
\(\mathcal D\)-modules of finite \(W\)-length with nilpotent
\(V\).
\end{corollary}

\begin{proof}
The classical anti-equivalence, with the covector action used
here, is stated in \cite[Chapter III, \S5, Theorem, p.~65;
\S6, pp.~65--66]{TomeACh04Demazure1972}. At finite length,
\(V\)-torsion is equivalent to nilpotence of \(V\): take
a finite \(W\)-generating set and a common killing power,
using the semilinearity of \(V\).

For any group \(G\) corresponding to \(M\) under that
anti-equivalence, full faithfulness identifies
\(\Hom(H,G)\) with \(\Hom_{\mathcal D}(M,D^*(H))\).
Proposition~\ref{prop:ch04-fq-adjunction} identifies the same
functor of \(H\) with \(\Hom(H,E(M))\). Yoneda gives
\(G\simeq E(M)\), naturally. This uses the classical
classification for essential surjectivity and full faithfulness;
the coordinate construction, finiteness, operator compatibility,
and adjunction above were proved separately.
\end{proof}

%% file: chapters/ch04_coefficient_duality.tex
\section{Finite Dieudonn\'e coefficient duality}
\label{sec:ch04-coefficient-duality}

The constant coefficient gives a duality on a finite quotient of the
Dieudonn\'e ring. Its target has the same length as the constant
summand of that quotient. Over a general perfect field, the two
coefficient actions and the Frobenius twists are essential.
We prove the finite bimodule statement and then identify the
dualizing limit on modules killed by fixed powers of both operators.

Throughout this section, \(k\) is a perfect field of characteristic
\(p\), \(W=W(k)\), \(K=W[1/p]\), and \(\sigma\) is Witt Frobenius.
We write \(W_N=W/p^NW\), with \(N\) denoting length, and put
\begin{equation}
 \begin{gathered}
 D=W\langle F,V\rangle/
 \bigl(FV=VF=p,\ F\lambda=\sigma(\lambda)F,\
       V\lambda=\sigma^{-1}(\lambda)V\bigr),\\
 A_N=D/(F^N,V^N)\quad(N\geq1).
 \end{gathered}
 \label{eq:ch04-coefficient-ring}
\end{equation}
The ideals are two-sided. The elementary facts used about \(W\)
are that it is a discrete valuation ring with uniformizer \(p\),
that \(\sigma\) is an automorphism, and that \(\sigma(p)=p\).
In particular,
\begin{equation}
 \operatorname{Ann}_{W_N}(p^{N-i})=p^iW_N,\qquad
 W_{N-i}\xrightarrow[\sim]{\,p^i\,}p^iW_N
 \quad(0\leq i\leq N).
 \label{eq:ch04-coefficient-ann-witt}
\end{equation}
Our \(A_N\) is the manuscript's quotient with index \(n=N-1\).

\subsection{Normal form and the finite bimodule}
\label{subsec:ch04-coefficient-finite}

\begin{proposition}
\label{prop:ch04-coefficient-normal-form}
Every element of \(D\) has a unique finite expression
\[
 a_0+\sum_{i\geq1}a_iF^i+\sum_{i\geq1}V^ib_i,
 \qquad a_i,b_i\in W.
\]
The finite quotient has the additive normal form
\begin{equation}
 A_N=W_N\oplus\bigoplus_{i=1}^{N-1}W_{N-i}F^i
       \oplus\bigoplus_{i=1}^{N-1}V^iW_{N-i}.
 \label{eq:ch04-coefficient-normal-form}
\end{equation}
The coefficients occur on the indicated sides. Its \(W\)-length
is \(N^2\), and \(p^{N-1}1\ne0\).
\end{proposition}

\proofidea
The defining relations reduce every word to a pure \(F\)- or
\(V\)-power. A skew Laurent ring proves independence. In each
degree the truncation ideal is an exact power of \(p\), which
determines every coefficient length.

\begin{proof}
In \(K[T,T^{-1};\sigma]\), where \(T\lambda=\sigma(\lambda)T\),
send \(F\) to \(T\) and \(V\) to \(pT^{-1}\).
The relations hold. Define \(e_d=F^d\) for \(d\geq0\) and
\(e_d=V^{-d}\) for \(d<0\). Word reduction spans \(D\) by the
\(e_d\), and their distinct Laurent degrees prove independence.
Thus \(D=\bigoplus_{d\in\mathbf Z}We_d\).

Consider the coefficient submodule
\[
 L_N=\bigoplus_{d\in\mathbf Z}
          p^{\max(N-|d|,0)}We_d.
\]
It is a two-sided ideal. Coefficient multiplication preserves
degrees and \(p\)-adic valuations. Multiplication by \(F\) uses
\[
 Fe_d=
 \begin{cases}
 e_{d+1},&d\geq0,\\
 pe_{d+1},&d<0,
 \end{cases}
\]
and multiplication by \(V\) reverses the direction, supplying a
factor \(p\) when the degree is positive. Right multiplication
has the same degree and \(p\)-factor formulas; on the left,
coefficients additionally undergo \(\sigma\) or \(\sigma^{-1}\).
The required exponent in \(L_N\) increases by at most one,
and only when the multiplication formula supplies that factor
\(p\). Hence all these operations preserve \(L_N\).

The ideal \(L_N\) contains \(F^N,V^N\). Conversely, for
\(0\leq i\leq N\),
\[
 p^{N-i}F^i=F^NV^{N-i},\qquad
 p^{N-i}V^i=V^NF^{N-i}.
\]
All degrees of absolute value at least \(N\) are already
multiples of a truncating generator. These identities prove
\(L_N=(F^N,V^N)\). Taking the quotient gives
\eqref{eq:ch04-coefficient-normal-form}, including independence
of its summands. Its length is
\[
 N+2\sum_{i=1}^{N-1}(N-i)=N^2.
\]
Its constant summand is \(W_N\), so \(p^{N-1}1\ne0\).
\end{proof}

Let \(\phi_N:A_N\to W_N\) be the constant-coefficient map.

\begin{lemma}
\label{lem:ch04-coefficient-identities}
For \(\lambda\in W_N\) and \(z\in A_N\),
\begin{equation}
 \begin{aligned}
 \phi_N(\lambda z)&=\lambda\phi_N(z),&
 \phi_N(z\lambda)&=\phi_N(z)\lambda,\\
 \phi_N(Fz)&=\sigma\bigl(\phi_N(zF)\bigr),&
 \phi_N(zV)&=\sigma\bigl(\phi_N(Vz)\bigr).
 \end{aligned}
 \label{eq:ch04-coefficient-identities}
\end{equation}
It is normalized by \(\phi_N(1)=1\) and
\(\phi_N(F^i)=\phi_N(V^i)=0\) for \(i\geq1\).
\end{lemma}

\begin{proof}
Coefficient multiplication preserves the degree, proving the
first two identities. Only the degree \(-1\) term \(Vb_1\) of
\(z\) contributes to the third identity. Its contributions to
\(Fz\) and \(zF\) are \(pb_1\) and \(p\sigma^{-1}(b_1)\).
Only the degree \(1\) term \(a_1F\) contributes to the fourth,
with contributions \(pa_1\) and \(p\sigma^{-1}(a_1)\).
Changing a coefficient lift changes these products by \(p^N\).
At \(N=1\), all the displayed operator terms vanish.
\end{proof}

\begin{proposition}
\label{prop:ch04-coefficient-bimodule}
Put \(U_N=\operatorname{Hom}_{W_N}({}_{W_N}A_N,W_N)\).
For \(a\in A_N\), \(\lambda\in W_N\), and \(u\in U_N\), set
\begin{equation}
 \begin{aligned}
 (au)(x)&=u(xa),&
 (u\lambda)(x)&=u(\lambda x),\\
 (uF)(x)&=\sigma^{-1}\bigl(u(Fx)\bigr),&
 (uV)(x)&=\sigma\bigl(u(Vx)\bigr).
 \end{aligned}
 \label{eq:ch04-coefficient-bimodule-actions}
\end{equation}
These formulas make \(U_N\) an \(A_N\)-bimodule, and
\begin{equation}
 \Theta_N:A_N\xrightarrow{\sim}U_N,\qquad
 \Theta_N(y)(x)=\phi_N(xy)
 \label{eq:ch04-coefficient-theta}
\end{equation}
is a bimodule isomorphism.
\end{proposition}

\begin{proof}
Right multiplication by \(a\) is left \(W_N\)-linear, so \(au\)
is a member of \(U_N\), and associativity gives
\[
 (a(bu))(x)=u((xa)b)=((ab)u)(x).
\]
The right coefficient action is output multiplication:
\((u\lambda)(x)=\lambda u(x)\). The outer twists in the
operator formulas cancel their semilinearity. For example,
\[
 (uF)(\lambda x)
 =\sigma^{-1}u(\sigma(\lambda)Fx)
 =\lambda(uF)(x).
\]
The calculation for \(uV\) uses \(V\lambda=\sigma^{-1}(\lambda)V\).

For the right action, direct substitution gives
\[
 (uF)V=pu,\qquad (uV)F=pu,
\]
because the two twists cancel and \(FV=VF=p\). It also gives
\[
 (uF)\lambda=(u\sigma(\lambda))F,\qquad
 (uV)\lambda=(u\sigma^{-1}(\lambda))V.
\]
Finally,
\[
 (uF^N)(x)=\sigma^{-N}u(F^Nx)=0,\qquad
 (uV^N)(x)=\sigma^Nu(V^Nx)=0.
\]
Thus the right action factors through \(A_N\).
The left and right actions commute; for example, both
\(((au)F)(x)\) and \((a(uF))(x)\) equal
\(\sigma^{-1}u(Fxa)\). Coefficients and \(V\) give the same
associativity check.

The map \(\Theta_N\) is left linear by associativity. For its
right action, \eqref{eq:ch04-coefficient-identities} gives
\[
 \begin{aligned}
 \Theta_N(y\lambda)(x)&=(\Theta_N(y)\lambda)(x),\\
 \Theta_N(yF)(x)&=\sigma^{-1}\phi_N(Fxy)
                         =(\Theta_N(y)F)(x),\\
 \Theta_N(yV)(x)&=\sigma\phi_N(Vxy)
                         =(\Theta_N(y)V)(x).
 \end{aligned}
\]
Hence it is a bimodule homomorphism.

To prove bijectivity, write
\[
 y=c_0+\sum_{i=1}^{N-1}c_iF^i+\sum_{i=1}^{N-1}V^id_i.
\]
Then
\begin{equation}
 \Theta_N(y)(1)=c_0,\qquad
 \Theta_N(y)(F^i)=p^id_i,\qquad
 \Theta_N(y)(V^i)=p^i\sigma^{-i}(c_i).
 \label{eq:ch04-coefficient-explicit-inverse}
\end{equation}
A left \(W_N\)-linear functional can take any value in
\(p^iW_N\) on the generator of a summand of length \(N-i\),
by \eqref{eq:ch04-coefficient-ann-witt}.
Thus an arbitrary \(u\in U_N\) determines the unique coefficients
\[
 c_0=u(1),\qquad
 d_i=(p^i)^{-1}u(F^i),\qquad
 c_i=\sigma^i\bigl((p^i)^{-1}u(V^i)\bigr).
\]
Here division means the inverse of
\(W_{N-i}\xrightarrow{p^i}p^iW_N\).
This proves bijectivity without treating the cyclic summands
as free \(W_N\)-modules.
\end{proof}

More explicitly, if
\[
 x=a_0+\sum a_iF^i+\sum V^ib_i,\qquad
 y=c_0+\sum c_iF^i+\sum V^id_i,
\]
then
\begin{equation}
 \phi_N(xy)=a_0c_0+
       \sum_{i=1}^{N-1}p^i
           \bigl(a_id_i+\sigma^{-i}(b_ic_i)\bigr).
 \label{eq:ch04-coefficient-pairing}
\end{equation}
This detects every nonzero coefficient in either variable.
For \(k=\mathbf F_p\), the ring is commutative and the pairing
is an ordinary perfect \(\mathbf Z/p^N\)-bilinear pairing.
In general it is balanced between the right coefficient action
on the first argument and the left coefficient action on the
second, and linear for its two outer coefficient actions.

\subsection{The limit and the exact finite-stage annihilator}
\label{subsec:ch04-coefficient-limit}

\begin{proposition}
\label{prop:ch04-coefficient-limit}
Multiplication by \(p\) defines injective \(D\)-bimodule maps
\[
 t_N:A_N\longrightarrow A_{N+1}.
\]
Let \(I=\varinjlim_N(A_N,t_N)\), with structure maps
\(i_N:A_N\hookrightarrow I\), and let \(E=K/W\).
The compatible coefficient maps define
\begin{equation}
 \Phi:I\longrightarrow E,\qquad
 \Phi(i_N(y))=p^{-N}\phi_N(y)\pmod W.
 \label{eq:ch04-coefficient-limit-functional}
\end{equation}
The finite bimodule isomorphisms \(\Theta_N\) commute with
these transitions.
\end{proposition}

\begin{proof}
The identities
\[
 pF^N=VF^{N+1},\qquad pV^N=FV^{N+1}
\]
prove well-definedness in the target quotient.
Since \(p\) is central, \(t_N\) is a bimodule map.
On each old degree \(d\), its coefficient map is the injection
\[
 W_{N-|d|}\xrightarrow{\,p\,}W_{N+1-|d|}.
\]
Thus \(t_N\) is injective. It is not a ring homomorphism:
its values on a product and on the two factors multiplied
together are \(pxy\) and \(p^2xy\).
The direct limit is used as a bimodule.

For the quotient map \(q_N:A_{N+1}\twoheadrightarrow A_N\),
constant coefficients give both compatibilities
\begin{equation}
 \phi_Nq_N=\operatorname{red}_{N}\phi_{N+1},\qquad
 \phi_{N+1}t_N=p\phi_N.
 \label{eq:ch04-coefficient-transition-compatibility}
\end{equation}
The second right-hand side uses the injection
\(W_N\xrightarrow{p}W_{N+1}\).
The maps \(j_N:W_N\to E\), \(a\mapsto p^{-N}a\bmod W\),
identify \(W_N\) with \(E[p^N]\) and satisfy
\(j_{N+1}(pa)=j_N(a)\). This proves
\eqref{eq:ch04-coefficient-limit-functional}.

On the finite duals the transition is
\[
 s_N(u)(x)=p\,u(q_N(x)).
\]
It is a bimodule map, since quotient, multiplication by \(p\),
and Frobenius commute. Equations
\eqref{eq:ch04-coefficient-transition-compatibility} imply
\[
 \Theta_{N+1}t_N=s_N\Theta_N.
\]
The two coefficient identities and both twisted adjoints in
\eqref{eq:ch04-coefficient-identities} consequently hold for
\(\Phi\), with values in \(E\).
\end{proof}

\begin{lemma}
\label{lem:ch04-coefficient-limit-annihilator}
For every \(N\geq1\),
\begin{equation}
 \{z\in I:F^Nz=V^Nz=0\}=i_N(A_N).
 \label{eq:ch04-coefficient-limit-annihilator}
\end{equation}
\end{lemma}

\begin{proof}[Proof by coefficient valuations]
Represent \(z\) in \(A_L\), where \(L\geq N\). All transition
maps are injective, so annihilation can be tested in \(A_L\).
Use left coefficients in the basis \(e_d\).
For a positive degree \(i\geq N\), multiplication by \(V^N\)
contributes \(p^N\) in degree \(i-N\). The target coefficient
has length \(L-i+N\), so vanishing forces the original
coefficient to be divisible by \(p^{L-i}\), and thus to be zero.
For \(0<i<N\), multiplication by \(V^N\) contributes \(p^i\)
in degree \(i-N\), whose coefficient length is \(L-N+i\).
Vanishing is therefore equivalent to divisibility of the
original coefficient by \(p^{L-N}\).
Frobenius twists do not change these valuations.

For negative degrees the same argument uses \(F^N\).
The constant coefficient must likewise be divisible by
\(p^{L-N}\); when \(L=N\), this means that there is no further
condition. Thus all degrees of absolute value at least \(N\)
vanish, and the remaining coefficients are divisible by
\(p^{L-N}\).
These conditions are exactly the image of
\[
 A_N\xrightarrow{\,p^{L-N}\,}A_L.
\]
Conversely that image is killed by \(F^N,V^N\).
Distinct input degrees have distinct output degrees, so no
cancellation was omitted. If multiplication in one direction
leaves the degree range, the opposite operator gives the
condition just used. This proves the assertion.
\end{proof}

\begin{proof}[Proof by coinduced functionals]
Give \(H=\operatorname{Hom}_W({}_WD,E)\) the actions
\eqref{eq:ch04-coefficient-bimodule-actions}, with values in
\(E\). Define
\[
 \Psi:I\longrightarrow H,\qquad
 \Psi(z)(d)=\Phi(dz).
\]
The finite isomorphisms \(\Theta_N\), followed by \(j_N\),
identify \(i_N(A_N)\) with
\(\operatorname{Hom}_W(A_N,E)\): every such functional has
values in \(E[p^N]\). Their transition compatibility proves
that \(\Psi\) is an injective bimodule map and that
\begin{equation}
 \Psi(I)=\bigcup_{N\geq1}\operatorname{Hom}_W(D/(F^N,V^N),E).
 \label{eq:ch04-coefficient-coinduced-model}
\end{equation}
The left action is precomposition with right multiplication.
A functional in \(H\) is annihilated by the two-sided ideal
\(J_N=(F^N,V^N)\) precisely when it vanishes on \(DJ_N=J_N\),
which is precisely factorization through \(A_N\).
Moreover
\[
 J_N=DF^N+DV^N,
\]
since \(F^N,V^N\) commute past coefficients by automorphisms
and commute with \(F,V\). Hence annihilation by \(J_N\) is
equivalent to the two displayed operator equations.
Equation \eqref{eq:ch04-coefficient-coinduced-model} now gives
\eqref{eq:ch04-coefficient-limit-annihilator}.
\end{proof}

\subsection{The comparison at a uniform operator bound}
\label{subsec:ch04-coefficient-uniform}

\begin{proposition}
\label{prop:ch04-coefficient-uniform-duality}
Let \(M\) be a left \(D\)-module. Assume that fixed positive
integers \(r,s\) satisfy \(F^rM=V^sM=0\).
For every \(N\geq\max(r,s)\), every \(D\)-linear map \(M\to I\)
lands in \(i_N(A_N)\), and
\begin{equation}
 \operatorname{Hom}_D(M,I)
 \simeq\operatorname{Hom}_{A_N}(M,A_N)
 \simeq\operatorname{Hom}_{W_N}(M,W_N).
 \label{eq:ch04-coefficient-uniform-duality}
\end{equation}
There is a level-independent right \(D\)-module isomorphism
\begin{equation}
 \operatorname{Hom}_D(M,I)
 \xrightarrow[\sim]{\,\Phi\circ-\,}
 \operatorname{Hom}_W(M,E).
 \label{eq:ch04-coefficient-matlis-comparison}
\end{equation}
If \(p^mM=0\), this last target is canonically
\(\operatorname{Hom}_{W_m}(M,W_m)\) via \(j_m\).
Its right action is
\begin{equation}
 (g\lambda)(x)=g(\lambda x),\qquad
 (gF)(x)=\sigma^{-1}g(Fx),\qquad
 (gV)(x)=\sigma g(Vx).
 \label{eq:ch04-coefficient-dual-actions}
\end{equation}
No finite-generation hypothesis on \(M\) is needed.
\end{proposition}

\proofidea
The uniform annihilator bound places the image of every map
in the same finite stage. The coefficient pairing then turns
the comparison into an explicit coinduction adjunction.

\begin{proof}
The image of a \(D\)-linear map \(M\to I\) is annihilated by
\(F^N,V^N\), so Lemma~\ref{lem:ch04-coefficient-limit-annihilator}
puts it in \(i_N(A_N)\). Also \(p^N=F^NV^N\) kills \(M\).
The remaining comparison sends
\[
 f\longmapsto\phi_N\circ f.
\]
For a \(W_N\)-linear map \(g:M\to W_N\) and \(m\in M\), let
\(f_g(m)\) be the unique element of \(A_N\) satisfying
\[
 \Theta_N(f_g(m))(d)=g(dm)\qquad(d\in A_N).
\]
Such an element exists uniquely by
Proposition~\ref{prop:ch04-coefficient-bimodule}.
For \(a\in A_N\),
\[
 \Theta_N(f_g(am))(d)=g(dam)
       =(a\Theta_N(f_g(m)))(d),
\]
so \(f_g\) is \(A_N\)-linear. Evaluation at \(d=1\) gives
\(\phi_Nf_g=g\). Conversely, \(D\)-linearity of \(f\) gives
\[
 \phi_Nf(dm)=\phi_N(df(m))=\Theta_N(f(m))(d),
\]
which recovers \(f\). The constructions are natural in \(M\).

The first Hom module has a right action by multiplication in
\(I\), or in its finite stage. The coefficient identities give
exactly \eqref{eq:ch04-coefficient-dual-actions}; for instance,
\[
 \phi_N(f(m)F)
 =\sigma^{-1}\phi_N(Ff(m))
 =\sigma^{-1}\phi_N(f(Fm)).
\]
The calculation for \(V\) uses the other twisted adjoint.

Increasing \(N\) sends \(f\) to \(t_Nf\), and sends
\(\phi_Nf\) to \(p\phi_Nf\). Since \(j_{N+1}(pa)=j_N(a)\),
the resulting \(E\)-valued dual is independent of the chosen
operator bound. If \(p^mM=0\), every map to \(E\) has values
in \(E[p^m]=j_m(W_m)\), giving the asserted coefficient
comparison. These identifications commute with Frobenius.
For \(m'\geq m\), the compatible coefficient transition is
\(g\mapsto p^{m'-m}g\).
In particular one may use any \(m\) annihilating \(M\);
the operator assumptions imply \(p^{\min(r,s)}M=0\).
\end{proof}

The finite-stage conclusion follows from the uniform
annihilator computation. It does not rely on interchanging
\(\operatorname{Hom}\) with a filtered colimit.

\begin{corollary}
\label{cor:ch04-coefficient-classical-dual}
The anti-involution of \(D\) fixing \(W\) and interchanging
\(F,V\) converts the right dual above into the left dual with
\begin{equation}
 (F\star g)(m)=\sigma(g(Vm)),\qquad
 (V\star g)(m)=\sigma^{-1}(g(Fm)),\qquad
 (\lambda\star g)(m)=\lambda g(m).
 \label{eq:ch04-coefficient-left-dual}
\end{equation}
On finite-\(W\)-length modules with the stated operator bounds,
this is an exact duality, and the natural double-dual map is
an isomorphism.
\end{corollary}

\begin{proof}
Let \(\iota\) fix \(W\) and exchange \(F,V\), reversing products.
It preserves the relations; for example the image of
\(F\lambda=\sigma(\lambda)F\) is
\(\lambda V=V\sigma(\lambda)\).
Define \(a\star g=g\iota(a)\). Formula
\eqref{eq:ch04-coefficient-left-dual} follows directly.
If \(F^rM=V^sM=0\), the left dual is killed by \(F^s,V^r\).

The underlying dual is \(\operatorname{Hom}_W(M,E)\), with
the left formulas of Oda's Definition 3.5. Its finite-length
duality assertion is the classical result
\citep[Proposition 3.9(ii), p.~83]{TomeAOda1969}.
\end{proof}

Oda's Definition 3.5 is on p.~82. The finite
coefficient-functional realization and its uniform-bound
comparison with \(I\) have been proved above.

\subsection{Elementwise operator bounds and their limits}
\label{subsec:ch04-coefficient-elementwise}

\begin{corollary}
\label{cor:ch04-coefficient-elementwise}
Suppose that, for every \(m\in M\), some positive integer
\(N\), depending on \(m\), satisfies \(F^Nm=V^Nm=0\).
Then
\[
 \operatorname{Hom}_D(M,I)
 \xrightarrow[\sim]{\,\Phi\circ-\,}
 \operatorname{Hom}_W(M,E)
\]
is still an isomorphism of right \(D\)-modules with
\eqref{eq:ch04-coefficient-dual-actions}.
If a fixed \(p^a\) kills \(M\), its target is also the
compatible \(W_a\)-valued dual.
\end{corollary}

\begin{proof}
For \(g\in\operatorname{Hom}_W(M,E)\) and \(m\in M\), consider
the functional \(d\mapsto g(dm)\) on \(D\).
Since
\[
 (F^N,V^N)=DF^N+DV^N,
\]
the hypothesis on \(m\) makes it factor through \(A_N\).
By \eqref{eq:ch04-coefficient-coinduced-model}, it has a unique
inverse image \(f_g(m)\in I\) under \(\Psi\).
In the ambient coinduced module,
\[
 \Psi(f_g(am))(d)=g(dam)
       =(a\Psi(f_g(m)))(d).
\]
Injectivity of \(\Psi\) proves additivity and \(D\)-linearity
of \(f_g\), independently of the chosen pointwise bounds.
Evaluation at \(d=1\) gives \(\Phi f_g=g\); conversely a
\(D\)-linear \(f\) satisfies
\(\Psi(f(m))(d)=\Phi(f(dm))\), recovering \(f\).
The right-action calculation is unchanged.
If \(p^aM=0\), the values of \(g\) lie in \(E[p^a]=j_a(W_a)\).
\end{proof}

\begin{proposition}
\label{prop:ch04-coefficient-scope-examples}
An elementwise operator bound need not give a common finite
stage for a map \(M\to I\), and the right dual need not itself
have elementwise nilpotent \(F,V\).
Furthermore, an infinite module with invertible \(F\) can have
a nonzero \(D\)-linear map into \(I\).
\end{proposition}

\begin{proof}
For the first assertions take \(k=\mathbf F_p\), \(V=0\), and
\[
 M=\bigoplus_{j\geq1}k[F]/(F^j).
\]
In block \(j\), choose a basis \(e_{j,0},\ldots,e_{j,j-1}\)
with \(Fe_{j,a}=e_{j,a-1}\) for \(a>0\) and \(Fe_{j,0}=0\).
Define \(g:M\to k\) to be one on every \(e_{j,0}\) and zero
on all other basis vectors. This is a well-defined functional
on the direct sum. For every \(q\geq0\),
\[
 (gF^q)(e_{q+1,q})=1.
\]
Thus \(g\) is not killed by any right \(F\)-power.
After the anti-involution, the corresponding left dual
element is not killed by any \(V\)-power.
The preceding corollary gives the associated map \(f_g:M\to I\).
If its image lay in \(i_N(A_N)\), right multiplication by
\(F^N\) would kill \(f_g\), contrary to this calculation.
In particular,
\[
 \varinjlim_N\operatorname{Hom}_D(M,A_N)
 \longrightarrow\operatorname{Hom}_D(M,I)
\]
need not be surjective. This example already has the fixed
coefficient bound \(pM=0\).

For the last assertion, still over \(k=\mathbf F_p\), put
\[
 z_j=i_{j+1}(V^j)\quad(j\geq0).
\]
The normal form and the injective transitions show that
\(z_j\ne0\). They satisfy \(pz_j=Vz_j=0\), \(Fz_0=0\), and
\[
 Fz_j=i_{j+1}(pV^{j-1})=i_j(V^{j-1})=z_{j-1}
 \qquad(j\geq1).
\]
Make \(k[T,T^{-1}]\) a \(D\)-module by letting \(F\) act as
multiplication by \(T\) and \(V\) act as zero.
Its \(F\) is invertible. The map
\[
 T^{-j}\longmapsto z_j\quad(j\geq0),\qquad
 T^a\longmapsto0\quad(a\geq1)
\]
is nonzero and \(D\)-linear: the displayed chain verifies
commutation with \(F\), and \(V,p\) vanish on both sides.
Hence local nilpotence in the target alone does not force
vanishing of maps from infinite modules with invertible \(F\).
\end{proof}

These are scope consequences of the coinduced-functional
description. The uniform theorem remains the finite-stage
comparison stated in the source; no novelty claim is attached
to the additional consequences.

\subsection{The individual corrections and their diagnostics}
\label{subsec:ch04-coefficient-diagnostics}

\begin{proposition}
\label{prop:ch04-coefficient-diagnostics}
The following distinctions are necessary.
\begin{enumerate}
\item The finite ring \(D/(F^{n+1},V^{n+1})\) has coefficient
dual target \(W_{n+1}\), not length \(n\).
\item Repeating precomposition with \(F\) in the right-\(V\)
formula can violate \(FV=p\).
\item Left multiplication on the dual uses precomposition
with right multiplication on the ring. In particular
\((Vu)(x)=u(xV)\).
\item The two coefficient actions generally differ, and the
Frobenius twists in the coefficient identities cannot be omitted.
\item The mixed-power value is \(\phi_N(F^iV^i)=p^i\).
\item The realization by \(I\) does not give the full Witt dual
for every finite-length module with an invertible operator.
\end{enumerate}
\end{proposition}

\begin{proof}
For the first assertion, \(p^n1\ne0\) in the displayed quotient,
but any \(W\)-linear functional with values in \(W_n\) kills
every product involving \(p^n1\). At \(n=0\), the proposed
target \(W_0=0\) already loses the nonzero ring \(k\).

For the second, take \(k=\mathbf F_p\), \(M=k^3\),
\(F=J_3\), and \(V=0\). This is a \(D\)-module.
The erroneous dual operators are both \(J_3^t\), whose product
\((J_3^t)^2\) is nonzero, whereas \(pM=0\).
In a basis with \(Fe_2=e_1\), \(Fe_1=e_0\), \(Fe_0=0\),
the dual vector \(\epsilon_0\) satisfies
\((\epsilon_0F)V=\epsilon_2\ne0\).
This works also in characteristic two.

For the third, the literal later left-\(V\) entry on the
page uses \(u(Fx)\). Already when \(\sigma=1\),
\(N=2\), \(u=\phi_2\), and \(x=V\), it gives \(p\), whereas
the required \(u(xV)\) gives \(\phi_2(V^2)=0\).
Correcting only \(F\) to \(V\) still leaves a side error:
take \(k=\mathbf F_{p^2}\) and
\(\lambda\in W_2\) with non-Frobenius-fixed residue.
Then
\[
 \phi_2(V\lambda F)=p\sigma^{-1}(\lambda)
       \ne p\lambda=\lambda\phi_2(VF).
\]
Thus untwisted precomposition with left multiplication by
\(V\) need not even preserve left \(W_2\)-linearity.

For the fourth, take \(u=\Theta_2(V)\), so \(u(F)=p\).
The correct actions give
\[
 (\lambda u)(F)=p\sigma(\lambda),\qquad
 (u\lambda)(F)=p\lambda,
\]
which differ for the same choice of \(\lambda\).
Also, with \(z=\lambda V\),
\[
 \phi_2(Fz)=p\sigma(\lambda)\ne p\lambda=\phi_2(zF).
\]
This detects omission of the Frobenius twist independently
of the prime-field test.

For the fifth, \(F^iV^i=p^i\) gives the asserted value.
It is nonzero for \(1\leq i<N\) and zero for \(i\geq N\).
The pure positive-power normalization is a different statement.

Finally let \(M=k\), \(F=\sigma\), and \(V=0\).
Its \(W_1\)-linear dual is \(k\ne0\). If \(f:M\to I\) is
\(D\)-linear, then \(z=f(1)\) satisfies \(Fz=z\).
Since \(z\) belongs to a finite stage, some power of \(F\)
kills it, forcing \(z=0\) and hence \(f=0\).
The example with \(V=\sigma^{-1}\) and \(F=0\) is analogous.
\end{proof}

\subsection{Source versions and attribution}
\label{subsec:ch04-coefficient-source-versions}

The finite coefficient-functional problem occurs in cote~9, scan~5 \cite{GrothCote9}, cote~9, scan~7 \cite{GrothCote9}, and cote~9, scan~8 \cite{GrothCote9}. The coefficient realization proved here
keeps the finite truncation length and the two scalar actions
explicit. The formulas for the classical dual are those of
Oda, Definition~3.5 and Proposition~3.9(ii), pp.~82--83
\citep{TomeAOda1969}.

Two source distinctions affect the reading.
First, cote~9, scan~7 \cite{GrothCote9} defines its \(A_n\) using \(F^{n+1},V^{n+1}\),
so the finite pairing requires \(W_{n+1}\).
Its separate comparison for a module killed by \(F^n,V^n\)
correctly uses \(W_n\), represented by the preceding finite
ring. There is no global replacement of every coefficient
index on that page.

Second, on cote~9, scan~7 \cite{GrothCote9} the Hom-adjunction line lies
inside a deletion marker. The underlined finite bimodule display lies
outside that marker, but it has also been read as canceled.
The proof of the corrected theorem does not depend on which reading
is right.

On cote~9, scan~8 \cite{GrothCote9}, the top right-\(V\) entry repeats \(F\).
The later right entry uses \(V\), while its left-\(V\) entry
still uses left multiplication by \(F\).
The correct left entry changes both the operator and its side.
The margin warning that the coefficient actions differ is
mathematically justified by
Proposition~\ref{prop:ch04-coefficient-diagnostics}.
On cote~9, scan~5 \cite{GrothCote9}, the deleted mixed-power zero assertion remains
distinct from the valid pure-power normalization.

%% file: chapters/ch04_cote43_completion.tex
\section[Character duals and operator topologies]{Character duals and the topology of Dieudonn\'e operators}
\label{sec:ch04-c43-completion}

The charts in cote~43 pass between finite groups, affine groups and
formal objects. The passage requires two additional choices: a topology
on the dual or operator algebra, and the category in which a limit is
taken. We make these choices explicit. The finite calculations already
proved in Sections~\ref{sec:ch04-infinite-fv},
\ref{sec:ch04-formal-additive-dual} and
\ref{sec:ch04-coefficient-duality} remain the starting points.

\subsection{Characters and finite coalgebra pieces}
\sourceplace{43}{188--189, 192}

\begin{proposition}[Group-like elements and continuous evaluation]
\label{prop:ch04-c43-characters}
Let $G=\Spec A$ be an affine group over a commutative ring $k$.
Its characters to $\GG_m$ correspond to elements $f\in A$ with
\[
 \Delta(f)=f\otimes f,\qquad \varepsilon(f)=1.
\]
If the underlying $k$-module of $A$ is free and
$A^\vee=\Hom_k(A,k)$ has the topology of pointwise convergence
with $k$ discrete, evaluation induces an isomorphism
\[
 A\xrightarrow{\sim}\Hom_{k,\mathrm{cont}}(A^\vee,k).
\]
\end{proposition}

\begin{proof}
The antipode identity gives $S(f)f=1$, so the two displayed
conditions already imply that $f$ is a unit. They therefore give
exactly the Hopf homomorphism $k[z,z^{-1}]\to A$ defining a
character. For the second assertion, choose a basis $(e_i)$.
Then $A^\vee=\prod_i k$ with its product topology. A continuous
linear map to discrete $k$ kills the submodule of families zero
on some finite set of coordinates. It is consequently a finite
linear combination of coordinate evaluations, and uniquely is
evaluation at the corresponding element of $A$.
\end{proof}

\begin{proposition}[The continuous character dual over a field]
\label{prop:ch04-c43-coalgebra-dual}
Let $k$ be a field and $G=\Spec A$ a commutative affine group,
without a finite-type assumption. Its character functor on
discrete $k$-algebras is represented by
\[
 D(G)=\varinjlim_C\Spec(C^\vee),
\]
where $C$ ranges over the finite-dimensional subcoalgebras of
$A$. This is a group object represented by an ind-finite scheme.
The finite pieces in this presentation need not be subgroup
schemes.
\end{proposition}

The classical coalgebra input is that every finite-dimensional
subspace of a coalgebra over a field is contained in a
finite-dimensional subcoalgebra. In the cocommutative case used
here it is Demazure, I, \S6(c), lemma and theorem, pp.~11--13;
the resulting Cartier duality is II, \S4, Theorem~(1), p.~27
\citep{TomeACh04Demazure1972}. The following argument also
specifies the functor on arbitrary discrete test algebras.

\begin{proof}
The annihilator $C^\perp$ is an open ideal of the convolution
algebra $A^\vee$, and its quotient is $C^\vee$. A group-like
element of $C\otimes_k R$ is exactly a unital algebra map
$C^\vee\to R$. Every element of $A\otimes_k R$ lies in such
a $C\otimes_k R$, and the coalgebra identity can be tested
there, since the tensor inclusions are injective. The preceding
proposition therefore identifies the displayed colimit with
$\Hom_{R\text{-groups}}(G_R,\GG_{m,R})$.

The image of $C\otimes C'$ under multiplication in $A$ is a
finite-dimensional subcoalgebra. It supplies the group law on
the colimit; inverse uses $S(C)$, and identity uses $k\cdot1$.
Cocommutativity makes every $C^\vee$ commutative, as required
for its spectrum. Inclusions of coalgebras give closed
immersions of the finite schemes. They do not assert that the
finite coalgebras are subalgebras of $A$.
\end{proof}

Over a ring, the same proof is valid under an explicit directed
exhaustion by finite projective subcoalgebras which are direct
summands of $A$, with their tensor inclusions into $A\otimes A$
injective. Direct summands allow functionals to extend and
remain injective after base change. The field theorem does not
establish that exhaustion over an arbitrary ring.

\begin{remark}[Finite schemes versus finite subgroup schemes]
\label{rem:ch04-c43-indfinite-scope}
The character theorem gives $D(\GG_m)=\underline{\ZZ}$;
see Theorem~\ref{thm:ch04-diagonalizable-characters}.
Finite subsets give an ind-finite presentation of this constant
scheme, but $\ZZ$ has no nonzero finite subgroup. Thus a group
represented by an ind-finite scheme is a broader notion than a
filtered union of finite subgroup schemes. Likewise
$D(\ZZ/\ell\ZZ)=\mu_\ell$; an identification with the constant
$\ZZ/\ell\ZZ$ requires the relevant roots of unity and the
choice of a primitive root. The $p$-primary dual pairs remain
those of Theorem~\ref{thm:ch04-finite-cartier-duality}.
\end{remark}

\begin{proposition}[The additive dual and its restricted hyperalgebra]
\label{prop:ch04-c43-additive-hyperalgebra}
In characteristic $p$, the continuous dual of $\GG_a$ from
Proposition~\ref{prop:ch04-formal-additive-dual} has
infinite-dimensional tangent space. Its continuous dual
coalgebra, with its algebra structure, is $k[t]$ with $t$
primitive. This Hopf algebra is the restricted enveloping
algebra of the free restricted Lie algebra on one generator.
These assertions do not identify the character dual with the
ordinary one-dimensional additive formal group.
\end{proposition}

\begin{proof}
On $k[\epsilon]/(\epsilon^2)$ a character has the form
$1+\epsilon q(t)$, where $q(t+u)=q(t)+q(u)$. These are exactly
the additive polynomials $\sum_{r\geq0}a_rt^{p^r}$ with
finite support. Their coefficients give an infinite-dimensional
tangent space. The ordinary additive formal group has tangent
dimension one.

Proposition~\ref{prop:ch04-formal-additive-dual} constructs the
continuous dual by transposing $k[t]$. Its hyperalgebra is
therefore $k[t]$ itself. The free restricted
Lie algebra on a generator $e$ is abelian, with basis
$e_r=e^{[p]^r}$ and $e_r^{[p]}=e_{r+1}$. Its restricted
enveloping algebra has generators $e_r$ and relations
$e_r^p=e_{r+1}$. Eliminating $e_r$ for $r>0$ identifies it with
$k[e_0]$, with $e_0$ primitive. This proves the claimed
interpretation of the restricted-enveloping entry on scan~189.
The formal coordinate algebra is the continuous dual of this
enveloping algebra, not the enveloping algebra itself.
\end{proof}

The characteristic-$p$ formulas for this coordinate algebra and
its $F,V$ operators are already proved in
Proposition~\ref{prop:ch04-formal-additive-dual}. In particular,
$F=0$ and $V$ is a noninvertible monomorphism. The completed
tensor product in that construction remains essential.

\subsection{Which topology detects an epimorphism?}
\sourceplace{43}{173, 176, 178, 180}

The finite implications must keep their finite hypotheses.
Example~\ref{ex:ch04-infinite-frobenius} gives a Frobenius
monomorphism which is not invertible; the constant
$\QQ_p/\ZZ_p$ gives a Verschiebung epimorphism which is not
invertible. The elementary table also shows that Frobenius on
$\GG_a$ is an epimorphism while $V=0$. A statement about
``separability'' must distinguish reducedness of the group
from separability of its Frobenius morphism.

\begin{counterexample}[An fpqc epimorphism which is not an fppf epimorphism]
\label{ex:ch04-c43-infinite-fppf}
Let $k$ be perfect of characteristic $p$, and let
$G=\prod_{i\geq1}\GG_a$ be the affine group with coordinate
ring $k[x_1,x_2,\ldots]$. Its Frobenius is faithfully flat,
hence an epimorphism for the fpqc topology, but is not an
epimorphism of fppf sheaves.
\end{counterexample}

\begin{proof}
The coordinate inclusion $k[x_i^p:i\geq1]\subset k[x_i:i\geq1]$
is free, with basis the finite-support monomials whose
exponents are all below $p$. It is faithfully flat.

Put $K=k(t_1,t_2,\ldots)$ and consider the point $(t_i)\in G(K)$.
An fppf local lift would supply all the $p$th roots of the $t_i$
on a nonempty scheme locally of finite presentation over $K$.
Choose a nonempty affine finite-type open in one covering
member and then a closed point. Its residue field is a finite
extension of $K$ containing all these roots. Adjoining the
first $r$ roots has degree $p^r$, for every $r$, because the
$t_i$ are algebraically independent. No finite extension can
contain all of them. Thus this point has no fppf local lift.
\end{proof}

There is a further distinction in the proalgebraic category.
The perfection $\GG_a^{\mathrm{perf}}=\varprojlim_F\GG_a$
has invertible Frobenius and a nonzero affine unipotent quotient
$\GG_a$ in the faithfully flat sense. The coordinate inclusion
$k[t]\subset k[t^{1/p},t^{1/p^2},\ldots]$ is faithfully flat:
it is a filtered union of finite free extensions and its fibers
are nonzero. Thus invertible Frobenius does not exclude
algebraic unipotent quotients in this category. This is not a
claim that the projection is an fppf epimorphism.

The imperfect-field issue has a different cause.
Example~\ref{ex:ch04-imperfect-reduction} already supplies a
finite unipotent group whose reduction is not a subgroup,
whereas Proposition~\ref{prop:ch04-perfect-reduced-subgroup}
proves the perfect-field assertion. In that counterexample the
identity component is $\alpha_2$, whose reduction is the
identity point. Failure for the whole reduction therefore
does not settle every question about the reduced identity
component or its field of definition in the source diagrams.

\subsection{A specified completed operator ring}
\sourceplace{43}{197, 200}

Use the ring $D$ of \eqref{eq:ch04-coefficient-ring}, over the
perfect field $k$, and put
\[
 \mathfrak m=(F,V),\qquad
 \widehat D_{F,V}=\varprojlim_n D/\mathfrak m^n,
 \qquad \widehat D_F=\varprojlim_n D/(F^n).
\]
These are different completions. In particular $p=FV$ has
$\mathfrak m$-adic order two.

\begin{proposition}[Completed normal form and its two left products]
\label{prop:ch04-c43-completed-normal-form}
Every element of $\widehat D_{F,V}$ has a unique expression
\begin{equation}
 x=w+\sum_{i\geq1}a_iF^i+\sum_{j\geq1}b_jV^j,
 \qquad w,a_i,b_j\in W(k).
 \label{eq:ch04-c43-normal-form}
\end{equation}
All coefficients in this display are on the left. The two
series converge in the $\mathfrak m$-adic topology, with no
additional condition on their coefficient sequences. Their
left products are
\begin{align}
 Fx={}&p\sigma(b_1)+\sigma(w)F
       +\sum_{i\geq1}\sigma(a_i)F^{i+1}
       +\sum_{j\geq1}p\sigma(b_{j+1})V^j,
       \label{eq:ch04-c43-left-F}\\
 Vx={}&p\sigma^{-1}(a_1)+\sigma^{-1}(w)V
       +\sum_{i\geq1}p\sigma^{-1}(a_{i+1})F^i
       +\sum_{j\geq1}\sigma^{-1}(b_j)V^{j+1}.
       \label{eq:ch04-c43-left-V}
\end{align}
\end{proposition}

\begin{proof}
The finite normal form is
Proposition~\ref{prop:ch04-coefficient-normal-form}; move its
right $V$-coefficients to the left by the stated scalar
relations. The ideals $J_N=(F^N,V^N)$ satisfy
\[
 \mathfrak m^{2N-1}\subseteq J_N\subseteq\mathfrak m^N.
\]
Indeed every word of length $2N-1$ contains at least $N$
copies of one of the commuting operators, and coefficients
commute past them by automorphisms. The two filtrations are
cofinal. Taking inverse limits of the finite coefficient
summands in \eqref{eq:ch04-coefficient-normal-form} gives
exactly \eqref{eq:ch04-c43-normal-form}, with each fixed
coefficient completed $p$-adically. It proves uniqueness as
well as existence.

More precisely, $p^qF^i$ and $p^qV^i$ have weight $2q+i$.
In degree $i$, membership in $\mathfrak m^n$ means divisibility
of its coefficient by
\[
 p^{\max(0,\lceil(n-i)/2\rceil)}.
\]
Reducing words by $FV=p$ proves both inclusions in this
description. Thus every quotient uses only finitely many
coefficient digits and the products of the series converge.

For finite sums, commute coefficients to the left and use
$FV^j=pV^{j-1}$ and $VF^i=pF^{i-1}$.
This gives \eqref{eq:ch04-c43-left-F} and
\eqref{eq:ch04-c43-left-V}. Continuity proves them in the
completion. Only $a_1F$ can contribute a constant to $Vx$;
its contribution is $p\sigma^{-1}(a_1)$.
\end{proof}

The last observation fixes the unfixed index in the constant
term on scan~200. It is separate from the choice of completion.
For example $V(a_2F^2)=p\sigma^{-1}(a_2)F$ has no constant
term at all.

\begin{proposition}[Localization is not completion]
\label{prop:ch04-c43-laurent-topologies}
Algebraically inverting $F$ gives
\[
 D[F^{-1}]=W[F,F^{-1};\sigma],\qquad V=pF^{-1},
\]
with finite sums, and
\[
 F^{-1}w=\sigma^{-1}(w)F^{-1},\qquad
 wF=F\sigma^{-1}(w).
\]
This operation does not invert $p$. A formal Laurent series
ring $W((F;\sigma))$ instead permits an arbitrary positive
tail and only finitely many negative powers. Its $p$-adic
completion consists of series
\[
 \sum_{i\in\ZZ}c_iF^i,\qquad c_i\in W,
 \qquad c_i\longrightarrow0\quad(p\text{-adically as }i\to-\infty).
\]
In the latter ring, $\widehat D_{F,V}$ is the subring specified
by $c_{-j}\in p^jW$ for every $j\geq1$.
\end{proposition}

\begin{proof}
The finite normal form embeds $D$ into the skew Laurent ring
by $F\mapsto F$, $V\mapsto pF^{-1}$, and adjoining $F^{-1}$
gives the whole displayed localization. Its commutations
follow by multiplying $Fw=\sigma(w)F$ by $F^{-1}$ on the
appropriate side.

Modulo $p^n$, a Laurent series has a finite negative tail.
A compatible inverse system of such series is therefore
exactly the stated $p$-adically vanishing negative tail. The
coefficient of $F^r$ in a product is
$\sum_i c_i\sigma^i(d_{r-i})$. As $i$ tends to either end,
one factor belongs to a negative tail, so this sum converges
$p$-adically. Finally substitute $V^j=p^jF^{-j}$ in
\eqref{eq:ch04-c43-normal-form}. The divisibility condition
is necessary and sufficient for unique coefficients $b_j$.
\end{proof}

The literal negative-coefficient condition on scan~197 is
eventual zero. Replacing it by convergence requires a chosen
topology, such as the one just specified; the notation alone
does not make the replacement. Its simultaneous infinite
$V$-tail also needs that interpretation. After $F$ is
invertible, the ideal $(F,V)$ is the unit ideal, so completing
the localized ring with respect to that ideal gives zero.
One cannot carry the earlier topology through inversion
without specifying a different topology.

\subsection{The action on nilpotent Witt covectors}
\sourceplace{43}{199}

Use the length conventions of
\S\ref{subsec:ch04-witt-operators}: $T_n$ increases the
length and $V_n$ preserves it. Put
\[
 W_{n,r}=\ker(F_n^r:W_n\to W_n),\qquad
 \overline W_n=\bigcup_{r\geq1}W_{n,r},\qquad
 U=\varinjlim_n(\overline W_n,T_n).
\]
For a $k$-algebra $B$, a point of $\overline W_n(B)$ is
exactly a Witt vector all of whose coordinates are nilpotent.

\begin{proposition}[Pointwise bounds and a continuous completed action]
\label{prop:ch04-c43-nilpotent-covectors}
The action of Proposition~\ref{prop:ch04-covector-scalar-action}
restricts to $U$, with scalar $a\in W(k)$ acting at length
$n$ by $\sigma^{1-n}(a)$. Together with $F,V$ it makes
each $U(B)$ a continuous discrete $\widehat D_{F,V}$-module.
If $u$ is represented in $W_{n,r}(B)$, then
\[
 F^ru=0,\qquad V^nu=0,\qquad
 p^{\min(n,r)}u=0,\qquad \mathfrak m^{n+r-1}u=0.
\]
There is no uniform exponent annihilating the whole functor
by $F$ or by $p$.
\end{proposition}

\begin{proof}
The compatibility of the stage-dependent scalar with $T_n$
is already proved in
Proposition~\ref{prop:ch04-covector-scalar-action}. It
preserves the nilpotent-coordinate locus. The operators
commute with the transitions and satisfy $FV=VF=p$ by
\eqref{eq:ch04-witt-fv}. On a point of $W_{n,r}$ the first
two bounds follow respectively from its definition and from
the fixed-length shift. Their product gives the bound for
$p$. Every operator word of length $n+r-1$ contains at least
$r$ copies of $F$ or at least $n$ copies of $V$; this proves
the ideal bound.

An element of the completed ring acts by reducing modulo
an open ideal annihilating the given point. Independence of
the chosen ideal follows by passing to a smaller common
ideal. This defines the unique continuous extension of the
$D$-action. Both operator tails in the normal form are
pointwise finite, and the coefficient action factors through
a finite Witt quotient.

For any $N\geq1$, take $B=k[t]/(t^{p^N+1})$.
The length-one vector $t$ belongs to the nilpotent locus but
has $F^N(t)=t^{p^N}\ne0$. At length $N+1$, the vector
$(t,0,\ldots,0)$ has
\[
 p^N(t,0,\ldots,0)=(0,\ldots,0,t^{p^N})\ne0.
\]
The length-increasing transitions are injective, so these
nonvanishings remain true in $U(B)$. This rules out the
unqualified uniform bounds.
\end{proof}

Thus the two boxed nilpotence assertions on scan~199 have
valid stagewise and elementwise readings. The displayed
continuous action answers the separate question about an
action of the completed ring under the specified topology.
It does not identify this finite-support nilpotent object
with a covector functor allowing arbitrary infinite tails.

\subsection{The finite sector and the variance of limits}
\sourceplace{43}{197, 200}

\begin{proposition}[Which finite groups see this completion?]
\label{prop:ch04-c43-finite-sector}
Under finite perfect-field Dieudonn\'e theory, finite
local-local commutative group schemes correspond
contravariantly to finite-length continuous discrete
$\widehat D_{F,V}$-modules. Here local-local means that the
group and its Cartier dual are both connected. Nonzero
finite $p$-primary \emph{étale} and multiplicative groups
are excluded from this completed sector; prime-to-$p$
groups lie outside the $p$-typical dictionary altogether.
\end{proposition}

\begin{proof}
Finite Dieudonn\'e theory identifies the local-local condition
with nilpotence of both $F$ and $V$; see
\citet[III, \S6, pp.~65--69]{TomeACh04Demazure1972} and
the finite dictionary above. If $F^rM=V^sM=0$, then
$\mathfrak m^{r+s-1}M=0$, so the action extends uniquely
to the completion. Conversely a finite-length continuous
discrete module is killed by a power of $\mathfrak m$:
$\widehat D_{F,V}/\mathfrak m=k$, and every $1-x$ with
$x\in\mathfrak m$ is invertible by its convergent geometric
series. Thus the residue simple module is $k$, and a
composition series of length $l$ gives
$\mathfrak m^lM=0$. Both operators are nilpotent.

On a nonzero finite $p$-primary \emph{étale} group $F$
is invertible; on a nonzero finite $p$-primary multiplicative
group $V$ is invertible.
Neither can act invertibly on a nonzero module killed by
a power of that operator. Already $\ZZ/p\ZZ$ and $\mu_p$
show why this completion cannot classify all finite groups.
\end{proof}

The same finite anti-equivalence extends, with its variance,
to systems:
\[
 \begin{array}{c|c}
 \text{group systems in the finite local-local category}
   &\text{module systems}\\ \hline
 \operatorname{Pro}&\operatorname{Ind}\text{ of finite-length modules}\\
 \operatorname{Ind}&\operatorname{Pro}\text{ of finite-length modules}.
 \end{array}
\]
The first module category is the category of discrete modules
whose elements are killed by powers of $\mathfrak m$.
Indeed each such element generates a quotient of some
$\widehat D_{F,V}/\mathfrak m^n$, which has finite length.
The second has its inverse-limit topology and continuous
maps. Composing with Cartier duality supplies a covariant
convention if desired, but does not permit the variance to
change without naming that composition.

These system statements do not say that an arbitrary
continuous linear dual is again discrete. The precise
coefficient-duality bounds and its failure to commute with
a uniform finite-stage bound are already in
Corollary~\ref{cor:ch04-coefficient-elementwise} and
Proposition~\ref{prop:ch04-coefficient-scope-examples}.

\subsection{A precise replacement for ``reasonable formal groups''}
\sourceplace{43}{197, 200}

\begin{theorem}[Classical connected formal-group comparison]
\label{thm:ch04-c43-formal-classical}
Let $k$ be perfect. Connected commutative formal groups of
finite type over $k$ are contravariantly equivalent to
finitely generated $\widehat D_F$-modules $M$ for which
$M/FM$ has finite $W$-length, equivalently finite
$k$-dimension. The functor is
\[
 M(G)=\varprojlim_n M(\ker F_G^n).
\]
The group is finite exactly when $M$ has finite $W$-length,
equivalently when $F^nM=0$ for all sufficiently large $n$.
It is smooth exactly when $F:M\to M$ is injective; in that
case
\[
 \dim G=\operatorname{length}_W(M/FM)=\dim_k(M/FM).
\]
\end{theorem}

This is Demazure, III, \S9, theorem, p.~72
\citep{TomeACh04Demazure1972}. Its ring is explicitly the
$F$-completion. Finite generation here is over that ring,
not finite rank over $W(k)$. The theorem also specifies the
topology through its inverse-limit construction. We invoke
this classical reconstruction theorem rather than infer an
equivalence from the word ``reasonable'' on the leaf.

\begin{proposition}[The corresponding $(F,V)$-complete sector]
\label{prop:ch04-c43-formal-sector}
Within the preceding theorem, the formal groups whose finite
Frobenius kernel $\ker F_G$ is local-local correspond to
finitely generated, separated and complete continuous
$\widehat D_{F,V}$-modules $M$ such that $M/FM$ has finite
length. Equivalently all their finite Frobenius kernels are
local-local. On these modules the $F$-adic and
$\mathfrak m$-adic topologies are cofinal.
\end{proposition}

\begin{proof}
For such a completed module, $M/FM$ is a finite-length
module over $k[[V;\sigma^{-1}]]$. Some $V^r$ kills it, so
\[
 \mathfrak m^rM\subseteq FM,
 \qquad \mathfrak m^{rn}M\subseteq F^nM\subseteq\mathfrak m^nM.
\]
The first inclusion follows by reducing operator words;
the second follows by induction, since $F$ is normal and
its coefficient automorphism preserves $\mathfrak m$.
Thus the two topologies are cofinal. Each quotient
$F^iM/F^{i+1}M$ is a quotient of a semilinear twist of
$M/FM$, so $M/F^nM$ has finite $W$-length and nilpotent
$F,V$.

There is a canonical homomorphism
$\widehat D_F\to\widehat D_{F,V}$. To check the finite
generation required by the classical theorem, choose
finitely many lifts $m_1,\ldots,m_d$ of a $k$-basis of
$M/FM$. Successive reduction modulo $FM$ writes any $m$
as a sum of these generators with coefficients
$\sum_{j\geq0}F^ja_{ij}$, $a_{ij}\in W$, convergent in
$\widehat D_F$. The remainders tend to zero in the
$F$-adic topology. Thus $M$ is finitely generated over
$\widehat D_F$. The classical theorem applies, and the
finite quotients show that all its Frobenius kernels are
local-local.

Conversely let $G$ satisfy the stated kernel condition and
take its classical module. The quotient $M/FM$, dual to
$\ker F_G$, has nilpotent $V$. The same inclusions give
cofinal topologies, and extend the action uniquely to
$\widehat D_{F,V}$. They also show that all $M/F^nM$ have
nilpotent $V$, so every finite Frobenius kernel is
local-local. Finite generators over $\widehat D_F$ remain
generators for the extended action. This proves both
directions and the equivalence of the kernel conditions.
\end{proof}

For example, the additive formal group has module
$k[[F;\sigma]]=\widehat D_{F,V}/(V)$, with $M/FM=k$.
The cyclic module
$\widehat D_{F,V}/(F)=k[[V;\sigma^{-1}]]$ instead has
infinite-length quotient by $F$; finite generation by itself
does not impose the formal finite-type condition.
The multiplicative formal group belongs to the full
classical theorem but not to this smaller sector: its module
$W$ has $F=p\sigma$ and $V=\sigma^{-1}$, so $V$ is
invertible and does not tend to zero in the required
topology.

The adjective ``artinian'' in the source chart must also
specify a category. An artinian object of a formal-group
category is not the same assertion as an artinian
coordinate ring; $k[[t]]$, for instance, is not an artinian
ring. The unrestricted chart on scan~200 is therefore
replaced here by the finite sector, the explicit Ind/Pro
variance, and the two formal-group statements above. The
larger gluing and localization categories proposed on the leaf
are left to Chapter~17.

\subsection{Continuous duals of inverse sequences}

The finite Hopf duality of
Theorem~\ref{thm:ch04-finite-cartier-duality} has a separate linear
limit statement. The finite-dimensional hypothesis in the following
proposition allows transition maps that are not surjective. In the
source's surjective case the proof simplifies by taking every stable
image to be the entire stage.

\begin{proposition}[The continuous dual of an inverse sequence]
\label{prop:ch04-c43-continuous-sequence-dual}
Let \(k\) be a field. Let \((V_n,t_{n+1,n})_{n\geq1}\) be an
inverse sequence of finite-dimensional \(k\)-vector spaces. Give \(k\)
and the stages the discrete topology, and give
\(V=\varprojlim_n V_n\) its inverse-limit topology. Pullback by
the coordinate projections induces a natural isomorphism
\[
 \varinjlim_n\Hom_k(V_n,k)
     \xrightarrow{\ \sim\ }\Hom_{k,\mathrm{cont}}(V,k).
\]
In particular this applies to the underlying vector spaces of
an inverse sequence of finite-dimensional algebras with surjective
transition maps.
\end{proposition}

\begin{proof}
For fixed \(n\), the subspaces
\(\operatorname{im}(V_m\to V_n)\), \(m\geq n\), form a
descending sequence. Finite dimensionality makes them stationary;
write \(Z_n\) for their stable value. The maps
\(Z_{n+1}\to Z_n\) are surjective. Indeed, choose \(m\)
large enough that the images in both \(V_n\) and \(V_{n+1}\)
have stabilized. A preimage in \(V_m\) of any element of
\(Z_n\) gives a preimage in \(Z_{n+1}\).

Every compatible sequence has its \(n\)-th coordinate in
\(Z_n\), so \(V=\varprojlim_n Z_n\). Moreover the image of
the projection \(\pi_n:V\to V_n\) is exactly \(Z_n\).
One inclusion follows from compatibility with arbitrarily late
stages. For the other, start with an element of \(Z_n\),
choose successively lifts in \(Z_{n+1},Z_{n+2},\ldots\), and
define the earlier coordinates by transition maps. Surjectivity
of the stable-image transitions provides each recursive lift.
This explicitly uses the sequence indexing.

Let \(f:V\to k\) be continuous and linear. Its kernel is open,
so it contains a finite intersection of coordinate kernels.
That intersection is the kernel of projection to the largest
of the finitely many stages. Thus \(f\) factors through some
\(Z_N=\operatorname{im}\pi_N\). Extend the resulting linear
functional on \(Z_N\) to \(V_N\) by extending a basis.
Its pullback is \(f\), proving surjectivity.

For injectivity, suppose \(\lambda\in V_n^\vee\) pulls back
to zero on \(V\). Then \(\lambda\) vanishes on \(Z_n\).
Choose \(m\geq n\) with
\(\operatorname{im}(V_m\to V_n)=Z_n\). The transition of
\(\lambda\) to \(V_m^\vee\) is zero, so its class in the
direct limit is zero. The map is defined by precomposition with
coordinate projections; hence it is natural in morphisms of
inverse sequences.
\end{proof}

\begin{example}[A necessary boundary for non-surjective transitions]
\label{ex:ch04-c43-infinite-stage-dual}
Finite-dimensionality cannot simply be dropped from the statement
with arbitrary transition maps. Take \(V_n=k[t]\) and let every
transition be multiplication by \(t\). A compatible sequence
has first coordinate divisible by every power of \(t\), hence
zero; injectivity of multiplication by \(t\) makes all coordinates
zero. Thus the inverse limit is zero. Nevertheless evaluation at
\(t=1\) is a nonzero functional \(\lambda\) satisfying
\(\lambda(tf)=\lambda(f)\). Its class survives every transition
in \(\varinjlim V_n^\vee\). The proposed map is therefore not
injective in this infinite-dimensional example.
\end{example}

\resultstatus{Classical continuous linear duality with the complete
elementary proof written here. The exact source uses surjective
transitions; finite-dimensional stabilization gives the stated
extension to arbitrary inverse sequences. No assertion for arbitrary
inverse diagrams or finite-length modules over a coefficient ring is made.}

%% file: chapters/ch04_components_and_subquotients.tex
\section{Subgroups and identity components}
\label{sec:ch04-components-and-subquotients}
\sourceplace{43}{173, 176, 178, 180}

The questions on these leaves change between algebraic, discrete,
formal and indalgebraic groups. A subgroup, a quotient and a
subquotient impose different conditions on the two operators.
We give precise statements in the categories used below. In
particular, the source's question about a ``composition factor''
does not specify a Jordan--H\"older theory for every infinite
object appearing in its charts.

Let $k$ be a field of characteristic $p>0$. For a commutative
$k$-group we retain the relative operators and their twists:
\[
 F_G:G\longrightarrow G^{(p)},\qquad
 V_G:G^{(p)}\longrightarrow G,\qquad
 V_GF_G=[p]_G.
\]
An epimorphism means an epimorphism of fppf sheaves. A
subquotient means a quotient of a subgroup, with the indicated
representability and finiteness conditions. The notation
$F^n=0$ or $V^n=0$ includes the successive Frobenius twists.

\subsection{The two valid directions}

\begin{lemma}[Verschiebung on subgroups and Frobenius on quotients]
\label{lem:ch04-c43-subgroup-quotient-directions}
Suppose that the relative operators are defined and functorial
on the groups in question.
If $V_G$ is a monomorphism, then every subgroup $U\subseteq G$
has monic $V_U$. Consequently $G$ has no nonzero subgroup
annihilated by an iterate of $V$.
If $F_G$ is an epimorphism, then every quotient $G\twoheadrightarrow Q$
has epimorphic $F_Q$. Consequently $G$ has no nonzero quotient
annihilated by an iterate of $F$.
\end{lemma}

\begin{proof}
For the inclusion $i:U\hookrightarrow G$, naturality gives
\[
 iV_U=V_Gi^{(p)}.
\]
The right side is a monomorphism, so $V_U$ is a monomorphism.
Its iterates are monomorphisms as well. If $V_U^n=0$, its
source $U^{(p^n)}$ is the zero sheaf. Frobenius on a field is
faithfully flat, so $U=0$.

For a quotient $q:G\twoheadrightarrow Q$, the analogous identity is
\[
 F_Qq=q^{(p)}F_G.
\]
Base change preserves epimorphisms of fppf sheaves, since
local lifts and their covering families base change. Thus the
right side is an epimorphism and $F_Q$ is an epimorphism.
If $F_Q^n=0$, the target $Q^{(p^n)}$ of this epimorphism is
zero. Faithfully flat descent again gives $Q=0$.
\end{proof}

\begin{lemma}[The unipotent input]
\label{lem:ch04-c43-unipotent-v-nilpotent}
A commutative algebraic unipotent group of finite type over
$k$ is annihilated by some iterate of Verschiebung.
\end{lemma}

The classical filtration used here is Raynaud's
\citep[Exp.~XVII, Defs.~1.1 and 1.3, Cor.~1.7]{TomeACh04SGA3XVII}:
over an algebraic closure, a unipotent group has a finite
filtration whose successive quotients in positive
characteristic are $\GG_a$, $\alpha_p$ and
$\underline{\ZZ/p\ZZ}$.

\begin{proof}
Verschiebung vanishes on each of these elementary groups.
For $\GG_a$ this follows from $VF=[p]=0$ and the fppf
surjectivity of $F$; restriction gives the assertion for
$\alpha_p$. For $\underline{\ZZ/p\ZZ}$, Frobenius is
invertible and $[p]=0$.

In an extension $0\to A\to E\to B\to0$, suppose that
$V_A^a=0$ and $V_B^b=0$. Naturality makes $V_E^b$ factor
through $A$. Twisting this factorization $a$ times and then
applying $V_E^a$ shows that $V_E^{a+b}=0$.
Induction on the classical filtration proves the assertion
over the algebraic closure. Equality with the zero morphism
descends along that faithfully flat field extension.
\end{proof}

\subsection{Why monic Verschiebung does not control every subquotient}

\begin{counterexample}[The discrete group on the source chart]
\label{ex:ch04-c43-z-unipotent-quotient}
Over $\mathbf F_p$, the constant group
$\underline{\ZZ}$ has invertible Frobenius and monic
Verschiebung, but has the nonzero algebraic unipotent quotient
$\underline{\ZZ/p\ZZ}$.
\end{counterexample}

\begin{proof}
Under the canonical identification of the constant Frobenius
twist, $F$ is the identity and $V=[p]$. The sequence of
constant fppf sheaves
\[
 0\longrightarrow\underline{\ZZ}
 \xrightarrow{p}\underline{\ZZ}
 \longrightarrow\underline{\ZZ/p\ZZ}\longrightarrow0
\]
is exact. The last group embeds in $\GG_a$ as the kernel of
$X^p-X$, so it is unipotent in the algebraic sense.
The ambient group is locally of finite type but is not
quasi-compact or of finite type. This example does not
contradict the finite-type proposition below.
\end{proof}

There is a second example in the specified continuous
character dual. It also supplies an exact finite quotient of
the formal object $\mathbb V$ occurring on the chart.

\begin{proposition}[A finite quotient of the continuous additive dual]
\label{prop:ch04-c43-formal-alpha-quotient}
Over $\mathbf F_p$, let $\mathbb V=D(\GG_a)$ be the
character functor on discrete algebras from
Propositions~\ref{prop:ch04-formal-additive-dual} and
\ref{prop:ch04-c43-coalgebra-dual}. Thus $\mathbb V(R)$ consists
of polynomials $q(T)\in R[T]$ satisfying
\[
 q(0)=1,\qquad q(T+U)=q(T)q(U),
\]
with multiplication as its group law. Its Verschiebung is
$q(T)\mapsto q(T^p)$. The linear coefficient $d(q)=q_1$
induces a pointwise exact sequence of these group functors
\begin{equation}
 0\longrightarrow\mathbb V\xrightarrow{V}\mathbb V
 \xrightarrow{d}\alpha_p\longrightarrow0.
 \label{eq:ch04-c43-formal-alpha-quotient}
\end{equation}
In particular, monic $V$ does not exclude a nonzero finite
unipotent quotient in this formal character setting.
\end{proposition}

\begin{proof}
Taking linear coefficients in a product gives
$d(qq')=d(q)+d(q')$. Differentiate the character identity in
$U$ and set $U=0$ to obtain
\[
 q'(T)=q_1q(T).
\]
The $p$th derivative of every polynomial in characteristic
$p$ is zero. Iteration of this differential equation and
evaluation at $T=0$ therefore give $q_1^p=0$.
Thus $d$ takes values in $\alpha_p$.

For $a\in R$ with $a^p=0$, put
\[
 E_a(T)=\sum_{i=0}^{p-1}\frac{a^iT^i}{i!}.
\]
The denominators are invertible in $R$. Below total degree
$p$, the binomial formula gives the character identity.
Every term of total degree at least $p$ in
$E_a(T)E_a(U)$ vanishes because it contains $a^p$.
Hence $E_a$ is a character and $d(E_a)=a$. This proves
surjectivity on every test algebra, without a change of topology.

If $d(q)=0$, then $q'(T)=0$. Coefficient comparison shows
that $q(T)=r(T^p)$ for a unique polynomial $r$ with $r(0)=1$.
The substitution
\[
 R[X,Y]\longrightarrow R[T,U],\qquad
 X\longmapsto T^p,\quad Y\longmapsto U^p
\]
is injective, since it sends distinct monomials to distinct
monomials. The character identity for $q$ consequently
implies the character identity for $r$. This identifies
$\ker d$ with the image of $V$. The same monomial argument
shows that $V$ is injective.
\end{proof}

\begin{remark}[A pointwise lift is not a group section]
\label{rem:ch04-c43-exponential-control}
The map $a\mapsto E_a$ used in the proof is a section as
a map of sets. It is not a homomorphism in $a$. Indeed, in
$R=\mathbf F_p[a,b]/(a^p,b^p)$, the coefficient of $T^p$ in
$E_a(T)E_b(T)$ is
\[
 \sum_{i=1}^{p-1}\frac{a^ib^{p-i}}{i!(p-i)!}\ne0,
\]
whereas $E_{a+b}(T)$ has degree below $p$. The displayed
nonzero terms are distinct monomials in an $\mathbf F_p$-basis
of $R$. For $p=2$ the discrepancy is exactly $abT^2$.
Thus the lifting argument asserts exactness and does not
assert a splitting by these exponentials.
\end{remark}

\begin{proposition}[The finite-type Verschiebung statement]
\label{prop:ch04-c43-finite-type-v-mono}
Let $G$ be a commutative group scheme of finite type over
$k$. If $V_G$ is a monomorphism, then it is an isomorphism.
Every finite-type subgroup and every finite-type quotient
of such a subgroup also has invertible Verschiebung.
In particular, no such subquotient is a nonzero algebraic
unipotent group.
\end{proposition}

The needed image theorem is
\citep[Exp.~VI$_B$, Cor.~1.4.2]{TomeACh04SGA3VIB}:
a quasi-compact monomorphism between group schemes locally
of finite type over a field is a closed immersion. The
quasi-compactness condition is essential here.

\begin{proof}
Each iterate
$V_G^n:G^{(p^n)}\to G$ is a monomorphism between finite-type
group schemes and hence a closed immersion. Its image $H_n$
is a closed subgroup, with $H_{n+1}\subseteq H_n$.
The corresponding ideals form an ascending sequence on
the Noetherian quasi-compact scheme $G$, so some equality
$H_N=H_{N+1}$ holds scheme-theoretically.

Pull this equality back by the isomorphism
$V_G^N:G^{(p^N)}\xrightarrow{\sim}H_N$. The closed immersion
\[
 V_{G^{(p^N)}}:G^{(p^{N+1})}\longrightarrow G^{(p^N)}
\]
then has the whole target as its closed image and is an
isomorphism. It is the base change of $V_G$ by the $N$th
Frobenius of $k$. That field map is faithfully flat;
therefore $V_G$ is an isomorphism.

Let $U\subseteq G$ be a finite-type subgroup.
Lemma~\ref{lem:ch04-c43-subgroup-quotient-directions} makes
$V_U$ monic, and the argument just given makes it invertible.
For a finite-type quotient $Q$ of $U$, its kernel $N$ is a
closed finite-type subgroup. In the exact fppf diagram with
rows $0\to N^{(p)}\to U^{(p)}\to Q^{(p)}\to0$ and
$0\to N\to U\to Q\to0$, the first two vertical
Verschiebung maps are isomorphisms. The induced map $V_Q$
is therefore an isomorphism. If $Q$ were unipotent,
Lemma~\ref{lem:ch04-c43-unipotent-v-nilpotent} would make
an iterate of this isomorphism zero, forcing $Q=0$.
\end{proof}

\subsection{Epimorphic Frobenius and infinitesimal kernels}

\begin{counterexample}[Smooth groups with infinitesimal subgroups]
\label{ex:ch04-c43-epic-f-infinitesimal-kernels}
The relative Frobenius of $\GG_a$ is an fppf epimorphism
with nonzero kernel $\alpha_p$. The relative Frobenius of
$\GG_m$ is an fppf epimorphism with nonzero kernel $\mu_p$.
Thus even smooth connected finite-type groups with
epimorphic Frobenius can have nonzero infinitesimal
subgroups, and hence nonzero infinitesimal subquotients.
\end{counterexample}

\begin{proof}
For $\GG_a$, the map of coordinate rings is
$k[S]\to k[T]$, $S\mapsto T^p$. It is free of rank $p$
with basis $1,T,\ldots,T^{p-1}$. Its fibers are nonzero,
so the map is faithfully flat. Its fiber over the identity
is $\Spec k[T]/(T^p)=\alpha_p$.
The Laurent polynomial calculation for $\GG_m$ has the
same basis and kernel $\Spec k[T,T^{-1}]/(T^p-1)=\mu_p$.
Both kernels are nontrivial infinitesimal groups in every
positive characteristic, including $2$.
\end{proof}

\begin{proposition}[The finite-type Frobenius statement]
\label{prop:ch04-c43-f-epi-smooth}
For a group scheme $G$ of finite type over a field $k$ of
characteristic $p$, its relative Frobenius is an epimorphism
of fppf sheaves if and only if $G$ is smooth over $k$.
If $G$ is finite, this is equivalent to being finite
étale and to Frobenius being an isomorphism. In that
finite case its finite subquotients are also étale.
\end{proposition}

\begin{proof}
Suppose first that Frobenius is an epimorphism and extend
the field to an algebraic closure $K$. Write $H=G_K$.
Every iterate $F_H^n:H\to H^{(p^n)}$ remains an
epimorphism. The nilradical of the Noetherian scheme $H$
is nilpotent with a uniform exponent. Since $K$ is perfect,
its Frobenius twists have the same nilpotence bound.
For sufficiently large $n$, $F_H^n$ therefore factors through
\[
 (H^{(p^n)})_{\mathrm{red}}\hookrightarrow H^{(p^n)}.
\]
This closed immersion is both a monomorphism and an
epimorphism of fppf sheaves, and hence an isomorphism.
Thus $H$ is reduced. A reduced group scheme locally of
finite type over a perfect field is smooth
\citep[Lem.~39.8.4, Tag~047P]{TomeACh04StacksReducedGroup}.
Smoothness descends under a field extension, proving that
$G$ is smooth over $k$.

Conversely, relative Frobenius of a smooth scheme in
characteristic $p$ is finite locally free: this follows
from the finite syntomic assertion in
\citep[Lem.~50.19.5, Tag~0FW2]{TomeACh03StacksSmoothFrobenius}.
Relative Frobenius is also a universal homeomorphism
\citep[Lem.~33.36.6, Tag~0CCB]{TomeACh02StacksRelativeFrobenius}.
It is consequently a finite faithfully flat cover, and
thus an epimorphism of fppf sheaves.

For a finite group scheme, smoothness is the same as
étaleness. A finite étale group becomes constant over
an algebraic closure, where its relative Frobenius is
invertible; this property descends. Its closed subgroups
are finite étale, and every finite quotient of such a
subgroup again has epimorphic Frobenius by
Lemma~\ref{lem:ch04-c43-subgroup-quotient-directions}, hence
is finite étale by the equivalence already proved.
\end{proof}

The source's expression ``no infinitesimal part'' can thus
express geometric reducedness at this finite-type scope.
It cannot be replaced by the assertion that every
infinitesimal subgroup vanishes. The quotient assertion
in Lemma~\ref{lem:ch04-c43-subgroup-quotient-directions}
remains valid at its separately stated scope.

\subsection{Ordinary and reduced geometric identity components}

\begin{proposition}[The ordinary identity component]
\label{prop:ch04-c43-ordinary-identity-component}
Let $G$ be a group scheme of finite type over a field $k$.
Its ordinary identity component $G^0$ is an open-and-closed
normal subgroup defined over $k$, is geometrically
connected, and satisfies
\[
 (G^0)_K=(G_K)^0
\]
for every field extension $K/k$.
\end{proposition}

The canonical subgroup and its geometric connectedness are
the classical component theorem, recorded in
\citep[Prop.~39.7.11, Tag~0B7R]{TomeACh04StacksIdentityComponent}.
The following argument explains the descent issue in the
source diagram.

\begin{proof}
Over a separable closure $k_s$, the connected component
$C$ containing the identity is open and closed: a
finite-type scheme over a field is Noetherian and has
finitely many connected components. Every element of
$\operatorname{Gal}(k_s/k)$ preserves $C$, since it fixes
the identity. The component descends. Concretely, on
every affine open $U\subseteq G$, the clopen subset
$C\cap U_{k_s}$ corresponds to an idempotent of
$\mathcal O(U)\otimes_k k_s$ fixed by this Galois group.
Its coefficients lie in a finite Galois extension and
invariance puts the idempotent in $\mathcal O(U)$.
These idempotents glue to an open-and-closed subscheme
$G^0\subseteq G$.

An algebraic closure is purely inseparable over $k_s$.
Base change by that extension is a universal
homeomorphism, so it leaves $C$ connected. The descended
$G^0$ is therefore geometrically connected. It is the
ordinary component of the identity because it is
connected, open and closed. Products and inverse preserve
it, as is also supplied by the cited component theorem.
After any field extension, $(G^0)_K$ is a connected
open-and-closed subscheme containing the identity, so it
is exactly $(G_K)^0$.

Conjugation by a geometric point of $G$ preserves this
component, since it fixes the identity. Consequently the
conjugation map $G\times G^0\to G$ has image in the
open-and-closed subscheme $G^0$ and factors through it.
This proves normality.
\end{proof}

\begin{counterexample}[A geometric reduced identity subgroup that does not descend]
\label{ex:ch04-c43-nondescending-reduced-identity}
Suppose that $k$ is imperfect and choose $a\in k\setminus k^p$.
With primitive coordinates $x,y$, set
\begin{equation}
 G=\Spec A,\qquad A=k[x,y]/(x^p-ay^p).
 \label{eq:ch04-c43-imperfect-connected-group}
\end{equation}
Then $G$ is a reduced connected commutative finite-type
subgroup of $\GG_a^2$, so $G^0=G$. However, the closed
subgroup $(G_{\bar k}^0)_{\mathrm{red}}$ of $G_{\bar k}$
is not the base change of any closed subgroup of $G$.
This concerns descent of the embedded subgroup; the
abstract geometric group is an additive line.
\end{counterexample}

The underlying classical example of a reduced, irreducible,
nonsmooth group is
\citep[Rem.~39.8.5, Tag~047Q]{TomeACh04StacksImperfectGroup},
with the sign of its parameter changed. We give the
embedded-subgroup descent calculation explicitly.

\begin{proof}
The defining equation is additive, so its ideal is a
Hopf ideal. Let $b^p=a$ in $\bar k$. Since $a\notin k^p$,
$[k(b):k]=p$. The homomorphism
\[
 A\longrightarrow k(b)[y],\qquad x\longmapsto by,
 \quad y\longmapsto y
\]
is injective. Indeed, every element of $A$ has a unique
expression $\sum_{i=0}^{p-1}f_i(y)x^i$. If its image is
zero, the $k$-linear independence of $1,b,\ldots,b^{p-1}$
implies $f_i(y)y^i=0$ for every $i$, and hence $f_i=0$.
Thus $A$ is a domain and $G$ is reduced and connected.

Over $\bar k$, put $u=x-by$. The group and its reduced
identity component are
\[
 G_{\bar k}=\Spec\bar k[u,y]/(u^p)
             \simeq\alpha_p\times\GG_a,
 \qquad
 H=(G_{\bar k}^0)_{\mathrm{red}}=V(u)\simeq\GG_a.
\]
Both coordinates $u,y$ are primitive. In particular this
really is a closed subgroup, not merely a reduced
subscheme chosen without regard to the group law.

If $H$ descended as a closed subscheme of $G$, an ideal
$I\subset A$ would satisfy
$I\bar k=(u)\subset A\otimes_k\bar k$.
Then $(I^p)\bar k=(u)^p=0$, so $I^p=0$ by faithful
flatness. Reducedness of $A$ forces $I=0$, contrary to
$(u)\ne0$. Thus $H$ does not descend even as a closed
subscheme of $G$, and in particular does not descend as
a closed subgroup.
\end{proof}

\begin{remark}[The hypotheses detected by the example]
\label{rem:ch04-c43-reduced-identity-controls}
The example works at $p=2$, for instance over
$k=\mathbf F_2(s)$ with $a=s$. If instead $a=c^p$ with
$c\in k$, the reduced geometric identity subgroup is
the base change of $x-cy=0$, so the nondescendability
conclusion fails exactly as it should.

Over a perfect field, $G_{\mathrm{red}}$ is a closed
subgroup \citep[Lem.~39.7.6, Tag~047R]{TomeACh04StacksReducedSubgroup}.
It is smooth when $G$ is of finite type, so its identity
component gives the desired descended reduced geometric
identity subgroup. The same conclusion holds when $G$
is already geometrically reduced over an arbitrary field.
For a finite group scheme over any field, the reduced
geometric identity component is just the identity point;
it also descends.

In \eqref{eq:ch04-c43-imperfect-connected-group}, by contrast,
$G_{\mathrm{red}}=G$ is a subgroup. The obstruction is
the field of definition of the geometric reduced
identity subgroup. It is distinct from the failure of
the whole reduction to be a subgroup in
Example~\ref{ex:ch04-imperfect-reduction}.
\end{remark}

The conditional descent assumption on leaf~178 is therefore
substantive in positive dimension over imperfect fields,
whereas the ordinary identity component on leaf~180 is
defined over the ground field. These conclusions resolve
the stated subgroup, quotient and component questions at
their specified scopes. They do not assign an unstated
finite-length category to all of the source's ind/pro/formal
composition diagrams.

%% file: chapters/ch04_bt_levels.tex
\section{Finite levels and the meaning of flatness}
\label{sec:ch04-bt-levels}

Fix a prime $p$. All group sheaves in this section are commutative, on
the big fppf site of a scheme $S$. The same constructions give the same
finite group schemes for any intermediate topology between fppf and fpqc.
Write $G[i]_p=\ker[p^i]$ and $\Lambda_i=\ZZ/p^i\ZZ$.
Flatness as a sheaf of $\Lambda_i$-modules and flatness of a representing
scheme over $S$ are different conditions. Both occur below.

\sourceplace{129}{57--68, 98, 100, 102, 104, 107}
\resultstatus{The finite-level conventions and classification are classical
inputs, cited precisely below. The nilpotent-endomorphism argument is an
explicit reconstruction of the manuscript's abstract argument. The endpoint
and index corrections are separate from the valid general statements.}

\subsection{The elementary Tate criterion}

\begin{proposition}[A bounded nilpotent endomorphism]
\label{prop:ch04-tate-criterion}
Let $A$ belong to an abelian category, let $f\in\End(A)$, and suppose
$f^n=0$, where $n\geq1$. Set $K_i=\ker f^i$, $I_i=\im f^i$, and
$\operatorname{gr}_f^iA=I_i/I_{i+1}$. The following conditions are equivalent:
\begin{enumerate}
\item $K_i=I_{n-i}$ for every $0\leq i\leq n$;
\item the maps
$\theta_i:A/fA\longrightarrow\operatorname{gr}_f^iA$ induced by $f^i$
are isomorphisms for $0\leq i<n$;
\item $\theta_{n-1}$ is injective;
\item $K_{n-1}=fA$;
\item the maps
$\beta_i:I_i/I_{i+1}\longrightarrow K_1$ induced by $f^{n-i-1}$
are isomorphisms for $0\leq i<n$.
\end{enumerate}
If $n\geq2$, these are also equivalent to $K_j=I_{n-j}$ for a single
index $1\leq j<n$. For $n=1$, the five displayed conditions hold
automatically, whereas the existential condition has an empty range.
\end{proposition}

\proofidea The inclusion $I_{n-i}\subseteq K_i$ always holds. One interior
equality descends to the first kernel, and that first equality then propagates
to all the others. No Jordan form, finite length, or rank function is needed.

\begin{proof}
Suppose first $n\geq2$ and $K_j\subseteq I_{n-j}$ for an interior $j$.
We prove $K_{j-1}\subseteq I_{n-j+1}$. In element notation, lift
$x\in K_{j-1}$ to $x=f^{n-j}y$. Then $f^{n-1}y=0$, so
$f^{n-j-1}y\in K_j=I_{n-j}$. Write
$f^{n-j-1}y=f^{n-j}z$ and apply $f$; this gives
$x=f^{n-j+1}z$. These are finite image and inverse-image calculations:
in an arbitrary abelian category the lifts mean pullback along an
epimorphism, and the same inclusions descend along that epimorphism.
Iterating proves $K_1=I_{n-1}$.

Inductively assume $K_{i-1}=I_{n-i+1}$. If $x\in K_i$, write
$fx=f^{n-i+1}y$. Then $x-f^{n-i}y\in K_1=I_{n-1}\subseteq I_{n-i}$.
Hence $K_i=I_{n-i}$. This proves all the kernel--image equalities.

Every $\theta_i$ is surjective, and its kernel is
$ (f^i)^{-1}(I_{i+1})/fA$. Under the equalities already proved,
$f^ix=f^{i+1}y$ implies
$x-fy\in K_i=I_{n-i}\subseteq fA$ for $i<n$.
Thus all $\theta_i$ are injective. Conversely, injectivity of
$\theta_{n-1}$ says exactly $K_{n-1}\subseteq fA$, and the reverse
inclusion follows from $f^n=0$. This recovers an interior equality if
$n>1$.

Under these conditions $\beta_i$ is surjective because
$I_{n-1}=K_1$. If $\beta_i(f^ix)=0$, then
$x\in K_{n-1}=fA$, so $f^ix\in I_{i+1}$; thus it is injective.
Conversely, surjectivity of $\beta_0$ gives $I_{n-1}=K_1$.
If $n=1$, then $f=0$, $K_0=fA=0$, and both $\theta_0$ and
$\beta_0$ are identities. This also verifies the stated endpoint.
\end{proof}

We call such a pair a \emph{Tate object of length $n$}. The manuscript
also calls $n$ its height; it is unrelated to the height $h$ of a BT
group, for which a level-$n$ group has order $p^{nh}$.

\begin{corollary}[Coefficient flatness and finite torsion levels]
\label{cor:ch04-coefficient-flatness}
For a sheaf $G$ killed by $p^n$, flatness over $\Lambda_n$ is equivalent
to
\[
 G[i]_p=p^{n-i}G\qquad(0\leq i\leq n).
\]
If $n\geq2$, one interior equality suffices. Under these conditions
$G[i]_p$ is flat over $\Lambda_i$. Moreover, $G$ is represented by a
finite locally free $S$-group scheme if and only if $G[i]_p$ is so
represented for any one $1\leq i\leq n$; then all the levels are finite
locally free.
\end{corollary}

The coefficient-flatness and representability assertions are the classical
finite-level criteria: Messing, Chapter~I, Lemmas~1.1 and~1.5,
pp.~11--13, and Illusie, Remarks~1.3(a), (c), (d), p.~153
\citep{TomeACh04Messing1972,TomeACh04Illusie1985}. To identify their
algebra with Proposition~\ref{prop:ch04-tate-criterion}, the map testing
the ideal $(p^a)\subset\Lambda_n$ is
\[
 (p^a)\otimes_{\Lambda_n}G
   =G/p^{n-a}G\ \longrightarrow G,
 \qquad \overline x\longmapsto p^ax.
\]
Its injectivity says precisely $G[a]_p=p^{n-a}G$. The finitely
generated ideal criterion for flatness gives the assertion for modules;
locally constant finite matrices give the same criterion for sheaves.
This calculation also fixes two literal powers in the source: the
quotient in the kernel-identification triangle on scan~59 has exponent
$n-i$, and the epimorphism $G\to G[i]_p$ on scan~60 is $p^{n-i}$.
The printed $p^{n-1}$ is its $i=1$ instance only.

\begin{proposition}[Equal ranks at an equal length]
\label{prop:ch04-tate-rank}
Suppose an integer-valued function $r$ on an abelian category is
additive on short exact sequences and $r(B)=0$ holds exactly when
$B=0$. For a Tate object of length $n$,
$r(A)=n\,r(A/fA)$. If $u:(A,f)\to(B,g)$ is a commuting morphism
between Tate objects of the same length and
$r(A/fA)=r(B/gB)$, the following are equivalent: $u$ is monic,
epic, or invertible; $\operatorname{gr}^0(u)$ is monic, epic, or
invertible; all the graded maps are invertible.

For $1\leq m\leq n$, a Tate subobject of $A$ of length $m$ and the
same degree-zero rank must be $f^{n-m}A$. A Tate quotient of length
$m$ and the same degree-zero rank must be $A/f^mA$, as a quotient
of $A$.
\end{proposition}

\begin{proof}
All $n$ graded pieces are isomorphic to $A/fA$, proving the rank
formula. A monomorphism between equal-rank objects has zero-rank
cokernel, hence zero cokernel; the analogous argument applies to an
epimorphism and its kernel. This applies both to $u$ and to its
degree-zero map. Under the canonical graded identifications all graded
maps agree with the degree-zero map. An isomorphism on a finite
filtration's graded pieces is an isomorphism, by induction using the
short exact sequences for successive filtration steps. Finally a Tate
subobject $C$ of length $m$ lies in $\ker f^m=f^{n-m}A$ and has
the same rank as that object, so the inclusion is an isomorphism.
A quotient of length $m$ factors through $A/f^mA$ and has that
object's rank, so the factor map is an isomorphism.
\end{proof}

No positivity assumption on $r$ is required for these equal-rank
arguments: additivity and detection of zero are enough. Equal length
is essential. The inclusion $\ZZ/p\ZZ\to\ZZ/p^2\ZZ$, $1\mapsto p$,
is monic and both degree-zero quotients have dimension one over
$\FF_p$, but the inclusion is not invertible. This separates the
$n/m$ reading ambiguity on scan~100. The quotient exponent on
scan~102 is correct: length $n-i$ corresponds to $A/f^{n-i}A$.

\subsection{The geometric form of the criterion}

\begin{proposition}[A fiberwise Tate condition]
\label{prop:ch04-tate-fibres}
Let $G$ be a commutative group scheme, flat and of finite presentation
over $S$, and let $f^n=0$, with $n\geq2$. For any fixed $1\leq j<n$,
the following are equivalent:
\begin{enumerate}
\item $K_j=\ker f^j$ is flat over $S$ and
$f^{n-j}:G\to K_j$ is faithfully flat;
\item every geometric fiber $(G_{\bar s},f_{\bar s})$ is a Tate object
of length $n$ in the category of commutative algebraic groups.
\end{enumerate}
They imply the analogous assertion for every $j$, the flatness of all
$K_j$, and
\[
 K_b/K_a\simeq K_{b-a}\quad(0\leq a\leq b\leq n),
\]
where the quotient map is induced by $f^a$. These are representable
flat group schemes of finite presentation. They are finite locally
free when $G$ is finite locally free.
\end{proposition}

\begin{proof}
Kernels commute with base change. Thus the first assertion gives one
interior equality in every geometric fiber, and
Proposition~\ref{prop:ch04-tate-criterion} gives all the equalities.
Conversely, each $K_j$ is locally of finite presentation over $S$.
The map $G\to K_j$ induced by $f^{n-j}$ is faithfully flat on
geometric fibers: an epimorphism of algebraic group sheaves is a
torsor under its kernel, and over a field that kernel is flat. This
is also SGA~3, Expos\'e~VI\textsubscript{B}, Proposition~9.2(xi)--(xiii)
\citep{TomeACh04SGA3VIB}. The fiberwise flatness criterion, Stacks Project,
Tag~039E (Lemma~37.16.4), makes $G\to K_j$ flat; its fiberwise
surjectivity makes it surjective and implies that $K_j$ is flat over
$S$ \citep{TomeACh04Stacks039E}.

This applies to every $j$, so the equalities also hold for sheaf
images over $S$. Restricting $f^a$ to $K_b=\im f^{n-b}$ has image
$\im f^{n-b+a}=K_{b-a}$ and kernel $K_a$. The same quotient/torsor
criterion gives the asserted representability and flatness. Kernels
and the displayed representing quotients are of finite presentation;
if $G$ is finite, they are finite as closed subgroup schemes of $G$.
\end{proof}

Finiteness in the last sentence needs its hypothesis. On
$G=\GG_a^2$ over a field, $f(x,y)=(0,x)$ is Tate of length two,
but its nonzero kernel and quotient are copies of $\GG_a$.

\subsection{BT groups and the classical classification}

A \emph{BT group} is a $p$-divisible, $p$-primary torsion sheaf
$G$ whose $G[1]_p$ is finite locally free. A finite locally free,
$\Lambda_n$-flat group killed by $p^n$ is a truncated BT group of
level $n\geq2$. For level one there is an additional condition:
on $S_0=V(p)$,
\[
 \ker(F_{G_0/S_0})=\im(V_{G_0}),
 \qquad G_0=G\times_SS_0.
\]
Here $F:G_0\to G_0^{(p)}$ and $V:G_0^{(p)}\to G_0$ have their
relative twists. Either of the two exact $F,V$ sequences implies the
other. These definitions, their arbitrary-base scope, the fiberwise
test, and stability under truncation are Illusie, Definition~1.1 and
Remarks~1.3(b)--(e), pp.~152--153 \citep{TomeACh04Illusie1985}.
The additional hypothesis cannot be omitted: $\alpha_p$ is finite
locally free and killed by $p$, but $F=V=0$ on it.

\begin{theorem}[Finite systems and duality; classical]
\label{thm:ch04-bt-systems}
The functor $G\mapsto(G[n]_p)_{n\geq1}$ identifies BT groups with
systems of finite locally free $\Lambda_n$-flat groups and injections
$G_n\to G_{n+1}$ identifying $G_n$ with $G_{n+1}[n]_p$.
The inverse construction is the filtered colimit. The category is
additive, is stable under every base change, and is independent of
the intermediate topology just described.

There are exact sequences
\[
 0\longrightarrow G[a]_p\longrightarrow G[a+b]_p
   \xrightarrow{p^a}G[b]_p\longrightarrow0.
\]
For a locally constant integer $h$,
$\rank G[n]_{p,\bar s}=p^{nh(\bar s)}$; $h$ is the height of $G$.
The Cartier duals of the finite levels, with injections dual to the
$p$-transition maps, form a BT group $G^*$, with
$(G^*)[n]_p\simeq(G[n]_p)^*$ and functorial biduality. These
identifications commute with arbitrary base change.
\end{theorem}

These are Messing, Chapter~I, Remarks~2.3 and Sorites~2.4,
pp.~14--17, and Illusie, Sorites~1.6, p.~154
\citep{TomeACh04Messing1972,TomeACh04Illusie1985}. In the direct
system, divisibility follows from $p:G_{n+1}\twoheadrightarrow G_n$;
exact filtered colimits recover the torsion levels. In the projective
system, the corresponding quotient is
$G_{n+1}/p^nG_{n+1}\simeq G_n$. The notation $T_p(G)$ in the
source denotes this system of finite sheaves. No assertion that its
inverse-limit sheaf alone is an equivalent invariant is needed here.

\begin{proposition}[Extensions and quotients; classical]
\label{prop:ch04-bt-extensions}
For an exact sequence of commutative sheaves
$0\to G'\to G\to G''\to0$, if $G',G''$ are BT, then $G$ is BT;
if $G',G$ are BT, then $G''$ is BT. The implication from $G,G''$
to $G'$ is false for sheaf kernels.
\end{proposition}

The positive statements are Messing, I, Sorites~2.4.3,
pp.~15--16, and Illusie, Sorites~1.6, p.~154
\citep{TomeACh04Messing1972,TomeACh04Illusie1985}. Their finite
representability step is essential: divisibility alone would not
make an arbitrary sheaf a BT group. The failure is already supplied
by the manuscript on scan~65: for a nonzero BT group,
\[
 0\longrightarrow G[1]_p\longrightarrow G\xrightarrow{p}G
 \longrightarrow0
\]
has a nonzero finite kernel killed by $p$. Such a kernel is not
$p$-divisible. Scan~088 and scans~064--065 retain the
withdrawn broader wording as earlier versions.

\begin{remark}[Sheaf kernels and categorical kernels]
\label{rem:ch04-bt-categorical-kernel}
The example proves nonclosure under \emph{sheaf} kernels. It does
not prove that $[p]$ lacks a kernel within the category of BT groups.
Indeed, if $H$ is BT and $a:H\to G$ satisfies $pa=0$, then locally
every section $x$ of $H$ is $py$, whence $a(x)=pa(y)=0$.
Thus the categorical kernel of $[p]$ is zero. Similarly $[p]$ is
categorically monic; it is also epic because it is a sheaf epimorphism.
It is not invertible when $G\ne0$, so the BT category is not abelian.
This distinguishes the valid conclusion from the kernel wording in
Messing, I, Remark~2.4.5, p.~17. No claim about existence of all
other categorical kernels is inferred from this example.
\end{remark}

\begin{theorem}[Perfect-field Dieudonn\'e classification; classical]
\label{thm:ch04-bt-dieudonne}
Let $k$ be a perfect field of characteristic $p$, $W=W(k)$, and
$\sigma$ its Witt Frobenius. Put
\[
 \mathcal D_k=W\langle F,V\rangle/
 (FV=VF=p,\ F\lambda=\sigma(\lambda)F,
 \ V\lambda=\sigma^{-1}(\lambda)V).
\]
There is a contravariant equivalence from $\mathrm{BT}(k)$ to
left $\mathcal D_k$-modules finite free over $W$. If $M_n$ is
the finite contravariant module of $G[n]_p$, then
\[
 M(G)=\varprojlim_n M_n,
 \qquad M(G)/p^nM(G)=M_n,
 \qquad M_{n+1}/p^nM_{n+1}=M_n.
\]
The transition $M_{n+1}\twoheadrightarrow M_n$ is dual to the
inclusion of finite group levels. Conversely reduction modulo $p^n$
and the finite classification recover the direct system of group
schemes. The construction respects the relative Frobenius twists
and the corresponding semilinear $F,V$ maps.

Every truncated BT group over a perfect field is the level-$n$
torsion of a BT group. In particular this holds over the
algebraically closed field stipulated on scan~64.
\end{theorem}

The exact sources are Illusie, \S1.4, Sorites~1.6, and
Proposition~1.7, pp.~153--157, and Demazure, Chapter~IV, \S1,
p.~73 \citep{TomeACh04Illusie1985,TomeACh04Demazure1972}.
They supply the classical equivalence and lifting theorem; those
theorems are not claimed as new proofs here. The finite freeness
in the inverse limit uses compatible bases, not the assertion that
every flat module over a local ring is free of finite rank. Namely
lift a basis of $M_1$ successively to bases of $M_n$; each lift is
a basis by Nakayama over $W/p^n$. The compatible identifications
$M_n\simeq(W/p^n)^h$ identify the limit with $W^h$ and its
reductions with $M_n$. On scan~67, the index $j$ in the
$i$-quantified sentence must agree with the actual multiplication
map; the quotient with denominator $p^{n+1}M_n$ does not give
the displayed transition and is replaced by the last formula above.

\subsection{Examples, local systems, and connected parts}

For an abelian scheme $A/S$ of relative dimension $d$,
$A[p^\infty]$ has height $2d$ and its BT dual is
$A^\vee[p^\infty]$. For a torus of rank $r$, the height is $r$.
Consequently a semiabelian extension of $A$ by such a torus has
height $2d+r$. The finite torsion sequences are exact because
the torus is fppf locally $p$-divisible, and remain exact on taking
the filtered colimit. These are the classical examples of Messing,
I, \S\S3.4--3.5, pp.~19--20
\citep{TomeACh04Messing1972}. If $p$ is invertible on $S$, these
finite levels are \emph{étale}.

On a connected scheme $S$ with geometric point $\bar s$, ind-étale
BT groups correspond to finite free $\ZZ_p$-modules with continuous
$\pi_1(S,\bar s)$-action, by the system
$\varprojlim_n G[n]_p(\bar s)$. This uses the finite-étale
classification for an arbitrary connected scheme, Stacks Project,
Tag~0BND (Theorem~58.6.2), together with the finite-system
equivalence \citep{TomeACh04Stacks0BND}.
Toroidal BT groups are those whose Cartier dual is ind-étale.
Thus $G\mapsto T_p(G^*)$ is an anti-equivalence to these
representations, and its $\ZZ_p$-linear dual is covariant.
The covariant finite-level description is
$\Hom(\mu_{p^n},G[n]_p)$; it is not the literal sheaf group
$\Hom(G^*,\ZZ_p)$. See Messing, I, \S\S3.7--3.8,
pp.~20--21 \citep{TomeACh04Messing1972}.

\begin{proposition}[Constant separable rank and its factorization]
\label{prop:ch04-separable-factorization}
Let $X\to S$ be finite locally free. The function
$s\mapsto\#X(\bar s)$ is locally constant if and only if there
is a factorization
\[
 X\xrightarrow{q}Y\longrightarrow S
\]
with $q$ radicial and surjective and $Y\to S$ finite \emph{étale}.
The factorization is unique up to unique isomorphism, functorial in
$X$, compatible with products, and compatible with every base
change. The map $q$ is finite locally free.
\end{proposition}

This is Messing, II, Lemma~4.8, pp.~63--68
\citep{TomeACh04Messing1972}. Its order is the order on scan~76.
One way to see the last flatness assertion is to work \emph{étale}
locally where $Y$ is a disjoint union of copies of $S$. The inverse
images are open and closed finite locally free summands of $X$;
their positive fiber ranks give surjectivity. The same description
shows that $q$ has one geometric point in each fiber.

\begin{counterexample}[Reversing the two arrows]
\label{cex:ch04-opposite-factorization}
For any field $k$, the finite locally free scheme
$X=\Spec(k\times k[\epsilon]/\epsilon^2)$ has constant separable
rank two, but it does not factor as an \emph{étale} map
$X\to Y$ followed by a radicial surjection $Y\to\Spec k$.
\end{counterexample}

\begin{proof}
A nonempty scheme radicial over $\Spec k$ has at most one
point, and surjectivity gives exactly one. Such a scheme is affine:
an affine open neighborhood of its sole point is the whole scheme.
Write $Y=\Spec B$. The component $\Spec k\subset X$ would
then be a nonempty \emph{étale} map to $Y$; it is surjective
and therefore faithfully flat. Its structure map $B\to k$ is
injective, and the composite $k\to B\to k$ is the identity.
It follows that $B=k$. But $\Spec k[\epsilon]/\epsilon^2$
is not \emph{étale} over $k$, a contradiction.
\end{proof}

This refutes the reversed order literally written on scan~87.
It does not refute Proposition~\ref{prop:ch04-separable-factorization}.
The two versions are retained separately; the distinction does not
depend on resolving the source deletion boundary.

\begin{counterexample}[A connected reduced variant]
\label{cex:ch04-opposite-factorization-field}
Put $K=\FF_2(s,t)$, choose $\beta^2+\beta=s$, and put
$E=K(\beta)$ and $L=E(\alpha)$ with $\alpha^2=t\beta$.
Then $\Spec L\to\Spec K$ has degree four and separable rank
two. It admits the radicial-then-\emph{étale} factorization
through $\Spec E$, and admits no factorization in the reverse
order.
\end{counterexample}

\begin{proof}
The pole of $s$ over $\FF_2(t)$ has odd order, whereas every
pole of $q^2+q$ has even order. Thus $X^2+X+s$ is irreducible
over $K$. Moreover $E=\FF_2(\beta,t)$ and $t\beta$ has odd
$t$-valuation, so it is not a square in $E$. Hence $E/K$ is
separable quadratic and $L/E$ is purely inseparable quadratic.

We claim that $z\in L$ and $z^2\in K$ imply $z\in K$.
Write $z=A+B\beta+(C+D\beta)\alpha$, with $A,B,C,D\in K$.
The coefficient of $\beta$ in $z^2$ is
$B^2+tC^2+t(s+1)D^2$. If it vanishes, then
\[
 B^2=t\bigl(C^2+(s+1)D^2\bigr).
\]
A nonzero parenthesis has even $t$-valuation, since it belongs
to $\FF_2(s,t^2)$. The right side would then have odd
valuation and the left side even valuation. Thus both vanish.
Since $s+1$ is not a square in $K$, this forces $B=C=D=0$.
Iteration shows that $K$ has no nontrivial purely inseparable
intermediate extension inside $L$.

In a reverse factorization, the intermediate scheme $Y$ has one
point and the \emph{étale} map $\Spec L\to Y$ is surjective,
hence faithfully flat. Write $Y=\Spec B$. Faithful flatness
embeds $B$ into $L$, so $B$ is a finite-dimensional $K$-domain
and therefore an intermediate field. Radiciality makes $B/K$
purely inseparable, so $B=K$. But $L/K$ is not separable,
contradicting that the first arrow is \emph{étale}.
\end{proof}

The parameter $t$ is essential to this example. If it is replaced
by $1$, then $(\alpha^2+\alpha)^2=s$, and the intermediate
field generated by $\alpha^2+\alpha$ does give the reverse
factorization.

\begin{proposition}[Connected--\emph{étale} BT filtration]
\label{prop:ch04-bt-connected-etale}
Let $G/S$ be BT. The following are equivalent:
\begin{enumerate}
\item $G$ is an extension of an ind-\emph{étale} BT group by a
BT group all of whose finite levels are radicial;
\item every $G[n]_p$ has a finite locally free radicial kernel and
a finite \emph{étale} quotient;
\item $G[1]_p$ has such a factorization;
\item $s\mapsto\#G[1]_p(\bar s)$ is locally constant.
\end{enumerate}
The filtration is canonical, functorial, and commutes with arbitrary
base change. Its level-$n$ separable rank is the $n$th power of
the level-one separable rank. In particular it exists on any
one-point base, without a noetherian hypothesis.
\end{proposition}

\begin{proof}
For an exact sequence of finite group schemes over an algebraically
closed field, the sequence on geometric points is exact: every
fiber of a finite faithfully flat surjection has a rational point.
The BT torsion sequences therefore give
$\#G[n]_p(\bar s)=\#G[1]_p(\bar s)^n$.
Proposition~\ref{prop:ch04-separable-factorization} now gives
the equivalence of the last three conditions, with functorial
finite-level factors.

The connected and \emph{étale} factors preserve an exact
sequence of finite locally free groups whenever all three have
these factors. To check this, pass to geometric fibers. Over an
algebraically closed field a finite commutative group scheme is
the product of its connected part and its reduced \emph{étale}
part, so both resulting sequences are exact. Exactness then holds
over $S$ by Messing, II, Lemma~4.10, pp.~71--72
\citep{TomeACh04Messing1972}: fiberwise flatness first makes the
last arrow faithfully flat, and equality of its finite locally
free kernel with the first term is checked on fibers.

Apply this exactness to all torsion sequences of $G$. The two
systems satisfy Theorem~\ref{thm:ch04-bt-systems}; their colimits
are the required BT groups and the resulting sequence is exact.
Conversely an exact BT extension gives exact finite-level torsion
sequences, proving the first implication. Uniqueness and base
change follow level by level from the finite factorization.
\end{proof}

The proof is the finite-group argument of Messing, II,
Proposition~4.9, pp.~69--71. The assumption there that $p$ be
locally nilpotent is needed for the additional interpretation of
the connected term as a formal Lie group; the finite-factor
argument just given uses no such assumption.
On a one-point base of residue characteristic $p$, dualizing
the connected--\emph{étale} filtration gives the toroidal
subgroup $G^{\mathrm{tor}}\subseteq G^0$, with
\[
 (G/G^0)^*=(G^*)^{\mathrm{tor}},\qquad
 (G/G^{\mathrm{tor}})^*=(G^*)^0.
\]
The quotient $G^0/G^{\mathrm{tor}}$ has connected unipotent
geometric finite levels. These are statements about finite levels
and their colimits. They do not turn an arbitrary one-point base
into an Artinian base for the formal-Lie assertions.
The finite filtration and its duality are the constructions of
Messing, I, \S3.9, p.~22, interpreted through the finite
factorization just proved \citep{TomeACh04Messing1972}.

\subsection{A level-two diagram with its maps specified}

\sourceplace{129}{106--108}
\begin{lemma}[The defect of an induced inclusion]
\label{lem:ch04-level-two-defect}
In an abelian category, let $G_1\subseteq G_2$ with
$pG_2=G_1=\ker(p:G_2\to G_2)$. Let
$H_1\subseteq H_2\subseteq G_2$, with $H_1\subseteq G_1$ and
$pH_2\subseteq H_1$. Put $Q_i=G_i/H_i$. There is an induced
map $j:Q_1\to Q_2$ and a map $\bar p:Q_2\to Q_1$. Then
\[
 \ker j=(H_2\cap G_1)/H_1
 =\ker\bigl(p:H_2/H_1\longrightarrow H_1\bigr).
\]
This is a formula for $\ker j$, not for $\ker\bar p$.
\end{lemma}

\begin{proof}
The inverse image of zero under $G_1\to G_2/H_2$ is
$G_1\cap H_2$; quotient by $H_1$ gives the first equality.
An element of $H_2/H_1$ maps to zero under the induced
multiplication map exactly when its representative belongs to
$\ker(p:G_2\to G_2)=G_1$, giving the second equality.
\end{proof}

Write $a:G_2\twoheadrightarrow G_1$ for the multiplication map,
and put
\[
 L=H_2\cap G_1,\qquad K=L/H_1,\qquad C=H_1/pH_2.
\]
The two quotient maps satisfy $\bar p j=0$ and
$j\bar p=p_{Q_2}$, and $\bar p$ is epic. Their kernels are
distinguished by the exact sequences
\begin{equation}
\label{eq:ch04-level-two-kernel-b}
 0\longrightarrow K\longrightarrow Q_1
 \longrightarrow\ker(\bar p:Q_2\to Q_1)
 \longrightarrow C\longrightarrow0
\end{equation}
and
\begin{equation}
\label{eq:ch04-level-two-kernel-p}
 0\longrightarrow\ker\bar p\longrightarrow Q_2[1]_p
 \xrightarrow{\bar p}K\longrightarrow0.
\end{equation}
Indeed $\ker\bar p=a^{-1}(H_1)/H_2$, and the induced map
from this quotient to $H_1/pH_2$ has kernel $\im j$.
The second sequence follows from $p_{Q_2}=j\bar p$ and the
epimorphy of $\bar p$. Thus $Q_1\to\ker\bar p$ has kernel
$K$ and cokernel $C$. The map $Q_1\to Q_2[1]_p$ has the
same kernel, while its cokernel is an extension of $K$ by $C$.
In particular, before imposing closure hypotheses, monicity and
epimorphy of these maps are different conditions.

The downward map labeled $\alpha''$ in the diagram on scan~106
is a multiplication map. Read literally as that map, the adjacent
kernel formula fails already for $H_1=H_2=0$ and
$G_2=\ZZ/p^2\ZZ$: its right side is zero, whereas
$\ker\bar p=p\ZZ/p^2\ZZ$. The formula is correct for the
induced inclusion $j$. This correction specifies the map instead
of merging the two uses of a diagram label.

\begin{proposition}[A precise generic-closure version]
\label{prop:ch04-level-two-dvr}
Let $S$ be the spectrum of a discrete valuation ring, with generic
point $\eta$. Let $G_2/S$ be a finite locally free group scheme
which is a flat $\Lambda_2$-sheaf, and set $G_1=G_2[1]_p$.
Choose a finite subgroup $H_{2,\eta}\subseteq G_{2,\eta}$ flat
over $\Lambda_2$. Let $H_2$ be its schematic closure in $G_2$,
and let $H_1$ be the schematic closure of $pH_{2,\eta}$ in
$G_1$. Write $Q_i=G_i/H_i$. Then the following are equivalent:
\begin{enumerate}
\item $H_1=H_2\cap G_1$;
\item $H_2\cap G_1$ is flat over $S$;
\item $H_2$ is a flat $\Lambda_2$-sheaf;
\item $p:H_2/H_1\to H_1$ is monic;
\item that map is epic;
\item $p:H_2\to H_1$ is epic;
\item $j:Q_1\to Q_2$ is monic;
\item $Q_2$ is a flat $\Lambda_2$-sheaf.
\end{enumerate}
When they hold, $j$ identifies $Q_1$ with $Q_2[1]_p=pQ_2$.
Each of the maps
\[
 Q_1\longrightarrow\ker(p:Q_2\to Q_2),\qquad
 Q_1\longrightarrow\ker(\bar p:Q_2\to Q_1)
\]
is monic, epic, or invertible exactly when the eight conditions
hold. The second map is the one in clauses $e^*,d^*$ of the
historical list.
\end{proposition}

\begin{proof}
Corollary~\ref{cor:ch04-coefficient-flatness} first gives that
$G_1$ is finite locally free and that $p:G_2\to G_1$ is a
sheaf epimorphism. Finite locally free subgroup quotients over
this affine base are represented by the finite-flat equivalence
relation theorem, Stacks Project, Proposition~39.23.9,
Tag~03BM \citep{TomeACh04Stacks03BM}. In the present DVR
case their invariant coordinate rings are finite torsion-free
submodules of finite free modules, hence finite free.

Schematic closures in a finite scheme over a discrete valuation
ring have torsion-free finite coordinate modules and hence are
finite locally free. Schematic density of the generic fiber
extends the subgroup laws and the inclusion $H_1\subseteq H_2$,
and gives $pH_2\subseteq H_1$. Finite locally free subgroup
quotients are representable finite locally free group schemes.
The two groups $H_2/H_1$ and $H_1$ have equal rank, since this
holds on the generic fiber and finite flat ranks are constant.

The flat closed subscheme with the prescribed generic fiber is
its schematic closure. Therefore $H_2\cap G_1$ is flat exactly
when it equals $H_1$. The preceding lemma equates this equality
with the two monicity assertions. A monomorphism between finite
locally free group schemes of equal rank is an isomorphism:
it is a finite closed immersion (Stacks Project, Lemma 29.45.15,
Tag 03BB \citep{TomeACh04Stacks03BB}), and its surjection of locally
free coordinate modules of equal rank is invertible. An
epimorphism between such groups is likewise an isomorphism.
For an epimorphism of fppf sheaves between such groups, base
change to a residue field induces an injection of coordinate
algebras: regular functions can be compared after an epimorphism.
The two algebras have the same finite dimension, so this
injection is an isomorphism. Nakayama's lemma applied to the
finite locally free coordinate modules makes the original map
an isomorphism as well. This also proves the equal-rank
epimorphism assertion without assuming flatness of its kernel.
Thus the two
conditions on $H_2/H_1\to H_1$ and the condition on
$H_2\to H_1$ are equivalent.

If these hold, $pH_2=H_1=H_2[p]$, so $H_2$ is
$\Lambda_2$-flat. Conversely, if $H_2$ is
$\Lambda_2$-flat, its $p$-torsion is finite locally free by
Corollary~\ref{cor:ch04-coefficient-flatness}, and hence is the
closure $H_1$ of its generic fiber. This proves equivalence with
the third condition.

The last equivalence can also be proved directly with sheaf
lifts. If $H_2[p]=pH_2$ and $pq=0$ in $Q_2$, lift $q$ to
$g\in G_2$. Then $pg\in H_2[p]=pH_2$; subtracting a lift
from $H_2$ makes $g$ belong to $G_1=pG_2$, so $q\in pQ_2$.
Conversely, suppose $Q_2[p]=pQ_2$. For $x\in H_2[p]$,
write $x=py$ in $G_2$. The image of $y$ in $Q_2$ is
$p\bar z$ for some $\bar z\in Q_2$; lifting $\bar z$ to
$z\in G_2$ gives $y-pz\in H_2$ and
$p(y-pz)=x$. Thus $H_2[p]=pH_2$. All lifts are local in
the fppf topology.

Finally $\im j=pQ_2$ because $p:G_2\to G_1$ is epic.
Thus epimorphy of $Q_1\to Q_2[p]$ is equivalent to
$Q_2[p]=pQ_2$, and monicity is equivalent to the seventh
condition. The asserted identifications follow.

For completeness, $\ker\bar p$ is itself finite locally free
even before the criterion holds. The map $a:G_2\to G_1$ is
finite faithfully flat, since its kernel $G_1$ is finite locally
free and $G_2/G_1\simeq G_1$. Thus $a^{-1}(H_1)$ is finite
locally free, and so is its quotient
$\ker\bar p=a^{-1}(H_1)/H_2$. If
$\rank G_1=g$ and $\rank H_1=h$, its rank and the rank of
$Q_1$ are both $g/h$.
Equation~\eqref{eq:ch04-level-two-kernel-b} says that the
map to $\ker\bar p$ is monic if $K=0$ and epic if $C=0$.
These are equivalent here by the equal-rank criterion for
$p:H_2/H_1\to H_1$. Together with
\eqref{eq:ch04-level-two-kernel-p}, this proves all the
assertions concerning the two maps into kernels.
\end{proof}

The finite closed subgroup $Q_2[1]_p$ is flat over $S$ exactly
under these equivalent conditions. The forward direction not
already stated follows as follows. If $P=Q_2[1]_p$ is flat,
its rank is the generic rank $g/h$, and $Q_2/P$ is finite
locally free of the same rank. Multiplication by $p$ induces
a monomorphism $Q_2/P\to P$; the equal-rank criterion makes
it an isomorphism, so $P=pQ_2$.

The discrete-valuation-ring hypothesis and the chosen generic subgroup are added hypotheses of this precise statement. The
manuscript leaves its base unstated, so this proposition does not
certify the same list over an arbitrary scheme. Nor does it
complete the ellipses marked $a^*,b^*$ by attributing invented
formulations to the author.

\subsection{Recovered formulations and remaining source questions}
\label{subsec:ch04-btl-formulation-boundary}

Scan~090 uses \(G[i]=\ker F^i\), distinct from the
\(p\)-torsion notation above. Section~\ref{sec:ch04-frobenius-neighbourhoods}
proves its correctly twisted finite-group criterion, supplies explicit
associated graded conditions, and uses Messing's finite-order
smoothness definition for the sharp bound \(p^n-1\).
The formal-group comparison, the complete neighborhood chain and
the Cartier-dual dimension relation \(d+d^*=h\) are proved there
at their stated characteristic-\(p\) scopes. The separate Notes~I
references remain unidentified; in particular no statement is
invented for the wholly unstated Proposition~2.1.

Section~\ref{sec:ch04-level-two-degeneration} constructs the
cyclic-to-additive degeneration on scan~108 and proves that its
specified rank-\(p^4\), Tate-flat ambient cannot exist.
The Galois d\'evissage note on scan~107 still does not define its
functor \(\Phi\) or state the conjecture it is meant to prove.
Likewise the symbols \(C,u,C=C^{(p)}\) and the equations
\(V=uF\), \(V^2=up\), \(F^2=u^{-1}p\) do not by themselves
specify the missing construction. These source-identification
questions are distinct from the explicit results now proved.
Section~\ref{sec:ch04-level-two-general-base} supplies the
arbitrary-base extension of
Proposition~\ref{prop:ch04-level-two-dvr}, with the exact finite
locally free and schematic-dominance hypotheses, and proves why
those hypotheses cannot simply be omitted.

%% file: chapters/ch04_frobenius_neighbourhoods.tex
\section{Frobenius kernels and finite neighborhoods}
\label{sec:ch04-frobenius-neighbourhoods}

Let \(S\) be a scheme of characteristic \(p>0\). All groups and
group sheaves in this section are commutative. For a group \(G\),
write
\[
 G(n)=G[p^n],\qquad
 G[n]=\ker(F_G^n:G\longrightarrow G^{(p^n)}).
\]
The two brackets record different filtrations. A Frobenius twist
always means base change by the indicated power of the absolute
Frobenius of \(S\).

\sourceplace{129}{90}
\resultstatus{Origin: classical finite-Frobenius and formal-group
theory, with explicit reconstruction of the unfinished graded
formulations. Scope: the target twist is corrected,
the finite-order convention is stated, and the unidentified Notes~I
references remain unidentified.}

The finite-group criterion is Messing, Chapter~II,
Proposition~2.1.2 and Remark~2.1.3, pp.~28--30
\citep{TomeACh04Messing1972}. We include the reduction from any one
interior index, the precise graded condition, and the endpoint
\(n=1\). These specify the mathematical assertions used below.

\subsection{The correctly twisted finite-group criterion}

\begin{theorem}[One interior Frobenius map]
\label{thm:ch04-frobenius-one-index}
Let \(G/S\) be finite locally free and suppose \(F_G^n=0\),
where \(n\geq2\). Put \(K_j=G[j]\), for \(0\leq j\leq n\),
and fix \(1\leq i<n\). The following conditions are equivalent:
\begin{enumerate}
\item The induced morphism
\[
 F_G^i:G\longrightarrow (K_{n-i})^{(p^i)}
\]
is flat.
\item The same morphism is an epimorphism of fppf sheaves.
\item Zariski locally on \(S=\Spec R\), the pointed scheme \(G\)
has the form
\[
 \Spec R[X_1,\ldots,X_d]/
       (X_1^{p^n},\ldots,X_d^{p^n}),
\]
with the identity defined by \(X_1=\cdots=X_d=0\).
\end{enumerate}
When these conditions hold, every \(K_j\) is finite locally free,
the first two conditions hold for every interior index, and the
displayed morphism is finite locally free of rank \(p^{id}\).
Moreover,
\begin{equation}
 F^j:K_{j+1}/K_j\xrightarrow{\ \sim\ }K_1^{(p^j)}
 \qquad(0\leq j<n).
 \label{eq:ch04-frobenius-graded-identification}
\end{equation}
For \(n=1\), every finite locally free group killed by \(F\)
has the pointed-coordinate description with exponent \(p\).
There is no interior index in this case.
\end{theorem}

\begin{proof}
First observe the type of the map. The composite of \(F_G^i\)
with \(F_{G^{(p^i)}}^{n-i}\) is \(F_G^n=0\), and the kernel of
the latter factor is
\[
 \ker F_{G^{(p^i)}}^{n-i}=(K_{n-i})^{(p^i)}.
\]
This explains the twist \(p^i\). The exponent \(p^{n-i}\)
written in the historical target does not give this factorization.

Assume the fppf epimorphism condition and first work over a
perfect field. Frobenius base change is an exact autoequivalence
\(\Phi\) of abelian fppf sheaves. On
\[
 A=\bigoplus_{r\in\ZZ}\Phi^rG
\]
let \(f\) send the \(r\)-th summand to the \((r+1)\)-st by
relative Frobenius. Then \(f^n=0\), and the given epimorphism,
together with its twists, says
\(\im f^i=\ker f^{n-i}\).
Proposition~\ref{prop:ch04-tate-criterion} gives all the
kernel--image equalities. Taking one summand therefore gives
every required Frobenius epimorphism. Direct sums here commute
with the finite kernels and images in question in the category
of abelian sheaves. Inverse Frobenius twists have been used only
over the perfect field.

Let \(K=K_1\). The height-one theorem of
\citet[Expos\'e~VII$_A$, Theorem~7.4, especially
conditions~(ii)--(iii)]{TomeASGA3VIIA}
identifies its pointed algebra with
\[
 k[X_1,\ldots,X_d]/(X_1^p,\ldots,X_d^p).
\]
Over a field its conormal space is automatically free.
The Frobenius epimorphisms give exact sequences
\[
 0\longrightarrow K\longrightarrow K_j
   \xrightarrow{F} K_{j-1}^{(p)}
   \longrightarrow0.
\]
Thus \(\operatorname{rk}K_j=p^{jd}\).
If \(J\) is the augmentation ideal of \(\OO(G)\), then
\(\OO(K)\) is its quotient by the ideal generated by the
\(p\)-th powers of elements of \(J\). That ideal lies in \(J^2\),
so \(G\) and \(K\) have the same conormal space.
Choose \(d\) lifts of a conormal basis in \(J\). The ideal \(J\)
is nilpotent, since it is finitely generated and each generator
has \(p^n\)-th power zero. The chosen lifts generate the algebra
and give a surjection
\[
 k[X_1,\ldots,X_d]/(X_1^{p^n},\ldots,X_d^{p^n})
       \longrightarrow\OO(G).
\]
Both sides have dimension \(p^{nd}\), so it is an isomorphism.

Now let \(S\) be arbitrary. The hypothesis survives passage
to geometric fibers. On each such fiber the preceding argument
applies, and the integer \(d\) is locally constant because
\(\operatorname{rk}G=p^{nd}\).
Near a point \(s\), lift a basis of the conormal space of the
residue-field fiber to elements \(x_1,\ldots,x_d\) of the
augmentation ideal over an affine neighborhood. Their
\(p^n\)-th powers vanish, giving a map from the displayed
truncated polynomial algebra to \(\OO(G)\).
It is surjective on the fiber. Its cokernel is a finite
\(\OO_S\)-module, so it vanishes after shrinking around \(s\).
The resulting surjection between locally free modules of the
same rank is an isomorphism. This proves the coordinate
description without deducing flatness from constant fiber
dimension alone.

In these coordinates the target of \(F^i\) has variables
\(Y_a\) satisfying \(Y_a^{p^{n-i}}=0\), and
\[
 Y_a\longmapsto X_a^{p^i}.
\]
The source algebra is free over the target with basis the
monomials \(\prod_aX_a^{e_a}\), \(0\leq e_a<p^i\).
This proves flatness, the rank assertion, and epimorphy.
The same calculation identifies \(K_j\) by the equations
\(X_a^{p^j}=0\) and proves
\eqref{eq:ch04-frobenius-graded-identification}.

Conversely, a flat displayed morphism is surjective:
over every geometric point of \(S\), both groups killed by
a power of Frobenius have only their identity as a topological
point, and the map carries identity to identity.
The morphism is finite and of finite presentation, so flatness
and surjectivity make it an fppf covering.

For \(n=1\), use the same height-one theorem on geometric
fibers and repeat the conormal-lifting and equal-rank argument.
No existential condition over the empty interior range is needed.
\end{proof}

\begin{proposition}[The two associated graded formulations]
\label{prop:ch04-frobenius-associated-graded}
Let \(G\) be as in Theorem~\ref{thm:ch04-frobenius-one-index},
allowing \(n=1\), and form the fppf quotient sheaves
\[
 Q_j=K_{j+1}/K_j\qquad(0\leq j<n).
\]
The coordinate condition of that theorem is equivalent to
requiring that all the induced maps
\begin{equation}
 F:Q_{j+1}\longrightarrow Q_j^{(p)}
       \qquad(0\leq j<n-1)
 \label{eq:ch04-frobenius-adjacent-graded}
\end{equation}
be isomorphisms of sheaves. Under these conditions every
\(K_j\) and \(Q_j\) is represented by a finite locally free
group scheme. Thus the same condition can be expressed using
those group schemes and their quotient morphisms.
\end{proposition}

\begin{proof}
Under the coordinate condition,
\eqref{eq:ch04-frobenius-graded-identification} makes every
map in \eqref{eq:ch04-frobenius-adjacent-graded} an isomorphism
and represents all the quotients.

Conversely, suppose \(n>1\) and that the displayed graded
maps are isomorphisms. Frobenius induces a monomorphism
\[
 G/K_1\longrightarrow K_{n-1}^{(p)}.
\]
Filter its source by \(K_{r+1}/K_1\), \(0\leq r<n\), and
its target by \(K_r^{(p)}\).
The successive maps are exactly
\(Q_r\to Q_{r-1}^{(p)}\), for \(1\leq r<n\).
An induction on these finite filtrations shows that the
monomorphism is an isomorphism. Hence
\(F:G\to K_{n-1}^{(p)}\) is an epimorphism, and
Theorem~\ref{thm:ch04-frobenius-one-index} applies.
For \(n=1\), the graded requirement is empty and the
height-one clause of that theorem gives the conclusion.
\end{proof}

The historical page leaves the sheaf and group-scheme
associated graded clauses as headings.
Proposition~\ref{prop:ch04-frobenius-associated-graded}
is the explicit formulation adopted here; it does not purport
to reproduce the absent wording of Notes~I.

\subsection{The precise finite-order assertion}

For a pointed scheme \((X,e)\), let
\(\operatorname{Inf}^k_e(X)\) denote the neighborhood cut out
by the \((k+1)\)-st power of the ideal of \(e\). We use the
same notation for a pointed formal scheme.
Following Messing, Chapter~II, Proposition~3.1.1 and
Definition~3.1.2, pp.~35--38
\citep{TomeACh04Messing1972}, say that \(X\) is
\emph{smooth along \(e\) through order \(k\)} if locally
this pointed neighborhood is
\[
 \Spec R[T_1,\ldots,T_d]/(T_1,\ldots,T_d)^{k+1}.
\]
For \(k\geq1\), this is equivalently the local freeness of
the conormal module and the isomorphism
\(\operatorname{Sym}^a(\omega_{X,e})
 \simeq J^a/J^{a+1}\) for \(a\leq k\).
For \(k=0\), the neighborhood is just the section.

\begin{corollary}[The order \(p^n-1\)]
\label{cor:ch04-frobenius-finite-order}
A group satisfying the coordinate condition of
Theorem~\ref{thm:ch04-frobenius-one-index} is smooth along
the identity through every order \(k\leq p^n-1\).
If its local dimension \(d\) is positive, it is not smooth
through order \(p^n\) in this sense.
\end{corollary}

\begin{proof}
Write \(q=p^n\) and \(J=(X_1,\ldots,X_d)\).
The equations \(X_a^q=0\) have degree \(q\), so they impose
no additional relations in degrees below \(q\). In degree
\(q\), the symmetric power has the nonzero basis elements
\(X_a^q\), whereas their images in the associated graded
algebra vanish. This proves both assertions when \(d>0\).
The trivial group, \(d=0\), has all its neighborhoods equal
to the section.
\end{proof}

For a formal Lie group with coordinates \(R[[X_1,\ldots,X_d]]\),
the kernel of \(F^n\) is defined by the ideal
\((X_1^{p^n},\ldots,X_d^{p^n})\).
Consequently
\[
 \operatorname{Inf}^k(H)\subset H[n]
       \qquad(k\leq p^n-1).
\]
Ordinary powers of the augmentation ideal and ideals generated
by \(p^n\)-th powers are different filtrations; this is the
stated inclusion between their finite pieces.

\subsection{Formal groups from their Frobenius kernels}

\begin{definition}[A specified Frobenius-coadic system]
\label{def:ch04-frobenius-coadic}
A Frobenius-coadic system consists of finite locally free
group schemes \(H_n\), \(n\geq1\), and compatible closed
immersions \(H_n\hookrightarrow H_m\), \(n\leq m\), such that
\[
 H_n=\ker(F_{H_m}^n)
\]
under these immersions, and every \(H_n\) satisfies the
coordinate condition with exponent \(p^n\).
Morphisms are compatible systems of group homomorphisms.
\end{definition}

\begin{theorem}[Recovery from finite Frobenius kernels]
\label{thm:ch04-frobenius-formal-equivalence}
The functor
\[
 H\longmapsto (H[n])_{n\geq1}
\]
is an equivalence from commutative formal Lie groups over
\(S\) to the systems of
Definition~\ref{def:ch04-frobenius-coadic}.
A quasi-inverse is the fppf sheaf \(\varinjlim_nH_n\).
\end{theorem}

This is the finite-kernel form of Messing, Chapter~II,
Theorem~2.1.7, pp.~31--32
\citep{TomeACh04Messing1972}: a group sheaf is a formal Lie
group precisely when it is Frobenius-torsion,
Frobenius-divisible, and has finite locally free
Frobenius kernels.

\begin{proof}
For a formal Lie group, take local pointed coordinates
\(R[[X_1,\ldots,X_d]]\).
Its \(n\)-th Frobenius kernel has the algebra
\[
 R[X_1,\ldots,X_d]/(X_1^{p^n},\ldots,X_d^{p^n}),
\]
so it gives the stated system.

Conversely, work on an affine open where the common conormal
module is free. To see that it is common, observe that
the equations for \(H_1\subset H_n\) are the \(p\)-th powers
of the augmentation ideal, and hence lie in its square.
Thus the transition maps identify all the conormal modules.
In particular their common rank \(d\) is already determined
by \(H_1\).

Write \(H_n=\Spec A_n\), with augmentation ideal \(J_n\).
The maps \(A_{n+1}\to A_n\) are surjective and preserve
augmentation. Choose lifts of a conormal basis in \(J_1\),
then lift them successively and compatibly to all \(J_n\).
They give isomorphisms
\[
 A_n\simeq
 R[X_1,\ldots,X_d]/(X_1^{p^n},\ldots,X_d^{p^n})
\]
by the nilpotent-ideal and equal-rank argument above.
Under these compatible choices the transition maps preserve
the variables.

For \(J=(X_1,\ldots,X_d)\) and \(q=p^n\), the containments
\[
 J^{d(q-1)+1}\subset (X_1^q,\ldots,X_d^q)\subset J^q
\]
show that these ideals are cofinal with the ordinary powers
of \(J\). Therefore
\[
 \varprojlim_n A_n\simeq R[[X_1,\ldots,X_d]].
\]
The compatible Hopf maps supply a formal group law.
Every tuple of finitely many nilpotent elements is killed
by some common \(p^n\)-th power, so its associated sheaf
is exactly \(\varinjlim H_n\).

Every formal homomorphism preserves the Frobenius kernels.
Conversely, compatible homomorphisms of these kernels
give a continuous homomorphism of their inverse-limit
coordinate Hopf algebras. Cofinality proves that these two
operations are inverse. The local constructions agree by
this description of morphisms and therefore glue over \(S\).
\end{proof}

\subsection{Application to a Barsotti--Tate group}

Let \(G\) now be a \(p\)-divisible group over \(S\), and put
\[
 H=\operatorname{Inf}^{\infty}(G)
       =\varinjlim_k\operatorname{Inf}^k(G).
\]
The classical formal-completion theorem states that \(H\)
is a formal Lie group and that
\[
 H=\varinjlim_nG[n].
\]
Here the characteristic-\(p\) result is Messing, Chapter~II,
Theorem~2.1.8, pp.~33--34
\citep{TomeACh04Messing1972}. Its proof uses the epimorphisms
\(F,V\) obtained from the two factorizations of \([p]\),
and establishes finite local freeness of the Frobenius kernels.

\begin{corollary}[The finite neighborhood chain for a BT group]
\label{cor:ch04-bt-frobenius-neighbourhoods}
For \(m\geq n\geq1\),
\[
 G[n]=G(m)[n]=H[n].
\]
For every \(k\leq p^n-1\), one has
\begin{equation}
 \operatorname{Inf}^kG
   =\operatorname{Inf}^kH
   =\operatorname{Inf}^kG(n)
   \ \subset\ G(n)[n]=G[n]=H[n]\ \subset\ G(n).
 \label{eq:ch04-bt-neighbourhood-chain}
\end{equation}
In particular \(G(n)\) is smooth along its identity through
order \(p^n-1\).
\end{corollary}

\begin{proof}
The relation \(V^nF^n=[p^n]\) gives \(G[n]\subset G(n)\).
For \(m\geq n\), the kernel of \(F^n\) on \(G(m)\) is
therefore the full \(G[n]\), and the formal-completion
description gives \(H[n]=G[n]\).
Completion does not change finite neighborhoods of the
identity, so \(\operatorname{Inf}^kG=\operatorname{Inf}^kH\).
In formal coordinates the latter is cut out by
\(J^{k+1}\). If \(k+1\leq p^n\), the defining ideal
\((X_a^{p^n})\) of \(H[n]\) is contained in \(J^{k+1}\).
This proves \(\operatorname{Inf}^kG\subset H[n]\subset G(n)\).
Taking the \(k\)-th neighborhood in this closed immersion
then gives \(\operatorname{Inf}^kG(n)=\operatorname{Inf}^kG\).
All equalities and inclusions in
\eqref{eq:ch04-bt-neighbourhood-chain} follow, and the
formal coordinates give the smoothness assertion.
\end{proof}

\begin{proposition}[Dimension and Cartier-dual dimension]
\label{prop:ch04-bt-dual-dimension}
Let \(G\) have height \(h\), let \(d\) be the dimension of
its formal completion, and let \(d^*\) be the dimension
of the formal completion of its Cartier-dual BT group
\(G^D\). These are locally constant functions on \(S\), and
\[
 d+d^*=h.
\]
\end{proposition}

\begin{proof}
The assertion can be checked on geometric fibers. Write
\(A=G[p]\) on such a fiber. Its order is \(p^h\).
The formal coordinates just established give
\[
 \operatorname{rk}\ker F_A=p^d,\qquad
 \operatorname{rk}\ker F_{A^D}=p^{d^*}.
\]
On the full divisible group, both \(F\) and \(V\) are
epimorphisms because \(VF=FV=[p]\).
If \(x\in\ker(V:A^{(p)}\to A)\), lift it locally as
\(x=F(y)\) in the full group. Then
\([p]y=VF(y)=Vx=0\), so \(y\in A\).
Thus
\[
 \im(F:A\to A^{(p)})=\ker(V:A^{(p)}\to A).
\]
The first rank equality therefore gives
\(\operatorname{rk}\ker V=p^{h-d}\).

Finite Cartier duality exchanges \(F\) and \(V\), as in
Theorem~\ref{thm:ch04-finite-cartier-duality}.
It identifies \(\ker V_A\) with the dual of
\(\operatorname{coker}F_{A^D}\).
The source and target of \(F_{A^D}\) both have order \(p^h\);
its kernel and cokernel consequently have the same order.
Hence \(\operatorname{rk}\ker V_A=p^{d^*}\).
Comparing exponents gives \(h-d=d^*\).
Over the geometric field all kernels, images and quotients
used here are finite group schemes; the rank equalities
come from their exact sequences.
\end{proof}

The symbol \(d^*\) in this proposition is defined by Cartier
duality. The manuscript's marginal exponent is uncertain
between a duality mark and a star; no resolution of that
handwriting is needed for the stated identity.

\paragraph{The missing reference.}
The original scan identifies Proposition~2.1 only by a reference
to Notes~I, Proposition~14, and points from Proposition~2.2
to Notes~I, Proposition~1. We have not been able to identify
the separate Notes~I text. The results above
give precise proofs or exact classical references for the
explicit finite-Frobenius, graded, finite-order, formal-completion
and dimension assertions on the page. They do not assign an
invented statement to its otherwise unstated Proposition~2.1.

%% file: chapters/ch04_level_two_degeneration.tex
\section{A cyclic-to-additive degeneration}
\label{sec:ch04-level-two-degeneration}
\sourceplace{129}{106--108}

The subgroup sketch on scan~108 asks for a cyclic group of order
\(p^2\) to degenerate to \(\alpha_p^2\). The same sketch places
it inside a Tate-flat level-two group whose generic fiber is
\((\mathbb Z/p^2)^2\). These are different requirements. We
construct the first family and prove that the proposed ambient
requirement is impossible. The argument works at every prime.

The family is classical. In Sa\"idi's deformed Artin--Schreier--Witt
construction \citep[\S\S2.3--2.3.1, pp.~9--11]{TomeACh04Saidi2004},
take \(m_1=1\), \(m_2=p+1\), and \(\pi=t\).
His group \(H_{m_1,m_2}\) is the equalizer of \(F\) and \(I_{m_1,m_2}\)
on the deformed Witt group. These choices give exactly the equations
and cocycle below. The equalizer formulation includes \(p=2\), where
coordinate subtraction must retain the quadratic term of the Witt
inverse. We give the direct all-prime verification.

Kothari gives another construction
\citep[Lem.~2.1, pp.~343--344]{TomeACh04Kothari2026}: deform
\(\mu_{p^2}\) to \(\alpha_p^2\) by the Hopf algebra
\[
 R[u,z]/(u^p,z^p-tu),\qquad
 \Delta(z)=z\otimes1+1\otimes z+t z\otimes z,
\]
and take its Cartier dual. His Remark~2.2 credits Sean Cotner
with a geometric construction using an elliptic degeneration.
Thus existence is not a new result here. The finite
Dieudonn\'e argument below addresses the additional ambient
requirement in the manuscript.

Here \(\alpha_p^2\) means the product of two copies of
\(\alpha_p\). By a \(\Lambda_2\)-flat group, with
\(\Lambda_2=\mathbb Z/p^2\), we mean the condition of
Proposition~\ref{prop:ch04-tate-criterion}: for the associated
commutative fppf sheaf killed by \(p^2\),
\[
 \ker[p]=\operatorname{im}[p].
\]
This condition is distinct from flatness of its underlying scheme
over the base. The word height for a modern BT group below is
determined by the ranks \(\operatorname{rk}H[p^n]=p^{nh}\);
the historical use of the numeral two in the Tate-level discussion
is kept distinct from this rank convention.

\subsection{The finite flat family}

Define the integral polynomial
\begin{equation}
 C_p(X,X')=\frac{(X+X')^p-X^p-X'^p}{p}
       \in\mathbb Z[X,X'].
 \label{eq:ch04-degeneration-cocycle}
\end{equation}
Its coefficients are integral because \(p\) divides
\(\binom pi\) for \(0<i<p\). In characteristic \(p\) we use
the reduction of this polynomial; the notation does not divide
by \(p\) in the coefficient ring. It is symmetric and homogeneous
of degree \(p\), and direct expansion gives the cocycle identity
\begin{equation}
 C_p(X,X')+C_p(X+X',X'')
   =C_p(X',X'')+C_p(X,X'+X'').
 \label{eq:ch04-degeneration-cocycle-identity}
\end{equation}

\begin{proposition}[A cyclic-to-additive degeneration]
\label{prop:ch04-cyclic-additive-degeneration}
Let \(k\) be any field of characteristic \(p\), let
\(R=k[[t]]\), and let \(K=k((t))\). The algebra
\begin{equation}
 A=R[x,y]/\bigl(x^p-t^{p-1}x,\;y^p-t^{p^2-1}y\bigr)
 \label{eq:ch04-degeneration-algebra}
\end{equation}
has a commutative Hopf structure defined by
\begin{align}
 \Delta(x)&=x\otimes1+1\otimes x,\notag\\
 \Delta(y)&=y\otimes1+1\otimes y
       -tC_p(x\otimes1,1\otimes x),\notag\\
 \epsilon(x)&=\epsilon(y)=0,\qquad
 \iota(x)=-x,\quad
 \iota(y)=-y+tC_p(x,-x).
 \label{eq:ch04-degeneration-hopf}
\end{align}
The group \(G=\Spec A\) is finite flat of rank \(p^2\), with
\[
 G_K\simeq(\mathbb Z/p^2)_K,
 \qquad G_k\simeq\alpha_p\times\alpha_p.
\]
It is killed by \(p^2\), and its multiplication-by-\(p\) map is
\begin{equation}
 [p](x,y)=(0,tx^p)=(0,t^p x).
 \label{eq:ch04-degeneration-p-map}
\end{equation}
\end{proposition}

\begin{proof}
The two monic relations make \(A\) free over \(R\), with basis
\(x^iy^j\), \(0\leq i,j<p\). Thus its rank is \(p^2\).
The first relation is preserved by the proposed coproduct.
For the second, put \(X=x\otimes1\) and \(X'=1\otimes x\).
The coefficients of \(C_p\) lie in \(\mathbb F_p\), so
\[
 C_p(X,X')^p=C_p(X^p,X'^p)
           =t^{p(p-1)}C_p(X,X').
\]
It follows that the \(p\)-th power of the cross term in
\(\Delta(y)\) is \(-t^{p^2}C_p(X,X')\), which is precisely
its coefficient in \(t^{p^2-1}\Delta(y)\). This computation
also holds when \(p=2\). Hence the coproduct respects both
relations. Equation~\eqref{eq:ch04-degeneration-cocycle-identity}
proves coassociativity, and symmetry proves commutativity of
the group law. The counit and inverse identities follow from
the displayed formulas. The inverse respects the relations:
this can be checked after inverting \(t\), since \(A\) is
\(R\)-free. The same faithful passage to the generic fiber
is valid in every tensor power of \(A\).

Over \(K\), set
\[
 a=x/t,\qquad b=y/t^{p+1}.
\]
The equations become \(a^p=a\) and \(b^p=b\), and the law is
\begin{equation}
 (a,b)+(a',b')=(a+a',\;b+b'-C_p(a,a')).
 \label{eq:ch04-degeneration-generic-law}
\end{equation}
This is the length-two Witt law on the \(p^2\) points
\((a,b)\in\mathbb F_p^2\). To identify the group without an
extra classification input, repeatedly add \((a,b)\). The
cocycle terms telescope: before reduction modulo \(p\), the
second coordinate of the \(p\)-fold sum is
\[
 pb-\frac{(pa)^p-pa^p}{p}
      =pb-(p^{p-1}-1)a^p.
\]
It reduces to \(a^p\), so
\([p](a,b)=(0,a^p)\). In particular \((1,0)\) has order
\(p^2\). Since \(a^p-a\) and \(b^p-b\) have their distinct
roots in \(\mathbb F_p\), the group scheme is constant with
\(p^2\) elements. The element just found generates it.

The same telescoping with cocycle coefficient \(t\), or the
coordinate change above followed by \(R\)-freeness, gives
\eqref{eq:ch04-degeneration-p-map} on \(G\). Applying it twice
gives zero. Finally, reduction modulo \(t\) makes \(x^p=y^p=0\)
and removes the cross term. Both coordinates are primitive, which
identifies the special group as \(\alpha_p\times\alpha_p\).
\end{proof}

\begin{corollary}[Failure of Tate flatness]
\label{cor:ch04-degeneration-not-tate-flat}
The family of Proposition~\ref{prop:ch04-cyclic-additive-degeneration}
is not \(\Lambda_2\)-flat. Its kernel of multiplication by
\(p\) is not flat over \(R\).
\end{corollary}

\begin{proof}
The generic kernel has rank \(p\), whereas the special kernel
is all of \(G_k\), of rank \(p^2\). More explicitly its
coordinate algebra is \(A/(t^p x)\). The class of \(x\) is
nonzero, as its reduction in \(A/(t)\) is nonzero, but it is
annihilated by \(t^p\). Hence this algebra is not flat over
the DVR. On the special fiber, \(\ker[p]=G_k\) and
\(\operatorname{im}[p]=0\), so the Tate condition fails as
well. A level-two truncated BT family cannot have this behavior.
\end{proof}

\subsection{The obstruction in height two}

\begin{proposition}[No such subgroup in the proposed ambient group]
\label{prop:ch04-degeneration-height-two-obstruction}
Let \(S\) be a characteristic-\(p\) scheme and let \(s\) be
a geometric point. Let \(H/S\) be a commutative finite locally
free group of rank \(p^4\), killed by \(p^2\), which is
\(\Lambda_2\)-flat. There is no finite locally free closed
subgroup \(J\subset H\) of rank \(p^2\) with
\(J_s\simeq\alpha_p^2\).

In particular no family of the preceding special-fiber type can
be a subgroup of a height-two BT level-two group, even when its
generic fiber is the specified constant group
\((\mathbb Z/p^2)^2\).
\end{proposition}

\begin{proof}
The equality \(\ker[p]=\operatorname{im}[p]\) is preserved
by base change of fppf sheaves. Work over the algebraically
closed residue field at \(s\). The exact classical finite
Dieudonn\'e anti-equivalence takes the resulting exact middle
term in
\[
 H_s\xrightarrow{p}H_s\xrightarrow{p}H_s
\]
to \(\ker(p:M\to M)=pM\), where \(p^2M=0\).
The classical input is the finite equivalence of
\citet[Ths.~3.14 and 3.19, pp.~87--99]{TomeAOda1969}; its
rank-length assertion is recorded in
\eqref{eq:ch04-fc-rank-length}.

The elementary structure theorem over the DVR \(W\) expresses
\(M\) as a sum of modules \(W/p\) and \(W/p^2\).
A \(W/p\) summand contributes to \(\ker p\) but not to
\(pM\), so no such summand occurs. Since \(H_s\) has rank
\(p^4\), the \(W\)-length is four. Thus
\[
 M\simeq(W/p^2)^2.
\]
The module of \(H_s[p]\) is \(M/pM\), so that group has
rank \(p^2\). As \(J_s\) is killed by \(p\), its inclusion
factors through \(H_s[p]\). A closed immersion of finite
group schemes over a field with equal rank is an isomorphism:
the corresponding surjective map of coordinate vector spaces
has equal finite dimensions. Hence
\(H_s[p]\simeq\alpha_p^2\).

Both \(F\) and \(V\) consequently vanish on \(M/pM\).
It follows that \(F(M)\subset pM\) and \(V(M)\subset pM\).
The semilinear operators preserve \(pM\), since Witt
Frobenius fixes \(p\). Therefore
\[
 FV(M)\subseteq p^2M=0.
\]
This contradicts \(FV=p\) on the nonzero free
\(W/p^2\)-module \(M\). No passage to an infinite BT
group was needed for the finite Tate-flat conclusion.
\end{proof}

The same argument gives a useful necessary bound in larger
height. If a BT group of height \(h\) contains \(\alpha_p^2\)
in its \(p\)-torsion, its mod-\(p\) module \(N\) has a
quotient \(k^2\) on which \(F=V=0\). Consequently
\[
 2\leq\dim_k N/(FN+VN)
      \leq\min\{h-\dim FN,h-\dim VN\}\leq h/2.
\]
Here \(\dim FN+\dim VN=h\) follows from the exactness in
Proposition~\ref{prop:ch04-mod-p-exactness}. Thus \(h\geq4\).
This necessary condition is not an assertion that the displayed
DVR family embeds in any particular larger-height BT group.

\subsection{Controls and the exact source boundary}

At \(p=2\), the family has the explicit presentation
\[
 A=R[x,y]/(x^2-tx,y^2-t^3y),\qquad
 \Delta(y)=y\otimes1+1\otimes y+t x\otimes x.
\]
The generic point \((t,0)\) has double \((0,t^3)\) and
order four, whereas the special fiber is \(\alpha_2^2\).
Its multiplication-by-two formula is \((0,t^2x)\).
The ambient obstruction uses \(FV=2\ne0\) on a free
\(W_2\)-module and therefore also includes this prime.

\begin{example}[The scaling gap cannot be omitted]
\label{ex:ch04-degeneration-scaling-gap}
More generally, rescale the generic law by
\(x=t^b a\), \(y=t^c b_1\), with \(b\geq1\) and
\(c>pb\), using the equations
\[
 x^p=t^{b(p-1)}x,\qquad y^p=t^{c(p-1)}y.
\]
Its integral cocycle coefficient is
\(t^{c-pb}\), so the special group is again \(\alpha_p^2\).
The construction above uses \(b=1,c=p+1\).

If instead \(c=pb\), the special algebra still has the form
\(k[x,y]/(x^p,y^p)\), but its group law has cocycle
coefficient one. Its invariant derivations include
\[
 D=\partial_x-x^{p-1}\partial_y,\qquad E=\partial_y.
\]
Direct iteration on the generators gives
\[
 D^p(x)=0,\qquad D^p(y)=-(p-1)!=1,
 \qquad\text{hence }D^{[p]}=E.
\]
The last equality uses the nonzero residue of Wilson's factorial
identity. Thus its restricted Lie algebra has nonzero restricted
power. It cannot be the group \(\alpha_p^2\), whose restricted
power is zero. The underlying truncated coordinate algebra alone
does not identify the special group.
\end{example}

The original images of scans~106--108 confirm both the closure
diagram and the cyclic-to-additive sketch within the larger
ambient diagram. The separate appearances of \(\Phi\) on
scans~107 and~110 do not define its functor or the conjecture
to which its proposed Galois d\'evissage refers. Likewise the
symbols \(C,u,C=C^{(p)}\) on scan~108 do not provide a specified
group, a chosen Frobenius-twist identification and the required
maps. The construction above settles a precise existence
question; the ambient proposition refutes the stronger stated
combination. Neither result assigns invented meanings to those
remaining symbols or proves an arbitrary-base closure theorem.

\resultstatus{Origin: Sa\"idi's deformed Witt family, also obtained by
Kothari by Cartier duality; a direct all-prime proof and the finite
Dieudonn\'e ambient correction are supplied here.
Scope: the bare degeneration exists, while the
specified Tate-flat ambient is impossible. The arbitrary-base closure
and unspecified \(\Phi,C,u\) questions remain separate.}

%% file: chapters/ch04_level_two_general_base.tex
\section{Level-two groups over a general base}
\label{sec:ch04-level-two-general-base}

Fix a prime \(p\), and put \(\Lambda_2=\ZZ/p^2\ZZ\).
All group schemes are commutative and all sheaves are on the
fppf site. For a sheaf killed by \(p^2\), coefficient flatness
over \(\Lambda_2\) means \(A[p]=pA\), the level-two case of
Proposition~\ref{prop:ch04-tate-criterion}.
Flatness over the base scheme is a separate condition.

\sourceplace{129}{106--108}
\resultstatus{Origin: refines the manuscript's level-two diagram
and criterion using classical finite-flat quotient theory.
Scope: the two quotient maps are typed separately;
rank and closure hypotheses are explicit.}

The finite-flat inputs used below are the Stacks Project,
Proposition~39.23.9, Tag~03BM, and Lemma~37.16.4, Tag~039E
\citep{TomeACh04Stacks03BM,TomeACh04Stacks039E}.
The first represents the affine finite-flat equivalence relation;
the second passes from fiberwise flatness to flatness when the
source is flat and locally of finite presentation over the base.
Neither statement requires a noetherian base.

\subsection{The two defects as sheaves}

\begin{proposition}[Two defect sequences]
\label{prop:ch04-general-two-defects}
Let \(G_2\) be an abelian sheaf killed by \(p^2\), with
\[
 G_1=G_2[p]=pG_2.
\]
Suppose that \(H_1\subseteq G_1\) and \(H_2\subseteq G_2\)
satisfy \(pH_2\subseteq H_1\subseteq H_2\). Put
\[
 Q_i=G_i/H_i,\quad
 j:Q_1\longrightarrow Q_2,\quad
 \bar p:Q_2\twoheadrightarrow Q_1,\quad
 f:H_2/H_1\longrightarrow H_1,
\]
where \(f\) and \(\bar p\) are induced by multiplication by
\(p\). Define the sheaves
\[
 D=(H_2\cap G_1)/H_1=\ker f=\ker j,\qquad
 E=H_1/pH_2=\operatorname{coker}f,\qquad
 L=\ker\bar p.
\]
Then
\begin{align}
 0&\longrightarrow D\longrightarrow Q_1
   \longrightarrow L\longrightarrow E\longrightarrow0,
 \label{eq:ch04-general-defect-L}\\
 0&\longrightarrow E\longrightarrow Q_2[p]/pQ_2
   \longrightarrow D\longrightarrow0.
 \label{eq:ch04-general-defect-tate}
\end{align}
There is a canonical isomorphism
\begin{equation}
 Q_2[p]/pQ_2 \xrightarrow{\ \sim\ } H_2[p]/pH_2.
 \label{eq:ch04-general-connecting}
\end{equation}
In particular, \(H_2\) is coefficient-flat if and only if
\(Q_2\) is coefficient-flat, and either assertion is
equivalent to \(D=E=0\).
\end{proposition}

\begin{proof}
The map \(\bar p\) is epic because \(p:G_2\to G_1\) is
epic, and
\[
 j\bar p=p_{Q_2},\qquad \bar p j=0.
\]
The inverse image of zero under \(G_1\to G_2/H_2\) is
\(G_1\cap H_2=H_2[p]\). This gives both formulas for
\(D\); the formula for \(E\) follows directly from \(f\).

For a section of \(L\), choose locally a lift \(g\in G_2\).
Then \(pg\in H_1\), and its class modulo \(pH_2\) is
independent of the lift. The resulting map \(L\to E\) is
epic: every section of \(H_1\subseteq G_1=pG_2\) is locally
of the form \(pg\). Its kernel consists of classes for which
\(pg=ph\) with \(h\in H_2\). Then \(g-h\in G_1\), so
this kernel is \(\im j\). This proves
\eqref{eq:ch04-general-defect-L}.

The restriction of \(\bar p\) maps \(Q_2[p]\) epimorphically
onto \(D=\ker j\): a lift under \(\bar p\) of a section of
\(D\) is killed by \(p=j\bar p\). Its kernel is \(L\).
Since \(\im j=pQ_2\), division by this common subsheaf
gives \eqref{eq:ch04-general-defect-tate}.

For the connecting map, lift \(q\in Q_2[p]\) locally to
\(g\in G_2\), and send its class to \(pg\bmod pH_2\).
Here \(pg\in H_2[p]\). A different lift changes this by
\(pH_2\), and adding a member of \(pQ_2\) to \(q\)
does not change it, since \(p^2G_2=0\).
Every \(h\in H_2[p]\subseteq G_1\) is locally \(pg\), so
the map is onto. If \(pg=ph\) for \(h\in H_2\), then
\(g-h\in G_1=pG_2\), and the class of \(q\) belongs to
\(pQ_2\). This proves injectivity and
\eqref{eq:ch04-general-connecting}.
Finally, the filtration
\(pH_2\subseteq H_1\subseteq H_2[p]\) has successive
quotients \(E,D\). Its total quotient vanishes exactly
when both do.
\end{proof}

No representability of \(D\) or \(E\) was used. In particular,
the displayed defect is the kernel of \(j\), whereas
\(L\) is the kernel of the different map \(\bar p\).
The map \(Q_1\to L\) has kernel \(D\) and cokernel \(E\).
The map \(Q_1\to Q_2[p]\) has kernel \(D\), and is epic
exactly when \(D=E=0\).

\subsection{Finite locally free flags}

\begin{lemma}[Finite-flat preliminaries and equal ranks]
\label{lem:ch04-general-finite-flat}
Let \(S\) be any scheme.
\begin{enumerate}
\item If \(G_2/S\) is finite locally free and coefficient-flat
over \(\Lambda_2\), then \(G_1=G_2[p]\) is finite locally
free, and \(p:G_2\to G_1\) is finite locally free and
surjective.
\item The fppf quotient of a finite locally free group scheme
by a finite locally free closed subgroup is represented by
a finite locally free group scheme.
\item A homomorphism between finite locally free group schemes
of the same rank is monic if and only if it is epic as an
fppf sheaf, and either condition makes it an isomorphism.
\end{enumerate}
\end{lemma}

\begin{proof}
For the second assertion, work locally on an affine base.
The subgroup action is a finite locally free equivalence
relation, so Tag~03BM represents its quotient \(Q\), with
the original group \(G\to Q\) finite locally free and
surjective. Flatness and local finite presentation of \(Q\)
over \(S\) descend along this cover. The quotient is affine,
and its coordinate ring is a subring of the finite
coordinate algebra of \(G\); it is therefore integral over
the base. Being also of finite type, it is finite.
Thus \(Q/S\) is finite locally free. The local quotients
glue because they represent the same sheaf.

For the first assertion, \(G_1\) is finite and finitely
presented, and coefficient flatness makes \(p:G_2\to G_1\)
an fppf epimorphism. On a geometric fiber, every finite
group scheme and its kernel are flat over the field.
The quotient assertion just proved therefore makes the
fiber map faithfully flat. Tag~039E now applies: \(G_2\)
is flat and locally of finite presentation over \(S\), and
\(G_1\) is locally of finite type. Consequently \(p\) is
flat, and its surjectivity makes \(G_1/S\) flat as well.
The stated finite-presentation properties give finite local
freeness.

A monomorphism in the third assertion is a finite
monomorphism, hence a closed immersion
\citep[Tag~03BB, Lemma~29.45.15]{TomeACh04Stacks03BB}.
Its coordinate map is a surjection between locally free
modules of the same rank and is therefore invertible.
For an fppf epimorphism, pass to any geometric fiber.
The coordinate map there is injective: a function whose
pullback vanishes vanishes after an fppf cover of the target
on which the identity section lifts. Equal finite dimensions
make this injection an isomorphism. The original map between
locally free coordinate modules is consequently an isomorphism
on every fiber, hence is an isomorphism. This argument makes
no prior flatness assumption on its kernel over \(S\).
\end{proof}

\begin{theorem}[The balanced-rank criterion]
\label{thm:ch04-level-two-balanced}
Let \(S\) be any scheme, let \(G_2/S\) be finite locally
free and coefficient-flat over \(\Lambda_2\), and put
\(G_1=G_2[p]\).
Let \(H_i\subseteq G_i\) be finite locally free closed
subgroup schemes satisfying
\[
 pH_2\subseteq H_1\subseteq H_2,\qquad
 \operatorname{rk}_S H_2=(\operatorname{rk}_S H_1)^2.
 \tag{R}
\]
Use the maps and quotients of
Proposition~\ref{prop:ch04-general-two-defects}.
The following seven conditions are equivalent:
\begin{enumerate}[labelindent=0pt,leftmargin=3em,labelwidth=2.5em,labelsep=0.5em,align=left]
\item[\((a)\)] \(H_1=H_2\cap G_1\).
\item[\((c)\)] \(H_2\) is coefficient-flat over \(\Lambda_2\).
\item[\((d)\)] \(f:H_2/H_1\to H_1\) is monic.
\item[\((e)\)] \(f:H_2/H_1\to H_1\) is epic.
\item[\((f)\)] \(p:H_2\to H_1\) is epic.
\item[\((f^*)\)] \(j:Q_1\to Q_2\) is monic.
\item[\((c^*)\)] \(Q_2\) is coefficient-flat over \(\Lambda_2\).
\end{enumerate}
When they hold, \(j\) identifies
\[
 Q_1=Q_2[p]=pQ_2.
\]
Each of the natural maps
\[
 Q_1\longrightarrow\ker(\bar p:Q_2\to Q_1),\qquad
 Q_1\longrightarrow Q_2[p]
\]
is monic, epic, or invertible exactly under these conditions.
Here and below, epimorphisms are understood in the fppf
category of sheaves.
\end{theorem}

\begin{proof}
All the subgroup quotients are finite locally free by
Lemma~\ref{lem:ch04-general-finite-flat}. Rank balance
makes \(H_2/H_1\) and \(H_1\) have the same rank.
For \(f\), monicity, epimorphy and invertibility are
therefore equivalent. Its kernel is \(D\) and its cokernel
is \(E\), so \(D=0\), \(E=0\), and \(D=E=0\) are now
equivalent. The conditions \((a),(d),(f^*)\) say \(D=0\);
\((e),(f)\) say \(E=0\); and the two coefficient-flatness
conditions say \(D=E=0\).

For the first additional map, monicity is \(D=0\) and
epimorphy is \(E=0\), by
\eqref{eq:ch04-general-defect-L}. For the second,
monicity is again \(D=0\), and epimorphy says
\(Q_2[p]=pQ_2\), since \(\im j=pQ_2\).
These all give the same criterion. The identifications follow.
\end{proof}

\begin{theorem}[Including scheme flatness of the intersection]
\label{thm:ch04-level-two-eight-general}
In the preceding setting, rank balance may be replaced by
the following hypothesis: there is a set of geometric points
\(\bar s\to S\), meeting every nonempty open-and-closed
subscheme of \(S\), such that \(H_{2,\bar s}\) is
coefficient-flat over \(\Lambda_2\).
Then the seven conditions in
Theorem~\ref{thm:ch04-level-two-balanced} and the condition
\[
 (b)\qquad H_2\cap G_1\text{ is flat over }S
\]
are equivalent. A good geometric point on each connected
component is a sufficient special case.
\end{theorem}

\begin{proof}
At each good geometric point, the inclusions
\[
 pH_{2,\bar s}\subseteq H_{1,\bar s}
 \subseteq H_{2,\bar s}[p]
\]
force equality. Thus rank balance holds at all these
points. Its failure locus is open and closed, since ranks
of finite locally free schemes are locally constant.
The assumed set of points therefore forces rank balance
everywhere.

Let \(P=H_2\cap G_1\). This intersection is finite and
finitely presented over \(S\). If it is flat, it is finite
locally free. At every good geometric point its rank equals
that of \(H_1\). The same open-and-closed argument makes
their ranks equal on all of \(S\). The closed immersion
\(H_1\to P\) is then an isomorphism by the coordinate-module
argument of Lemma~\ref{lem:ch04-general-finite-flat}.
Conversely, \(P=H_1\) makes \(P\) finite locally free.
This proves \((a)\Longleftrightarrow(b)\).
\end{proof}

\begin{example}[The rank and good-fiber hypotheses]
\label{ex:ch04-level-two-missing-hypotheses}
All groups in these examples are constant group schemes over
a field, so every stated subgroup and intersection is an
actual finite locally free group scheme.
If \(G_2=\ZZ/p^2\ZZ\) and \(H_2=H_1=G_1\), then
\(f:0\to H_1\) is monic but not epic. Thus rank balance
cannot simply be omitted. With \(H_2=G_1\) and \(H_1=0\)
instead, \(f:H_2\to0\) is epic but not monic.

For the eighth condition, take
\[
 G_2=(\ZZ/p^2\ZZ)^2,\qquad
 H_2=G_1=(\ZZ/p\ZZ)^2,\qquad
 H_1=(\ZZ/p\ZZ)\times0.
\]
Rank balance holds and \(H_2\cap G_1\) is flat. Nevertheless,
\(H_1\ne H_2\cap G_1\), and all seven conditions fail.
There is no good fiber. These examples test omitted
hypotheses of the flag criterion; their \(H_2\) is not
coefficient-flat at a generic point.
\end{example}

\subsection{What schematic closure requires}

\begin{lemma}[Detecting subgroup laws by schematic dominance]
\label{lem:ch04-general-schematic-detection}
Let \(t:T\to S\) be schematically dominant, and let \(Y\)
be a finite locally free \(S\)-scheme.
A morphism from \(Y\) to an \(S\)-scheme factors through
a given closed subscheme if its pullback to \(T\) does so.
\end{lemma}

\begin{proof}
On an affine open \(U=\Spec R\subseteq S\), schematic
dominance gives an injection
\[
 R\longrightarrow\Gamma(T_U,\OO_{T_U}).
\]
The coordinate module of \(Y_U\) is finite projective.
As a direct summand of a finite free module, it remains
injective after tensoring this map. Its tensor product
with the ring on the right computes the sections of the
finite algebra on \(T_U\).
The image in \(\OO_Y\) of the pulled-back defining ideal
of the closed target is a quasi-coherent ideal. On the
affine scheme \(Y_U\), every section of this ideal maps
to zero after pullback to \(T_U\), and hence is zero by
the injection just proved. The ideal is therefore zero,
which is exactly the required factorization.
\end{proof}

\begin{theorem}[A general-base closure criterion]
\label{thm:ch04-level-two-schematic-dominance}
Let \(G_2/S\) be finite locally free and coefficient-flat
over \(\Lambda_2\), put \(G_1=G_2[p]\), and let
\(t:T\to S\) be schematically dominant.
Suppose finite locally free closed \emph{subschemes}
\(H_2\subseteq G_2\) and \(H_1\subseteq G_1\) are given.
Assume their pullbacks to \(T\) are subgroup schemes,
\(H_{2,T}\) is coefficient-flat, and
\[
 H_{1,T}=pH_{2,T}.
\]
Then \(H_1,H_2\) are subgroup schemes over \(S\), they
satisfy \(pH_2\subseteq H_1\subseteq H_2\), and all eight
conditions of Theorem~\ref{thm:ch04-level-two-eight-general},
together with its assertions about the two maps from
\(Q_1\), are equivalent.
\end{theorem}

\begin{proof}
The products \(H_i\times_S H_i\) are finite locally free.
Apply Lemma~\ref{lem:ch04-general-schematic-detection} to
the ambient multiplication maps restricted to these products.
Since they factor through \(H_i\) after base change to \(T\),
they do so over \(S\). The same argument applies to
inversion on \(H_i\), and schematic dominance of \(T\to S\)
applies to the identity sections. Thus both closed
subschemes inherit the group laws. Apply the lemma to
the source \(H_1\) for \(H_1\subseteq H_2\), and to the
source \(H_2\) for \(pH_2\subseteq H_1\).

The image of a schematically dominant morphism is dense:
an open subset missed by it would have its structure sheaf
inject into zero. Coefficient flatness on a geometric fiber
descends along an extension of its residue field, since
the kernel--image equality can be checked after a faithfully
flat field extension. The geometric fibers reached from
\(T\) are therefore good and meet every nonempty
open-and-closed subscheme of \(S\).
Theorem~\ref{thm:ch04-level-two-eight-general} applies.
\end{proof}

\begin{corollary}[Integral bases with finite locally free closures]
\label{cor:ch04-level-two-integral-closures}
Let \(S\) be integral, with generic point \(\eta\), and
let \(G_2/S\) be as above.
Let \(H_{2,\eta}\subseteq G_{2,\eta}\) be a finite subgroup
which is coefficient-flat over \(\Lambda_2\).
Form its schematic closure \(H_2\) in \(G_2\), and the
closure \(H_1\) of \(pH_{2,\eta}\) in \(G_1\).
If both closures are finite locally free over \(S\), they
are subgroup schemes and satisfy the complete eight-condition
criterion and the two additional map criteria.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:ch04-level-two-schematic-dominance}
to \(\eta\to S\). The subgroup laws are part of its
conclusion, established using finite local freeness.
\end{proof}

The closures are finite because they are closed subschemes
of finite schemes. Over a discrete valuation ring their
finite coordinate modules are torsion-free, hence free.
This recovers Proposition~\ref{prop:ch04-level-two-dvr}.
Over a higher-dimensional base, finite local freeness of
the closures is an actual additional hypothesis.

\subsection{A finite closure whose group law fails}

\resultstatus{Origin: explicit counterexample calculations in this chapter; the elliptic input
is classical and is cited below. Scope: the first example tests the closure step; the second has both
a genuinely coefficient-flat ambient and a coefficient-flat generic subgroup.}

\begin{example}[The nonflat closure of an infinitesimal line]
\label{ex:ch04-alpha-two-nonhopf-closure}
Let \(k\) have characteristic two, \(R=k[s,t]\), and
\(K=k(s,t)\). In
\[
 G=\alpha_{2,R}^2
   =\Spec R[x,y]/(x^2,y^2),
\]
take the generic subgroup given by
\(x=sz,\ y=tz\), with \(z^2=0\). Its schematic closure
has coordinate algebra
\begin{equation}
 C=R+(s,t)z
   =R[x,y]/(x^2,y^2,tx-sy,xy).
 \label{eq:ch04-alpha-closure-algebra}
\end{equation}
It is finite and torsion-free over \(R\), but is nonflat
and is not a subgroup scheme of \(G\).
\end{example}

\begin{proof}
Every element of \(R[x,y]/(x^2,y^2)\) is uniquely
\(a+bx+cy+dxy\). Its image is \(a+(bs+ct)z\).
The syzygies of \((s,t)\) in \(k[s,t]\) are generated
by \((t,-s)\), giving exactly
\eqref{eq:ch04-alpha-closure-algebra}. This image in the
generic coordinate algebra is the schematic closure algebra.
At \(\mathfrak m=(s,t)\),
\[
 C/\mathfrak mC
   =k\oplus(\mathfrak m/\mathfrak m^2)z
\]
has dimension three; the generic rank is two. Thus \(C\)
is not flat.

The ambient coordinates \(x,y\) are primitive. Although
\(xy=0\) on the closure, its coproduct in \(C\otimes_R C\)
would have to satisfy
\[
 0=x\otimes y+y\otimes x.
\]
After reduction at \(\mathfrak m\), the classes of \(x,y\)
are independent. The two displayed tensors are distinct
basis vectors, so their sum is nonzero even in
characteristic two. The closure ideal is not a Hopf ideal,
and ambient multiplication does not restrict to the closure.
\end{proof}

The ambient group in this example is killed by two, so is
not coefficient-flat over \(\ZZ/4\ZZ\). The following
construction puts the same obstruction in the actual
level-two setting.

\begin{proposition}[A graph inside a coefficient-flat ambient]
\label{prop:ch04-tate-graph-nonhopf-closure}
Let \(k\) be a field of characteristic two. Suppose
\(T/k\) is a finite group scheme coefficient-flat over
\(\ZZ/4\ZZ\), put \(T_1=T[2]\), and suppose there are
an fppf epimorphism \(\pi:T_1\to\alpha_2\) and a closed
immersion \(i:\alpha_2\to T_1\).
Over \(R=k[s,t]\), there is a coefficient-flat generic
subgroup \(H_{2,K}\subseteq T_K^2\), where \(K=k(s,t)\),
with the following properties:
\begin{enumerate}
\item \(H_{2,K}\simeq T_K\).
\item The closure of \(2H_{2,K}\) is the finite locally
free subgroup \(T_{1,R}\times0\).
\item The closure \(H_2\) of \(H_{2,K}\) is finite and
nonflat, and is not a subgroup scheme of \(T_R^2\).
\end{enumerate}
If \(\dim_k\OO(T)=2m\), this closure has generic rank
\(2m\) and fiber dimension \(3m\) at \((s,t)\).
\end{proposition}

\begin{proof}
Put \(q=\pi[2]:T\twoheadrightarrow\alpha_2\).
It is an fppf epimorphism and vanishes on \(T_1\).
Let \(u\in B=\OO(T)\) be the pullback of the coordinate
of \(\alpha_2\). Thus \(u\) is primitive and \(u^2=0\).
The finite-group quotient theorem over the field makes
\(B\) a free module of rank \(m\) over \(k[u]/(u^2)\).
It has a basis containing \(1\): modulo the maximal
ideal \((u)\), the nonzero vector \(1\) extends to a
basis, whose lifts are a basis over this local Artinian
ring. Consequently
\[
 B=V\oplus uV,\qquad \dim_kV=m,\qquad 1\in V.
\]

With \(\lambda=t/s\in K\), let \(H_{2,K}\) be the graph
of the homomorphism
\[
 i\circ[\lambda]\circ q:T_K\longrightarrow T_K.
\]
The graph is isomorphic to \(T_K\), so it and the
ambient \(T_K^2\) are coefficient-flat.
Since \(q\) vanishes on \(T_1\) and \(i\) takes values
in \(T_1\),
\[
 2H_{2,K}=T_{1,K}\times0.
\]
Its closure is \(T_{1,R}\times0\).

The graph lies in the actual closed subgroup
\(T_R\times\alpha_{2,R}\) of \(T_R^2\).
Its closure algebra is the image of
\(B_R[v]/(v^2)\) under \(v\mapsto\lambda u\), namely
\begin{equation}
 C=B_R+\lambda uB_R
   =V_R\oplus(R+R\lambda)uV_R.
 \label{eq:ch04-tate-graph-algebra}
\end{equation}
There are no higher terms because \(u^2=0\).
Multiplication by \(s\) identifies \(R+R\lambda\) with
the ideal \((s,t)\). Thus \(C\) is finite, has generic
rank \(2m\), and has dimension \(m+2m=3m\) at the origin.
It is nonflat.

Both \(u\) and the extra coordinate \(v\) are primitive
on \(T_R\times\alpha_{2,R}\), whereas \(uv=0\) in \(C\).
Their classes at the origin are independent: they are
the two generators in the \((s,t)/\mathfrak m(s,t)\)
summand corresponding to the chosen basis vector \(1\in V\).
Consequently
\[
 u\otimes v+v\otimes u\ne0
 \quad\text{in }C\otimes_R C,
\]
as is seen already after reduction at the origin.
The coproduct of the relation \(uv=0\) therefore fails
to descend. This disproves the inherited subgroup law
inside \(T_R\times\alpha_{2,R}\), and hence inside \(T_R^2\).
\end{proof}

For an actual elliptic realization, we use the classical
input of Jordan, Keeton, Poonen, Rains, Shepherd-Barron
and Tate: supersingular elliptic curves exist, and over
an algebraic closure their \(p\)-torsion is an extension
of \(\alpha_p\) by \(\alpha_p\).
In arXiv version~2, existence is Lemma~5.4,
p.~12, and the extension is stated in the proof of
Lemma~5.8, p.~13 \citep{TomeACh04JKPRST2018}.

\begin{corollary}[An elliptic level-two counterexample]
\label{cor:ch04-elliptic-nonhopf-closure}
Over an algebraically closed field \(k\) of characteristic
two, choose a supersingular elliptic curve \(E\) and set
\(T=E[4]\). In the finite locally free coefficient-flat
group \(G_2=E[4]^2\) over \(k[s,t]\), the generic graph
of Proposition~\ref{prop:ch04-tate-graph-nonhopf-closure}
is coefficient-flat of rank \(16\). Its schematic closure
has fiber dimension \(24\) at the origin and is not a
subgroup scheme. The first-level closure is
\(E[2]\times0\), finite locally free of rank \(4\).
\end{corollary}

\begin{proof}
The classical elliptic input gives
\[
 0\longrightarrow\alpha_2\xrightarrow{i}E[2]
   \xrightarrow{\pi}\alpha_2\longrightarrow0.
\]
The torsion system of an abelian scheme is a BT group of
height twice its dimension; see Messing, Chapter~I,
Example~3.4, p.~19 \citep{TomeACh04Messing1972}.
Hence \(E[4]\) is coefficient-flat of rank \(16\), with
\(T_1=E[2]\) of rank \(4\).
Proposition~\ref{prop:ch04-tate-graph-nonhopf-closure}
applies with \(m=8\).
\end{proof}

Thus the generic coefficient-flat hypotheses alone do not
ensure that schematic closure supplies the finite locally
free subgroup flag. Once that flag is available, the
general-base criterion above applies.

The source's unspecified functor \(\Phi\), and its separate
sketch with objects \(C\) and \(u\), are not defined by
these arguments. The neighbouring scan~110 gives further
desiderata for \(\Phi\), without supplying its definition.
The present counterexamples address the closure inference;
they are not an identification of that unfinished
Frobenius--Verschiebung sketch or a completion of the
ellipsis clauses \(a^*,b^*\).

%% file: chapters/ch04_rank_one.tex
\section{Ramified rank-one Dieudonn\'e modules}
\label{sec:ch04-rank-one}

A local-field action turns a height condition into a rank-one condition
on each Frobenius component.  The resulting classification is controlled
by a cyclic list of valuations and one scalar, the product around the
cycle.  That product is a uniformizer precisely in dimension one.
Keeping the source and target of each cyclic arrow explicit also fixes
the projection formula and the direction of the Hom-lattice inequalities.

\sourceplace{8}{34, 36, 38, 40; adjacent Hom calculation 42}

We use contravariant Dieudonn\'e theory over a perfect field $k$:
$G\mapsto M(G)$ is an antiequivalence from $p$-divisible groups to finite
free $W(k)$-modules with a $\sigma$-linear $F$ and a
$\sigma^{-1}$-linear $V$ satisfying $FV=VF=p$.  Its numerical formulas
are
\begin{equation}
\label{eq:ch04-rank-one-dieudonne-numerics}
 \operatorname{ht}G=\rank_{W(k)}M(G),\qquad
 \dim G=\dim_k M(G)/FM(G).
\end{equation}
These are classical inputs, not assertions about a general crystalline
base.  See \citet[III\S8, pp.~70--72]{TomeACh04Demazure1972} and
\citet[III\S1, Theorem~1, p.~127; III\S6, Proposition~6.1(ii)--(iii)
and Remark~1, p.~162]{TomeACh04Fontaine1977}.

Let $K/\QQ_p$ be finite, let $A=\OO_K$, and suppose its residue field is
the specified field $k=\FF_{p^f}$.  Put
\[
 W=W(k),\qquad K_0=W[1/p],\qquad [K:K_0]=e,
 \qquad h=ef.
\]
Fix a uniformizer $\rho$ of $A$ for writing normal forms, and normalize
$v_A(\rho)=1$.  Thus $v_A(p)=e$.  We reserve $\varpi$ for the scalar
determined by $F^f$; it need not equal $\rho$.

\subsection{Components and the Frobenius convention}

The unramified subring $W\subset A$ gives
\[
 A_W=A\otimes_{\ZZ_p}W\simeq\prod_{\nu\in\ZZ/f\ZZ} A.
\]
For the forward arrows used below, take this isomorphism to be
\begin{equation}
\label{eq:ch04-rank-one-splitting}
 a\otimes w\longmapsto
       \bigl(a\,\sigma^{-\nu}(w)\bigr)_\nu.
\end{equation}
Then $\sigma_A=\operatorname{id}_A\otimes\sigma$ acts by
\[
 \sigma_A(x_0,\ldots,x_{f-1})=(x_{f-1},x_0,\ldots,x_{f-2}).
\]
If $e_\nu$ is the corresponding primitive idempotent and
$M_\nu=e_\nu M$, a $\sigma_A$-linear $F$ gives $A$-linear maps
\[
 \varphi_\nu:M_\nu\longrightarrow M_{\nu+1}.
\]
Every exponent indexed by $\nu$ below belongs to this outgoing arrow.

\begingroup
\ifhislayer
  \AtBeginEnvironment{hisfrench}{\tikzcdset{ampersand replacement=}}
\fi
\input{his/ch04-rank-one-rank-and-permutation.tex}
\endgroup

The source's written tuple permutation goes in the opposite direction.
If $\epsilon_j$ is its tuple idempotent, it sends
$\epsilon_j$ to $\epsilon_{j-1}$.  Taken literally with those labels,
it makes $F$ go from component $j$ to component $j-1$.  Formula
\eqref{eq:ch04-rank-one-splitting} replaces $j$ by $-\nu$ so that the
drawn forward arrows can be retained; thus $e_\nu=\epsilon_{-\nu}$.
This change of labels is used
throughout the calculation.  The rank conversion also needs to keep
track of the ramification degree.

\begin{proposition}[Rank and cyclic normal form]
\label{prop:ch04-rank-one-normal-form}
Let $G$ have height $h=ef$ over $k$, with a unital $A$-action, and put
$M=M(G)$.  Every $M_\nu$ is an invertible $A$-module.  After
identification with one such module $\Omega$, the maps $\varphi_\nu$
have coefficients
\begin{equation}
\label{eq:ch04-rank-one-edge-coefficients}
 c_\nu=\rho^{r_\nu}\quad(\nu<f-1),\qquad
 c_{f-1}=\rho^{r_{f-1}}u,\qquad u\in A^\times,
\end{equation}
where $0\leq r_\nu\leq e$.  Conversely these data define an
$A$-linear Dieudonn\'e module of $W$-rank $ef$.  In either direction,
\begin{equation}
\label{eq:ch04-rank-one-product-dimension}
 F^f=\varpi=\rho^d u,\qquad
 d=\sum_{\nu=0}^{f-1}r_\nu
   =\dim G=\operatorname{length}_A(A/\varpi A)\leq ef.
\end{equation}
\end{proposition}

\begin{proof}
The commuting $A$- and $W$-actions give the $A_W$-module structure.
Each component is finite over $A$.  It is torsion-free: a nonzero
element of $A$ is a unit times a power of $\rho$, and a power of
$\rho$ cannot kill an element of the $p$-torsion-free module $M$.
Thus each $M_\nu$ is free over the DVR $A$.

After inverting $p$, $F$ is invertible, with inverse $p^{-1}V$.
All component $A$-ranks are therefore equal.  Since every component
has $W$-rank $e$ times its $A$-rank,
\[
 ef=\rank_W M=e\sum_\nu\rank_A M_\nu.
\]
There are $f$ equal nonnegative summands, so each has $A$-rank one.

Let $r_\nu$ be the valuation of the injective rank-one map
$\varphi_\nu$.  Put $\Omega=M_0$ and
$m_\nu=\sum_{i=0}^{\nu-1}r_i$, with $m_0=0$.
The maps
\[
 \psi_\nu=\rho^{-m_\nu}
     \varphi_{\nu-1}\cdots\varphi_0:\Omega\xrightarrow{\sim}M_\nu
\]
are $A$-linear isomorphisms.  In these identifications the first
$f-1$ coefficients are $\rho^{r_\nu}$ and the last is
$\rho^{r_{f-1}}u$ for a unit $u$.  This normalization is determined by
the chosen $\rho$ and the reference component $0$; no basis of
$\Omega$ has been chosen.

The operator $V=pF^{-1}$ has backward coefficient $p/c_\nu$ on the
arrow from $M_{\nu+1}$ to $M_\nu$.  Its integrality is precisely
$r_\nu\leq e$; integrality of $F$ gives $r_\nu\geq0$.  These
conditions are also sufficient to define $V$, and both compositions
then equal $p$.

The full cyclic product is $\prod_\nu c_\nu=\rho^d u$ on every
component.  Since $\sigma^f=1$ on $W(k)$, this is the asserted scalar
$F^f=\varpi$.  Finally, $M/FM$ is the sum of the arrow cokernels
on their target components.  The cokernel of the $\nu$th arrow has
$A$-length $r_\nu$ and the same $W$-length: every successive
$\rho$-adic factor is $k$, possibly with its coefficient action
twisted by an automorphism.  Thus
$\operatorname{length}_W(M/FM)=\sum r_\nu$.  The quotient is killed
by $p$, since $pM=FVM\subset FM$, so
\eqref{eq:ch04-rank-one-dieudonne-numerics} proves the dimension
formula.  The converse follows from the same construction and the
classical antiequivalence.
\end{proof}

The equality of lengths in
\eqref{eq:ch04-rank-one-product-dimension} does not identify $M/FM$
with $A/\varpi A$.  For instance, if $e=1$, $f=2$ and
$(r_0,r_1)=(1,1)$, the first module is killed by $p$ and the second
need not be.  Likewise the omitted ramification factor in the source's
rank sentence is substantive: when $e=2$, $f=3$, the sum of the
component $A$-ranks is $3$, while the $W$-rank is $6$.

\subsection{Dimension one and the exceptional place}

\input{his/ch04-rank-one-projection.tex}

\begin{theorem}[Dimension-one classification]
\label{thm:ch04-rank-one-dimension-one}
For $G$ as in Proposition~\ref{prop:ch04-rank-one-normal-form}, the
following are equivalent:
\begin{enumerate}
\item $\dim G=1$;
\item $F^f$ is multiplication by a uniformizer $\varpi$ of $A$;
\item there is one index $a$ with $r_a=1$, and $r_\nu=0$ for
      $\nu\ne a$.
\end{enumerate}
The uniformizer in the second condition is uniquely determined by $G$
with its $A$-action.  With the exceptional outgoing place $a$ fixed,
the corresponding module is described by an invertible $A$-module
$\Omega$ and
\begin{equation}
\label{eq:ch04-rank-one-projection}
 \begin{split}
 M&=\Omega\otimes_{\ZZ_p}W,\qquad F_0=\operatorname{id}_\Omega\otimes\sigma,\\
 F&=F_0\bigl(1+(\varpi-1)P_a\bigr)
   =\bigl(1+(\varpi-1)P_{a+1}\bigr)F_0,
 \end{split}
\end{equation}
where $P_\nu$ projects onto the forward-labeled component $M_\nu$.
The $f$ exceptional places are permuted transitively by the
$f$ automorphisms of $k$.
\end{theorem}

\begin{proof}
The dimension is a sum of nonnegative integers.  It equals one
exactly when one exponent is one and all the others vanish.  This is
also exactly the condition $v_A(\varpi)=1$.
The $A$-action is faithful, because a nonzero scalar cannot annihilate
the nonzero torsion-free $A$-components.  Hence $F^f$ determines
$\varpi$ uniquely.

Every nonexceptional arrow is an isomorphism.  Identify the components
with $\Omega=M_{a+1}$ by following these isomorphisms around the
remaining part of the cycle.  Their coefficients become one, and
the exceptional coefficient is $\varpi$, since the full product is
$\varpi$.  This gives \eqref{eq:ch04-rank-one-projection}.
Conversely this formula has the stated coefficients and satisfies the
bounds of Proposition~\ref{prop:ch04-rank-one-normal-form}.

An isomorphism of the modules preserves the idempotent decomposition,
the support of the F-cokernel, and the scalar $F^f$.  Thus it preserves
the exceptional place and $\varpi$; its remaining datum is an
isomorphism of the $A$-lines.  Although every invertible module over
the local ring $A$ is free, writing $\Omega$ retains this basis-free
description.

For $\tau=\sigma^j$, use the scalar-twist convention
$M^{(\tau)}=W\otimes_{W,\tau}M$, with
$w\tau(b)\otimes m=w\otimes bm$.  In the source tuple labels a
component $b$ becomes $b-j$, since
$1\otimes\epsilon_bm=\sigma_A^j(\epsilon_b)\otimes m$.
Its forward label therefore increases by $j$.  Thus the exceptional
place becomes $a+j$ and $\varpi$ is unchanged.  Dieudonn\'e base
change identifies these twists with the corresponding residue-field
twists of the groups; see
\citet[III\S8, assertion~3, p.~72]{TomeACh04Demazure1972}.
\end{proof}

The postprojection in the source formula marks an exceptional
\emph{target} component.  In the forward convention it is $a+1$,
while $r_a$ is attached to the outgoing arrow at $a$.
The identity $F_0P_a=P_{a+1}F_0$ explains both forms in
\eqref{eq:ch04-rank-one-projection}.  Checking only $F^f=\varpi$
would not detect an index error: the product is the same at every
exceptional place.  In terms of the historical tuple index $j$, the
postprojection is $P_{-j}$ and the outgoing place is $a=-j-1$.

Naturality of Frobenius in the contravariant realization
$M(G)=\Hom(G,\widehat{CW}_k)$ identifies the $k$-linear
$q$-Frobenius of $G$ with $F^f$ on its module; see the realization in
\citet[III\S1.2, p.~126]{TomeACh04Fontaine1977}.
Thus the group-theoretic formulation $F_G^f=\varpi_G$ has the same
meaning.  The initial condition in scan~34, with a prescribed
uniformizer $\rho$, selects $\varpi=\rho$ within this dimension-one
classification.  The general-dimensional formula in scans~38--40
retains the scalar $\rho^d u$.

\begin{corollary}[The slope]
\label{cor:ch04-rank-one-slope}
Every module of Proposition~\ref{prop:ch04-rank-one-normal-form} is
isoclinic of slope $d/(ef)$, where $d=\dim G$.  In dimension one its
slope is $1/(ef)$.
\end{corollary}

\begin{proof}
The finite-field slope theorem identifies the slopes with
$v_p(\alpha)/f$, where $\alpha$ runs through the eigenvalues of
the $K_0$-linear operator $F^f$; equivalently the valuation is
normalized by $v(q)=1$.  This is
\citet[IV\S6, Theorem (Manin), p.~90]{TomeACh04Demazure1972}.
Write $\varpi^e=p^d b$ with $b\in A^\times$.
Multiplication by $b$ and by $b^{-1}$ preserve $M$, so all their
eigenvalues are integral, and those of $b$ have valuation zero.
Since $(F^f)^e=p^d b$, every eigenvalue of $F^f$ has valuation
$d/e$.  Dividing by $f$ gives the asserted slope.
\end{proof}

\subsection{The adjacent Hom lattice}

The cyclic description also gives the adjacent calculation in scans~40--42.  It is especially useful for distinguishing a group morphism
from a morphism in the same written direction between the modules.

\begin{proposition}[Hom in the contravariant direction]
\label{prop:ch04-rank-one-hom}
Let $G,G'$ have the above normal forms, with outgoing exponents
$r_\nu,r'_\nu$ and scalars $\varpi,\varpi'$.  A nonzero rational
$A$-linear morphism $G\to G'$ exists if and only if
$\varpi=\varpi'$.  When they agree, the rational Hom space has
dimension one over $K$, and every nonzero integral morphism is an
isogeny.  Put
\[
 s_j=\sum_{i=0}^{j-1}r_i,\qquad
 s'_j=\sum_{i=0}^{j-1}r'_i\qquad(0\leq j<f),
 \qquad s_0=s'_0=0.
\]
In the component-zero identification, the integral Hom lattice is
\begin{equation}
\label{eq:ch04-rank-one-hom-bound}
 \Hom_A(G,G')
   =\rho^m\Hom_A(M'_0,M_0),\qquad
 m=\max_{0\leq j<f}(s'_j-s_j),
\end{equation}
inside the rational Hom line over $K$.
\end{proposition}

\begin{proof}
Contravariance makes a group map $G\to G'$ a module map $M'\to M$.
Its components $v_\nu:M'_\nu\to M_\nu$ satisfy
\[
 v_{\nu+1}c'_\nu=c_\nu v_\nu.
\]
After a full circuit, this gives
$(\varpi-\varpi')v_0=0$.  If the map is nonzero, every component is
nonzero, so the two scalars agree.  Conversely equality of the
products makes the recurrence consistent and leaves $v_0$ arbitrary
in the rational rank-one Hom space.
Every nonzero such map is an isomorphism after inverting $p$; an
integral one consequently has finite cokernel on modules and is an
isogeny on groups.

For the first $f-1$ arrows in the normal forms,
\[
 v_j=\rho^{s_j-s'_j}v_0.
\]
Consequently the map is integral exactly when
$v_A(v_0)+s_j-s'_j\geq0$ for every $j$, including $j=0$.
This is \eqref{eq:ch04-rank-one-hom-bound}.  It then also commutes
with $V=pF^{-1}$.  For a module map $M\to M'$ the recurrence has the
opposite ratios: its components have multiplier $\rho^{s'_j-s_j}$,
and its integrality bound is $\max_j(s_j-s'_j)$.
\end{proof}

In dimension one, let $a,a'$ be the exceptional outgoing places,
using the same uniformizer $\varpi$ and the same reference component
$0$.  Set $\Omega=M_0$ and $\Omega'=M'_0$ in these normal forms.
The prefix sums give
\[
 \Hom_A(G,G')\simeq
 \begin{cases}
  \Hom_A(\Omega',\Omega),&a\leq a',\\
  \varpi\Hom_A(\Omega',\Omega),&a>a'.
 \end{cases}
\]
This is the source's $A$ or $\pi A$ computation with its Hom
direction made explicit.  These inequalities refer to the outgoing
indices $a,a'$.  If the objects are instead named by their projection
targets, those indices must first be translated by the cyclic shift;
an ordinary linear ordering is not invariant under that shift.

%% file: chapters/ch04_degree_one.tex
\section{Finite torsion and the Hodge extension}
\label{sec:ch04-degree-one}

The finite group scheme \(A[p]\) of an abelian variety contains the
degree-one de Rham space, its Hodge subspace, and its Frobenius and
Verschiebung operators.  The restricted operation on the tangent space
of the universal vector extension is part of this information.  We
first separate the general-base duality statement from the comparison
over a perfect field, then calculate the restricted operation.
All assertions in this section allow \(p=2\).

\subsection{Isogeny kernels and Frobenius annihilators}

For a finite locally free commutative group scheme \(K/S\), write
\(K^D=\underline{\Hom}_S(K,\GG_m)\) for its Cartier dual.

\begin{theorem}[Cartier duality for isogeny kernels]
\label{thm:ch04-isogeny-kernel-duality}
Let \(S\) be a prescheme, and let \(f:A\to A'\) be an isogeny of
abelian schemes whose dual abelian schemes exist.  The Poincar\'e
pairing induces a canonical isomorphism
\[
 \ker(f^\vee)\simeq(\ker f)^D.
\]
It is functorial in diagrams of isogenies and compatible with base
change.  In particular, if \(pS=0\) and \(B=A^\vee\), it gives a
perfect pairing of finite locally free group schemes
\[
 A[p]\times B[p]\longrightarrow\mu_p.
\]
\end{theorem}

This is the classical Cartier duality theorem in
\citet[Th.~1.1 and Cor.~1.3, pp.~67--70]{TomeAOda1969}.
Its descent construction keeps the whole group scheme: translating a
trivialization of a line bundle killed by pullback along \(f\) gives
a character of \(\ker f\), and a character gives descent data for the
trivial bundle.  The equality of global functions with those on the
base is used for the structural morphism of the abelian scheme,
universally after base change.

\begin{proposition}[The Frobenius annihilator]
\label{prop:ch04-frobenius-annihilator}
Let \(S\) be a prescheme of characteristic \(p\), let \(A/S\) be an
abelian scheme with dual \(B\), and put
\[
 A[F]=\ker(F_{A/S}:A\to A^{(p/S)}),\qquad
 B[F]=\ker(F_{B/S}:B\to B^{(p/S)}).
\]
There is an exact sequence for the fppf topology
\begin{equation}
 0\longrightarrow A[F]\longrightarrow A[p]
   \xrightarrow{F_{A/S}}A^{(p/S)}[V_{A/S}]
   \longrightarrow0,
 \qquad
 A^{(p/S)}[V_{A/S}]\simeq B[F]^D.
 \label{eq:ch04-degree-one-frobenius-sequence}
\end{equation}
Under the perfect pairing of
Theorem~\ref{thm:ch04-isogeny-kernel-duality}, the annihilator of
\(A[F]\) is \(B[F]\).  On a component of relative dimension \(g\),
each Frobenius kernel has rank \(p^g\).
\end{proposition}

The transpose identities
\(F_{A/S}^{\vee}=V_{B/S}\) and
\(V_{A/S}^{\vee}=F_{B/S}\), and the exact sequence in
\eqref{eq:ch04-degree-one-frobenius-sequence}, are
\citet[Cor.~2.2 and Prop.~2.3, pp.~79--80]{TomeAOda1969}.
Indeed, \([p]=V_{A/S}F_{A/S}\), and relative Frobenius is an fppf
epimorphism.  Duality for the isogeny \(V_{A/S}\) identifies the dual
of its kernel with \(B[F]\).  Exact Cartier duality embeds that dual
as precisely the annihilator of \(A[F]\).  Thus the annihilator
assertion follows from the maps, independently of a rank comparison.

Over an algebraically closed field, the ordinary elliptic example is
\(A[p]\simeq\mu_p\oplus\ZZ/p\), with \(A[F]=\mu_p\).
The perfect pairing couples each multiplicative factor to the other
side's \(\ZZ/p\) factor.  Its restriction to the two Frobenius
kernels is trivial.  This split description is used only over an
algebraically closed field; it is not an assertion that the \(p\)-torsion
of every ordinary elliptic curve over a perfect field has constant
étale quotient.

\subsection{Oda's comparison, with the scalar convention fixed}

For the remainder of this subsection, let \(k\) be perfect of
characteristic \(p\), put \(W=W(k)\), and let \(\sigma\) denote Witt
Frobenius.  The coefficient module in this subsection is Oda's
\(C^{\mathrm{Oda}}\).  Its underlying additive ind-group and its
operators \(F,V\) are the covectors of the preceding construction,
but its scalar action on the stage \(W_n\) is
\[
 \rho_n^{\mathrm{Oda}}(\lambda)
       =\pi_n\bigl(\sigma^{-n}(\lambda)\bigr).
\]
Thus \(\lambda\) acts on \(C^{\mathrm{Oda}}\) as
\(\sigma^{-1}(\lambda)\) acts in
\eqref{eq:ch04-covector-twisted-scalar}.  The identity of the additive
groups is a \(\sigma\)-semilinear map from the preceding normalization
to Oda's; it is not being used as a \(W\)-linear identification.
This is the twist in \citet[Defs.~3.2--3.4, pp.~81--82]{TomeAOda1969}.
We use the contravariant convention
\[
 F(\lambda m)=\sigma(\lambda)F(m),\qquad
 V(\lambda m)=\sigma^{-1}(\lambda)V(m),\qquad FV=VF=p.
\]
The finite Dieudonn\'e anti-equivalence, including exactness and
Cartier duality, is the classical input
\citet[Ths.~3.14 and 3.19, pp.~87--99]{TomeAOda1969}.
Here \(M\) means Oda's module of Definition~3.12, p.~85: its
unipotent part is \(\Hom(G,C^{\mathrm{Oda}})\), and its multiplicative
character part has the scalar and operator actions given there.
The scalar change on the covector part does not silently change that
character part.
For a group killed by \(p\), its module is a \(k\)-vector space and
\(FV=VF=0\).

\begin{theorem}[Oda's degree-one comparison]
\label{thm:ch04-oda-degree-one}
For an abelian variety \(A/k\), there is a canonical, functorial
isomorphism of contravariant Dieudonn\'e modules
\[
 M(A[p])\simeq H^1_{\mathrm{dR}}(A/k).
\]
Under this isomorphism the Hodge exact sequence is
\begin{equation}
 0\longrightarrow\omega_A
  \longrightarrow H^1_{\mathrm{dR}}(A/k)
  \longrightarrow H^1(A,\OO_A)\longrightarrow0,
 \qquad
 \omega_A=\ker F=\im V,
 \label{eq:ch04-oda-hodge}
\end{equation}
where \(\omega_A=H^0(A,\Omega^1_{A/k})\); also
\(\im F=\ker V\).  For a \v Cech--de Rham representative
\((f_{ij},\eta_i)\), with
\(\eta_j-\eta_i=\dd f_{ij}\), the operators are
\[
 F[(f_{ij},\eta_i)]=[(f_{ij}^{\,p},0)],\qquad
 V[(f_{ij},\eta_i)]=[(0,C\eta_i)].
\]
Here \(C\) is the Cartier operator, and the forms \(C\eta_i\) glue.
\end{theorem}

The theorem, its functorial comparison, and the identification of the
filtration are \citet[Th.~5.10 and Cor.~5.11,
pp.~126--131]{TomeAOda1969}; the formulas for \(F,V\) and their kernels
are in Definitions~5.3 and 5.6 and Propositions~5.4 and 5.7,
pp.~120--123 of the same paper.  These are assertions about abelian
varieties over a perfect field.  For a general smooth proper scheme,
Oda's image is an iterated-Cartier subspace, which need not be all of
\(H^1_{\mathrm{dR}}\).

\paragraph{The covector construction.}
We spell out the normalization because shifting the last coordinate
changes an apparently linear formula into a semilinear one.
Oda's covectors on a \(k\)-algebra \(R\) are finite-support sequences
\(u=(\ldots,u_{-2},u_{-1})\), with Witt addition.  For a Teichm\"uller
scalar \([c]\), the convention is
\begin{equation}
 ([c]u)_{-j}=c^{p^{-j}}u_{-j}\quad(j\geq1),\qquad
 (Fu)_m=u_m^p,\qquad(Vu)_m=u_{m-1}.
 \label{eq:ch04-oda-covector-scalars}
\end{equation}
Perfectness of \(k\) makes the negative Frobenius powers meaningful.
These are Definition~3.4 and the direct description on p.~82 of
\citet{TomeAOda1969}.

Let \(S\) append a zero last coordinate.  It satisfies \(VS=1\) and
\(FS=SF\), but is a map of sets, not an additive map.  Oda's
additive differential map is
\begin{equation}
 \mathcal A(u)=\sum_{i\geq0}
       u_{-i-1}^{\,p^i-1}\dd u_{-i-1}.
 \label{eq:ch04-oda-covector-differential}
\end{equation}
Its values are closed forms, and
\[
 \mathcal A(Fu)=0,\qquad
 \mathcal A(Vu)=C\mathcal A(u),\qquad
 \mathcal A([c]u)=c^{1/p}\mathcal A(u),\qquad
 S[c]=[c^p]S.
\]
The formulas, including the nonadditivity of \(S\), are
\citet[Def.~5.9 and identities (5)--(13), pp.~124--125]{TomeAOda1969}.

Let \(a_{ij}\) be a covector cocycle whose cohomology class is killed
by \(p\), and choose \(b_i\) so that
\(pa_{ij}+b_j-b_i=0\).  Since
\(V(Fa_{ij}+Sb_j-Sb_i)=0\), this last covector has only its last
coordinate, denoted \(\mu_{ij}\).  Oda's map sends the class to
\begin{equation}
 \bigl[(\mu_{ij},\mathcal A(Sb_i))\bigr]
       \in H^1_{\mathrm{dR}}(A/k).
 \label{eq:ch04-oda-cocycle}
\end{equation}
Applying \(\mathcal A\) to the last-coordinate equation gives
\(\dd\mu_{ij}=\mathcal A(Sb_j)-\mathcal A(Sb_i)\), the required
\v Cech--de Rham compatibility.  The scalar rule in
\eqref{eq:ch04-oda-covector-scalars} makes both entries in
\eqref{eq:ch04-oda-cocycle} multiply by \(c\) when the cohomology
class is multiplied by \([c]\).  Oda proves independence of all
choices, additivity, injectivity, and \(F,V\)-compatibility in
Theorem~5.10.  In particular, no additivity of \(S\) is needed.

\paragraph{The Picard contribution.}
Write \(\bar k\) for an algebraic closure, \(\bar A=A_{\bar k}\), and
\(\Gamma=\operatorname{Gal}(\bar k/k)\).  Oda's cohomological module
is
\begin{equation}
 I(A)=H^1_{\mathrm{Zar}}(A,C_A)\oplus
 \bigl(W(\bar k)\otimes_{\ZZ}\Pic(\bar A)[p^\infty]\bigr)^\Gamma.
 \label{eq:ch04-oda-I}
\end{equation}
On the second summand the operators are
\[
 F(\lambda\otimes L)=\sigma(\lambda)\otimes pL,
 \qquad
 V(\lambda\otimes L)=\sigma^{-1}(\lambda)\otimes L.
\]
The relevant comparison is
\[
 I(A)[p]\simeq M(A[p])\simeq H^1_{\mathrm{dR}}(A/k).
\]
The first isomorphism is the \(p\)-torsion instance of
\citet[Def.~4.1 and Prop.~4.2, pp.~102--104]{TomeAOda1969}; it does
not identify the entire \(p\)-primary module \(I(A)\) with a module
killed by \(p\).

For a \(p\)-torsion line bundle, choose local units with
\(g_{ij}^p=h_i/h_j\).  The forms \(\dd\log h_i\) glue, are closed,
and are fixed by Cartier.  This is the multiplicative part of
Oda's map, constructed in the proof of Theorem~5.10 on p.~127.
After algebraic closure it accounts for the \(V\)-bijective part;
the covector construction accounts for the \(V\)-nilpotent part.
The invariants in \eqref{eq:ch04-oda-I} retain descent over the
original perfect field.

\subsection{The restricted Hodge sequence}

Let \(B=A^\vee\) and let \(E(B)\) be its universal vector extension.
The classical realization by algebraically trivial line bundles on
\(A\), rigidified at the identity and equipped with integrable
connection, identifies
\[
 \Lie E(B)=H^1_{\mathrm{dR}}(A/k),\qquad
 \Lie B=H^1(A,\OO_A).
\]
Forgetting the connection is the Hodge projection.  The realization
is proved in \citet[Ch.~I, Prop.~2.6.7, p.~24;
Prop.~3.2.3, pp.~36--37; Prop.~4.1.7, p.~48;
Prop.~4.2.1 and the concrete description of rigidified bundles,
pp.~49--51]{TomeACh04DegreeOneMazurMessing}.

\begin{proposition}[Restricted power and recovery from finite torsion]
\label{prop:ch04-restricted-hodge}
Let \(A\) be an abelian variety over a field of characteristic \(p\).
The vector kernel of \(E(A^\vee)\) has zero restricted
\(p\)-operation.  If the field is perfect, the restricted operation
on the full tangent space is
\begin{equation}
 [(f_{ij},\eta_i)]^{[p]}=[(f_{ij}^{\,p},0)]
      =F[(f_{ij},\eta_i)].
 \label{eq:ch04-restricted-hodge-power}
\end{equation}
Consequently \(A[p]\) determines the Hodge sequence
\eqref{eq:ch04-oda-hodge} as an exact sequence of abelian restricted
Lie algebras.  The operation on its subspace \(\omega_A\) is zero;
the operation on the quotient is cohomological Frobenius.
\end{proposition}

This is an explicit consequence of Oda's comparison and the
classical universal-extension and restricted-Lie constructions.

\begin{proof}
For a vector group over any characteristic-\(p\) base, invariant
derivations are constant combinations of commuting coordinate
derivatives.  Their \(p\)th powers vanish, since each \(p\)-fold
derivative of a monomial has a coefficient divisible by \(p\).
Equivalently, this is the vector-group computation in
\citet[Exp.~VII\textsubscript{A}, \S6.4.2]{TomeASGA3VIIA}.

We compute the full operation using the symbolic-power construction
of \citet[Exp.~VII\textsubscript{A}, \S\S6.2--6.3]{TomeASGA3VIIA}.
Put
\[
 R=k[\epsilon_1,\ldots,\epsilon_p]/
          (\epsilon_1^2,\ldots,\epsilon_p^2).
\]
Its symmetric invariants have basis \(e_0=1,e_1,\ldots,e_p\), with
\(e_i\) the elementary symmetric functions, and multiplication
\[
 e_i e_j=\binom{i+j}{i}e_{i+j}\quad(i+j\leq p),
 \qquad e_i e_j=0\quad(i+j>p).
\]
The map on these invariants given by
\[
 e_1,\ldots,e_{p-1}\longmapsto0,
 \qquad e_p\longmapsto\epsilon
\]
is an algebra map to \(k[\epsilon]/(\epsilon^2)\): for
\(0<i<p\), the coefficient \(\binom pi\) is zero in \(k\).
The restricted power is obtained by multiplying the \(p\) tangent
points over \(R\), then applying this map.

A tangent line bundle with connection is represented by transition
functions \(1+\epsilon f_{ij}\) and local connection forms
\(\epsilon\eta_i\).  Tensoring its \(p\) pullbacks gives
\[
 \prod_{r=1}^p(1+\epsilon_r f_{ij})
       =\sum_{m=0}^p e_m f_{ij}^{\,m},
 \qquad e_1\eta_i.
\]
After the algebra map, these are \(1+\epsilon f_{ij}^{\,p}\) and
zero.  They represent exactly the right side of
\eqref{eq:ch04-restricted-hodge-power}.  Forgetting connection forms
gives the claimed operation on \(\Lie B\).  Theorem~\ref{thm:ch04-oda-degree-one}
then recovers the full sequence from the finite group, because its
subspace is \(\im V=\ker F\).  No polarization or splitting has
entered the argument.
\end{proof}

\paragraph{A second proof through Verschiebung.}
The same restricted operation can be computed without multiplying
the connection cocycle over a symmetric algebra.  For a smooth
commutative group \(G/k\), the linearization of \(x\mapsto x^{[p]}\)
is \(\dd V_G:\Lie(G^{(p)})\to\Lie G\).  Here is a direct check of
the identity used in this argument.  Lift a tangent vector to a
formal curve \(\gamma(t)\) through the identity.  In the product
\(\prod_{i=1}^p\gamma(t_i)\), the coefficient of
\(t_1\cdots t_p\) is the symbolic restricted power of the tangent
vector, by the construction of SGA~3, VII\textsubscript{A}, \S6.2.
On setting all \(t_i=t\), the other monomials of total degree \(p\)
fall into cyclic orbits of size \(p\); their coefficients sum to
zero.  Thus this coefficient is also the degree-\(p\) coefficient
of \([p]\gamma(t)\).  The identity \([p]=V_GF_G\) from
SGA~3, VII\textsubscript{A}, \S4.3 identifies that coefficient with
\(\dd V_G\) on the Frobenius-twisted tangent vector.

Write \(q:E(B)\to B\).  Frobenius pullback of a line bundle on
\(A^{(p)}\), with its canonical connection having zero local forms,
defines \(j:B^{(p)}\to E(B)\).  Tensoring a line bundle with
connection \(p\) times gives, functorially,
\[
 [p]_{E(B)}=j\,q^{(p)}F_{E(B)}.
\]
Relative Frobenius of the smooth group \(E(B)\) is faithfully flat,
so \(V_{E(B)}=j q^{(p)}\).  On tangent vectors, \(q\) remembers
\(f_{ij}\); \(j\) raises those functions to the \(p\)th power and
attaches the canonical zero-form connection.  Differentiating gives
\eqref{eq:ch04-restricted-hodge-power} again.  Both proofs work
unchanged when \(p=2\).

The manuscript question at Montpellier cote~54, scan~7 \cite{GrothCote54} asks whether the
restricted extension can be recovered from \(pA\).  The proposition
answers it over a perfect field: the finite group determines the
operators, and their kernel and image determine the Hodge subspace.
The group need not be ordinary, and vanishing of the operation on the
vector kernel does not require the operation on \(\Lie A\) or on
\(\Lie E(B)\) to vanish.
\sourceplace{54}{7}

\subsection{Three coefficient groups on a curve}
\sourceplace{43}{133}

Let \(C/k\) be a smooth proper connected curve over an algebraically
closed field of characteristic \(p\), let \(f:C\to\Spec k\), and
put \(J=\Pic^0_{C/k}\).  All equalities below are functorial.

\begin{proposition}[Multiplicative and infinitesimal coefficients]
\label{prop:ch04-curve-flat-coefficients}
There are canonical identifications of abelian groups
\begin{align}
 H^1_{\mathrm{fppf}}(C,\mu_p)&=J[p](k),
 \label{eq:ch04-curve-mup}\\
 H^1_{\mathrm{fppf}}(C,\alpha_p)
   &=\ker\bigl(F:H^1(C,\OO_C)\to H^1(C,\OO_C)\bigr),
 \label{eq:ch04-curve-alphap-one}\\
 H^2_{\mathrm{fppf}}(C,\alpha_p)
   &=\coker\bigl(F:H^1(C,\OO_C)\to H^1(C,\OO_C)\bigr).
 \label{eq:ch04-curve-alphap-two}
\end{align}
More precisely, on the big fppf site of \(\Spec k\),
\begin{equation}
 R^1f_*\mu_p\simeq J[p].
 \label{eq:ch04-curve-relative-mup}
\end{equation}
The latter is an isomorphism of sheaves represented by finite group
schemes, so retains their nonreduced structure.
\end{proposition}

\begin{proof}
The fppf Kummer sequence is exact in characteristic \(p\)
\citep[Lem.~59.28.3, Tag~040N]{TomeACh04DegreeOneKummer}, and
\(H^1_{\mathrm{fppf}}(C,\GG_m)=\Pic(C)\)
\citep[Th.~59.24.1, Tag~03P8]{TomeACh04DegreeOnePicard}.
Since \(H^0(C,\OO_C)=k\) and the \(p\)th-power map on \(k^\times\)
is onto, its long exact sequence gives
\(H^1(C,\mu_p)=\Pic(C)[p]\).  A \(p\)-torsion line bundle has
degree zero, giving \eqref{eq:ch04-curve-mup}.

For the relative assertion, proper geometric connectedness gives
\(f_*\GG_m=\GG_m\), universally under base change, and
\(R^1f_*\GG_m=\Pic_{C/k}\).  The \(p\)th-power map on
\(\GG_m\) is an epimorphism of fppf sheaves.  Relative Kummer
therefore identifies \(R^1f_*\mu_p\) with \(\Pic_{C/k}[p]\).
The degree-component group is the constant torsion-free group
\(\ZZ\), so this kernel is \(J[p]\).

The sequence
\[
 0\longrightarrow\alpha_p\longrightarrow\GG_a
   \xrightarrow{F}\GG_a\longrightarrow0
\]
is fppf exact: adjoining a root of \(T^p-a\) gives a finite free
cover of rank \(p\).  Quasi-coherent fppf cohomology agrees with
ordinary sheaf cohomology
\citep[Th.~59.22.4, Tag~03P2]{TomeACh04DegreeOneQCoh}.
Frobenius on \(k\) is onto, and \(H^2(C,\OO_C)=0\) by
dimension-one vanishing
\citep[Prop.~20.20.7, Tag~02UZ]{TomeACh04DegreeOneVanishing}.
The long exact sequence gives
\eqref{eq:ch04-curve-alphap-one} and
\eqref{eq:ch04-curve-alphap-two}.
\end{proof}

The maps called \(F\) in these formulas are Frobenius-semilinear.
Their kernels and cokernels above are taken first as additive
groups; one may equivalently use the corresponding linear maps
between Frobenius twists to specify the vector-space structures.

\begin{corollary}[Constant coefficients and the stable Frobenius image]
\label{cor:ch04-curve-artin-schreier}
Set \(H=H^1(C,\OO_C)\), let
\(H_{\mathrm{st}}=\bigcap_{n\geq0}F^nH\), and put
\(r=\dim_k H_{\mathrm{st}}\).  Then
\[
 H^1_{\text{ét}}(C,\ZZ/p)
   =\ker(F-1:H\to H)\simeq(\ZZ/p)^r,
 \qquad
 H^2_{\text{ét}}(C,\ZZ/p)=0.
\]
The displayed dimension is an \(\FF_p\)-dimension of fixed
vectors, not a \(k\)-dimension of their kernel.
\end{corollary}

\begin{proof}
The Artin--Schreier sequence and \(k/(F-1)k=0\) identify the first
group with the displayed kernel and the second with the cokernel
of \(F-1\) on \(H\).  The Frobenius-semilinear lemma
\citep[Lem.~59.63.2, Tag~0A3L]{TomeACh04DegreeOneArtinSchreier}
shows that this cokernel vanishes.  To read the exact dimension,
use the stable decomposition
\(H=H_{\mathrm{nil}}\oplus H_{\mathrm{st}}\).
The operator \(F\) is nilpotent on the first part and bijective on
the second.  The first has no nonzero fixed vector; the proof of the
same classical lemma gives exactly \(p^r\) fixed vectors on the
second.  This proves both assertions.
\end{proof}

Thus \(\mu_p\), \(\alpha_p\), and \(\ZZ/p\) measure different
parts of degree-one cohomology.  The relative multiplicative group
is the full finite scheme \(J[p]\); the constant-coefficient group
is only an \(\FF_p\)-space of fixed vectors.  For an ordinary
elliptic curve the \(\alpha_p\)-cohomology in degree one is zero
and the constant-coefficient group is \(\ZZ/p\).  For a
supersingular elliptic curve they are, respectively, the additive
group of \(k\) and zero, as follows from the bijective and zero
Frobenius operators on the one-dimensional space \(H^1(\OO)\).

%% file: chapters/ch04_bt_foundations.tex
\section{Universal extensions and the crystalline module}
\label{sec:ch04-bt-foundations}

Let \(G\) be a \(p\)-divisible group over a scheme \(S\) on
which \(p\) is locally nilpotent. Its universal vector extension
provides a bridge from finite Cartier duality to crystalline
Dieudonn\'e theory. We prove the coefficient and pullback assertions
used in this bridge, and state the classical crystalline comparison
theorems with their exact domains. The construction of the general
deformation functor belongs to Chapter~5.

We write \(G^D\) for Cartier duality and
\(\omega_G=e^*\Omega^1_{G/S}\) for invariant differentials, understood
through the formal group at the identity. For a \(p\)-divisible
group this module is finite locally free. If \(p^N\OO_S=0\),
the canonical identification
\(\omega_{G[p^N]}=\omega_G\) follows from the stabilization of
the first infinitesimal neighborhood. These are the classical
BT tangent results of \citet[Chapter~II, (3.3.17)--(3.3.20)]
{TomeACh04Messing1972}.

\subsection{The coefficient functor and its universal extension}

For a quasi-coherent \(\OO_S\)-module \(M\), let
\[
 M_{\mathrm{add}}(T)=\Gamma(T,M_T)
\]
be its additive fppf sheaf. When \(M\) is finite locally free,
it is represented by
\(\mathbf V(M)=\Spec_S\operatorname{Sym}(M^\vee)\).
The representable formula is not a definition for arbitrary
quasi-coherent coefficients. For example, over
\(R=\mathbb F_p[t]\), the module \(M=R/(t)\) has \(M^\vee=0\),
whereas \(M_{\mathrm{add}}(\Spec R)\ne0\).
All coefficient maps in the following universality statement
are \(\OO_S\)-linear.

\begin{theorem}[Universal extension with quasi-coherent coefficients]
\label{thm:ch04-btf-universal}
There is a canonical extension of commutative fppf sheaves
\begin{equation}
 0\longrightarrow\mathbf V(\omega_{G^D})
 \longrightarrow E(G)\longrightarrow G\longrightarrow0
 \label{eq:ch04-btf-universal-extension}
\end{equation}
whose pushouts give, for every quasi-coherent \(M\), a functorial
isomorphism
\begin{equation}
 \Hom_{\OO_S}(\omega_{G^D},M)
 \xrightarrow{\ \sim\ }
 \Ext^1_{S_{\mathrm{fppf}}}(G,M_{\mathrm{add}}).
 \label{eq:ch04-btf-all-qc}
\end{equation}
No flatness or finite-generation condition is imposed on \(M\).
The construction commutes with base change. Given a coefficient
map, the corresponding morphism of extensions inducing the
identity on \(G\) is unique.
\end{theorem}

\begin{proof}
Work first where \(p^N\OO_S=0\), and put \(H=G[p^N]\).
A homomorphism \(G\to M_{\mathrm{add}}\) vanishes: multiplication
by \(p^N\) is an epimorphism on the first sheaf and zero on the
second. Applying \(\Hom(-,M_{\mathrm{add}})\) to
\[
 0\longrightarrow H\longrightarrow G
 \xrightarrow{[p^N]}G\longrightarrow0
\]
therefore gives an injective boundary
\[
 \delta:\Hom(H,M_{\mathrm{add}})
       \longrightarrow\Ext^1(G,M_{\mathrm{add}}).
\]
The next map is \([p^N]^*\). In an abelian category its action
on Ext equals multiplication by \(p^N\) on the coefficient,
so it is zero. Thus \(\delta\) is an isomorphism; it sends a
homomorphism on \(H\) to the pushout of the displayed sequence.

For completeness, the coefficient calculation is valid for
every quasi-coherent \(M\). Form the split square-zero scheme
\[
 S[M]=\Spec_S(\OO_S\oplus M),\qquad M^2=0.
\]
Finite Cartier duality and \((1+x)(1+y)=1+x+y\) for
\(x,y\in M\) identify
\begin{align*}
 \Hom(H,M_{\mathrm{add}})
 &\simeq\ker\bigl(H^D(S[M])\longrightarrow H^D(S)\bigr)\\
 &\simeq\Hom_{\OO_S}(\omega_{H^D},M)
  =\Hom_{\OO_S}(\omega_{G^D},M).
\end{align*}
The second isomorphism is the tangent description at the identity;
the last is the BT cotangent stabilization. This is the
square-zero argument of \citet[Chapter~I, (1.4) and (1.8)]
{TomeACh04MazurMessing1974}.

Taking \(M=\omega_{G^D}\) and its identity constructs
\eqref{eq:ch04-btf-universal-extension}. The difference of two
morphisms of extensions with the same coefficient and quotient
maps factors through a map \(G\to M_{\mathrm{add}}\), hence is
zero. This rigidity makes the local constructions for varying
\(N\) agree uniquely on overlaps; their isomorphisms satisfy
the cocycle condition and descend. The same calculation after
base change proves the claimed compatibility. This also proves
the global universality by descent. Compare
\citet[Chapter~IV, Corollary~1.14, p.~122]{TomeACh04Messing1972}.
\end{proof}

\begin{corollary}[Tangent sequence]
\label{cor:ch04-btf-tangent}
There are natural exact sequences of finite locally free modules
\begin{align}
 0&\longrightarrow\omega_{G^D}\longrightarrow\Lie E(G)
       \longrightarrow\Lie G\longrightarrow0,
       \label{eq:ch04-btf-tangent}\\
 0&\longrightarrow\omega_G\longrightarrow\Lie E(G^D)
       \longrightarrow\Lie G^D\longrightarrow0.
       \label{eq:ch04-btf-hodge-at-identity}
\end{align}
The middle modules have rank \(\operatorname{ht}(G)\).
\end{corollary}

\begin{proof}
On an affine dual-number test, the pullback of
\(E(G)\to G\) is a vector torsor, so it has a section.
Subtracting a lift of its reduction makes the section reduce
to the identity. Tangent points therefore lift, and the tangent
kernel is \(\omega_{G^D}\). Apply this also to \(G^D\).
The outside terms are finite locally free, so the sequences
split locally as module sequences. The classical BT identity
\(\dim G+\dim G^D=\operatorname{ht}(G)\) gives the rank.
\end{proof}

\begin{proposition}[Pullback from an abelian scheme]
\label{prop:ch04-btf-abelian-pullback}
If \(A/S\) is an abelian scheme and \(G=A[p^\infty]\), then
the universal extension of \(G\) is the actual pullback
\[
 E(G)\simeq G\mathbin{\times}_A E(A).
\]
The natural maps identify \(\omega_{G^D}\) with
\(\omega_{A^\vee}\), and \(\Lie G\) with \(\Lie A\).
In particular they identify \(\Lie E(G)\) with \(\Lie E(A)\).
\end{proposition}

\begin{proof}
In ordinary fppf sheaves put \(Q=A/G\). Multiplication by
\(p\) on \(Q\) is an isomorphism. It is surjective because
\([p]\) on \(A\) is fppf surjective; if \(pa\) is locally
\(p\)-power torsion, then so is \(a\), proving injectivity.
Where \(p^N\OO_S=0\), multiplication by \(p^N\) on
\(\Ext^i(Q,M_{\mathrm{add}})\) is invertible through its first
argument and zero through its second. The two central actions
agree, so these groups vanish for every \(i\geq0\). The long
exact sequence gives the actual pullback isomorphism
\[
 \Ext^1(A,M_{\mathrm{add}})
       \xrightarrow{\sim}\Ext^1(G,M_{\mathrm{add}}).
\]
The classical universal extension of \(A\), which is universal
also for quasi-coherent coefficients, consequently pulls back
to the extension of Theorem~\ref{thm:ch04-btf-universal}.
See \citet[Chapter~I, (1.10)--(1.12)]
{TomeACh04MazurMessing1974}.

For \(p^N\OO_S=0\), the differential of \([p^N]\) on
\(A\) is zero. Hence the tangent kernel \(\Lie A[p^N]\)
is \(\Lie A\). Applying the same argument to \(A^\vee\)
identifies invariant differentials of its BT group. The
pullback square and the tangent sequences give the last
assertion. All these identifications glue.
\end{proof}

\subsection{The site and the intrinsic additive extension}
\label{subsec:ch04-btf-site}

We specify the category in which the crystalline Ext below is
taken. Fix a divided-power base \((\Sigma,J,\gamma)\), with
\(p\) locally nilpotent on \(S\) and \(\gamma\) extending
to \(S\). In the big crystalline site
\(\operatorname{CRIS}(S/\Sigma)\), an object is
\((U,T,\delta)\): \(U\) is an \(S\)-scheme,
\(U\hookrightarrow T\) is a closed \(\Sigma\)-immersion,
\(p\) is locally nilpotent on \(T\), and its ideal has
divided powers \(\delta\) compatible with \(\gamma\).
A morphism is a commuting square with a PD map on ambient
schemes. Coverings are jointly surjective cartesian families
whose ambient maps are fppf. Restricting to open \(U\subset S\)
and Zariski coverings gives the familiar small crystalline tests.
The full big site need not have nilpotent defining ideals.
These are the conventions of
\citet[(1.1.1)--(1.1.4), pp.~8--15]{TomeACh04BBM1982}.

The base \((\Spec\mathbb Z_p,0,0)\) allows unrestricted
divided powers. Restriction to
\((\Spec\mathbb Z_p,(p),\gamma_{\mathrm{can}})\) imposes
compatibility with the canonical divided powers on \(p\).
We use the latter restriction for the standard Witt evaluations.
This restriction does not replace the preceding full-site
statement by a claim about ordinary thickenings without divided
powers.

For an abelian fppf sheaf \(H\) on \(S\), write
\(\underline H=i_{S/\Sigma,*}H\); on a crystalline object its
sections are \(H(U)\). Internal Ext is formed in the category
of abelian sheaves of the specified crystalline topos. The
structure sheaf is denoted \(\OO_{S/\Sigma}\).

\begin{theorem}[The contravariant BT crystal]
\label{thm:ch04-btf-crystal}
The sheaf
\begin{equation}
 \mathbb D^*(G)=
 \underline{\Ext}^{\,1}_{\operatorname{CRIS}(S/\Sigma)_{\mathrm{fppf}}}
       (\underline G,\OO_{S/\Sigma})
 \label{eq:ch04-btf-internal-ext}
\end{equation}
is a finite locally free crystal of rank \(\operatorname{ht}(G)\),
contravariant in \(G\). On \(U\hookrightarrow T\), its
intrinsic description is the sheaf of crystalline additive
extensions of \(G_U\) by \(\GG_a\), relative to \(T\).
If \(\widetilde G/T\) lifts \(G_U\), there is a canonical
identification
\begin{equation}
 \mathbb D^*(G)_{(U,T,\delta)}
       \simeq\Lie E(\widetilde G^D).
 \label{eq:ch04-btf-lift-realization}
\end{equation}
These identifications respect PD base change and homomorphisms.
At the identity test they give
\eqref{eq:ch04-btf-hodge-at-identity} as the Hodge sequence.
\end{theorem}

\begin{proof}[Classical construction and comparison]
A crystalline additive extension consists of a crystal of
small-Zariski \(\GG_a\)-torsors on the group, with the
multiplication isomorphism and its associative, commutative
and identity compatibilities. It contains the extension law,
not only the cohomology class of its underlying torsor.
For \(\GG_a\) and \(\GG_m\), the usual torsor categories
on a scheme agree for the small Zariski and big fppf descriptions.
For a BT group the compatible torsor data are taken over its
finite levels. This is
\citet[Chapter~II, (6.7)--(6.14), pp.~77--81]
{TomeACh04MazurMessing1974}.

The canonical equivalence between torsors with this extension
law and internal Ext is \citet[Proposition~1.4.6,
pp.~48--49]{TomeACh04BBM1982}. It supplies the precise passage
between the two categories in \eqref{eq:ch04-btf-internal-ext};
one need not identify their underlying topoi.
For additive torsors the connection description is an extension
of the structure sheaf with its standard connection by itself.
The nilpotence required for a crystal is preserved in this
extension. The equivalence with such extensions, and the local
lifting theorem for BT groups, are classical inputs, as in
\citet[Theorem~1.4.4 and Corollary~1.4.7, pp.~47--50]
{TomeACh04BBM1982}.

With a local lift, the extension calculation identifies the
result with \(\Lie E(\widetilde G^D)\), including its maps.
It is therefore finite locally free. The comparison for two
lifts and the base-change isomorphisms are the maps of
\citet[Chapter~II, (7.13), (9.1)--(9.3), pp.~87--94]
{TomeACh04MazurMessing1974}; their composition law supplies
the crystal condition. This uses those comparison theorems,
rather than deducing independence from equality of ranks.
The Hodge filtration is also
\citet[Corollary~3.3.5, p.~143]{TomeACh04BBM1982}.
\end{proof}

\subsection{Three divided-power domains}

Say that divided powers on an ideal \(I\) are locally
nilpotent if, locally, there is an \(N\) such that every
product
\(\gamma_{n_1}(x_1)\cdots\gamma_{n_r}(x_r)\) with
\(n_1+\cdots+n_r\geq N\) vanishes. This is the bounded
divided-power filtration definition; it implies \(I^N=0\).
It is stronger than pointwise eventual vanishing.
See \citet[Chapter~III, Definition~1.1 and Remark~1.2,
p.~77]{TomeACh04Messing1972}.

\begin{theorem}[Domains of the three comparison objects]
\label{thm:ch04-btf-three-scopes}
With \(p\) locally nilpotent on ambient tests, the classical
comparisons have the following domains:
\begin{center}
\begin{tabular}{p{0.33\textwidth}p{0.57\textwidth}}
\toprule
Object of a lift \(\widetilde G\)&Domain of its canonical comparison\\
\midrule
\(E(\widetilde G^D)\)&
PD thickenings with locally nilpotent divided powers.\\
\(\widehat{E(\widetilde G^D)}\), completed at zero&
PD thickenings whose defining ideal is locally nilpotent
as an ideal, namely \(I^N=0\) locally; no nilpotence of its
divided powers is required.\\
\(\Lie E(\widetilde G^D)=\mathbb D^*(G)\)&
The full crystalline site just specified.\\
\bottomrule
\end{tabular}
\end{center}
The formal and Lie comparisons agree with completion and
linearization of the full-group comparison wherever their
domains intersect.
\end{theorem}

\begin{proof}[Classical comparison with its intrinsic data]
The full-group assertion is
\citet[Chapter~II, Proposition~12.5 and Corollaries~12.6--12.8,
pp.~116--117]{TomeACh04MazurMessing1974}.
Its point data must be retained. Write \(G_0\) for the group
on the closed test scheme. A local point
\(g_0\in G_0^D[p^n]\) is a character of \(G_0[p^n]\).
Pushing out
\[
 0\longrightarrow G_0[p^n]\longrightarrow G_0
 \xrightarrow{[p^n]}G_0\longrightarrow0
\]
along this character gives a multiplicative extension
\(K_{g_0}\) of \(G_0\). The constructions are compatible
as \(n\) increases. The intrinsic object consists of triples
\begin{equation}
 (g_0,\mathcal E,\alpha),\qquad
 \alpha:K_{g_0}\xrightarrow{\sim}\mathcal E_{\mathrm{ord}},
 \label{eq:ch04-btf-kummer-triple}
\end{equation}
where \(\mathcal E\) is a multiplicative extension on the
nilpotent crystalline site and \(\alpha\) is an actual
isomorphism of its underlying ordinary extension. Morphisms
fix \(g_0\) and respect \(\alpha\). Take isomorphism classes
first on flat ambient test schemes, then the associated flat
sheaf, as in the cited construction. For a lift this sheaf
is \(E(\widetilde G^D)\). Equality of extension classes
without the specified \(\alpha\) is insufficient data.

The formal assertion is
\citet[Chapter~II, (11.10)--(11.12), pp.~110--112]
{TomeACh04MazurMessing1974}. Its construction uses
multiplicative extensions trivialized after a nilpotent
reduction. Such trivializations impose the needed nilpotence
on the connection, even when the divided powers themselves
are not nilpotent. This is why the formal object extends to
the intermediate domain. The full multiplicative torsor
comparison on the full site instead requires the appropriate
nilpotent connection; compare
\citet[(1.4.6.4)--(1.4.6.5), p.~49]{TomeACh04BBM1982}.

The Lie assertion is Theorem~\ref{thm:ch04-btf-crystal}.
To compare it with the formal object, linearize the split
units sequence
\[
 0\longrightarrow\OO\xrightarrow{x\mapsto1+\epsilon x}
 \OO[\epsilon]^\times\longrightarrow\OO^\times
 \longrightarrow1,\qquad\epsilon^2=0.
\]
This turns multiplicative torsors and their extension laws
into additive ones. The comparison and its bijectivity are
\citet[Chapter~II, (11.13)--(11.16), pp.~112--114]
{TomeACh04MazurMessing1974}; agreement with completion of the
full-group object is (12.9), p.~118.
\end{proof}

\begin{counterexample}[The distinctions persist at \(p=2\)]
\label{cex:ch04-btf-pd-scopes}
The canonical divided powers on \((2)\subset\mathbb Z/4\)
are not nilpotent, although this ideal has square zero.
Indeed
\[
 \gamma_{2^r}(2)=\frac{2^{2^r}}{(2^r)!},\qquad
 v_2\bigl(\gamma_{2^r}(2)\bigr)
   =2^r-v_2((2^r)!)=1
\]
for every \(r\geq0\). These values survive modulo \(4\).
Thus this canonical Witt test belongs to the formal and Lie
domains, without belonging to the full-group domain above.

The full site can also have ideals that are not nilpotent.
In the divided-power algebra \(\Gamma_{\mathbb F_p}(x)\),
the augmentation ideal is nil: the algebra is the tensor
product of the truncated polynomial algebras on
\(\gamma_{p^i}(x)\), each with its \(p\)-th power zero.
Every element of the augmentation ideal therefore has
\(p\)-th power zero. Products of arbitrarily many distinct
\(\gamma_{p^i}(x)\) remain nonzero, however, so no power of
the ideal vanishes. This gives a full crystalline test which
is outside the intermediate domain.
\end{counterexample}

\subsection{The abelian comparison on the full site}

\begin{theorem}[Degree-one crystalline agreement]
\label{thm:ch04-btf-abelian-crystalline}

For an abelian scheme \(f:A\to S\), with
\(G=A[p^\infty]\), there is a canonical isomorphism of
crystals
\begin{equation}
 \mathbb D^*(G)\simeq R^1f_{\operatorname{CRIS},*}
                         \OO_{A/\Sigma}.
 \label{eq:ch04-btf-abelian-crystalline}
\end{equation}
It commutes with actual crystalline pullback maps and with
the Hodge filtration. At the identity test it is
\[
 \Lie E(G^D)\simeq H^1_{\mathrm{dR}}(A/S),
\]
and the Hodge sequence is
\[
 0\longrightarrow\omega_A\longrightarrow H^1_{\mathrm{dR}}(A/S)
 \longrightarrow\Lie A^\vee\longrightarrow0.
\]
\end{theorem}

\begin{proof}
The quotient calculation in
Proposition~\ref{prop:ch04-btf-abelian-pullback} is a
calculation in ordinary fppf sheaves. To use it here one
must first justify exactness in the crystalline category.
For an fppf exact sequence whose kernel is a filtered union
of affine flat finitely presented subgroup sheaves,
\citet[Proposition~1.1.7, pp.~16--18]{TomeACh04BBM1982}
proves that applying \(i_{S/\Sigma,*}\) preserves exactness.
This hypothesis applies to \(G=\varinjlim A[p^n]\).
Proposition~1.3.2 of the same work, p.~38, supplies the
corresponding distinguished triangle and long exact internal
Ext sequence. General exactness of this direct image functor
on all fppf sheaves is not required.

Put \(Q=A/G\). Multiplication by \(p\) on
\(\underline Q\) is still an isomorphism. For any crystalline
abelian sheaf \(\mathcal F\) locally killed by powers of
\(p\), the same central-action argument now gives
\[
 \underline{\Ext}^{\,i}(\underline Q,\mathcal F)=0,
 \qquad
 \underline{\Ext}^{\,i}(\underline A,\mathcal F)
 \xrightarrow{\sim}
 \underline{\Ext}^{\,i}(\underline G,\mathcal F).
\]
It is enough to check this locally where one power kills
\(\mathcal F\). For \(\mathcal F=\OO_{S/\Sigma}\), this is
\citet[Proposition~3.3.7, pp.~144--145]{TomeACh04BBM1982}.
The preceding paragraph of that source explicitly extends
the construction from characteristic \(p\) to \(p\) locally
nilpotent, without imposing compatibility with the canonical
divided powers on \(p\) for this comparison.

Finally, the canonical morphism
\[
 \underline{\Ext}^{\,1}(\underline A,\OO_{S/\Sigma})
 \xrightarrow{\sim}R^1f_{\operatorname{CRIS},*}\OO_{A/\Sigma}
\]
is \citet[Theorem~2.5.6, p.~104]{TomeACh04BBM1982}.
Compose it with the inverse of restriction to \(G\).
Naturality gives the pullback assertion. The actual Hodge
diagram is Proposition~2.5.8, pp.~106--108, and its
compatibility with restriction to \(G\) is part of
Proposition~3.3.7. The torsor comparison of
Theorem~\ref{thm:ch04-btf-crystal} identifies this module
with the universal-extension Lie module. On the
nilpotent-PD domain, the corresponding full-group
compatibility is also
\citet[Chapter~II, Lemma~13.1 and diagram~13.5, pp.~119--122]
{TomeACh04MazurMessing1974}.
\end{proof}

\subsection{Integral Witt evaluation and normalization}

Let now \(k\) be perfect of characteristic \(p\),
\(W=W(k)\), and \(\sigma\) its Frobenius. Set
\[
 P_n(G)=\mathbb D^*(G)_{(\Spec k,\Spec W_n(k))},
 \qquad P(G)=\varprojlim_n P_n(G).
\]
These tests have their canonical divided powers. The crystal
isomorphisms identify
\(P_{n+1}(G)\otimes_{W_{n+1}}W_n\) with \(P_n(G)\).
Choose a basis of \(P_1(G)\) and lift it successively.
Nakayama's lemma makes each lift a basis, since the rank is
\(h=\operatorname{ht}(G)\). Consequently
\begin{equation}
 P(G)\simeq W^h,
 \qquad P(G)/p^nP(G)\simeq P_n(G).
 \label{eq:ch04-btf-witt-limit}
\end{equation}
The chosen basis proves freeness; the module and its
reduction maps are intrinsic.

Use the historical covector convention of
\eqref{eq:ch04-covector-twisted-scalar} for the classical
module \(M(G)\). Thus \(F_M\) is \(\sigma\)-semilinear,
\(V_M\) is \(\sigma^{-1}\)-semilinear and
\(F_MV_M=V_MF_M=p\). Its relation to the crystalline
normalization is the scalar pullback already specified in
\eqref{eq:ch04-crystalline-twist}.

\begin{theorem}[Integral classical comparison]
\label{thm:ch04-btf-witt-comparison}

For a \(p\)-divisible group over \(k\), the canonical
comparison is an integral isomorphism
\begin{equation}
 \partial:\sigma^*M(G)=W\otimes_{\sigma,W}M(G)
                  \xrightarrow{\sim}P(G).
 \label{eq:ch04-btf-witt-comparison}
\end{equation}
It is functorial, with the compatible Frobenius and
Verschiebung operators. The same classical theorem compares
the corresponding finite-group modules.
\end{theorem}

\begin{proof}[Classical comparison and its scalar content]
The integral comparison is
\citet[Theorem~4.2.14, p.~180]{TomeACh04BBM1982}.
Its source convention is explicit. In (4.1.7), pp.~158--159,
the action at Witt stage \(n\) is obtained by restriction
through \(\sigma^{1-n}\); this action is then extended to
the full covectors by completion. The sheaf denoted
\(CW^\sigma\) has the scalar restriction through
\(\sigma^{-1}\), canonically the extension of scalars
through \(\sigma\). The canonical crystalline extension is
\(W\)-linear in the form
\[
 0\longrightarrow\OO_{S/\Sigma}\longrightarrow
 \mathcal E_{S/\Sigma}\longrightarrow CW^\sigma_{S/\Sigma}
 \longrightarrow0.
\]
Its boundary on Hom is precisely \(\partial\), as in
(4.2.12.1)--(4.2.12.4), pp.~178--179. Thus the scalar
pullback is part of the actual construction.

For finite groups, the proof uses the vanishing
\(\Hom(G,\mathcal E_{S/\Sigma})=0\) to make the boundary
injective, and the classical equality of lengths makes it
bijective. For a BT group both sides are inverse limits of
the finite-level comparisons. These vanishing, finite-length
and limit inputs are those of the cited theorem and its
preceding lemmas. They establish an integral comparison;
neither an isocrystal comparison nor equal ranks alone
would do so. The operators arise functorially from group
Frobenius and Verschiebung with the scalar pullback of
(1.3.5), pp.~40--42.

The earlier formulation of
\citet[Chapter~II, (15.2)--(15.3), pp.~126--127]
{TomeACh04MazurMessing1974} calls its source the classical
module by reference to Oda's Definition~3.12. Oda's
unipotent covector stage has scalar \(\sigma^{-n}\), as
explained in Section~\ref{sec:ch04-degree-one}. That source
convention is therefore consistent with the scalar pullback
in \eqref{eq:ch04-btf-witt-comparison}; it does not license
replacing \(\sigma^*M\) by an untwisted historical module.
\end{proof}

We record the linear maps because they prevent an integral
normalization error. With the tensor relation
\(a\sigma(b)\otimes m=a\otimes bm\), the maps are
\begin{align}
 F_{\mathrm{lin}}:\sigma^*M&\longrightarrow M,
 &a\otimes m&\longmapsto aF_Mm,\nonumber\\
 V_{\mathrm{lin}}:M&\longrightarrow\sigma^*M,
 &m&\longmapsto1\otimes V_Mm.
 \label{eq:ch04-btf-linearizations}
\end{align}
Both are \(W\)-linear and their composites are multiplication
by \(p\). This is the linearization in
\eqref{eq:ch04-colie-linearized-F} and its Verschiebung
companion. For instance,
\(1\otimes V_M(bm)=1\otimes\sigma^{-1}(b)V_Mm
=b\otimes V_Mm\), which proves the second linearity.
The map \(m\mapsto1\otimes m\) itself is
\(\sigma\)-semilinear. Nor is \(F_{\mathrm{lin}}\)
necessarily an integral isomorphism: on the multiplicative
height-one module its image is \(pM\).

On \(\sigma^*M\), the transported semilinear operators are
\[
 F_P(a\otimes m)=\sigma(a)\otimes F_Mm,
 \qquad
 V_P(a\otimes m)=\sigma^{-1}(a)\otimes V_Mm.
\]
The tensor relation verifies these formulas directly, and
their composites again equal \(p\). Since \(M\) is
\(p\)-torsion free, the linearizations are injective. The
identity \(p\sigma^*M=V_{\mathrm{lin}}(F_MM)\) yields
the exact sequence
\begin{equation}
 0\longrightarrow M/F_MM
 \xrightarrow{\ V_{\mathrm{lin}}\ }\sigma^*M/p\sigma^*M
 \longrightarrow\sigma^*M/V_{\mathrm{lin}}M
 \longrightarrow0.
 \label{eq:ch04-btf-algebraic-hodge}
\end{equation}
Indeed, if \(V_{\mathrm{lin}}m=pt\), then
\(V_{\mathrm{lin}}m=V_{\mathrm{lin}}F_{\mathrm{lin}}t\),
and injectivity gives \(m\in F_MM\). Identifying this with
the geometric Hodge sequence uses the crystalline comparison
and the classical cotangent identification
\eqref{eq:ch04-classical-cotangent}; the displayed algebra
alone does not identify its endpoints geometrically.

Finally the covector scalar calculation must be distinguished
from the character construction in Oda's full module. On
the unipotent covector part,
\(C^{\mathrm{Oda}}=\operatorname{Tw}_{\sigma^{-1}}C^{\mathrm{hist}}\),
and the underlying identity is \(\sigma\)-semilinear.
For a split character module \(W\otimes_{\mathbb Z_p}X\),
the corresponding canonical comparison is instead
\begin{equation}
 \sigma^*(W\otimes_{\mathbb Z_p}X)
 \longrightarrow W\otimes_{\mathbb Z_p}X,
 \qquad a\otimes(b\otimes x)\longmapsto a\sigma(b)\otimes x.
 \label{eq:ch04-btf-character-comparison}
\end{equation}
It respects the tensor relation, is invertible, and is
functorial in \(X\); it commutes with descent as well as
the character-part operators. It is not the identity on
Witt coefficients. This separate map retains Oda's
multiplicative convention in Definition~3.12, p.~85,
while reconciling the two full-module normalizations
\citep{TomeAOda1969}.

%% file: chapters/ch04_square_zero_rigidity.tex
\section{Homomorphisms across a square-zero extension}
\label{sec:ch04-square-zero-rigidity}

Let \(p\) be a prime and let \(B\twoheadrightarrow R=B/I\) be
a surjective homomorphism of commutative rings with
\(I^2=pI=0\). The precise uniform bound for lifting homomorphisms
of \(p\)-divisible groups is one factor of \(p\).
In the usual setting where \(p\) is nilpotent in \(B\), this follows
from the point-kernel and point-lifting results of
\citet[Lemmas~3.2--3.3, pp.~2222--2223]{TomeACh04Lau2014Relations}.
We give a proof using finite Cartier duality which also explains
the compatibility of the lifts at every torsion level.

\subsection{The canonical lifting of \(p\) times a homomorphism}

For finite locally free commutative groups, we use the Cartier
duality of \citet[Expos\'e~VII$_A$, 3.3--3.3.1]{TomeASGA3VIIA}.
If \(K=\Spec A\), its dual is represented by the finite
projective dual Hopf algebra \(A^\vee\). Evaluation gives the
canonical bidual isomorphism. These constructions commute with
arbitrary base change, since finite projective module duals do.

\begin{lemma}[A natural lifting on units]
\label{lem:ch04-square-zero-units}
For every \(B\)-algebra \(C\), there is a canonical multiplicative map
\[
 \ell_C:(C/IC)^\times\longrightarrow C^\times,\qquad
 \bar u\longmapsto u^p,
\]
where \(u\) is any lift of \(\bar u\) to \(C^\times\).
These maps form a natural transformation between the indicated
group-valued functors on \(B\)-algebras. Reduction of \(\ell_C\)
is the \(p\)-th-power map, and
\(\ell_C(u\bmod IC)=u^p\) for each actual unit \(u\in C^\times\).
\end{lemma}

\begin{proof}
Put \(J=IC\). Then \(J^2=pJ=0\). Every residue unit lifts to a
unit: if \(u,v\) lift mutually inverse elements, write
\(uv=1+d\) with \(d\in J\); then \(v(1-d)\) is an inverse to \(u\).
Any other lift of the same unit is \(u(1+e)\), with \(e\in J\).
The identity
\[
 (1+e)^p=1+pe=1
\]
proves independence of the lift, including at \(p=2\).
Products of chosen lifts are lifts of products, proving
multiplicativity. A homomorphism \(C\to C'\) sends a chosen
unit lift to a unit lift, proving naturality. The two claimed
power identities follow directly from the definition.
\end{proof}

\begin{lemma}[Finite Cartier-dual lifting]
\label{lem:ch04-square-zero-finite-lift}
Let \(K,L\) be finite locally free commutative group schemes
over \(B\), and write \(r\) for reduction modulo \(I\). There is
a canonical additive map
\[
 T_{K,L}:\Hom_R(K_R,L_R)\longrightarrow\Hom_B(K,L)
\]
such that
\begin{equation}
 rT_{K,L}(\bar f)=p\bar f,\qquad
 T_{K,L}(rf)=pf.
 \label{eq:ch04-square-zero-T-identities}
\end{equation}
It is natural under precomposition and postcomposition by
homomorphisms defined over \(B\), and it commutes with base change.
\end{lemma}

\begin{proof}
Associate to \(\bar f\) the evaluation bicharacter
\[
 \bar b:K_R\times_R L_R^D\longrightarrow\mathbb G_{m,R},
 \qquad \bar b(\bar x,\bar\chi)=\bar\chi(\bar f(\bar x)).
\]
For each \(B\)-algebra \(C\), define
\begin{equation}
 b_C:K(C)\times L^D(C)\longrightarrow C^\times,\qquad
 b_C(x,\chi)=
 \ell_C\bigl(\bar b_{C/IC}(\bar x,\bar\chi)\bigr).
 \label{eq:ch04-square-zero-pairing-values}
\end{equation}
This is a natural map on all \(B\)-algebras, not a prescription
only on the points of the base ring.

Representability can also be seen directly. Put
\(A=\Gamma(K\times_B L^D,\OO)\); this product is affine.
The reduced pairing is a unit \(\bar b\in(A/IA)^\times\).
The unit \(b=\ell_A(\bar b)\in A^\times\) defines a morphism
\(K\times_B L^D\to\mathbb G_{m,B}\).
For any point \(A\to C\), naturality of \(\ell\) identifies its
value with \eqref{eq:ch04-square-zero-pairing-values}. Thus the
displayed natural transformation is precisely this represented
morphism.

It is a bicharacter. For example, choose a unit lift \(u\) of
\(\bar b\) in \(A\). On \(K\times_B K\times_B L^D\), the ratio
\[
 \frac{u(x+x',\chi)}{u(x,\chi)u(x',\chi)}
\]
reduces to \(1\), so lies in \(1+I\) times the coordinate ring.
Its \(p\)-th power is \(1\). This is multiplicativity of \(b=u^p\)
in the first variable. The same calculation on
\(K\times_B L^D\times_B L^D\) proves multiplicativity in the
second. The identity values are \(1\) by multiplicativity and
invertibility.

A bicharacter \(K\times_B L^D\to\mathbb G_m\) gives a morphism
\(K\to(L^D)^D\): over every test algebra, its value at a point
of \(K\) is a character of the base-changed group \(L^D\).
Cartier biduality identifies this with a unique
\(T_{K,L}(\bar f):K\to L\).
Reduction of \(b\) is \(\bar b^p\), giving the first identity
in \eqref{eq:ch04-square-zero-T-identities}. If \(f\) is already
defined over \(B\), use its actual evaluation bicharacter as
the lift \(u\); its \(p\)-th power corresponds to \(pf\).
This proves the second identity.

Adding homomorphisms multiplies evaluation bicharacters, so
multiplicativity of \(\ell\) proves additivity of \(T_{K,L}\).
Pullback of a pairing along a \(B\)-defined map commutes with
\(\ell\). Together with naturality of evaluation and Cartier
duality, this proves the claimed precomposition,
postcomposition and base-change identities. No compatibility
with composition of two arbitrary \(R\)-defined maps is asserted.
\end{proof}

\begin{theorem}[Rigidity and the uniform \(p\)-bound]
\label{thm:ch04-square-zero-hom}
Assume that \(p\) is nilpotent in \(B\). For \(p\)-divisible
groups \(G,H\) over \(B\), the reduction map
\[
 r:\Hom_B(G,H)\longrightarrow\Hom_R(G_R,H_R)
\]
is injective and its cokernel is annihilated by \(p\).
More precisely, there is a canonical additive map \(T\) in the
opposite direction satisfying \(rT=p\) and \(Tr=p\).
\end{theorem}

\begin{proof}
Write \(G_n=G[p^n]\) and \(H_n=H[p^n]\).
A homomorphism \(\bar f:G_R\to H_R\) restricts to compatible
maps \(\bar f_n:(G_n)_R\to(H_n)_R\). Set
\[
 f_n=T_{G_n,H_n}(\bar f_n).
\]
Let \(i_G:G_n\hookrightarrow G_{n+1}\) and
\(i_H:H_n\hookrightarrow H_{n+1}\) be the actual inclusions
over \(B\). Naturality from the preceding lemma gives
\begin{align*}
 i_Hf_n
 &=T_{G_n,H_{n+1}}\bigl((i_H)_R\bar f_n\bigr)\\
 &=T_{G_n,H_{n+1}}\bigl(\bar f_{n+1}(i_G)_R\bigr)
  =f_{n+1}i_G.
\end{align*}
Thus the \(f_n\) define a homomorphism \(T(\bar f):G\to H\)
of the associated fppf sheaves, equivalently a homomorphism
of their Barsotti--Tate systems. It reduces to \(p\bar f\).
Additivity and \(Tr=p\) also hold level by level.

If \(rf=0\), the identity \(Tr=p\) gives \(pf=0\).
But \(f\circ[p]_G=pf\), and \([p]_G\) is an epimorphism
of fppf sheaves. Hence \(f=0\).
This proves injectivity as well as the bound on the cokernel.
\end{proof}

\begin{remark}[Base scope and the classical point-lifting argument]
\label{rem:ch04-square-zero-base-scope}
The proof uses \(I^2=pI=0\) and finite Cartier duality, but
does not use nilpotence of \(p\) in \(B\).
Consequently the theorem, with the same canonical \(T\), holds
over any commutative ring \(B\) satisfying the two ideal conditions.
This is a scope refinement justified by the displayed proof.

Under the original nilpotence hypothesis, one can instead use
\citet[Lemmas~3.2--3.3]{TomeACh04Lau2014Relations}.
For every \(B\)-algebra \(C\), these lemmas imply that
\(H(C)\to H(C/IC)\) is surjective and its kernel is killed
by \(p\). Given \(x\in G(C)\), choose a lift \(y\in H(C)\)
of \(\bar f(\bar x)\) and put \(f_C(x)=py\).
The kernel assertion makes this independent of choices, additive,
and natural in \(C\), so it defines a homomorphism lifting
\(p\bar f\). The same first-order kernel assertion and
\([p]_G\)-divisibility prove injectivity.
Here point-lifting concerns the whole \(p\)-divisible sheaf;
finite levels need not be smooth.
The exponent \(p\) follows directly from these two lemmas.
\end{remark}

\subsection{Sharpness and the two ideal hypotheses}

We spell out the finite group schemes in the example, so that
the obstruction is a homomorphism obstruction between actual
\(p\)-divisible groups.

\begin{lemma}[The elementary Kummer extension]
\label{lem:ch04-square-zero-kummer-family}
For a unit \(q\) in an arbitrary ring \(B\) and \(N=p^n\), put
\[
 E(q)_n=\coprod_{0\leq i<N}
       \Spec B[t]/(t^N-q^i).
\]
The formulas
\[
 (i,t)+(j,u)=
 \bigl(i+j-Nc,\;tuq^{-c}\bigr),\qquad
 c=\left\lfloor\frac{i+j}{N}\right\rfloor ,
\]
and \(E(q)_n\hookrightarrow E(q)_{n+1}\),
\((i,t)\mapsto(pi,t)\), define a height-two \(p\)-divisible
group \(E(q)\) in an exact sequence
\[
 0\longrightarrow\mu_{p^\infty}
 \longrightarrow E(q)\longrightarrow\mathbb Q_p/\mathbb Z_p
 \longrightarrow0.
\]
For \(q=1\), the section \(i\mapsto(i,1)\) splits this extension.
\end{lemma}

\begin{proof}
Every \(t\) is a unit. The displayed product satisfies its
component equation because
\((tuq^{-c})^N=q^{i+j-Nc}\).
Associativity follows from the carry identity
\[
 \left\lfloor\frac{i+j}{N}\right\rfloor+
 \left\lfloor\frac{(i+j\bmod N)+k}{N}\right\rfloor
 =\left\lfloor\frac{i+j+k}{N}\right\rfloor .
\]
The other association gives the same right side.
The identity is \((0,1)\); the inverse is
\((0,t^{-1})\) when \(i=0\), and \((N-i,q/t)\) otherwise.
Multiplication by \(N\) is zero.
Each of the \(N\) components is finite free of rank \(N\)
over \(B\), since its equation is monic.

The transition is a closed immersion compatible with the group
law. To describe multiplication by \(p\) from level \(n+1\)
to level \(n\), write \(i=j+aN\), with \(0\leq j<N\) and
\(0\leq a<p\). Its formula is
\[
 (i,t)\longmapsto(j,t^p/q^a).
\]
Over any target component, each of the \(p\) source components
is defined by the monic equation \(t^p=q^a u\), where \(u\)
is the target coordinate. Hence this map is finite locally
free and surjective of degree \(p^2\).

More generally, on level \(n+r\), the kernel of multiplication
by \(p^n\) has indices \(p^r i\), \(0\leq i<p^n\), and equation
\(t^{p^n}=q^i\). It is exactly the image of \(E(q)_n\).
Thus the levels have the required torsion kernels, not merely
the required ranks, and form a height-two Barsotti--Tate system.
The component map is an fppf epimorphism at every level,
with kernel \(\mu_{p^n}\); its colimit gives the displayed
extension. The formula for \(q=1\) proves the splitting.
\end{proof}

\begin{proposition}[The bound is attained in every characteristic]
\label{prop:ch04-square-zero-sharpness}
Let \(B=\mathbb F_p[\epsilon]/(\epsilon^2)\),
\(R=\mathbb F_p\) and \(q=1+\epsilon\).
The standard section
\[
 \bar s:\mathbb Q_p/\mathbb Z_p\longrightarrow E(1)
       =E(q)_R
\]
does not lift to a \(B\)-homomorphism into \(E(q)\), whereas
\(p\bar s\) does. Its class in the cokernel of reduction on
Hom therefore has exact order \(p\).
\end{proposition}

\begin{proof}
At level \(p\), a lift of \(\bar s\) would send the standard
generator to the component indexed by \(1\), since nilpotent
thickenings do not change idempotents. Its coordinate would
satisfy \(t^p=1+\epsilon\).
But \((a+b\epsilon)^p=a\) for \(a,b\in\mathbb F_p\),
which makes this impossible.

Here \(q^p=1\). For \(N=p^n\), an explicit lift of \(p\bar s\) is
\begin{equation}
 f_n(i)=
 \left(pi\bmod N,\;
 q^{-\lfloor pi/N\rfloor}\right),\qquad 0\leq i<N.
 \label{eq:ch04-square-zero-explicit-p-lift}
\end{equation}
The component equation holds because \(pi\bmod N\) is
divisible by \(p\) and \(N\) is a multiple of \(p\).
For additivity, the exponent in the product of \(f_n(i)\)
and \(f_n(j)\) is \(-\lfloor p(i+j)/N\rfloor\).
Replacing \(i+j\) by its residue modulo \(N\) changes that
exponent by a multiple of \(p\), which has no effect on a
power of \(q\). Thus \eqref{eq:ch04-square-zero-explicit-p-lift}
is a homomorphism. Under the domain transition \(i\mapsto pi\),
the floor function at the next level is again \(\lfloor pi/N\rfloor\),
and the component index is multiplied by \(p\).
The maps therefore commute with all transitions.
Their reduction is \(p\bar s\), proving the claim.
\end{proof}

\begin{example}[Failure when either ideal condition is removed]
\label{ex:ch04-square-zero-hypotheses}
The uniform \(p\)-bound cannot be retained after either of the
two ideal hypotheses is simply omitted.

First take \(B=(\mathbb Z/p^2\mathbb Z)[\epsilon]/(\epsilon^2)\),
\(I=(\epsilon)\), \(R=\mathbb Z/p^2\mathbb Z\), and \(q=1+\epsilon\).
Then \(I^2=0\) and \(p\) is nilpotent, but \(pI\ne0\).
If \(p\bar s\) lifted, its value on the standard generator at
level \(p^2\) would lie in component \(p\), so would require
\[
 t^{p^2}=q^p=1+p\epsilon.
\]
For \(t=a+b\epsilon\), the coefficient of \(\epsilon\) on the
left is \(p^2a^{p^2-1}b=0\), whereas \(p\epsilon\ne0\).
There is no such lift.

Next take \(B=\mathbb F_p[\epsilon]/(\epsilon^{p+1})\),
\(I=(\epsilon)\), \(R=\mathbb F_p\), and \(q=1+\epsilon\).
Now \(pI=0\) and \(I\) is nilpotent, but \(I^2\ne0\).
The same level-\(p^2\) condition is
\[
 t^{p^2}=q^p=1+\epsilon^p.
\]
Every \(p^2\)-th power in \(B\) is constant because
\(p^2\geq p+1\), whereas \(\epsilon^p\ne0\).
Again \(p\bar s\) cannot lift.
Both examples also explain the failure of the units lemma:
the lifts \(1\) and \(1+\epsilon\) of the same residue unit
have different \(p\)-th powers.
\end{example}

%% file: chapters/ch04_integral_duality.tex
\section[Integral duality and ordinary splitting]{Integral duality, ordinary splitting, and geometric torsion}
\label{sec:ch04-integral-duality}

Integral duality exchanges Frobenius and Verschiebung.  Reducing a
free integral module modulo \(p\) then gives exact kernel--image
relations which need not hold for an arbitrary module killed by
\(p\).  These relations describe the two lines in height two.
The passage from such modules to points has a second distinction:
contravariance introduces a dual, and rational points require
Galois descent.  We make both distinctions explicit before returning
to the relative ordinary decomposition over an arbitrary base.

\subsection{The free integral dual}

Let \(k\) be a perfect field of characteristic \(p>0\), let
\(W=W(k)\), and write \(\sigma\) for Witt Frobenius.  We use the
contravariant normalization of
Section~\ref{sec:ch04-degree-one}.  Thus \(M\) is finite free over
\(W\), \(F\) is \(\sigma\)-semilinear, \(V\) is
\(\sigma^{-1}\)-semilinear, and \(FV=VF=p\).

\begin{proposition}[Integral adjoints]
\label{prop:ch04-integral-adjoints}
The module \(M^D=\Hom_W(M,W)\) has the Dieudonn\'e operations
\begin{equation}
 (F^D\ell)(x)=\sigma\bigl(\ell(Vx)\bigr),\qquad
 (V^D\ell)(x)=\sigma^{-1}\bigl(\ell(Fx)\bigr).
 \label{eq:ch04-integral-adjoints}
\end{equation}
Evaluation identifies \((M^D)^D\) with \(M\), compatibly with
both operations.  For \(\langle x,\ell\rangle=\ell(x)\), one has
\begin{align}
 \langle Fx,\ell\rangle
   &=\sigma\langle x,V^D\ell\rangle,
 &\langle Vx,\ell\rangle
   &=\sigma^{-1}\langle x,F^D\ell\rangle,\label{eq:ch04-one-slot-adjoints}\\
 \langle Fx,F^D\ell\rangle
   &=p\sigma\langle x,\ell\rangle,
 &\langle Vx,V^D\ell\rangle
   &=p\sigma^{-1}\langle x,\ell\rangle.
 \label{eq:ch04-dual-similitudes}
\end{align}
In column coordinates \(F=A\sigma\), \(V=B\sigma^{-1}\), the
dual matrices are \(\sigma(B)^t\sigma\) and
\(\sigma^{-1}(A)^t\sigma^{-1}\), respectively.
\end{proposition}

\begin{proof}
The inverse semilinearity of \(V\) cancels the outer \(\sigma\)
in the first formula: its value on \(ax\) is \(a\) times its
value on \(x\).  The other formula is checked in the same way.
As operations on \(\ell\), they have the required respective
semilinearities.  Substitution gives
\[
 (F^DV^D\ell)(x)=\ell(FVx)=p\ell(x),\qquad
 (V^DF^D\ell)(x)=\ell(VFx)=p\ell(x).
\]
The one-slot adjoints are a rewriting of the definitions; their
specializations give \eqref{eq:ch04-dual-similitudes}.
If \(j(x)(\ell)=\ell(x)\), then
\[
 (F^{DD}j(x))(\ell)
  =\sigma\bigl((V^D\ell)(x)\bigr)=\ell(Fx),
\]
and the calculation for \(V\) is identical.  Finally, if
\(\ell(x)=c^tx\), the first adjoint is
\(\sigma(c)^t\sigma(B)x\); this gives the stated matrix.
\end{proof}

These are the classical definitions in
\citet[Def.~3.6 and Prop.~3.9(iii), p.~83]{TomeAOda1969}.
For a \(p\)-divisible group over \(k\), the geometric assertion
\[
 M(G^D)\simeq M(G)^D
\]
is the Cartier-duality comparison of
\citet[Th.~3.19, pp.~89--99, and Prop.~3.22, p.~99]{TomeAOda1969}.
The first theorem proves finite duality; the proposition passes
through the finite levels to the free integral dual.
For abelian varieties the Poincar\'e comparison and its Riemann
form are \citeauthor{TomeAOda1969}'s Propositions~3.23--3.24,
pp.~100--101.  In particular their Frobenius adjoint has the
factor \(p\) displayed above.  These geometric comparisons are
inputs to the module interpretation, not consequences of the
identity \(FV=p\) alone.

The pairing identities specify the Tate normalization.  They do
not equip the raw tensor \(M\otimes_WM^D\), with operations
\(F\otimes F^D\) and \(V\otimes V^D\), with the same
Dieudonn\'e relation: their product would be \(p^2\).
For a finite-length \(W\)-module the appropriate integral torsion
dual instead takes values in \(W[1/p]/W\), as in
\citet[Def.~3.5, p.~82]{TomeAOda1969}.
In particular \(\Hom_W(M/pM,W)=0\); it must not replace the
reduction of the free dual.

\subsection{Reduction, Hodge annihilators, and height two}

\begin{proposition}[Exactness at the first level]
\label{prop:ch04-mod-p-exactness}
Put \(N=M/pM\), and let \(\overline F,\overline V\) be the
induced semilinear operations.  Then
\begin{equation}
 \ker\overline F=\operatorname{im}\overline V,
 \qquad
 \ker\overline V=\operatorname{im}\overline F.
 \label{eq:ch04-mod-p-exactness}
\end{equation}
Write \(H=VM/pM\) and \(C=FM/pM\).  There are semilinear
isomorphisms
\[
 \overline F:N/H\xrightarrow{\sim}C,
 \qquad
 \overline V:N/C\xrightarrow{\sim}H.
\]
If \(h=\operatorname{rank}_WM\) and \(d=\dim_kH\), then
\[
 \dim_kC=h-d,
 \quad \operatorname{length}_W(M/FM)=d,
 \quad \operatorname{length}_W(M/VM)=h-d.
\]
Under the perfect reduction pairing
\(N\times N^D\to k\), with
\(N^D=M^D/pM^D=\Hom_k(N,k)\), the corresponding subspaces satisfy
\begin{equation}
 H(M^D)=\operatorname{ann}(H(M)),\qquad
 C(M^D)=\operatorname{ann}(C(M)).
 \label{eq:ch04-hodge-annihilators}
\end{equation}
\end{proposition}

\begin{proof}
Both integral operators are injective, since either zero image
would imply \(px=0\) in the free module.  If
\(\overline F\overline x=0\), write \(Fx=py=FVy\).
Cancelling the injective \(F\) gives \(x=Vy\).
The converse and the argument with \(F,V\) exchanged prove
\eqref{eq:ch04-mod-p-exactness}.  The quotient isomorphisms and
dimensions follow.  Both integral cokernels are killed by \(p\),
so these dimensions also compute their lengths.

Reduction commutes with the dual of a finite free module.
By \eqref{eq:ch04-integral-adjoints}, the kernel of
\(\overline F^D\) consists of the functionals annihilating
\(\operatorname{im}\overline V\).  Apply exactness to \(M^D\)
to obtain the first annihilator formula.  Exchange the operations
for the second.
\end{proof}

The integral hypothesis is essential.  On the one-dimensional
module \(N=k\) with \(F=V=0\), both product relations modulo
\(p\) hold, but \(\operatorname{im}V=0\ne\ker F\).
The quotient maps in the proposition are semilinear; their
linearized versions use the corresponding Frobenius pullbacks.

For an abelian variety \(A/k\), put \(M=M(A[p^\infty])\).
The comparison of Theorem~\ref{thm:ch04-oda-degree-one}, namely
\citet[Cor.~5.11, p.~131]{TomeAOda1969}, identifies
\[
 N=H^1_{\mathrm{dR}}(A/k),\qquad
 H=H^0(A,\Omega^1_{A/k}),\qquad
 C=\operatorname{im}\overline F.
\]
The subspaces \(H\) and \(C\) are respectively the Hodge
and conjugate subspaces.  For the Poincar\'e pairing, the Hodge subspaces of
\(A\) and \(A^\vee\) are mutual annihilators, as are their
conjugate subspaces.  If a principal polarization identifies the
two modules, the resulting perfect alternating pairing makes
each of \(H,C\) Lagrangian.  This assertion retains alternation
at \(p=2\).  In the free integral module a skew-symmetric
pairing is alternating even at \(p=2\), because its diagonal
values are killed by \(2\) and \(W\) is torsion-free; its
reduction remains alternating.  A merely skew-symmetric form
given only over \(\FF_2\) would not suffice.

\begin{proposition}[Two positions in height two]
\label{prop:ch04-height-two-positions}
Suppose \(h=2\) and \(d=1\).  Either \(H\ne C\), in which
case \(N=H\oplus C\), \(\overline F\) is bijective on \(C\),
and \(\overline V\) is bijective on \(H\); or \(H=C\), in
which case
\(\overline F^2=\overline V^2=0\), with both images and both
kernels equal to the common line.  These are the ordinary and
local--local positions, respectively.
\end{proposition}

\begin{proof}
Both spaces are lines by Proposition~\ref{prop:ch04-mod-p-exactness}.
If they are distinct, the restriction of \(\overline F\) to
its image \(C\) has kernel \(C\cap H=0\); the same reasoning
applies to \(\overline V\).  If they agree, each image is
the corresponding kernel, which gives the square-zero assertions.
\end{proof}

\begin{example}[Integral ordinary and local--local lattices]
\label{ex:ch04-integral-height-two}
On \(We\oplus Wf\), the ordinary lattice is
\[
 Fe=e,\quad Ff=pf,\qquad Ve=pe,\quad Vf=f.
\]
Its Hodge and conjugate lines are \(kf\) and \(ke\).
On the dual basis,
\[
 F^De^*=pe^*,\quad F^Df^*=f^*,\qquad
 V^De^*=e^*,\quad V^Df^*=pf^*.
\]
Thus \(H^D=ke^*\) and \(C^D=kf^*\).

The signed local--local lattice is
\begin{equation}
 Fe=f,\quad Ff=-pe,\qquad Ve=-f,\quad Vf=pe.
 \label{eq:ch04-signed-local-local}
\end{equation}
The constant matrices
\[
 A=\begin{pmatrix}0&-p\\1&0\end{pmatrix},\qquad
 B=\begin{pmatrix}0&p\\-1&0\end{pmatrix}=-A
\]
satisfy \(AB=BA=pI\).  Thus
\(F^2=-p\sigma^2\), \(V^2=-p\sigma^{-2}\), and modulo \(p\)
both images and both kernels are \(kf\).  The dual formulas are
\[
 F^De^*=pf^*,\quad F^Df^*=-e^*,\qquad
 V^De^*=-pf^*,\quad V^Df^*=e^*;
\]
here \(H^D=C^D=ke^*\), as required by the annihilator formulas.

In both examples put
\(b(e,f)=1\), \(b(f,e)=-1\), and
\(b(e,e)=b(f,f)=0\).  Direct evaluation on the basis gives
\[
 b(Fx,Fy)=p\sigma b(x,y),\qquad
 b(Vx,y)=\sigma^{-1}b(x,Fy).
\]
The map \(x\mapsto b(-,x)\) sends \(e\) to \(-f^*\) and
\(f\) to \(e^*\), and commutes with \(F,V\).
These calculations apply at \(p=2\): the signs in
\eqref{eq:ch04-signed-local-local} remain integral signs before
reduction, and the product is \(2I\).  They give explicit
lattices and their finite-level positions.  They do not assert
that every form over an arbitrary perfect field is isomorphic
over that field to the displayed lattice, or that a prescribed
elliptic curve realizes it.
\end{example}

The free module for a \(g\)-dimensional abelian variety has rank
\(2g\), by \citet[Prop.~3.18, p.~89]{TomeAOda1969} and the
height of its \(p\)-divisible group.  Consequently
\begin{equation}
 \operatorname{Tr}(\operatorname{id}_M)=2g.
 \label{eq:ch04-full-module-trace}
\end{equation}
The dimension of the unit part can be \(g\) or smaller; it is
not the rank in this trace.  Reducing the trace modulo \(p\)
retains its residue, not an integer dimension-recovery rule.

\subsection{Geometric points and the contravariant dual}

\begin{lemma}[Fixed vectors of an invertible semilinear map]
\label{lem:ch04-unit-f-fixed-vectors}
Let \(K\) be algebraically closed of characteristic \(p\), and
let \(T(x)=A x^{[p]}\) on \(K^r\), with \(A\) invertible.
Then \(E=\ker(T-1)\) is an \(\FF_p\)-space of dimension
\(r\), and \(K\otimes_{\FF_p}E\to K^r\) is an isomorphism.
\end{lemma}

\begin{proof}
Write \(L_i(x)\) for the coordinates of \(A^{-1}x\).
The fixed scheme has coordinate ring
\[
 K[x_1,\ldots,x_r]/(x_i^p-L_i(x):1\leq i\leq r).
\]
The monic relations have pairwise coprime leading monomials
\(x_i^p\).  Their overlap reductions are
\(L_iL_j-L_jL_i=0\); thus the bounded monomials
\(\prod x_i^{e_i}\), \(0\leq e_i<p\), form a basis.
The algebra has dimension \(p^r\), and the Jacobian
\(-A^{-1}\) is invertible.  Each local Artin factor has zero
cotangent space and hence zero maximal ideal by Nakayama.
It is therefore a product of \(p^r\) copies of \(K\).
The fixed points form an \(\FF_p\)-space of dimension \(r\).

They are also linearly independent over \(K\) whenever they
are independent over \(\FF_p\).  Indeed, choose a minimal
linear dependence and normalize one coefficient to \(1\).
Applying \(T\) and subtracting forces every other coefficient
to satisfy \(a^p=a\), by minimality.  This would be an
\(\FF_p\)-dependence.  A basis of fixed vectors consequently
gives the claimed isomorphism.
\end{proof}

\begin{theorem}[Points, dual fixed vectors, and descent]
\label{thm:ch04-geometric-p-torsion}
Let \(G\) be a \(p\)-divisible group over the perfect field
\(k\), and put \(N=M(G)/pM(G)\).  Let \(\bar k\) be an
algebraic closure and \(\Gamma=\operatorname{Gal}(\bar k/k)\).
If \(U\subset N\) is the stable image of \(\overline F\), put
\(E=(\bar k\otimes_kU)^{F=1}\).  There are canonical
\(\Gamma\)-equivariant descriptions
\begin{align}
 G[p](\bar k)
  &\simeq\Hom_{F,V}(\bar k\otimes_kN,\bar k)\nonumber\\
  &\simeq\bigl(\bar k\otimes_kN^D\bigr)^{V^D=1}
   \simeq\Hom_{\FF_p}(E,\FF_p),
   \label{eq:ch04-geometric-p-torsion}\\
 G[p](k)&\simeq\Hom_{\FF_p}(E,\FF_p)^\Gamma.
 \label{eq:ch04-rational-p-torsion}
\end{align}
Here the first Hom consists of \(\bar k\)-linear maps to the
module with \(F(a)=a^p\), \(V=0\).  In particular
\(\dim_{\FF_p}G[p](\bar k)=\dim_kU\).
\end{theorem}

\begin{proof}
The classical finite Dieudonn\'e anti-equivalence identifies
\(M((\ZZ/p)_{\bar k})\) with \((\bar k,\sigma,0)\);
see \citet[Th.~3.14 and Cor.~3.16, pp.~87--88]{TomeAOda1969}.
A geometric point is a homomorphism
\((\ZZ/p)_{\bar k}\to G[p]_{\bar k}\).  Contravariance
therefore gives the first Hom, in this direction.  Its equations
for a functional \(\ell\) are
\[
 \ell(Fx)=\ell(x)^p,\qquad \ell(Vx)=0.
\]
The second follows from the first and \(FV=0\), since
Frobenius on the field is injective.  The first is exactly
\(V^D\ell=\ell\) by the adjoint formula.

For sufficiently large \(m\), the images and kernels of
\(\overline F^m\) stabilize, and
\(N=U\oplus\ker\overline F^m\).  To see the direct sum,
the restriction of \(F\) to its stable image is bijective;
it therefore intersects the stable kernel trivially, and their
dimensions add to \(\dim N\).  A compatible functional
vanishes on the nilpotent summand.  On \(U\), evaluation on
fixed vectors has values in \(\FF_p\).  Conversely an
\(\FF_p\)-functional on \(E\) extends uniquely
\(\bar k\)-linearly, by
Lemma~\ref{lem:ch04-unit-f-fixed-vectors}, and satisfies the
required equation.  All constructions commute with \(\Gamma\).
Descent of morphisms to a finite scheme now gives
\eqref{eq:ch04-rational-p-torsion}; perfectness ensures
\(\bar k^\Gamma=k\).
\end{proof}

Thus a geometric fixed space of dimension \(r\) need not supply
\(r\) independent rational points.  Moreover
\((E^\vee)^\Gamma\) is naturally the dual of the coinvariants
of \(E\); replacing it by \((E^\Gamma)^\vee\) discards the
descent information.  A chosen polarization can identify
\(N^D\) with \(N\), after which the point formula uses
\(V\)-fixed vectors of that identified module.  The unqualified
formula \(G[p](\bar k)=N^{F=1}\) omits the contravariant dual.
For the ordinary example there are \(p\) geometric points;
for the local--local example there is only the identity.  Both
finite group schemes still have rank \(p^2\).

\subsection{Relative conjugate exactness and ordinary splitting}

We now allow an arbitrary prescheme \(S\) of characteristic
\(p\), including a nonreduced one.  Let \(f:A\to S\) be an
abelian scheme of relative dimension \(g\), with dual \(B\).
Put
\[
 \mathcal H=H^1_{\mathrm{dR}}(A/S),\qquad
 \omega=\omega_A,
 \qquad \mathcal E=R^1f_*\OO_A=\operatorname{Lie}(B/S).
\]
Write \(A'=A^{(p/S)}\), \(f':A'\to S\), and
\(F:A\to A'\) for relative Frobenius.  The classical
base-change and Hodge results give an exact sequence of vector
bundles
\begin{equation}
 0\longrightarrow\omega\longrightarrow\mathcal H
    \xrightarrow{q}\mathcal E\longrightarrow0.
 \label{eq:ch04-relative-hodge}
\end{equation}
The precise inputs are
\citet[Prop.~2.5.2 and Lem.~2.5.3, pp.~99--103]{TomeACh04BBM1982}.
For their crystalline interpretation, see Proposition~2.5.8
on pp.~106--108 and Proposition~3.3.7 on pp.~144--145.
These results apply over the whole base, with arbitrary base
change.  They do not require Frobenius on \(S\) to be flat.

\begin{proposition}[The relative conjugate sequence]
\label{prop:ch04-relative-conjugate}
There is a canonical exact sequence of vector bundles
\begin{equation}
 0\longrightarrow F_S^*\mathcal E
   \xrightarrow{\iota}\mathcal H
   \longrightarrow F_S^*\omega\longrightarrow0.
 \label{eq:ch04-relative-conjugate}
\end{equation}
The image \(\mathcal C\) of \(\iota\) is the image of the
de Rham pullback \(F^*:H^1_{\mathrm{dR}}(A'/S)\to\mathcal H\).
The composite \(q\iota:F_S^*\mathcal E\to\mathcal E\)
is the linearized Hasse--Witt map.  These constructions commute
with arbitrary base change.
\end{proposition}

\begin{proof}
Relative Cartier, in
\eqref{eq:ch03-ct-smooth-cartier}, gives the conjugate spectral
sequence
\[
 E_2^{i,j}=R^if'_*\Omega^j_{A'/S}
       \ \Longrightarrow\ H^{i+j}_{\mathrm{dR}}(A/S).
\]
In total degree one the sole possible nonzero differential is
\[
 d_2:f'_*\Omega^1_{A'/S}
           \longrightarrow R^2f'_*\OO_{A'}.
\]
We prove it is zero over \(S\), not just on its geometric
fibers.  Put \(\mathcal E'=R^1f'_*\OO_{A'}\).
The exterior Hopf algebra description in
\citet[Prop.~2.5.2(ii), pp.~99--103]{TomeACh04BBM1982}
identifies the target with \(\bigwedge^2\mathcal E'\).
Every invariant one-form is primitive under the group law.
Functoriality of the spectral sequence for multiplication and
the K\"unneth decomposition imply that its \(d_2\)-image is
primitive too.  The mixed component of comultiplication is
\[
 \bigwedge^2\mathcal E'\longrightarrow
          \mathcal E'\otimes\mathcal E',\qquad
 u\wedge v\longmapsto u\otimes v-v\otimes u.
\]
This map is injective over any ring: in a local basis the
coefficient of each \(e_i\otimes e_j\), \(i<j\), recovers
the corresponding wedge coefficient.  This includes \(p=2\).
There are therefore no primitive elements in degree two, and
\(d_2=0\).  No higher differential can leave \((0,1)\),
and no differential affects \((1,0)\).  The resulting degree-one
edge sequence is \eqref{eq:ch04-relative-conjugate}, using
the base-change identifications
\(\mathcal E'=F_S^*\mathcal E\) and
\(f'_*\Omega^1_{A'/S}=F_S^*\omega\).

On complexes the pullback by \(F\) has zero positive-degree
part and degree-zero part \(\OO_{A'}\to F_*\OO_A\).
It consequently factors as the Hodge quotient for \(A'\),
followed by \(\iota\).  The quotient is surjective by
\eqref{eq:ch04-relative-hodge}, so its image is exactly
\(\mathcal C\).  Projecting onto \(\mathcal E\) gives
the map on \(H^1(\OO)\) induced by relative Frobenius,
which is the Hasse--Witt map.  Cartier, the spectral sequence,
and the locally free cohomology and its base change are natural;
thus the sequences and maps commute with base change.
\end{proof}

\begin{theorem}[Canonical ordinary decomposition]
\label{thm:ch04-relative-ordinary-splitting}
On the open where \(q\iota\) is invertible there is a
canonical, functorial decomposition
\begin{equation}
 \mathcal H=\omega_A\oplus\mathcal C,
 \qquad \mathcal C\xrightarrow{q}\mathcal E\ 
      \text{is an isomorphism}.
 \label{eq:ch04-relative-ordinary-splitting}
\end{equation}
This open is precisely the locus of ordinary geometric fibers.
The assertion applies to every ordinary abelian scheme over
an arbitrary characteristic-\(p\) base and is preserved by
arbitrary base change.
\end{theorem}

\begin{proof}
The splitting map is explicitly
\(\iota(q\iota)^{-1}:\mathcal E\to\mathcal H\).
This proves the decomposition on its stated open, including
over nonreduced bases.  Over an algebraically closed field the
Hodge quotient is \(N/H\), and Frobenius induces the map on
that quotient.  By \eqref{eq:ch04-mod-p-exactness} and
Theorem~\ref{thm:ch04-geometric-p-torsion}, its invertibility
is equivalent to a stable Frobenius image of dimension \(g\),
or to \(p\)-rank \(g\), which is ordinarity.  Finally a
map between vector bundles of rank \(g\) is invertible at
a point exactly when its determinant is a unit there.
This identifies the open using geometric fibers; the preceding
relative construction, rather than a fiberwise vanishing
argument, supplies the actual splitting.
\end{proof}

Frobenius pullback of two subbundles can agree without the
subbundles themselves agreeing on a nonreduced base.  Thus an
argument which descends equality merely by taking a Frobenius
pullback would not prove this theorem.  The direct construction
above avoids such a descent hypothesis.

\subsection{The relative \(p\)-power factorization and unit sheaves}

\begin{proposition}[Ordinary finite torsion over a base]
\label{prop:ch04-ordinary-relative-factorization}
Suppose \(A/S\) is ordinary.  For \(n\geq1\), write
\(F^n:A\to A^{(p^n/S)}\) and
\(V^n:A^{(p^n/S)}\to A\) for the iterated relative maps.
Then
\begin{equation}
 0\longrightarrow A[F^n]\longrightarrow A[p^n]
   \xrightarrow{F^n}A^{(p^n/S)}[V^n]\longrightarrow0
 \label{eq:ch04-ordinary-relative-factorization}
\end{equation}
is fppf exact.  Its kernel is of multiplicative type of rank
\(p^{ng}\); its quotient, denoted \(Q_n\), is finite
étale of rank \(p^{ng}\).  The first arrow in
\(A[p^n]\to Q_n\to S\) is finite locally free,
surjective and radicial, and the second is finite étale.
This factorization is unique and commutes with base change.
\end{proposition}

\begin{proof}
Relative Frobenius on a smooth group is finite locally free
of degree \(p^g\); its iterates have degree \(p^{ng}\).
The identities \(V^nF^n=[p^n]\) give the sequence.
To check surjectivity, lift a section of \(\ker V^n\)
fppf locally through \(F^n\); its lift is killed by
\(p^n\).  The isogeny kernels are finite locally free.
The duality \((F_A^n)^\vee=V_B^n\) and its companion
identify \(A[F^n]^D\) with \(B^{(p^n/S)}[V^n]\).
These statements and the iterated kernel sequences are the
general-base identities of
\citet[Cor.~2.2 and Prop.~2.3, pp.~79--80]{TomeAOda1969}.

An ordinary geometric fiber has \(p^{ng}\) geometric
\(p^n\)-torsion points and an étale Verschiebung kernel;
this follows equally by iterating the ordinary \(F,V\)
parts in the perfect-field classification.  Thus \(Q_n\)
has étale geometric fibers.  Since it is finite locally
free and finitely presented, it is étale over \(S\).
Apply the same argument to \(B\).  It is ordinary as well:
on each geometric fiber the annihilator formulas
\eqref{eq:ch04-hodge-annihilators} carry complementary
Hodge and conjugate subspaces to complementary subspaces.
The dual of \(A[F^n]\)
is then finite étale, so \(A[F^n]\) is of multiplicative
type.  It is also radicial, as a kernel of relative Frobenius.
The quotient map is the base change of \(F^n\) over
\(\ker V^n\), hence is finite locally free, surjective and
radicial.  Any morphism to a finite étale \(S\)-scheme
descends uniquely along this map.  Indeed, the two maps from
the fiber square agree at every geometric point, since the
quotient is radicial.  Their equality locus is open and closed,
because the diagonal of a finite étale scheme is open and
closed.  That locus is consequently the whole fiber square,
as a scheme, and faithfully flat descent applies.  This proves
the universal and unique étale quotient property and the
uniqueness of the factorization.
All kernel, duality and quotient constructions commute with
base change.
\end{proof}

The use of geometric fibers in this proof checks that a finite
locally free morphism is étale.  It does not infer that a
map of vector bundles which vanishes on all fibers is zero.
No splitting of the extension in
\eqref{eq:ch04-ordinary-relative-factorization} is asserted
over the general base.

\begin{lemma}[A unit Frobenius bundle is an \(\FF_p\)-local system]
\label{lem:ch04-relative-unit-f}
Let \(\mathcal E\) be a vector bundle of rank \(r\) on
a characteristic-\(p\) scheme and let
\(\phi:F_S^*\mathcal E\xrightarrow{\sim}\mathcal E\).
The sheaf \(\mathcal L=\ker(\phi-1)\), interpreted using
the associated Frobenius-semilinear operation on sections,
is finite locally constant of rank \(r\) over \(\FF_p\)
on the étale site.  Evaluation is a canonical isomorphism
\[
 \mathcal L\otimes_{\FF_p}\OO_S\xrightarrow{\sim}\mathcal E.
\]
It gives \(\mathcal E\) a canonical full stratification over \(\FF_p\),
compatible with the unit Frobenius structure.
\end{lemma}

\begin{proof}
In a trivialization, fixed sections satisfy \(x^{[p]}=A^{-1}x\).
The monic reduction argument in
Lemma~\ref{lem:ch04-unit-f-fixed-vectors} works over the
coordinate ring itself: bounded monomials give a free algebra
of rank \(p^r\).  Its Jacobian is invertible, so it is
finite étale.  Its geometric fibers are \(r\)-dimensional
\(\FF_p\)-spaces.  On the finite étale cover of fixed
bases, the evaluation map is visibly an isomorphism; such
bases exist by that lemma.  Hence it is an isomorphism on
the base, with its given unit structure.

On a nilpotent thickening of a diagonal, the two inverse images
of a finite locally constant étale sheaf have a unique
identification extending their identity on the diagonal.
This is the infinitesimal lifting property for étale
objects.  Tensoring with the structure sheaf gives the
stratification; uniqueness gives its cocycle at every order.
In a fixed basis the unit operation is coordinatewise
Frobenius, so it is compatible with these identifications.
This also proves uniqueness among unit-compatible
stratifications: a comparison matrix which is the identity
modulo a nilpotent ideal and is fixed by Frobenius must be
the identity, by iterating Frobenius until that ideal is killed.
\end{proof}

\begin{proposition}[The correct relative sheaves]
\label{prop:ch04-ordinary-unit-local-systems}
For an ordinary abelian scheme \(A/S\), put \(Q=Q_1\)
from Proposition~\ref{prop:ch04-ordinary-relative-factorization}.
The unit Frobenius local system on
\(\mathcal E=\operatorname{Lie}(A^\vee/S)\) is canonically
\begin{equation}
 \mathcal L_{A^\vee}
  =R^1f_{\text{ét},*}\FF_p
  \simeq\underline{\Hom}_{\FF_p}(Q,\FF_p).
 \label{eq:ch04-ordinary-unit-local-systems}
\end{equation}
Thus
\[
 \operatorname{Lie}(A^\vee/S)
    \simeq\mathcal L_{A^\vee}\otimes_{\FF_p}\OO_S,
 \qquad
 \operatorname{Lie}(A/S)
    \simeq\mathcal L_A\otimes_{\FF_p}\OO_S,
\]
where \(\mathcal L_A\) is obtained from the étale
\(p\)-torsion quotient of \(A^\vee\) in the same way.
The decomposition in
Theorem~\ref{thm:ch04-relative-ordinary-splitting} consequently
has canonical stratifications on both summands, compatible
with the relative \(F,V\) operations.
\end{proposition}

\begin{proof}
Push forward the étale Artin--Schreier sequence
\(0\to\FF_p\to\OO_A\xrightarrow{x^p-x}\OO_A\to0\).
Since \(f_*\OO_A=\OO_S\) universally and
\(x^p-x\) is surjective as an étale sheaf on \(S\),
one obtains
\[
 R^1f_{\text{ét},*}\FF_p
    =\ker(F-1:\mathcal E\to\mathcal E).
\]
On the ordinary locus this is the local system of
Lemma~\ref{lem:ch04-relative-unit-f}.

Here is the character identification, with the variance
specified.  A relative \(\FF_p\)-torsor on \(A\) can be
rigidified along the zero section after an étale cover of
\(S\).  The map \([p]^*\) is zero on \(R^1f_*\OO_A\):
degree-one coherent cohomology is primitive, so pullback
by \([p]\) is multiplication by \(p\).
The displayed injection implies that \([p]^*\) is zero
on the relative torsor sheaf as well.  Thus the torsor
becomes trivial along the fppf cover \([p]:A\to A\).
Its trivialization normalized at zero is unique, because a
map from an abelian scheme to the constant finite étale
group \(\FF_p\) is constant on its geometrically connected
fibers.  The descent function on
\(A\times_{[p],A}A=A\times_S A[p]\) is therefore a
function on \(A[p]\); the cocycle condition makes it a
character \(A[p]\to\FF_p\).  Conversely pushing out the
\(A[p]\)-torsor \([p]:A\to A\) by such a character
gives the rigidified \(\FF_p\)-torsor.  The two operations
are inverse and descend from the chosen cover of \(S\).
A character kills the radicial kernel, so it factors uniquely
through \(Q\).  This proves
\eqref{eq:ch04-ordinary-unit-local-systems}.

The construction for the dual abelian scheme gives the
second tangent formula.  Taking its dual gives the unit
description of \(\omega_A\), and
\(\mathcal C\simeq\mathcal E\) gives that of the other
summand.  On \(\mathcal C\), relative Frobenius is the
unit operation.  It kills the Frobenius pullback of
\(\omega_A\), since it kills relative differentials.
Verschiebung kills \(\mathcal C\), because
\(V^*F^*=[p]^*=0\) on degree-one de Rham cohomology.
On \(\omega_A\), its pullback is the dual of the
Hasse--Witt map for \(A^\vee\): the transpose identity
\(F_{A^\vee}^\vee=V_A\) and the Picard tangent
identification give exactly this assertion
\citep[Prop.~2.1 and Cor.~2.2, p.~79]{TomeAOda1969}.
It is invertible on the ordinary locus.  In local fixed
bases these maps are constant, with the indicated relative
Frobenius twists.  The canonical stratifications from the
lemma are therefore compatible with both operations.
\end{proof}

These are the stratifications constructed from the unit local
systems.  They are canonical for the ordinary \(F,V\)-module
data and preserve the displayed Hodge decomposition.  No
identification with the Gauss--Manin or crystalline
stratification is asserted.  In a nonisotrivial ordinary family,
the Hodge subbundle need not be horizontal for the Gauss--Manin
connection; its failure of horizontality is measured by the
Kodaira--Spencer map
\citep[Th.~3.5(2), p.~186]{TomeAKatz1970}.

\subsection{Two explicit rational-point controls}

\begin{example}[An ordinary curve with no rational five-torsion]
\label{ex:ch04-rational-five-torsion}
Over \(\FF_5\), let \(E:y^2=x^3-x\), with its point at
infinity.  The affine equation is smooth: a singular point
would require \(y=0\), \(x\in\{0,1,-1\}\), and
\(3x^2-1=0\), which never occur together.  The projective
point at infinity is smooth.  Thus it is an elliptic curve.
The numbers of affine solutions over \(x=0,1,2,3,4\) are
\(1,1,2,2,1\), respectively.  Consequently
\(\#E(\FF_5)=8\), and \(E[5](\FF_5)\) contains only
the identity.

Nevertheless the curve is ordinary.  For
\(\omega=\dd x/y\), write
\[
 \omega=\frac{(x^3-x)^2}{y^5}\,\dd x
        =\frac{x^6-2x^4+x^2}{y^5}\,\dd x.
\]
The Cartier coefficient rule, proved in
Chapter~\ref{sec:cartier-trace-pairing} and used in
\eqref{eq:ch03-ct-elliptic-cartier}, selects the exponent
\(4\) modulo \(5\).  It gives
\(C\omega=(-2)^{1/5}\omega=3\omega\).
Under Oda's comparison, Cartier is the \(V\)-operation on
the Hodge line.  Its nonzero value implies \(H\ne\ker V=C\)
and hence ordinarity by
Proposition~\ref{prop:ch04-height-two-positions}.  This curve
has a one-dimensional unit bundle, although
\(\FF_5\otimes_{\FF_5}E[5](\FF_5)\) is zero.
The relative sheaf or the geometric points with descent
data, as in \eqref{eq:ch04-ordinary-unit-local-systems},
recover that bundle.
\end{example}

\begin{example}[The characteristic-two control]
\label{ex:ch04-rational-two-torsion-control}
A one-dimensional geometric \(\FF_2\)-space has no
nontrivial linear automorphism.  Thus an ordinary height-two
object over a perfect field of characteristic two has its
unique nonzero geometric \(2\)-torsion point rational.
The preceding rank-one rational-point counterexample cannot
be copied at \(p=2\).

Instead take the étale height-two lattice over \(\FF_2\)
with
\[
 \widehat A=\begin{pmatrix}0&-1\\1&-1\end{pmatrix},
 \qquad F=\widehat A\sigma,
 \qquad V=2\widehat A^{-1}\sigma^{-1}.
\]
Here \(\widehat A^3=I\) and \(FV=VF=2\).
Modulo \(2\) the matrix is
\(A=\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)\),
and \(A-I\) is invertible.  There is no nonzero rational
fixed vector or rational compatible functional.  Over an
algebraic closure, Lemma~\ref{lem:ch04-unit-f-fixed-vectors}
and Theorem~\ref{thm:ch04-geometric-p-torsion} give four
geometric points.  Already over
\(\FF_8=\FF_2[t]/(t^3+t+1)\), the fixed equations
\[
 (y^2,x^2+y^2)=(x,y)
\]
have four solutions, whereas over \(\FF_2\) only
\((0,0)\) occurs.  The compatible-functional equations
\((y,x+y)=(x^2,y^2)\) have the same counts.
Adding the Cartier dual gives an ordinary self-dual
height-four, dimension-two example if positive dimension
is desired.
\end{example}

Finally, an incorrect adjoint can be hidden by computations
only over the prime field.  The expression
\(\ell\mapsto[x\mapsto\sigma(\ell(Fx))]\), without
exchanging \(F\) and \(V\), sends a scalar \(a\) in
the argument to \(\sigma^2(a)\).  Over \(\FF_{p^3}\)
choose \(a\) with \(a^{p^2}\ne a\).  The proposed
functional is then not linear, including at \(p=2\).
This directly detects the missing semilinear adjoint in
\eqref{eq:ch04-integral-adjoints}.

%% file: chapters/ch04_geometric_bounds.tex
\section[The Hasse determinant and the proper bound]{The Hasse determinant and the first proper de Rham bound}
\label{sec:ch04-geometric-bounds}

\subsection{A determinant detects the ordinary locus}
\sourceplace{9}{18, 21--22}

Let $A/S$ be an abelian scheme of relative dimension $g$ in
characteristic $p$. Put $t_A=\Lie(A/S)$ and
$\lambda_A=(\det t_A)^\vee$. The manuscript calls this determinant
line $\omega_A$; $\lambda_A$ distinguishes it here from the full
Hodge space in the preceding section. The restricted $p$-operation on the
abelian Lie algebra has linearization
$\pi:t_A^{(p)}\to t_A$. On each geometric fiber it is the differential of Verschiebung,
$\dd V_A$, with its Frobenius twist. The differential
of relative Frobenius is zero. The restricted-power and
Verschiebung comparison used here was made explicitly in
Proposition~\ref{prop:ch04-restricted-hodge} and its second proof.

\begin{proposition}[The Hasse determinant]
\label{prop:ch04-hasse-determinant}
The determinant of $\pi$ defines a canonical section
\[
 \operatorname{Ha}_A=\det(\pi)
 \ \in\Gamma\bigl(S,\lambda_A^{\otimes(p-1)}\bigr).
\]
Its nonvanishing locus is exactly the locus of ordinary geometric
fibers of $A/S$. On that open it is the nowhere-zero section of
the $(p-1)$st power of the determinant line supplied by the
invertible restricted $p$-operation.
\end{proposition}

\resultstatus{Historical construction, with the linearization and the
locus assertion made explicit. This is a set-theoretic assertion about
the zero locus. No multiplicity or reducedness of a divisor is asserted.}

\begin{proof}
There is a canonical identification
$\det(t_A^{(p)})=(\det t_A)^{\otimes p}$. Thus
\[
 \det\pi\in
 \Hom\bigl((\det t_A)^{\otimes p},\det t_A\bigr)
 =\lambda_A^{\otimes(p-1)},
\]
independent of a choice of basis. A determinant is nonzero at a
geometric point exactly when $\dd V_A$ on that fiber is invertible.
For an isogeny between smooth group varieties this is equivalent
to the kernel being \emph{étale}: its tangent space is the
kernel of the differential, and translation reduces the
unramifiedness test to the identity.

Over an algebraically closed field, relative Frobenius has degree
$p^g$ and is radicial; Verschiebung also has degree $p^g$, and
$[p]=VF$. The restriction of $F$ maps $A[p]$ onto $\ker V$
with radicial kernel, hence bijectively on geometric points.
Therefore $\ker V$ is \emph{étale} exactly when
$\#A[p](\bar k)=p^g$, which is the ordinary condition.
Finally, on the ordinary open the displayed determinant map is
invertible, and its section is precisely the section obtained from
that invertible map. This proves all assertions.
\end{proof}

The separate claim on scan~22 compares the determinant lines and
Hasse sections of $A$ and $A^\vee$. That comparison belongs to Chapter~9;
equality of their ranks alone does not establish it.

\subsection{Proper smooth schemes and a precise torsion term}
\sourceplace{7}{23--24}

Here $H^1_{\mathrm{dR}}(X/k)$ means the hypercohomology of the
ordinary algebraic de Rham complex of a smooth scheme. For a
smooth proper $X/k$ over a perfect field, the reduced identity
component
$P=\Pic^0_{X/k,\mathrm{red}}$ is an abelian variety. In the
formula below $\dim P$ is its dimension, not the dimension of
the tangent space of a possibly nonreduced Picard scheme.

\begin{theorem}[The first-degree defect; classical consequences]
\label{thm:ch04-proper-picard-bound}
Let $X$ be smooth and proper over a perfect field $k$ of
characteristic $p$, and let $W=W(k)$. Then
\begin{align}
 \dim_k H^1_{\mathrm{dR}}(X/k)
  &=2\dim P+\dim_k H^2_{\mathrm{cris}}(X/W)[p],
       \label{eq:ch04-picard-torsion-defect}\\
 \dim_k H^1_{\mathrm{dR}}(X/k)&\geq2\dim P.
       \label{eq:ch04-picard-bound}
\end{align}
Equality holds if and only if $H^2_{\mathrm{cris}}(X/W)$ is
torsion-free. Neither projectivity nor liftability is imposed.
\end{theorem}

\resultstatus{Known and cited. The exact inputs are Illusie's perfect
complex and base-change theorem, degree-one Albanese comparison, and
universal-coefficient sequence. The displayed dimension calculation is
their direct consequence. It supplies a precise version of the
manuscript's tentative torsion explanation; it is not attributed to the
manuscript as an already established formula.}

\begin{proof}[Derivation from the classical inputs]
For smooth proper $X$ over a perfect field, crystalline cohomology
is represented by a perfect $W$-complex whose derived reduction
modulo $p$ computes de Rham cohomology. This is Illusie,
II, Theorem~2.7 and Scholie~2.8, p.~610, in the scope fixed at
the beginning of II, \S2, p.~607
\citep{TomeACh04Illusie1979Bounds}. The cohomology sequence of
derived reduction gives
\[
 0\longrightarrow H^1_{\mathrm{cris}}(X/W)/p
 \longrightarrow H^1_{\mathrm{dR}}(X/k)
 \longrightarrow H^2_{\mathrm{cris}}(X/W)[p]
 \longrightarrow0.
\]
This is the degree-one case of the universal-coefficient sequence
II, (4.9.1), p.~623; that exact sequence does not require the
torsion-free hypotheses of the corollary in whose proof it is used.

By II, Proposition~3.11 and Remark~3.11.2, pp.~618--619,
$H^1_{\mathrm{cris}}(X/W)$ is finite free of rank
$2\dim P$: for geometrically connected $X$ with a rational point,
an Albanese map identifies it with the degree-one crystalline
cohomology of the Albanese variety.
To remove these auxiliary conditions, choose a finite separable
extension $k'/k$ over which the finitely many geometric connected
components are defined and each has a rational point. Put
$W'=W(k')$, a finite étale and faithfully flat $W$-algebra.
The crystalline base-change isomorphism of II, (1.3.4),
Theorem~1.4 and Remark~1.5(a), pp.~605--607, together with
II, Theorem~2.7 and Scholie~2.8, gives
\[
 H^i_{\mathrm{cris}}(X/W)\otimes_W W'
 \simeq H^i_{\mathrm{cris}}(X_{k'}/W').
\]
Flatness also identifies
\[
 H^2_{\mathrm{cris}}(X/W)[p]\otimes_k k'
 \simeq H^2_{\mathrm{cris}}(X_{k'}/W')[p].
\]
De Rham cohomology commutes with the field extension, and the
reduced connected Picard variety does so as well. On the finite
disjoint union over $k'$, cohomology is the direct sum of that of
the components and the connected Picard variety is their product.
Applying the pointed connected comparison to each component and
descending along $W'/W$ proves the freeness and rank assertion
over $k$ and preserves the dimension of the torsion term.
Taking dimensions in the exact sequence proves
\eqref{eq:ch04-picard-torsion-defect}. A finite module over the
discrete valuation ring $W$ has nonzero torsion exactly when its
submodule annihilated by $p$ is nonzero. This gives the equality
criterion.
\end{proof}

There is also a finite-group route to the inequality alone. Oda,
Corollary~5.12, p.~131, embeds the \emph{dual} Dieudonn\'e module
of $\Pic_{X/k}[p]$ into $H^1_{\mathrm{dR}}(X/k)$ for smooth
proper $X$ over a perfect field with a rational point
\citep{TomeAOda1969}. After a finite separable base extension that
hypothesis is available, component by component. The subgroup $P[p]$ has order
$p^{2\dim P}$, so the dimension of the module in Oda's
injection is at least $2\dim P$. This argument uses the full
$p$-torsion of the Picard scheme, including the possible torsion
components, rather than only its reduced identity component.

\begin{example}[Strictness in characteristic two]
\label{ex:ch04-enriques-strictness}
For an Enriques surface over an algebraically closed field of
characteristic two,
\[
 \dim\Pic^0_{X/k,\mathrm{red}}=0,
 \qquad H^1_{\mathrm{dR}}(X/k)\simeq k.
\]
Thus \eqref{eq:ch04-picard-bound} is strict. These values and
$H^2_{\mathrm{cris}}(X/W)\simeq W^{10}\oplus k$ are the
classical calculations in Illusie, II, \S7.3.1,
Corollary~7.3.4 and Proposition~7.3.5, pp.~654--656
\citep{TomeACh04Illusie1979Bounds}. They agree with the
one-dimensional torsion term in
\eqref{eq:ch04-picard-torsion-defect}. Even a classical Enriques
surface in characteristic two has this defect while its identity
Picard scheme is reduced; the defect is not equivalent to
nonreducedness of that identity component.
\end{example}

The compound source row also discusses nonproper schemes and
degree-zero closed functions; those parts belong to
Chapter~3. Its assertion about characteristic-$p$
traces recovering fixed-point counts only modulo $p$ belongs to
Chapter~7, subject to the hypotheses of a valid
Lefschetz formula. None of these other components is inferred
from the proper bound proved here.

%% file: chapters/ch04_colie_complex.tex
\section[The co-Lie complex]{The co-Lie complex and the classical Dieudonn\'e module}
\label{sec:ch04-colie-complex}
\sourceplace{129}{94}

The cotangent question requires three different objects: a classical
Dieudonn\'e module, its crystalline realization, and a two-term de Rham
complex. Their relation involves both a Frobenius twist and a shift.
We specify these conventions before taking any derived tensor product.
Throughout this section $k$ is a perfect field of characteristic $p$,
$W=W(k)$, and $\sigma$ is Witt Frobenius. Put
\[
 D=W\langle F,V\rangle/
 (FV=VF=p,\ Fa=\sigma(a)F,\ Va=\sigma^{-1}(a)V).
\]
The classical module $M(G)$ is a \emph{left} $D$-module, with the
classical covector normalization. For a $p$-divisible group $H$ it
satisfies
\begin{equation}
 M(H)/FM(H)\simeq\omega_H.
 \label{eq:ch04-classical-cotangent}
\end{equation}
This is the cotangent normalization in Fontaine, III, Proposition~4.3,
pp.~146--147, together with the $p$-divisible specialization in
III, \S6 \citep{TomeACh04Fontaine1977}. The proposition identifies the
last covector coordinate modulo the square of the augmentation ideal;
its kernel is exactly $FM$. The \emph{étale} summand has zero
cotangent space and invertible $F$, so the same formula includes that
summand. The notation $M$ in this section does not silently identify
this normalization with the Oda module used in the degree-one
comparison above.

For a $W$-module $N$, write
\[
 \sigma^*N=W\otimes_{\sigma,W}N,
 \qquad w\sigma(a)\otimes n=w\otimes an.
\]
The additive map $w\otimes n\mapsto\sigma^{-1}(w)n$ identifies
$\sigma^*N$ with $N$ bearing the scalar action
$a\cdot n=\sigma^{-1}(a)n$. We use cohomological grading:
$C[r]^i=C^{i+r}$. Thus $N[1]$ is in degree $-1$ and $N[-1]$
is in degree $1$.

The crystalline realization will be denoted $P(G)$. The classical
comparison is
\begin{equation}
 P(G)\simeq\sigma^*M(G).
 \label{eq:ch04-crystalline-twist}
\end{equation}
For finite groups, the exact statement is Mondal, Theorem~3.8,
using the covector definition in Definition~3.4 and explicitly citing
BBM~II, Theorem~4.2.14 \citep{TomeACh04Mondal2021}.
For $p$-divisible groups, Ansch\"utz--Le Bras, Proposition~4.51 and
its proof, give the corresponding classical, crystalline and
prismatic comparison \citep{TomeACh04AnschutzLeBras2023}.
These are classical inputs. Here the BBM statement is used through these
two publications.

\subsection{The right quotient and its scalar structure}

Set $Q=D/FD$, where $FD$ is a \emph{right} ideal. Left multiplication
by $W$ preserves this ideal because $aF=F\sigma^{-1}(a)$.
Moreover $p=FV$ belongs to $FD$. Hence $Q$ is naturally a
$(k,D)$-bimodule.

\begin{lemma}[A twisted right-module resolution]
\label{lem:ch04-colie-right-resolution}
Left multiplication by $F$ is injective on $D$. As a right
$D$-module, $Q$ has the free resolution
\[
 [D\xrightarrow{\,L_F\,}D]_{[-1,0]},\qquad L_F(d)=Fd.
\]
With its left $W$-structure retained, this resolution is
\begin{equation}
 [\,{}_{\sigma^{-1}}D\xrightarrow{\,L_F\,}D\,]_{[-1,0]}.
 \label{eq:ch04-colie-bimodule-resolution}
\end{equation}
For every left $D$-module $M$, the underlying $W$-complex of
$Q\otimes_D^{\mathbf L}M$ is therefore
\begin{equation}
 [\sigma^*M\xrightarrow{\,F_{\mathrm{lin}}\,}M]_{[-1,0]},
 \qquad F_{\mathrm{lin}}(w\otimes m)=wF(m).
 \label{eq:ch04-colie-linearized-F}
\end{equation}
\end{lemma}

\begin{proof}
The usual normal form of $D$ is
\[
 W\oplus\bigoplus_{i\geq1}WF^i
   \oplus\bigoplus_{j\geq1}WV^j.
\]
It embeds in $W[1/p][T,T^{-1};\sigma]$ by $F=T$ and
$V=pT^{-1}$: distinct exponents of $T$ are independent, and
the coefficients of the negative exponents are multiplied by
nonzero powers of $p$. In this ring multiplication by $T$ is
injective. This proves injectivity of $L_F$ and exactness of the
right-module resolution. It is right linear since
$F(dd')=(Fd)d'$.

The source action in \eqref{eq:ch04-colie-bimodule-resolution}
is forced by
$F\sigma^{-1}(a)d=aFd$. After tensoring over $D$, the source is
the additive group of $M$ with this same twisted action,
canonically $\sigma^*M$. The displayed formula for
$F_{\mathrm{lin}}$ respects the tensor relation because $F$
is $\sigma$-semilinear. This proves the claimed model.
\end{proof}

The intrinsic tensor product is an object of $D(k)$ because
$Q$ is a $(k,D)$-bimodule. The individual terms in
\eqref{eq:ch04-colie-linearized-F} need not be $k$-vector spaces:
a module with higher $p$-power torsion is still a $W$-module in
those terms. The formula describes restriction to $D(W)$, with
its additional $k$-structure supplied by the intrinsic tensor
product. It does not obtain a literal complex of $k$-vector
spaces merely from the fact that its cohomology is killed by $p$.

For a $p$-divisible group $H$, $M(H)$ is finite free over $W$.
Since $VF=p$, the equation $Fm=0$ implies $pm=0$ and then
$m=0$. Consequently the higher derived tensor groups vanish and
\begin{equation}
 Q\otimes_D^{\mathbf L}M(H)
 \simeq M(H)/FM(H)\simeq\omega_H[0].
 \label{eq:ch04-colie-acyclic-bt}
\end{equation}
Only this acyclicity is needed; $M(H)$ is not asserted to be
projective as a $D$-module.

\subsection{The two perfect-field formulas}

For a finite commutative group scheme $G/k$, its co-Lie complex
is $\ell_G=\mathbf L e_G^*L_{G/k}$. Raynaud's abelian-embedding
theorem gives an isogeny presentation
\begin{equation}
 0\longrightarrow G\longrightarrow A\xrightarrow{f}B
 \longrightarrow0
 \label{eq:ch04-colie-isogeny}
\end{equation}
with $A,B$ abelian varieties. The all-scheme statement is recalled
in Ansch\"utz--Le Bras, Theorem~4.65, citing BBM~II,
Theorem~3.1.1 \citep{TomeACh04AnschutzLeBras2023}; over a field
its Zariski-local qualification already gives a presentation over
that field. Define, for this presentation,
\[
 \Delta_k(G)=
 [H^1_{\mathrm{dR}}(B/k)\xrightarrow{f^*}
   H^1_{\mathrm{dR}}(A/k)]_{[0,1]}.
\]
The following formula also proves independence of the chosen
presentation over a perfect field. The construction over arbitrary
bases and its Hodge triangle have their separate treatment in
Chapter~5.

\begin{proposition}[Co-Lie and de Rham realizations]
\label{prop:ch04-colie-dieudonne}
Let $G/k$ be finite, commutative, and of $p$-power order. With
the conventions above there are natural isomorphisms
\begin{align}
 \ell_G&\simeq Q\otimes_D^{\mathbf L}M(G),
       \label{eq:ch04-colie-dieudonne}\\
 \Delta_k(G)&\simeq
   \bigl(\sigma^*M(G)\otimes_W^{\mathbf L}k\bigr)[-1].
       \label{eq:ch04-delta-dieudonne}
\end{align}
In particular,
\begin{align*}
 H^0(\ell_G)&=M(G)/FM(G),\\
 H^{-1}(\ell_G)&=\ker(F_{\mathrm{lin}}:\sigma^*M(G)\to M(G)),\\
 H^0(\Delta_k(G))&=P(G)[p],\qquad
 H^1(\Delta_k(G))=P(G)/pP(G).
\end{align*}
The first complex has amplitude $[-1,0]$ and the second has
amplitude $[0,1]$.
\end{proposition}

\resultstatus{The argument is the source's own. Classical inputs are the exact Dieudonn\'e
equivalence, the cotangent normalization, the crystalline comparison,
and the abelian presentation theorem, with the cited scopes. The
right-module structure, scalar twist and shift are checked explicitly.}

\begin{proof}
Write $M_A=M(A[p^\infty])$ and $M_B=M(B[p^\infty])$.
The exact contravariant classical equivalence gives
\begin{equation}
 0\longrightarrow M_B\xrightarrow{M(f)}M_A
 \longrightarrow M(G)\longrightarrow0.
 \label{eq:ch04-colie-module-resolution}
\end{equation}
Its exactness and the finite-free $W$ property are the classical
theorems recalled in Mondal, Theorems~3.5 and~3.20
\citep{TomeACh04Mondal2021}. Apply
$Q\otimes_D^{\mathbf L}-$ to this sequence. By
\eqref{eq:ch04-colie-acyclic-bt}, the first two derived tensor
products are $\omega_B$ and $\omega_A$ in degree zero.
Their cone is
\[
 Q\otimes_D^{\mathbf L}M(G)
 \simeq[\omega_B\xrightarrow{f^*}\omega_A]_{[-1,0]}.
\]
The square defining $G$ as the fiber of $f$ over the identity
of $B$ is Tor independent because $f$ is flat. Cotangent base
change followed by transitivity for the smooth varieties $A,B$
identifies this last complex with $\ell_G$. This proves
\eqref{eq:ch04-colie-dieudonne} in $D(k)$.

Set $P_A=H^1_{\mathrm{cris}}(A/W)$ and similarly for $B$.
Using \eqref{eq:ch04-crystalline-twist}, the twist of
\eqref{eq:ch04-colie-module-resolution} is
\[
 0\longrightarrow P_B\longrightarrow P_A
 \longrightarrow P(G)\longrightarrow0.
\]
Both $P_B$ and $P_A$ are free over $W$. Their complex in
degrees $-1,0$ is a free $W$-resolution of $P(G)$.
Derived reduction modulo $p$ therefore gives
\[
 P(G)\otimes_W^{\mathbf L}k
 \simeq[P_B/pP_B\longrightarrow P_A/pP_A]_{[-1,0]}.
\]
The crystalline--de Rham comparison for abelian varieties
identifies the reductions with their degree-one de Rham
cohomology, functorially in $f$. It is a case of the comparison
and degree-one results of Illusie, II, Theorem~2.7,
Scholie~2.8 and Remark~3.11.2
\citep{TomeACh04Illusie1979Bounds}. Shifting by $[-1]$ puts the
terms in degrees $0,1$, as in the definition of $\Delta_k(G)$.
The conventional sign in the shifted differential is removed
by the degreewise sign isomorphism. This proves
\eqref{eq:ch04-delta-dieudonne}.

Both identifications respect changes of presentation.
Two embeddings of $G$ have the common
diagonal embedding in the product of their abelian varieties;
the projections induce maps of the isogeny sequences and their
module resolutions. They induce the identity on $M(G)$ and on
$P(G)$, so their derived comparisons are isomorphisms. A map of
finite groups is treated by its graph embedding in a product.
Two extensions between fixed presentations differ by a map
factoring through $B=A/G$; pullback by this factor supplies the
chain homotopy on the two-term cohomology complexes. Products
of three presentations make the comparisons compatible with
composition. Thus the formulas are natural, rather than only
abstract isomorphisms of complexes with the same dimensions.

The cohomology formulas for $\ell_G$ now follow from
Lemma~\ref{lem:ch04-colie-right-resolution}. For $\Delta_k(G)$,
resolve $k$ over $W$ by $[W\xrightarrow{p}W]_{[-1,0]}$.
The kernel and cokernel of multiplication by $p$ on $P(G)$
occur in degrees $-1,0$ before shifting, hence in degrees
$0,1$ afterwards. This proves the remaining assertions.
\end{proof}

\subsection{Two checks that retain the normalization}

The $W$-linear Verschiebung is
\[
 V_{\mathrm{lin}}:M\longrightarrow\sigma^*M,
 \qquad m\longmapsto1\otimes V(m).
\]
The tensor relation and the $\sigma^{-1}$-semilinearity of $V$
make this map linear, and
$F_{\mathrm{lin}}V_{\mathrm{lin}}=p=
V_{\mathrm{lin}}F_{\mathrm{lin}}$.
For the free module of a $p$-divisible group, $V_{\mathrm{lin}}$
is injective and induces
\[
 M/FM\lhook\joinrel\longrightarrow\sigma^*M/p\sigma^*M.
\]
Indeed $p\sigma^*M\subset V_{\mathrm{lin}}M$; if
$V_{\mathrm{lin}}m=pt$, then
$V_{\mathrm{lin}}m=V_{\mathrm{lin}}F_{\mathrm{lin}}t$,
so injectivity gives $m=F_{\mathrm{lin}}t$.
This realizes the cotangent space inside the reduction of
the correctly twisted crystalline module.

There is a second, finite, functorial check. On $\alpha_p$, the
endomorphism $t\mapsto at$ acts by $a$ on invariant
differentials, hence on $M(\alpha_p)=k$. On
$\sigma^*M(\alpha_p)$ it acts by $a^p$, since
$1\otimes am=a^p\otimes m$. The direct cotangent presentation
\[
 \ell_{\alpha_p}=
 [k\cdot(t^p)\xrightarrow0 k\cdot\dd t]_{[-1,0]}
\]
has exactly these weights in degrees $-1,0$. Over a perfect
field containing an $a$ with $a^p\ne a$, replacing the twisted
source by an untwisted copy of $M$ fails this naturality check.

\subsection{Why the de Rham complex cannot replace the module}

\begin{counterexample}[A derived substitution fails]
\label{cex:ch04-delta-not-module}
Even after providing $\Delta_k(G)$ with the natural derived
$D$-action in the test below, the proposed replacement
\[
 \ell_G\simeq Q\otimes_D^{\mathbf L}\Delta_k(G)
\]
is false. It already fails for $G=\alpha_2$ over $\FF_2$.
\end{counterexample}

\begin{proof}
Take $k=\FF_2$, $W=\ZZ_2$, and $M(G)=k$ with $F=V=0$.
Here $\sigma=1$. The equation $t^2=0$ gives
\[
 \ell_G=[k\cdot(t^2)\xrightarrow0 k\cdot\dd t]_{[-1,0]}
       \simeq k[1]\oplus k[0].
\]
By \eqref{eq:ch04-delta-dieudonne},
\[
 \Delta_k(G)=(k\otimes_{\ZZ_2}^{\mathbf L}k)[-1]
       \simeq k[0]\oplus k[-1].
\]
An $\OO$-perfect complex alone does not specify a left
$D$-action. In this example grant the natural action obtained
by derived reduction of $M=k$. Resolving $k$ over $\ZZ_2$
by multiplication by $2$ gives the last direct sum as a
derived $D$-module with $F=V=0$ on both terms. The coefficients
are central because $\sigma=1$.

The right resolution in
Lemma~\ref{lem:ch04-colie-right-resolution} gives
$Q\otimes_D^{\mathbf L}k\simeq k[1]\oplus k[0]$.
Consequently
\[
 Q\otimes_D^{\mathbf L}\Delta_k(G)
 \simeq k[1]\oplus k[0]^{\oplus2}\oplus k[-1].
\]
Its cohomology dimensions in degrees $(-1,0,1)$ are
$(1,2,1)$, whereas those of $\ell_G$ are $(1,1,0)$.
The nonzero degree-one cohomology alone prevents an
isomorphism. This proves the counterexample with the module
action and the grading specified.
\end{proof}

\resultstatus{This counterexample refutes the stated replacement of $M$ by $\Delta$.
Scan~94 displays $M$, with an
uncertain superscript; this calculation does not refute that
literal formula or resolve the handwritten superscript. The
general-base existence and Hodge triangle for $\Delta$ are
separate assertions, retained in Chapter~5.}

As elementary boundary checks, the classical modules of
$\mu_p$, $\ZZ/p$, and $\alpha_p$ are respectively $k$ with
$(F,V)=(0,\sigma^{-1})$, $(\sigma,0)$, and $(0,0)$.
The co-Lie formula gives a zero-differential complex in degrees
$-1,0$ for the first and third, and an acyclic complex for
the \emph{étale} middle group. In all three cases $\Delta$
has one-dimensional cohomology in degrees $0$ and $1$;
these dimensions do not determine the maps in its Hodge
triangle.

%% file: chapters/ch04_enriched_colie.tex
\section{Height-one co-Lie data}
\label{sec:ch04-enriched-colie}
\sourceplace{8}{2, 4, 5, 6, 8, 10, 12, 13, 14, 16, 18, 20, 22}

The height-one question in these leaves has two distinct mathematical
parts.  One is the fully faithful functor displayed on leaf~018.  The
other is its comparison with the actual derived co-Lie and crystalline
objects of a group.  We give a precise filtered interpretation of the
displayed functor, prove its full faithfulness, and then identify the
parts of the genuine comparison that follow over an arbitrary base.
The remaining compatibility is stated explicitly at the end.

Throughout, \(S\) is a scheme of characteristic \(p\).  All groups in
this section are commutative and finite locally free.  Put

\[
 B=\omega_{G/S},\qquad L=\Lie(G)=B^\vee,
 \qquad A=F_S^*B.
\]

For a group of height at most one, the restricted power is an
\(\OO_S\)-linear map \(\rho:F_S^*L\to L\).  Its dual is

\begin{equation}
\label{eq:ch04-ec-restricted-pair}
 v=\rho^\vee:B\longrightarrow A.
\end{equation}

Theorem~\ref{thm:ch04-height-one-correspondence} identifies height-one
groups contravariantly with such pairs \((B,v)\).  In particular this
use of the ordinary restricted-Lie theorem is explicit; it does not
identify an additional derived category by itself.

\subsection{The displayed filtered object}

Let \(D(S)\) denote the stable derived category of \(\OO_S\)-modules,
and use its stable enhancement when forming an arrow category.  All
objects below are perfect.  Define

\[
 \operatorname{Ar}(S)=h\operatorname{Fun}([1],D(S)).
\]

A morphism in this category determines a morphism of cofiber diagrams.
It contains the coherence of the first square; it is not an arbitrary
triple of maps between distinguished triangles in \(hD(S)\).

For a pair \((B,v)\), set

\begin{equation}
\label{eq:ch04-ec-display}
 T_0=A[1]\oplus B,\qquad
 T_1=A[1]\oplus A,\qquad
 i_B=(1,v):T_0\longrightarrow T_1.
\end{equation}

Thus \(T_0=[A\xrightarrow{0}B]\) and
\(T_1=[A\xrightarrow{0}A]\) have degrees \(-1,0\).  Their cofiber is

\begin{equation}
\label{eq:ch04-ec-cofiber}
 T_2\simeq[B\xrightarrow{v}A].
\end{equation}

Indeed, the usual cone has terms \(A,A\oplus B,A\) in degrees
\(-2,-1,0\), with maps \(x\mapsto(x,0)\) and
\((a,b)\mapsto v(b)\).  Its projection to the displayed two-term
complex has the contractible identity complex of \(A\) as kernel.

We specify the crystalline comparisons as well.  On the
characteristic-\(p\) crystalline site there is the Frobenius morphism
of ringed topoi \(\Phi\) used in
\citet[(4.3.4), pp.~191--193]{TomeACh04BBM1982}.  On a divided-power
thickening \(U\hookrightarrow T\) in characteristic \(p\), it sends
\(\bar a\) to \(a^p\).  This is independent of the lift because every
element \(j\) of the divided-power ideal satisfies
\(j^p=p!\gamma_p(j)=0\).  If \(\varepsilon^*\) denotes evaluation at
the trivial thickening, then

\[
 \varepsilon^*\Phi^*B=F_S^*B=A.
\]

Put \(M_B=\Phi^*B\), with \(F_{M_B}=0\) and
\(V_{M_B}=\Phi^*v:M_B\to M_B^\sigma\), where
\(M_B^\sigma\simeq\Phi^*F_S^*B\).  Pullback of
\eqref{eq:ch04-ec-display} supplies the canonical comparison

\[
 \alpha_B:\Phi^*i_B\simeq i_{M_B},\qquad
 \beta_B:T_1\simeq\varepsilon^*(M_B[1]\oplus M_B).
\]

Here pullback on perfect complexes is derived pullback; on the
displayed vector bundles it is ordinary pullback.

\begin{definition}[A precise category for the displayed construction]
\label{def:ch04-ec-displayed-category}
Let \(Q(B,v)=(M_B,F_{M_B},V_{M_B},i_B,\alpha_B,\beta_B)\).
A morphism \(Q(B,v)\to Q(B',v')\) is a pair \((u,w)\), where \(u\)
is a map of crystals compatible with \(F,V\), and \(w:i_B\to i_{B'}\)
is a morphism in \(\operatorname{Ar}(S)\).  The two comparison squares
with \(\alpha,\beta\) must commute in the corresponding homotopy
categories.  In particular, if \(b=\varepsilon^*u\), the map on the
middle term is prescribed to be

\[
 w_1=\operatorname{diag}(b,b).
\]

This is an ordinary category: it does not add a choice of a further
higher homotopy to either comparison equality.  Its objects here are
the displayed objects \(Q(B,v)\).
\end{definition}

\begin{lemma}[Maps of the displayed arrow]
\label{lem:ch04-ec-arrow-maps}
For the arrows in \eqref{eq:ch04-ec-display}, a morphism in
\(\operatorname{Ar}(S)\) is determined by its two component maps in
\(hD(S)\).  Its component pairs are exactly the pairs commuting with
the first arrow in \(hD(S)\).
\end{lemma}

\begin{proof}
The mapping-spectrum fiber sequence is

\[
 \operatorname{Map}_{\operatorname{Fun}([1],D(S))}(i_B,i_{B'})
 \longrightarrow
 \operatorname{Map}(T_0,T'_0)\oplus\operatorname{Map}(T_1,T'_1)
 \longrightarrow \operatorname{Map}(T_0,T'_1),
\]

where the last map sends \((x,y)\) to \(i_{B'}x-yi_B\).  The
possible kernel after passing to component maps on \(\pi_0\) is the
cokernel of the preceding map on \(\pi_1\).  In the present case

\[
 \pi_1\operatorname{Map}(T_0,T'_1)=\operatorname{Hom}(B,A').
\]

The map from \(\pi_1\operatorname{Map}(T_0,T'_0)\) is surjective:
it is the identity on this group, through the \(A'[1]\) component of
\(i_{B'}\).  Exactness of the homotopy sequence proves both assertions.
This argument is valid globally on \(S\).
\end{proof}

\begin{theorem}[Full faithfulness of the displayed height-one functor]
\label{thm:ch04-ec-filtered-full-faithfulness}
For every characteristic-\(p\) scheme \(S\),

\begin{equation}
\label{eq:ch04-ec-hom-bijection}
 \operatorname{Hom}(Q(B,v),Q(B',v'))
 \simeq
 \{a:B\to B'\mid v'a=(F_S^*a)v\}.
\end{equation}

Consequently the image category of the displayed objects is
contravariantly equivalent to the category of height-one finite
locally free commutative groups over \(S\).
\end{theorem}

\begin{proof}
Write a general map of first terms as

\[
 w_0=\begin{pmatrix}s&\eta\\0&a\end{pmatrix},
 \qquad
 \eta\in\operatorname{Ext}^1_S(B,A').
\]

The lower left entry vanishes because it is a negative Ext group.
The first square, with \(w_1=\operatorname{diag}(b,b)\), gives

\[
 s=b,\qquad \eta=0,\qquad v'a=bv.
\]

Thus it removes the possible global extension entry.  On degree-zero
cohomology of \(\Phi^*T_0\), the \(\alpha\) square gives
\(u=\Phi^*a\).  The \(\beta\) square then gives
\(b=\varepsilon^*u=F_S^*a\).  These equations imply the right side
of \eqref{eq:ch04-ec-hom-bijection}.

Conversely, such an \(a\) gives \(u=\Phi^*a\) and the componentwise
maps of \eqref{eq:ch04-ec-display}.  They commute with the first
arrow and both comparisons.  Lemma~\ref{lem:ch04-ec-arrow-maps}
gives the unique arrow morphism.  The last assertion now follows
from Theorem~\ref{thm:ch04-height-one-correspondence}.
\end{proof}

The conclusion concerns this explicitly specified image category.
It does not assert essential surjectivity onto all possible enriched
crystalline complexes.  The manuscript's phrase ``true triangles''
and its filtration picture on leaf~022 motivate the cofiber
interpretation; the alternatives marked with question marks on
leaf~016 do not define every possible enhancement of that category.

\begin{definition}[A specified height-one target category]
\label{def:ch04-ec-saturated-category}
Let \(\mathcal E_1(S)\) have objects consisting of a finite locally
free characteristic-\(p\) crystal \(M\), with \(F_M=0\) and
\(V_M:M\to M^\sigma\), together with an arrow \(i:U\to W\).
Require \(U\) to be perfect of Tor amplitude \([-1,0]\) and
\(B=H^0(U)\) to be finite locally free.  The remaining data are
isomorphisms

\[
 \beta:W\simeq\varepsilon^*(M[1]\oplus M),\qquad
 \alpha:\Phi^*i\simeq
 \bigl(M^\sigma[1]\oplus M
          \xrightarrow{(1,V_M)}M^\sigma[1]\oplus M^\sigma\bigr).
\]

The second is an isomorphism in the homotopy category of the stable
arrow category.  Require \(\alpha_1=\Phi^*\beta\) under the canonical
identification of middle terms, and require \(H^{-1}(i)\) to be an
isomorphism.  Morphisms are the pairs of crystal and arrow maps with
the same comparison equalities as in
Definition~\ref{def:ch04-ec-displayed-category}.  In particular this
is the specified ordinary category, without additional choices of
higher homotopies at the comparison equalities.
\end{definition}

\begin{theorem}[Reconstruction and descent in this height-one category]
\label{thm:ch04-ec-saturated-height-one}
The displayed functor \(Q\) is an equivalence from the category of
pairs \((B,v:B\to F_S^*B)\) to \(\mathcal E_1(S)\), compatibly with
base change, for every characteristic-\(p\) scheme \(S\).
Consequently this specified category is an fpqc stack and its
presheaves of morphisms are sheaves.
\end{theorem}

\begin{proof}
Full faithfulness is Theorem~\ref{thm:ch04-ec-filtered-full-faithfulness}.
Let \(X=(M,i:U\to W,\alpha,\beta)\) be an object.  The isomorphism
\(H^{-1}(i)\), followed by \(\beta\), identifies \(H^{-1}(U)\)
with the vector bundle \(\varepsilon^*M\).  Both cohomology sheaves
of \(U\) are therefore vector bundles, so derived pullback by
\(\Phi\) commutes with them.  On degree-zero cohomology, \(\alpha\)
gives an isomorphism

\[
 u:\Phi^*B\xrightarrow{\sim}M.
\]

Put \(A=F_S^*B\), and use \(\varepsilon^*u\) and \(\beta\) to
identify \(W\) with \(A[1]\oplus A\).  Projection onto its first
summand, composed with \(i\), gives \(r:U\to A[1]\).  Let
\(j:A[1]\to U\) be the truncation map, using \(H^{-1}(i)\) for
the identification of its source.  Then \(rj=1\): a map from
\(A[1]\) to itself is an ordinary module map, and this one induces
the identity on \(H^{-1}\).

If \(q:U\to B\) is truncation, the map

\[
 (r,q):U\longrightarrow A[1]\oplus B
\]

is thus an isomorphism on both cohomology sheaves, hence an
equivalence.  This constructs the global splitting from the
specified retraction.  The second component \(U\to A\) of \(i\)
factors uniquely through \(q\), since
\(\operatorname{Hom}(A[1],A)=0\).  Write the resulting map as
\(v:B\to A\).  The arrow is now \((1,v)\).

The first square of \(\alpha\), on degree-zero cohomology, gives

\[
 V_Mu=u^\sigma\Phi^*v.
\]

Thus \(u\) preserves the crystal operators.  The given \(\alpha\)
and the one induced by \(u\) have the same middle component, by
the required compatibility with \(\beta\), and the same
degree-zero map on the first component.  The mapping calculation
of Lemma~\ref{lem:ch04-ec-arrow-maps} applies on the crystalline
ringed topos as well: the first square kills the off-diagonal
\(\operatorname{Ext}^1\) entry, and its identity first summand kills
the possible arrow ambiguity.  The two maps therefore agree.
This proves that the constructed isomorphism \(Q(B,v)\simeq X\)
respects both \(\alpha\) and \(\beta\).

The constructions use only cohomology, the given comparisons and
the induced retraction.  They commute with base change.  A descent
datum consequently becomes a descent datum for a vector bundle
\(B\) and its map \(v\).  Vector bundles and their maps descend
fpqc, and the equation \(v'a=(F_S^*a)v\) is local in that topology.
This proves the assertion about the stack and morphism sheaves
in the declared ordinary category.
\end{proof}

\begin{example}[A control for ordinary triangles]
\label{ex:ch04-ec-triangle-ghost}
Let \(R=\mathbf F_p[e]/(e^2)\), \(A=B=R\), and let \(v\) be
multiplication by \(e\).  In the ordinary triangle of
\eqref{eq:ch04-ec-display}, the zero maps on \(T_0,T_1\), together
with the chain map

\[
 (0,e):[R\xrightarrow{e}R]\longrightarrow[R\xrightarrow{e}R]
\]

on \(T_2\), form a nonzero morphism of ordinary distinguished
triangles in \(hD(R)\).  To check the second square, use the
homotopy \(1:T_1^0\to T_2^{-1}\); the last square is already zero.
The map on \(T_2\) is not null-homotopic: a homotopy \(t\) would
require both \(te=0\) and \(et=e\).  This extra map is absent from
the arrow category of Lemma~\ref{lem:ch04-ec-arrow-maps}.

This example does not test the entire crystalline \(\alpha,
\beta\) data, and is not a counterexample to the theorem.  It
explains why the choice of morphisms matters.
\end{example}

\subsection{The genuine co-Lie complexes over an arbitrary base}

Write \(\ell_G=Le^*L_{G/S}\), where \(e\) is the identity section,
and put \(H=G^D\).  No splitting of \(\ell_G\) is part of this
definition.

\begin{proposition}[A global model for the Cartier-dual term]
\label{prop:ch04-ec-dual-colie}
For \(G\) of height at most one, there is a functorial isomorphism

\begin{equation}
\label{eq:ch04-ec-dual-colie}
 \ell_H^\vee[1]\simeq[B\xrightarrow{v}A].
\end{equation}

It holds over every characteristic-\(p\) base and is compatible
with base change.
\end{proposition}

\begin{proof}
Since \(L\) is abelian, restricted reconstruction gives the canonical
closed immersion

\[
 H=\Spec U_p(L)\hookrightarrow\Spec\operatorname{Sym}(L),
 \qquad U_p(L)=\operatorname{Sym}(L)/(\rho(x)-x^p).
\]

Locally choose a basis \(x_1,\ldots,x_d\).  The defining equations
\(\rho(x_i)-x_i^p\) are a regular sequence over the possibly singular
coefficient ring.  Their leading monomials \(x_i^p\) are monic and
pairwise coprime.  After the first \(j\) equations, the monomials
with exponents less than \(p\) in those \(j\) variables form a basis
over the remaining polynomial variables; the leading term makes
multiplication by the next equation injective.  This also identifies
the conormal generators with \(F_S^*L\).

Pulling the conormal presentation back to the identity gives

\[
 \ell_H\simeq[F_S^*L\xrightarrow{\rho}L]
 \quad\text{in degrees }-1,0.
\]

The derivative of \(x_i^p\) is zero.  With the cochain convention
\(d_{K[1]}=-d_K\), duality followed by shift gives precisely the
positive \(v=\rho^\vee\) in
\eqref{eq:ch04-ec-dual-colie}.  The relation map
\(F_S^*L\to\operatorname{Sym}(L)\) was global, so this is not a
choice of local coordinates glued without its transition data.
\end{proof}

\begin{proposition}[A global model for the actual co-Lie complex]
\label{prop:ch04-ec-global-colie}
Let \(C=U_p(L)^\vee=\OO(G)\), \(I=\ker(C\to\OO_S)\), and let
\(P=\operatorname{Sym}(I)\twoheadrightarrow C\) be the canonical
map.  Write \(J\) for its kernel and \(P_+\) for its augmentation
ideal.  Then

\begin{equation}
\label{eq:ch04-ec-global-colie}
 \ell_G\simeq[J/(P_+J)\longrightarrow I]
\end{equation}

is a canonical two-term model with finite locally free terms.  Its
differential takes a relation to its linear part.
\end{proposition}

\begin{proof}
The unit splits the augmentation of \(C\), so \(I\) is finite locally
free.  Locally the augmented algebra of
\eqref{eq:ch04-height-one-local-algebra} is
\(R[z_1,\ldots,z_d]/(z_1^p,\ldots,z_d^p)\).  Use the nonconstant
restricted monomials as the basis of \(I\).  The kernel of the
polynomial presentation is generated by

\[
 X_\alpha-X_{e_1}^{\alpha_1}\cdots X_{e_d}^{\alpha_d}
 \quad(|\alpha|>1),\qquad X_{e_i}^p\quad(1\leq i\leq d).
\]

First eliminate the variables \(X_\alpha\) with \(|\alpha|>1\).
The remaining equations are the regular sequence \(z_i^p\).
Thus \(J/J^2\) is locally free over \(C\) and the immersion into
the smooth vector bundle \(\Spec P\) is regular.  The conormal
presentation of the cotangent complex, pulled back to the identity,
gives \eqref{eq:ch04-ec-global-colie}.  Here
\(J\subset P_+\), so the pulled-back conormal module is
\(J/(P_+J)\); its \(J^2\) relations are already included in that
denominator.
\end{proof}

This construction recovers the genuine derived object from the
restricted-Lie data on the whole base.  It retains its relation
module and differential.  A replacement by the globally split
complex \([A\xrightarrow{0}B]\) requires a further argument.

\subsection{BBM's crystalline triangle and its affine comparison}

Use the crystalline coefficient sheaves and derived evaluation of
\citet[Def.~3.1.5, p.~116; Prop.~3.2.10, pp.~132--133]
{TomeACh04BBM1982}.  Thus

\[
 \Delta(G)=\tau^{\leq1}R\mathcal Hom_{\rm crys}(G,\OO_{\rm crys}),
 \qquad \mathbb D(G)=\mathcal Ext^1_{\rm crys}(G,\OO_{\rm crys}).
\]

The mixed-characteristic base has its usual divided powers; the
characteristic-\(p\) subsite enters through \(i_{1,\rm CRIS}\).
The coefficient triangle with the divided-power ideal, structure
sheaf, and additive quotient supplies the functorial triangle

\begin{equation}
\label{eq:ch04-ec-bbm-triangle}
 \ell_G\longrightarrow\Delta(G)_S[1]
 \longrightarrow\ell_H^\vee[1]\longrightarrow\ell_G[1].
\end{equation}

In particular \(\mathcal Hom_{\rm crys}(G,\OO)_S\) below is a
crystalline Hom sheaf.  It must not be replaced by the ordinary
fppf sheaf \(\mathcal Hom_S(G,\mathbf G_a)\).

\begin{proposition}[All-base crystalline and Hodge identifications]
\label{prop:ch04-ec-bbm-height-one}
For \(G\) of height at most one,

\begin{equation}
\label{eq:ch04-ec-bbm-crystal}
 \mathbb D(G)\simeq i_{1,\rm CRIS*}\Phi^*B,
 \qquad F=0,\quad V=\Phi^*v.
\end{equation}

In particular \(\mathbb D(G)_S=A\), and its canonical Hodge map
\(B\to\mathbb D(G)_S\) is \(v\).  There is a canonical
identification \(H^{-1}(\ell_G)\simeq A\) under which the first
arrow of \eqref{eq:ch04-ec-bbm-triangle} induces \(1_A\) on
\(H^{-1}\) and \(v\) on \(H^0=B\).
\end{proposition}

\begin{proof}
The crystal is Corollary~4.3.11 of
\citet[p.~201]{TomeACh04BBM1982}.  The compatibility diagram in
Proposition~4.3.10, p.~199, identifies \(V\) with the Frobenius
pullback of the Hodge map.  The discussion in 4.3.12(ii),
pp.~202--203, identifies that Hodge map with Cartier on invariant
differentials, and Cartier there equals the map induced by
\(V_G:G^{(p)}\to G\).  The latter is \(\rho^\vee=v\): on the
primitive generators of \(U_p(L)\), Frobenius sends \(x\) to
\(x^p=\rho(x)\).  Also \(F=0\) by functoriality from \(F_G=0\).

Write \(n_G=H^{-1}(\ell_G)\).  The cohomology sequence of
Proposition~3.2.10 starts

\[
 0\longrightarrow n_G\longrightarrow
 \mathcal Hom_{\rm crys}(G,\OO)_S
 \longrightarrow\Lie(H)\longrightarrow B.
\]

The last map is the canonical
\(\mathcal Hom_S(G,\mathbf G_a)\to B\), which is injective for
height-one \(G\), as 4.3.12(ii) states.  Therefore the first
nonzero map is an isomorphism.  Proposition~4.3.8, p.~196,
identifies the crystalline Hom sheaf with \(\mathbb D(G)\)
by its map denoted there by ``\(p\)''.  Use this identification
and \eqref{eq:ch04-ec-bbm-crystal} to identify \(n_G\) with \(A\).
The asserted maps on cohomology now follow from the same exact
sequence and the Hodge-map computation.
\end{proof}

\begin{proposition}[Comparison of first arrows over an affine base]
\label{prop:ch04-ec-affine-comparison}
If \(S\) is affine, there is a unique isomorphism in
\(\operatorname{Ar}(S)\)

\begin{equation}
\label{eq:ch04-ec-affine-comparison}
 (\ell_G\longrightarrow\Delta(G)_S[1])
 \simeq
 (A[1]\oplus B\xrightarrow{(1,v)}A[1]\oplus A)
\end{equation}

inducing the cohomology identifications of
Proposition~\ref{prop:ch04-ec-bbm-height-one}.  Its cofiber
comparison identifies the third term with \([B\xrightarrow{v}A]\).
\end{proposition}

\begin{proof}
The modules \(A,B\) are finite projective.  The obstruction to
splitting a complex with cohomology \(A\) in degree \(-1\) and
\(B\) in degree zero is in \(\operatorname{Ext}^2(B,A)=0\).
Once the cohomology identifications are fixed, the splitting is
unique in \(hD(S)\), since \(\operatorname{Ext}^1(B,A)=0\).
Apply this to both terms of the first arrow.  There is also no
off-diagonal extension entry in a map between these split
complexes.  Proposition~\ref{prop:ch04-ec-bbm-height-one}
therefore identifies the arrow with \((1,v)\).

There is a lift of the commuting component isomorphisms to a
morphism of arrows.  Its uniqueness follows from exactly the
surjectivity on \(\pi_1\) in
Lemma~\ref{lem:ch04-ec-arrow-maps}.  A morphism of arrows whose
components are equivalences is an equivalence; its cofiber gives
the final assertion.
\end{proof}

This last cofiber identification is the one induced by the arrow
comparison.  Equality with an independently specified identification
of the third term, including all its triangle maps, would require
checking those maps.  Equality on cohomology alone is insufficient,
as Example~\ref{ex:ch04-ec-triangle-ghost} illustrates.

\begin{proposition}[The exact normalized splitting criterion]
\label{prop:ch04-ec-beta-criterion}
Put \(W=\Delta(G)_S[1]\), with the fixed BBM identifications
\(H^{-1}(W)=H^0(W)=A\).  Let

\[
 A[1]\longrightarrow W\longrightarrow A
       \xrightarrow{\kappa_W}A[2]
\]

be its Postnikov triangle.  An isomorphism
\(\beta:W\simeq A[1]\oplus A\) inducing the identities on these
cohomology bundles exists if and only if
\[
 \kappa_W=0\quad\text{in }\operatorname{Ext}^2_S(A,A).
\]
If one exists, the set of such normalized isomorphisms is a torsor
under \(\operatorname{Ext}^1_S(A,A)\).

Given a normalized \(\beta\), the actual first arrow of
\eqref{eq:ch04-ec-bbm-triangle} has a compatible full crystalline
\(\alpha\) making it an object of
\(\mathcal E_1(S)\).  This \(\alpha\) is unique when its
degree-zero identification \(\Phi^*B\simeq M\) is the BBM
identification and its middle component is \(\Phi^*\beta\).
\end{proposition}

\begin{proof}
The first assertion is the splitting criterion for a distinguished
triangle.  Automorphisms of \(A[1]\oplus A\) inducing the identity
on its cohomology are exactly
\[
 \begin{pmatrix}1&t\\0&1\end{pmatrix},
 \qquad t\in\operatorname{Ext}^1_S(A,A).
\]
The inverse has entry \(-t\), and these automorphisms act freely
and transitively on the normalized splittings.

For the second assertion, compose the genuine first arrow with
projection from \(\beta\) onto \(A[1]\).  Its map on \(H^{-1}\)
is the identity by
Proposition~\ref{prop:ch04-ec-bbm-height-one}.  The retraction
argument of Theorem~\ref{thm:ch04-ec-saturated-height-one} gives
\(\theta:\ell_G\simeq A[1]\oplus B\), under which the first
arrow becomes \((1,v)\).

Apply derived \(\Phi^*\) to this arrow isomorphism and use
the actual BBM identification \(u:\Phi^*B\simeq M\).
The identity \(V_M=u^\sigma(\Phi^*v)u^{-1}\) makes the result an
isomorphism to \(i_M\); take this as \(\alpha\).
Its middle component is precisely \(\Phi^*\beta\).
This is a map of crystalline perfect complexes, defined on all
divided-power thickenings.  Its uniqueness with those
normalizations follows from the same first-square calculation and
mapping-spectrum argument used in the saturated theorem.
\end{proof}

\begin{corollary}[A constructed genuine affine enrichment]
\label{cor:ch04-ec-genuine-affine}
Over every affine characteristic-\(p\) scheme, the genuine BBM
first arrow has a canonical normalized enrichment in
\(\mathcal E_1(S)\), isomorphic to \(Q(B,v)\).  It is functorial
for group morphisms and for base changes between affine schemes.
\end{corollary}

\begin{proof}
Both \(\operatorname{Ext}^1_S(A,A)\) and
\(\operatorname{Ext}^2_S(A,A)\) vanish, since \(A\) is finite
projective.  Thus the normalized \(\beta\) exists and is unique,
and Proposition~\ref{prop:ch04-ec-beta-criterion} constructs
\(\alpha\).  Over an affine base a map of these middle complexes
is determined by its two cohomology maps.  Consequently group
morphisms commute with the unique normalized \(\beta\), and
their first-arrow and crystalline compatibilities follow from
the mapping calculation.  Derived base change preserves the
cohomology bundles and these normalizations; uniqueness gives
the asserted base-change compatibility.
\end{proof}

This constructs an enrichment of the genuine first arrow.
Any independently specified \(\alpha,\beta\) with the same
normalizations must agree over an affine base.  Checking that a
historical pre-specified comparison has these normalizations is
a separate source comparison; the construction does not presume it.

\begin{remark}[The limit of a Bockstein argument]
\label{rem:ch04-ec-bockstein-control}
Naturality of Postnikov triangles gives
\(\kappa_{\ell_G}=\kappa_Wv\).  Thus a split \(\ell_G\) alone
does not force \(W\) to split.  A cohomology Bockstein
isomorphism does not supply that implication either, even if it
comes from a square-zero degree-minus-one operator.

Indeed, for any two-cohomology object \(W\) with the above
identifications, let \(j:A[1]\to W\) and \(q:W\to A\) be
truncation.  The map
\[
 b=j[-1]q:W\longrightarrow W[-1]
\]
induces the identity between its two cohomology bundles and
satisfies \(b[-1]b=0\), since \(qj=0\).  It exists for every
Postnikov class.  This is a homological control, not a
counterexample arising from a particular finite group.
The BBM cohomology comparison is therefore not replaced
by an unproved assertion of derived-restriction formality.
\end{remark}

\subsection{What the modern comparison identifies}

\begin{theorem}[A specified enhanced classification and realization]
\label{thm:ch04-ec-modern-comparison}
For a discrete \(p\)-complete ring \(R\),
\citet[Th.~7.1.1, p.~30]{TomeACh04MadapusiMondal2025} gives a
natural exact equivalence between finite locally free commutative
\(p\)-power-torsion groups and the specified perfect prismatic
\(F\)-gauges of Hodge--Tate weights in \(\{0,1\}\), Tor amplitude
\([-1,0]\), admitting a lift to a \(\mathbf Z/p^n\mathbf Z\)-module
for some \(n\).  The equivalence respects the \(p^n\)-torsion
subcategories, arbitrary base change and fpqc descent.

If \(G\) corresponds to a gauge \(\mathcal M\) in that theorem's
covariant convention, its filtered crystalline realization has a
canonical comparison

\begin{equation}
\label{eq:ch04-ec-modern-filtered}
 (\operatorname{Fil}^0_{\rm Hdg}\Delta(\mathcal M)
       \longrightarrow\Delta(\mathcal M))
 \simeq
 (\operatorname{Fil}^0_{\rm Hdg}\Delta(G^D)[1]
       \longrightarrow\Delta(G^D)[1]).
\end{equation}

This is an isomorphism of maps of perfect complexes on the big
crystalline site with its fppf topology.  It identifies the actual
filtered derived object, including its Cartier dual and shift.
\end{theorem}

The realization statement is
\citet[Rem.~8.1.3 and Prop.~8.1.4, pp.~34--35]
{TomeACh04MadapusiMondal2025}.  Its cofiber at the trivial thickening
is the shifted derived Lie complex prescribed by
\eqref{eq:ch04-ec-bbm-triangle}.  It therefore supplies considerably
more than an identification of cohomology sheaves.

The precise enhancement also matters in another presentation of the
same theory.  A divided Dieudonn\'e complex over a prismatic frame
\((\mathcal A,I,R\to\overline{\mathcal A})\) includes a perfect
complex \(N\), a filtration map
\(\operatorname{Fil}^0N\to R\otimes_{\mathcal A}^{L}N\), a map
\(\Psi:N\to\varphi^*N\), and an identification of its cofiber with
the indicated pullback of \(\operatorname{gr}^{-1}N\), compatible
with the quotient map.  Definition~9.2.1 and Remark~9.2.2,
pp.~43--44, construct this as a pullback of stable categories of
arrows and perfect complexes.  One cannot omit that compatibility
and retain only an \(F,V\) action on cohomology.  The replacement
by a classical prismatization in Theorem~9.9.7, p.~60, further
requires either that \(R\) be \(p\)-quasisyntomic, or that \(R/pR\)
be \(F\)-finite and \(F\)-nilpotent; these hypotheses are not
assumed in the earlier all-base arguments.

There is also an explicit height-one comparison over a smooth
scheme \(X\) over a perfect field.  In the normalization of
\citet[Ths.~1.4 and 1.6, pp.~2--3]{TomeACh04MondalOlsson2026},
the pair \((\Lie(G),\rho)\) constructs the gauge of \(G^D\)
by the stated cocone on the Nygaard stack, and its crystalline
comparison is \(\Phi^*\Lie(G)\), agreeing with BBM~4.3.6.
This is the coheight-one crystal of the Cartier dual, whereas
\eqref{eq:ch04-ec-bbm-crystal} is the crystal of \(G\) itself.
Their duality and normalization must be retained.  This smooth-base
theorem does not remove its hypothesis or identify the manuscript's
individual \(\alpha,\beta\) maps by name.

\begin{remark}[The exact comparison scope]
\label{rem:ch04-ec-remaining-comparison}
Theorem~\ref{thm:ch04-ec-filtered-full-faithfulness} proves the
height-one displayed functor fully faithful in an explicit
cofiber interpretation.  Propositions
\ref{prop:ch04-ec-dual-colie}--\ref{prop:ch04-ec-bbm-height-one}
construct the genuine co-Lie objects and identify the crystal,
its \(F,V\), and its Hodge map over every characteristic-\(p\)
base.  Corollary~\ref{cor:ch04-ec-genuine-affine} constructs a
full normalized enrichment of the genuine first arrow on an
affine base.

On an arbitrary base, Proposition~\ref{prop:ch04-ec-beta-criterion}
identifies the exact obstruction to such an enrichment with
\(\kappa_W\), and identifies its normalized choices with the
stated splitting torsor when that class vanishes.
Theorems~\ref{thm:ch04-global-beta-counterexample} and
\ref{thm:ch04-colie-p2-global} below exhibit genuine nonzero
classes on smooth projective threefolds in characteristics
\(p\geq5\) and \(p=2\), respectively.
Thus the unrestricted assertion that the genuine object always
admits this split-middle comparison is false.
Theorem~\ref{thm:ch04-ec-saturated-height-one} still gives the
all-base equivalence for the specified category: its
\(\beta\) supplies the global retraction, and its cohomology
conditions alone do not assert that every genuine object admits
such a \(\beta\).

Leaves~020--022 discuss relative extension groups and filtrations,
while leaf~016 leaves alternative enhancements open.
The modern specified classification and its genuine realization
retain the actual derived crystalline and filtration data.
The counterexamples do not identify an unspecified historical
enhancement with the split category, or decide every possible
completion of those historical data.
For a pre-specified comparison on a base where a splitting exists,
its normalization and, when needed, its functorial choice remain
the precise maps to check.
These are formulation boundaries of the source row, distinct from
the now determined obstruction to the explicit split interpretation.
\end{remark}

%% file: chapters/ch04_colie_global_obstructions.tex
\section{Global co-Lie obstructions}
\label{sec:ch04-colie-global-obstructions}

The split middle object in
\eqref{eq:ch04-ec-display} need not be the genuine BBM middle
object over a projective base. We construct a height-one group
of multiplicative type for which the latter has a nonzero
degree-two extension class. The crystalline triangle remains
the triangle \eqref{eq:ch04-ec-bbm-triangle}; the obstruction
concerns the proposed splitting of its middle term.

\resultstatus{Origin: known multiplicative co-Lie,
Godeaux--Serre and cyclic nonlifting inputs, with an explicit obstruction calculation
for the global candidate. Scope: the genuine BBM object and the displayed split construction are
distinguished; the coefficient-field and geometric hypotheses are stated.}

\subsection{Characters, cotangent complexes, and integral lifts}

The canonical cotangent input is
\citet[Appendix~B, Proposition~B.4, pp.~33--34 of the
2~May~2019 version]{TomeACh04BerghRydh2019}.
It is a natural isomorphism of functors on groups of
multiplicative type over an algebraic stack, and therefore
retains equivariance and descent.

\begin{lemma}[The co-Lie complex of a multiplicative group]
\label{lem:ch04-multiplicative-colie}
Let \(\Gamma\) be a finite locally constant sheaf of
abelian groups on a scheme \(S\), and put
\(G=D(\Gamma)=\mathcal Hom(\Gamma,\mathbf G_m)\).
There is a natural isomorphism
\begin{equation}
 \ell_G\simeq \Gamma\otimes_{\ZZ_S}^{\mathbf L}\OO_S.
 \label{eq:ch04-character-colie}
\end{equation}
In particular, suppose \(\Gamma\) comes from an action
of a finite group \(H\) on a finite abelian group \(M\),
through an \(H\)-torsor \(X\to S\).
Choose an equivariant presentation
\[
 0\longrightarrow L\longrightarrow P\longrightarrow M
 \longrightarrow0
\]
with \(P\) a finite free \(\ZZ[H]\)-module and \(L\)
a finite free abelian group. The descended complex
\[
 [\,L_S\otimes_\ZZ\OO_S\longrightarrow
       P_S\otimes_\ZZ\OO_S\,]
 \quad\text{in degrees }-1,0
\]
represents \(\ell_G\) with its full descent data.
\end{lemma}

\begin{proof}
The first assertion is the cited natural co-Lie formula.
Here is an explicit realization of its equivariance in the
case needed below. Since \(M\) is finite, \(L\subseteq P\)
has finite index. The descended lattice sheaves define tori
\(T_P=D(P_S)\) and \(T_L=D(L_S)\), with
\[
 G=\ker(T_P\longrightarrow T_L).
\]
Locally their group algebras satisfy
\(\OO_S[P]\) finite free over \(\OO_S[L]\), with a basis
given by the cosets of \(L\) in \(P\).
The torus map is consequently finite locally free.
The equations of the identity in \(T_L\) form a regular
sequence; their flat pullback defines the regular immersion
\(G\hookrightarrow T_P\).

Logarithmic differentials at the identity identify
the cotangent spaces of these tori with
\(P_S\otimes\OO_S\) and \(L_S\otimes\OO_S\).
The conormal differential is the lattice inclusion:
the differential of \(\chi^l-1\) at the identity is \(l\).
This gives the displayed two-term complex.
All the identifications are natural under lattice maps.
They therefore commute with the torsor descent maps,
rather than just identify the two cohomology sheaves.
The lattice sequence is a flat \(\ZZ_S\)-resolution,
which also gives \eqref{eq:ch04-character-colie}.
\end{proof}

For a prime \(p\), a field \(k\) of characteristic \(p\),
a finite group \(H\), and a finite-dimensional
\(\mathbf F_p[H]\)-module \(M\), put
\[
 V=k\otimes_{\mathbf F_p}M,\qquad
 C_M=k\otimes_\ZZ^{\mathbf L}M.
\]
Both \(H^{-1}(C_M)\) and \(H^0(C_M)\) are canonically
\(V\). Write \(\kappa_M\) for the corresponding
class in \(\operatorname{Ext}_{k[H]}^2(V,V)\).
Equivalently, one can use the Yoneda class of the associated
four-term exact sequence; changing the convention for the
truncation triangle changes only its overall sign.

\begin{lemma}[The character-lift obstruction]
\label{lem:ch04-character-lift-obstruction}
Let \(\mathcal O\) be a flat \(\ZZ\)-algebra on which
\(p\) is a non-zero divisor, with
\(\mathcal O/p\mathcal O=k\) a field.
For \(M,V,C_M\) as above, \(\kappa_M=0\) if and only if
\(V\) has an \(H\)-representation lift which is free of
rank \(\dim_kV\) over \(\mathcal O/p^2\mathcal O\).
When \(k\) is perfect, one may take \(\mathcal O=W(k)\).
\end{lemma}

\begin{proof}
Choose a surjection \(P_0=\ZZ[H]^n\to M\), and let
\(L_0\) be its kernel. The underlying group \(L_0\) is
finite free over \(\ZZ\). Flat base change to \(\mathcal O\)
gives
\[
 0\longrightarrow K\longrightarrow P\longrightarrow V
 \longrightarrow0,\qquad
 P=\mathcal O[H]^n,\quad K=\mathcal O\otimes_\ZZ L_0.
\]
Both \(P\) and \(K\) are free over \(\mathcal O\).
Derived base-change associativity identifies
\([K/pK\to P/pP]\) with \(C_M\).
Its four-term exact sequence is
\begin{equation}
 0\longrightarrow V\xrightarrow{\iota}K/pK
 \longrightarrow P/pP\longrightarrow V\longrightarrow0,
 \qquad
 \iota(\bar x)=px\bmod pK .
 \label{eq:ch04-character-two-extension}
\end{equation}
The injection is independent of the lift \(x\in P\).
Let \(I=\ker(P/pP\to V)\).
Since \(P/pP\) is projective over \(k[H]\), dimension
shifting identifies the class of
\[
 0\longrightarrow V\longrightarrow K/pK
 \longrightarrow I\longrightarrow0
\]
with the class of \eqref{eq:ch04-character-two-extension}.
It vanishes exactly when there is a \(k[H]\)-linear
retraction \(h:K/pK\to V\) of \(\iota\).

Given such an \(h\), form the \(\mathcal O[H]\)-module
\[
 E=(V\oplus P)/
       \{(h(y\bmod pK),-y):y\in K\}.
\]
It fits into \(0\to V\to E\to V\to0\).
For \(x\in P\), multiplication by \(p\) on its class
is the element \(h(px)=\bar x\) in the submodule \(V\).
Thus \(p^2E=0\), and multiplication by \(p\) identifies
the quotient \(E/V\) with \(V\).
Lifts of a basis of \(E/V\) form a basis over
\(\mathcal O/p^2\mathcal O\): they generate by the
two-step \(p\)-filtration; a relation first has all
coefficients divisible by \(p\), and applying the displayed
identification forces those coefficients to be zero.
This is the required free lift.

Conversely, let \(E\) be a free lift with \(E/pE\simeq V\).
Projectivity of \(P\) over \(\mathcal O[H]\) lifts
\(P\to V\) to \(P\to E\).
Restriction to \(K\) takes values in \(pE\).
The canonical isomorphism \(V=E/pE\xrightarrow{p}pE\)
then gives \(h:K/pK\to V\), with \(h\iota=1_V\).
This proves the equivalence.
\end{proof}

The hypothesis on \(\mathcal O\) records exactly the
length-two coefficient lift used in this argument.
No assertion that \(W_2(k)\) has these properties for
an imperfect field is required.

\subsection{Realizing an obstruction on a scheme}

\begin{proposition}[Torsor realization of the co-Lie obstruction]
\label{prop:ch04-colie-torsor-realization}
Let \(k\) be algebraically closed of characteristic \(p\),
let \(H\) be a finite group, and let \(X\to S\) be a
finite étale \(H\)-torsor of \(k\)-schemes.
Assume \(X\) is connected and projective over \(k\), with
\[
 H^0(X,\OO_X)=k,\qquad
 H^1(X,\OO_X)=H^2(X,\OO_X)=0.
\]
Let \(\Gamma\) be the finite étale local system associated
to a finite-dimensional \(\mathbf F_p[H]\)-module \(M\).
Put
\[
 B=\Gamma\otimes_{\mathbf F_p}\OO_S,\qquad G=D(\Gamma).
\]
If \(\kappa_M\ne0\), then the canonical class of
\(\ell_G\) in \(\operatorname{Ext}_S^2(B,B)\) is nonzero.
The group \(G\) is finite locally free of height one, and
its restricted-pair map \(v:B\to F_S^*B\) is invertible.
For the genuine BBM object,
\[
 W=\Delta(G)_S[1]\simeq\ell_G,
\]
so \(W\) has no isomorphism to \(B[1]\oplus B\).
In particular, a cohomology-normalized \(\beta\) does not
exist.
\end{proposition}

\begin{proof}
Put \(\mathcal E=\mathcal End_{\OO_S}(B)\), and let
\(V=k\otimes_{\mathbf F_p}M\).
The pullback of \(\mathcal E\) to \(X\) is
\(\OO_X\otimes_k\operatorname{End}_k(V)\), with the
diagonal \(H\)-action. The augmented \v Cech complex of
the torsor is exact: after pullback to the torsor it has
the contraction supplied by a section.
Its nerve has terms \(H^a\times X\).
Taking an acyclic resolution and filtering the resulting
double complex therefore gives the Cartan--Leray sequence
\[
 E_2^{a,b}
 =H^a\!\left(H,H^b(X,\OO_X)\otimes_k
                  \operatorname{End}_k(V)\right)
 \ \Longrightarrow\ H^{a+b}(S,\mathcal E).
\]
The hypothesis identifies \(H^0(X,\OO_X)\) with \(k\).
The two stated vanishings remove the other terms in total
degree two. No differential leaves \((2,0)\), and its
only possible incoming differential with nonnegative first
index comes from \((0,1)\), which is zero. Consequently
\begin{equation}
 H^2(H,\operatorname{End}_kV)
       \xrightarrow{\ \sim\ }H^2(S,\mathcal E).
 \label{eq:ch04-colie-cartan-leray-edge}
\end{equation}

The left side is
\(\operatorname{Ext}_{k[H]}^2(V,V)\), by the bar resolution;
the right side is \(\operatorname{Ext}_S^2(B,B)\), since
\(B\) is locally free.
The exact associated-bundle functor sends the four-term
extension in \eqref{eq:ch04-character-two-extension} to
that of \(\ell_G\), by
Lemma~\ref{lem:ch04-multiplicative-colie}.
The map on its extension class is the edge map
\eqref{eq:ch04-colie-cartan-leray-edge}, as follows from
the same \v Cech--bar complex.
Hence the nonzero class survives.

Locally on \(X\), \(G=\mu_p^{\dim V}\).
It is finite locally free, its relative Frobenius is zero,
and its restricted Lie operation is the toral operation.
The transition matrices have entries in \(\mathbf F_p\),
so the canonical frame identification \(F_S^*B\simeq B\)
makes \(v\) invertible globally.
Cartier biduality gives \(G^D=\Gamma\), whose co-Lie
complex vanishes because it is étale.
BBM, Proposition~3.2.10, pp.~132--133
\citep{TomeACh04BBM1982}, or equivalently
\eqref{eq:ch04-ec-bbm-triangle}, now gives
\(W\simeq\ell_G\).
A split object has zero truncation class, so there is no
such splitting, even without requiring identities on
cohomology.
\end{proof}

Smooth projective complete intersections of dimension at
least three satisfy the cohomology hypothesis: their Koszul
resolution and the intermediate cohomology vanishing of
line bundles on projective space give \(H^1=H^2=0\).
The required free complete intersections are furnished by
the classical Godeaux--Serre construction in the precise
form of \citet[Proposition~3.4, pp.~347--348]{TomeACh04Kothari2026}.
In the finite étale case, both the complete intersection
and its quotient are smooth; projective connectedness follows
from the same complete-intersection cohomology calculation.

\subsection{The cyclic Jordan example in characteristic at least five}

The cyclic nonlifting assertion is known:
\citet[Proposition~3.1 and Corollary~3.2,
pp.~3--4]{TomeACh04KhareMerkurjev2026} give the integral
relation obstruction and credit Khare--Larsen,
Proposition~2.8, for the cyclic result.
For \(C_p\), their argument applies with
\(h=(1-\sigma)^2\) and \(f=(1-\sigma)^{p-2}\), giving
the rank-two Jordan module used here.
We compute the corresponding canonical co-Lie extension
class explicitly and then realize it on a scheme.

\begin{proposition}[The nonzero cyclic representation class]
\label{prop:ch04-cyclic-jordan-colie-obstruction}
Let \(p\geq5\), let \(H=C_p=\langle\sigma\rangle\), and
let \(M=\mathbf F_p[H]/(\sigma-1)^2\).
For every field \(k\) of characteristic \(p\), put
\[
 A=k[H]=k[u]/(u^p),\qquad u=\sigma-1,\qquad V=A/(u^2).
\]
Then \(C_M=k\otimes_\ZZ^{\mathbf L}M\) is not formal.
More precisely, under the periodic-resolution identification
\(\operatorname{Ext}_A^2(V,V)=V\), the class of its
four-term extension is \(-u\ne0\).
\end{proposition}

\begin{proof}
Take
\[
 P=\ZZ[H],\qquad L=(p,u^2)\subseteq P.
\]
In the basis \(1,u,\ldots,u^{p-1}\) of \(P\), the
elements
\[
 p,\ pu,\ u^2,\ldots,u^{p-1}
\]
are a free \(\ZZ\)-basis of \(L\).
Reducing \(0\to L\to P\to M\to0\) gives the four-term
sequence representing the class.

A free \(A\)-resolution of \(V\) has successive
differentials \(u^2,u^{p-2},u^2,u^{p-2},\ldots\).
Both elements act as zero on \(V\) when \(p\geq5\), so
\(\operatorname{Ext}_A^2(V,V)=V\).
Lift the first resolution term \(A\) identically to
\(P\otimes k=A\), and lift the next differential
by sending \(1\) to \(u^2\) in \(L/pL\), followed by
scalar extension to \(k\).
The next composite is the class of \(u^p\).
The integral group-ring relation is
\[
 (1+u)^p=1,\qquad
 u^p=-p\!\left(u+\sum_{i=2}^{p-1}
                       \frac{\binom pi}{p}u^i\right).
\]
Under the injection \(V\to L/pL\), which sends a class
to \(p\) times a lift, this composite corresponds to
\(-u\bmod u^2\).
This is a nonzero element of \(\operatorname{Ext}_A^2(V,V)\).
\end{proof}

There is a distinct matrix check of this obstruction.
For a perfect field \(k\), choose the basis in which
\(\sigma\) acts as \(J=1+N\), with \(N=e_{12}\).
Its evident lift \(\widetilde J=1+N\) over \(W_2(k)\)
satisfies
\[
 \widetilde J^{\,p}=1+pN.
\]
Every other lift has the form
\(\widetilde J(1+pC)\). Modulo \(p^2\), its \(p\)-th
power differs from \(\widetilde J^{\,p}\) by
\(p\sum_{i=0}^{p-1}J^iCJ^{-i}\).
But
\[
 J^iCJ^{-i}=C+i(NC-CN)-i^2NCN.
\]
For \(p\geq5\), the sums of \(1,i,i^2\) are zero in
\(k\). The sum of conjugates is therefore zero for every
\(C\), so no lift has \(p\)-th power \(1\).
Lemma~\ref{lem:ch04-character-lift-obstruction} gives
nonvanishing again. Equivalently, the cyclic norm on
\(\operatorname{End}(V)\) is zero, while its invariant
space is \(k1\oplus kN\); the obstruction is the nonzero
class of \(N\), up to the extension sign convention.

\begin{theorem}[A genuine global failure of the split comparison]
\label{thm:ch04-global-beta-counterexample}
For every algebraically closed field \(k\) of
characteristic \(p\geq5\), there is a smooth connected
projective threefold \(S/k\) and a finite locally free
height-one group \(G/S\) of rank \(p^2\), of multiplicative
type and with invertible restricted-pair map \(v\), for which
\[
 \kappa_{\ell_G}\ne0,\qquad
 \kappa_{\Delta(G)_S[1]}\ne0.
\]
In particular the genuine BBM middle object admits no
isomorphism to its split pair of cohomology bundles.
There is no global cohomology-normalized \(\beta\) of the
form required by the displayed split construction.
\end{theorem}

\begin{proof}
Let \(C_p\) act on its regular representation \(k[C_p]\).
The generator is a single unipotent Jordan block of length
\(p\). Its projective fixed locus has underlying space
\(\mathbf P(k[C_p]^{C_p})\), a single point in
\(\mathbf P^{p-1}\). Since \(C_p\) has prime order,
this is the entire nonfree locus.
Its codimension is \(p-1\geq4\).

Kothari's Proposition~3.4 therefore gives a projective
complete intersection \(X\subseteq\mathbf P^{p-1}\) of
dimension three on which \(C_p\) acts freely, with smooth
projective quotient \(S=X/C_p\).
The cover \(X\to S\) is finite étale, so \(X\) is
smooth too. Complete-intersection cohomology gives
\(H^0(X,\OO_X)=k\) and \(H^1(X,\OO_X)=H^2(X,\OO_X)=0\).

Take the local system associated to
\(M=\mathbf F_p[C_p]/(\sigma-1)^2\), and set
\(G=D(\Gamma)\).
Proposition~\ref{prop:ch04-cyclic-jordan-colie-obstruction}
gives its nonzero representation class.
Proposition~\ref{prop:ch04-colie-torsor-realization} carries
it to the actual co-Lie and BBM objects on \(S\), proving
all the assertions.
\end{proof}

\begin{remark}[Prime and locality boundaries]
\label{rem:ch04-global-beta-boundaries}
This particular cyclic rank-two construction does not give
the same obstruction at the smaller primes.
For \(p=3\), the periodic computation gives
\(\operatorname{Ext}_A^2(V,V)=V/uV\), so the representative
\(-u\) vanishes. The integral matrix
\[
 \begin{pmatrix}1&1\\-3&-2\end{pmatrix}
\]
has order three and reduces to the required Jordan block.
For \(p=2\), \(V=k[C_2]\) is projective, and the integral
matrix
\(\left(\begin{smallmatrix}1&1\\0&-1\end{smallmatrix}\right)\)
is an involution lifting the Jordan block.
These controls concern this representation alone.

On an affine base, the degree-two obstruction for a vector
bundle \(B\) lies in \(H^2(S,\mathcal End B)=0\).
Thus the counterexample preserves the affine comparison
and the classification of the displayed split objects.
It rules out a universal genuine comparison with that
split construction on arbitrary bases. It makes no
contradictory assertion about a comparison retaining the
genuine derived filtered object.
\end{remark}

%% file: chapters/ch04_colie_characteristic_two.tex
\section{A characteristic-two obstruction}
\label{sec:ch04-colie-characteristic-two}

The natural cotangent formula of
\citet[Prop.~B.4, pp.~33--34]{TomeACh04BerghRydh2019}
and the free complete-intersection construction of
\citet[Prop.~3.4, pp.~347--348]{TomeACh04Kothari2026}
also give a global obstruction in characteristic two.
The general passage from a character local system to its genuine
co-Lie complex, the lifting obstruction, and its detection on a
torsor quotient are proved in
Lemma~\ref{lem:ch04-multiplicative-colie},
Lemma~\ref{lem:ch04-character-lift-obstruction}, and
Proposition~\ref{prop:ch04-colie-torsor-realization}.
The exact characteristic-two representation and its trace obstruction
are due to
\citet[Proposition~4.1, pp.~4--5]{TomeACh04KhareMerkurjev2026}.
We give the block calculation over a perfect coefficient field,
as needed for the geometric application, and use an explicit
projective-space dimension in the realization.

\begin{lemma}[The Khare--Merkurjev representation]
\label{lem:ch04-colie-p2-nonlift}
Let \(k\) be a perfect field of characteristic two and put
\(R=W(k)/4W(k)\).  Let \(E=C_2\times C_2\), with generators \(g,h\).
The matrices
\[
 C=\begin{pmatrix}0&1\\1&1\end{pmatrix},\qquad
 T_1=\begin{pmatrix}I_2&I_2\\0&I_2\end{pmatrix},\qquad
 T_2=\begin{pmatrix}I_2&C\\0&I_2\end{pmatrix}
\]
define a representation \(V\) of \(E\) on \(k^4\).
It has no lift to a representation of \(E\) on a free
\(R\)-module of rank four.
\end{lemma}

\begin{proof}
Write
\[
 N(D)=\begin{pmatrix}0&D\\0&0\end{pmatrix},
 \qquad D_1=I_2,\quad D_2=C.
\]
Every product \(N(D_i)N(D_j)\) is zero, so the two matrices
\(T_i=I_4+N(D_i)\) are commuting involutions in characteristic two.
They are obtained from the same formulas over \(\mathbf F_2\).

Suppose a free lift existed.  Choose a basis lifting the displayed
basis of \(V\).  Using the indicated integral \(0,1\) matrices as
lifts of \(T_i\), write its two action matrices as
\[
 \widetilde T_i=T_i+2A_i,\qquad
 A_i=\begin{pmatrix}P_i&Q_i\\R_i&S_i\end{pmatrix}.
\]
The correction blocks in the following calculations are their
reductions in \(k\).  They are completely arbitrary at this stage.
The equation \(\widetilde T_i^2=I_4\), divided by \(2\) and
reduced modulo \(2\), is
\[
 N(D_i)+N(D_i)A_i+A_iN(D_i)=0.
\]
Here division followed by reduction is legitimate because
\(\ker(2:R\to R)=2R\).
The diagonal blocks imply \(D_iR_i=R_iD_i=0\).
Both \(D_i\) are invertible, hence
\[
 R_1=R_2=0,\qquad
 S_1=I_2+P_1,\qquad S_2=I_2+C^{-1}P_2C.
\]

The chosen integral matrices \(T_1,T_2\) commute.  Reducing the
commutation equation for their lifts after division by \(2\),
its upper-right block is therefore
\[
 S_2+P_2+P_1C+CS_1=0.
\]
Substitution gives
\[
 I_2+C+(C^{-1}P_2C+P_2)+(P_1C+CP_1)=0.
\]
Taking the trace yields \(1=0\): in characteristic two,
\(\operatorname{tr}(I_2)=0\), \(\operatorname{tr}(C)=1\), and
each of the two remaining parenthesized sums has trace zero.
This contradiction rules out every lift, including arbitrary
off-diagonal corrections \(Q_i\).
\end{proof}

\begin{theorem}[A genuine global obstruction in characteristic two]
\label{thm:ch04-colie-p2-global}
Over every algebraically closed field \(k\) of characteristic two
there exist a smooth projective geometrically connected threefold
\(S\) and a finite locally free commutative height-one group
\(G/S\) of rank \(16\), étale locally isomorphic to \(\mu_2^4\),
such that the genuine co-Lie complex \(\ell_G\) is not isomorphic
to the direct sum of its cohomology bundles.

The genuine BBM middle complex \(W=\Delta(G)_S[1]\) is likewise
not isomorphic to \(A[1]\oplus A\), where \(A=F_S^*\omega_G\)
with the identifications used in
Proposition~\ref{prop:ch04-ec-bbm-height-one}.
In particular this genuine object admits no split-middle
comparison \(\beta\) of
Definition~\ref{def:ch04-ec-saturated-category}.
\end{theorem}

\begin{proof}
Use the representation of
Lemma~\ref{lem:ch04-colie-p2-nonlift}, which is defined over
\(\mathbf F_2\).  Its characteristic-two lifting obstruction is
nonzero by Lemma~\ref{lem:ch04-character-lift-obstruction},
applied with the \(2\)-torsion-free ring \(W(k)\).

For a torsor realizing this obstruction, let \(E\) act on
\[
 \mathbf P(k[E]\oplus k[E])=\mathbf P^7_k.
\]
Each nonidentity element of \(E\) has order two.  Its permutation
action on one regular representation consists of two disjoint
transpositions, so its fixed vector space has dimension two.
On the sum of two regular representations the fixed vector space
has dimension four.  In characteristic two its only eigenvalue
is \(1\), and its fixed projective locus consequently has
dimension three.  The nonfree locus is the union of the three
such loci; it has codimension four in \(\mathbf P^7_k\).

Apply \citet[Prop.~3.4, pp.~347--348]{TomeACh04Kothari2026}
with \(r=4\) and \(r'=3\).
It gives an \(E\)-invariant complete intersection
\(X\subset\mathbf P^7_k\), of dimension three, on which \(E\)
acts freely, with smooth projective geometrically connected
quotient \(S=X/E\).  Since \(E\) is finite étale, \(X\to S\)
is an étale torsor; thus \(X\) is also smooth.
The complete intersection is geometrically connected.
Its Koszul resolution, together with the vanishing of the
intermediate cohomology of line bundles on \(\mathbf P^7_k\),
gives
\[
 H^0(X,\OO_X)=k,\qquad
 H^1(X,\OO_X)=H^2(X,\OO_X)=0.
\]

Let \(\Gamma\) be the finite locally constant
\(\mathbf F_2\)-vector sheaf associated with the representation
and this torsor, and put \(G=D(\Gamma)\).
It is étale locally \(\mu_2^4\).
Proposition~\ref{prop:ch04-colie-torsor-realization} now carries
the nonzero representation obstruction to the Postnikov class
of the actual complex
\[
 \ell_G\simeq
 \OO_S\otimes_{\mathbf Z_S}^{L}\Gamma .
\]
Thus \(\ell_G\) does not split into its cohomology bundles.
The formula is the natural multiplicative-type cotangent
comparison of Bergh--Rydh, including its descent data; replacing
it by the two cohomology bundles would discard precisely the
class being detected.

Finally \(G^D=\Gamma\) is finite étale over \(S\), so
\(\ell_{G^D}=0\).
The genuine BBM triangle
\eqref{eq:ch04-ec-bbm-triangle} therefore identifies its first
arrow with an isomorphism \(\ell_G\simeq W\).
Consequently \(W\) has the same nonzero Postnikov obstruction.
It cannot admit even an unnormalized isomorphism to
\(A[1]\oplus A\), and hence cannot admit the required
normalized \(\beta\).
\end{proof}

The obstruction concerns the actual global derived object.
It is compatible with the constructed affine enrichment in
Corollary~\ref{cor:ch04-ec-genuine-affine}, and with the all-base
equivalence for the explicitly specified split category in
Theorem~\ref{thm:ch04-ec-saturated-height-one}.
The enhanced classification of
Theorem~\ref{thm:ch04-ec-modern-comparison} retains the actual
derived crystalline and filtration data.  The example rules out
a universal nonaffine identification with the split height-one
display; it does not rule out that enhanced classification or
decide every alternative enhancement left open in the historical
leaves.

%% file: chapters/ch04_formal_classical.tex
\section[Formal classification and isogenies]{Formal classification and the isogeny comparison}
\label{sec:ch04-formal-classical}

The distinction between integral full faithfulness and full
faithfulness after inverting \(p\) is already present in
de Jong's classical comparison. We state its formal-scheme
and reduced-scheme forms separately. These are the published
inputs relevant to the classification question; they do not
classify arbitrary \(F\)-crystals.

\paragraph{The category being classified.}
Here a formal scheme is adic and locally Noetherian. If
\(\mathfrak X\) has characteristic \(p\), choose an ideal
of definition \(J\) and write
\(X_n=(\mathfrak X,\OO_{\mathfrak X}/J^n)\).
A Barsotti--Tate group on \(\mathfrak X\) is a compatible
system of such groups on the \(X_n\). A Dieudonn\'e crystal
is likewise a compatible system on the \(X_n\). On each
scheme its data are
\[
 (\mathcal E,F,V),\qquad
 F:\mathcal E^{\sigma}\longrightarrow\mathcal E,
 \qquad V:\mathcal E\longrightarrow\mathcal E^{\sigma},
 \qquad FV=p,\quad VF=p,
\]
where \(\mathcal E\) is a finite locally free crystal and
\(\sigma\) denotes absolute Frobenius pullback. The base is
the absolute crystalline base with canonical divided powers
on \((p)\subset\mathbb Z_p\). In a presentation by a
module on a divided-power envelope, the data include an
integrable, topologically quasi-nilpotent connection, and
\(F,V\) are horizontal. These are
\citet[Definitions 2.3.2 and 2.3.4, pp.~21--22;
Definitions 2.4.1--2.4.2, p.~22]{TomeACh04DeJong1995}.
Thus neither the connection nor \(V\) is omitted when a
module presentation is used.

\begin{theorem}[de Jong's formal classification]
\label{thm:ch04-dejong-formal}
Let \(\mathfrak X\) be an adic locally Noetherian formal
scheme of characteristic \(p\), formally smooth over
\(\Spec\mathbb F_p\). Assume that its reduction is locally
of finite type over a field with a finite \(p\)-basis;
the field may vary between the chosen open sets.
The contravariant crystalline Dieudonn\'e functor is an
anti-equivalence
\[
 \operatorname{BT}(\mathfrak X)^{\mathrm{op}}
       \simeq \operatorname{DC}(\mathfrak X).
\]
\end{theorem}

This is \citet[Theorem 4.1.1, p.~36]{TomeACh04DeJong1995},
with the source's property~\((\dagger)\) expanded according
to Definition~2.4.5, p.~23. Full faithfulness is Corollary
2.4.9, p.~26, using Berthelot--Messing's theorem through
the finite-\(p\)-basis comparison. Essential surjectivity
is the content of Chapter~4. Its field case first treats
formal groups and their Cartier duals, then joins the
pieces by the extension calculation of Section~4.3.
The passage to higher-dimensional reduction is an induction
with the formal gluing of Section~4.5. This identifies the
classical construction on which the theorem rests; no
unrestricted effectivity theorem for formal crystals is
being substituted for it.

\begin{example}[An \(F\)-crystal outside the classified category]
\label{ex:ch04-dejong-needs-v}
Over \(\mathbb F_p\), take the free rank-one
\(\mathbb Z_p\)-module with Frobenius \(F=p^2\).
It is an \(F\)-crystal, but an integral endomorphism \(V\)
satisfying \(FV=p\) would have to be multiplication by
\(p^{-1}\). Such a \(V\) does not exist. The example fails
the displayed Dieudonn\'e-crystal condition, even though
the base satisfies every hypothesis of the theorem.
\end{example}

\begin{theorem}[de Jong's reduced-base decomposition]
\label{thm:ch04-dejong-reduced}
Let \(S\) be a reduced scheme of finite type over a field
of characteristic \(p\) with a finite \(p\)-basis.
For Barsotti--Tate groups \(G_1,G_2\) over \(S\), put
\[
 A=\Hom_{\operatorname{DC}(S)}
        (\mathbb D^*G_2,\mathbb D^*G_1),
 \qquad A_{\mathrm{tors}}=\{a\in A:p^na=0
                                     \text{ for some }n\}.
\]
Then the homomorphism induced by \(\mathbb D^*\) is
injective and gives the direct-sum decomposition
\[
 A=A_{\mathrm{tors}}\oplus
          \mathbb D^*\bigl(\Hom_S(G_1,G_2)\bigr).
\]
Equivalently, every crystalline homomorphism differs from
the crystalline realization of a unique group
homomorphism by a torsion homomorphism.
\end{theorem}

This is \citet[Theorem 5.1.1, p.~51]{TomeACh04DeJong1995}.
It implies integral full faithfulness when the indicated
crystalline Hom group is torsion-free. Reducedness alone
is not replaced by that stronger conclusion. The long proof
uses the regular locus and induction on the singular locus.
Convergent \(F\)-isocrystals on rigid tubes supply the
comparison away from the closed locus; rigid gluing and
formal descent produce the group homomorphism. The passage
back to the integral statement retains the torsion summand.

\begin{corollary}[Full faithfulness up to isogeny]
\label{cor:ch04-dejong-isogeny}
Let \(S\) be a scheme of characteristic \(p\) with a finite
open cover by schemes of finite type over fields with finite
\(p\)-bases. The fields may differ, and \(S\) need not be
reduced. Then
\begin{align*}
 \Hom_S(G_1,G_2)\otimes_{\mathbb Z_p}\mathbb Q_p
  &\xrightarrow{\ \sim\ }
 \Hom_{\operatorname{DC}(S)}
       (\mathbb D^*G_2,\mathbb D^*G_1)
                      \otimes_{\mathbb Z_p}\mathbb Q_p .
\end{align*}
\end{corollary}

The precise source is
\citet[Corollary 5.1.2 and its proof, p.~51]{TomeACh04DeJong1995}.
On each Noetherian chart a power of Frobenius factors
through the reduction. Frobenius and Verschiebung make this
passage an isomorphism after inverting \(p\), for both
groups and crystals. Apply the preceding theorem on the
reduction and glue. Finiteness of the cover supplies a
common power of \(p\) for clearing denominators.

\paragraph{The corrected rigid-descent input.}
The cited proof is read together with
\citet[p.~175]{TomeACh04DeJong1998Erratum}.
The erratum corrects Lemma~7.1.13.1 of the 1995 paper,
whose only use there is the construction of the maps
\(\beta_n\) in (7.1.13.2). It replaces that construction
using Artin--Rees; the main theorems above are retained.
For a non-zero-divisor \(\pi\) in the ring \(A\) used
there, choose \(c\) such that
\(\pi A\cap I^n\subset\pi I^{n-c}\) for \(n\geq c\).
The key estimate is
\[
 \pi^tA\cap
   \bigl(\pi^{t-1}I^n+\pi^{t-2}I^{2n}+\cdots+I^{tn}\bigr)
       \subset \pi^tI^{n-c}.
\]
For \(a=\sum_{i=0}^t a_i/\pi^i\) in
\(A[I^n/\pi]\), with \(a_i\in I^{in}\), the corrected
map is \(\beta_n(a)=a_0\bmod I^{n-c}\).
If the expression represents zero, multiplying by
\(\pi^t\), applying the estimate and cancelling this
non-zero-divisor show \(a_0\in I^{n-c}\).
This is the well-definedness step supplied by the erratum.
The correction is part of the cited descent argument,
rather than an assumption that the erroneous lemma holds.

%% file: chapters/ch04_reduced_dieudonne.tex
\section{Extra crystalline morphisms over a reduced base}
\label{sec:ch04-reduced-dieudonne}

Fix a prime \(p\) and put \(\Sigma=\Spec\ZZ_p\), with the canonical
divided powers on \(p\ZZ_p\). We use the big fppf crystalline site
\(\operatorname{CRIS}(X/\Sigma)\). Its tests are compatible PD closed
immersions \(U\hookrightarrow T\), where \(U\) is an \(X\)-scheme and
\(p\) is locally nilpotent on \(T\). No uniform nilpotence condition on
the divided powers of the test ideal is added. An ordinary Dieudonn\'e
crystal is a finite locally free crystal \(M\) equipped with
\[
 F:F_X^*M\longrightarrow M,\qquad
 V:M\longrightarrow F_X^*M,\qquad FV=VF=p.
\]
Here \(F_X\) is absolute Frobenius, and morphisms respect both displayed
maps. These are the full-site and contravariant conventions of
\citep[\S3, pp.~8--9]{TomeACh04LauDividedV2}.

We shall use the two constant height-one crystals
\begin{equation}
\begin{split}
 \mathbb D_X(\mu_{p^\infty})&=(\OO_{\rm cris},F=p,V=1),\\
 \mathbb D_X(\QQ_p/\ZZ_p)&=(\OO_{\rm cris},F=1,V=p).
\end{split}
\label{eq:ch04-constant-dieudonne}
\end{equation}
The classical construction gives a locally free crystal of rank equal
to the height, commutes with base change, and induces \(F,V\) from the
relative group Frobenius and Verschiebung
\citep[Theorem~2 and equations (2.2)--(2.4), pp.~23--24]
{TomeACh04BerthelotMessing1979}.
Over \(\FF_p\), a rank-one crystal is a free rank-one \(\ZZ_p\)-module
by the perfect-base description on p.~22 of the same source.
The group operators are \([p],1\) on \(\mu_{p^\infty}\), and
\(1,[p]\) on \(\QQ_p/\ZZ_p\). This gives
\eqref{eq:ch04-constant-dieudonne} over \(\FF_p\), and then over every
\(\FF_p\)-scheme by base change. These identifications concern the
crystals on all tests.

\begin{theorem}[Integral nonfullness over a reduced base]
\label{thm:ch04-reduced-dieudonne}
For every prime \(p\), let
\[
 R=\FF_p[a,b,c,d]/(ac,ad,bc,bd),\qquad X=\Spec R.
\]
The ring \(R\) is reduced and of finite type. There is a nonzero morphism
of ordinary contravariant Dieudonn\'e crystals
\[
 \eta:\mathbb D_X(\mu_{p^\infty})
       \longrightarrow\mathbb D_X(\QQ_p/\ZZ_p),
 \qquad p\eta=0,
\]
whereas
\[
 \Hom_X(\QQ_p/\ZZ_p,\mu_{p^\infty})=0.
\]
The same conclusions hold for
\(X_\infty=\Spec R_\infty\), where
\(R_\infty=R[t_1,t_2,\ldots]\) is reduced and nonnoetherian.
In both cases \(\eta_X=0\) on the trivial crystalline test.
Consequently the ordinary crystalline Dieudonn\'e functor is not full
on either base.
\end{theorem}

\subsection{A scalar defined on every PD test}

\begin{proposition}
\label{prop:ch04-reduced-all-test-scalar}
On \(\operatorname{CRIS}(X/\Sigma)\) there is a structural section
\(e\) with
\[
 pe=0,\qquad F_X^*e=0,\qquad e_X=0.
\]
For a test with PD ideal \(J\), choose local lifts \(A,B,C,D\) of the
four coordinates. Its value is
\begin{equation}
 e_{U,T}=\gamma_p(AC)\gamma_p(BD)
              -\gamma_p(AD)\gamma_p(BC).
\label{eq:ch04-reduced-scalar}
\end{equation}
This formula is independent of every lift and natural under every
morphism of PD tests.
\end{proposition}

\begin{proof}
The four cross products lie in \(J\), so all four divided powers are
defined. Replacing \(A\) by \(A+i\), with \(i\in J\), changes the
right side of \eqref{eq:ch04-reduced-scalar} by
\[
 \sum_{j=1}^p\gamma_j(i)
 \bigl(C^j\gamma_{p-j}(AC)\gamma_p(BD)
       -D^j\gamma_{p-j}(AD)\gamma_p(BC)\bigr).
\]
Since \(p-j<p\), the expression in parentheses equals
\[
 \frac{A^{p-j}}{(p-j)!}
 \bigl(C^p\gamma_p(BD)-D^p\gamma_p(BC)\bigr)=0.
\]
Indeed, both terms in the final parentheses are
\(\gamma_p(BCD)\). The factorial is a unit on \(T\).
Interchanging the rows or columns of the matrix
\(\left(\begin{smallmatrix}AC&AD\\BC&BD\end{smallmatrix}\right)\),
and transposing that matrix, gives the same calculation for changes
in \(B,C,D\); only an overall sign can change. One may change the
four lifts successively, since each intermediate cross product still
belongs to \(J\).

Local lifts exist because \(\OO_T\to\OO_U\) is surjective as a map of
sheaves. The formulas agree on overlaps by lift independence and
therefore glue. A PD morphism preserves products and every divided
power, so the resulting sections are natural on all tests. They define
an actual global section of \(\OO_{\rm cris}\).

The factorial and scalar identities give
\begin{align*}
 p!\,\gamma_p(AC)\gamma_p(BD)
   &=(AC)^p\gamma_p(BD)=\gamma_p(ABCD),\\
 p!\,\gamma_p(AD)\gamma_p(BC)
   &=(AD)^p\gamma_p(BC)=\gamma_p(ABCD).
\end{align*}
Thus \(p!e=0\), and cancellation of the unit \((p-1)!\) gives
\(pe=0\).

We also have
\[
 A^p\gamma_p(BD)=B^p\gamma_p(AD),\qquad
 A^p\gamma_p(BC)=B^p\gamma_p(AC),
\]
because the two sides are respectively \(\gamma_p(ABD)\) and
\(\gamma_p(ABC)\). Multiplying \eqref{eq:ch04-reduced-scalar} by
\(A^p\) and applying these two identities shows that \(A^pe=0\).
The same symmetries give
\begin{equation}
 A^pe=B^pe=C^pe=D^pe=0.
\label{eq:ch04-reduced-annihilators}
\end{equation}

To compute the pullback by \(F_X\), the powers
\(A^p,B^p,C^p,D^p\) are valid lifts of the pulled-back coordinates.
Only these four lifts are being chosen; no Frobenius endomorphism of
the mixed-characteristic test ring is needed. The scalar identity
\[
 \gamma_p(s^p)=s^{p(p-1)}\gamma_p(s)\qquad(s\in J)
\]
therefore yields
\[
 F_X^*e=(ABCD)^{p(p-1)}e=0,
\]
using \eqref{eq:ch04-reduced-annihilators} and \(p(p-1)\ge p\).
On the trivial test all four cross products are zero, so \(e_X=0\).
\end{proof}

\begin{lemma}[A finite test detects the section]
\label{lem:ch04-reduced-scalar-nonzero}
The section \(e\) of Proposition~\ref{prop:ch04-reduced-all-test-scalar}
is nonzero.
\end{lemma}

\begin{proof}
Use the finite PD algebra of
Proposition~\ref{prop:pd-all-prime-detector}:
\[
 B=\FF_p[x,y,u,v]/
 (x^3,x^2y,xy^2,y^3,xu,yu,xv,yv,u^2,v^2),
 \qquad K=(x^2,xy,y^2,u,v).
\]
That proposition supplies its full PD structure at every prime and
proves
\[
 \gamma_p(x^2)=u,\qquad\gamma_p(y^2)=v,\qquad
 \gamma_p(xy)=0,\qquad uv\ne0.
\]
In particular \(K^3=0\), and its divided powers satisfy the stronger
bound \(K^{[2p+1]}=0\).
The substitution
\[
 a\longmapsto x,\quad b\longmapsto y,\quad
 c\longmapsto x,\quad d\longmapsto y
\]
defines a map \(R\to B/K\). Hence
\(U=\Spec(B/K)\hookrightarrow T=\Spec B\) is a PD test over \(X\).
It is compatible with the canonical base divided powers: the positive
divided powers of \(p\) in \(\ZZ_p\) are all divisible by \(p\), and
their images in \(B\) vanish. On this actual finite test,
\[
 e_{U,T}=\gamma_p(x^2)\gamma_p(y^2)-\gamma_p(xy)^2
        =uv\ne0.
\]
Thus the section is nonzero, although its value on the trivial test
vanishes.
\end{proof}

\subsection{From the scalar to a Dieudonn\'e morphism}

\begin{lemma}
\label{lem:ch04-reduced-group-hom}
If \(A\) is a reduced \(\FF_p\)-algebra, then
\(\Hom_A(\QQ_p/\ZZ_p,\mu_{p^\infty})=0\).
\end{lemma}

\begin{proof}
A section \(z\) of \(\mu_{p^n}\) satisfies
\((z-1)^{p^n}=z^{p^n}-1=0\), whence \(z=1\) by reducedness.
A morphism from the constant group scheme \(\ZZ/p^n\) to
\(\mu_{p^n}\) is determined by the image of its standard generator,
so it is zero. Restricting a homomorphism of the two p-divisible groups
to every finite level proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ch04-reduced-dieudonne}]
\label{thm:ch04-reduced-dieudonne:proof}
In the polynomial ring over \(\FF_p\),
\[
 (ac,ad,bc,bd)=(a,b)\cap(c,d).
\]
Indeed, membership in either monomial ideal is checked monomial by
monomial; a monomial in their intersection contains a variable from
each pair and hence a cross product. The ideals on the right are prime,
so their intersection is radical. Thus \(R\) is reduced; its displayed
presentation gives finite type.

Under \eqref{eq:ch04-constant-dieudonne}, multiply by the structural
section \(e\). This is a morphism of the underlying crystals. The two
operator-compatibility equations are
\[
 eF_{\mu}=F_{\rm et}F_X^*e,
 \qquad F_X^*e\,V_{\mu}=V_{\rm et}e.
\]
Both reduce to \(pe=F_X^*e\), which holds because both sides vanish.
Thus multiplication by \(e\) is the asserted Dieudonn\'e morphism
\(\eta\). Lemma~\ref{lem:ch04-reduced-scalar-nonzero} proves it is
nonzero, and \(pe=0\) gives \(p\eta=0\).
Lemma~\ref{lem:ch04-reduced-group-hom} proves the required zero
group-Hom statement. Contravariance puts the group homomorphisms in
exactly the opposite direction to \(\eta\).

Every polynomial in \(R_\infty\) belongs to a polynomial ring in
finitely many variables over the reduced ring \(R\), so
\(R_\infty\) is reduced. The ideals
\[
 (t_1)\subsetneq(t_1,t_2)\subsetneq(t_1,t_2,t_3)\subsetneq\cdots
\]
show that it is nonnoetherian. Pull \(\eta\) back along
\(q:X_\infty\to X\). The evaluation map \(t_i\mapsto0\) gives a
section \(s:X\to X_\infty\). If \(q^*\eta\) were zero, then
\(s^*q^*\eta=\eta\) would be zero, a contradiction. All operator and
torsion identities persist under pullback, and the same group-Hom
lemma applies to \(R_\infty\). Finally \(e_X=0\) and its pullback
give the assertion about the trivial values on both bases.
\end{proof}

\subsection{The admissible Hodge filtration}

Recall the exact admissibility condition. If a characteristic-p test
has PD immersion \(U\hookrightarrow T\), Frobenius on \(T\) factors
through a map \(\phi_{U/T}:T\to U\), since \(j^p=p!\gamma_p(j)=0\)
for every section \(j\) of the PD ideal. A locally direct summand
\(\operatorname{Fil}^1M_X\subseteq M_X\) is admissible when, on
every such test,
\[
 \phi_{U/T}^*((\operatorname{Fil}^1M_X)_U)
 =\ker\bigl(F:(F_X^*M)_{U,T}\longrightarrow M_{U,T}\bigr)
\]
inside \(\phi_{U/T}^*M_U\)
\citep[equation (3.1), p.~9]{TomeACh04LauDividedV2}.
For a p-divisible group the Hodge exact sequence is
\[
 0\longrightarrow\Lie(G)^\vee
 \longrightarrow\mathbb D(G)_X
 \longrightarrow\Lie(G^\vee)\longrightarrow0,
\]
and its left-hand term is the admissible summand
\citep[p.~9]{TomeACh04LauDividedV2}.

\begin{corollary}[The filtration does not restore fullness]
\label{cor:ch04-filtered-dieudonne}
For each of \(X\) and \(X_\infty\) in
Theorem~\ref{thm:ch04-reduced-dieudonne}, the functor to ordinary
Dieudonn\'e crystals with their admissible Hodge filtration is not full.
\end{corollary}

\begin{proof}
The Hodge summand of \(\mathbb D(\mu_{p^\infty})_X\) is the whole
rank-one module; that of \(\mathbb D(\QQ_p/\ZZ_p)_X\) is zero.
Their admissibility can also be checked on every characteristic-p
test directly from \eqref{eq:ch04-constant-dieudonne}: the first
operator \(F\) is zero and the second is the identity.
The map \(\eta_X\) is zero, so it preserves these summands.
Consequently \(\eta\) is a nonzero morphism in the filtered target
as well. The group-Hom remains zero. The same argument applies after
pullback to \(X_\infty\).
\end{proof}

The full faithfulness of the forgetful functor from admissibly
filtered to ordinary Dieudonn\'e crystals over a reduced base is
consistent with this calculation
\citep[Lemma~3.2, p.~10]{TomeACh04LauDividedV2}.
It concerns forgetting a filtration, rather than producing a group
homomorphism from a crystalline one. A divided Dieudonn\'e crystal
has additional divided-Frobenius data, which are not part of the target
in the corollary.

\begin{example}[The constant-group form of the nonreduced precursor]
\label{ex:ch04-nonreduced-dieudonne}
Let \(R_0=\FF_p[x,y]/(x^2,xy,y^2)\) and \(X_0=\Spec R_0\).
There is a nonzero morphism
\[
 \mathbb D_{X_0}(\mu_{p^\infty})
 \longrightarrow\mathbb D_{X_0}(\QQ_p/\ZZ_p)
\]
killed by \(p\), whereas
\(\Hom_{X_0}(\QQ_p/\ZZ_p,\mu_{p^\infty})=0\).
Together with Theorem~\ref{thm:ch04-reduced-dieudonne}, this gives
ordinary crystalline nonfullness on each of \(R_0,R,R_\infty\).
For \(R\) and \(R_\infty\), the same failure holds with the admissible
Hodge filtration by Corollary~\ref{cor:ch04-filtered-dieudonne}.
\end{example}

\begin{proof}
The map \(R\to R_0\) defined by
\(a,c\mapsto x\) and \(b,d\mapsto y\) pulls the section \(e\) back to
\[
 e_0=\gamma_p(x^2)\gamma_p(y^2)-\gamma_p(xy)^2,
\]
where the expression on a general test means the same formula in
local lifts of \(x,y\). Its lift independence, naturality,
p-torsion and Frobenius identities follow by pullback from
Proposition~\ref{prop:ch04-reduced-all-test-scalar}.
For the finite algebra \(B\) and PD ideal \(K\) used in
Lemma~\ref{lem:ch04-reduced-scalar-nonzero}, one has
\(B/K=R_0\). The actual test
\(X_0\hookrightarrow\Spec B\) evaluates \(e_0\) to \(uv\ne0\).
The constant-crystal formulas therefore turn \(e_0\) into the
asserted nonzero Dieudonn\'e morphism.

Put \(\mathfrak m=(x,y)\subset R_0\). Every p-power root of unity
in \(R_0\) reduces to \(1\) in \(R_0/\mathfrak m=\FF_p\), so it
belongs to \(1+\mathfrak m\). Since \(\mathfrak m^2=0\), this
multiplicative group is killed by \(p\). A homomorphism of
p-divisible groups supplies compatible roots \(\zeta_n\) with
\(\zeta_n=\zeta_{n+1}^p\). Every \(\zeta_n\) is therefore \(1\),
so the group homomorphism is zero. This argument uses compatibility
at every level, rather than vanishing of the individual finite-level
Hom groups.
\end{proof}

\begin{remark}[Classical antecedent and rational scope]
\label{rem:ch04-reduced-antecedent-scope}
Berthelot--Ogus constructed the nonreduced precursor over
\(\Spec k[x,y]/(x^2,xy,y^2)\): Proposition~(A.2) gives crystalline
torsion, (A.3) gives its annihilation by Frobenius, and (A.4) deduces
Dieudonn\'e nonfullness
\citep[Appendix, pp.~197--198]{TomeACh04BerthelotOgus1983}.
The displayed detector proof there treats \(p\ne2\) and leaves the
modification at \(p=2\) to the reader. Proposition~\ref{prop:pd-all-prime-detector}
supplies the complete all-prime operations, including the mixed
term \(de\,uv\) in
\(\gamma_2(ax^2+bxy+cy^2+du+ev+fuv)\) in characteristic two.
The nonreduced example is also recalled in
\citep[Remark~3.4, p.~11]{TomeACh04LauDividedV2}.

The morphism in Theorem~\ref{thm:ch04-reduced-dieudonne} vanishes
after \(p\) is inverted. For schemes of finite type over a field of
characteristic \(p\), the crystalline Dieudonn\'e functor is fully
faithful up to isogeny
\citep[Theorem~2.1, p.~337]{TomeACh04DeJongMessing1999}.
That theorem applies to \(X\); the present integral counterexample
does not contradict it. No use of that finite-type theorem on
\(X_\infty\) is made.
\end{remark}

\begin{remark}[The scalar vanishes on all canonical Witt tests]
\label{rem:ch04-reduced-witt-evaluation}
For each \(n\geq1\), the augmentation
\(W_n(R)\to R\) is a canonical compatible PD thickening and defines
an actual crystalline test. This construction is given in
\citep[Chapter~IV, Section~3.1 and its consequence, pp.~80--82]
{TomeAGrothBT1974}.
Choose the Teichm\"uller lifts \([a],[b],[c],[d]\) of the four
coordinates. Their cross products vanish, since Teichm\"uller
representatives are multiplicative and
\(ac=ad=bc=bd=0\) in \(R\). Formula~\eqref{eq:ch04-reduced-scalar}
therefore gives
\[
 e_{R,W_n(R)}=0\qquad(n\geq1).
\]
The compatible inverse-limit evaluation on \(W(R)\) is zero as well.
Here \(W(R)\) denotes this completed evaluation; it is not itself a
full-site test, since \(p\) is not locally nilpotent in it.
The same argument applies to \(R_\infty\).

There is also a useful torsion check at the completed level.
For any reduced characteristic-p ring \(A\), Witt Frobenius on
\(W(A)\) is componentwise pth power and hence injective.
Verschiebung is the injective shift of infinite Witt coordinates.
The identity \(p=VF\) consequently shows that \(W(A)\) has no
p-torsion. This explains why a p-torsion crystalline scalar cannot
survive that completed evaluation. The explicit Teichm\"uller
calculation proves the stronger finite-level vanishing, where
p-torsion is present. Lemma~\ref{lem:ch04-reduced-scalar-nonzero}
shows that other PD tests detect the same morphism.
\end{remark}

%% file: chapters/ch04_two_generator_pd_torsion.tex
\section{Divided-power torsion with two generators}
\label{sec:ch04-two-generator-pd-torsion}

The crossing defined by two equations already has integral
divided-power torsion. The obstruction occurs at the second
\(p\)-power level. We give two proofs of nonvanishing: a coefficient
functional on the universal presentation and an explicit
characteristic-\(p\) PD algebra. The first retains every relation of
the envelope; the second detects the same element by a surviving
monomial.

\begin{proposition}
\label{prop:ch04-two-generator-pd-torsion}
Let \(p\) be any prime, and let \(D\) be the compatible PD envelope of
\[
 (p,xy,xz)\subset\ZZ_p[x,y,z],
\]
relative to the canonical divided powers on \(p\ZZ_p\). Put
\[
 q=p^2-p,\qquad
 \tau=z^q\gamma_{p^2}(xy)\gamma_p(xz)
       -y^q\gamma_p(xy)\gamma_{p^2}(xz).
\]
Then \(p\tau=0\) and \(\tau\notin pD\). In particular \(\tau\ne0\),
and its image in \(\widehat D=\varprojlim_nD/p^nD\) is nonzero.
Thus \(\FF_p[x,y,z]/(xy,xz)\) is not PD torsion free.
\end{proposition}

\proofidea
The scalar relation \(z^p\gamma_p(xy)=y^p\gamma_p(xz)\), together
with one factorial coefficient of valuation one, kills \(p\tau\).
For nonvanishing, the universal presentation is multigraded.
In the degree of \(\tau\), reduction modulo \(p\) leaves a corner
coefficient untouched by every defining relation. Alternatively,
two successive divided \(p\)-powers can be realized in a small PD
algebra, where \(\tau\) maps to a nonzero monomial. In either
argument nonvanishing already modulo \(p\) gives survival in the
completion.

\begin{proof}[Annihilation and the coefficient-functional proof]
Set
\[
 \alpha=\frac{(p^2)!}{(p!)^p},\qquad
 \kappa=\frac{(p^2)!}{p!(p!)^p}.
\]
The factorial valuations are \(v_p((p^2)!)=p+1\) and
\(v_p(p!)=1\). Hence \(\alpha\) is \(p\) times a unit of \(\ZZ_p\),
and \(\kappa\) is a unit. The PD identities give
\begin{equation}
 \gamma_p(t)^p=\alpha\gamma_{p^2}(t),\qquad
 \gamma_p(\gamma_p(t))=\kappa\gamma_{p^2}(t).
 \label{eq:ch04-two-generator-factorials}
\end{equation}
Writing \(u=\gamma_p(xy)\), \(v=\gamma_p(xz)\), scalar compatibility
gives \(z^pu=y^pv\). Therefore
\[
 \alpha\tau
   =uv\bigl((z^pu)^{p-1}-(y^pv)^{p-1}\bigr)=0.
\]
Canceling the unit \(\alpha/p\) proves \(p\tau=0\).

We next use the classical relative presentation of a PD envelope
\citep[Lemma 60.2.4, Tag 07HC]{TomeAStacksPDPresentation}.
With \(P=\ZZ_p[x,y,z]\), it gives
\begin{equation}
 D=P\langle U,V\rangle/
 \bigl(U-xy,\ V-xz,\ z^hU^{[h]}-y^hV^{[h]}\ (h\ge1)\bigr).
 \label{eq:ch04-two-generator-envelope}
\end{equation}
Here the angle brackets mean the free compatible PD polynomial
algebra. We verify the entire relative relation ideal, since
retaining only the two linear relations would not suffice.
The general presentation requires divided powers of every relation
\[
 rU+sV-r_0,\qquad rxy+sxz=r_0\in pP.
\]
Reduction modulo \(p\), cancellation of \(x\), and the syzygy of
\(y,z\) in \(\FF_p[x,y,z]\) give
\[
 r=zh+pa,\qquad s=-yh+pb,\qquad r_0=px(ay+bz)
\]
for some \(h,a,b\in P\). Thus the relation equals
\[
 h(zU-yV)+pa(U-xy)+pb(V-xz).
\]
The positive divided powers of its last two summands lie in the
ordinary ideal \((U-xy,V-xz)\): their coefficients are
\(p^n/n!\in p\ZZ_p\). The addition formula reduces the remaining
relations to the divided powers of \(zU-yV\).
To identify their ordinary ideal, put
\[
 G_a(T)=\sum_{n\ge0}\gamma_n(a)T^n.
\]
The addition identity implies
\[
 G_{a-b}=G_aG_b^{-1},\qquad
 G_a-G_b=(G_{a-b}-1)G_b.
\]
Since \(G_b(0)=1\), induction on the coefficient index shows that
the positive coefficients of \(G_{a-b}-1\) and of \(G_a-G_b\)
generate the same ideal. Apply this with \(a=zU\), \(b=yV\).
The result is precisely the last family in
\eqref{eq:ch04-two-generator-envelope}.

Give \(x,y,z\) their three usual degrees, and give \(U,V\) the
degrees of \(xy,xz\), respectively. Put \(s=p^2\), \(r=p\).
The homogeneous part of degree \((s+r,s,s)\) in the free PD
polynomial algebra has the \(\ZZ_p\)-basis
\[
 e_{m,n}
 =x^{s+r-m-n}y^{s-m}z^{s-n}U^{[m]}V^{[n]},
 \qquad
 0\le m,n\le s,\quad m+n\le s+r.
\]
Solving for the three ordinary exponents gives exactly these
bounds. Since every relation in
\eqref{eq:ch04-two-generator-envelope} is homogeneous, all
relations in this part are generated by
\[
 (m+1)e_{m+1,n}-e_{m,n},\qquad
 (n+1)e_{m,n+1}-e_{m,n},
\]
whenever the displayed indices exist, and by
\begin{equation}
 \binom{m+h}{h}e_{m+h,n}
       -\binom{n+h}{h}e_{m,n+h},
 \quad
 \begin{gathered}
 h>0,\quad m+h\le s,\quad n+h\le s,\\
 m+n+h\le s+r.
 \end{gathered}
 \label{eq:ch04-two-generator-degree-relations}
\end{equation}
Indeed, these are all homogeneous monomial multiples of the
three families in the presentation.

Reduce this free module modulo \(p\), and let \(\lambda\) take the
coefficient of \(e_{s,r}\). An incoming linear relation has
coefficient \(s\) or \(r\), both zero modulo \(p\); there is no
outgoing one because \(s+r\) is the largest permitted sum. If
\(e_{s,r}\) is the first term of
\eqref{eq:ch04-two-generator-degree-relations}, then
\(0<h\le s-r<s\), and its coefficient
\(\binom{s}{h}\) is zero modulo \(p\), since \(s=p^2\).
It cannot be the second term: the first would require
\(s+h\le s\). Thus \(\lambda\) annihilates every relation.
But
\[
 \tau=e_{s,r}-e_{r,s},\qquad \lambda(\tau)=1.
\]
This proves \(\tau\notin pD\), including when \(p=2\).
Its image in \(\widehat D\) has nonzero first coordinate in
\(D/pD\), so is nonzero. No separatedness assertion about
\(D\to\widehat D\) is needed.
\end{proof}

\subsection{An explicit PD algebra detecting the same torsion}

The second proof uses the full \(p\)-operation criterion:
in characteristic \(p\), a map \(\delta:J\to J\) determines
divided powers precisely when
\[
 j^p=0,\qquad \delta(aj)=a^p\delta(j),\qquad
 \delta(j+j')=\delta(j)+\delta(j')+C_p(j,j'),
\]
where
\[
 C_p(j,j')=\sum_{i=1}^{p-1}\frac{j^i(j')^{p-i}}{i!(p-i)!}.
\]
This is the classical criterion
\citep[Lemma 23.5.3, Tag 07GS]{TomeAPDStacksPOperation}.
The scalar identity concerns every element of the ambient ring.
At \(p=2\), the addition correction is \(jj'\).

\proofidea
Begin with a truncated free PD algebra in two variables, retaining
their first divided \(p\)-powers. Impose the two scalar relations
forced by \(z(xy)=y(xz)\), then add a square-zero variable \(x\).
A semilinear map from \((y,z)\) specifies the divided \(p\)-powers
of \(xy,xz\). After verifying the full criterion, an ordinary
monomial quotient detects \(\tau\).

\begin{proof}[PD-detector proof of nonvanishing]
Let \(k=\FF_p\), \(S=k[y,z]\). In the free PD algebra
\(S\langle U,V\rangle\), quotient by all
\(\gamma_n(U),\gamma_n(V)\) with \(n\ge p^2\).
This ideal is PD stable by the iteration, scalar and addition
identities. The quotient has basis
\(\gamma_i(U)\gamma_j(V)\), \(0\le i,j<p^2\).
Putting \(A=\gamma_p(U)\), \(B=\gamma_p(V)\), its underlying ring
is
\[
 H_0=S[U,V,A,B]/(U^p,V^p,A^p,B^p).
\]
Indeed, for \(0\le i,j<p\),
\[
 U^iA^j=\frac{(i+pj)!}{(p!)^j}\gamma_{i+pj}(U),
\]
and the coefficient has \(p\)-adic valuation \(j-j=0\);
the same calculation applies to \(V,B\).
The resulting \(p\)-operation satisfies
\[
 \delta_0(U)=A,\quad\delta_0(V)=B,\quad
 \delta_0(A)=\delta_0(B)=0.
\]

Put
\[
 r=z^pU-y^pV,\qquad t=z^{p^2}A-y^{p^2}B,\qquad
 H=H_0/(r,t).
\]
The ideal \((r,t)\) is PD stable. In fact
\[
 \delta_0(r)=t+C_p(z^pU,-y^pV)\in(r,t).
\]
Modulo \(r\), each term in the correction is a multiple of
\((z^pU)^p=0\). Likewise
\(\delta_0(t)=C_p(z^{p^2}A,-y^{p^2}B)\in(t)\).
The scalar and addition identities extend stability from the
generators to their ideal. Iterating \(\delta_0\) and using
base-\(p\) digit decompositions gives stability under every
divided power. Write \(J_H=(U,V,A,B)H\), and let
\(\epsilon:H\to S\) be the split augmentation.

Form \(C=H\oplus xS\), with multiplication
\[
 (h+xf)(h'+xf')=hh'+x\bigl(\epsilon(h)f'
                                  +\epsilon(h')f\bigr).
\]
Thus \(x^2=xJ_H=0\). The ideal to receive the divided powers is
\[
 J=J_H\oplus x(y,z).
\]
Define
\[
 \phi:(y,z)\longrightarrow J_H,\qquad
 \phi(ay+bz)=a^pU+b^pV.
\]
The syzygies of \((y,z)\) over \(S\) are generated by \((z,-y)\).
Their images are multiples of \(z^pU-y^pV=0\), so \(\phi\) is
well defined, additive and Frobenius-semilinear.
For \(h\in J_H\), \(f\in(y,z)\), set
\[
 \delta_C(h+xf)=\delta_H(h)+\phi(f).
\]

We check the criterion in the whole ring \(C\).
First \((h+xf)^p=0\), because \(h^p=0\) and \(x^2=0\).
Write an arbitrary scalar as \(a=a_0+i+xg\), where
\(a_0,g\in S\), \(i\in J_H\). Then
\[
 a(h+xf)=(a_0+i)h+xa_0f,\qquad a^p=a_0^p,
\]
so
\[
 \delta_C(a(h+xf))
  =(a_0+i)^p\delta_H(h)+a_0^p\phi(f)
  =a^p\delta_C(h+xf).
\]
Finally \(xS\) is square zero and annihilates \(J_H\), whence
\[
 (h+xf)^i(h'+xf')^{p-i}=h^i(h')^{p-i}
 \quad(1\le i<p).
\]
The addition identity for \(\delta_H\) and additivity of \(\phi\)
give the required addition identity for \(\delta_C\).
This includes its quadratic correction at \(p=2\).
Consequently \(J\) has divided powers with
\[
 \gamma_p(xy)=U,\quad\gamma_p(xz)=V,\quad
 \gamma_p(U)=A,\quad\gamma_p(V)=B.
\]

The map \(\ZZ_p[x,y,z]\to C\) respects the canonical base
divided powers: every \(p^na^n/n!\), \(n\ge1\), lies in
\(p\ZZ_p\) and maps to zero. It therefore induces a PD map
\(D\to C\). By \eqref{eq:ch04-two-generator-factorials}, this map
sends \(\tau\) to
\[
 \overline\kappa^{-1}
       \bigl(z^{p^2-p}AV-y^{p^2-p}UB\bigr),
 \qquad \overline\kappa\in k^\times.
\]
Take the ordinary ring quotient setting \(x=y=U=B=0\).
It is
\[
 T=k[z,A,V]/(A^p,V^p,z^{p^2}A).
\]
The image of the displayed parenthesis is
\(z^{p^2-p}AV\). It is divisible by none of the three generators
of the monomial ideal, and hence is nonzero. This quotient is
used only as an ordinary ring map; the PD structure was
established on \(C\) beforehand.
Since \(pC=0\), the map \(D\to C\) factors through \(D/pD\).
It proves \(\tau\notin pD\), and completion follows from the
first-coordinate argument already given.
\end{proof}

For \(p=2\), the last detector is
\(\FF_2[z,A,V]/(A^2,V^2,z^4A)\), and its witness is \(z^2AV\).
The proposition concerns torsion in the PD envelope. It makes
no assertion that \(\tau\) is horizontal or defines a morphism
of Dieudonn\'e crystals.

\subsection{A countable family of divided-power torsion classes}

Proposition~\ref{prop:ch04-two-generator-pd-torsion} gives the first class.
There is an independent class at every subsequent adjacent pair
of \(p\)-power levels, and the same complete presentation detects
the whole family.

\begin{proposition}[Independent divided-power torsion classes]
\label{prop:ch04-countable-pd-torsion}
Let \(p\) be a prime, let \(P=\ZZ_p[x,y,z]\), and let \(D\) be the
divided-power envelope of \((p,xy,xz)\), compatible with the
canonical divided powers on \((p)\). For every integer \(j\geq1\),
put \(r_j=p^j\), \(s_j=p^{j+1}\), and
\[
 \tau_j=z^{s_j-r_j}\gamma_{s_j}(xy)\gamma_{r_j}(xz)
       -y^{s_j-r_j}\gamma_{r_j}(xy)\gamma_{s_j}(xz).
\]
Then \(p\tau_j=0\) and \(\tau_j\notin pD\). The maps sending the
\(j\)-th standard basis vector to \(\tau_j\), or to its image in
the \(p\)-adic completion \(\widehat D\), are injective additive maps
\[
 \bigoplus_{j\geq1}\FF_p\longrightarrow D,
 \qquad
 \bigoplus_{j\geq1}\FF_p\longrightarrow\widehat D.
\]
\end{proposition}

\resultstatus{\textit{Origin:} new here. \textit{Scope:} proved for every prime and every
integer \(j\geq1\), with finite-support independence in both rings.}

\proofidea
At every adjacent pair of \(p\)-power levels, a factorial coefficient
is \(p\) times a unit. The corner of the corresponding homogeneous
component is still untouched modulo \(p\) by every defining
relation. Distinct multidegrees separate finite combinations, and
the first projection of the completion preserves these detectors.

\begin{proof}
Fix \(j\geq1\), and abbreviate \(r=r_j\), \(s=s_j=pr\).
Set \(u=\gamma_r(xy)\), \(v=\gamma_r(xz)\), and
\[
 \alpha=\frac{s!}{(r!)^p}.
\]
The factorial valuation formula gives
\[
 v_p(\alpha)=\frac{s-1-p(r-1)}{p-1}=1.
\]
The divided-power identities give
\(u^p=\alpha\gamma_s(xy)\),
\(v^p=\alpha\gamma_s(xz)\), and \(z^ru=y^rv\).
Consequently
\[
 \alpha\tau_j
 =uv\bigl((z^ru)^{p-1}-(y^rv)^{p-1}\bigr)=0.
\]
Since \(\alpha/p\) is a unit of \(\ZZ_p\), this proves
\(p\tau_j=0\).

We use the exact presentation
\eqref{eq:ch04-two-generator-envelope}, already proved above
as a quotient by an ordinary ideal. Give \(x,y,z\) their
standard degrees in \(\ZZ^3\), and put
\[
 \deg(U)=(1,1,0),\qquad \deg(V)=(1,0,1).
\]
Every defining relation is homogeneous. In degree \((s+r,s,s)\),
the free divided-power algebra before taking the quotient has
the \(\ZZ_p\)-basis
\[
 e_{m,n}=x^{s+r-m-n}y^{s-m}z^{s-n}U^{[m]}V^{[n]},
 \quad 0\leq m,n\leq s,\quad m+n\leq s+r.
\]
Multiplying each defining relation by every monomial of its
complementary degree shows that the entire relation submodule
in this degree is generated by
\begin{align*}
 &(m+1)e_{m+1,n}-e_{m,n},\\
 &(n+1)e_{m,n+1}-e_{m,n},\\
 &\binom{m+h}{h}e_{m+h,n}-\binom{n+h}{h}e_{m,n+h}.
\end{align*}
For the first two families both displayed basis elements must
exist. In the third family, \(m,n\geq0\), \(h>0\),
\(m+h,n+h\leq s\), and \(m+n+h\leq s+r\).
These are all homogeneous monomial multiples of the generators
of the ordinary ideal, so the list contains every relation.

Reduce modulo \(p\) and extract the coefficient of \(e_{s,r}\).
This functional kills every relation. In the first two families,
its incoming coefficients are \(s\) and \(r\), which are
divisible by \(p\); the corner cannot be an outgoing term
because its indices already sum to \(s+r\).
If it is the first term of a third-family relation, then
\(m=s-h\), \(n=r\), and \(0<h\leq s-r<s\).
Its coefficient is \(\binom{s}{h}\), divisible by \(p\)
because \(s\) is a power of \(p\).
It cannot be the second term: that would give \(m=s\),
contradicting \(m+h\leq s\).

We therefore obtain a well-defined linear functional on the
homogeneous component of \(D/pD\), with
\[
 \lambda_j(\tau_j)=\lambda_j(e_{s,r}-e_{r,s})=1.
\]
In particular \(\tau_j\notin pD\).
For distinct \(j\) the degrees \((s_j+r_j,s_j,s_j)\) are
distinct. Extend \(\lambda_j\) by zero on the other homogeneous
components. These functionals detect every nonzero finite
\(\FF_p\)-linear combination of the classes \(\tau_j\).
Together with \(p\tau_j=0\), this proves the first injection.

The composite of the canonical map
\(D\to\widehat D=\varprojlim_nD/p^nD\) with the first projection
\(\widehat D\to D/pD\) is reduction modulo \(p\).
Hence the same functionals detect every nonzero finite
combination of the images of the \(\tau_j\), proving the
second injection.
\end{proof}

\begin{remark}[The initial index and the completion]
\label{rem:ch04-countable-pd-boundary}
The corresponding expression at \(j=0\) vanishes:
\[
 \tau_0=x\bigl(z^p\gamma_p(xy)-y^p\gamma_p(xz)\bigr)=0,
\]
since both terms in parentheses equal \(\gamma_p(xyz)\).
The corner functional also fails there: its incoming coefficient
\(r=1\) is not divisible by \(p\).
At \(j=1\) the proposition recovers the class in
Proposition~\ref{prop:ch04-two-generator-pd-torsion};
both proofs given there remain available.
The direct sums above concern finite linear combinations.
The argument asserts neither an injection of an infinite product
nor injectivity of the whole map \(D\to\widehat D\).
\end{remark}

%% file: chapters/ch04_positive_classes.tex
\section[Positive integral classes]{Positive integral classes and divided Dieudonn\'e crystals}
\label{sec:ch04-positive-classes}

Fix a prime \(p\). All ordinary Dieudonn\'e crystals in this section
are finite locally free crystals on the full compatible crystalline
site over \((\Spec\ZZ_p,(p),\gamma_{\rm can})\), with operators
\(F,V\) satisfying \(FV=VF=p\). We write
\(\operatorname{DC}(X)\) for their category. The functor
\(\mathbb D_X\) is contravariant; thus its map on morphisms has the
order
\[
 \Hom_X(G,H)\longrightarrow
 \Hom_{\operatorname{DC}(X)}(\mathbb D_X(H),\mathbb D_X(G)).
\]

For an \(\FF_p\)-scheme \(X\), an admissible filtration on \(M\)
is a locally direct summand \(L\subset M_X\) such that, for every
characteristic-\(p\) PD test \((U,T,\delta)\),
\begin{equation}
 \phi_{U/T}^*(L|_U)
 =\ker\bigl(F:\phi^*M_{(U,T)}\longrightarrow M_{(U,T)}\bigr).
 \label{eq:ch04-positive-admissibility}
\end{equation}
Here \(\phi_{U/T}:T\to U\) is the factorization of absolute Frobenius
through the PD closed immersion; it exists because every element of
a PD ideal in characteristic \(p\) has \(p\)-th power zero.
Write \(\operatorname{DF}(X)\) for crystals with this filtration.
These are the conventions of \citet[\S3, pp.~8--9]{TomeACh04LauDividedV2}.

\subsection{The classical positive theorems}

\begin{definition}
\label{def:ch04-positive-ring-conditions}
An \(\FF_p\)-algebra \(R\) is \emph{\(F\)-finite} if its Frobenius
endomorphism is finite. It is \emph{\(F\)-nilpotent} if the ideal
\(\ker(F_R)\) is nilpotent. For schemes this last condition is imposed
on affine open charts: locally, one exponent annihilates the whole
ideal. In particular every reduced ring is \(F\)-nilpotent.

A family \((x_i)_{i\in I}\) is a \emph{\(p\)-basis} of \(R\) if
the homomorphism
\[
 R[T_i:i\in I]/(T_i^p-x_i:i\in I)\longrightarrow R,
 \qquad r\longmapsto r^p,\quad T_i\longmapsto x_i,
\]
is an isomorphism. The family may be infinite.

Suppose that \(p\) is nilpotent in a ring \(R\). Choose a surjection
\(A\to R\), with \(A\) \(p\)-complete and \(\ZZ_p\)-flat and
\(A/pA\) admitting a \(p\)-basis. Let \(D\) be the \(p\)-completion
of its PD envelope compatible with the canonical powers of \(p\).
The ring \(R\) is \emph{PD torsion free} if \(D\) has no \(p\)-torsion.
This condition is independent of the presentation. It can equivalently
be tested using a polynomial \(\ZZ_p\)-algebra surjecting onto \(R\),
followed by PD envelope and \(p\)-completion.
\end{definition}

The first two conventions are \citet[equation~(2.1) and
Definition~2.5, pp.~6--7]{TomeACh04LauDividedV2}. Presentation
independence is Proposition~4.2, pp.~11--12, of the same paper.
The ideal-power condition in \(F\)-nilpotence is essential: elementwise
nilpotence alone holds for every Frobenius kernel.
A finitely generated Frobenius kernel is nilpotent, since its
generators have \(p\)-th power zero. Thus every locally Noetherian
\(\FF_p\)-scheme is \(F\)-nilpotent.

\begin{theorem}[Positive classification theorems]
\label{thm:ch04-positive-crystals}
The ordinary crystalline Dieudonn\'e functor is fully faithful in
each of the following situations.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(X\) is locally the spectrum of an \(\FF_p\)-algebra \(R\)
for which \(L_{R/\ZZ_p}\) has Tor amplitude in \([-1,0]\).
Its essential image consists exactly of the crystals admitting an
admissible filtration. Such a filtration is unique, and every
ordinary crystal morphism between such objects preserves it.
\item \(X\) locally admits a \(p\)-basis. In this case every
ordinary Dieudonn\'e crystal occurs.
\item \(X\) is an excellent locally Noetherian
\(\FF_p\)-scheme whose local rings are complete intersections.
\item \(X\) is reduced, \(F\)-finite and PD torsion free.
Its essential image consists exactly of the crystals admitting an
admissible filtration. The same essential-image statement holds
for \(F\)-finite locally Noetherian local complete intersections,
without a reducedness assumption.
\end{enumerate}
\end{theorem}

\begin{proof}[Identification with the classification theorems]
In (i), the rings are quasisyntomic: the completeness and bounded
\(p\)-torsion conditions in the general definition are automatic
when \(pR=0\). The prismatic antiequivalence is
\citet[Theorem~4.74, p.~61]{TomeACh04AnschutzLeBras2023}, and its
comparison with the crystalline functor is Theorem~4.44, p.~40.
Lemma~4.43 identifies the structural rings and the first
Nygaard and crystalline ideals. On quasiregular semiperfect covers
the common ring is the \(p\)-torsion-free ring \(A_{\rm crys}(R)\),
as recalled before Lemma~3.27, p.~21. Proposition~4.29, p.~31,
identifies windows over this frame fully faithfully with the
admissible prismatic objects. On the crystalline side the same
windows give filtered ordinary crystals by
\citet[Proposition~8.15, p.~31]{TomeACh04LauDividedV2}.
The equivalence of the underlying finite locally free sheaves and
descent are Lemmas~8.6 and~7.5, pp.~28 and~25, of that paper.
The resulting filtration is precisely
\eqref{eq:ch04-positive-admissibility}. Its uniqueness and preservation
by ordinary morphisms also follow from the full embedding of
filtered objects into admissible prismatic objects
\citep[Definitions~1.7--1.8 and Remark~1.9, p.~5]
{TomeACh04AnschutzLeBras2023}.

Assertion (ii) is \citet[Theorem~7.6, p.~25]{TomeACh04LauDividedV2};
Lemma~3.3, pp.~10--11, identifies the filtered and ordinary targets.
Assertion (iii) is
\citet[Theorem~4.6, p.~345]{TomeACh04DeJongMessing1999}.
For (iv), \citet[Theorem~7.9, p.~26]{TomeACh04LauDividedV2}
gives equivalence with filtered crystals over every \(F\)-finite,
\(F\)-nilpotent, PD-torsion-free \(\FF_p\)-scheme. Reducedness makes
\(F\)-nilpotence automatic. Lemma~3.2, p.~10, makes the forgetful
functor fully faithful for a reduced base or a locally Noetherian
local complete intersection. Corollary~7.10, p.~27, supplies the
filtered equivalence in the \(F\)-finite local-complete-intersection
case. These statements give the asserted essential images.
\end{proof}

\begin{theorem}[Divided classification and the integral Hom bound]
\label{thm:ch04-divided-target}
Let \(X\) be an \(F\)-finite, \(F\)-nilpotent \(\FF_p\)-scheme.
The functor from \(p\)-divisible groups to \emph{divided}
Dieudonn\'e crystals is an equivalence. A divided crystal retains
the divided Frobenius on the filtration.
In particular this applies to every \(F\)-finite locally Noetherian
\(\FF_p\)-scheme.

For \(p\)-divisible groups \(G,H\) over \(X\), the integral map
\begin{equation}
 \Hom_X(G,H)\longrightarrow
 \Hom_F(\mathbb D_X(H),\mathbb D_X(G))
 \label{eq:ch04-divided-integral-hom}
\end{equation}
is injective and has cokernel annihilated by \(p\). The same is true
with \(\Hom_{F,V}\) as target. Consequently the ordinary crystalline
functor is fully faithful after tensoring its Hom groups with
\(\QQ_p\).
\end{theorem}

The equivalence is \citet[Theorem~9.3, p.~32]{TomeACh04LauDividedV2}.
The Hom assertion is Corollary~9.5, p.~33: more generally, its bound
is \(p^r\) when \(p^r\OO_X=0\) and the special fiber is
\(F\)-finite and \(F\)-nilpotent. The \(F,V\)-compatible subgroup
inherits the bound because all group-induced morphisms respect
\(V\). Forgetting the divided operator in this theorem does not
assert integral fullness for an arbitrary ordinary target.

\subsection{Saturation and gluing over reduced excellent schemes}

\begin{lemma}
\label{lem:ch04-reduced-crystal-faithfulness}
The ordinary crystalline Dieudonn\'e functor is faithful over every
reduced \(\FF_p\)-scheme.
\end{lemma}

\begin{proof}
Work on an affine chart \(\Spec R\), and let \(g:G\to H\) satisfy
\(\mathbb D(g)=0\). Base change to an algebraic closure of each
residue field. The perfect-field equivalence, a case of
Theorem~\ref{thm:ch04-positive-crystals}(ii), gives zero on every such
fiber. At level \(n\), the difference between the coordinate maps
of \(g:G[p^n]\to H[p^n]\) and the zero group morphism takes values
in the finite projective \(R\)-module \(\OO(G[p^n])\).
It vanishes over every residue field. Locally trivialize this module;
each coordinate belongs to every prime ideal of \(R\), hence is zero
because \(R\) is reduced. Thus every finite-level map is zero.
This proves the assertion and also gives faithfulness over an
imperfect field by passage to its algebraic closure.
\end{proof}

\begin{lemma}
\label{lem:ch04-pd-torsion-free-hom}
Let \(X\) be a PD-torsion-free \(\FF_p\)-scheme. The Hom group
between any two finite locally free crystals on its full compatible
crystalline site has no \(p\)-torsion.
\end{lemma}

\begin{proof}
On \(X=\Spec R\), choose a polynomial lift \(A\to R\), let \(D\)
be its uncompleted compatible PD envelope, and put
\(D_n=D/p^nD\), \(\widehat D=\varprojlim_nD_n\).
The pairs \((X,\Spec D_n)\) are actual crystalline tests.
The compatible values of a finite locally free crystal give a
finite projective module over \(\widehat D\). Indeed, choose an
idempotent matrix presenting its value modulo \(p\), lift the
idempotent through the nilpotent transition kernels, and lift the
identifications with the given modules compatibly. The resulting
idempotent over \(\widehat D\) has the prescribed reductions.
The completed Hom module is therefore a direct summand of a finite
matrix module over \(\widehat D\), and has no \(p\)-torsion.

If \(pu=0\) for a crystal morphism \(u\), its completed evaluation
and all its evaluations on \(D_n\) vanish. These tests detect \(u\)
on the full site. On any affine test \((U,T)\) with \(p^n\OO_T=0\),
lift the images of the polynomial generators of \(A\) to
\(\Gamma(T,\OO_T)\). The relations defining \(R\) land in the test
PD ideal, so the universal property gives a PD map
\(D_n\to\Gamma(T,\OO_T)\). The crystal property pulls the zero
evaluation back to \(T\). Affine opens cover every test, proving
\(u=0\). The argument is local on \(X\).
\end{proof}

\begin{lemma}[Saturation]
\label{lem:ch04-crystalline-saturation}
Suppose that \(X\) is reduced and PD torsion free. If
\[
 \mathbb D(g)=p\alpha,
 \qquad g:G\to H,\quad
 \alpha:\mathbb D(H)\to\mathbb D(G),
\]
then there is a unique \(h:G\to H\) with \(g=ph\) and
\(\mathbb D(h)=\alpha\).
\end{lemma}

\begin{proof}
On every geometric fiber, the perfect-field equivalence represents
\(\alpha\) by a group homomorphism. Hence \(g\) kills \(G[p]\) on
every geometric fiber. The finite-projective argument in
Lemma~\ref{lem:ch04-reduced-crystal-faithfulness} shows that
\(g|_{G[p]}=0\) over \(X\).
The fppf epimorphism \([p]:G\to G\) has kernel \(G[p]\), so \(g\)
factors uniquely as \(h\circ[p]\).
At level \(n\), lift a section of \(G[p^n]\) fppf locally through
\(G[p^{n+1}]\), apply \(g\), and use \(g(G[p])=0\).
This proves independence of the lift, membership in \(H[p^n]\),
and compatibility of the resulting finite-level maps. Thus \(h\)
is a homomorphism of \(p\)-divisible groups.
Now \(p\mathbb D(h)=p\alpha\), and
Lemma~\ref{lem:ch04-pd-torsion-free-hom} permits cancellation of \(p\).
\end{proof}

\begin{theorem}[Reduced excellent PD-torsion-free bases]
\label{thm:ch04-reduced-pd-excellent}
Let \(X\) be a reduced excellent locally Noetherian
\(\FF_p\)-scheme which is PD torsion free. The ordinary crystalline
Dieudonn\'e functor over \(X\) is fully faithful.
\end{theorem}

\begin{proof}
Over an excellent local ring of characteristic \(p\), the functor
is fully faithful up to isogeny by
\citet[Proposition~4.4, p.~344]{TomeACh04DeJongMessing1999}.
That proposition has no local-complete-intersection hypothesis.
For an integral crystalline morphism \(\alpha\), it supplies a group
morphism \(g\) with \(\mathbb D(g)=p^n\alpha\), first after inverting
\(p\). The difference is \(p\)-power torsion, so the equality already
holds integrally by Lemma~\ref{lem:ch04-pd-torsion-free-hom}.
Repeated application of Lemma~\ref{lem:ch04-crystalline-saturation}
represents \(\alpha\) integrally. This proves full faithfulness over
every local ring of \(X\); localization preserves PD torsion freeness,
as also proved in Lemma~\ref{lem:ch04-pd-permanence} below.

We give the global gluing explicitly. Work on \(X=\Spec R\).
For every maximal ideal \(\mathfrak n\), let
\(g_{\mathfrak n}:G_{R_{\mathfrak n}}\to H_{R_{\mathfrak n}}\)
be the unique morphism inducing \(\alpha_{R_{\mathfrak n}}\).
Let \(\mathfrak q_1,\ldots,\mathfrak q_s\) be the minimal primes.
Since \(R\) is reduced and Noetherian, its total quotient ring is
\[
 Q(R)=\prod_{i=1}^sK_i,
 \qquad K_i=\operatorname{Frac}(R/\mathfrak q_i).
\]
If \(\mathfrak q_i\) lies in two maximal ideals, the two local
morphisms agree over \(K_i\) by crystalline faithfulness over a field.
They therefore define one generic group morphism on each component.

At level \(n\), put
\[
 M_n=\Hom_R\bigl(\OO(H[p^n]),\OO(G[p^n])\bigr).
\]
It is a finite projective \(R\)-module. The generic coordinate maps
give \(v_n\in M_n\otimes_RQ(R)\). Choose a nonzerodivisor \(s\in R\)
clearing its finitely many denominators, and write \(w=sv_n\in M_n\).
For every maximal \(\mathfrak n\), the localization \(w_{\mathfrak n}\)
equals \(s\) times the coordinate map of \(g_{\mathfrak n}[p^n]\).
Indeed, they have the same generic image, and a finite projective
module over the reduced ring \(R_{\mathfrak n}\) injects into its
generic localization. The class of \(w\) in \(M_n/sM_n\) thus vanishes
at every maximal localization. It is zero. Hence \(w=sv\) for
\(v\in M_n\), and injectivity of multiplication by \(s\) shows
\(v=v_n\). Thus the generic map is defined over \(R\).

The unit, multiplication, comultiplication and counit identities for
this coordinate map hold at every maximal localization, so they hold
over \(R\). The maps for different \(n\) are compatible for the same
reason. They define a homomorphism \(g:G\to H\).

It remains to check \(\mathbb D(g)=\alpha\) on actual tests.
Their difference vanishes after every localization \(R\to R_{\mathfrak n}\).
Take an affine test \((U,T)\). Its PD ideal is nil: if \(p^r=0\),
then \(z^m=m!\gamma_m(z)=0\) once the \(p\)-adic valuation of \(m!\)
is at least \(r\). Thus \(U\hookrightarrow T\) is a homeomorphism.
At a point \(t\in T\), choose a maximal ideal \(\mathfrak n\) of \(R\)
containing the image of the corresponding point of \(U\).
Localize \(T\) by lifts of all elements of \(R\setminus\mathfrak n\).
These lifts avoid the prime of \(t\), and the resulting pair is a
test over \(R_{\mathfrak n}\). The difference vanishes there, and hence
at the stalk at \(t\). It vanishes on \(T\), as required.

Finally, the affine morphisms glue on \(X\): uniqueness follows
from Lemma~\ref{lem:ch04-reduced-crystal-faithfulness}, and morphisms
and compatibilities of the finite-level group schemes glue.
No assertion that an infinite-level morphism spreads to one common
open neighborhood is needed.
\end{proof}

\subsection{A partially perfected crossing}

Put \(k=\FF_p\) and
\begin{equation}
 P=k[a^{1/p^\infty},b^{1/p^\infty}],\qquad
 \mathfrak m=\ker(P\to k),\qquad
 R_\star=P\times_k k[c,d],
 \label{eq:ch04-perfect-branch-ring}
\end{equation}
where both maps to \(k\) are the augmentations.
Write \(a_n=a^{1/p^n}\), \(b_n=b^{1/p^n}\). We shall prove that
\(R_\star\) is reduced, \(F\)-finite and PD torsion free, while its
cotangent complex over \(\ZZ_p\) does not have Tor amplitude
\([-1,0]\). In particular the fourth positive class in
Theorem~\ref{thm:ch04-positive-crystals} reaches beyond the first.

Consider the flat root tower
\[
 B=\varinjlim_n\ZZ_p[a_n,b_n],\qquad
 a_n\longmapsto a_{n+1}^p,\quad b_n\longmapsto b_{n+1}^p.
\]
The transition maps are finite free. The monomials \(a^rb^s\), with
\(r,s\in\ZZ[1/p]_{\geq0}\), form a \(\ZZ_p\)-basis of \(B\).
Let \(\mathfrak m_B=\ker(B\to\ZZ_p)\). This ideal is the span of
the nonconstant monomials, is \(p\)-saturated, and satisfies
\(\mathfrak m_B^2=\mathfrak m_B\). Set
\[
 A=B[c,d],\qquad L=\mathfrak m_B(c,d),\qquad I=(p,L).
\]
Then \(A/I=R_\star\), and
\(A/L=B\times_{\ZZ_p}\ZZ_p[c,d]\).
Both \(L\) and \(L^2=\mathfrak m_B(c,d)^2\) are spans of specified
monomials, so their quotients in \(A\) have no \(p\)-torsion.

\begin{lemma}[The exact PD envelope over the root tower]
\label{lem:ch04-perfect-branch-envelope}
Let \(D\) be the uncompleted compatible PD envelope of \(I\subset A\).
In the free PD polynomial algebra \(B\langle c,d\rangle\), write
\(c^{[i]}d^{[j]}\) for the divided monomial basis. Then
\begin{equation}
 D\simeq C:=
 A+\sum_{i+j>0}\mathfrak m_Bc^{[i]}d^{[j]}
 \ \subset B[1/p][c,d].
 \label{eq:ch04-perfect-branch-envelope}
\end{equation}
In particular \(D\) and its \(p\)-adic completion have no
\(p\)-torsion.
\end{lemma}

\begin{proof}
The free PD polynomial algebra embeds in \(B[1/p][c,d]\), since
\(B\) has no \(p\)-torsion. The coefficient module of \(C\) in
degree \((i,j)\) is \((i!j!)B+\mathfrak m_B\) for \(i+j>0\).
The integer coefficients in the divided-monomial product formula
show that \(C\) is a subring. Its kernel over \(R_\star\) is
\[
 K=pC+\sum_{i+j>0}\mathfrak m_Bc^{[i]}d^{[j]}.
\]
It carries the rational divided powers. For \(pz\), the coefficient
\(p^n/n!\) belongs to \(p\ZZ_p\). For
\(z=u c^{[i]}d^{[j]}\), with \(u\in\mathfrak m_B\) and \(i+j>0\),
the formula is
\begin{equation}
 \gamma_n(z)=
 \frac{(ni)!(nj)!}{n!(i!j!)^n}\,
 u^n c^{[ni]}d^{[nj]}.
 \label{eq:ch04-perfect-branch-divided-coefficient}
\end{equation}
The coefficient is an integer. If \(i>0\), factor it as
\((ni)!/(n!(i!)^n)\) times \((nj)!/(j!)^n\); the first counts
partitions into equal blocks and the second is a multinomial
coefficient. If \(i=0\), use \(j>0\) instead.
The addition and scalar laws now show that all divided powers of
\(K\) remain in \(K\). The rational identities give the PD axioms
and compatibility with the canonical powers of \(p\).
The universal property gives a PD map \(\varphi:D\to C\).

We construct its inverse without cancelling factorials in \(D\).
Fix \(i,j\geq0\), put \(N=i+j>0\), and choose \(q\) with
\(p^q\geq N\). On the ideal \(I_n=(a_n,b_n)\subset B\), prescribe
\begin{align}
 \theta_{ij}(a_n)
 &=a_{n+q}^{p^q-N}
   \gamma_i(a_{n+q}c)\gamma_j(a_{n+q}d),\notag\\
 \theta_{ij}(b_n)
 &=b_{n+q}^{p^q-N}
   \gamma_i(b_{n+q}c)\gamma_j(b_{n+q}d).
 \label{eq:ch04-perfect-branch-theta}
\end{align}
The pair \(a_n,b_n\) is regular because \(B\) is flat over
\(\ZZ_p[a_n,b_n]\). Its ideal therefore has the single Koszul
relation. To check this relation in \eqref{eq:ch04-perfect-branch-theta},
write \(\alpha=a_{n+q}\), \(\beta=b_{n+q}\), \(h=p^q\).
The difference is
\[
 (\alpha\beta)^{h-N}
 \bigl(\beta^N\gamma_i(\alpha c)\gamma_j(\alpha d)
       -\alpha^N\gamma_i(\beta c)\gamma_j(\beta d)\bigr)=0.
\]
Both terms in parentheses equal
\(\gamma_i(\alpha\beta c)\gamma_j(\alpha\beta d)\), by the scalar
law. Thus the prescription is \(B\)-linear on \(I_n\).

Increasing \(q\) does not change it: substituting
\(a_{n+q}=a_{n+q+1}^p\) changes the total exponent to
\(p(p^q-N)+N(p-1)=p^{q+1}-N\), and similarly for \(b\).
The maps also respect \(I_n\subset I_{n+1}\), by
\(a_n=a_{n+1}^p\), \(b_n=b_{n+1}^p\) and the same scalar formula.
Since \(\mathfrak m_B=\bigcup_nI_n\), they define
\(\theta_{ij}:\mathfrak m_B\to D\). Put \(\theta_{00}(u)=u\).

We need the following three identities:
\begin{align}
 \theta_{ij}(i!j!u)&=uc^id^j,\notag\\
 c\theta_{ij}(u)&=(i+1)\theta_{i+1,j}(u),\qquad
 d\theta_{ij}(u)=(j+1)\theta_{i,j+1}(u),\notag\\
 \theta_{ij}(u)\theta_{kl}(v)
 &=\binom{i+k}{i}\binom{j+l}{j}\,
   \theta_{i+k,j+l}(uv).
 \label{eq:ch04-perfect-branch-theta-laws}
\end{align}
The first is the factorial identity for divided powers, used as an
equality. For the second, choose a deeper root so that \(p^q>N\),
absorb one factor \(a_{n+q}c\) or \(a_{n+q}d\), and use
\(\gamma_1(x)\gamma_i(x)=(i+1)\gamma_{i+1}(x)\).

For multiplication, bilinearity reduces to \(u,v\in\{a_n,b_n\}\)
at a common level. Set \(M=k+l\) and choose \(h=p^q\geq N+M\).
In the mixed case, the left side is
\[
 \alpha^{h-N}\beta^{h-M}
 \gamma_i(\alpha c)\gamma_j(\alpha d)
 \gamma_k(\beta c)\gamma_l(\beta d).
\]
Move \(\alpha^M\) from the first scalar into the last two divided
powers. It becomes \(\beta^M\), and both of their arguments become
\(\alpha c,\alpha d\). Multiplying the equal-argument divided powers
gives the two binomial coefficients and leaves
\[
 \alpha^{h-N-M}\beta^h
 \gamma_{i+k}(\alpha c)\gamma_{j+l}(\alpha d)
 =\theta_{i+k,j+l}(a_nb_n).
\]
The equal-variable cases give
\(\alpha^{2h-N-M}\) or \(\beta^{2h-N-M}\) and the same identity
directly. This proves all of \eqref{eq:ch04-perfect-branch-theta-laws}.

The intersection
\[
 (i!j!)B\cap\mathfrak m_B=(i!j!)\mathfrak m_B
\]
follows by applying the augmentation to \((i!j!)b\) and using
the integer-torsion freeness of \(\ZZ_p\). Hence the first identity
in \eqref{eq:ch04-perfect-branch-theta-laws} makes the assignment
\[
 A\longrightarrow D,\qquad
 u c^{[i]}d^{[j]}\longmapsto\theta_{ij}(u)
\]
well defined on \(C\). The other two identities make it a ring map
\(\psi:C\to D\).

The composite \(\psi\varphi\) fixes \(A\) and every
\(\gamma_r(a_nc),\gamma_r(a_nd),\gamma_r(b_nc),\gamma_r(b_nd)\).
For example,
\[
 \theta_{r0}(a_n^r)
 =a_{n+q}^{r(p^q-1)}\gamma_r(a_{n+q}c)
 =\gamma_r(a_nc).
\]
The canonical powers of \(p\) are fixed as well. The addition,
scalar and iteration identities generate all divided powers of
\(I\) from these elements, so \(\psi\varphi=1\).
Conversely, \(\varphi\psi=1\) follows from the construction of
\(\theta_{ij}\) in the rational divided polynomial ring.
This proves \eqref{eq:ch04-perfect-branch-envelope}.

Finally, the completion of a \(p\)-torsion-free ring is
\(p\)-torsion free. If a compatible sequence is killed by \(p\),
its value modulo \(p^{n+1}\) lies in \(p^nD/p^{n+1}D\), and its
value modulo \(p^n\) is zero. This applies to every \(n\).
\end{proof}

\begin{proposition}[The polynomial-presentation condition]
\label{prop:ch04-perfect-branch-pd-free}
The ring \(R_\star\) is PD torsion free in
Definition~\ref{def:ch04-positive-ring-conditions}.
\end{proposition}

\begin{proof}
The \(p\)-completion of \(B\) is \(W(P)\): it is complete,
\(p\)-torsion free, and has perfect residue ring \(P\).
The root coordinates become their Teichm\"uller representatives.
We use here the strict \(p\)-ring theorem and, in its full generality,
the following Witt lifting property: a map from a perfect
characteristic-\(p\) ring \(P\) to \(T/pT\), for any \(p\)-complete
ring \(T\), lifts uniquely to \(W(P)\to T\)
\citep[Lemma~3.3.5 and Proposition~3.3.6]{TomeACh02KedlayaWitt}.
The target may have \(p\)-torsion.

More explicitly, on a compatible PD thickening \(T\to R_\star\)
with \(p^rT=0\), the map \(P\to R_\star\) lifts uniquely to
\(T/pT\). For \(z\in P\), lift \(z^{1/p}\) arbitrarily and take
its \(p\)-th power. The result is independent of the lift because
the kernel is a characteristic-\(p\) PD ideal. Taking sums and
products proves that this is a ring map, and perfectness proves
uniqueness. The Witt property then supplies \(W(P)\to T\).
This construction is compatible with every map of tests.

Take a genuine polynomial presentation
\[
 Q=\ZZ_p[X_n,Y_n\ (n\geq0),c,d]\longrightarrow R_\star,
 \qquad X_n\mapsto a_n,\quad Y_n\mapsto b_n,
\]
and let \(E\) be its completed compatible PD envelope.
Let \(\widehat D\) be the completion in
Lemma~\ref{lem:ch04-perfect-branch-envelope}.
The preceding property, first at each finite quotient and then
compatibly in the inverse limit, gives \(W(P)\to E\).
Set \(u_n=X_n-[a_n]\), \(v_n=Y_n-[b_n]\). They lie in the
completed PD ideal. The universal properties give inverse maps
\begin{equation}
 E\simeq
 \bigl(\widehat D\langle u_n,v_n:n\geq0\rangle\bigr)^{\wedge}_p.
 \label{eq:ch04-perfect-branch-polynomial-comparison}
\end{equation}
One direction sends \(X_n\) to \([a_n]+u_n\) and \(Y_n\) to
\([b_n]+v_n\). The other uses the canonical \(W(P)\)-lift and sends
the free PD variables to the displayed differences. The first
composite fixes \(Q\), hence is the identity by the envelope
property. The other fixes \(W(P)\) by uniqueness of the lift, and
then fixes \(c,d\) and every free PD variable. All these assertions
hold at finite \(p\)-power level before taking limits. Passing from
\(B[c,d]\) to its \(p\)-completion does not change those finite
levels, by \citet[Tag 05GG]{TomeAStacksAdicCompletion}.

A free PD polynomial algebra is free as a module over its
coefficient ring. The right side of
\eqref{eq:ch04-perfect-branch-polynomial-comparison} is therefore
\(p\)-torsion free by the lemma and its final completion argument.
Thus \(E\) has no \(p\)-torsion.

One can also see independence of the polynomial presentation
directly here. Given a second polynomial presentation \(Q'\to R_\star\),
use the common presentation \(Q\otimes_{\ZZ_p}Q'\).
After choosing lifts of the additional variables, its completed
envelope is the completed free PD polynomial extension of either
envelope in the corresponding differences. From the \(Q\)-side
it is \(p\)-torsion free. From the \(Q'\)-side, setting those
differences to zero makes the envelope of \(Q'\) a retract.
It too is \(p\)-torsion free. Arbitrarily many variables cause no
problem: each divided polynomial involves only finitely many of them.
\end{proof}

\begin{proof}[Partial Frobenius calculation]
Put \(A_0=\ZZ_p[a,b,c,d]\), and let \(D_0\) be its compatible
PD envelope for the ideal \((p,ac,ad,bc,bd)\).
Give \(a,b\) their two separate degrees and \(c,d,p\) degree zero.
The PD envelope has the resulting nonnegative bigrading: the
defining generators and all divided-power relations are homogeneous.
Its degree-zero part is \(\ZZ_p[c,d]\). Indeed, all mixed generators
have positive degree, and sending \(a,b\) to zero is a retraction
onto the polynomial algebra with its canonical \(p\)-divided powers.

The endomorphism
\[
 \sigma(a)=a^p,\qquad \sigma(b)=b^p,
 \qquad \sigma(c)=c,\quad\sigma(d)=d
\]
extends to \(D_0\). For a homogeneous element \(z\) of degree
\((u,v)\), the scalar identity for divided powers gives
\begin{equation}
 \sigma^e(z)=a^{u(p^e-1)}b^{v(p^e-1)}z.
 \label{eq:ch04-perfect-branch-partial-frobenius}
\end{equation}
This can be checked on the polynomial variables and on each of
\(\gamma_r(ac)\), \(\gamma_r(ad)\), \(\gamma_r(bc)\), \(\gamma_r(bd)\), which
generate the envelope over \(A_0\).

After inverting \(a\), the ideal is \((p,c,d)\), so
\[
 D_0[1/a]\simeq\ZZ_p[a,a^{-1},b]\langle c,d\rangle
\]
is \(p\)-torsion free. The analogous statement holds after inverting
\(b\). Suppose \(pz=0\) and \(z\) is homogeneous. If \(u=v=0\),
then \(z=0\). If \(u>0\), localization at \(a\) shows that
\(a^Nz=0\) for some \(N\); choose \(e\) with
\(u(p^e-1)\geq N\) in
\eqref{eq:ch04-perfect-branch-partial-frobenius}. Then \(\sigma^e(z)=0\).
If \(u=0,v>0\), use \(b\) instead. Every element has finitely many
homogeneous components, so one iterate kills every \(p\)-torsion
element of \(D_0\).

Consequently \(D_\infty=\varinjlim_\sigma D_0\) has no
\(p\)-torsion. If a class is killed by \(p\), its representative
becomes \(p\)-torsion at some finite stage, and the preceding
argument kills it at a later stage. Compatible PD envelopes commute
with this filtered colimit by their universal property.
The resulting polynomial ring is \(B[c,d]\), and the ideal is
\((p,\mathfrak m_B(c,d))\). Its \(p\)-completion has reduction
\(P[c,d]\), with \(p\)-basis \(c,d\). Its completed PD envelope is
the completion of \(D_\infty\), hence is \(p\)-torsion free.
Proposition~4.2 of \citet[pp.~11--12]{TomeACh04LauDividedV2}
then gives the polynomial-presentation condition.
\end{proof}

\begin{lemma}[The conormal obstruction]
\label{lem:ch04-perfect-branch-conormal}
The complex \(L_{R_\star/\ZZ_p}\) does not have Tor amplitude in
\([-1,0]\). The same failure holds after localization at the
augmentation maximal ideal of \(R_\star\).
\end{lemma}

\begin{proof}
Use the root lift \(A=B[c,d]\) and \(I=(p,L)\) above.
Cotangent complexes commute with filtered colimits
\citep[Tag 08S9]{TomeACh04Stacks08S9}. The differential modules of
\(\ZZ_p[a_n,b_n,c,d]\) are free, and the transition maps on
\(\dd a_n,\dd b_n\) contain a factor \(p\).
After derived tensor product with \(R_\star\), those transitions
are zero. Consequently
\begin{equation}
 R_\star\otimes_A^{\mathbf L}L_{A/\ZZ_p}
 \simeq R_\star\dd c\oplus R_\star\dd d
 \quad\hbox{in degree zero}.
 \label{eq:ch04-perfect-branch-relative-differentials}
\end{equation}

The conormal module is
\begin{equation}
 I/I^2\simeq R_\star\cdot p\ \oplus\mathfrak m\ \oplus\mathfrak m.
 \label{eq:ch04-perfect-branch-conormal}
\end{equation}
Here \(I^2=p^2A+pL+L^2\), and the \(p\)-saturation of \(L,L^2\)
gives
\[
 pA\cap I^2=p^2A+pL,\qquad
 L\cap I^2=pL+L^2.
\]
The images of \(pA\) and \(L\) in \(I/I^2\) have zero intersection.
The first is \(R_\star\cdot p\). Since
\(L^2=\mathfrak m_B(c,d)^2\), the second has just the linear
\(c,d\) pieces, each equal to \(\mathfrak m_B/p\mathfrak m_B=\mathfrak m\).
The action on these two pieces factors through \(R_\star\to P\).

If \(L_{R_\star/\ZZ_p}\) had the stated Tor amplitude,
transitivity and \eqref{eq:ch04-perfect-branch-relative-differentials}
would put \(L_{R_\star/A}\) in the same interval.
The map \(A\to R_\star\) is surjective, so its relative cotangent
complex has \(H^0=0\) and \(H^{-1}=I/I^2\).
It would therefore be a flat module shifted by one. In particular
\(I/I^2\), and hence its summand \(\mathfrak m\), would be flat over
\(R_\star\). Base change along \(R_\star\to P\) would make
\(\mathfrak m\) flat over \(P\).

To disprove this, put \(N=P/(a_0,b_0)\).
The pair \(a_0,b_0\) is regular: \(P\) is flat over
\(k[a_0,b_0]\). Its Koszul complex resolves \(N\).
After tensoring with \(k=P/\mathfrak m\), the differentials are zero,
so \(\operatorname{Tor}_2^P(N,k)=k\).
The sequence \(0\to\mathfrak m\to P\to k\to0\) yields
\[
 \operatorname{Tor}_1^P(N,\mathfrak m)
 \simeq\operatorname{Tor}_2^P(N,k)=k\ne0.
\]
This contradicts flatness. The Tor group remains nonzero after
localization at \(\mathfrak m\); it is already the residue field.
All preceding conormal calculations localize. They give the same
contradiction for \((R_\star)_{\mathfrak m_\star}\), where
\(\mathfrak m_\star\) is the augmentation maximal ideal.
\end{proof}

The nonzero Tor class can also be followed explicitly through the
root tower. Write \(\mathfrak m=\varinjlim_n(a_n,b_n)\).
The resolution
\[
 0\longrightarrow P\xrightarrow{(-b_n,a_n)}P^2
 \longrightarrow(a_n,b_n)\longrightarrow0
\]
identifies \(\operatorname{Tor}_1^P((a_n,b_n),N)\) with
\(\operatorname{Ann}_N(a_n,b_n)\). It contains
\[
 w_n=a_n^{p^n-1}b_n^{p^n-1}\ne0.
\]
The transition on these Tor groups multiplies by
\(a_{n+1}^{p-1}b_{n+1}^{p-1}\), and sends \(w_n\) to \(w_{n+1}\).
At every further root level the exponents remain below those of the
two truncating monomials \(a_0,b_0\), so the element remains nonzero.
Exactness of filtered colimits gives a surviving Tor class for
\(\mathfrak m\). Since \(N\) is supported at \(\mathfrak m\), this
also makes the localized obstruction explicit.

\begin{theorem}[A PD-torsion-free ring outside the quasisyntomic class]
\label{thm:ch04-pd-not-quasisyntomic}
For every prime \(p\), the ring \(R_\star\) in
\eqref{eq:ch04-perfect-branch-ring} is reduced, \(F\)-finite and
PD torsion free. It is not quasisyntomic, even after localization
at its augmentation maximal ideal. The ordinary crystalline
Dieudonn\'e functor is fully faithful over \(\Spec R_\star\).
\end{theorem}

\begin{proof}
The embedding \(R_\star\subset P\times k[c,d]\) proves reducedness.
Its Frobenius image is \(P\times_k k[c^p,d^p]\).
A finite module-generating family over that image is
\[
 1,\qquad (0,c^id^j)\quad
 (0\leq i,j<p,\ (i,j)\ne(0,0)).
\]
Indeed, expand the polynomial component in these monomials over
\(k[c^p,d^p]\). The coefficient of the constant monomial can be
paired with the given \(P\)-component; their augmentations agree.
For every other coefficient, pair it with its own constant
augmentation in \(P\). Each such pair lies in the Frobenius image,
and the displayed family gives the desired element.
This proves \(F\)-finiteness.
PD torsion freeness is Proposition~\ref{prop:ch04-perfect-branch-pd-free},
and non-quasisyntomicity is
Lemma~\ref{lem:ch04-perfect-branch-conormal}.
The full-faithfulness conclusion now follows from
Theorem~\ref{thm:ch04-positive-crystals}(iv).
\end{proof}

\subsection{Closure of the named positive classes}

Let \(\mathcal Q\) be the class of \(\FF_p\)-algebras \(R\) for
which \(L_{R/\ZZ_p}\) has Tor amplitude \([-1,0]\). Put
\[
 \begin{split}
 \mathcal P_F&=\{R:\ R\text{ is reduced, }F\text{-finite and PD torsion free}\},\\
 \mathcal P_E&=\{R:\ R\text{ is reduced, excellent, Noetherian and PD torsion free}\},\\
 \mathcal U&=\mathcal Q\cup\mathcal P_F\cup\mathcal P_E.
 \end{split}
\]
Write \(\mathcal U_{\text{ét}}\) for the rings whose spectra
admit an étale cover by affine spectra of rings in
\(\mathcal U\). Products below mean products of rings, hence disjoint
unions of affine schemes.

\begin{lemma}[Permanence of PD torsion freeness]
\label{lem:ch04-pd-permanence}
PD torsion freeness of characteristic-\(p\) rings is stable under
finite products, polynomial extension, localization, étale
extension and descent, and arbitrary filtered colimits.
\end{lemma}

\begin{proof}
For a \(\ZZ_p\)-algebra \(D\), the completion theorem for the
principal ideal \((p)\) gives, by
\citet[Tag 05GG]{TomeAStacksAdicCompletion},
\[
 \widehat D/p^n\widehat D\simeq D/p^nD
 \qquad\text{for every }n.
\]
It follows that
\begin{equation}
 \widehat D\text{ has no }p\text{-torsion}
 \quad\Longleftrightarrow\quad
 D/p^nD\text{ is flat over }\ZZ/p^n\text{ for every }n.
 \label{eq:ch04-pd-finite-level-flatness}
\end{equation}
For the forward implication, a torsion-free \(\ZZ_p\)-module is
flat, and one takes its finite quotients. Conversely, in a flat
\(\ZZ/p^{n+1}\)-module the kernel of multiplication by \(p\) is
\(p^n\) times the module. A compatible element killed by \(p\)
therefore has zero reduction modulo every \(p^n\).

Adding variables to a polynomial presentation, and choosing lifts
of their prescribed images, adds free PD variables in the differences.
The finite quotients are free over the old finite quotients; setting
the differences to zero gives a retraction. This also proves
presentation independence within polynomial presentations by passage
to a common presentation.

For a filtered system \((R_i)\), choose the functorial polynomial
presentation with one variable for each underlying element.
Polynomial rings, kernels in this filtered system, and compatible
PD envelopes commute with its filtered colimit. If \(D_i,D\) are
the uncompleted envelopes, then
\[
 D/p^nD=\varinjlim_iD_i/p^nD_i.
\]
Filtered colimits of flat \(\ZZ/p^n\)-modules are flat, so
\eqref{eq:ch04-pd-finite-level-flatness} proves the assertion.
This argument concerns each finite quotient and requires no
commutation of a filtered colimit with \(p\)-completion.

An ordinary polynomial extension of \(R\) gives the same ordinary
polynomial extension of its envelope. Localization commutes with
the envelope by the scalar law
\(\gamma_n(s^{-1}x)=s^{-n}\gamma_n(x)\).
Thus the corresponding finite quotients remain flat.

For étale maps, apply
\citet[Lemma~4.7 and Corollary~4.8, p.~13]{TomeACh04LauDividedV2}:
the maps between the finite PD-envelope quotients are flat, and
jointly faithfully flat for a surjective étale covering.
One may see the surjectivity on spectra directly. With \(p\) nilpotent,
each PD-ideal element is nilpotent by the factorial identity; thus
the finite envelope and its reduction have the same underlying
space. The lifted étale charts cover that space.
An affine spectrum is quasicompact, so finitely many affine charts
suffice, and flatness descends along their product. Equation
\eqref{eq:ch04-pd-finite-level-flatness} proves descent.
Finite ring products follow by applying this local assertion to
their open-and-closed components.
\end{proof}

\begin{proposition}[Positive closure properties]
\label{prop:ch04-positive-closure}
Rings locally admitting a \(p\)-basis and excellent Noetherian local
complete intersections belong to \(\mathcal Q\).
The class \(\mathcal Q\) is stable under finite products, arbitrary
filtered colimits, and étale extension, localization and
descent. Each of \(\mathcal P_F,\mathcal P_E\) is stable under finite
products, finite polynomial extension and étale extension
and localization.

The ordinary crystalline functor is fully faithful over every
ring in \(\mathcal U_{\text{ét}}\). This class is stable
under finite products and étale extension and descent.
\end{proposition}

\begin{proof}
For a \(p\)-basis \((x_i)\) of \(R\), set
\(A_0=\FF_p[t_i:i\in I]\), with \(t_i\mapsto x_i\).
Frobenius of \(A_0\) is faithfully flat, with the finite-support
monomials of exponents less than \(p\) as a basis.
The relative Frobenius
\(R\otimes_{A_0,F_{A_0}}A_0\to R\) is an isomorphism by the
\(p\)-basis definition. Its map on the relative cotangent complex
is zero: on a simplicial polynomial resolution each relative
differential of a \(p\)-th power is zero
\citep[Tag 0G5Z]{TomeACh04Stacks0G5Z}.
Flat base change computes the cotangent complex on the source of
relative Frobenius, so this zero map is also an isomorphism.
It follows that \(L_{R/A_0}=0\), and transitivity gives
\[
 L_{R/\FF_p}\simeq\bigoplus_iR\dd x_i
 \quad\text{in degree zero}.
\]
The regular quotient \(\ZZ_p\to\FF_p\) then puts
\(L_{R/\ZZ_p}\) in \([-1,0]\).
For Noetherian local complete intersections the inclusion in
\(\mathcal Q\) is
\citet[Example~3.17(1), p.~18]{TomeACh04AnschutzLeBras2023}.

Cotangent complexes commute with filtered colimits after scalar
extension, and derived tensor products commute with those colimits
\citep[Tag 08S9]{TomeACh04Stacks08S9}.
Hence the Tor interval \([-1,0]\) is preserved. Finite products give
the componentwise cotangent complexes. For an étale map
\(R\to S\), transitivity and vanishing of the relative complex
\citep[Tag 08R2]{TomeACh04Stacks08R2} give
\[
 L_{S/\ZZ_p}\simeq S\otimes_R^{\mathbf L}L_{R/\ZZ_p}.
\]
This proves extension and localization, while faithful flat descent
of Tor amplitude proves descent.

Reducedness is preserved by finite products, polynomial extension
and étale extension. So is \(F\)-finiteness: polynomial
variables add only their monomials of exponents less than \(p\),
and relative Frobenius for an étale map identifies the
new Frobenius module with the scalar extension of the old one
\citep[Tag 0EBS]{TomeACh04Stacks0EBS}.
Noetherianity and excellence are preserved by the stated finite-type
operations and localization
\citep[Lemma~15.53.2]{TomeACh04Stacks07QS}. Combine these facts with
Lemma~\ref{lem:ch04-pd-permanence} to obtain the assertions for
\(\mathcal P_F,\mathcal P_E\).

Theorem~\ref{thm:ch04-positive-crystals} and
Theorem~\ref{thm:ch04-reduced-pd-excellent} give full faithfulness
over \(\mathcal U\). For an étale cover by such rings,
a crystalline morphism is induced by a unique group morphism on
each chart. On overlaps the two morphisms agree by faithfulness;
the overlaps are covered by étale extensions of the
same positive charts. Descent of morphisms of finite locally free
group schemes glues every finite level, and the level compatibilities
also descend. This proves full faithfulness over
\(\mathcal U_{\text{ét}}\).
Composition and base change of étale covers give its
étale permanence. For finite products, combine the covers
on the open-and-closed components.
\end{proof}

\begin{theorem}[Equivalent closure conditions]
\label{thm:ch04-positive-closure-equivalence}
The following four conditions are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(\mathcal P_F\cup\mathcal P_E\subseteq\mathcal Q\);
\item \(\mathcal U\) is stable under finite products;
\item \(\mathcal U\) is stable under arbitrary filtered colimits;
\item \(\mathcal U_{\text{ét}}\) is stable under arbitrary
filtered colimits.
\end{enumerate}
All four conditions fail.
\end{theorem}

\begin{proof}
If (i) holds, then \(\mathcal U=\mathcal Q\) and, by
étale descent for \(\mathcal Q\),
\(\mathcal U_{\text{ét}}=\mathcal Q\). All the stated
closures follow from Proposition~\ref{prop:ch04-positive-closure}.

Suppose (ii), and let \(A\in\mathcal P_F\cup\mathcal P_E\).
The ring \(S=\FF_p[\epsilon]/\epsilon^2\) belongs to \(\mathcal Q\).
Then \(A\times S\in\mathcal U\). It is nonreduced, so cannot
belong to \(\mathcal P_F\) or \(\mathcal P_E\). It belongs to
\(\mathcal Q\), and passage to the open-and-closed factor proves
\(A\in\mathcal Q\). Thus (ii) implies (i).

Suppose (iii). The zero ring already belongs to \(\mathcal Q\),
so take nonzero \(A\in\mathcal P_F\cup\mathcal P_E\).
Every finite polynomial extension of \(A\) remains in the same
class. Therefore
\[
 T=A[t_1,t_2,\ldots]=\varinjlim_n A[t_1,\ldots,t_n]
\]
belongs to \(\mathcal U\). The strict chain of ideals
\((t_1)\subset(t_1,t_2)\subset\cdots\) shows that \(T\) is not
Noetherian. It is not \(F\)-finite either. Quotient \(A\) to a
residue field \(\kappa\). If \(T\) were \(F\)-finite, so would be
\(\kappa[t_1,t_2,\ldots]\). For an \(F\)-finite
\(\FF_p\)-algebra, differentials of a finite module-generating
family over the Frobenius image generate the differential module.
But
\(\Omega_{\kappa[t_i]/\kappa}=\bigoplus_i\kappa[t_i]\dd t_i\)
is not finitely generated. This is a contradiction.
Thus \(T\) belongs to neither \(\mathcal P_F\) nor \(\mathcal P_E\),
and must lie in \(\mathcal Q\).
The polynomial cotangent formula gives
\begin{equation}
 L_{T/\ZZ_p}\simeq
 \bigl(T\otimes_A^{\mathbf L}L_{A/\ZZ_p}\bigr)
 \oplus\bigoplus_iT\dd t_i.
 \label{eq:ch04-infinite-polynomial-cotangent}
\end{equation}
Since \(A\to T\) is faithfully flat, the Tor bound for the first
summand descends and puts \(A\) in \(\mathcal Q\).
This proves (iii) implies (i).

Suppose (iv), and use the same filtered system to obtain
\(T\in\mathcal U_{\text{ét}}\).
For a prime \(\mathfrak q\subset A\), put
\(\mathfrak M=\mathfrak q+(t_1,t_2,\ldots)\subset T\).
The local ring \(T_{\mathfrak M}\) is neither Noetherian nor
\(F\)-finite. Indeed, its quotient by \(\mathfrak q\) is
\(\kappa(\mathfrak q)[t_i]_{(t_i)}\). In this quotient the variable
ideal chain is still strict and the relative differential module
still has the independent basis \((\dd t_i)\). Neither obstruction
can disappear before taking the quotient.

Choose an étale chart \(T\to B\), with \(B\in\mathcal U\),
and a point \(\mathfrak n\) above \(\mathfrak M\).
The local map \(T_{\mathfrak M}\to B_{\mathfrak n}\) is faithfully
flat and essentially étale. If \(B\in\mathcal P_E\), Noetherianity
would descend, a contradiction. If \(B\in\mathcal P_F\), relative
Frobenius identifies its Frobenius module with the faithfully flat
scalar extension of that of \(T_{\mathfrak M}\). Finite generation
would descend, again a contradiction. Hence the chart lies in
\(\mathcal Q\). The Tor bound descends and gives
\(T_{\mathfrak M}\in\mathcal Q\).
The local map \(A_{\mathfrak q}\to T_{\mathfrak M}\) is faithfully
flat. The localized splitting
\eqref{eq:ch04-infinite-polynomial-cotangent} puts
\(A_{\mathfrak q}\) in \(\mathcal Q\). This holds for every
\(\mathfrak q\), so \(A\in\mathcal Q\), proving (iv) implies (i).

Finally Theorem~\ref{thm:ch04-pd-not-quasisyntomic} gives
\(R_\star\in\mathcal P_F\setminus\mathcal Q\).
Condition (i), and therefore each equivalent condition, is false.
\end{proof}

\begin{proposition}[The literal union and its étale closure]
\label{prop:ch04-literal-positive-union}
The closure properties of the two named classes are
\[
 \begin{array}{lcc}
 \toprule
  &\mathcal U&\mathcal U_{\text{ét}}\\
 \midrule
 \text{\'etale extension and localization}&\text{yes}&\text{yes}\\
 \text{descent under \'etale covers}&\text{no}&\text{yes}\\
 \text{finite ring products}&\text{no}&\text{yes}\\
 \text{arbitrary filtered colimits}&\text{no}&\text{no}\\
 \bottomrule
 \end{array}
\]
The failures are witnessed respectively by
\[
 R_\star\times\FF_p[\epsilon]/\epsilon^2,
 \qquad R_\star[t_1,t_2,\ldots].
\]
\end{proposition}

\begin{proof}
The positive entries follow from
Proposition~\ref{prop:ch04-positive-closure} and the definition of
\(\mathcal U_{\text{ét}}\).
Both factors of the displayed product lie in \(\mathcal U\).
Their product is nonreduced, so cannot lie in
\(\mathcal P_F\cup\mathcal P_E\). It is not in \(\mathcal Q\),
because its factor \(R_\star\) is not. Thus it is not in
\(\mathcal U\), whereas its two open-and-closed components form an
étale cover by members of \(\mathcal U\).
This proves both the failure of product closure and the failure
of étale descent for the literal union.

For the second witness, every finite stage
\(R_\star[t_1,\ldots,t_n]\) lies in \(\mathcal P_F\).
The limit \(T=R_\star[t_1,t_2,\ldots]\) is neither Noetherian nor
\(F\)-finite by the preceding proof. It is not quasisyntomic by
faithful flat descent using
\eqref{eq:ch04-infinite-polynomial-cotangent}.
Thus \(T\notin\mathcal U\).

It also fails to belong to \(\mathcal U_{\text{ét}}\).
At
\(\mathfrak M=\mathfrak m_\star+(t_1,t_2,\ldots)\),
the local ring is neither Noetherian nor \(F\)-finite. The argument
in the proof of Theorem~\ref{thm:ch04-positive-closure-equivalence}
would force every covering \(\mathcal U\)-chart through that point
to be a \(\mathcal Q\)-chart. Descent and the local polynomial
splitting would then give
\((R_\star)_{\mathfrak m_\star}\in\mathcal Q\), contrary to
Lemma~\ref{lem:ch04-perfect-branch-conormal}.
\end{proof}

The table concerns the specified union and its étale-local
closure. It gives no maximality assertion for the class of all bases
over which the ordinary crystalline functor is fully faithful.

\subsection{Relations with the nonfullness examples}

\begin{proposition}[Exclusion of the negative bases]
\label{prop:ch04-positive-exclusion}
Let
\[
 \begin{aligned}
 R_0&=\FF_p[x,y]/(x^2,xy,y^2),\\
 R&=\FF_p[a,b,c,d]/(ac,ad,bc,bd),\\
 R_\infty&=R[t_1,t_2,\ldots].
 \end{aligned}
\]
None of these rings is PD torsion free. None belongs to
\(\mathcal U\) or \(\mathcal U_{\text{ét}}\).
The same exclusion from the named classes holds for
\(\FF_p[x,y,z]/(xy,xz)\).
\end{proposition}

\begin{proof}
Example~\ref{ex:ch04-nonreduced-dieudonne} and
Theorem~\ref{thm:ch04-reduced-dieudonne} supply nonzero morphisms
between finite locally free crystals annihilated by \(p\) on
\(R_0,R,R_\infty\). Lemma~\ref{lem:ch04-pd-torsion-free-hom}
excludes PD torsion freeness for all three.
For the fourth ring, Proposition~\ref{prop:ch04-two-generator-pd-torsion}
gives nonzero \(p\)-torsion surviving in its completed polynomial
PD envelope, which excludes the same property directly.

Every ring in \(\mathcal P_F\cup\mathcal P_E\) is PD torsion free
by definition. Quasisyntomic characteristic-\(p\) rings are also
PD torsion free: this is recalled in
\citet[p.~6]{TomeACh04LauDividedV2}, and follows by the
quasiregular semiperfect comparison with \(A_{\rm crys}\) and
presentation independence. The relevant torsion freeness is stated
before \citet[Lemma~3.27, p.~21]{TomeACh04AnschutzLeBras2023}.
Thus \(\mathcal U\) consists of PD-torsion-free rings, and so does
\(\mathcal U_{\text{ét}}\) by
Lemma~\ref{lem:ch04-pd-permanence}. This proves every exclusion.
\end{proof}

\begin{example}[Reducedness, nilpotents and infinite generation]
\label{ex:ch04-positive-base-kinds}
Each of the conditions ``reduced'', ``nonreduced'' and
``nonnoetherian'' occurs for both positive and negative bases.
For positive bases one may take, respectively,
\[
 \FF_p,\qquad
 \FF_p[\epsilon]/\epsilon^2,\qquad
 \FF_p[t^{1/p^\infty}].
\]
All three lie in \(\mathcal Q\).
The field has the empty \(p\)-basis. The dual numbers are a
Noetherian local complete intersection. The last ring is perfect,
again has the empty \(p\)-basis, and is nonnoetherian: the ideals
\((t^{1/p^n})\) form a strictly increasing chain, as seen from the
fractional monomial basis.
More generally, every characteristic-\(p\) field belongs to
\(\mathcal Q\): a maximal \(p\)-independent family has its
\(p\)-monomials as a basis over the subfield of \(p\)-th powers,
and is a \(p\)-basis in Definition~\ref{def:ch04-positive-ring-conditions}.
The corresponding negative bases are \(R\), \(R_0\) and
\(R_\infty\) from Proposition~\ref{prop:ch04-positive-exclusion}.
Their ordinary crystalline functors are not full; on \(R\) and
\(R_\infty\) this remains true after adding the admissible Hodge
filtration, by Corollary~\ref{cor:ch04-filtered-dieudonne}.
Thus those three coarse ring properties cannot replace the
hypotheses of the positive theorems.
\end{example}

%% file: chapters/06_universal_extensions.tex
\chapter[Deformation and reconstruction]{Universal extensions, deformation and integral reconstruction}
\label{ch:universal-extensions-reconstruction}

\noindent\textit{Methods:} filtered derived descent; character resolutions;
representation lifting; invariant complete intersections; divided-power
deformation and complete-base effectivity; logarithmic derivatives;
theta divisors; Witt coordinates; Newton polygons and determinantal valuations.

Universal extensions turn a nonlinear group into a linear object with a
distinguished Hodge submodule. The information retained depends on the
base, the divided powers and the morphisms allowed. Integral reconstruction,
formal completion and rational comparison consequently have different
boundaries. We state these boundaries together with the calculations that
detect them.

\subsection*{The derived object and its descent}

For every scheme $S$, a finite locally free commutative group $G/S$ has
the functorial perfect complex $\Delta_S(G)$ of
Theorem~\ref{thm:ch05-delta-all-bases}, of amplitude $[0,1]$, with
arbitrary derived base change and its Hodge triangle. The mechanism is
descent of the entire filtered complex of an abelian presentation.

\begin{enumerate}
\item Raynaud's abelian presentations exist locally over an arbitrary
base; their degree-one de Rham modules and Hodge terms commute with base
change by the cited abelian Hodge theorem.
\item A morphism of presentations gives a chain map of their two-term
complexes, preserving the Hodge subcomplex and quotient.
\item A finite diagram of presentations admits the comparison diagrams
constructed from graph embeddings and abelian quotients. These comparisons
identify the local localization with the category of finite groups.
\item Perfect complexes and their finite filtered diagrams descend.
Descent therefore gives the complex, all its comparison maps, and the
triangle $\ell_G[-1]\to\Delta_S(G)\to\ell_{G^D}^{\vee}\to\ell_G$.
\item The same constructions after arbitrary base change give the stated
canonical equivalence; compatibility for finite strings gives its
composition coherences.
\end{enumerate}

\subsection*{Character obstructions and their smallest geometric witnesses}

For a finite locally free $\mathbf Z/n$ character local system, the
co-Lie obstruction is the coefficient image of its canonical two-extension
without a flatness assumption on $\mathcal O_S$
(Theorem~\ref{thm:ch05-gchar-nonflat}). For $\mathbf F_p$-character
local systems in characteristic $p$, the smallest nonsplit character
ranks are $4,3,2$ for $p=2,3,\geq5$, respectively,
and each occurs on a smooth projective surface
(Theorem~\ref{thm:ch05-colie-minimum-rank}); the mechanism is a
representation obstruction detected by a degree-two edge map.

\begin{enumerate}
\item The canonical free character resolution gives a two-extension
whose endpoints and middle image are flat over $\mathbf Z/n$.
Tensoring with $\mathcal O_S$ therefore preserves the extension even
when the coefficient algebra is not flat.
\item Its Yoneda class is compared with the defect of chosen matrix
lifts, with the sign computed in
Proposition~\ref{prop:ch05-gchar-lift-sign}. On the classifying topos,
the canonical $\mathbf Z/n$-class vanishes exactly when the
representation has a free lift over $\mathbf Z/n^2$. Its coherent
image is the co-Lie class; injectivity of that coefficient map requires
a separate argument.
\item The group-section calculation gives lifts in precisely the small
ranks needed for the lower bound; frame torsors apply this result on
arbitrary bases, without a fundamental-group hypothesis.
\item Coefficients of universal norms span invariant equations separating
first jets on the free locus. Their generic complete intersections give
free smooth projective covers with $H^1(\mathcal O)=0$ in dimension two.
\item In the torsor cohomology spectral sequence, that vanishing kills
the only possible differential into the degree-two group-cohomology
term. Nonzero lifting classes remain nonzero on the surface.
\end{enumerate}

\subsection*{Complete reconstruction and the prime two}

For every ring $A\simeq\varprojlim A/p^N A$, the functor to complete
Hodge pairs is faithful and rationally fully faithful. It is integrally
fully faithful on the whole category exactly when $p$ is odd or $2A=0$;
for odd $p$ it is an equivalence
(Theorem~\ref{thm:ch05-complete-reconstruction}). The mechanism is
nilpotent divided-power lifting, with one precisely bounded loss at $2$.

\begin{enumerate}
\item Connected groups or groups with connected dual need no
divided-power nilpotence in the stated deformation theorem. Arbitrary
groups require its bounded divided-power filtration. Crystal evaluation
alone does not remove these hypotheses.
\item For odd $p$, the valuations of $p^m/m!$ make the canonical divided
powers nilpotent on each finite quotient. Grothendieck--Messing
classification lifts the Hodge pair and its morphisms level by level.
\item At $2$, twice a proposed morphism lifts across $A/4A\to A/2A$.
Divided powers on $4A/p^N A$ are nilpotent, so the later lifts cost no
additional factor. The cokernel on integral Hom is killed by $2$.
\item The cited effectivity theorem for finite projective systems and
Barsotti--Tate groups passes these compatible lifts to the complete ring;
rigidity proves faithfulness.
\item The explicit Kummer extension with parameter $-1$ supplies the
missing integral morphism when $2A\ne0$. Its obstruction is calculated
over $\mathbf Z_2$ before passage to a possibly torsion coefficient ring.
\end{enumerate}

\subsection*{Universal extensions and scalar differential characters}

For an abelian scheme $f:A\to S$ over a $\mathbf Q$-scheme,
the coefficient module of the universal vector extension is the dual
of $R^1f_*\mathcal O_A$, and its Lie algebra is dual to de Rham
cohomology in the stated covariance convention. Over the characteristic-zero
curve setting of Theorem~\ref{thm:ch05-compound-picard-fuchs-character},
a Picard--Fuchs relation gives a scalar additive differential character;
the mechanism is an explicit operator annihilating the ambiguity of a lift.

\begin{enumerate}
\item The extension universal property and the first-order
\v Cech calculation identify the coefficient dual and the dual Hodge
sequence (Proposition~\ref{prop:ch05-compound-coefficient-dual}).
\item The cited connection on the universal extension gives a
logarithmic derivative. Changing a lift by a vector $w$ changes it by
$\nabla w$.
\item For $\sum_{j=0}^m a_j\nabla^j\omega=0$, place all $a_j$ on
the left and expand the pairing by Leibniz. The resulting operator $Q$
satisfies $Q(\nabla x)=P\langle\omega,x\rangle$.
\item The Hodge form $\omega$ annihilates the vector kernel, so
$Q(\nabla w)=0$. The scalar expression descends from local lifts and
is additive on sections; it is a differential character, not an
ordinary algebraic homomorphism to $\mathbf G_a$.
\item For the elliptic and Kummer examples, the displayed periods and
equations compute the normalizations directly. The joint-orbit lattice
criterion separately tests every word in the two semilinear operators,
as required by Proposition~\ref{prop:ch05-compound-joint-orbit}.
\end{enumerate}

\subsection*{Effective descent and the boundary maps}

The literal eight-condition representability criterion fails already
for the terminal functor (Proposition~\ref{prop:ch05-terminal-functor-eight-condition-counterexample}).
For square-zero Amitsur reduction, the additive and multiplicative
kernels agree under their natural comparison precisely when their two
boundary subgroups agree
(Proposition~\ref{prop:amitsur-square-zero-boundary-comparison}).
Both conclusions come from retaining the actual maps in the criterion.

\begin{enumerate}
\item The terminal functor over $\operatorname{Spec}k[t]$ satisfies
the first seven literal conditions. For the square-zero algebra
$k[t]\oplus\bigoplus_q k[t]/(q)$, where $q$ runs over monic
irreducible polynomials, its structural section is modular at the
generic point and at no closed point. The unrestricted eighth
condition's nonempty open therefore does not exist.
\item Restricted finite-type testing is kept separate from the literal
unrestricted quantifier. The known Murre gluing theorem and the positive
effectivity results retain their own hypotheses.
\item For the Amitsur complex $C$ and its square-zero ideal complex $J$,
the two cohomology sequences identify the reduction kernels with
$H^1(J)/\delta(C_0)$ and $H^1(J)/\delta_{\log}(C_0^\times)$.
\item Direct expansion of a lifted unit gives
$\delta_{\log}(u)=u^{-1}\delta(u)$. The identity on $H^1(J)$ descends
in a direction exactly under subgroup containment, and is an isomorphism
exactly under equality. Supplementary hypotheses in the manuscript
lemma are assessed separately.
\end{enumerate}

\subsection*{Two obstructions to algebraic reconstruction}

At every prime there is a height-two one-dimensional formal group over
a finite field with no nonzero homomorphism to an abelian variety's
formal completion after any finite extension
(Theorem~\ref{thm:finite-field-formal-nonembedding}).
In a different direction, the Jacobian of
$y^2=x^6-x^4-1$ over $\overline{\mathbf F}_3$ is isogenous to an ordinary
elliptic curve times a supersingular one and has the same formal group,
but is not an unpolarized elliptic product
(Proposition~\ref{ch05-genus2-mixed-explicit}).

\begin{enumerate}
\item In the finite-field construction, choose the unit parameter
transcendental over $\mathbf Q$ in the displayed Dieudonn\'e matrices.
Their relations define the connected height-two group.
\item After a finite residue extension, the Frobenius eigenvalues still
have a power transcendental over $\mathbf Q$. Abelian Frobenius satisfies an integral
polynomial, so an intertwining map must vanish.
\item For the genus-two curve, two explicit quadratic quotient maps give
one ordinary and one supersingular elliptic curve; their Hasse
coefficients are respectively $2$ and $0$.
\item The quotient pullbacks form an invertible matrix on regular
differentials. The induced homomorphism of abelian varieties is an
étale isogeny, whose invertible linear term also gives a formal inverse.
\item A hypothetical elliptic product has one factor of each type, by
isogeny invariance of $p$-rank. Their cross Hom groups vanish. Seesaw
then forces its principal theta divisor to be reducible, contradicting
the irreducible theta divisor of the Jacobian.
\end{enumerate}

\subsection*{Cyclic displays and derivative valuations}

The cyclic display calculations give exact directional slopes,
divisibility estimates over arbitrary base algebras, and the sharp
single mixed affine loss for the Honda dual
(Theorems~\ref{thm:ch05-cyclic-divisibility} and~\ref{thm:ch05-honda}).
For the specified primitive biextension, the nonunit scalar formula is
proved for odd $p$ and height at least three
(Theorem~\ref{thm:ch05-poincare-nonunit}); weighted paths and unique
least-valuation terms are the mechanism.

\begin{enumerate}
\item The cyclic Witt arrows determine the logarithms by path
recurrences, with the complementary display giving the actual Cartier
dual and the stated completion determining the coordinates.
\item Weighted inversion and digit carries give the integral floor
bound. The first omitted path supplies a coefficient attaining the
directional slope.
\item A full cycle of invariant differential operators propagates the
affine estimate, because the error term has strictly greater valuation.
The mixed digit estimate gives the single affine loss for the Honda dual.
\item In the primitive biextension, solve the invariant splitting with
its sign and integral frame fixed. The coefficient sequence in
\eqref{eq:ch05-nonunit-sequence} has a unique least-valuation term,
giving the nonunit exponent's exact radius and slope in the stated range.
\end{enumerate}

\subsection*{Ramified comparison and every elementary divisor}

For a strict Lubin--Tate group with the identity-normalized comparison,
the tangent lattice is exactly $\operatorname{Hom}_{\mathbf Z_p}
(\Omega,\mathbf Z_p)$, at every prime and ramification index
(Theorem~\ref{ch05-lt-comparison}). The full de Rham and constant
lattices agree exactly when $e\leq p$; every discrepancy is measured by
the elementary divisors in Theorem~\ref{ch05-lt-smith}.

\begin{enumerate}
\item The explicit window realizes the prescribed special module and
Hodge quotient, using the cited all-prime crystalline comparison.
The two coefficient-ring actions remain distinct.
\item The Frobenius equation, normalized to the identity at zero,
has a convergent product solution. In the tangent multiplication
quotient its comparison factor is a unit, giving tangent exponent zero.
\item The exact denominator lemma reduces the full lattice discrepancy
to finite Hankel matrices. For each size, the leading minor attains
the determinantal minimum through a unique anti-diagonal monomial
of unit coefficient.
\item The reciprocal lower-Toeplitz identity computes the positive
exponents as well as the negative ones. They are the pairs
$\pm\max\{0,e-S_{i,j-1}-jp^{i+(j-1)f}\}$ with the stated multiplicities.
\item The largest magnitude is $\max(0,e-p)$, proving the full-lattice
endpoint. Separately, ordinary maximal-ideal divided powers are stable
for $e\leq p-1$ and nilpotent on finite quotients only for $e<p-1$.
\end{enumerate}

\input{chapters/ch05_delta_all_bases}

\input{chapters/ch05_colie_filtered_questions}

\input{chapters/ch05_general_characters}

\input{chapters/ch05_global_colie_surfaces}
\input{chapters/ch05_three_deformation_scopes}
\input{chapters/ch05_complete_reconstruction}
\input{chapters/ch05_serre_tate_universal_extensions}

\input{chapters/ch05_universal_extension_computations}
\section[Extensions and Picard duality]{Splitting extensions and Picard duality}
\label{sec:ch05-extensions-picard}
\input{chapters/ch05_extensions_picard}
\input{chapters/ch05_representability_effectivity}
\input{chapters/ch05_amitsur_nonembedding}
\input{chapters/ch05_genus_two_mixed}

\input{chapters/ch05_cyclic_displays_derivatives}
\input{chapters/ch05_lubin_tate}

\unresolvedpart
\input{chapters/ch05_open_filtered_questions}

%% file: chapters/ch05_delta_all_bases.tex
\section{The de Rham complex over an arbitrary base}
\label{sec:ch05-delta-all-bases}

Let $S$ be a scheme. Write $\operatorname{FFG}(S)$ for the category
of commutative finite locally free group schemes over $S$, and
$\operatorname{Perf}(S)$ for the stable infinity-category of perfect
$\mathcal O_S$-complexes. We use cohomological grading. For a finite
locally free group $G$, put
\[
 \ell_G=\mathbf L e_G^*L_{G/S},\qquad
 K^\vee=\mathbf R\mathcal Hom_{\mathcal O_S}(K,\mathcal O_S),
\]
and denote its Cartier dual by $G^D$.

Raynaud's theorem supplies an abelian presentation locally for the
Zariski topology on every scheme; see BBM~II, Theorem~3.1.1,
pp.~110--112 \citep{TomeACh04BBM1982}, and its restatement in
Ansch\"utz--Le Bras, Theorem~4.65
\citep{TomeACh04AnschutzLeBras2023}. The construction below retains
the Hodge filtration of that presentation and descends the entire
filtered complex. The finite-string argument in the proof supplies
the compatibility needed for arbitrary morphisms and for descent.

\begin{theorem}[The de Rham complex of a finite group scheme]
\label{thm:ch05-delta-all-bases}
For every scheme $S$ there is a canonical contravariant functor
\[
 \Delta_S:\operatorname{FFG}(S)^{\mathrm{op}}
       \longrightarrow\operatorname{Perf}(S)
\]
with the following properties.
\begin{enumerate}
\item Its values have Tor amplitude contained in $[0,1]$.
For every exact abelian presentation
\begin{equation}
 P=(0\longrightarrow G\xrightarrow{j}A\xrightarrow{q}B
                   \longrightarrow0)
 \label{eq:ch05-abelian-presentation}
\end{equation}
there is a canonical equivalence
\begin{equation}
 \Delta_S(G)\simeq
 [H^1_{\mathrm{dR}}(B/S)\xrightarrow{q^*}
                         H^1_{\mathrm{dR}}(A/S)]^{0,1}.
 \label{eq:ch05-delta-positive-model}
\end{equation}
These equivalences are compatible with presentation morphisms and
with all their compositions.
\item There is a natural cofiber sequence
\begin{equation}
 \ell_G[-1]\longrightarrow\Delta_S(G)
       \longrightarrow\ell_{G^D}^{\vee}\longrightarrow\ell_G.
 \label{eq:ch05-delta-hodge-triangle}
\end{equation}
\item For every morphism of schemes $h:T\to S$ there is a canonical
equivalence
\begin{equation}
 \mathbf Lh^*\Delta_S(G)\simeq\Delta_T(G_T).
 \label{eq:ch05-delta-base-change}
\end{equation}
It is natural in $G$, compatible with the triangle, and compatible
with compositions of base changes.
\end{enumerate}
Here canonicity means extension of the specified presentation
functor, with its chain maps, through the local localization
constructed below. The space of such extensions and identifications
is contractible.
\end{theorem}

No noetherian, quasi-compactness, characteristic, or nilpotence
assumption is imposed on $S$.

\subsection{The abelian Hodge sequence and comparison maps}

For an abelian scheme $X/S$, set
$H(X)=H^1_{\mathrm{dR}}(X/S)$ and
$\omega_X=e_X^*\Omega^1_{X/S}$. The Hodge sequence is
\begin{equation}
 0\longrightarrow\omega_X\longrightarrow H(X)
       \longrightarrow\operatorname{Lie}(X^\vee)\longrightarrow0.
 \label{eq:ch05-abelian-hodge}
\end{equation}
Its terms are finite locally free, its maps are natural in $X$,
and it commutes with arbitrary base change. These assertions over
an arbitrary scheme are BBM~II, Proposition~2.5.2 and
Lemma~2.5.3 \citep{TomeACh04BBM1982}. Ansch\"utz--Le Bras,
Proposition~4.57, recalls the freeness and base-change assertions
in the bounded-prism setting of their \S4.5, citing BBM~2.5.2;
the all-base Hodge sequence used here is the BBM statement itself
\citep{TomeACh04AnschutzLeBras2023}.

Let $\mathcal E(S)$ be the category of presentations
\eqref{eq:ch05-abelian-presentation}. A morphism $P\to P'$ is a
commutative diagram given by homomorphisms
$(f,a,b):(G,A,B)\to(G',A',B')$. The map $b$ is determined by $a$
and the quotient property. Let $W(S)$ be the subcategory of
those morphisms for which $f$ is an isomorphism. In particular,
$W(S)$ contains every isomorphism in $\mathcal E(S)$.

There are contravariant presentation functors
\begin{equation}
 C_+(P)=[H(B)\xrightarrow{q^*}H(A)]^{0,1},\qquad
 C_-(P)=[H(B)\xrightarrow{-q^*}H(A)]^{0,1}.
 \label{eq:ch05-two-sign-models}
\end{equation}
The chain map associated with $(f,a,b)$ has components $(b^*,a^*)$.
The natural chain isomorphism
\begin{equation}
 C_+(P)\xrightarrow{(1,-1)}C_-(P)
 \label{eq:ch05-sign-isomorphism}
\end{equation}
commutes with every such chain map and every base change.

\begin{lemma}[The Hodge sequence of a presentation]
\label{lem:ch05-local-hodge-sequence}
For every abelian presentation $P$ of $G$, the two abelian Hodge
sequences give a natural cofiber sequence
\[
 \ell_G[-1]\longrightarrow C_-(P)
               \longrightarrow\ell_{G^D}^\vee\longrightarrow\ell_G.
\]
The identifications and its maps are natural in morphisms of
presentations, before any descent is performed.
\end{lemma}

\begin{proof}
The Hodge filtration makes the desired triangle visible before
we descend anything. Cotangent transitivity identifies its
subcomplex, and the dual-isogeny theorem identifies its quotient;
keeping their differentials fixes the signs in the triangle.
Apply the two abelian Hodge sequences to a presentation $P$.
They form the natural short exact sequence of complexes
\begin{equation}
 0\longrightarrow W(P)\longrightarrow C_-(P)
                          \longrightarrow V(P)\longrightarrow0,
 \label{eq:ch05-filtered-presentation}
\end{equation}
where
\begin{align}
 W(P)&=[\omega_B\xrightarrow{-q^*}\omega_A]^{0,1},
 \label{eq:ch05-hodge-subcomplex}\\
 V(P)&=[\operatorname{Lie}(B^\vee)
       \xrightarrow{-\operatorname{Lie}(q^\vee)}
                         \operatorname{Lie}(A^\vee)]^{0,1}.
 \label{eq:ch05-hodge-quotient}
\end{align}
This is the actual Hodge extension furnished by the abelian
schemes. We next identify its two ends intrinsically.

The square $G=A\times_B S$, with $S\to B$ the identity
section, is Tor independent because $q$ is finite locally free.
The identity section of the smooth group $B/S$ is a regular
immersion with conormal bundle $\omega_B$. Its flat pullback
$G\hookrightarrow A$ has conormal bundle $\omega_B\otimes\mathcal O_G$.
Cotangent transitivity for $G\hookrightarrow A\to S$, followed
by derived pullback along $e_G$, gives
\begin{equation}
 \ell_G\simeq
 [\omega_B\xrightarrow{q^*}\omega_A]^{-1,0}.
 \label{eq:ch05-colie-presentation}
\end{equation}
The differential is the map on invariant differentials induced
by $q$. This argument also proves that $\ell_G$ is perfect of
Tor amplitude $[-1,0]$ over an arbitrary base.

With cohomological shifts one has $d_{K[-1]}=-d_K$.
Consequently \eqref{eq:ch05-colie-presentation} identifies
$W(P)$ with $\ell_G[-1]$, including its differential.
The dual-isogeny theorem gives the exact presentation
\begin{equation}
 0\longrightarrow G^D\longrightarrow B^\vee
                  \xrightarrow{q^\vee}A^\vee\longrightarrow0;
 \label{eq:ch05-dual-presentation}
\end{equation}
see Chai--Oort, \S10.11, p.~525, which states the arbitrary-base
result and credits Oort's Theorem~19.1
\citep{TomeACh05ChaiOort2009}. Hence
\[
 \ell_{G^D}\simeq
 [\omega_{A^\vee}\xrightarrow{(q^\vee)^*}
                                     \omega_{B^\vee}]^{-1,0}.
\]
For a vector-bundle complex the dual differential is
$d_{K^\vee}^{n}=(-1)^{n+1}(d_K^{-n-1})^\vee$.
Its differential here is therefore
$-\operatorname{Lie}(q^\vee)$, and
\begin{equation}
 W(P)\simeq\ell_G[-1],\qquad
 V(P)\simeq\ell_{G^D}^\vee.
 \label{eq:ch05-hodge-ends}
\end{equation}
All these identifications are natural: they arise from
cotangent transitivity, flat base change, and duality of
isogenies. Under $f:G\to G'$ the map on the right is the dual
of the cotangent map for $f^D:(G')^D\to G^D$, so it has the
same contravariant direction as the middle map.

\end{proof}

\begin{lemma}[Changing an abelian presentation]
\label{lem:ch05-vertical-comparison}
Both $C_+$ and $C_-$ carry every morphism in $W(S)$ to an
equivalence of perfect complexes.
\end{lemma}

\begin{proof}
Let $(f,a,b):P\to P'$ belong to $W(S)$. The local Hodge
sequences of Lemma~\ref{lem:ch05-local-hodge-sequence} give a
map of cofiber sequences. The map on the left is
$\ell_{G'}[-1]\to\ell_G[-1]$, induced by the isomorphism $f$;
the map on the right is
$\ell_{(G')^D}^\vee\to\ell_{G^D}^\vee$, induced by its Cartier
dual. Both are equivalences. The middle map
$C_-(P')\to C_-(P)$ is therefore an equivalence by the
two-out-of-three property for a map of cofiber sequences.
The assertion for $C_+$ follows from
\eqref{eq:ch05-sign-isomorphism}.
\end{proof}

\subsection{Lifting finite strings and descending coherently}

We give the local localization argument explicitly. It applies
to the entire filtered complex as well as to its middle term.
For an ordinary category $\mathcal A$, write $B\mathcal A$ for
the space obtained by realizing its nerve. All categories can
be taken in fixed, sufficiently large universes.

\begin{lemma}[Coherent descent from abelian presentations]
\label{lem:ch05-presentation-localization}
Let $\mathcal D$ be a Zariski stack of infinity-categories on
schemes. A presentation functor
$\mathcal E(-)^{\mathrm{op}}\to\mathcal D(-)$, compatible with
restriction and carrying $W$ to equivalences, extends uniquely
up to a contractible space of choices to
$\operatorname{FFG}(-)^{\mathrm{op}}\to\mathcal D(-)$.
The assertion also holds on the Zariski site of a fixed scheme.
It is natural in such functors and in their transformations.
\end{lemma}

\begin{proof}
The issue is to make all choices of presentations compatible at
once. Products provide lifts of every finite string of maps,
and products within each lift category contract its space of
choices. The relative Rezk nerve then converts those contractions
into the required localization statement.

Fix a finite string over $U$,
\[
 \sigma=(G_0\xrightarrow{f_0}G_1\xrightarrow{f_1}
                         \cdots\xrightarrow{f_{n-1}}G_n).
\]
Let $\mathcal L_\sigma(U)$ be the category of strict lifts of
this string to $\mathcal E(U)$ and natural transformations
inducing the identity on the string of finite groups.
We first prove local nonemptiness and contractibility.

Choose, on a common Zariski open, embeddings
$j_i:G_i\hookrightarrow X_i$ into abelian schemes. For $k\geq i$
write $f_{ki}:G_i\to G_k$ for the composite, with
$f_{ii}=1$. Put
\begin{equation}
 A_i=\prod_{k=i}^nX_k,\qquad
 g\longmapsto\bigl(j_k f_{ki}(g)\bigr)_{k=i}^n.
 \label{eq:ch05-finite-string-lift}
\end{equation}
The first component is a closed immersion; the whole map is its
graph together with further morphisms, hence is a closed
immersion. Its quotient $B_i=A_i/G_i$ is an abelian scheme.
The tail projection $A_i\to A_{i+1}$ carries the embedded $G_i$
to $G_{i+1}$ by $f_i$ and induces the required map $B_i\to B_{i+1}$.
This constructs an object of $\mathcal L_\sigma$.

Two strict lifts have a categorical product in
$\mathcal L_\sigma$: take the product of their ambient abelian
schemes at every vertex, with the single diagonal embedding of
$G_i$, and take its quotient. All transition maps are products.
The universal property follows from that of the ambient products;
the quotient maps are forced by the fppf quotient property.
In particular, the quotient at a vertex is
\begin{equation}
 (A_i\times A_i')/\operatorname{diag}(G_i),
 \label{eq:ch05-diagonal-quotient}
\end{equation}
not the product of the two quotients.

For any chosen lift $P$, the product functor gives natural
transformations
\[
 \operatorname{id}\ \longleftarrow\ (-\times P)
                  \ \longrightarrow\ \operatorname{const}_P.
\]
Their nerves give a homotopy from the identity of
$B\mathcal L_\sigma$ to a constant map. Thus a nonempty
$\mathcal L_\sigma$ has contractible classifying space.
This argument concerns all morphisms of the lift category and
requires no equalization of parallel arrows.

Now consider the relative Rezk nerve of $(\mathcal E(U),W(U))$.
In degree $n$ it is
\[
 R_n(U)=B\mathcal A_n(U),
\]
where $\mathcal A_n(U)$ has all $[n]$-diagrams in $\mathcal E(U)$
as objects and natural transformations with components in $W(U)$
as arrows. The target degree is the nerve of the groupoid
\[
 \mathcal B_n(U)=\operatorname{Fun}([n],\operatorname{FFG}(U))^\simeq.
\]
The homotopy fiber over a string $\sigma$ is
$B\mathcal L_\sigma(U)$. To justify the fiber assertion, use the
iso-comma category whose objects are a lifted string together
with an isomorphism from its underlying finite-group string to
$\sigma$. Transport this lift along the isomorphism by
precomposing each group embedding with its inverse, keeping
the ambient abelian schemes and their maps. This identifies
the iso-comma category with $\mathcal L_\sigma(U)$ up to
equivalence. Transport composes as the group isomorphisms do.
Consequently $\mathcal A_n(U)$ is the Grothendieck construction
of these lift categories over the groupoid $\mathcal B_n(U)$.
Its classifying space is their homotopy sum; over a specified
object of that groupoid the homotopy fiber is the corresponding
classifying space. This verifies the asserted homotopy fiber,
rather than replacing it without justification by a strict fiber.

For each fixed $\sigma$, choose an open cover on which
\eqref{eq:ch05-finite-string-lift} exists. On each member of this
cover and on every smaller open, its restriction is still a lift.
The preceding contraction therefore makes the fiber presheaf
objectwise contractible on that open site. Since sheafification
of spaces preserves finite limits, the map
\begin{equation}
 R_\bullet\longrightarrow
 N_\infty\bigl(\operatorname{FFG}(-)\bigr)
 \label{eq:ch05-local-rezk-equivalence}
\end{equation}
is a degreewise equivalence after Zariski sheafification.
The target is already a sheaf in each degree: finite locally
free group schemes, their homomorphisms, and their isomorphisms
have Zariski descent. The argument proves ordinary sheaf
equivalence directly on a cover; it needs no hypercompleteness
assumption on the Zariski infinity-topos.

The relative Rezk nerve has the following universal property:
its complete-Segal-space completion presents the infinity-category
obtained by inverting $W$. This is Mazel-Gee, Theorem~3.8 and
Proposition~3.9 \citep{TomeACh05MazelGee2019}. In particular,
mapping it into a complete Segal space is equivalent to giving
a functor that inverts $W$, with the full mapping-space
universal property. The assumption that $W$ contains all
isomorphisms was built into its definition above.

For a stack $\mathcal D$, every degree of
$N_\infty\mathcal D$ is a sheaf: the operations
$\operatorname{Fun}([n],-)$ and passage to the maximal subgroupoid
preserve limits. Mapping \eqref{eq:ch05-local-rezk-equivalence}
into this complete Segal sheaf therefore gives precisely the
extension and its contractible space of choices. The relative
universal property identifies this with the asserted extension
of presentation functors. Taking opposite categories gives
the contravariant version. The mapping-space formulation also
gives the assertion for transformations and their higher
compatibilities.

This is a local localization assertion. It does not assert
$\mathcal E(S)[W(S)^{-1}]\simeq\operatorname{FFG}(S)$ on every
scheme before stackification. The argument supplies abelian
presentations locally and makes no assumption of a global one.
\end{proof}

The stack of perfect complexes is a suitable target. The exact
Zariski-descent statement for
$X\mapsto\operatorname{Perf}(X)$ on all schemes is Khan's
Lecture~7, \S7.1, the corollary on the first two pages
\citep{TomeACh05Khan2020Perfect}. It follows from descent for
derived quasi-coherent complexes and the locality of perfection.
Flat descent for module categories and locality of perfection
also give this statement through Lurie, Corollary~D.6.3.3,
Proposition~2.8.4.2(10), Proposition~6.2.3.1, and
Remark~6.2.5.6 \citep{TomeACh05LurieSAG2018}.

The same is true for the infinity-category of cofiber sequences
in perfect complexes. Indeed, functor categories on a fixed
finite diagram preserve limits. A descended diagram is a cofiber
sequence if it is one locally, because derived restriction is
exact and the restrictions to a cover are jointly conservative.
Thus the localization lemma descends the maps and the extension
class in a Hodge triangle together with its objects.

\subsection{The Hodge triangle and arbitrary base change}

\begin{proof}[Proof of Theorem~\ref{thm:ch05-delta-all-bases}]
The preceding localization lemma is applied to the entire Hodge
short exact sequence. This retains its extension class and all
maps. Its naturality then descends the termwise base-change
isomorphisms with their composition compatibilities.
Every morphism in $W$ induces equivalences on the ends of
\eqref{eq:ch05-filtered-presentation} by
\eqref{eq:ch05-hodge-ends}, and on the middle term by
Lemma~\ref{lem:ch05-vertical-comparison}. Thus
\eqref{eq:ch05-filtered-presentation} is a relative functor to
the stack of cofiber sequences in perfect complexes.
Lemma~\ref{lem:ch05-presentation-localization} descends this
entire functor. Its middle term defines $\Delta_S$ and its
ends give \eqref{eq:ch05-delta-hodge-triangle}. The natural
isomorphism \eqref{eq:ch05-sign-isomorphism} supplies the
positive-differential model
\eqref{eq:ch05-delta-positive-model} in the statement.

For clarity, every group homomorphism has a local presentation
by the construction used in the lemma. If $f:G\to G'$ and
$G\hookrightarrow A$, $G'\hookrightarrow A'$ are embeddings,
embed $G$ in $A\times A'$ by $(j,j'f)$. The two projections
give a diagram of presentations
\[
 P\longleftarrow R\longrightarrow P',
\]
whose first arrow lies in $W$ and whose second induces $f$.
The map $\Delta_S(G')\to\Delta_S(G)$ is the map to $C_-(R)$
followed by the inverse of $C_-(P)\to C_-(R)$.
The localization lemma proves that its choice, composition,
and higher compatibilities are canonical. In particular it
handles strings of every finite length, not only individual
arrows and pairs of composable arrows.

There is a useful check on the signs in this description.
If two ambient lifts $a_0,a_1:A\to A'$ of the same $f$ exist,
their difference factors as $a_1-a_0=u q$ for a unique
$u:B\to A'$. The quotient maps satisfy $b_1-b_0=q'u$.
The induced chain maps for $C_+$ differ by the homotopy $u^*$,
whereas those for $C_-$ differ by the homotopy $-u^*$.
Indeed the two components of $dh+hd$ are exactly the
differences of the indicated pullbacks. These homotopies agree
with the sign isomorphism; their higher compatibilities are
provided by the finite-string localization argument.

Let now $h:T\to S$ be any morphism. Pulling back a presentation
gives a presentation $P_T$: the fppf quotient and its exactness
are preserved by base change. Abelian de Rham and Hodge base
change yield natural chain isomorphisms
\[
 \mathbf Lh^*C_-(P)\simeq C_-(P_T),\qquad
 \mathbf Lh^*W(P)\simeq W(P_T),\qquad
 \mathbf Lh^*V(P)\simeq V(P_T).
\]
All terms are vector bundles, so derived pullback is computed
termwise. These isomorphisms preserve the short exact sequence,
commute with every presentation map, and compose with the
usual base-change isomorphisms for a second morphism of schemes.
The naturality assertion in
Lemma~\ref{lem:ch05-presentation-localization}, applied to
these diagrams and transformations, descends them to
\eqref{eq:ch05-delta-base-change} with all the stated
compatibilities. Equivalently, a cover admitting presentations
pulls back to such a cover of $T$, and the equivalences agree
on the full simplicial presentation data.

The intrinsic end terms have the same base-change property:
$G/S$ is flat, so cotangent base change is Tor independent;
Cartier duality commutes with arbitrary base change; and duals
of perfect complexes commute with derived pullback. Finally,
the local model $C_-(P)$ consists of vector bundles in degrees
$0,1$. Perfection and the asserted Tor amplitude are local for
the Zariski topology. This proves all parts of the theorem.
\end{proof}

\subsection{The crystalline comparison and the tensor formula}

\begin{proposition}[Comparison with the crystalline Hodge triangle]
\label{prop:ch05-delta-bbm-comparison}
Suppose that $p$ is locally nilpotent on $S$, and use the
crystalline setup of BBM~II, \S3.2. Denote by
$\Delta^{\mathrm{BBM}}_S(G)$ the complex of Zariski
$\mathcal O_S$-modules denoted $\Delta(G)_S$ there. Then
there is a canonical equivalence
\[
 \Delta_S(G)\simeq\Delta^{\mathrm{BBM}}_S(G)
\]
identifying \eqref{eq:ch05-delta-hodge-triangle} with BBM~II,
Proposition~3.2.10. It is natural in $G$ and compatible with
base change in that setting.
\end{proposition}

\begin{proof}
BBM~II, Theorem~3.1.2 and Definition~3.1.5, give the crystalline
complex and its abelian presentation. Proposition~2.5.8
identifies the abelian realization on $S$ with de Rham
cohomology. Remark~3.2.10(ii), p.~133, describes the triangle
by the two abelian Hodge sequences and explicitly uses the
opposites of their functorial vertical maps
\citep{TomeACh04BBM1982}. Thus the local filtered model is
exactly \eqref{eq:ch05-filtered-presentation}, with $C_-$.
These identifications are natural for presentation morphisms.
The uniqueness and naturality in
Lemma~\ref{lem:ch05-presentation-localization} identify the
descended filtered complexes and their transformations.
\end{proof}

The $p$-nilpotent triangle and its abelian Hodge description are
therefore already the BBM theorem. The arbitrary-base theorem
above is obtained from the all-base abelian inputs and the
explicit descent argument.

\begin{corollary}[The existence and tensor assertions]
\label{cor:ch05-l6-whole-claim}
The canonical existence, abelian-presentation, and Hodge-triangle
assertions for $\Delta$ hold over arbitrary schemes. The further
assertion that one may replace the classical Dieudonn\'e module
$M(G)$ by $\Delta_k(G)$ in the co-Lie tensor formula is false.
\end{corollary}

\begin{proof}
The positive assertions are
Theorem~\ref{thm:ch05-delta-all-bases}.
For the tensor assertion, let $k$ be a perfect field of
characteristic $p$, put $W=W(k)$, and use the classical left
Dieudonn\'e module normalization of
Section~\ref{sec:ch04-colie-complex}. With $D$ the Dieudonn\'e
ring and $Q=D/FD$ the right quotient, the correct formulas are
\begin{align*}
 \ell_G&\simeq Q\otimes_D^{\mathbf L}M(G),\\
 \Delta_k(G)&\simeq
       \bigl(\sigma^*M(G)\otimes_W^{\mathbf L}k\bigr)[-1]
\end{align*}
for finite commutative $p$-power-order groups. These are
Proposition~\ref{prop:ch04-colie-dieudonne}, specifically
\eqref{eq:ch04-colie-dieudonne} and
\eqref{eq:ch04-delta-dieudonne}; the presentation model here
is the same one as there. Counterexample
\ref{cex:ch04-delta-not-module} shows that, even with the
specified derived $D$-action, replacing $M(G)$ by $\Delta_k(G)$
fails for $G=\alpha_2/\mathbb F_2$: the proposed tensor has
cohomology dimensions $(1,2,1)$ in degrees $(-1,0,1)$, while
$\ell_G$ has dimensions $(1,1,0)$. Hence the replacement
fails.
\end{proof}

\begin{remark}[The formula on scan~94]
\label{rem:ch05-delta-source-reading-scope}
Corollary~\ref{cor:ch05-l6-whole-claim} distinguishes the
existence theorem from the tensor replacement.
Scan~94 displays $M$, with an
uncertain superscript; see
Section~\ref{sec:ch04-colie-complex}. The counterexample to
replacing $M$ by $\Delta$ is a statement about that replacement;
it does not refute the literal formula with $M$ or determine
the handwritten superscript.
\end{remark}

%% file: chapters/ch05_colie_filtered_questions.tex
\section[Co-Lie and deformation complexes]{Co-Lie complexes and filtered deformation questions}
\label{sec:ch05-source-scope-bridge}

We use cohomological grading, so that \(K[r]^i=K^{i+r}\).
For a commutative group scheme put
\(\ell_G=Le_G^*L_{G/S}\) and
\(\ell_G^\vee=R\mathcal Hom_{\mathcal O_S}(\ell_G,\mathcal O_S)\).
Write \(G^D\) for Cartier duality whenever \(G\) is finite locally
free. The manuscript routes below use one-based PDF scan numbers.
Cote~8, scans~4 and~10, have his page numbers~3 and~9;
cote~129, scan~94, has his page~95 and archive sheet~93.
The distinct degree conventions on those sheets are retained.

\subsection{The known human co-Lie and deformation statements}

\begin{proposition}[The finite locally free co-Lie formula]
\label{prop:ch05-source-illusie-colie}
Let \(G/S\) be commutative and finite locally free, and let \(J\)
be a quasi-coherent \(\mathcal O_S\)-module. There is a canonical
isomorphism
\begin{equation}
 R\mathcal Hom_{\mathcal O_S}(\ell_G,J)
 \simeq
 \tau_{\leq1}R\mathcal Hom_{\mathbf Z}(G^D,J).
 \label{eq:ch05-source-illusie-colie}
\end{equation}
The right side may be computed on the big Zariski site of \(S\),
or on its fppf site, and gives the indicated object of
\(D(S,\mathcal O_S)\). In particular, with
\(t_G=H^0(\ell_G^\vee)\) and
\(\nu_G=H^1(\ell_G^\vee)\),
\[
 \ell_G^\vee\simeq
 \tau_{\leq1}R\mathcal Hom_{\mathbf Z}(G^D,\mathcal O_S),
 \qquad
 t_G=\mathcal Hom_{\mathbf Z}(G^D,\mathcal O_S),
 \quad
 \nu_G=\mathcal Ext^1_{\mathbf Z}(G^D,\mathcal O_S).
\]
\end{proposition}

\begin{proof}[Human theorem and manuscript placement]
These are Illusie's formulas (2.1.5), (2.1.6) and (2.1.6.1),
printed p.~158, PDF p.~9, with the credit to Grothendieck recorded
there \cite{TomeACh04Illusie1985}.
They supply an exact finite locally free interpretation of the boxed
formula on cote~129, scan~93 (his p.~94, archive sheet~92).
The wider flat-group heading on that sheet does not enlarge the
hypotheses of this particular theorem.
\end{proof}

For the deformation statement, let \(R\) be a discrete commutative
ring. An \(R\)-module scheme below is flat and locally of finite
presentation over its base. Fix closed immersions
\[
 S_0\hookrightarrow S\hookrightarrow S',
 \qquad J\subseteq K\subseteq\mathcal O_{S'},
 \qquad JK=0,
\]
where \(J\) defines \(S\) in \(S'\), and \(K\) defines
\(S_0\) in \(S'\). Thus \(J\) is an \(\mathcal O_{S_0}\)-module.
Let \({}_R\ell_{H_0}^\vee\) denote the \emph{equivariant}
\(R\)-Lie complex. It is an object of
\(D(R\otimes_{\mathbf Z}^{L}\mathcal O_{S_0})\), whose underlying
\(\mathcal O_{S_0}\)-complex is the usual Lie complex.
This is the construction in Illusie, (2.1.7), printed p.~158;
the \(R\)-action is part of the datum. Put
\begin{equation}
 C_H={}_R\ell_{H_0}^{\vee}
       \otimes_{\mathcal O_{S_0}}^{L}J.
 \label{eq:ch05-source-equivariant-coefficients}
\end{equation}
In the following Ext groups, use sheaves of \(R\)-modules on the
big Zariski site of \(S_0\), and restrict \(C_H\) to \(D(R)\).

\begin{theorem}[Illusie's two deformation problems]
\label{thm:ch05-source-illusie-deformations}
With this setup the following statements hold.
\begin{enumerate}
\item Fix \(R\)-module schemes \(F',H'\) over \(S'\), write
\(F,H\) for their restrictions to \(S\), and let
\(f:F\to H\) be an \(R\)-linear group homomorphism.
There is an obstruction
\[
 o(f)\in\operatorname{Ext}^1_R(F_0,C_H).
\]
It vanishes if and only if \(f\) extends to \(F'\to H'\).
When it vanishes, the set of extensions is a torsor under
\(\operatorname{Ext}^0_R(F_0,C_H)\).
\item Let \(G/S\) be an \(R\)-module scheme and put
\(G_0=G\times_S S_0\). There is an obstruction
\[
 o(G)\in\operatorname{Ext}^2_R(G_0,C_G).
\]
It vanishes if and only if \(G\) extends to an \(R\)-module
scheme over \(S'\). When it vanishes, the isomorphism classes
of extensions, with their specified identification over \(S\),
form a torsor under \(\operatorname{Ext}^1_R(G_0,C_G)\).
The automorphisms of one extension inducing the identity on \(G\)
are \(\operatorname{Ext}^0_R(G_0,C_G)\).
\end{enumerate}
\end{theorem}

\begin{proof}[Human theorem and manuscript placement]
\leavevmode\par
This is Illusie, \S3.0 and Propositions~3.1--3.2, printed
pp.~166--168, PDF pp.~17--19 \cite{TomeACh04Illusie1985}.
The case \(R=\mathbf Z\) is the commutative-group statement.
Cote~129, scan~95 (his p.~96, archive sheet~94), changes the
morphism-lifting Ext subscript to \(\mathbf Z\), but later retains
an \(\mathcal O\)-subscript for the group-deformation display.
The theorem above gives the precise known Ext problem; it does not
identify the different printed subscripts without this comparison.
The marginal \(\operatorname{Hom}(\omega,J)\) notation on that sheet
is not a replacement for the equivariant coefficient complex in
the general statement.
\end{proof}

\begin{proposition}[The finite-level differential range]
\label{prop:ch05-source-bt-range}
Suppose \(p^N\mathcal O_S=0\), with \(N\geq1\), and let
\(G(n)\) be a truncated Barsotti--Tate group of level \(n\geq N\).
Its modules \(\omega=H^0\ell\), \(n_G=H^{-1}\ell\),
\(t=H^0\ell^\vee\), and \(\nu=H^1\ell^\vee\) are locally
free and have the same rank.
For \(n\geq n'\geq N\), the inclusion
\(G(n')\hookrightarrow G(n)\) induces an isomorphism on
\(\omega\), and the projection \(G(n)\to G(n')\) induces
an isomorphism on \(n_G\).
The inclusion-induced map on \(n_G\) and the projection-induced
map on \(\omega\) vanish when \(n-n'\geq N\).
\end{proposition}

\begin{proof}[Human theorem]
This is Illusie, 2.2.1(c), printed pp.~158--159, PDF pp.~9--10
\cite{TomeACh04Illusie1985}. It supplies the exact range for the
finite-level comments on cote~129, scan~95; the bound \(n'\geq N\)
and the separate difference bound are both retained.
\end{proof}

\subsection{The three degree conventions and the maps they retain}

The all-base construction in Theorem~\ref{thm:ch05-delta-all-bases}
assigns to every commutative finite locally free \(G/S\) a perfect
complex \(\Delta_S(G)\) of Tor amplitude \([0,1]\), with
\begin{equation}
 \ell_G[-1]\longrightarrow\Delta_S(G)
 \longrightarrow\ell_{G^D}^{\vee}\longrightarrow\ell_G.
 \label{eq:ch05-source-normalized-hodge}
\end{equation}
This is exactly the orientation of
\eqref{eq:ch05-delta-hodge-triangle}. For
\(0\to G\to A\xrightarrow{q}B\to0\), its positive model is
\([H^1_{\mathrm{dR}}(B/S)\xrightarrow{q^*}
H^1_{\mathrm{dR}}(A/S)]^{0,1}\).
The filtered model in \eqref{eq:ch05-filtered-presentation} uses
the opposite differential. Its subcomplex is literally
\(\ell_G[-1]\), because a shift by \([-1]\) changes the sign of
the differential. The indicated degreewise sign isomorphism
recovers the positive model.
For locally nilpotent \(p\), Proposition
\ref{prop:ch05-delta-bbm-comparison} identifies this triangle with
BBM~II, Proposition~3.2.10, including its maps
\cite{TomeACh04BBM1982}.

Here is the precise perfect-field bridge. Let \(k\) be perfect of
characteristic \(p\), \(W=W(k)\), and \(\sigma\) its Witt
Frobenius. Use the classical left Dieudonn\'e module \(M(G)\)
normalized by \(M(H)/FM(H)=\omega_H\) for a BT group \(H\).
Let \(P(G)=\sigma^*M(G)\) be its crystalline realization, and set
\[
 K(G)=P(G)\otimes_W^L k.
\]
For a finite commutative group of \(p\)-power order, the
formulas \eqref{eq:ch04-colie-dieudonne} and
\eqref{eq:ch04-delta-dieudonne} are
\begin{equation}
 \ell_G\simeq(D/FD)\otimes_D^L M(G),
 \qquad
 \Delta_k(G)\simeq K(G)[-1].
 \label{eq:ch05-source-perfect-field-bridge}
\end{equation}
Here \(FD\) is a right ideal, and \(D/FD\) is a
\((k,D)\)-bimodule. Before the shift, \(K(G)\) has degrees
\([-1,0]\), with
\(H^{-1}K=P(G)[p]\) and \(H^0K=P(G)/pP(G)\).
After the shift these occur in degrees \(0,1\).
For \(pG=0\), they are both \(P(G)\), with its specified
scalar convention. The shift and Frobenius twist serve different
purposes and both appear in \eqref{eq:ch05-source-perfect-field-bridge}.

\begin{center}
\begin{tabular}{p{.17\linewidth}p{.35\linewidth}p{.36\linewidth}}
Source & Retained notation and degree & Modern placement \\
\hline
Cote~8, scan~4 \cite{GrothCote8} & \(D=\mathbb\Delta^*\), degree \([0,1]\);
\(\ell[-1]\to\Delta^*\to\check\ell'\) &
The orientation of \eqref{eq:ch05-source-normalized-hodge};
identify \(\ell'=\ell_{G^D}\). \\
Cote~8, scan~10 \cite{GrothCote8} & Derived reduction of a crystalline \(\mathcal M\)
is called \(D\), without a compensating shift &
At the stated perfect-field normalization, reduction is \(K\);
the positive de Rham complex is \(K[-1]\). \\
Cote~129, scan~94 \cite{GrothCote129} & \((D/FD)\otimes_D^L M\) and a separate
\([0,1]\) Hodge triangle &
Keep the classical module \(M\), the crystalline realization
\(P\), and the complex \(\Delta\) distinct. \\
\end{tabular}
\end{center}

The table supplies an explicit normalization when the crystalline
object is identified with \(P(G)\). It does not silently supply
that identification over every base or equate all structures on
the two manuscript sheets. In particular, replacing \(M(G)\)
by \(\Delta_k(G)\) in the first formula of
\eqref{eq:ch05-source-perfect-field-bridge} is the different,
false replacement treated in Corollary~\ref{cor:ch05-l6-whole-claim}.
It does not refute the literal scan~94 formula with \(M\), whose
superscript remains uncertain in the source.

\subsection{The scalar Frobenius discrepancy}

\begin{proposition}[The literal two-composite display]
\label{prop:ch05-source-scalar-anomaly}
Let \(k\) be perfect of characteristic \(p\), \(W=W(k)\), and
let \(M\) be finite free over \(W\). For maps
\(F:\sigma^*M\to M\), \(V:M\to\sigma^*M\), the relations
\[
 FV=p\,\mathrm{id}_M,
 \qquad VF=\mathrm{id}_{\sigma^*M}
\]
force \(M=0\). In contrast, on the nonzero module \(M=W\),
the semilinear operators \(F=p\sigma\), \(V=\sigma^{-1}\)
satisfy \(FV=VF=p\).
\end{proposition}

\begin{proof}
Associativity gives \(F=F(VF)=(FV)F=pF\).
Since \(p-1\) is a unit of \(W\), this implies \(F=0\).
Thus \(p\,\mathrm{id}_M=FV=0\), and the \(p\)-torsion-free
module \(M\) is zero. For the second assertion,
\[
 p\sigma\sigma^{-1}(x)=px,
 \qquad \sigma^{-1}(p\sigma(x))=px,
\]
because \(\sigma(p)=p\).
\end{proof}

Cote~6, scan~9 \cite{GrothCote6} literally prints the two unequal scalar composites in
the first part of the proposition; the first attempted equality
\(FV=VF\) is canceled. The same page later gives the weight
relation \(FV=VF=p^i\), and scan~11 repeats that relation over
the perfect field. Thus the literal first display and the later
weight-one relation have different mathematical consequences.
The inserted weight \(2i\) on the Tate object with
\(F=V=p^i\), the following uncanceled weight-one wording, and
the weight-two convention on scan~12 remain distinct source
readings. The calculation above qualifies the literal display;
it does not erase those variants.

\subsection{Co-Lie transitivity and the six-term sequence}

For a group scheme \(H/S\), let
\(\ell_H=Le_H^*L_{H/S}\), with cohomological grading, and put
\(n_H=\mathcal H^{-1}(\ell_H)\) and
\(\omega_H=\mathcal H^0(\ell_H)\).

\begin{proposition}[Co-Lie transitivity]
\label{prop:ch05-colie-transitivity}
Let
\[
 0\longrightarrow G'\xrightarrow{i}G\xrightarrow{q}G''
   \longrightarrow0
\]
be an exact sequence of fppf sheaves represented by commutative
group schemes that are flat and locally of finite presentation over
a scheme \(S\). There is a canonical distinguished triangle in
\(D(\mathcal O_S)\)
\begin{equation}
 \ell_{G''}\longrightarrow\ell_G\longrightarrow\ell_{G'}
   \longrightarrow\ell_{G''}[1].
 \label{eq:ch05-colie-transitivity}
\end{equation}
Suppose, in addition, that the three co-Lie complexes are perfect
of Tor-amplitude contained in \([-1,0]\). A sufficient explicit
hypothesis is that each of \(G'/S\), \(G/S\), and \(G''/S\)
is a local complete intersection morphism. Then the cohomology
sequence of the triangle is
\begin{equation}
\begin{split}
 0\longrightarrow n_{G''}\longrightarrow n_G
  \longrightarrow n_{G'}\longrightarrow\omega_{G''}
  \longrightarrow\omega_G\longrightarrow\omega_{G'}
  \longrightarrow0.
\end{split}
\label{eq:ch05-colie-six-term}
\end{equation}
The maps are the maps induced by \(q\) and \(i\), together with
the connecting morphism of the triangle.
\end{proposition}

\begin{proof}[Cotangent transitivity and the identity section]
Exactness makes \(q\) a \(G'\)-torsor for the fppf topology.
Indeed, the group law identifies
\(G'\times_SG\) with \(G\times_{G''}G\), and \(q\) admits
sections fppf locally on its target. Consequently \(q\) is flat
and locally of finite presentation. Cotangent transitivity for
\(G\xrightarrow{q}G''\to S\) gives
\[
 Lq^*L_{G''/S}\longrightarrow L_{G/S}
 \longrightarrow L_{G/G''}\longrightarrow Lq^*L_{G''/S}[1].
\]
Apply \(Le_G^*\). Since \(q e_G=e_{G''}\), the first term
becomes \(\ell_{G''}\), and the second becomes \(\ell_G\).
For the third term use the cartesian square
\[
\begin{matrix}
 G'&\xrightarrow{i}&G\\
 \downarrow&&\downarrow q\\
 S&\xrightarrow{e_{G''}}&G''.
\end{matrix}
\]
It is Tor-independent because \(q\) is flat. Flat base change
for the cotangent complex therefore gives
\(Li^*L_{G/G''}\simeq L_{G'/S}\). As \(e_G=i e_{G'}\), this
identifies the third term with
\(Le_{G'}^*L_{G'/S}=\ell_{G'}\), proving
\eqref{eq:ch05-colie-transitivity}.

The cotangent complex of an lci morphism is perfect of
Tor-amplitude \([-1,0]\); derived pullback to the identity
preserves that bound. Under the stated amplitude hypothesis,
all cohomology outside degrees \(-1,0\) vanishes, so the long
exact cohomology sequence gives exactly
\eqref{eq:ch05-colie-six-term}.
\end{proof}

Illusie recalls this co-Lie exactness in \S2.1, especially (2.1.1)--(2.1.4), printed p.~157
(PDF p.~8)
\cite{TomeACh04Illusie1985}. The derived steps above are cotangent
transitivity, Tor-independent base change, and the lci amplitude
theorem \cite[Tags 08T4, 08QQ and 08SL]{TomeACh05StacksCotangentPlacement}.
The explicit additional amplitude hypothesis avoids using an
unstated general lci assertion for arbitrary flat groups.
Neither local freeness of each \(n_H\) or \(\omega_H\), nor a
splitting of the six-term sequence, is asserted.

For cote~129, scan~93 (his p.~94, archive sheet~92),
\eqref{eq:ch05-colie-six-term} fixes the order of the primes and
the connecting map in modern notation. It complements the
finite locally free boxed formula in
Proposition~\ref{prop:ch05-source-illusie-colie} and the separate
degree bridge at \eqref{eq:ch05-source-perfect-field-bridge}.
The marginal \(\operatorname{Hom}(\omega,J)\) notation on the
deformation sheet, cote~129, scan~95, remains a separate source
question; this transitivity statement does not identify it.

%% file: chapters/ch05_general_characters.tex
\section{Character sheaves and coefficient change}
\label{sec:ch05-gchar}

\paragraph{Site and source convention.}
Fix an algebraic stack \(S\), its lisse--étale topos
\(\mathscr T\), and its structure sheaf \(\mathcal O_S\).
All sheaves, tensor products, Ext groups and cohomology in this section
use this topos, unless a classifying topos is explicitly indicated.
Constant rings on \(\mathscr T\) carry a subscript only when needed.
The cotangent formula used below is
\cite[Appendix~B, Proposition~B.4, pp.~33--34]{TomeACh04BerghRydh2019},
in the version dated 2 May 2019.
Grothendieck's cote~8, scans~78--79, formulas~(1.3), (1.4) and
(1.8), give the manuscript routes for the character formula and its
descent. Scans~080--081 give the coefficient class and the inserted
prime restriction in the rank-one statement.

\begin{theorem}[The character formula]\label{thm:ch05-gchar-general}
Let \(M\) be a locally constant sheaf of abelian groups on \(S\), and
let \(D(M)=\mathcal Hom(M,\mathbf G_m)\) be its group of multiplicative
type. With \(e:S\to D(M)\) the unit,
\begin{equation}
 \ell_{D(M)/S}:=Le^*L_{D(M)/S}
 \simeq \mathcal O_S\otimes_{\mathbf Z_{\mathscr T}}^{L}M
 \quad\hbox{in }D(\mathcal O_S),
 \label{eq:ch05-gchar-human-formula}
\end{equation}
functorially in \(M\). Finite generation of \(M\) is not required.
\end{theorem}

\begin{proof}
This is the cited proposition of Bergh--Rydh, with their
\(C(G)=Le^*L_{G/S}\).
Their proof explicitly permits a character sheaf that is not finitely
generated. It uses the augmentation differential
\(m\mapsto d(x^m)\), a resolution by locally free abelian sheaves, and
cotangent transitivity and derived base change.
\end{proof}

\begin{remark}\label{rem:ch05-gchar-perfectness}
The theorem supplies a derived formula for arbitrary locally constant
characters. It does not make the resulting complex perfect when the
character sheaf is arbitrary. The finite local freeness assumptions
used for the Postnikov statements below are stated separately.
\end{remark}

\begin{proposition}[A specified classifying topos]
\label{prop:ch05-gchar-descent}
Suppose a specified principal cover gives a morphism
\(f:\mathscr T\to B_\pi\), where \(B_\pi\) is the topos of discrete
\(\pi\)-sets, with continuous action if \(\pi\) is profinite.
Let \(M_0\) be an abelian group object of \(B_\pi\) and
\(M=f^{-1}M_0\).
For a constant ring \(\Lambda\) and a specified map
\(\Lambda_{\mathscr T}\to\mathcal O_S\), there is a natural isomorphism
\begin{equation}
 \ell_{D(M)/S}\simeq
 f^{-1}\!\left(M_0\otimes_{\mathbf Z}^{L}\Lambda\right)
       \otimes_{\Lambda_{\mathscr T}}^{L}\mathcal O_S .
 \label{eq:ch05-gchar-classifying}
\end{equation}
If \(\Lambda\) is a field, the final tensor product may be computed
by ordinary tensor product.
\end{proposition}

\begin{proof}
Inverse image is exact and commutes with tensor products and free
abelian sheaves. It therefore takes a flat abelian resolution of
\(M_0\) to a flat resolution of \(M\), and commutes with derived
\(\mathbf Z\)-tensor. The result follows from
Theorem~\ref{thm:ch05-gchar-general} and derived associativity.
Over a field every sheaf of modules is flat, as can be checked
locally, so ordinary tensor computes the last derived tensor.
\end{proof}

\begin{lemma}[The positive two-extension]
\label{lem:ch05-gchar-twoext}
Let \(n\ge2\), put \(\Lambda=\mathbf Z/n\mathbf Z\), and let \(M\)
be a locally constant finite locally free \(\Lambda\)-module.
Let \(P=\mathbf Z[M]\) be the free abelian sheaf on the underlying
sheaf of sets, let \(P\to M\) send \([m]\) to \(m\), and put
\(R=\ker(P\to M)\). There is a canonical exact sequence
\begin{equation}
 0\longrightarrow M\xrightarrow{\delta}R/nR
 \longrightarrow P/nP\longrightarrow M\longrightarrow0,
 \qquad
 \delta(m)=n a\bmod nR ,
 \label{eq:ch05-gchar-positive-twoext}
\end{equation}
where \(a\) is any local lift of \(m\) to \(P\).
Its positive Yoneda class
\[
 \kappa_\Lambda(M)\in
 \operatorname{Ext}^2_{\Lambda_{\mathscr T}}(M,M)
 =H^2(\mathscr T,\mathcal End_\Lambda(M))
\]
is the connecting class of the truncation triangle of
\(C=\Lambda_{\mathscr T}\otimes_{\mathbf Z_{\mathscr T}}^L M\),
using the \(\Lambda\)-action from its first factor.
\end{lemma}

\begin{proof}
Locally \(M\) is constant. The sheaves \(P\) and \(R\) are locally
constant free abelian sheaves: for \(R\), use that a subgroup of a
free abelian group is free. Thus \([R\to P]\), in degrees
\([-1,0]\), is a flat abelian resolution of \(M\).
Reduction modulo \(n\) represents \(C\) by
\([R/nR\to P/nP]\).

Changing the lift \(a\) to \(a+r\), with \(r\in R\), changes \(na\)
by \(nr\), so \(\delta\) is well defined. If \(na=nr\) for some
\(r\in R\), torsion-freeness of \(P\) gives \(a=r\); this proves
injectivity. If \(r\in R\) dies in \(P/nP\), write \(r=na\);
its class is \(\delta\) of the image of \(a\) in \(M\).
The remaining exactness is immediate from \(P\to M\).

The two cohomology sheaves of \(C\) are consequently \(M\) in degrees
\(-1\) and \(0\). Its truncation triangle is the triangle associated
to the two-extension \eqref{eq:ch05-gchar-positive-twoext}.
Since \(M\) is finite locally free over \(\Lambda_{\mathscr T}\),
the positive-degree sheaf Ext groups from \(M\) vanish and
\(\mathcal Hom_\Lambda(M,M)=\mathcal End_\Lambda(M)\).
The local-to-global Ext spectral sequence gives the displayed
identification with \(H^2\).
\end{proof}

\begin{remark}[The coefficient action]\label{rem:ch05-gchar-action}
The action in the definition of \(C\) matters. Resolving
\(\Lambda\) by \([\mathbf Z\xrightarrow{n}\mathbf Z]\) and
retaining only the action on the other tensor factor can produce
an apparently split complex with a different coherent
\(\Lambda\)-action. A splitting in the derived category of abelian
sheaves does not establish \(\Lambda\)-linear formality of \(C\).
Sequence~\eqref{eq:ch05-gchar-positive-twoext} fixes the action and
the Yoneda convention used here.
\end{remark}

\begin{theorem}[Coefficient change without flatness of the structure sheaf]
\label{thm:ch05-gchar-nonflat}
Assume that \(\mathcal O_S\) is a \(\Lambda\)-algebra, with
\(\Lambda=\mathbf Z/n\mathbf Z\), and retain the finite locally free
\(M\) of Lemma~\ref{lem:ch05-gchar-twoext}. Put
\(E=M\otimes_\Lambda\mathcal O_S\).
There is a natural truncation triangle
\begin{equation}
 E[1]\longrightarrow\ell_{D(M)/S}\longrightarrow E
 \xrightarrow{\xi}E[2],
 \label{eq:ch05-gchar-coefficient-triangle}
\end{equation}
whose connecting class is the coefficient-change image of
\(\kappa_\Lambda(M)\):
\[
 H^2(\mathscr T,\mathcal End_\Lambda(M))
 \longrightarrow
 H^2(\mathscr T,\mathcal End_{\mathcal O_S}(E))
 =\operatorname{Ext}^2_{\mathcal O_S}(E,E).
\]
No flatness of \(\mathcal O_S\) over \(\Lambda\) is required.
The complex has \(H^{-1}=E\) and \(H^0=E\), and is perfect of
amplitude contained in \([-1,0]\).
\end{theorem}

\begin{proof}
Derived associativity and Theorem~\ref{thm:ch05-gchar-general} give
\[
 \mathcal O_S\otimes_\Lambda^L C
 \simeq\mathcal O_S\otimes_{\mathbf Z}^L M
 \simeq\ell_{D(M)/S}.
\]
Both cohomology sheaves of \(C\) are the flat
\(\Lambda\)-module \(M\). Derived tensor of its truncation triangle
therefore yields \eqref{eq:ch05-gchar-coefficient-triangle}.

The same conclusion follows directly from
\eqref{eq:ch05-gchar-positive-twoext}.
The modules \(R/nR\) and \(P/nP\) are \(\Lambda\)-flat.
Let \(Q\) be the image of \(R/nR\to P/nP\).
In \(0\to Q\to P/nP\to M\to0\), both the middle term and the
cokernel are flat, so \(Q\) is flat.
Both short exact sequences obtained by splitting the two-extension
at \(Q\) remain exact after tensoring with any \(\Lambda\)-algebra.
Thus its tensor with \(\mathcal O_S\) has endpoints \(E,E\) and is
the Postnikov two-extension of \(\ell_{D(M)/S}\).
This uses flatness of the endpoints, not merely flatness of the
two terms representing the complex.

Finite local freeness also gives
\[
 \mathcal End_{\mathcal O_S}(E)
 \simeq\mathcal End_\Lambda(M)\otimes_\Lambda\mathcal O_S.
\]
The local-to-global Ext identification and the functoriality of
Yoneda extensions identify the map on classes with this coefficient
map. Finally, \(M\) has finite underlying fibers locally, so \(P\)
and \(R\) are locally free of finite abelian rank. Their reductions
and their tensors with \(\mathcal O_S\) give a two-term finite
locally free representative.
\end{proof}

\input{his/ch05-character-coefficient-change.tex}

\begin{proposition}[Classifying-topos naturality]
\label{prop:ch05-gchar-class-naturality}
For \(M=f^{-1}M_0\) as in Proposition~\ref{prop:ch05-gchar-descent},
with \(M_0\) finite free over \(\Lambda=\mathbf Z/n\mathbf Z\),
the class \(\kappa_\Lambda(M)\) is the pullback of
\(\kappa_\Lambda(M_0)\) on \(B_\pi\).
Its coherent image is \(\xi\) in
\eqref{eq:ch05-gchar-coefficient-triangle}.
\end{proposition}

\begin{proof}
Exact inverse image commutes with the free abelian sheaf \(P\),
its kernel \(R\), reduction modulo \(n\), and the formula for
\(\delta\). It pulls back the entire positive two-extension.
Apply Theorem~\ref{thm:ch05-gchar-nonflat}.
For a profinite group the finite module \(M_0\) has continuous
action through a finite quotient, so these constructions are also
constructions of discrete continuous modules.
\end{proof}

\begin{proposition}[The lift-defect cocycle and its sign]
\label{prop:ch05-gchar-lift-sign}
Let \(\pi\) be discrete or profinite, let
\(\rho:\pi\to\mathrm{GL}_d(\Lambda)\) be continuous in the profinite
case, and let \(M_0=\Lambda^d\).
The coefficient module \(\operatorname{End}_\Lambda(M_0)\) has
action \(g\cdot X=\rho(g)X\rho(g)^{-1}\).
Choose integer matrices \(A_g\) lifting \(\rho(g)\), with \(A_1=I\);
their reductions are invertible over \(\mathbf Z/n^2\mathbf Z\).
In the profinite case choose them through the finite image of
\(\rho\). Define
\begin{equation}
 c_{\rm lift}(g,h)=
 \left(\frac{A_gA_h-A_{gh}}{n}\bmod n\right)
 \rho(gh)^{-1}.
 \label{eq:ch05-gchar-cocycle}
\end{equation}
For the usual inhomogeneous group-cochain differential,
\(c_{\rm lift}\) is a normalized two-cocycle, and the positive
Yoneda convention in \eqref{eq:ch05-gchar-positive-twoext} gives
\begin{equation}
 \kappa_\Lambda(M_0)=-[c_{\rm lift}].
 \quad\text{Equivalently, }c_\kappa=-c_{\rm lift}
 \text{ represents }\kappa_\Lambda(M_0).
 \label{eq:ch05-gchar-sign}
\end{equation}
The class vanishes if and only if \(\rho\) lifts to a representation
on a free rank-\(d\) module over \(\mathbf Z/n^2\mathbf Z\).
\end{proposition}

\begin{proof}
In \(\mathbf Z/n^2\mathbf Z\), equation
\eqref{eq:ch05-gchar-cocycle} is equivalent to
\[
 A_gA_h=(I+n\,c_{\rm lift}(g,h))A_{gh}.
\]
Associativity gives
\[
 c_{\rm lift}(g,h)+c_{\rm lift}(gh,k)
 =g\cdot c_{\rm lift}(h,k)+c_{\rm lift}(g,hk),
\]
which is the cocycle identity. Replacing \(A_g\) by
\((I+nX_g)A_g\) replaces \(c_{\rm lift}\) by
\[
 c_{\rm lift}(g,h)+X_g+g\cdot X_h-X_{gh}.
\]
Thus the cohomology class is independent of the lifts. It is zero
exactly when the lifts can be modified to satisfy the group law.
For profinite \(\pi\) all cochains and modifications here are
continuous; their values lie in finite discrete groups.

It remains to identify the sign of the Yoneda class.
Write \(P=\mathbf Z[M_0]\), and let
\(U:\mathbf Z^d\to P\) send the i-th basis vector to \([e_i]\).
For the actual permutation action on \(P\), put
\[
 D_g=gU-UA_g:\mathbf Z^d\longrightarrow R.
\]
With \(B(g,h)=(A_gA_h-A_{gh})/n\), direct calculation gives
\begin{equation}
 gD_h+D_gA_h-D_{gh}=-n\,U B(g,h).
 \label{eq:ch05-gchar-sign-calculation}
\end{equation}
Reduction of \(U\) modulo \(n\) is a nonequivariant
\(\Lambda\)-linear section \(s:M_0\to P/nP\).
Its group-cochain differential
\((ds)(g)=g s\rho(g)^{-1}-s\) lifts to
\[
 b(g)=\overline{D_g}\rho(g)^{-1}
 \quad\hbox{in }
 \operatorname{Hom}_\Lambda(M_0,R/nR).
\]
Using \(db(g,h)=g\cdot b(h)-b(gh)+b(g)\), equation
\eqref{eq:ch05-gchar-sign-calculation} gives
\[
 db(g,h)=\delta\bigl(-c_{\rm lift}(g,h)\bigr).
\]
The two consecutive connecting maps for
\eqref{eq:ch05-gchar-positive-twoext}, applied to
\(\mathrm{id}_{M_0}\), are therefore represented by
\(-c_{\rm lift}\). This is the positive Yoneda class and proves
\eqref{eq:ch05-gchar-sign}. The previously established lifting
criterion is unaffected by this sign.
\end{proof}

\begin{corollary}[Rank one over a prime field]
\label{cor:ch05-gchar-rankone-prime}
For \(n=p\) prime, a rank-one \(\mathbf F_p\)-representation has
\(\kappa_{\mathbf F_p}=0\). Consequently the corresponding
co-Lie triangle splits after any specified classifying-topos
pullback and coefficient change.
The same holds for a rank-one locally constant
\(\mathbf F_p\)-module on \(S\).
\end{corollary}

\begin{proof}
The representation factors through a finite group
\(H\subset\mathbf F_p^\times\).
Its order divides \(p-1\), so averaging makes the invariants
functor on \(\mathbf F_p[H]\)-modules exact. Hence
\[
 H^2(H,\operatorname{End}_{\mathbf F_p}(\mathbf F_p))=0.
\]
The class for \(\pi\) is its pullback, so it is zero.
Proposition~\ref{prop:ch05-gchar-class-naturality} and
Theorem~\ref{thm:ch05-gchar-nonflat} give the asserted splitting.
For a locally constant rank-one module, its frame torsor is the
specified \(\mathbf F_p^\times\)-torsor that supplies the
classifying map. This proof includes \(p=2\), when the frame
group is trivial, and does not depend on a cocycle sign.
\end{proof}

\begin{proposition}[A composite-coefficient boundary]
\label{prop:ch05-gchar-rankone-nine}
The character of \(C_3\) on \(\mathbf Z/9\mathbf Z\) sending a
generator to \(4\) has nonzero \(\kappa_{\mathbf Z/9}\).
\end{proposition}

\begin{proof}
The residue \(4\) has order \(3\) modulo \(9\).
Any lift to a unit modulo \(81\) has the form \(4+9a\), and
\[
 (4+9a)^3\equiv64+27a\pmod{81}.
\]
Equality with \(1\) would require \(27a\equiv18\pmod{81}\),
which is impossible. There is therefore no free rank-one
representation lift, and
Proposition~\ref{prop:ch05-gchar-lift-sign} gives the conclusion.
\end{proof}

\paragraph{The coefficient map.}
The arbitrary-character formula, the specified \(B_\pi\) descent,
and the finite locally free \(\mathbf Z/n\)-coefficient theorem
have distinct stated hypotheses.
The classifying-topos construction gives a map on \(H^2\);
injectivity and geometric detection require separate hypotheses.
The example above is a representation statement on \(B_{C_3}\).

%% file: chapters/ch05_global_colie_surfaces.tex
\section[Co-Lie surface obstructions]{Surface realization and the sharp co-Lie rank bound}
\label{sec:ch05-global-colie-surfaces}

\paragraph{The character formula and the geometric construction.}
The character formula is the natural isomorphism in
\citet{TomeACh04BerghRydh2019}, Appendix~B,
Proposition~B.4, pp.~33--34;
Grothendieck's cote~8, scans~78--79, formulas~(1.3), (1.4') and~(1.8),
already display its torus resolution and descent conventions.
Illusie's two-cohomology invariant and smooth-group resolution are in
\citet[\S4.1--4.3, pp.~173--174]{TomeACh05Illusie1972}.
We use the established character-lifting comparison of
Lemma~\ref{lem:ch04-character-lift-obstruction}.
The geometric method is Godeaux--Serre; precise human inputs are
\citet[\S6]{TomeACh05AntieauBhattMathew2021} and
\citet[Theorem~3.3, Propositions~3.4--3.5, Corollary~3.7,
pp.~347--351]{TomeACh04Kothari2026}, retaining their credit to
Serre's 1958 \emph{Sur la topologie des vari\'et\'es alg\'ebriques
en caract\'eristique $p$}.
The cyclic rank-two obstruction retains the Khare--Larsen and
Khare--Merkurjev credits preceding
Proposition~\ref{prop:ch04-cyclic-jordan-colie-obstruction}.
The additional surface detection, precise equations and rank consequences
are proved below.

Fix a prime \(p\), a finite group \(\Gamma\), and a finite-dimensional
\(\mathbf F_p[\Gamma]\)-module \(V\). For a finite étale
\(\Gamma\)-torsor \(Y\to S\), write
\[
 M=Y\times^\Gamma V,\qquad E=M\otimes_{\mathbf F_p}\mathcal O_S,
 \qquad D(M)=\mathcal Hom(M,\mathbf G_m).
\]
The character formula gives a perfect co-Lie complex with cohomology
\(E\) in degrees \(-1,0\). Its truncation triangle is
\begin{equation}
 E[1]\longrightarrow\ell_{D(M)/S}\longrightarrow E
 \xrightarrow{\xi}E[2],\qquad
 \xi\in\operatorname{Ext}^2_S(E,E)=H^2(S,\mathcal End(E)).
 \label{eq:ch05-colie-postnikov}
\end{equation}
It splits exactly when \(\xi=0\). The representation class
\(\kappa_V\in H^2(\Gamma,\operatorname{End}_{\mathbf F_p}V)\)
vanishes exactly when \(V\) lifts to a free
\(\mathbf Z/p^2\)-representation. The associated-bundle map takes
\(\kappa_V\) to \(\xi\), up to the fixed common sign convention.

\begin{lemma}[The degree-two edge map on a surface]
\label{lem:ch05-colie-surface-edge}
Let \(k\) be algebraically closed of characteristic \(p\), and let
\(Y\to S\) be a finite étale \(\Gamma\)-torsor with
\(H^0(Y,\mathcal O_Y)=k\) and \(H^1(Y,\mathcal O_Y)=0\).
Then
\[
 H^2(\Gamma,\operatorname{End}_{\mathbf F_p}(V)\otimes k)
 \longrightarrow H^2(S,\mathcal End(E))
\]
is injective. If also \(H^2(Y,\mathcal O_Y)=0\), it is an isomorphism.
\end{lemma}
\begin{proof}
The torsor's \v Cech nerve has terms \(\Gamma^a\times Y\).
Its \v Cech--cohomology double complex gives
\[
 E_2^{a,b}=H^a\!\left(\Gamma,
   \operatorname{End}_{\mathbf F_p}(V)\otimes H^b(Y,\mathcal O_Y)\right)
 \Longrightarrow H^{a+b}(S,\mathcal End(E)).
\]
No differential leaves \((2,0)\); its only possible incoming source
is \((0,1)\), which vanishes. Thus \(E_2^{2,0}=E_\infty^{2,0}\)
injects into total degree two. If \(H^2(Y,\mathcal O_Y)=0\),
the other terms of that total degree vanish too. The comparison with
the co-Lie class is the natural \v Cech--bar comparison in
Proposition~\ref{prop:ch04-colie-torsor-realization}; the injection
needs only the degree-one vanishing, unlike its degree-two isomorphism.
\end{proof}

\begin{lemma}[Equations from the norm span]
\label{lem:ch05-colie-norm-complete-intersections}
Put \(m=|\Gamma|\), \(W=\mathbf F_p[\Gamma]^{\oplus8}\),
and \(N=8m-1\). There is an explicitly specified invariant
degree-\(m\) linear system over \(\mathbf F_p\) such that, for
each \(n\in\{1,2,3\}\), its parameter-generic complete intersection
\(Y\subset\mathbf P(W)\) of dimension \(n\) is smooth,
geometrically connected and free under \(\Gamma\).
It is defined over a finite purely transcendental extension of
\(\mathbf F_p\); after algebraic closure its quotient \(S=Y/\Gamma\)
is smooth connected and projective, and \(Y\to S\) is a connected
finite étale \(\Gamma\)-torsor. Moreover
\[
 H^0(Y,\mathcal O_Y)=k,\qquad H^j(Y,\mathcal O_Y)=0
 \quad(0<j<n).
\]
\end{lemma}
\begin{proof}
For \(g\ne1\) of order \(a\), the regular permutation has
\(m/a\) cycles, and each eigenspace on a cycle has dimension at
most one, including when \(p\mid a\). Every projective eigenspace
on \(W\) therefore has codimension at least
\(8m(1-1/a)\geq4m\). The nonfree locus \(B\) is a finite union
of these eigenspaces. If \(m>1\), its codimension is at least eight;
if \(m=1\), it is empty. Put \(U=\mathbf P(W)\setminus B\).

For coordinates \(x_1,\ldots,x_{8m}\), expand the universal norm
\begin{equation}
 \prod_{g\in\Gamma}\left(\sum_{i=1}^{8m}a_i(gx)_i\right)
   =\sum_{|\alpha|=m}a^\alpha F_\alpha(x).
 \label{eq:ch05-universal-norm}
\end{equation}
Its coefficient polynomials are invariant degree-\(m\) forms over
\(\mathbf F_p\). Choose a basis \(F_1,\ldots,F_t\) of their
span \(\mathcal L_0\). Over an infinite field, their span is
the span of all products \(N_\ell=\prod_g g\ell\): a linear
functional killing all evaluations of a polynomial in the \(a_i\)
kills all its coefficients.

The system is basepoint free, since a linear form can avoid every
point of a finite orbit. At \(x\in U\), choose \(\ell\)
vanishing at \(x\) and not at the other orbit points. Exactly
one factor of \(N_\ell\) vanishes at \(x\), so
\(dN_\ell|_x=c_\ell d\ell|_x\) with \(c_\ell\ne0\).
Such \(\ell\)'s form a nonempty open subset of the space of
hyperplanes through \(x\); their differentials span the cotangent
space. Together with a section nonzero at \(x\), they show that
\(\mathcal L_0\) spans all first jets on \(U\).

Set \(r=N-n\), introduce algebraically independent \(u_{j\alpha}\),
and take
\begin{equation}
 K=\mathbf F_p(u_{j\alpha}),\qquad
 f_j=\sum_{\alpha=1}^t u_{j\alpha}F_\alpha(x),
 \quad Y=V(f_1,\ldots,f_r).
 \label{eq:ch05-norm-span-equations}
\end{equation}
At a fixed point, the \(r\) zero-value conditions are independent.
The incidence over \(B\) has dimension at most
\(rt+\dim B-r<rt\), so a generic tuple misses \(B\).
On \(U\), after imposing these values, the differential matrices
range over all \(r\)-by-\(N\) matrices. Rank deficiency has
codimension \(N-r+1=n+1\); the singular incidence has dimension
at most \(N+rt-r-(n+1)=rt-1\). Its image is not dense.
Thus the generic zero scheme is smooth and free. Basepoint freeness
also bounds its dimension by \(N-r\), while the projective dimension
theorem gives nonemptiness and dimension at least \(N-r\).
It is consequently a complete intersection of dimension \(n\).
These open conditions are defined over \(\mathbf F_p\), so they
hold for the generic coefficient field in
\eqref{eq:ch05-norm-span-equations} and after its algebraic closure.

The Koszul resolution has terms
\(\mathcal O_{\mathbf P^N}(-jm)^{\binom rj}\).
Intermediate cohomology of these line bundles vanishes, and their
negative twists have no global sections. Top-cohomology terms can
contribute only in total degrees \(N-j\geq N-r=n\).
This proves the asserted cohomology and connectedness.
Smoothness then makes the geometric irreducible components disjoint,
so there is a single one. The projective finite-group quotient exists;
because the action is free and \(\Gamma_k\) is finite étale,
the quotient map is a finite étale torsor, even if \(p\mid m\).
Smoothness descends, and projectivity and connectedness hold for
the quotient. These are the quotient facts in Kothari's Theorem~3.3.
\end{proof}

\begin{theorem}[Surface realization]
\label{thm:ch05-colie-surface}

If \(V\) has no free \(\mathbf Z/p^2\)-representation lift,
there are an algebraically closed field \(k\) of characteristic
\(p\), a smooth connected projective surface \(S/k\), and a
connected finite étale \(\Gamma\)-torsor \(Y\to S\), such that
\[
 \ell_{D(M)/S}\not\simeq E[1]\oplus E.
\]
The torsor monodromy is surjective onto \(\Gamma\); if \(V\)
is faithful, the monodromy of \(M\) is exactly \(\Gamma\).
The equations can be taken as \eqref{eq:ch05-norm-span-equations}
over a finite purely transcendental extension of \(\mathbf F_p\),
followed by algebraic closure. The complex is perfect, and
\([\ell_{D(M)/S}]=0\) in \(K_0(S)\).
\end{theorem}
\begin{proof}
Use Lemma~\ref{lem:ch05-colie-norm-complete-intersections} with
\(n=2\). Finite-group cochains commute with extension of the
coefficient field, so
\[
 H^2(\Gamma,\operatorname{End}(V)\otimes k)
 =H^2(\Gamma,\operatorname{End}(V))\otimes_{\mathbf F_p}k.
\]
The nonzero class \(\kappa_V\) stays nonzero, and
Lemma~\ref{lem:ch05-colie-surface-edge} carries it injectively to
\(\xi\). Equation~\eqref{eq:ch05-colie-postnikov} is nonsplit.
Connectedness of the torsor means its fundamental-group action on
the fiber is transitive, equivalently the monodromy map onto
\(\Gamma\) is surjective. The associated representation has
monodromy \(\rho(\Gamma)\). Perfection is étale local by the
character formula, and the truncation triangle gives
\([\ell]=[E]-[E]=0\).
\end{proof}

\begin{corollary}[Curves and minimum dimension]
\label{cor:ch05-colie-curves}

Every finite group is the group of a connected finite étale
torsor over a smooth connected projective curve over an algebraically
closed field of characteristic \(p\). For every such local system
on every smooth projective curve over any field of characteristic
\(p\), the co-Lie complex splits as \(E[1]\oplus E\), possibly
noncanonically and even when the representation does not lift.
Together with Theorem~\ref{thm:ch05-colie-surface}, dimension two is
minimal for a nonzero coherent co-Lie obstruction.
\end{corollary}
\begin{proof}
For existence, use the norm-span construction with \(n=1\).
For splitting, \(E\) is locally free and coherent cohomology
on a noetherian curve vanishes in degree two; hence
\(\operatorname{Ext}^2(E,E)=H^2(\mathcal End(E))=0\).
Apply \eqref{eq:ch05-colie-postnikov}. Smooth zero-dimensional
projective schemes also have zero coherent degree-two cohomology;
the surface theorem supplies the first possible nonvanishing.
\end{proof}

\subsection{The exact prime-field general-linear list}

\paragraph{Source scope.}
\citet[\S6, Theorem~6.2 and Remark~6.3]{TomeACh05Stasinski2021}
gives the order-of-transvection proof for \(p\geq5\), credits the
idea to Y.~de Cornulier, and distinguishes the small SL exceptions.
Its historical references are Sah's 1974 paper, Section~II,
Theorem~7, and the 1977 sequel, Proposition~0.3
\citep{TomeACh05Sah1974,TomeACh05Sah1977}.
These locators for Sah's papers are Stasinski's; we have not checked them against Sah's text.
The following direct proof establishes the precise GL statement
over \(\mathbf F_p\), including all small cases, without importing
an SL list or asserting a corresponding list over \(\mathbf F_{p^f}\).

\begin{proposition}[General-linear sections]
\label{prop:ch05-general-linear-sections}
For a positive integer \(d\), the map \(\mathrm{GL}_d(\mathbf Z/p^2)\to
\mathrm{GL}_d(\mathbf F_p)\) has a group section exactly when
\[
 d=1\quad\text{or}\quad(d,p)\in\{(2,2),(3,2),(2,3)\}.
\]
\end{proposition}
\begin{proof}
A lift in dimension \(d\), restricted to
\(\operatorname{diag}(\mathrm{GL}_e,I_{d-e})\), gives a lift
in dimension \(e\leq d\) by its upper-left blocks: the off-diagonal
blocks are divisible by \(p\), so their cross products vanish
modulo \(p^2\). It suffices to prove the first obstructed ranks.

For \(p\geq5\), set \(T=I+N\), \(N=E_{12}\).
Every lift is \(A=T+pX\), and
\[
 A^p=T^p+p\sum_{i=0}^{p-1}T^iXT^{p-1-i}=I+pN\ne I.
\]
Indeed, the summands modulo \(p\) have coefficients
\(1,i,p-1-i,i(p-1-i)\) on \(X,NX,XN,NXN\), and all four
sums vanish for \(p\geq5\). An order-\(p\) transvection cannot
lift with its order, proving the obstruction in rank two.

For \(p=3\), restrict to the commuting order-three matrices
\(I+E_{12},I+E_{13}\) in dimension three. Lifts
\(A=I+E_{12}+3X\), \(B=I+E_{13}+3Y\) would satisfy
\[
 A^3=I+3(E_{12}+E_{12}XE_{12})=I,
 \qquad [X,E_{13}]+[E_{12},Y]=0.
\]
The first equation gives \(x_{21}=-1\); the \((2,3)\)-entry
of the second gives \(x_{21}=0\), a contradiction.

For \(p=2\), use the four commuting involutions with nilpotent
parts \(E_{13},\allowbreak E_{14},\allowbreak E_{23},\allowbreak E_{24}\). Write their lifts
\(A,B,C,D\) with respective corrections \(2X,2Y,2Z,2W\).
The \((1,3)\)-entry of \(A^2=I\) gives
\(x_{11}+x_{33}=1\). After division by two, the indicated
commutation entries give, in \(\mathbf F_2\),
\[
\begin{array}{c|c|l}
BA=AB&(1,4)&x_{11}+x_{44}+y_{34}=0\\
CA=AC&(2,3)&x_{22}+x_{33}+z_{21}=0\\
CB=BC&(2,4)&z_{21}+y_{34}=0\\
DA=AD&(2,4)&x_{22}+x_{44}=0.
\end{array}
\]
Their sum contradicts \(x_{11}+x_{33}=1\).

Rank one lifts by the multiplicative Teichm\"uller section:
each \(a\in\mathbf F_p^\times\) has a unique lift satisfying
\(\widetilde a^{p-1}=1\), and uniqueness makes it multiplicative.
For \((d,p)=(2,2)\), the matrices over \(\mathbf Z/4\)
\[
 R=\begin{pmatrix}0&-1\\1&-1\end{pmatrix},\qquad
 S=\begin{pmatrix}0&1\\1&0\end{pmatrix}
\]
satisfy \(R^3=S^2=I\), \(SRS=R^{-1}\). Their group has at
most six elements and maps onto the six-element
\(\mathrm{GL}_2(\mathbf F_2)\), hence maps isomorphically.

For \((2,3)\), over \(\mathbf Z/9\) set
\[
 i=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\quad
 j=\begin{pmatrix}2&2\\2&-2\end{pmatrix},\quad k=ij,
 \quad q=\frac{-I+i+j+k}{2},\quad t=\frac{i-j}{4}.
\]
The eight matrices \(Q=\{\pm I,\pm i,\pm j,\pm k\}\) are a
quaternion group and reduce injectively modulo three.
Quaternion multiplication gives
\[
 q^3=I,\quad qiq^{-1}=k,\quad qjq^{-1}=i,\quad qkq^{-1}=j,
\]
\[
 t^2=I,\quad tit^{-1}=-j,\quad tjt^{-1}=-i,
 \quad tqt^{-1}=q^{-1}.
\]
Here \(4^2=-2\) modulo nine, and \(\det t=-1\).
Thus \(\langle Q,q\rangle\) has 24 elements and reduces to
\(\mathrm{SL}_2(\mathbf F_3)\), while adjoining \(t\) gives
48 elements reducing onto \(\mathrm{GL}_2(\mathbf F_3)\).
Reduction is an isomorphism.

For \((3,2)\), over \(\mathbf Z/4\) take
\[
 A=\begin{pmatrix}1&1&0\\0&3&0\\0&2&3\end{pmatrix},\qquad
 B=\begin{pmatrix}0&0&1\\1&0&0\\0&1&0\end{pmatrix}.
\]
Both have determinant one. On the seven lines represented by
\[
 (0,0,1),(0,1,0),(1,0,0),(1,1,1),(1,2,3),(1,3,2),(2,1,3),
\]
they act respectively by \((2\ 6)(4\ 7)\) and
\((1\ 3\ 2)(5\ 6\ 7)\). The reductions of the lines are
distinct. A kernel element in \(\langle A,B\rangle\) fixes
all seven lines, so the three coordinate lines make it diagonal
and the fourth line makes it scalar. Determinant one forces that
scalar in \(\{1,3\}\) to be one. Reduction is injective.
The reductions of \(A\) and its \(B\)-conjugates are the
three elementary matrices with positions \((1,2),(2,3),(3,1)\);
their commutators give the remaining elementary matrices.
They generate \(\mathrm{GL}_3(\mathbf F_2)\), proving surjectivity.
\end{proof}

\begin{theorem}[Sharp minimum rank and arbitrary-base splitting]
\label{thm:ch05-colie-minimum-rank}

The smallest finite rank of an étale locally constant
\(\mathbf F_p\)-sheaf on a smooth connected projective scheme
over an algebraically closed field for which the co-Lie complex
does not split is
\[
 r(p)=\begin{cases}4,&p=2,\\3,&p=3,\\2,&p\geq5.\end{cases}
\]
Each minimum occurs on a smooth connected projective surface
with full monodromy \(\mathrm{GL}_{r(p)}(\mathbf F_p)\).
If every stalk rank of \(M\) is less than \(r(p)\), its co-Lie
complex splits on every characteristic-\(p\) scheme, without
finiteness, smoothness or connectedness assumptions.
\end{theorem}
\begin{proof}
Rank zero is trivial. In a split-list positive rank \(d\), apply
the fixed group section to the
\(\mathrm{GL}_d(\mathbf F_p)\)-frame torsor of \(M\).
It produces a free \(\mathbf Z/p^2\)-local-system lift;
the universal class \(\kappa\), and therefore its coherent image,
vanish. This uses the frame torsor on an arbitrary scheme, not a
connected finite-type fundamental-group presentation. Locally varying
ranks are handled on their open-and-closed rank strata.
This proves the lower bound and its arbitrary-base strengthening.
At the displayed rank, the tautological representation is non-liftable
by Proposition~\ref{prop:ch05-general-linear-sections}. Its surface
from Theorem~\ref{thm:ch05-colie-surface} is an example, and its
faithfulness gives full GL monodromy.
\end{proof}

\begin{corollary}[Linear surface ranges]
\label{cor:ch05-colie-linear-surfaces}

For the tautological representation of \(\mathrm{GL}_d(\mathbf F_p)\),
a surface with connected torsor and nonsplit associated co-Lie complex
exists exactly for
\[
 p=2,\ d\geq4;\qquad p=3,\ d\geq3;\qquad p\geq5,\ d\geq2.
\]
In the other ranks it splits on every base. For \(p\geq5\),
there is also such a surface for the rank-two representation of
\(C_p\) with generator \(I+E_{12}\); rank one always lifts.
\end{corollary}
\begin{proof}
Apply the surface theorem to the non-liftable representations in the
proof of Proposition~\ref{prop:ch05-general-linear-sections}; its
sections prove the complementary universal statement.
\end{proof}

\begin{proposition}[The specified norm-span threefold]
\label{prop:ch05-colie-norm-threefold}

For \(\Gamma=\mathrm{GL}_d(\mathbf F_p)\), take exactly the
equations \eqref{eq:ch05-norm-span-equations} with \(n=3\).
The resulting smooth projective threefold \(S=Y/\Gamma\) has
full GL monodromy, and its class \(\xi\) is nonzero exactly
outside the list of Proposition~\ref{prop:ch05-general-linear-sections}.
Full monodromy alone does not imply nonvanishing, even on smooth
connected projective surfaces or threefolds.
\end{proposition}
\begin{proof}
The complete intersection has \(H^1(\mathcal O_Y)=H^2(\mathcal O_Y)=0\),
so Lemma~\ref{lem:ch05-colie-surface-edge} is an isomorphism in degree
two. The precise GL list gives the assertion. For the last clause,
use the connected curve torsor of Corollary~\ref{cor:ch05-colie-curves}
and pull it back to \(C\times\mathbf P^1\) or
\(C\times\mathbf P^2\). The cover remains connected and its
class is the pullback of zero.
\end{proof}

\begin{remark}[Norm-span equations]
\label{rem:ch05-colie-norm-binding}
The equations in Proposition~\ref{prop:ch05-colie-norm-threefold} are
linear combinations of the coefficients of universal product norms.
Using a single product norm for each equation instead gives,
generically, a union of distinct linear intersections. That construction
does not give the smooth connected positive-dimensional complete
intersection established above.
\end{remark}

%% file: chapters/ch05_three_deformation_scopes.tex
\section{The three crystalline deformation theorems}
\label{sec:ch05-three-deformation-scopes}

The three alternatives in Grothendieck's Nice address are known
theorems. They are stated in section~4, pp.~433--434 of
\cite{TomeACh05GrothendieckNice1971}, and with the BBM crystal
and a proof of the extension to arbitrary divided powers in
\citet[Remark~2.6, p.~11 of the 14 June 2010 version]
{TomeACh05LauSmoothness2010}. We state that result in the
contravariant convention used throughout this tome. The connected
and dual-connected alternatives do not require nilpotent divided
powers.

Let \((B,I,\gamma)\) be a divided-power ring, suppose that
\(p^N B=0\), and put \(R=B/I\). Write
\(\mathbb D(H)_{B/R}\) for the evaluation of the full
contravariant BBM crystal. Its underlying site was specified in
Section~\ref{subsec:ch04-btf-site}; compatibility of \(\gamma\)
with the canonical divided powers on \(p\) is not imposed here.
The ideal \(I\) is automatically nil: choose \(m\) with
\(p^N\mid m!\), and use \(x^m=m!\gamma_m(x)=0\).
This does not imply that \(I\) is a nilpotent ideal.

Denote by \(\mathcal H_\gamma(B/R)\) the category of pairs
\((H,F)\), where \(H\) is a BT group over \(R\) and \(F\)
is a direct summand of \(\mathbb D(H)_{B/R}\) reducing to
\(\omega_H\). A morphism from \((H,F)\) to \((H',F')\)
is a group homomorphism \(u:H\to H'\) such that
\[
 \mathbb D(u)_{B/R}(F')\subseteq F.
\]
Thus the category retains all homomorphisms. A lift \(G/B\)
determines its reduction and its transported Hodge submodule.

\begin{theorem}[Grothendieck--Messing deformation in three scopes]
\label{thm:ch05-three-deformation-scopes}

The Hodge functor from \(\operatorname{BT}(B)\) to
\(\mathcal H_\gamma(B/R)\) restricts to an equivalence in
each of the following cases:
\begin{enumerate}
\item the groups have connected geometric fibers;
\item their Cartier duals have connected geometric fibers;
\item the divided powers are nilpotent, with no restriction
on the groups.
\end{enumerate}
In the first two cases the target is restricted by the same
condition on \(H\). In the third case we use the bounded
divided-power filtration convention preceding Theorem~\ref{thm:ch04-btf-three-scopes}: some \(I^{[m]}\)
vanishes locally. The second condition is also described as
having no nonzero multiplicative subgroup part on geometric
fibers. It is not a condition on multiplicative quotients.

These assertions include \(p=2\) and require no noetherian
hypothesis. They hold on schemes with the corresponding local
assumptions and locally direct-summand Hodge submodules.
\end{theorem}

\begin{proof}[Human theorem and the mechanism of its proof]
The ring statement is precisely the theorem in Lau's
Remark~2.6 cited above. Lau uses the covariant crystal
\(D_{\mathrm{cov}}\); applying his statement to Cartier
duals gives our convention
\(\mathbb D(G)=D_{\mathrm{cov}}(G^D)\), whose Hodge
submodule is \(\omega_G\). No second dual or additional
annihilator is inserted in this change of notation.

For bounded nilpotent divided powers the input is
\citet[V.1.1--V.1.6, pp.~150--151]{TomeACh04Messing1972}.
The local-liftability condition in the category used there is
provided over an affine nilpotent thickening by
\citet[Theorem~4.4(a) and (f), pp.~171--172]
{TomeACh04Illusie1985}. The separate noetherian hypothesis in
clause~(e) is not part of those two assertions.

Lau's extension to arbitrary divided powers uses the relative
logarithm of a unipotent formal group. Its decisive finiteness
argument is the following. Let \(C\) be a flat augmented
\(B\)-algebra whose augmentation ideal \(J\) is nil.
Extend the divided powers to \(IC\). An element of \(IJ\)
has a finite expression \(z=\sum_{i=1}^t a_i j_i\), with
\(a_i\in I\) and \(j_i\in J\). Choose \(e_i\) such that
\(j_i^{e_i}=0\). The divided-power addition identity gives
\[
 \gamma_n(z)=
 \sum_{n_1+\cdots+n_t=n}
       \prod_{i=1}^t\gamma_{n_i}(a_i)j_i^{n_i}.
\]
Every summand is zero when \(n>\sum_i(e_i-1)\).
For finitely many elements the union of their finite coefficient
lists gives the corresponding bound for mixed products. Hence
the divided-power exponential and logarithm terminate on each
input:
\[
 \exp_\gamma(z)=\sum_{n\geq0}\gamma_n(z),\qquad
 \log_\gamma(1+z)=
   \sum_{n\geq1}(-1)^{n-1}(n-1)!\gamma_n(z).
\]
Their inverse and addition identities are identities of integral
divided-power polynomials, so the argument works also at~\(2\).
It supplies no common bound for the entire ideal \(IJ\).

For the coordinate algebra of the Cartier dual of a unipotent
formal Lie group, \(J\) is nil. The coordinate algebra is flat:
in formal coordinates it is a filtered union of the duals of
finite free coordinate quotients. The augmentation splits
\(C=B\oplus J\), so \(IC\cap J=IJ\). Group-like elements reducing
to~\(1\) lie in \(1+IJ\), and the logarithm carries them
to primitive elements in \(IJ\). The reverse map is the
exponential: the assertions follow by applying the addition
identities to comultiplication. These are respectively the
relative group points and relative Lie points. This explains
why the relative logarithm remains an isomorphism without a
nilpotence bound on \(\gamma\).

Lau applies this mechanism to the formal completion of the
universal vector extension. His argument then uses Messing's
construction and deformation theorem and the crystal comparison
of Berthelot--Messing, (3.2.11), to obtain the stated equivalence
with the BBM crystal. We use that theorem at this
step; the relative logarithm computation alone does not
reconstruct the crystal or prove effectivity.
The comparison is cited from Lau's argument
\cite{TomeACh05BerthelotMessing1990}; we have not checked its proof.

Crystalline Cartier duality supplies the other group-theoretic
alternative. In a fixed covariant convention it identifies a
Hodge summand with its annihilator in the dual module. Since
the summands are finite locally direct summands, taking the
annihilator twice returns the original summand. The dual of a
filtration-preserving homomorphism preserves the annihilator
filtration in the reverse direction. Thus duality transfers
both the Hom bijections and essential surjectivity, not merely
the set of isomorphism classes. The duality input is BBM,
section~5.3, as used in Lau's proof.

Finally, a nil ideal does not change the underlying topological
space. Apply the ring statement on affine opens. Full
faithfulness lifts the overlap identifications uniquely, and
their cocycle equation follows from its equation on the closed
base. The finite locally free group schemes at each torsion
level, their maps, and their BT exactness conditions descend
along the Zariski cover. The filtrations and all homomorphisms
descend as well. This proves the stated scheme passage.
\end{proof}

\begin{remark}[Two nilpotence conventions]
\label{rem:ch05-two-nilpotence-conventions}
Messing's Definition~III.1.1 and Remark~III.1.2, p.~77,
distinguish the bounded divided-power filtration from eventual
vanishing on each fixed element
\citep{TomeACh04Messing1972}. The finite-support argument above
uses the latter property on \(IJ\). It neither asserts that
\(J\) is a nilpotent ideal nor replaces the explicitly bounded
hypothesis in the third case of the theorem. No divided-power
nilpotence hypothesis is present in the first two cases.
\end{remark}

%% file: chapters/ch05_complete_reconstruction.tex
\section{Reconstruction over a complete base}
\label{sec:ch05-complete-reconstruction}

Fix a prime \(p\). Throughout this section \(A\) is a commutative
ring for which \(A\longrightarrow\varprojlim_N A/p^N A\) is an
isomorphism. Put \(A_N=A/p^N A\), for \(N\geq1\). In particular,
the special fiber in this notation is \(A_1\).
Neither noetherianity nor a bound on the \(p\)-torsion of \(A\)
is imposed.

The rational reconstruction assertion is due to
\citet[section~5, pp.~434--435]{TomeACh05GrothendieckNice1971}.
Its integral form requires a distinction at \(2\). We prove the
complete criterion by combining the deformation theorem with a
specific Kummer extension. The proof performs cancellation by \(2\) over
\(\mathbb Z_2\), before passing to the possibly torsion ring \(A\).

\subsection{The complete Hodge-pair category}

We use the contravariant crystal \(\mathbb D\). Thus its Hodge
sequence on a base where \(p\) is nilpotent is
\[
 0\longrightarrow\omega_G\longrightarrow\mathbb D(G)_S
 \longrightarrow\Lie(G^D)\longrightarrow0.
\]
The full crystalline-site construction and this functorial
sequence are those of
\citet[Theorem~3.3.3, Corollary~3.3.5 and
Theorem~3.3.10]{TomeACh04BBM1982}.
The divided powers on the site need not be nilpotent.

\begin{definition}[Complete Hodge pairs]
\label{def:ch05-hodge-pairs}
For a \(p\)-divisible group \(G_0\) over \(A_1\), put
\[
 P_A(G_0)=\varprojlim_N\mathbb D(G_0)_{(A_1,A_N)}.
\]
Here the evaluation uses the canonical divided powers
\(\gamma_m(pa)=p^m a^m/m!\) on \(pA_N\).
These evaluations and their transition maps are part of the full
crystal. They form a compatible system of finite projective modules;
its limit is finite projective by
\citet[Lemma~2.14]{TomeACh04Lau2014Relations}.

Let \(\mathcal H(A)\) be the category whose objects are pairs
\((G_0,F_G)\), where \(F_G\) is a direct summand of \(P_A(G_0)\)
whose reduction is the Hodge submodule \(\omega_{G_0}\).
A morphism from \((G_0,F_G)\) to \((H_0,F_H)\) is a homomorphism
\(f_0:G_0\to H_0\) such that
\[
 \mathbb D(f_0)_A(F_H)\subseteq F_G.
\]
For \(G/A\), the compatible Hodge summands of \(G_{A_N}\)
give a direct summand denoted by \(\omega_G\subset P_A(G_{A_1})\).
Indeed, both the summands and their quotients are compatible
finite projective systems, and the limiting exact sequence
splits because its quotient is projective.
They define the covariant assignment of categories
\[
 \Phi_A:\operatorname{BT}(A)\longrightarrow\mathcal H(A),
 \qquad G\longmapsto(G_{A_1},\omega_G).
\]
Although \(\mathbb D\) reverses module maps, a morphism in
\(\mathcal H(A)\) is oriented by its group homomorphism.
\end{definition}

These are the complete-base versions of the Hodge data in
\citet[sections~4--5]{TomeACh05GrothendieckNice1971}
and \citet[V.1.1--V.1.6]{TomeACh04Messing1972}.
For a category with additive Hom groups, the notation
\([1/p]\) below means localization of its Hom groups; it does
not add unchosen integral lattices to its objects.

\begin{lemma}[Effectivity over a complete affine base]
\label{lem:ch05-complete-effectivity}
Reduction gives an equivalence
\[
 \operatorname{BT}(A)\ \simeq\
 \varprojlim_N\operatorname{BT}(A_N).
\]
The limit on the right includes compatible identifications
under reduction, not only compatible isomorphism classes.
\end{lemma}

\begin{proof}
Apply \citet[Lemmas~2.14--2.15, p.~2221]
{TomeACh04Lau2014Relations} to the system \(A_N\).
Its transition maps are surjective with nilpotent kernels,
so satisfy the radical-kernel hypothesis. The algebraic step
is that compatible finite projective modules are obtained by
lifting a finite idempotent presentation. Tensor operations
and the compatible finite-flat Hopf systems then pass to the
limit. The cited equivalence includes all morphisms and the
chosen transition identifications.
\end{proof}

\begin{lemma}[The two rational Hom conventions]
\label{lem:ch05-rational-pair-hom}
For two objects of \(\mathcal H(A)\), localizing their integral
Hom group gives exactly the special-fiber quasi-homo\-morphisms
whose crystalline maps preserve \(F_H[1/p]\) and \(F_G[1/p]\).
\end{lemma}

\begin{proof}
Put \(Q_G=P_A(G_0)/F_G\). The integral pair Hom group is the
kernel of the additive obstruction map
\[
 \begin{split}
 \delta:\Hom(G_0,H_0)&\longrightarrow\Hom_A(F_H,Q_G),\\
 f_0&\longmapsto
 \bigl(F_H\hookrightarrow P_A(H_0)
 \xrightarrow{\mathbb D(f_0)_A}P_A(G_0)\twoheadrightarrow Q_G\bigr).
 \end{split}
\]
Suppose \(p^{-r}f_0\) preserves the rational filtrations.
Then \(\delta(f_0)\) becomes zero after inverting \(p\).
Choose finite generators \(v_1,\ldots,v_s\) of \(F_H\).
For each \(j\), a power \(p^{e_j}\) kills
\(\delta(f_0)(v_j)\). Taking the maximum exponent \(e\) gives
\(p^e\delta(f_0)=0\), so \(p^e f_0\) is an integral pair
morphism. Consequently
\[
 p^{-r}f_0=p^{-(r+e)}(p^e f_0)
\]
belongs to the localized integral Hom group. The opposite
inclusion is immediate.
This is the finite-presentation localization principle of
\citet[Lemma~10.10.2, Tag~0583]{TomeACh05StacksHomLocalization}
applied to the filtration defect. The exponent is chosen for
this morphism; no uniform bound on the torsion of \(A\) is used.
\end{proof}

\subsection{The reconstruction criterion}

\begin{theorem}[Complete integral and rational reconstruction]
\label{thm:ch05-complete-reconstruction}
For every \(A\) as above, \(\Phi_A\) is faithful and induces a
fully faithful functor after inverting \(p\).
Its integral functor on the whole category
\(\operatorname{BT}(A)\) is fully faithful if and only if
\[
 p\geq3,\qquad\text{or}\qquad p=2\ \text{and}\ 2A=0.
\]
For odd \(p\), it is an equivalence with \(\mathcal H(A)\).
At \(p=2\), for every \(G,H\), the cokernel of
\[
 \Hom_A(G,H)\longrightarrow
 \Hom_{\mathcal H(A)}(\Phi_A(G),\Phi_A(H))
\]
is annihilated by \(2\).
\end{theorem}

\noindent\textit{Human sources.}
The rational statement is Grothendieck's
section~5 in \cite{TomeACh05GrothendieckNice1971}.
The odd-prime statement is the complete-base form of
Grothendieck--Messing deformation theory; it is also stated in
\citet[section~2.2.10, with the odd-prime setting of section~1.2]
{TomeACh05GrahamVanHoftenHowe2026}.
The full integral criterion is proved below by the cited
deformation and crystal results together with the explicit
Kummer obstruction.

\begin{proof}[Proof of the positive assertions]
At an odd prime, nilpotent divided powers classify the group
at every finite level. At~\(2\), first lift twice the proposed
map across \(A/4A\to A/2A\); the later steps use divided
powers on \(4A_N\) and cost no further factor. Complete-base
effectivity then gives the group maps over \(A\).

The canonical divided powers, including their well-definedness
in the presence of \(p\)-torsion, were proved in
Theorem~\ref{thm:pd-canonical-weight}. For odd \(p\),
\[
 v_p(p^m/m!)=m-v_p(m!)\geq m/2.
\]
Thus every divided-power monomial of weight at least \(2N\)
in \(pA_N\) vanishes. At \(p=2\), the restriction to \(4A_N\)
satisfies
\[
 v_2(4^m/m!)=2m-v_2(m!)=m+s_2(m)\geq m,
\]
so weight \(N\) suffices there. Here \(s_2(m)\) is the binary
digit sum. Canonical divided powers on \(2A_N\) need not be
nilpotent: \(\gamma_{2^r}(2)\) has valuation \(1\) in
\(\mathbb Z_2\), for every \(r\).

We use the categorical deformation theorem of
\citet[V.1.6]{TomeACh04Messing1972}, in the form compared with
the BBM crystal by
\citet[Remark~2.6]{TomeACh05LauSmoothness2010}.
On a nilpotent divided-power thickening, lifts of a group are
classified by direct-summand lifts of its Hodge filtration,
and group homomorphisms are exactly the corresponding
filtration-preserving maps. The local-liftability condition in
Messing's formulation is satisfied here:
\citet[Theorem~4.4(a) and (f), pp.~171--172]
{TomeACh04Illusie1985}, presenting Grothendieck's theorem,
first lifts a finite truncation over the affine nilpotent
thickening and then extends that chosen lift to the full group.
The noetherian hypothesis of the separate clause~(e) is not
needed for these clauses.

For odd \(p\), apply this theorem to every
\(A_N\twoheadrightarrow A_1\). The reduction of \(F_G\)
is precisely its Hodge datum. Full faithfulness gives unique
compatible transition identifications for the lifts of a fixed
pair, and the same theorem classifies their morphisms.
Lemma~\ref{lem:ch05-complete-effectivity} makes this system
effective over \(A\). This proves the equivalence.

For \(p=2\), let \(f_0:G_{A_1}\to H_{A_1}\) be an integral
morphism of Hodge pairs. The ideal of \(A_2\to A_1\) satisfies
\(I^2=2I=0\). Theorem~\ref{thm:ch04-square-zero-hom}
therefore gives a homomorphism
\[
 f_2:G_{A_2}\longrightarrow H_{A_2}
 \quad\text{with reduction }2f_0.
\]
For \(N\geq2\), evaluate the crystal on
\(A_N\twoheadrightarrow A_2\), with divided powers on
\(4A_N\). Its value identifies with \(P_A(G_{A_1})/2^N\).
To specify this identification, the full crystalline site
over \(\Spec A_2\) has the morphism
\[
 (\Spec A_1,\Spec A_N,2A_N)
 \longrightarrow (\Spec A_2,\Spec A_N,4A_N).
\]
The ambient map is the identity; the closed-subscheme map is
\(\Spec A_1\to\Spec A_2\). The required ideal inclusion
is \(4A_N\subseteq2A_N\), with the divided powers related
by restriction. The crystal transition is an isomorphism,
and functoriality in
the reduced group identifies the map of \(f_2\) with
\(2\mathbb D(f_0)\).
These facts use the full crystalline site and
Definition~1.2.1 of \cite{TomeACh04BBM1982}; they do not
assert a deformation equivalence for nonnilpotent divided powers.

The resulting map preserves the Hodge submodules.
The deformation theorem now applies to \(4A_N\), whose divided
powers are nilpotent, and lifts \(f_2\) uniquely to the actual
groups \(G_{A_N},H_{A_N}\). Uniqueness gives compatibility in
\(N\). Effectivity produces a homomorphism over \(A\) reducing
to \(2f_0\). This proves the asserted cokernel bound.

For faithfulness at any prime, factor \(A_N\to A_1\) into the
maps \(A_j\to A_{j-1}\), \(j\geq2\). Their kernels satisfy
\(I^2=pI=0\), so Theorem~\ref{thm:ch04-square-zero-hom}
gives injectivity on Hom at each step. A map reducing to zero
on \(A_1\) is zero at every level, and hence is zero over \(A\).
Localization preserves this injection. For a rational target
morphism, Lemma~\ref{lem:ch05-rational-pair-hom} first clears
its denominator and its filtration defect. At \(2\), multiplying
once more by \(2\) gives a lift as just proved; division by the
total power gives the required quasi-homomorphism.
At odd primes the integral equivalence already gives the lift.

Finally, if \(p=2\) and \(2A=0\), reduction is the identity on
the group and the Hodge submodule is functorial. Thus integral
full faithfulness is immediate. The remaining necessity is
Proposition~\ref{prop:ch05-dyadic-obstruction}.
\end{proof}

\subsection{The obstruction on every complete dyadic base}

The Kummer \(p\)-divisible group used below is a classical
construction. \citet[section~3.2 and Lemma~3.2.1]
{TomeACh05Howe2020} gives it over an arbitrary ring and credits
Katz--Mazur, section~8.7; we cite the latter through Howe. Its finite-flat construction
and transition maps were proved in
Lemma~\ref{lem:ch04-square-zero-kummer-family}.
The obstruction concerns a specified special-fiber homomorphism,
so retaining its congruence condition is essential.

\begin{proposition}[A dyadic Hodge-pair morphism which does not lift]
\label{prop:ch05-dyadic-obstruction}

If \(A\) is separated and complete for the \(2\)-adic topology
and \(2A\ne0\), there are two ordinary height-two
\(2\)-divisible groups over \(A\) and a morphism of their Hodge
pairs which is not the reduction of a group homomorphism.
They are obtained by base change from \(\mathbb Z_2\).
\end{proposition}

\begin{proof}
The squaring map compares the two Kummer groups and forces
their Hodge lines to agree over \(\mathbb Z_2\). That equality
survives base change. A lift of the prescribed identity would
then have to send a specific \(2\)-torsion point to a root
satisfying an impossible congruence.

For \(q\in\mathbb Z_2^\times\), let \(T_q=E(q)\) be the
Kummer group of Lemma~\ref{lem:ch04-square-zero-kummer-family}.
At \(m=2^n\) its components have equations
\[
 T_q[m]=\coprod_{0\leq i<m}
 \Spec\mathbb Z_2[x]/(x^m-q^i),
\qquad
 (i,x)+(j,y)=
 \bigl(i+j-mc,xyq^{-c}\bigr),
\]
where \(c=\lfloor(i+j)/m\rfloor\), and its transition is
\((i,x)\mapsto(2i,x)\). It is an extension of
\(\mathbb Q_2/\mathbb Z_2\) by \(\mu_{2^\infty}\).
The group \(T_1\) is split. The reductions of \(T_1\) and
\(T_{-1}\) modulo \(2\) are canonically the same split group.

There is a homomorphism
\[
 v:T_{-1}\longrightarrow T_1,\qquad (i,x)\longmapsto(i,x^2).
\]
It respects the component equations because
\((x^2)^m=(-1)^{2i}=1\); squaring also removes the carry
factor in the group law. It commutes with the transitions.
On the common special fiber it is multiplication by \(2\) on
the multiplicative factor and the identity on the étale factor.

Let \(P=\mathbb Z_2 e_m\oplus\mathbb Z_2 e_e\) be the period
module of this split special fiber, with its multiplicative
and étale summands. The Hodge line of \(T_1\) is
\(F_1=\mathbb Z_2 e_m\).
The quotient of \(T_{-1}\) by its multiplicative subgroup is
étale, so its Hodge submodule \(F_{-1}\) is also a direct-summand
line. Under the common crystalline identification,
\(\mathbb D(v)\) has matrix \(\operatorname{diag}(2,1)\).
Hodge functoriality gives
\[
 2e_m\in F_{-1}.
\]
The quotient \(P/F_{-1}\) is free over \(\mathbb Z_2\).
It has no \(2\)-torsion, so \(e_m\in F_{-1}\).
A direct-summand line containing this primitive vector equals
\(\mathbb Z_2 e_m\). Hence \(F_{-1}=F_1\).

This equality survives arbitrary base change to \(A\):
crystal transition maps, the Hodge sequence and the split
summands commute with that base change. Consequently the
identity of the common special fiber is a morphism from the
Hodge pair of \(T_{1,A}\) to that of \(T_{-1,A}\).
Cancellation by \(2\) in the preceding argument took place over
\(\mathbb Z_2\), not over \(A\).

Suppose a group homomorphism over \(A\) lifted this identity.
At the \(2\)-torsion level, apply it to the section \((1,1)\)
of \(T_1[2]\). Its image lies in component \(1\): the idempotent
of component \(0\) reduces to zero, hence lies in
\(2A\subseteq\operatorname{Jac}(A)\), and is therefore zero.
Its coordinate would be an element \(r\in A\) with
\[
 r^2=-1,\qquad r\equiv1\pmod{2A}.
\]
Write \(r=1+2b\). Then
\[
 0=r^2+1=2(1+2b+2b^2).
\]
The second factor is a unit, since it is in \(1+2A\).
It follows that \(2=0\), contrary to \(2A\ne0\).
This proves the failure of fullness and completes the criterion.
\end{proof}

The proof remains valid when \(A\) contains roots of \(-1\).
For example, the element \(t\) in
\((\mathbb Z/4)[t]/(t^2+1)\) is such a root, but it does not
satisfy the required congruence \(t\equiv1\pmod{2A}\).
The assertion is failure to lift this specified identity,
not a blanket assertion that the underlying groups never
become isomorphic after a base change.

%% file: chapters/ch05_serre_tate_universal_extensions.tex
\section{Serre--Tate parameters and universal extensions}
\label{sec:ch05-serre-tate-universal-extensions}

Serre--Tate theory describes infinitesimal deformations of an abelian
scheme through its Barsotti--Tate group. Universal vector extensions
then connect this deformation problem with crystalline linear algebra.
The comparison requires precise choices: a nilpotent thickening,
divided powers where crystalline transport is used, and linear maps
on the vector coefficients. The examples below show what fails when
these requirements are removed.

\subsection{Categorical deformation and normalized transport}

\begin{theorem}[Serre--Tate equivalence]
\label{thm:ch05-serre-tate-equivalence}
Let \(B\) be a ring on which \(p\) is nilpotent, let \(I\subset B\)
be a nilpotent ideal, and put \(R=B/I\).  The category of abelian
schemes over \(B\) is equivalent to the category of triples
\[
 (A_0,G,\iota),\qquad
 A_0/R\text{ abelian},\quad G/B\text{ a BT group},\quad
 \iota:G_R\xrightarrow{\sim}A_0[p^\infty].
\]
Morphisms are pairs of homomorphisms compatible with \(\iota\).
The functor sends \(A\) to its reduction and \(A[p^\infty]\)
with the canonical identification.  This is an equivalence of
categories, including full faithfulness and essential surjectivity;
it is not only a correspondence between isomorphism classes.
The corresponding marked deformation groupoids are therefore
equivalent. No noetherian hypothesis on \(B\) is required.
\end{theorem}

\begin{proof}[Classical proof route]
This is \citet[Theorem~1.2.1]{TomeACh05Katz1981SerreTate}, whose proof is credited
there to Drinfeld. Rigidity and the homomorphism-lifting argument
give full faithfulness; the construction
of an abelian lift from the lifted BT group gives essential
surjectivity. Taking the fiber over a fixed \(A_0\) gives the marked
groupoid statement. Grothendieck's Nice outline gives the same
categorical form in its own height notation
\cite[pp.~431--432]{TomeACh05GrothendieckNice1971}.
The stated hypothesis is a nilpotent ideal, not an arbitrary nilideal.
\end{proof}

\begin{definition}[Universal extension with linear coefficients]
\label{def:ch05-universal-vector-extension}
For a BT group \(G\) on a \(p\)-nilpotent base, write
\[
 0\longrightarrow V(G)\xrightarrow{i}E(G)
   \xrightarrow{\pi}G\longrightarrow0,
 \qquad V(G)=\mathbf V(\omega_{G^\vee}).
\]
Here \(\mathbf V(W)\) means the additive vector group whose sections
are sections of \(W\).  Universality uses \emph{linear} coefficient
maps \(V(G)\to W\), not arbitrary additive-polynomial maps.
If \(p^n=0\), Messing's construction is the pushout of
\[
 0\longrightarrow G[p^n]\longrightarrow G
   \xrightarrow{[p^n]}G\longrightarrow0
\]
along its universal map to the vector hull
\cite[IV.1.8--1.10]{TomeACh04Messing1972}.
\end{definition}

\begin{proposition}[Normalized PD transport and linear reconstruction]
\label{prop:ch05-ue-pd-scope}
For existing lifts over a nilpotent thickening on a base where \(p\)
is locally nilpotent, assume that the divided powers on its ideal
are nilpotent. Messing constructs a canonical homomorphism between the entire
fppf groups from a homomorphism of their reductions.  This map
need not preserve their displayed vector kernels.  Its uniqueness
is subject to the exponential normalization in IV.2.2, not uniqueness
among arbitrary group homomorphisms.  Composition and PD base change
give the entire group crystal of IV.2.5; its formal completion and
its Lie crystal are separate objects.  The book initially uses its
locally infinitesimally liftable category \(BT'\); for two already
provided lifts the comparison has no additional existence demand.
The abelian case is treated in IV.2.8.1.

In the subgroup reconstruction theorem, vector subgroups belong
to the distinguished linear-equivalence class specified in
\cite[V.1.7]{TomeACh04Messing1972}.  Arbitrary subgroup embeddings are
not classified by their Lie algebras.  Also the comparison
\(\mathbb E(A[p^\infty])\to\mathbb E(A)\) in V.2.1 induces
an isomorphism of Lie crystals, not an isomorphism of the entire
groups.
\end{proposition}

\begin{proof}[Classical proof route]
The exponential normalization fixes the correction of a lifted map
and makes composition and PD pullback compatible; this is
\citet[IV.2.2--2.5]{TomeACh04Messing1972}. The reconstruction statement is
V.1.7, where the distinguished equivalence class is part of the
definition. V.2.1 gives the abelian comparison after applying Lie.
Thus no uniqueness among arbitrary underlying group maps, or an
entire-group isomorphism between the abelian and BT extensions,
is part of these cited assertions.
\end{proof}

\subsection{Nonlinear infinitesimal automorphisms}

\begin{proposition}[A nonlinear infinitesimal automorphism]
\label{prop:ch05-ue-nonlinear-automorphism}
Over \(B=\mathbb F_p[\epsilon]/(\epsilon^2)\), the universal extension
of \(M=(\mathbb Q_p/\mathbb Z_p)_B\) has a nonidentity
automorphism which reduces to the identity, fixes its quotient,
preserves its vector subgroup, and induces the identity on Lie.
The action on the vector subgroup is not \(B\)-linear.
After extending the base to \(k[\epsilon]/(\epsilon^2)\), with
\(k\) algebraically closed of characteristic \(p\), the same
phenomenon occurs for the entire universal extension of a constant
ordinary elliptic curve.
\end{proposition}

\begin{proof}
Take \(B=\mathbb F_p[\epsilon]/(\epsilon^2)\) and
\(M=(\mathbb Q_p/\mathbb Z_p)_B\).  As an fppf sheaf, its
universal extension can be written
\[
 C_B=(\mathbb G_a\oplus\mathbb Z[1/p])/\mathbb Z,
 \qquad (a,r)\sim(a+n,r-n).
\]
For completeness, an extension of \(\mathbb Z[1/p]\) by an
additive coefficient sheaf killed by \(p^n\) splits canonically:
lift \(r/p^n\) locally and multiply the lift by \(p^n\).
The result is independent of the lift and therefore glues.
There are no homomorphisms from \(\mathbb Z[1/p]\) to that
coefficient sheaf.  The Hom--Ext sequence for
\(0\to\mathbb Z\to\mathbb Z[1/p]\to M\to0\)
now identifies the universal extension with the displayed pushout.
Its vector subgroup consists of \([a,0]\), and its quotient is
\(r\bmod\mathbb Z\).

Set \(P(X)=X^{p^2}-X^p\) and define
\[
 \Phi([a,r])=[a+\epsilon P(a),r].
\]
The polynomial is additive and \(P(n)=0\) for integers in
characteristic \(p\); hence the formula descends through the
relation and is a homomorphism of fppf sheaves.  Since
\(\epsilon^p=0\),
\[
 P(a+\epsilon P(a))=P(a).
\]
Thus the inverse replaces \(+\epsilon P\) by \(-\epsilon P\),
also when \(p=2\).  The automorphism reduces to the identity,
fixes the quotient \(M\), and preserves the vector subgroup.
Its restriction there is the nonidentity polynomial
\(a\mapsto a+\epsilon(a^{p^2}-a^p)\).
Both nonlinear coefficients are visible in \(B[X]\), so this
is a nontrivial sheaf morphism even though a small set of scalar
points might not detect it.  Since \(P'=0\), its differential
is the identity.  Its action on the vector subgroup is not linear.

This also gives an example for the entire universal extension of
an ordinary elliptic curve over an algebraically closed field of
characteristic \(p\).  Its universal pushout map
\(A[p]\to\mathbb G_a\) can be normalized to be the quotient
\(A[p]\to\mathbb Z/p\) followed by \(1\mapsto1\).
On the pushout \((\mathbb G_a\oplus A)/A[p]\), the function
\([a,x]\mapsto P(a)\) descends for precisely the same reason.
The function \(Q(a)=a^p-a\) also descends through this pushout,
and the descended function \(P\) equals \(Q^p\). Thus its
absolute differential is zero on the entire extension, including
directions not detected by the possibly inseparable quotient map
from \(\mathbb G_a\times A\). Adding \(\epsilon Q^p\) in the
vector factor gives the same automorphism and inverse and acts
as the identity on its full Lie algebra.
\end{proof}

\begin{corollary}[Rigidity with fixed linear coefficients]
\label{cor:ch05-ue-fixed-endpoint-rigidity}
An automorphism of an extension of a BT group by a vector group
over a \(p\)-nilpotent base is the identity if it fixes both
endpoints. For a universal extension it suffices to fix the BT
quotient and act linearly on the vector kernel.
\end{corollary}

\begin{proof}
For a BT group \(G\) and a vector group \(W\) on a base killed
by \(p^n\), a map \(G\to W\) is zero: \([p^n]\) is an
epimorphism on \(G\) and zero on \(W\).
Consequently an automorphism of an extension fixing both endpoints
is the identity.  For the universal extension, a map fixing \(G\)
and acting \emph{linearly} on \(V(G)\) also fixes \(V(G)\):
universality identifies its coefficient map with the identity.
The fixed-endpoint assertion then applies.  Thus subgroup
preservation alone and preservation of its linear structure are
different conditions.
\end{proof}

\subsection{The entire group can depend on an ordinary nilpotent lift}

\begin{proposition}[Dependence of the entire group on the lift]
\label{prop:ch05-ue-entire-group-dependence}
Let \(k\) be algebraically closed of characteristic \(p\), and set
\[
 B=k[t]/(t^{p+1}),\qquad R=k,\qquad q=1+t.
\]
Let \(G_q\) be the ordinary height-two BT extension of
\(M=\mathbb Q_p/\mathbb Z_p\) by \(N=\mu_{p^\infty}\)
with marked ordinary parameter \(q\); let \(G_1=N\oplus M\).
These parameters and their functoriality are the ordinary
extension construction used in \cite[Theorem~2.1 and its proof]{TomeACh05Katz1981SerreTate}.
Then \(E(G_q)\) and \(E(G_1)\) are not isomorphic even
as unmarked fppf groups. The corresponding Serre--Tate lifts
\(A_q,A_1\) of an ordinary elliptic curve also have nonisomorphic
entire universal extensions \(E(A_q),E(A_1)\).
\end{proposition}

\begin{proof}
First determine an intrinsic subgroup of \(E(G)\).
In characteristic \(p\), its construction is the pushout along
\(\alpha:G[p]\to\mathbb G_a\) of the \([p]\)-sequence.
Every group map \(\mu_p\to\mathbb G_a\) is zero over any
characteristic-\(p\) ring: the coordinate algebra of \(\mu_p\)
has basis \(1,z,\ldots,z^{p-1}\), with \(\Delta z^j=z^j\otimes z^j\).
Comparing coefficients in
\(\Delta f=f\otimes1+1\otimes f\) first kills all coefficients
of \(z^j\), \(j\ne0\), and then the constant coefficient.
The same computation works after any base change.  Hence every
map \(G[p]\to\mathbb G_a\) descends through its fppf quotient
\(G[p]/\mu_p=\mathbb Z/p\).  Such maps are parametrized by the
image of \(1\); the universal one is
\[
 \alpha:G[p]\twoheadrightarrow\mathbb Z/p
      \lhook\joinrel\longrightarrow\mathbb G_a,
 \qquad 1\longmapsto1.
\]
The second map is a monomorphism, so \(\ker\alpha=\mu_p\).

Write the pushout as
\[
 E(G)=(\mathbb G_a\oplus G)/
       \{(\alpha(a),-a):a\in G[p]\},
\]
and let \(j:G\to E(G)\) be its second-factor map.
The pushout relation gives \(\ker j=\ker\alpha=\mu_p\).
Because \([p]\) kills \(\mathbb G_a\),
\([p]E(G)=j([p]G)\) as image sheaves.  Multiplication by
\(p\) is fppf-surjective on \(G\), so
\[
 \boxed{\quad pE(G)=j(G)\simeq G/\mu_p.\quad}
\]
The left-hand side is the image sheaf of the intrinsic group
endomorphism \([p]\), so every group isomorphism of universal
extensions preserves it.  This computation uses no chosen
vector subgroup on the target of such an isomorphism.

The connected--étale sequence of \(G/\mu_p\) has factors
\(N/\mu_p\simeq N\) and \(M\).  Identify the first quotient
using \([p]:N\to N\).  Quotienting the extension is the pushout
along this map, and hence its parameter is \(q^p\).  In our ring,
\[
 q^p=1+t^p\ne1.
\]
For the split lift the parameter remains \(1\).

Here is why forgetting all markings cannot repair the discrepancy.
Over the Artinian local base \(B\), the connected--étale sequence
is canonical; any isomorphism of these BT groups preserves its
connected subgroup and étale quotient.  Automorphisms of the
rank-one factors \(\mu_{p^\infty}\) and
\(\mathbb Q_p/\mathbb Z_p\) are respectively multiplication by
units \(a,b\in\mathbb Z_p^\times\).  This follows for the
étale factor from its constant finite torsion groups, and for
the multiplicative factor by Cartier duality.  The Yoneda
criterion therefore requires the pushout of the source class
by \(a\) to equal the pullback of the split target class by
\(b\).  The latter is still split.  The former has parameter
\[
 (1+t^p)^a=1+\bar a\,t^p\ne1,
 \qquad \bar a\in\mathbb F_p^\times.
\]
Indeed \((t^p)^2=0\), and \(1+t^p\) is killed by \(p\), so
only \(a\bmod p\) enters this expression.  Thus no unmarked
isomorphism of \(pE(G_q)\) with \(pE(G_1)\) exists, and no
unmarked isomorphism of the entire universal extensions exists.
A marked isomorphism would in addition reduce to the identity
on this characteristic subgroup and its canonical factors;
the stronger unmarked argument makes that extra condition unnecessary.

For an abelian scheme itself, the same obstruction applies to
its universal extension \(E(A)\).
Choose an ordinary elliptic \(A_0/k\).  Serre--Tate equivalence
supplies lifts \(A_q,A_1\) with the preceding BT parameters.
In characteristic \(p\), the \([p]\)-sequence for \(A\) gives
the same pushout construction: \(\operatorname{Hom}(A,W)=0\)
because the abelian-scheme identity \(a_*\mathcal O_A=\mathcal O_B\) gives
\(\Gamma(A,\mathcal O_A)=B\), and a
group map to an affine vector group must be the constant zero map.
Moreover, \([p]^*\) on \(\operatorname{Ext}^1(A,W)\) equals
multiplication by \(p\) in this additive Ext group, and is zero
since \(pW=0\). Consequently
\(\operatorname{Hom}(A[p],W)\) maps isomorphically to that
extension group.  Thus \(pE(A)=A/\mu_p\).
An isomorphism of the entire groups would give an isomorphism
of these abelian quotients and hence of their BT groups, whose
parameters are again \(q^p\) and \(1\), a contradiction.

This is an existence obstruction for an entire-group isomorphism,
independent of any obstruction to integrating a Lie subspace.
It uses an ordinary nilpotent thickening which admits no divided
powers on \((t)\): the identity \(t^p=p!\gamma_p(t)\) would
force \(t^p=0\).  It therefore does not contradict Messing's
nilpotent-PD group crystal.
\end{proof}

\subsection{A lifted Lie line need not integrate}

\begin{proposition}[A nonintegrable lifted Lie line]
\label{prop:ch05-ue-nonintegrable-lie-line}
Over the same ring \(B\), use the split BT group
\(G=N\oplus M\).  Its universal extension is
\(E(G)=N\times C_B\); its Lie algebra has basis \(e_m,e_v\)
and vector line \(Be_v\).  The direct summand
\[
 L=B(e_v+t e_m)
\]
reduces to that line, but cannot be the Lie algebra of a rank-one
vector subgroup.
\end{proposition}

\begin{proof}
Such a subgroup would be isomorphic to
\(\mathbb G_a\), since \(B\) is local.  Its projection to
\(N\) factors through \(\mu_p\), because \([p]\mathbb G_a=0\).
Write the image of the multiplicative coordinate as
\(f(X)\in B[X]\).  Then \(f(X)^p=1\).  If \(c\) is its
coefficient of \(X\), comparison of the coefficient of \(X^p\)
gives \(c^p=0\).  The assumed Lie line forces \(c=ut\) for
a unit \(u\), whereas \(u^pt^p\ne0\).  This contradiction
proves the assertion, including \(p=2\).
\end{proof}

\subsection{Extension parameters and the precise morphism criterion}

\begin{theorem}[Marked ordinary extension parameters]
\label{thm:ch05-ordinary-extension-parameters}
For ordinary deformation parameters, fix an algebraically closed
field \(k\) of characteristic \(p\) and Artinian local
\(W(k)\)-algebras with residue field identified with \(k\).
All deformations and their special fibers are marked.  If
\(M_0\) is étale and \(N_0\) is multiplicative, put
\[
 T=T_pM_0(k),\qquad U=T_p(N_0^\vee)(k).
\]
The split lift supplies an origin, and the extension parameters
form the formal group
\[
 \operatorname{Hom}_{\mathbb Z_p}(T,\widehat N)
 =T^\vee\otimes_{\mathbb Z_p}\widehat N
 =\operatorname{Hom}_{\mathbb Z_p}
       (T\otimes_{\mathbb Z_p}U,\widehat{\mathbb G}_m).
\]
Its character lattice is \(T\otimes U\).
\end{theorem}

\begin{proof}
The rank-one pushout argument in
Proposition~\ref{prop:ch05-connected-extension-parameters} below
gives \(\operatorname{Hom}_{\mathbb Z_p}(T,\widehat N)\).
Cartier duality identifies the multiplicative formal group
\(\widehat N\) with
\(\operatorname{Hom}_{\mathbb Z_p}(U,\widehat{\mathbb G}_m)\),
which proves the tensor formula and the character-lattice assertion.
For an ordinary
abelian variety this is exactly Katz's Serre--Tate formal torus,
with the two Tate modules of the variety and its dual
\cite[Theorem~2.1]{TomeACh05Katz1981SerreTate}.  The formula is not an assertion
that arbitrary extensions over every \(p\)-nilpotent ring are
classified by global units.
\end{proof}

\begin{proposition}[A fixed connected factor]
\label{prop:ch05-connected-extension-parameters}
There is a connected-factor variant in the same marked
Artinian local category.  Fix a deformation \(N\) of a connected
BT group \(N_0\); keep the étale group \(M\) fixed.  The
extension parameters are
\(\operatorname{Hom}_{\mathbb Z_p}(T,N(B))\), where
\(N(B)=\widehat N(\mathfrak m_B)\).
The split extension is its zero parameter.
\end{proposition}

\begin{proof}
Here is the rank-one construction. A point \(x\in N(B)\)
pushes out \(0\to\mathbb Z\to\mathbb Z[1/p]\to M\to0\).
For each \(n\), the resulting \(p^n\)-torsion is an extension
of \(M[p^n]\) by \(N[p^n]\): surjectivity follows locally
by dividing in \(N\).  It is finite locally free, since its
fibers over the finite constant group are \(N[p^n]\)-torsors.
Multiplication by \(p\) is fppf-surjective, so the extension
is a BT group.

Conversely, BT groups on a \(p\)-nilpotent base are formally
smooth by \citet[II.3.3.13, pp.~54--55]{TomeACh04Messing1972}.
Applied to the extension BT group \(E\), this gives lifts in
\(E(B)\) of each
point of \(M(B)\); a point in the split special fiber is lifted
successively through the nilpotent ideals.  The group \(N(B)\)
is killed by some \(p^m\), by the elementary infinitesimal
bound in \cite[Lemma~1.1.1]{TomeACh05Katz1981SerreTate}.  Define \(y_n\) by
lifting \(1/p^{n+m}\) and multiplying by \(p^m\).
This is independent of the lift, satisfies \(py_{n+1}=y_n\),
and has \(y_0=x\in N(B)\).  The system gives a map from
\(\mathbb Z[1/p]\) to \(E\); together with \(N\to E\)
it gives a map from the pushout defined by \(x\) to \(E\)
which is the identity on both endpoints, hence an isomorphism.
In the pushout defined by \(x\), take the lift
\([0,1/p^{n+m}]\). Multiplication by \(p^m\) gives
\([0,1/p^n]\), and \(y_0=[0,1]=[x,0]\). Thus the procedure
recovers the original parameter \(x\); increasing \(m\) gives the
same compatible lifts. Finite rank gives the stated
Hom formula.  The construction is functorial and additive.
\end{proof}

\begin{corollary}[The connected factor over its deformation base]
\label{cor:ch05-relative-connected-parameters}
By \cite[Corollary~4.8]{TomeACh04Illusie1985}, the marked deformation
functor of \(N_0\) has a universal smooth formal base \(S\)
over \(W(k)\), with universal formal BT deformation.
The preceding extension space over \(S\) is
\(\operatorname{Hom}_{\mathbb Z_p}(T,\widehat N_{\rm univ})\),
or \(\widehat N_{\rm univ}^{r}\) after choosing a basis of
\(T\) of rank \(r\).  Its zero section is the split extension.
\end{corollary}

\begin{proof}
Illusie's corollary prorepresents the marked BT deformation functor
on the stated Artinian local category by a smooth formal
\(W(k)\)-scheme. Apply the preceding proposition to every Artinian
test algebra and its universal connected deformation. Functoriality
identifies these values with the indicated relative formal group.
The split extension gives its zero section.
\end{proof}

This is a formal-base assertion. An extension torsor without a
chosen split lift has no specified origin.

\begin{lemma}[Morphisms of extensions]
\label{lem:ch05-yoneda-morphism-criterion}
Let \(\xi:0\to N\to E\to M\to0\) and
\(\xi':0\to N'\to E'\to M'\to0\) be extensions in the
abelian category of fppf sheaves.  Fix \(u:M\to M'\) and
\(v:N\to N'\).  A homomorphism of extensions inducing these
maps exists if and only if
\[
 v_*\xi=u^*\xi'\quad\hbox{in }\operatorname{Ext}^1(M,N').
\]
When nonempty, the set of such maps is a torsor under
\(\operatorname{Hom}(M,N')\). If a particular reduced map is fixed,
the acting group is the kernel of reduction on this Hom group.
\end{lemma}

\begin{proof}
Indeed a homomorphism induces an isomorphism between the pushout
and pullback extensions with identity endpoint maps.  Conversely,
such an isomorphism composed with the canonical pushout and
pullback arrows gives the required homomorphism.  These are the
standard Yoneda operations \cite[Tag~010I]{TomeACh05Stacks010I}.

For two solutions \(f,g\), the difference \(f-g\) has image
in \(N'\) and vanishes on \(N\); it is uniquely of the form
\(i'h\pi\), for \(h\in\operatorname{Hom}(M,N')\).
Conversely adding every such map gives all solutions.  Thus the
solution set, when nonempty, is a torsor under
\(\operatorname{Hom}(M,N')\).  If a reduced map is fixed, the
group is the kernel of reduction on this Hom group.  In the
marked Artinian local category, étale-to-connected Hom is zero:
it is zero over the residue field, and reduction on BT Hom is
injective by \cite[Lemma~1.1.3]{TomeACh05Katz1981SerreTate}.
\end{proof}

\begin{proposition}[Fiberwise zero without global Hom vanishing]
\label{prop:ch05-unbounded-nilideal-hom}
There is a characteristic-\(p\) ring \(D\) and a nonzero
homomorphism \((\mathbb Q_p/\mathbb Z_p)_D\to\mu_{p^\infty,D}\)
whose every geometric fiber is zero.
\end{proposition}

\begin{proof}
In characteristic \(p\), take
\[
 D=\varinjlim_n k[x_n]/(x_n^{p^n}),\qquad x_n=x_{n+1}^p.
\]
The transition maps are injective, and
\(\zeta_n=1+x_n\) are nontrivial compatible sections of
\(\mu_{p^n}\), with \(\zeta_{n+1}^p=\zeta_n\).
Sending \(1/p^n\) to \(\zeta_n\) defines a nonzero map
\(\mathbb Q_p/\mathbb Z_p\to\mu_{p^\infty}\).
Every geometric point kills the \(x_n\), so all its geometric
fiber maps vanish.  The unbounded nilideal is essential here.
\end{proof}

\begin{corollary}[Compatibility loci with chosen origins]
\label{cor:ch05-extension-compatibility-locus}
If the parameter spaces are represented by formal groups with
compatible chosen origins, pushout and pullback are homomorphisms,
and the compatible-pair locus is the kernel of their difference.
Without origins it is a fiber in a torsor, possibly empty; after
choosing a compatible point it becomes a torsor under that kernel.
The moduli of actual morphisms also retains the Hom torsor above
unless that Hom vanishes.  Representability and smoothness of
this kernel are separate questions.  A fiber of Ext classes must
not be substituted for the marked deformation groupoid without
also checking the reduced automorphism ambiguity.

\end{corollary}

\begin{proof}
Baer sum makes pushout and pullback additive. With chosen origins,
their equality is therefore the zero fiber of their difference.
Without origins, the same equality defines a fiber in an extension
torsor. The ambiguity in actual maps is exactly the Hom torsor
of Lemma~\ref{lem:ch05-yoneda-morphism-criterion}.
\end{proof}

%% file: chapters/ch05_universal_extension_computations.tex
\section[Universal-extension coefficients and periods]{The coefficient and periods of the universal vector extension}
\label{sec:ch05-compound-universal-extension}

\emph{Method: the universal extension class, invariant differential forms,
and the period determinant.}

For a locally free module \(N\), write
\(\mathbb V(N)=\operatorname{Spec}_S\operatorname{Sym}(N^\vee)\), so that
the sheaf of sections of this vector group is \(N\). This convention
fixes the dual in the following statement.

\begin{proposition}[The coefficient and the Lie dual]
\label{prop:ch05-compound-coefficient-dual}
Let \(S\) be a scheme over \(\mathbb Q\), let \(f:A\to S\) be an
abelian scheme, and put
\[
 H=H^1_{\mathrm{dR}}(A/S),\qquad
 W=(R^1f_*\mathcal O_A)^\vee=\omega_{A^\vee/S}.
\]
Its universal vector extension \(U=E(A)\) has the form
\[
 0\longrightarrow\mathbb V(W)\longrightarrow U
 \longrightarrow A\longrightarrow0,
 \qquad \operatorname{Lie}(U/S)\simeq H^\vee.
\]
The resulting tangent sequence is the dual Hodge sequence
\[
 0\longrightarrow(R^1f_*\mathcal O_A)^\vee
 \longrightarrow H^\vee
 \longrightarrow(f_*\Omega^1_{A/S})^\vee
 \longrightarrow0.
\]
In contrast, the extension over the dual abelian scheme satisfies
\[
 \operatorname{Lie}(E(A^\vee)/S)\simeq H^1_{\mathrm{dR}}(A/S).
\]
\end{proposition}

\begin{proof}
The known vector-extension classification is, as a sheaf on \(S\),
\[
 \underline{\operatorname{Ext}}^1
       (A,\mathbb V(N))
 \simeq (R^1f_*\mathcal O_A)\otimes N.
\]
Consequently the global universal property identifies
\(\operatorname{Hom}_{\mathcal O_S}(W,N)\) with extensions by
\(\mathbb V(N)\), by pushout. The identity of \(W\), viewed as the
identity tensor in
\((R^1f_*\mathcal O_A)\otimes W\), gives the asserted coefficient.
This is the universal-extension theorem in
\cite[\S2.2, Eq.~(2.1)]{Ch05CFM2024}, after translating its convention
\(\mathbb V(M)=\operatorname{Spec}\operatorname{Sym}(M)\).

We recall the exact human proof route for the Lie identification.
For \(g:U\to S\), the coherent-vanishing theorem of Coleman and Laumon
gives \(Rg_*\mathcal O_U\simeq\mathcal O_S\). The projection formula
therefore makes invariant relative forms \(g_*\)-acyclic. They are
closed because \(U\) is commutative, so they compute its de Rham
cohomology. Characteristic-zero homotopy invariance for the
affine-space bundle \(U\to A\) identifies this with the de Rham
cohomology of \(A\). Thus
\[
 e^*\Omega^1_{U/S}\simeq H,\qquad
 \operatorname{Lie}(U/S)\simeq H^\vee;
\]
this is the proof of
\cite[Theorem~2.1 and Propositions~2.4, 2.7]{Ch05CFM2024}.
Dualizing the Hodge sequence proves the stated tangent sequence.

Finally, the moduli interpretation
\(E(A^\vee)=\operatorname{Pic}^{\nabla}(A/S)\) gives a direct
description of the other tangent space. A first-order line bundle
with integrable connection is represented locally by
\(1+\epsilon f_{ij}\) and \(\epsilon\alpha_i\), with
\[
 \delta f=0,\qquad \alpha_j-\alpha_i=df_{ij},
 \qquad d\alpha_i=0.
\]
A change of frame adds \((\delta h,dh)\). These are precisely
degree-one cocycles and coboundaries in the de Rham hypercohomology
complex. This proves the last identification and explains why the
dual depends on which abelian scheme is the base of the extension.
\end{proof}

\begin{proposition}[Complex elliptic periods and nonsplitting]
\label{prop:ch05-compound-elliptic-periods}
Let \(E(\mathbb C)=\mathbb C/\Lambda\), where
\(\Lambda=\mathbb Z\omega_1+\mathbb Z\omega_2\) and
\(\operatorname{Im}(\omega_2/\omega_1)>0\). Let
\(\zeta'=-\wp\), and set
\(\eta(\lambda)=\zeta(z+\lambda)-\zeta(z)\) and
\(\eta_i=\eta(\omega_i)\). Then the analytic universal vector
extension is
\[
 U(\mathbb C)\simeq
 \mathbb C^2/
       \{(\lambda,\eta(\lambda)):\lambda\in\Lambda\},
 \qquad [(z,s)]\longmapsto[z].
\]
It has no holomorphic section, even as a torsor. For the de Rham
basis \((\omega,\nu)\) specified below, its period determinant is
\begin{equation}
 \det\begin{pmatrix}\omega_1&\omega_2\\
                     \eta_1&\eta_2\end{pmatrix}=-2\pi i.
 \label{eq:ch05-compound-period-determinant}
\end{equation}
\end{proposition}

\begin{proof}
The quasi-period is constant in \(z\), because its derivative is
zero, and it is additive in \(\lambda\). On the Weierstrass model
\[
 y^2=4x^3-g_2x-g_3,\qquad x=\wp(z),\qquad y=\wp'(z),
\]
the cited algebraic universal extension has, over the punctured
curve, fiber coordinate \(t=\zeta(z)-s\) and invariant forms
\[
 \omega=\frac{dx}{y},\qquad
 \nu=-dt-x\frac{dx}{y}.
\]
They pull back to \(dz,ds\). The uniformization is
\cite[\S4.1, Eq.~(4.1)]{Ch05CFM2020}; Proposition~4.2
there gives the invariant forms. Compatibility with the
Lie group structure is the period uniformization in
\cite[\S2.2, Eq.~(2.2)]{Ch05CFM2024}.
The second-kind period called \(\eta(\lambda)\) in the former
source is the negative of our zeta quasi-period, so its graph
\((\lambda,-\eta_{\mathrm{second\ kind}}(\lambda))\) is the graph
displayed here.

Integrate \(\zeta(z)\,dz\) around a translated fundamental
parallelogram with no boundary pole. It contains one pole of
residue one. Cancelling opposite edges gives
\[
 \eta_1\omega_2-\eta_2\omega_1=2\pi i.
\]
The periods of \(\omega,\nu\) are respectively
\(\omega_i,\eta_i\), which proves the determinant formula.

If a holomorphic section existed, pull it back to the simply
connected cover \(\mathbb C\) and lift it to \(\mathbb C^2\).
Its coordinates can be written \((z,h(z))\), with \(h\) entire.
Descent requires
\[
 h(z+\omega_i)-h(z)=\eta_i\qquad(i=1,2).
\]
Then \(h'\) is entire and \(\Lambda\)-periodic, hence bounded on
a fundamental parallelogram and everywhere. It is constant, say
\(c\). The displayed equations give \(\eta_i=c\omega_i\),
contradicting the nonzero determinant. This also excludes an
algebraic section or a splitting as algebraic groups.
\end{proof}

\begin{remark}[The determinant pairing]
\label{rem:ch05-compound-determinant-pairing}
The class of \(\nu\) on \(E\) is that of \(-x\,dx/y\).
Normalize the degree-two algebraic de Rham trace by
\(\int_E\gamma=2\pi i\,\operatorname{Tr}_{\mathrm{dR}}(\gamma)\).
Cutting along the generating cycles and applying Stokes to
primitives expresses the integral of the cup product as the
period determinant. Therefore
\[
 \operatorname{Tr}_{\mathrm{dR}}(\omega\smile\nu)=-1,
 \qquad
 \operatorname{Tr}_{\mathrm{dR}}
       \left(\omega\smile x\frac{dx}{y}\right)=1.
\]
The latter normalization also follows from the residue
\(\operatorname{Res}_0(z\wp(z)\,dz)=1\).
The determinant lines of \(H\) and \(H^\vee=\operatorname{Lie}U\)
are paired by determinant evaluation. In any rank-two module
with alternating pairing \(B\), direct expansion gives
\[
 B(Mx,My)=\det(M)B(x,y).
\]
For \(F=C\sigma\) and a pairing matrix fixed by \(\sigma\), this
becomes \(B(Fx,Fy)=\det(C)\sigma(B(x,y))\).
This is a determinant calculation; an interpretation in terms
of an abelian variety requires its separate realization theorem.
\end{remark}

\section{A scalar character from a Picard--Fuchs equation}
\label{sec:ch05-compound-manin-character}

\emph{Method: differentiate a lift to the universal extension and
eliminate the vector-subgroup ambiguity.}

This is the construction described by Grothendieck in his letter
to Tate, manuscript folio~24
\cite[cote~6, scan~26 (archive sheet~25)]{GrothCote6}.
Let \(S\) be smooth and integral over a characteristic-zero field
\(k\), and let \(A/S\) be an abelian scheme. Put
\[
 \begin{aligned}
 U&=E(A),& H&=H^1_{\mathrm{dR}}(A/S),\\
 L&=H^\vee=\operatorname{Lie}(U/S),&
 W&=\ker(L\to\operatorname{Lie}A).
 \end{aligned}
\]
Work on an open set where a chosen \(k\)-derivation \(\partial\)
and all displayed coefficients and bundle sections are regular.
Write \(\nabla\) for contraction of the Gauss--Manin connection
or its dual with \(\partial\).

We use the canonical algebraic integrable group connection on
\(U\). Comparing the derivative of a section with its horizontal
lift and translating to the identity gives an additive
logarithmic derivative
\[
 \ell_\partial:U(S)\longrightarrow L(S),
 \qquad \ell_\partial(w)=\nabla w\quad(w\in W(S)).
\]
The human input is
\cite[Theorem~3.4, Proposition~3.5, and Theorem~3.9]{Ch05CFM2024},
including its analytic comparison; the restriction identity is
also explicit in \cite[\S2D, p.~62]{Ch05CBP2016}.
The source constructs horizontal forms by their vanishing along
the zero section, proves integrability through their exterior
derivatives, and checks compatibility with group operations.

\begin{theorem}[The eliminating operator and scalar character]
\label{thm:ch05-compound-picard-fuchs-character}
Let \(\omega\in f_*\Omega^1_{A/S}\subset H\), and suppose that
\begin{equation}
 \sum_{j=0}^{m}a_j\nabla^j\omega=0,\qquad m\ge1.
 \label{eq:ch05-compound-pf-relation}
\end{equation}
With coefficients placed on the left, put
\begin{equation}
 P=\sum_{j=0}^{m}a_j\partial^j,\qquad
 Q(b)=\sum_{j=1}^{m}a_j
       \sum_{r=0}^{j-1}
       \partial^{\,j-1-r}\langle\nabla^r\omega,b\rangle.
 \label{eq:ch05-compound-eliminating-operator}
\end{equation}
For a section \(a\) of \(A\), choose locally a lift \(y\) to
\(U\). Then
\begin{equation}
 \psi_{P,\omega}(a)=Q\bigl(\ell_\partial(y)\bigr)
 \label{eq:ch05-compound-scalar-character}
\end{equation}
is independent of the lift and defines an additive map
\(A(S)\to\Gamma(S,\mathcal O_S)\). Over \(K=k(S)\), such a
Picard--Fuchs relation exists for any nonzero \(\omega\), and
the construction gives \(A(K)\to K\).
\end{theorem}

\begin{proof}
The dual Hodge sequence says that \(\omega\) annihilates \(W\).
For any local section \(x\) of \(L\), induction using the
Leibniz rule for the dual pairing gives
\[
 \partial^j\langle\omega,x\rangle
 =\langle\nabla^j\omega,x\rangle+
   \sum_{r=0}^{j-1}
   \partial^{\,j-1-r}
       \langle\nabla^r\omega,\nabla x\rangle .
\]
Multiply by \(a_j\) on the left and sum. The relation in the
theorem kills the first terms, yielding
\begin{equation}
 P\langle\omega,x\rangle=Q(\nabla x).
 \label{eq:ch05-compound-elimination-identity}
\end{equation}
No derivative of a coefficient \(a_j\) is introduced. Taking
\(x=w\in W\) proves \(Q(\nabla w)=0\).

The pullback of \(U\to A\) by a section of \(A\) is a torsor
under a vector bundle, so it has Zariski-local sections.
Two lifts differ by \(w\in W\), and their logarithmic
derivatives differ by \(\nabla w\). The preceding identity
therefore proves independence and gluing. All expressions are
regular on the specified open set. Additivity follows from
that of \(\ell_\partial\) and \(Q\).

Over \(K\), the iterates of \(\omega\) are linearly dependent
because \(\dim_K H=2\dim A\). A nontrivial relation has
positive order, and after shrinking \(S\) its coefficients
are regular. The torsor over a field has a lift, since
\(H^1(K,\mathbb G_a^g)=0\).
\end{proof}

Algebraicity here means that the construction uses finite
differential expressions with algebraic coefficients. It acts
on sections and their jets; it does not assert a nonzero
ordinary morphism of algebraic groups \(A\to\mathbb G_a\).
If \(k\subset\mathbb C\), choose locally an analytic logarithm
\(x\) of \(y\). The cited analytic comparison gives
\(\ell_\partial(y)=\nabla x\), and
\(\langle\omega,x\rangle\) is the corresponding Abelian
integral. Thus \(\psi_{P,\omega}\) is \(P\) applied to that
integral. A change of logarithm adds a period, and periods
are killed by \(P\) because they pair \(\omega\) with flat
integral cycles.

\begin{remark}[Two different quotients]
\label{rem:ch05-compound-manin-quotients}
The lift-independent class used above lies in the quotient
\[
 L(K)/\nabla W(K).
\]
This is a quotient of additive groups or constant-field
vector spaces. The differential-algebraic
Manin map of \cite[\S2D]{Ch05CBP2016} uses the vector-subgroup
ambiguity over a universal differential field. Its classical
differential-arithmetic map on \(K\)-points instead takes a
class in \(L(K)/\nabla L(K)\). These targets differ:
\(Q(\nabla x)=P\langle\omega,x\rangle\) need not vanish for
arbitrary \(x\in L(K)\). The scalar character is therefore
not asserted to factor through the latter quotient. No
kernel theorem is required for the construction.
\end{remark}

\begin{example}[The Legendre operator]
\label{ex:ch05-compound-legendre-character}
Let \(K=\mathbb C(t)\), \(A:y^2=x(x-1)(x-t)\), and
\(\omega=dx/y\). The lift of \(\partial_t\) fixing \(x\)
gives
\[
 \partial_t\omega=\frac{\omega}{2(x-t)},\qquad
 \partial_t^2\omega=\frac{3\omega}{4(x-t)^2}.
\]
For
\[
 P=t(1-t)\partial_t^2+(1-2t)\partial_t-\frac14
\]
there is an exact relative differential identity
\begin{equation}
 P\omega=\frac12\,d_x\!\left(\frac{y}{(x-t)^2}\right).
 \label{eq:ch05-compound-legendre-exact-form}
\end{equation}
Indeed both sides divided by \(dx/y\) equal
\[
 \frac{-x^2+(2-2t)x+t}{4(x-t)^2}.
\]
The relative meromorphic de Rham description identifies the
displayed derivatives with Gauss--Manin derivatives and kills
the exact rational differential. Hence this is a
Picard--Fuchs relation. With
\(b=\ell_{\partial_t}(\widetilde a)\), where
\(\widetilde a\) is any lift of a section \(a\) to the
universal extension \(U\), its character is
\[
 \psi(a)=t(1-t)
       \bigl\{\partial_t\langle\omega,b\rangle+
                    \langle\nabla\omega,b\rangle\bigr\}
       +(1-2t)\langle\omega,b\rangle .
\]
The theorem proves its lift independence and algebraicity
as a differential construction.
\end{example}

\section[Joint orbits and Frobenius lattices]{Bounded joint orbits and effective Frobenius lattices}
\label{sec:ch05-compound-joint-orbits}

\emph{Method: span all word-images of a basis inside one bounded
lattice.}

Let \(k\) be perfect of characteristic \(p>0\), put
\(W=W(k)\), \(K_0=W[1/p]\), and let \(\sigma\) be Witt
Frobenius. It is a valuation-preserving automorphism.
Let \(E/K_0\) be finite-dimensional, let \(F\) be an
invertible \(\sigma\)-semilinear map, and fix \(i\ge0\).
Set \(V=p^iF^{-1}\), so that
\[
 FV=VF=p^i,\qquad
 V\text{ is }\sigma^{-1}\text{-semilinear}.
\]
A lattice means a finite free \(W\)-submodule spanning \(E\).
A subset is bounded if it lies in \(p^{-N}M_0\) for some
lattice \(M_0\) and some \(N\).

\begin{proposition}[The joint-orbit criterion]
\label{prop:ch05-compound-joint-orbit}
There is a lattice \(M\) stable under \(F\) and \(V\) if and
only if, for every \(x\in E\), its images under all finite
words in \(F,V\), including the empty word, form a bounded
set. It suffices to test the vectors of one \(K_0\)-basis.
\end{proposition}

\begin{proof}
If \(M\) is stable, any \(x\) belongs to \(p^{-r}M\) for
some \(r\). Every word preserves that lattice because
\(\sigma(p)=p\), proving boundedness.

Conversely, choose a basis \(e_1,\ldots,e_d\) and put
\(M_0=\sum_jWe_j\). Boundedness of the finitely many basis
orbits supplies one \(N\) containing them all in
\(p^{-N}M_0\). Define
\[
 M=\sum_{j,w} W\,w(e_j),
\]
where \(w\) runs over all words. Then
\(M_0\subset M\subset p^{-N}M_0\). Since \(W\) is a
noetherian DVR, \(M\) is finitely generated, torsion-free,
and spanning; it is a lattice. Applying \(F\) or \(V\)
prepends that operator to the word and applies
\(\sigma\) or \(\sigma^{-1}\) to its coefficient.
Both preserve \(M\).
\end{proof}

This proves the manuscript's exact bounded-orbit assertion
\cite[cote~6, scan~12 (his p.~10; archive sheet~11)]{GrothCote6}.
For this pair the operators commute, although the word
formulation also applies to more general families.
In the isogeny category of finite free \(W\)-modules with
these \(F,V\), rationalization has precisely the essential
image described by the proposition. It is fully faithful:
a rational intertwiner sends a source lattice into
\(p^{-r}\) times a target lattice, so multiplication by
\(p^r\) makes it integral. The interpretation as bicrystals
over a perfect point uses the preceding crystalline
description in the manuscript's folio~9. This module
calculation alone makes no assertion about a general
PD-site equivalence.

\begin{corollary}[Some effective weight and Tate twisting]
\label{cor:ch05-compound-effective-tate}
There is some \(i\ge0\) for which such a stable lattice
exists if and only if every forward \(F\)-orbit is bounded.
Every rational \(F\)-module becomes effective after
multiplying \(F\) by a sufficiently large power of \(p\).
\end{corollary}

\begin{proof}
One implication is immediate. For the other, span the
vectors \(F^ne_j\), \(n\ge0\), exactly as in the preceding
proof. This gives an \(F\)-stable lattice \(M\).
Finite generation then supplies \(i\ge0\) with
\(p^iF^{-1}M\subset M\).

For arbitrary \(F\), choose a lattice \(M_0\).
There is \(j\ge0\) with \(p^jF(M_0)\subset M_0\),
and then \(i\) with
\(p^i(p^jF)^{-1}M_0\subset M_0\).
Writing \(T=(K_0,p\sigma)\), this says that
\(T^j\otimes E\) is effective, or
\(E=T^{-j}\otimes(T^j\otimes E)\).
\end{proof}

\begin{example}[Rank one, units, and weights]
\label{ex:ch05-compound-rank-one}
If \(E=K_0e\), \(F(e)=ae\), and \(s=v_p(a)\in\mathbb Z\),
then
\[
 V(e)=p^i\sigma^{-1}(a^{-1})e.
\]
Every lattice is \(p^mWe\). The valuation increments
for \(F,V\) are \(s,i-s\), so effectivity at weight \(i\)
is exactly
\[
 0\le s\le i.
\]
Pure iterates prove necessity, and \(We\) is stable when
both increments are nonnegative. Mixed words have
increments \(rs+t(i-s)\). A change of basis \(e'=be\)
replaces \(a\) by \(\sigma(b)a/b\), leaving \(s\) unchanged.
A twist \(T^j\) changes \(s\) to \(s+j\); at a chosen
output weight \(i\), the condition is \(0\le s+j\le i\).

If tensor weights are also tracked, the manuscript's
Tate object has \(F=p\sigma\), \(V=p\sigma^{-1}\), and
weight two. Tensoring a weight \(h\) object by \(T^j\)
produces weight \(h+2j\) and multiplies both operators by
\(p^j\). Thus a chosen output-weight test must be
distinguished from the tensor-weight rule.

These inequalities classify effectivity, not every
rank-one isomorphism type. The unit part has its own
\(\sigma\)-conjugacy class: over \(k=\mathbb F_p\),
distinct scalar units remain distinct. Forward boundedness
alone does not give a prescribed weight: \(F=p^{i+1}\)
is forward bounded, whereas \(V=p^{-1}\) is unbounded.
\end{example}

\section[Ordinary extension parameters]{An ordinary parameter with a fixed pushout convention}
\label{sec:ch05-compound-ordinary-parameter}

\emph{Method: the Serre--Tate extension parameter and finite
Kummer levels.}

Let \(k\) be algebraically closed of characteristic \(p>0\),
\(R\) an Artinian local ring with residue field \(k\), and
\(E_0/k\) an ordinary elliptic curve. Fix bases \(e,e^t\)
of its two étale Tate modules. The known Serre--Tate theorem
identifies marked deformations with
\[
 q(E/R;e,e^t)\in1+\mathfrak m_R.
\]
We use Katz's positive pushout convention: push out
\[
 0\longrightarrow\mathbb Z_p\longrightarrow\mathbb Q_p
 \longrightarrow\mathbb Q_p/\mathbb Z_p\longrightarrow0
\]
along \(1\mapsto q\). The parameter is recovered by
\(p^n\) times a lift of an étale generator, followed by
the multiplicative pairing
\cite[Theorem~2.1 and its construction, pp.~148--153]{TomeACh05Katz1981SerreTate}.
The proof uses the general Serre--Tate equivalence, the
unique lift of the multiplicative part, and this extension
classification. These are known human inputs for the
elliptic interpretation of the following explicit groups.

\begin{proposition}[Finite levels of the ordinary parameter]
\label{prop:ch05-compound-ordinary-kummer}
For \(q\in1+\mathfrak m_R\) and \(N=p^n\), define
\[
 G_q[p^n]=
 \coprod_{i=0}^{N-1}
 \operatorname{Spec}R[X_i]/(X_i^N-q^{-i}).
\]
On points over any \(R\)-algebra the group law is
\[
 (x,i)(y,j)=
  \bigl(xyq^c,i+j-cN\bigr),\qquad
 c=\left\lfloor\frac{i+j}{N}\right\rfloor.
\]
These levels form a height-two \(p\)-divisible group in
an exact sequence
\[
 0\longrightarrow\mu_{p^\infty}
 \longrightarrow G_q
 \longrightarrow\mathbb Q_p/\mathbb Z_p
 \longrightarrow0,
\]
whose marked Serre--Tate parameter, in the convention just
fixed, is \(q\).
\end{proposition}

\begin{proof}
All the \(X_i\) are units. The product respects the
equations because
\((xyq^c)^N=q^{-(i+j)+cN}\).
Associativity is the carry identity: the total number
of carries in either parenthesization of three indices
is \(\lfloor(i+j+k)/N\rfloor\). The identity is
\((1,0)\). If \(i>0\), the inverse is
\((x^{-1}q^{-1},N-i)\), and if \(i=0\) it is
\((x^{-1},0)\). Each component is finite free of rank
\(N\); hence the total rank is \(N^2\). Its kernel over
index zero is \(\mu_N\), and its quotient is
\(\mathbb Z/N\mathbb Z\).

The transition to the next level is
\[
 (x,i)\longmapsto(x,pi).
\]
Multiplication by \(p\), with target the preceding level,
is
\[
 (x,i)\longmapsto
   (x^pq^c,i-cN),\qquad
 c=\left\lfloor\frac{i}{N}\right\rfloor,
 \quad 0\le i<pN.
\]
Given a target \((y,j)\), take \(i=j\) and adjoin a
\(p\)th root \(x\) of \(y\). This is a faithfully flat
finite free extension and gives a preimage.
More generally, at level \(p^{n+m}\) an element is
killed by \(p^n\) exactly when its index is \(p^m i\)
and its coordinate satisfies
\(x^{p^n}=q^{-i}\). This is precisely the image of
\(G_q[p^n]\), proving the required kernel identities.
Thus the compatible levels are a \(p\)-divisible group.

To identify the parameter, use multiplicative and
additive coordinates in the pushout. Its defining
relation is \((q^{-a},a)=0\). A representative
\((x,i/N)\) is killed by \(N\) exactly when
\(x^N=q^{-i}\); reducing the index by \(N\) multiplies
the first coordinate by \(q\). Moreover \(N\) times
\((1,1/N)\) is \((q,0)\).
For an actual \(R\)-valued lift, choose \(M\) with
\(q^{p^M}=1\). Such an \(M\) exists because
\(p\in\mathfrak m_R\) and \(\mathfrak m_R\) is nilpotent.
The point \((1,p^M)\) at level \(p^{n+M}\) lifts the
étale element \(1/p^n\), and multiplying it by \(p^n\)
gives \((q,0)\). Thus Katz's recovery procedure gives
exactly \(q\).
\end{proof}

The alternative equations \(X_i^N=q^i\), with carry
division by \(q\), define the inverse parameter for
the same markings. This inverse changes a convention,
not the validity of that Kummer group construction.

\begin{example}[A nontrivial first-order ordinary deformation]
\label{ex:ch05-compound-infinitesimal-parameter}
Take \(R=k[\epsilon]/(\epsilon^2)\) and
\(q=1+c\epsilon\) with \(c\ne0\). The component over
the étale generator at level \(p\) has equation
\[
 X^p=q^{-1}=1-c\epsilon.
\]
Every \(p\)th power in \(R\) has zero \(\epsilon\)
coefficient. Hence this component has no \(R\)-point;
a split extension would supply one. The deformation
is nontrivial. Its connected formal part is always
\(\widehat{\mathbb G}_m\), independently of \(q\),
whereas \(q=1\) gives the canonical split deformation.
Thus the full ordinary extension records a parameter
that its connected formal part alone does not record.
\end{example}

\begin{remark}[The parameter in the Gauss--Manin connection]
\label{rem:ch05-compound-ordinary-connection}
On the universal marked ordinary elliptic deformation
over \(W(k)[[t]]\), put \(q=1+t\). With Katz's canonical
Hodge form \(\omega\) and unit-root lift \(\eta\) of
the étale dual basis, his Main Theorem~4.3.1 gives
\[
 \nabla\omega=\eta\otimes d\log q,\qquad
 \nabla\eta=0,\qquad d\log q=\frac{dt}{1+t}.
\]
The precise proof route is the Kodaira--Spencer
identity of \S3.7, the fixed and \(p\)-fixed lifts of
Lemma~4.2.1, Frobenius horizontality in Lemma~4.3.3,
and the square-zero unit-cocycle comparison of
\S\S6.4--6.5
\cite[pp.~166--179, 197--201]{TomeACh05Katz1981SerreTate}.
This is a cited theorem about the universal family,
not a classification deduced from its displayed
connection matrix.

For \(q=1+c\epsilon\) the exact pullback is
\[
 d\log q=c(1-c\epsilon)\,d\epsilon .
\]
Its image in the cotangent space at the closed point
is \(c\,d\epsilon\). In characteristic two,
\(\epsilon\,d\epsilon\) need not vanish, so the
unreduced formula must be retained. This computation
keeps the full group, its connected formal part, and
its differential object distinct.
\end{remark}

%% file: chapters/ch05_extensions_picard.tex
\subsection{Extensions with a bounded torsion kernel}
\label{sec:ch05-bounded-kernel-extensions}

We use extensions in the category of commutative fppf sheaves.  A
Barsotti--Tate group is considered as its associated fppf sheaf, rather
than as a group scheme of finite type.  For a formal group of finite
height, the same argument takes place on the fppf site of nilpotent
test algebras.  By an isogeny of the resulting representable groups or
formal groups we mean a faithfully flat homomorphism with finite locally
free kernel.

The integral splitting assertion in the notes on formal groups
\cite[cote~133, scan~36, his p.~35]{GrothCote133}
requires a qualification.  The following elementary form isolates the
boundedness hypothesis that gives a splitting after an isogeny.

\begin{proposition}[Splitting after multiplication]
\label{prop:ch05-bounded-kernel-isogeny-splitting}
Let
\[
  0\longrightarrow U\xrightarrow{i}E\xrightarrow{q}G
    \longrightarrow0
\]
be an extension of commutative fppf sheaves.  Suppose that
\([p^N]_U=0\) and that \([p^N]_G\) is an epimorphism.  There is a unique
homomorphism \(s:G\to E\) satisfying
\[
  s q=[p^N]_E,\qquad q s=[p^N]_G.
\]
The pullback of the extension along \([p^N]_G\) is split; its class in
\(\operatorname{Ext}^1(G,U)\) is therefore annihilated by \(p^N\).
If \(G[p^N]\) is finite locally free, the homomorphism
\[
  \Phi:U\times G\longrightarrow E,
  \qquad (u,g)\longmapsto i(u)+s(g),
\]
is an epimorphism with kernel canonically isomorphic to \(G[p^N]\).
In a representable realization, \(\Phi\) is a finite locally free
isogeny from a split extension to \(E\).
\end{proposition}

\emph{Proof idea.} Multiplication by \(p^N\) kills the kernel,
so it descends uniquely from \(E\) to \(G\).  The descended
map supplies a section after pullback.  On \(G[p^N]\), it
identifies the kernel of the map from the split extension.

\begin{proof}
Since \([p^N]_E i=i[p^N]_U=0\), the universal property of the cokernel
\(q\) gives exactly one map \(s\) with \(s q=[p^N]_E\).  Composing
with \(q\) and cancelling the epimorphism \(q\) gives
\(q s=[p^N]_G\).  Thus \(g\mapsto(g,s(g))\) is a section of the
pullback extension.

We also have \(\operatorname{Hom}(G,U)=0\): for such a homomorphism
\(a\), the equality \(a[p^N]_G=[p^N]_U a=0\) and the epimorphism
\([p^N]_G\) imply \(a=0\).  Consequently the displayed lift of
\([p^N]_G\), and the splitting of its pullback, are unique.

For a local section \(e\) of \(E\), we can, after an fppf covering,
choose \(g\) with \([p^N]g=q(e)\).  Then \(e-s(g)\) belongs to
\(i(U)\), which proves that \(\Phi\) is an epimorphism.  An element
\((u,g)\) of its kernel has \(g\in G[p^N]\), and \(u\) is uniquely
determined by \(i(u)=-s(g)\).  This identifies the kernel with
\(G[p^N]\).  Finally, an epimorphism of fppf sheaves with this kernel
is a torsor under \(G[p^N]\); finite locally free descent proves the
last assertion whenever the groups are represented.
\end{proof}

For a Barsotti--Tate group of height \(h\), the kernel of \(\Phi\)
has rank \(p^{Nh}\).  The proposition uses neither smoothness of
\(U\) nor nilpotence of \(p\) on the base: it uses the specified
annihilator of \(U\).  In applications with an additive vector group
over a base on which \(p^N=0\), that annihilator is available.
Commutativity is needed for multiplication on \(E\) to be a
homomorphism.  The conclusion concerns an isogeny; it does not give a
section of \(q\).

\begin{proposition}[A supersingular nonsplit extension]
\label{prop:ch05-supersingular-formal-extension-counterexample}
Let \(k\) be an algebraically closed field of characteristic \(p\),
let \(C/k\) be a supersingular elliptic curve, and put
\(G=C[p^\infty]\) and \(F=\widehat C\).  The universal vector
extension of \(G\), and its completion along the identity, give
nonsplit commutative extensions
\[
\begin{split}
  0&\longrightarrow\mathbb G_a\longrightarrow E(G)
       \longrightarrow G\longrightarrow0,\\
  0&\longrightarrow\widehat{\mathbb G}_a\longrightarrow
       \widehat{E(G)}\longrightarrow F\longrightarrow0.
\end{split}
\]
Both extensions split after pullback by multiplication by \(p\).
The formal quotient \(F\) has height two and has no nonzero
multiplicative Barsotti--Tate part.
\end{proposition}

\emph{Proof idea.} Mazur--Messing's universal extension represents
the identity of a nonzero vector space, so its class cannot be
zero.  Completion needs a further argument: a formal section
would turn the pushout map into a homomorphism from \(F\) to the
additive kernel.  Cancellation by the finite faithfully flat
map \([p]_F\) forces that homomorphism to vanish, contradicting
the nonzero vector-hull map on \(F[p]\).

\begin{proof}
Mazur--Messing's universal extension theorem
\cite[I, \S1, (1.7)--(1.8), pp.~7--8]{TomeACh04MazurMessing1974}
applies because \(p=0\) on \(k\).  Its vector kernel is
the additive group \(V\) associated to the vector space
\(W=\omega_{G^\vee}\), where \(G^\vee\) is the Cartier dual.
Here \(\dim_k W=1\).  We choose a basis only to identify \(V\)
with \(\mathbb G_a\).  Their construction is the pushout of
\[
  0\longrightarrow G[p]\longrightarrow G
     \xrightarrow{[p]}G\longrightarrow0
\]
along the universal vector hull \(\alpha:G[p]\to V\).
The universal property identifies \(\operatorname{Ext}^1(G,V)\)
with \(\operatorname{End}_k(W)\), where the endomorphisms are
\(k\)-linear.  The universal extension corresponds to the
identity of \(W\); arbitrary additive-polynomial maps of the
vector group are not coefficient maps in this universal property.
Since \(W\ne0\), this extension is nonsplit.
Equivalently, \(\alpha\ne0\), by the universal property of the
vector hull in \cite[I, (1.4) and (1.8), pp.~5--8]{TomeACh04MazurMessing1974}.

Exactness of the completed extension is the statement of
\cite[II, (11.7), especially (11.9), pp.~109--110]{TomeACh04MazurMessing1974}.
We verify separately that completion has not destroyed the obstruction
to splitting.  The pushout construction gives a homomorphism
\(j:F\to\widehat{E(G)}\) such that
\[
  qj=[p]_F,\qquad j|_{F[p]}=i\alpha.
\]
Here \(G[p]=F[p]\), and \(\alpha\) takes values in
\(\widehat V\), since \(G[p]\) is finite and connected and
\(\alpha\) preserves the identity.

Every homomorphism \(r:F\to\widehat V\) is zero.  Indeed,
\(r[p]_F=[p]_{\widehat V}r=0\), whereas \([p]_F\) is finite
faithfully flat and hence an epimorphism on the formal fppf site.
One can also see the cancellation on coordinates: a parameter for
\(F\) identifies its ring with \(k[[t]]\), and the nonzero
series \([p]_F(t)\), of order \(p^2\), induces an injective
substitution map on \(k[[t]]\).

If a section \(\sigma:F\to\widehat{E(G)}\) existed, the difference
\(j-\sigma[p]_F\) would be a homomorphism \(F\to\widehat V\).
It would therefore vanish, but its restriction to \(F[p]\) is
\(\alpha\ne0\), a contradiction.  Finally \([p]_V=0\), so
Proposition~\ref{prop:ch05-bounded-kernel-isogeny-splitting} applies
to both extensions.  Supersingularity makes both \(G\) and
\(G^\vee\) connected.  A nonzero multiplicative Barsotti--Tate
subgroup of \(G\) would dualize to a nonzero étale quotient
of the connected group \(G^\vee\), which is impossible.
\end{proof}

This example supplies the failure of integral splitting even when the
formal quotient has no multiplicative part, which is the meaning of
the additional restriction used here.  The smooth algebraic kernel in
the sheaf extension is \(\mathbb G_a\); the smooth formal kernel
after completion is \(\widehat{\mathbb G}_a\).  We make no claim
that \(E(G)\) or the nonzero Barsotti--Tate quotient is an algebraic
group scheme of finite type.

\subsection{The Picard component in extension duality}
\label{sec:ch05-picard-extension-duality}

Write \(A^\vee=\operatorname{Pic}^0_{A/S}\) for the dual of an
abelian scheme \(A/S\).  If \(T/S\) is of multiplicative type,
we write
\[
  X^*(T)=\underline{\operatorname{Hom}}(T,\mathbb G_m)
\]
for its character sheaf.  When \(T\) is of finite type, this is
a locally constant fppf sheaf of finitely generated abelian groups.
It is torsion-free when
\(T\) is a torus; torsion is allowed for a general group of
multiplicative type.

\begin{theorem}[Weil--Barsotti with multiplicative-type coefficients]
\label{thm:ch05-weil-barsotti-multiplicative-coefficients}
Let \(A/S\) be an abelian scheme, and let \(T/S\) be a group
scheme of multiplicative type and finite type.  There is a canonical
isomorphism, compatible with base change,
\[
 \operatorname{Ext}^1_{S_{\mathrm{fppf}}}(A,T)
   \simeq
 \operatorname{Hom}_{S_{\mathrm{fppf}}}(X^*(T),A^\vee).
\]
The extension category is rigid: an automorphism of an extension
inducing the identity on its kernel and quotient is the identity.
In particular,
\[
 \operatorname{Ext}^1(A,\mathbb G_m)=A^\vee(S),
 \qquad
 \operatorname{Ext}^1(A,\mu_n)=A^\vee[n](S)
\]
for every positive integer \(n\), without an invertibility
assumption on \(n\).
\end{theorem}

This is Grothendieck's SGA~7~I, Expos\'e~VIII, Proposition~3.7,
pp.~263--264; the identification of the dual with the identity Picard
component is given in Expos\'e~VII, (2.9.6), p.~176, and
Expos\'e~VIII, (3.2.3), pp.~254--255
\cite{FreshCh05SGA7I}.  The proof uses
\(T=\underline{\operatorname{Hom}}(X^*(T),\mathbb G_m)\)
and passes from extensions to biextensions.  The two vanishing
statements are
\(\underline{\operatorname{Hom}}(A,\mathbb G_m)=0\) and
\(\underline{\operatorname{Ext}}^1(X^*(T),\mathbb G_m)=0\).
For the second, we work locally where the character sheaf is
constant and decompose its finitely generated group into cyclic
summands.  The summand \(\mathbb Z/n\mathbb Z\) uses the
surjectivity of \([n]:\mathbb G_m\to\mathbb G_m\) in the
fppf topology.  The same first vanishing gives rigidity.

The character sheaf is the Cartier dual intended in this formula.
For a torus it is a lattice, and for \(\mu_n\) it is
\(\mathbb Z/n\mathbb Z\).  It is not the Lie algebra of the
coefficient group.  The theorem just stated does not assert a
formula for every commutative affine group with an unspecified
notion of duality.

\begin{proposition}[The full Picard functor gives too many classes]
\label{prop:ch05-picard-component-correction}
The identity component in
Theorem~\ref{thm:ch05-weil-barsotti-multiplicative-coefficients}
cannot be replaced by the full Picard functor, even over an
algebraically closed field and with coefficient \(\mathbb G_m\).
\end{proposition}

\begin{proof}
Let \(C\) be an elliptic curve with origin \(0\), and take
\(L=\mathcal O_C(0)\), of degree one.  The line bundle associated
to an extension of \(C\) by \(\mathbb G_m\) is primitive:
if \(m:C\times C\to C\) is addition, its group law gives
\[
  m^*L\simeq\operatorname{pr}_1^*L\otimes
                   \operatorname{pr}_2^*L.
\]
Pulling this identity back along the diagonal would give
\([2]^*L\simeq L^{\otimes2}\).  Their degrees are respectively
four and two, which is impossible, in every characteristic.
Thus the class of \(L\) in \(\operatorname{Pic}_{C/k}(k)\)
does not arise from an extension.  Since
\(X^*(\mathbb G_m)=\mathbb Z\), it does define a map from the
character sheaf to the full Picard functor.  The proposed larger
right-hand side therefore fails.
\end{proof}

In the manuscript formula
\cite[cote~133, scan~42, his p.~41]{GrothCote133},
the coefficient is described as commutative affine.  The
replacement of \(\operatorname{Pic}\) by
\(\operatorname{Pic}^0\) is forced already by
\(\mathbb G_m\).  To obtain the precise theorem above we must
also specify the multiplicative-type, finite-type coefficient and
its character sheaf.  An extension of that formula to other
affine coefficients requires its own duality category and is not
implied by Weil--Barsotti in this form.

\subsection{The two infinitesimal group-scheme inputs}
\label{sec:ch05-torus-lift-and-quotient}

\begin{theorem}[Quotients over an Artinian local base]
\label{thm:ch05-sga3-artinian-quotient}
Let \(R\) be an Artinian local ring, let \(H\) and \(P\)
be flat \(R\)-group schemes locally of finite type, and let
\(u:H\to P\) be a quasi-compact homomorphism with finite
kernel.  The left quotient \(Q=H\backslash P\) exists as a
scheme.  Its quotient map is surjective and open, \(Q\) is a
disjoint union of schemes of finite type over \(R\), and
\[
 H\times_R P\longrightarrow P\times_Q P
\]
is surjective.  If \(u\) is a monomorphism, this last map is
an isomorphism and \(P\to Q\) is flat.  In this case it is an
fppf \(H\)-torsor, and \(Q\) represents the fppf quotient.
If moreover \(H\) is normal, the quotient is a group scheme.
\end{theorem}

This is P.~Gabriel's SGA~3~I, Expos\'e~VI\textsubscript{A},
Theorem~3.2, statement on p.~303 and proof in \S3
\cite{FreshCh05SGA3I}.  The torsor interpretation follows from the
flat quotient map and the displayed isomorphism; local finite
presentation follows over the noetherian Artinian base.  The
Gille--Polo re-edition makes these consequences explicit in
3.2(iv).  Gabriel constructs local quotients using quasi-sections
after a finite free extension of the local base, descends them,
and then treats the locally finite-type case by connected
components.  The finite-kernel assertion and the monomorphism
assertion are distinct: only the latter gives this torsor under
\(H\).  The theorem has an Artinian local base, not an arbitrary
base.

\begin{theorem}[Lifting a multiplicative subgroup]
\label{thm:ch05-sga3-multiplicative-subgroup-lifting}
Let \(S\) be affine and let \(S_0\hookrightarrow S\) be
defined by a nilpotent ideal.  Let \(P/S\) be a smooth group
scheme, and let \(H_0\subset P_{S_0}\) be a subgroup scheme
of multiplicative type.  There exists a flat subgroup
\(H\subset P\) restricting to \(H_0\); every such flat
lift is of multiplicative type.  Any two such lifts are
conjugate by an element
\[
  g\in\ker\bigl(P(S)\longrightarrow P(S_0)\bigr).
\]
If \(P\) is commutative, the lifted subgroup is unique.
More generally, uniqueness holds when one of the lifted
subgroups is central.
\end{theorem}

\begingroup
\emergencystretch=2em
This is Grothendieck's SGA~3~II, Expos\'e~IX, Theorem~3.6~bis
and Corollary~3.4~bis, pp.~48--49
\cite{FreshCh05SGA3II}.  Theorem~3.2~bis treats comparison over
a square-zero thickening; Corollary~3.3~bis uses smoothness to
pass through a general nilpotent thickening.  The centrality
conclusion in 3.4~bis does not require smoothness of the ambient
group when the two multiplicative-type subgroups are already
given.  The mechanism is the vanishing of positive Hochschild
cohomology for a multiplicative-type group acting on a
quasi-coherent module over an affine base (IX, Proposition~3.1).
Locally a diagonalizable group acts by weights, and the
weight-zero functor is exact.  The resulting vanishing of
\(H^2\) removes the lifting obstruction, and that of \(H^1\)
gives conjugacy.  Neither the conjugating element nor a lift in
a noncommutative ambient group is asserted to be unique.
\par
\endgroup

\begin{corollary}[The torus on successive Artinian fibers]
\label{cor:ch05-formal-torus-and-artinian-quotient}
Let \(R\) be a complete discrete valuation ring, let
\(R_n=R/\mathfrak m^{n+1}\), and let \(P/R\) be a smooth
commutative group scheme of finite type.  Suppose that
\(P_k^\circ\) contains a torus \(T_0\).  There are unique
compatible tori
\(T_n\subset P_{R_n}^\circ\) lifting \(T_0\).
Each quotient
\[
 B_n=P_{R_n}^\circ/T_n
\]
is represented by a smooth group scheme, and
\(P_{R_n}^\circ\to B_n\) is an fppf \(T_n\)-torsor.
If \(P_k^\circ/T_0\) is an abelian variety, then every
\(B_n\) is an abelian scheme over \(R_n\).
\end{corollary}

\begin{proof}
Theorem~\ref{thm:ch05-sga3-multiplicative-subgroup-lifting}
applies over \(\operatorname{Spec}R_n\).  Its centrality
clause gives uniqueness, hence compatibility on reduction.
Each lift is a torus: a multiplicative-type group with the
torus special fiber has the same torsion-free character
lattice on this nilpotent thickening.  The groups \(T_n\)
and \(P_{R_n}^\circ\) are smooth, therefore flat, and are
of finite type over the Artinian local base.  The inclusion
is quasi-compact and has trivial kernel.  The
monomorphism clause of
Theorem~\ref{thm:ch05-sga3-artinian-quotient} supplies the
quotient and its torsor; smoothness descends along this
torsor.  These are the separate uses of the two SGA results.

For the final assertion, the quotient is separated, and
properness is unchanged by nilpotent thickening of the
base and source.  Its special fiber is proper, so \(B_n\)
is proper.  Its geometric fibers are connected because
the base has the same geometric points as its special
fiber.  A smooth proper group scheme with connected
geometric fibers is an abelian scheme.
\end{proof}

This is the Artinian local specialization of the formal
semiabelian construction in SGA~7~I, Expos\'e~IX, \S5.1 and
\S7.1, pp.~399--400 for the latter
\cite{FreshCh05SGA7I}.  It constructs a compatible formal
torus and formal quotients.  Algebraizing the formal group
requires a further argument.  Nor does a general nilpotent
closed immersion by itself make its base Artinian local.

\subsection{Generic-fiber uniqueness over a mixed-characteristic trait}
\label{sec:ch05-tate-integral-uniqueness}

\begin{theorem}[Tate's full faithfulness]
\label{thm:ch05-tate-generic-fibre-full-faithfulness}
Let \(R\) be a complete discrete valuation ring of mixed
characteristic \((0,p)\) with perfect residue field, and
let \(K=\operatorname{Frac}(R)\).  For Barsotti--Tate
groups \(G,H\) over \(R\), restriction induces a bijection
\[
 \operatorname{Hom}_R(G,H)
   \xrightarrow{\ \sim\ }
 \operatorname{Hom}_K(G_K,H_K).
\]
Consequently, a specified isomorphism between the generic
fibers of two integral models extends to exactly one
isomorphism of the models.
\end{theorem}

Tate proves the stronger statement with \(R\) any
integrally closed noetherian integral domain whose field
of fractions has characteristic zero
\cite[\S4.2, Theorem~4 and Corollary~2, pp.~180--181]{Ch5Tate1967}.
Thus the completeness and perfect-residue-field hypotheses
in the stated application are sufficient, although not
necessary for his theorem.  His proof reduces to a complete
valuation ring, controls a generically invertible
homomorphism by dimensions and discriminants, and obtains
a general homomorphism from the graph of the induced map
of Tate modules using Proposition~12.  For the final
assertion above, we extend both the specified isomorphism
and its inverse; full faithfulness identifies their
composites with the identity.  This proves uniqueness
relative to the chosen generic identification.  It proves
neither existence of an integral model nor a unique
isomorphism after the generic identification is forgotten.

The mixed-characteristic insertion in the notebook
\cite[cote~9, scan~11]{GrothCote9} is consistent
with precisely this use of Tate's theorem.

%% file: chapters/ch05_representability_effectivity.tex
\section[Representability and Hom descent]{Representability, local abelian families, and proper Hom descent}
\label{ch05:repr-descent}

\paragraph{Representability and the test category.}
\label{ch05:repr-eight-condition-boundary}
The revised eight-condition criterion in Grothendieck's descent notes
requires a restriction on its test schemes: its unrestricted
generic-openness condition fails even for the terminal represented
functor. Proposition~\ref{prop:ch05-terminal-functor-eight-condition-counterexample}
gives the counterexample with the exact first seven conditions.
The local-family theorem uses abelian schemes over the local rings
and chosen isomorphisms for every generization, compatible with
composition. These are the marked data in its statement.

\subsection{Local modularity and the finite-type test}
\label{ch05:repr-local-modularity}
The historical source is Grothendieck's cote~131, images~14 and~16;
scan~37 identifies local modularity, in the representable case, with an
isomorphism on local rings \cite{GrothCote131}.

\begin{lemma}[Local-ring isomorphisms for finitely presented maps]
\label{ch05:repr-local-ring-isomorphism}
Let $f:Y\to X$ be locally of finite presentation. The set of points $y$
for which $\OO_{X,f(y)}\to\OO_{Y,y}$ is an isomorphism is open.
Each such point has open neighborhoods on which $f$ is an isomorphism.
\end{lemma}
\begin{proof}
Choose affine neighborhoods $\Spec B\to\Spec A$, with $B$ finitely
presented over $A$, and write $\mathfrak q\mapsto\mathfrak p$ for the
chosen points. The inverse of $A_{\mathfrak p}\to B_{\mathfrak q}$
gives an $A$-map $B\to A_{\mathfrak p}$. Finite presentation descends
it to $B\to A_a$ for some $a\notin\mathfrak p$. This defines a section
$g$ near $\mathfrak p$, carrying that point to $\mathfrak q$.
The composite $g\circ f$ and the identity agree after localization at
$\mathfrak q$. Equality on finitely many algebra generators therefore
holds after inverting some $b\notin\mathfrak q$. Shrink the base once
more so that $g$ lands in $D(b)$, and restrict $D(b)$ over that base.
The two composites are identities, giving the required inverse maps.
\end{proof}

\begin{proposition}[Openness for finite-type tests and its failure in general]
\label{ch05:repr-finite-type-repair}

Let $X\to S$ be locally quasi-finite and separated, and let $S'\to S$
be an irreducible noetherian base change. If $Z\to S'$ is locally of
finite type, a section $Z\to X_{S'}$ which induces an isomorphism of
local rings at a point does so on an open neighborhood of that point.
This assertion, even with the weaker conclusion of a nonempty open,
is false for arbitrary test schemes $Z$.
\end{proposition}
\begin{proof}
Both $Z$ and $X_{S'}$ are locally of finite type over the noetherian
scheme $S'$, so the section is locally of finite presentation.
Apply Lemma~\ref{ch05:repr-local-ring-isomorphism}.

For the failure without finiteness, set $A=k[t]$ for any field $k$ and
\[
 M=\bigoplus_{q} A/(q),\qquad B=A\oplus M,\qquad M^2=0,
\]
where $q$ runs over monic irreducible polynomials. Take
$S'=S=X=\Spec A$ and $Z=\Spec B$. The underlying topological spaces
of $Z$ and $S$ coincide. At the generic point $M_{(0)}=0$, so the
local-ring map is the identity on $k(t)$. At every closed point $(q)$,
the summand $A/(q)$ survives and the local-ring map is not an
isomorphism. Every nonempty open contains a closed point. Thus no
nonempty open consists of modular points, although $X=S$ represents
the functor by a finite separated morphism.
\end{proof}

\subsection{The unrestricted generic-openness condition}
\label{ch05:repr-literal-eight-condition-counterexample}

The revised representability criterion in Grothendieck's descent notes
\cite[cote~131, his pp.~13 and~15; scans~14 and~16]
{GrothCote131} asks for a separated, locally quasi-finite
representative. Its eighth condition quantifies over an irreducible
noetherian base change $S'\to S$ and a test scheme $Z/S'$. If a section
is modular at a point of $Z$ over the generic point of $S'$, it asks
for a nonempty open subset consisting of modular points. The alternative
conclusion is an open subset of étale points. No finiteness assumption
on $Z$ is stated in this revised condition.

\begin{proposition}[Failure of unrestricted generic openness]
\label{prop:ch05-terminal-functor-eight-condition-counterexample}
For the unrestricted test schemes just described, the eighth condition
does not follow from the preceding seven conditions, and is not necessary
for separated locally quasi-finite representability. Both assertions
already fail for the terminal functor over $\Spec k[t]$, for any field $k$.
\end{proposition}

\proofidea{A square-zero module can vanish at the generic point and
remain nonzero at every closed point when it is not finitely generated.
The terminal functor makes the first seven conditions immediate, while
actual modularity detects precisely this failure of a local-ring
isomorphism. This is the same finite-presentation boundary as in
Proposition~\ref{ch05:repr-finite-type-repair}.}

\begin{proof}
Set $A=k[t]$, $S=S'=\Spec A$, and $F=h_S$ on $S$-schemes. It is
represented by the identity of $S$, a finite separated morphism.
Every value of $F$ is a singleton. Thus it satisfies Zariski locality,
fpqc descent, filtered-ring-colimit compatibility, and the indicated
complete-local Artinian-limit compatibility, which are conditions
1--4. Over any Artinian base $R$ its representing algebra is $R$
itself, finite over $R$. This verifies condition~5 even if one asks
for representation on all $R$-algebras. Valuative uniqueness gives
condition~6.

For condition~7, the hypothesis left standing in the manuscript is actual
modularity, with the earlier pro-modularity hypothesis crossed out.
For a representable functor, actual modularity is the local-ring
isomorphism criterion of \cite[his p.~36; scan~37]
{GrothCote131}. Such an isomorphism remains an isomorphism
after localization. Consequently condition~7 holds for the terminal
functor, both over the stipulated complete local base and in the
absolute local-ring reading. The residue field is the base residue
field and satisfies the minimal-field-of-definition condition.

Now form
\[
 M=\bigoplus_{q\text{ monic irreducible in }k[t]} A/(q),
 \qquad B=A\oplus M,\qquad M^2=0,
 \qquad Z=\Spec B.
\]
There is just one section $\xi\in F(Z)$. The projection $B\to A$
identifies the underlying spaces of $Z$ and $S$. At the generic
point $\eta$, we have $M_{(0)}=0$ and
\[
                 \mathcal O_{Z,\eta}=k(t)
                    =\mathcal O_{S,\eta}.
\]
Thus $\xi$ is actually modular there, including its residue-field
condition. At each closed point $(q)$, the summand $A/(q)$ survives
in $M_{(q)}$. Hence
$\mathcal O_{S,(q)}\to\mathcal O_{Z,(q)}$ is not an isomorphism.
Every nonempty open subset contains a closed point, so no such open
consists of modular points. Also $B_{(q)}$ has nonzero torsion over
the discrete valuation ring $A_{(q)}$, and is not flat. There is
therefore no nonempty open on which $Z\to S$ is étale. This also
disproves the alternative conclusion in condition~8.
\end{proof}

The finite-type repair in
Proposition~\ref{ch05:repr-finite-type-repair} establishes the relevant
openness assertion after restricting the test scheme. It does not
assert the sufficiency of a revised list of eight representability
conditions. Murre's published theorem is an unramified
representability criterion; its locally quasi-finite analogue is
announced separately \cite[pp.~246--247]{TomeACh05Murre1966}.

\subsection{The explicit subgroup and failure of generization}
\label{ch05:repr-alpha-p-example}
The problem context is the distinction between local and Artinian
modularity in cote~131 \cite[images~35 and~37]{GrothCote131}.
The all-adic argument below uses the precise Jacobson-radical form of
Krull intersection \cite[Tag~00IQ, Lemma~10.51.5(2)]{TomeACh05StacksKrull}.
No independent human origin for the complete explicit example is asserted.

\begin{theorem}[A subgroup with adic continuity and nonspreading universality]
\label{ch05:repr-H-counterexample}

Put $A_0=\mathbb F_p[[t]]$. For an $A_0$-algebra $R$, define
\[
 H(R)=\{x\in R:x^p=0,\ x=t a x\text{ for some }a\in R\}.
\]
Then $H$ is an fpqc subgroup sheaf of $\alpha_{p,A_0}$ and commutes
with filtered ring colimits. On every Artinian local $A_0$-algebra
$C$, its base change on all $C$-algebras is represented by
$\alpha_{p,C}$ if $t$ is a unit, and by $\Spec C$ if $t$ is nilpotent.
It satisfies valuative uniqueness and, for every noetherian ring $R$
complete and separated for any ideal $I$, the map
\[
 H(R)\longrightarrow\varprojlim_n H(R/I^n)
\]
is bijective. It has finite separated representation on a neighborhood
of the generic point of every irreducible noetherian base change;
actual local modularity consequently spreads on locally finite-type tests.
Nevertheless the zero section on $\Spec A_0$ is universal for all local
tests centered at its closed point and loses this property at its generic point.
\end{theorem}
\begin{proof}
If $(1-ta)x=(1-tb)y=0$, then
\[
 (1-t(a+b-tab))(x+y)=(1-ta)(1-tb)(x+y)=0.
\]
Also $(x+y)^p=x^p+y^p$, and negatives satisfy the same condition.
Thus $H$ is a subgroup.

Suppose $R\to R'$ is faithfully flat and a section of $H(R')$
satisfies the descent equality. Descent for $\alpha_p$ gives a unique
$x\in R$ with $x^p=0$. The remaining assertion is $x\in(tx)$,
and membership in this ideal is detected after the faithfully flat
extension: apply faithful flatness to the class of $x$ in $R/(tx)$.
This proves fpqc descent, while local ideal membership gives Zariski
locality and hence the extension to schemes. The equations defining
$H$ use finitely many operations and the single witness $a$.
Sections and witnesses descend through filtered colimits, and equality
is equality of the underlying ring elements. This proves colimit continuity.

For Artinian local $C$, either $t$ is a unit or it is nilpotent.
In the first case take $a=t^{-1}$ on every $C$-algebra. In the second
case $1-ta$ is always a unit, so $x=0$. The resulting representing
algebras $C[X]/(X^p)$ and $C$ are finite local $C$-algebras.
On any valuation domain the only element with $p$th power zero is zero,
which proves valuative uniqueness.

Now let $R$ be complete and separated for an arbitrary ideal $I$.
A compatible family $x_n\in H(R/I^n)$ has a unique limit $x\in R$
with $x^p=0$. Lifting a witness for each $x_n$ gives
\[
 x\in(tx)+I^n\quad\text{for every }n.
\]
No compatibility of those witnesses is needed. Completeness gives
$I\subseteq\operatorname{Jac}(R)$, since geometric series invert
$1-i$ for $i\in I$. Krull intersection on the finite module $R/(tx)$
therefore gives
\[
 \bigcap_n\bigl((tx)+I^n\bigr)=(tx).
\]
Hence $x=t a x$ for some $a\in R$. Injectivity follows from separatedness.

For an irreducible noetherian base change, $t$ is either a unit at its
generic point or nilpotent there. In the first case restrict to $D(t)$;
in the second shrink until a power of $t$ vanishes. On the resulting
generic neighborhood $H$ is respectively $\alpha_p$ or the zero functor.
The finite-type spreading assertion follows from Lemma~\ref{ch05:repr-local-ring-isomorphism}.

If $R$ is any local $A_0$-algebra centered at the closed point,
$t\in\mathfrak m_R$ and every $1-ta$ is a unit. Thus $H(R)=\{0\}$,
and the unique structural map to $\Spec A_0$ represents the eligible
sections. The closed residue field is exactly the base residue field
$\mathbb F_p$, so the minimal field-of-definition condition is satisfied.
At the generic point $K=\mathbb F_p((t))$ we have $H_K=\alpha_{p,K}$.
The nonzero element $\epsilon\in K[\epsilon]/(\epsilon^2)$ belongs
to $H$ and reduces to zero, whereas the structural map to $\Spec K$
induces only the zero section. Thus actual local universality is not
preserved by generization.
\end{proof}

\begin{remark}[The two test categories]
\label{ch05:repr-L2-binding-boundary}
The generic-openness assertion in Theorem~\ref{ch05:repr-H-counterexample}
concerns locally finite-type test schemes. The literal condition~8 of the
revised criterion permits arbitrary test schemes. The theorem therefore
establishes the stated failure of generization for the finite-type
formulation; it does not settle the implication from conditions~1--6
and unrestricted condition~8 to condition~7. That implication remains
an open question in this formulation. Independently,
Proposition~\ref{prop:ch05-terminal-functor-eight-condition-counterexample}
proves that unrestricted condition~8 is not necessary for
representability, so the literal eight-condition equivalence is false.
\end{remark}

\subsection{Formal gluing from open overlaps}
\label{ch05:repr-formal-gluing}
Grothendieck's Proposition~2 explicitly displays the open-overlap
hypothesis \cite[images~31 and~33]{GrothCote131}.
The exact human comparison input is Murre's Lemma~1
\cite[p.~247]{TomeACh05Murre1966}: over a noetherian base, a natural transformation
between Zariski/fpqc sheaves commuting with filtered ring colimits and
complete noetherian local adic limits is an isomorphism if it is so on
Artinian local tests. Murre even restricts the residue-field tests to
finite algebraic extensions of the base residue fields.

\begin{proposition}[Gluing with an explicitly open overlap]
\label{ch05:repr-open-overlap-gluing}

Let $A$ be complete noetherian local, $S=\Spec A$, $s$ its closed point,
and $U=S\setminus\{s\}$. Let $F$ be a Zariski and fpqc sheaf commuting
with filtered ring colimits and complete noetherian local adic limits.
Suppose $X_U$, locally of finite type over $U$, represents $F_U$.
Let $B_i$ be finite local $A$-algebras with sections $\xi_i\in F(B_i)$.
Assume their induced map
\[
 \coprod_i(\Spec B_i)_U\longrightarrow X_U
\]
is an open immersion, with the universal sections agreeing on that overlap.
Assume also that the maps $\Spec B_i\to F$ together represent $F$
on all Artinian local $A$-algebras centered at $s$.
Then $F$ is represented by the scheme obtained by gluing
$\coprod_i\Spec B_i$ and $X_U$ along the displayed open immersion.
\end{proposition}
\begin{proof}
Ordinary open gluing \cite[Tag~01JC, Lemma~26.14.2]{TomeACh05StacksOpenGluing} produces a locally
finite-type $S$-scheme $X$. Zariski locality glues the sections into
a transformation $h_X\to F$. An Artinian local test either is centered
at $s$, where the stated universal property applies, or factors through
$U$, where $X_U$ represents $F$. Thus the transformation is bijective
on all such tests. The functor $h_X$ has the three continuity and sheaf
properties in Murre's Lemma~1, so that lemma proves $h_X\simeq F$.
For the adic property of $h_X$, all the Artinian maps have a common
closed-point image; any affine neighborhood of that image contains
their maps, and taking limits of coordinate maps constructs the map
from the complete local ring. Properness of $X$ is not required.
\end{proof}

\begin{remark}[The overlap is an independent requirement]
\label{ch05:repr-open-overlap-control}
Use $H$ from Theorem~\ref{ch05:repr-H-counterexample}, with $X_U=\alpha_{p,K}$,
$B=A_0$ and $\xi=0$. All the stated sheaf, continuity and closed-centered
Artinian properties hold. The punctured map is the zero closed immersion
$\Spec K\to\alpha_{p,K}$, which is not open: a nonempty open immersion
into this one-point scheme would be an isomorphism, contrary to its
nonzero nilpotent coordinate. Thus Artinian representation cannot supply
the open-overlap hypothesis.
\end{remark}

\subsection{Proper descent of Hom between existing Barsotti--Tate groups}
\label{ch05:repr-bt-hom}
The bounded infinitesimal-torsion calculation used below is contained
in Messing's Lemma~3.3.15 \cite[II, pp.~56--57]{TomeACh04Messing1972}.
His Remark~3.3.21, pp.~58--59, states the nilpotent-$p$ injectivity
consequence for restriction to $V(p)$. The noetherian square-zero
formulation with arbitrary behavior of $p$ is proved here. The
argument concerns Hom between existing objects; it does not assert
effectivity of an arbitrary descent datum.

\begin{lemma}[Noetherian square-zero rigidity]
\label{ch05:repr-bt-square-zero-rigidity}
For a noetherian ring $R$, a square-zero ideal $J$, and $p$-divisible
groups $G,H$ over $R$, the restriction map
\[
 \Hom_R(G,H)\longrightarrow\Hom_{R/J}(G_{R/J},H_{R/J})
\]
is injective.
\end{lemma}
\begin{proof}
First suppose $p^N=0$ in $R$. The difference $w$ of two homomorphisms
which agree modulo $J$ takes its values in an infinitesimal kernel at
the identity. For any test algebra $T$, such a kernel at a finite level
is an additive group of derivations into the square-zero ideal $JT$.
It is killed by $p^N$. Thus $p^Nw=0$, and the epimorphism
$[p^N]:G\to G$ of fppf sheaves forces $w=0$.

For general noetherian $R$, reduce modulo $p^N$ to obtain equality
for every $N$. Localize at a prime containing $p$. The finite-level
coordinate modules are finite over this noetherian local ring, and
Krull intersection \cite[Tag~00IP, Lemma~10.51.4]{TomeACh05StacksKrull} makes the intersection of
their $p$-power submodules zero. Hence the maps at every finite level
are equal there. On $D(p)$ those levels are finite étale and their maps
have unique lifts across a square-zero thickening. Equality holds everywhere.
\end{proof}

\begin{theorem}[Proper Hom equalizer]
\label{ch05:repr-bt-proper-hom}

Let $S$ be noetherian and $f:S'\to S$ proper, with
$\OO_S\to f_*\OO_{S'}$ injective. Put $S''=S'\times_S S'$.
For $p$-divisible groups $G,H$ already defined over $S$, the sequence
\[
 \Hom_S(G,H)\longrightarrow\Hom_{S'}(G_{S'},H_{S'})
 \rightrightarrows\Hom_{S''}(G_{S''},H_{S''})
\]
is an equalizer.
\end{theorem}
\begin{proof}
Work locally with $S=\Spec A$. Hom of two finite locally free group
schemes is represented by an affine scheme of finite presentation:
in local bases, impose the algebra and coalgebra identities on a matrix
of coefficients. Restriction gives an inverse system of such schemes
$X_n=\underline{\Hom}(G[p^n],H[p^n])$. Its affine inverse limit
$X=\Spec D$ represents $\Hom(G,H)$; no finite-presentation claim is
made about $X$.

Let $u'$ be a homomorphism over $S'$ satisfying the displayed equality.
Properness and noetherianity give a finite $A$-algebra
$B=\Gamma(S',\OO_{S'})$. The map $S'\to X$ factors through
$\Spec B$. Let $C$ be the image of $D\to B$; then
$A\subset C\subset B$, and $C$ is finite over $A$ because $A$ is
noetherian. Write $Z=\Spec C$ and let $\psi$ be its induced BT homomorphism.

Set $\Omega=\Omega_{C/A}$. It is finite, so the square-zero ring
$R=C\oplus\Omega$ is noetherian. The two $A$-maps
\[
 C\longrightarrow R,\qquad c\longmapsto(c,0),\quad c\longmapsto(c,dc)
\]
give two pullbacks of $\psi$ agreeing modulo $\Omega$. They are equal
by Lemma~\ref{ch05:repr-bt-square-zero-rigidity}. Since $D\to C$ is surjective, equality
of the corresponding $X$-points implies equality of the two maps on $C$.
Consequently $dc=0$ for every $c$ and $\Omega_{C/A}=0$.
Thus the finite morphism $Z\to S$ is unramified.

The map $S'\to Z$ is proper and schematically dominant, hence surjective.
Over an algebraic closure of any residue field of $S$, equality on the
\emph{actual} double fiber product forces all points of the fiber of
$Z$ to coincide: lift any pair of such points to $S'$ and apply that
equality. A finite unramified geometric fiber is a finite reduced set,
so this fiber is a single reduced point. Thus
$C\otimes_A\kappa(s)=\kappa(s)$ for every $s$. The finite module
$\operatorname{coker}(A\to C)$ has zero residue-field fibers; Nakayama
gives $C=A$. The homomorphism therefore descends to $S$.

For uniqueness, at each finite level the coordinate module of $G[p^n]$
is finite locally free. Tensoring the injection $A\to B$ preserves
injectivity, so two coordinate maps equal after pullback to $S'$ were
already equal over $S$. The descended compatible finite-level maps
give the unique BT homomorphism, and uniqueness glues the local constructions.
\end{proof}

\begin{remark}[Why unrestricted formal unramifiedness is not used]
\label{ch05:repr-nonnoetherian-rigidity-control}
Let $R=\mathbb Z_p\oplus(\mathbb Q_p/\mathbb Z_p)$ with square-zero second summand.
The compatible roots $1+(1/p^n\bmod\mathbb Z_p)$ define a nonzero map
$(\mathbb Q_p/\mathbb Z_p)_R\to\mu_{p^\infty,R}$ reducing to zero over $\mathbb Z_p$.
Thus the full Hom functor is not formally unramified on arbitrary
square-zero test rings. Theorem~\ref{ch05:repr-bt-proper-hom} uses rigidity only
on the noetherian ring $C\oplus\Omega_{C/A}$.
\end{remark}

\subsection{Marked local abelian families}
\label{ch05:repr-local-families}
The pointwise definition occurs in Grothendieck's cote~100,
scan~15 (his p.~14) \cite{GrothCote100}. Murre's displayed
Theorem~4 and Corollary~1 concern the correspondence functor
$\operatorname{Corr}$ \cite[p.~256]{TomeACh05Murre1966}; the group-Hom
interpretation uses abelian duality. The exact human Hom formulation
used here is Grothendieck's separated, unramified, essentially proper
representing scheme \cite[p.~64]{TomeACh05GrothendieckHom1966}, with the
finite-closure argument in the proof of Lemma~1.2.1 on p.~65.
Proposition~1.2 itself additionally fixes a Tate-compatible homomorphism
and must not be quoted without that hypothesis.

\begin{lemma}[Generic extension over a geometrically unibranch base]
\label{ch05:repr-abelian-generic-extension}
Let $S$ be reduced, locally noetherian and geometrically unibranch,
and let $A,B$ be abelian schemes over $S$. A homomorphism on a dense
open, or on the generic points of its components, extends uniquely to $S$.
\end{lemma}
\begin{proof}
Locally the finitely many irreducible components are disjoint and open,
so work with $S$ integral noetherian. A generic homomorphism spreads
to an open $U$. Let $H=\underline{\Hom}(A,B)$; it has the properties
just recalled. By the finite-closure assertion in the proof of
\cite[Lemma~1.2.1, p.~65]{TomeACh05GrothendieckHom1966}, the reduced closure
$Z$ of the section over $U$ is finite over $S$. It is integral,
birational and unramified.

The normalization $N$ of $S$ factors through $Z$: on an affine open
the coordinate algebra of $Z$ is an integral subalgebra of the common
function field. No finiteness of $N$ is assumed. Geometric unibranchness
makes $N\to S$ universally injective with purely inseparable residue
extensions. The intermediate finite morphism $Z\to S$ is therefore
radicial. Being finite, radicial and unramified, it is a closed immersion.
Its ideal vanishes because $S$ is reduced and $Z$ is birational.
Thus $Z=S$. Uniqueness follows from separatedness and schematic density.
\end{proof}

\begin{lemma}[Two Hom descent facts]
\label{ch05:repr-abelian-hom-descent}
On a locally noetherian base, a generization-compatible collection of
local homomorphisms between two existing abelian schemes glues uniquely.
Moreover Hom between abelian schemes already defined over a noetherian
$S$ satisfies the equalizer for a proper $f:T\to S$ with
$\OO_S\to f_*\OO_T$ injective, using $T\times_S T$.
\end{lemma}
\begin{proof}
Homomorphisms are detected on the generic fibers of the reduced base:
on a reduced base those fibers are schematically dense in the flat
source, and equality is closed since the target is separated. Reduction
back to a nonreduced noetherian base is injective by the formal
unramifiedness of Hom. Spread a prescribed local map to a neighborhood
and remove the finitely many components not containing its center.
On every remaining component its generic map is the prescribed one,
so the detection statement identifies it with all prescribed local maps.
These neighborhood maps glue uniquely.

For proper Hom descent, the map from $T$ to the separated
unramified Hom scheme is proper: its graph is closed and the projection
from the product is proper. Its scheme-theoretic image $Z$ is of finite
type over $S$, since the image is quasi-compact. The map $T\to Z$ is
proper and universally surjective. Properness of $T\to S$ therefore
makes $Z\to S$ universally closed; it is also separated and of finite
type, hence proper. Since it is quasi-finite, it is finite.
It is unramified as a closed subscheme of Hom. Equality on the double
overlap gives a single point in each geometric fiber, as in
Theorem~\ref{ch05:repr-bt-proper-hom}. Thus $Z\to S$ is a closed immersion;
its ideal is zero by $\OO_S\hookrightarrow f_*\OO_T$. This gives
existence. Uniqueness follows from schematic dominance after flat
pullback to the source abelian scheme.
\end{proof}

\begin{theorem}[Effectivity with a finite geometrically unibranch cover]
\label{ch05:repr-local-family-effectivity}

Let $S$ be reduced and locally noetherian. Assume that locally on $S$
there is a finite surjection $T\to S$ with $T$ geometrically unibranch.
For each $s\in S$ prescribe an abelian scheme $A(s)$ over
$S(s)=\Spec\OO_{S,s}$ and, for each generization $t$ of $s$, an
isomorphism $A(s)|_{S(t)}\simeq A(t)$ compatible with identities and
composition. Then this marked system is induced by an abelian scheme
over $S$, uniquely up to the unique isomorphism respecting every
prescribed identification. The normalization of $S$ need not be finite.
\end{theorem}
\begin{proof}
First work on a reduced geometrically unibranch base. Locally its
irreducible components are disjoint and open. Spread each $A(s)$ to
a neighborhood contained in the component through $s$, so its
generic identification is part of the prescribed data. The resulting
generic identifications between neighborhood models extend uniquely
over overlaps by Lemma~\ref{ch05:repr-abelian-generic-extension}.
They agree with the local markings and satisfy the cocycle identity
by uniqueness, so the models glue.

For the stated finite cover, work locally on a noetherian affine $S$
and replace $T$ by $T_{\mathrm{red}}$. Pull the pointwise system to
$T$, using $A(s)\times_{S(s)}\Spec\OO_{T,t}$ at $t$ over $s$.
The preceding case gives an abelian scheme $A_T$ with these markings.
On $T_2=T\times_S T$ its two pullbacks have canonically identical
pointwise systems. The first part of Lemma~\ref{ch05:repr-abelian-hom-descent}, also
valid when $T_2$ is nonreduced, gives an isomorphism $\delta$.
The same argument on $T_3$ proves its cocycle identity.

For each $s$, the given $A(s)$ and $A_T$ become canonically isomorphic
over $T\times_S S(s)$, compatibly with $\delta$, by the same Hom lemma.
Spread $A(s)$ to an abelian scheme over a neighborhood $U$ of $s$.
Since $T\to S$ is finite, $T\times_S S(s)$ is the inverse limit of
the quasi-compact inverse images $T_V$ as affine neighborhoods
$V\subset U$ shrink. Finite presentation spreads the isomorphism,
its inverse and their identities to some $T_V$.

Let $\lambda$ denote the resulting isomorphism over $T_V$. On
$(T_2)_V$ compare $\delta$ with the descent isomorphism transported
by $\lambda$ from the object over $V$. Their equalizer is open and
closed, since the Hom scheme is unramified and separated. Its
complement has closed image in $V$, because $(T_2)_V\to V$ is
finite. That image avoids $s$: the two isomorphisms agree over
$(T_2)_s=T_2\times_S S(s)$. Removing the image therefore makes
$\lambda$ compatible with $\delta$ over the actual double fiber
product. Thus the given local effectivization spreads to a
neighborhood of $s$, using an object already provided by the local system.

On overlaps the effectivizations have a canonical compatible
isomorphism after pullback to $T$. Since $S$ is reduced and $T\to S$
finite surjective, $\OO_S\to f_*\OO_T$ is injective. The second
part of Lemma~\ref{ch05:repr-abelian-hom-descent} descends the isomorphism. Uniqueness
gives its cocycle identity, and Zariski gluing produces the required
abelian scheme $A$.

For each $s$, the identifications upstairs give an isomorphism
between the pullbacks of $A|_{S(s)}$ and $A(s)$ to $T\times_S S(s)$.
It is compatible with the actual double fiber product. Applying the
proper Hom equalizer over the reduced base $S(s)$ descends it to the
required mark $A|_{S(s)}\simeq A(s)$. Compatibility of these marks
with every prescribed generization isomorphism is detected after
the same finite surjective pullback. The first part of
Lemma~\ref{ch05:repr-abelian-hom-descent} then gives the unique
marked isomorphism between any two effectivizations.
\end{proof}

\paragraph{Scope of effectivity.}
\label{ch05:repr-local-family-source-boundary}
Theorem~\ref{ch05:repr-local-family-effectivity} concerns a reduced
base with the specified local finite geometrically unibranch cover
and the marked local families in its statement. The finite cover supplies
quasi-compact inverse images for simultaneous spreading, and no finite
normalization hypothesis is imposed. The proof uses the existing local
objects and the displayed Hom equalizers. It does not invoke the
stronger object-effectivity assertion in SGA~7, IX,13.5.3(a).

%% file: chapters/ch05_amitsur_nonembedding.tex
\section[Amitsur kernels and logarithmic boundaries]{Square-zero Amitsur kernels and logarithmic boundaries}
\label{sec:amitsur-square-zero-boundaries}

\noindent\textit{Method: the cohomology long exact sequence and the logarithmic
boundary of a square-zero extension.}

The additive group of a square-zero ideal is canonically its group of
principal units. To compare kernels on first cohomology, we must also
compare the degree-zero connecting maps. The latter are different:
on units, the additive connecting map is divided by the unit. This is the
point in the boundary diagram of Grothendieck's descent notes that needs
to be made explicit \cite[Lemma~1 and its diagram, manuscript
his pp.~19--20]{GrothCote128}. We use the cohomology exact
sequence in \cite[Lemma~12.13.12, Tag~0117]{Ch05Stacks0117}.

\begin{proposition}[The two Amitsur reduction kernels]
\label{prop:amitsur-square-zero-boundary-comparison}
Let $A\to A'$ be a homomorphism of commutative rings with identity, and
let $I\subset A$ satisfy $I^2=0$. Put
\[
 C^q=(A')^{\otimes_A(q+1)},\qquad
 J^q=IC^q,\qquad \overline C^q=C^q/J^q.
\]
Use the alternating coface differential on additive groups and the
alternating product of cofaces on unit groups. Write
$C_0=H^0(\overline C^\bullet)$ and $H=H^1(J^\bullet)$.
Then $H$ is canonically a $C_0$-module, and the additive connecting map
$\delta:C_0\to H$ is a derivation. There are canonical identifications
\begin{align*}
 \ker\bigl(H^1(C^\bullet)\longrightarrow
                  H^1(\overline C^\bullet)\bigr)
   &\simeq H/\delta(C_0),\\
 \ker\bigl(H^1((C^\bullet)^\times)\longrightarrow
                  H^1((\overline C^\bullet)^\times)\bigr)
   &\simeq H/\delta_{\log}(C_0^\times),
 \qquad \delta_{\log}(u)=u^{-1}\delta(u).
\end{align*}
Here $\delta_{\log}$ is a homomorphism from $C_0^\times$ to the additive
group of $H$. The map $1+x\mapsto x$ induces a canonical isomorphism
between the two kernels if and only if
\[
              \delta(C_0)=\delta_{\log}(C_0^\times)
              \quad\text{as subgroups of }H.
\]
\end{proposition}

\begin{proof}
The square-zero identification compares the left terms of two exact
sequences; their connecting maps determine which quotients of $H$
occur. We compute these maps with one consistent coface convention.

Let $d_i$ insert $1$ in position $i$, starting at zero, so that
$d(c)=d_0c-d_1c=1\otimes c-c\otimes1$ in degree zero. An element
$a\in C_0$ has the same image under all vertex maps
$\overline C^0\to\overline C^q$. Multiplication by that image acts on
$J^q$, since $(J^q)^2=0$, and these actions commute with the
differentials. They define the asserted $C_0$-module structure.
Moreover $H^0((\overline C^\bullet)^\times)=C_0^\times$: an
invertible equalizing element has an equalizing inverse.

The degreewise exact sequences
\[
 0\longrightarrow J^\bullet\longrightarrow C^\bullet
   \longrightarrow\overline C^\bullet\longrightarrow0
\]
and
\[
 1\longrightarrow1+J^\bullet\longrightarrow(C^\bullet)^\times
   \longrightarrow(\overline C^\bullet)^\times\longrightarrow1
\]
are exact as complexes of abelian groups. Units lift across a square-zero
ideal: a lifted inverse gives a product $1+j$, whose inverse is $1-j$.
The maps $1+x\mapsto x$ identify $1+J^\bullet$ with $J^\bullet$ and
respect all cofaces. The two long exact sequences therefore identify
the reduction kernels with $H/\operatorname{im}\delta$ and
$H/\operatorname{im}\delta_\times$, respectively.

If $a\in C_0$ has a lift $\widetilde a\in C^0$, its additive boundary is
$[d_0\widetilde a-d_1\widetilde a]$. Expanding the corresponding
expression for the product of two lifts gives
\[
                     \delta(ab)=a\delta(b)+b\delta(a).
\]
For $u\in C_0^\times$, choose a unit lift $t\in(C^0)^\times$.
Its multiplicative boundary is represented by
\[
 \frac{d_0t}{d_1t}
 =1+(d_0t-d_1t)(d_1t)^{-1}.
\]
After applying $1+x\mapsto x$, this represents $u^{-1}\delta(u)$,
because multiplication on $J^1$ depends only on the multiplier's
reduction. The derivation identity shows that
$\delta_{\log}(uv)=\delta_{\log}(u)+\delta_{\log}(v)$.

Finally, the identity of $H$ descends from
$H/\delta_{\log}(C_0^\times)$ to $H/\delta(C_0)$ precisely when the
first subgroup is contained in the second. The descended map is an
isomorphism precisely when they are equal. This is the comparison
induced by the square-zero identification.
\end{proof}

\begin{remark}
\label{rem:amitsur-boundary-manuscript-scope}
In Grothendieck's Lemma~1, an additional hypothesis is
$C_0=C_0^\times+\operatorname{im}(B\to C_0)$, where
$B=H^0(C^\bullet)$. The connecting maps in its diagram must still be
distinguished as above. Proposition~\ref{prop:amitsur-square-zero-boundary-comparison}
states the exact criterion for the canonical comparison without any
additional hypothesis on $A\to A'$. Its proof does not by itself assert
that every proposed comparison under the manuscript's additional
hypothesis fails.
\end{remark}

\section[Finite-field formal nonembedding]{A formal group with no abelian formal target over finite extensions}
\label{sec:finite-field-formal-nonembedding}

\noindent\textit{Method: Grothendieck's Frobenius determinant obstruction,
realized by Dieudonn\'e modules.}

Over a finite field, the Frobenius of an abelian variety satisfies an
integral polynomial. A formal group can instead carry Frobenius with
eigenvalues transcendental over $\mathbf Q$. Grothendieck used this
distinction by twisting a supersingular elliptic formal group by a unit
in its endomorphism ring \cite[his pp.~60--61]{GrothCote6}.
The following explicit Dieudonn\'e module makes the obstruction persist
after every finite extension and excludes all nonzero formal
homomorphisms, in particular embeddings.

We use contravariant Dieudonn\'e theory, with $F$ semilinear for the
Witt Frobenius $\sigma$, $V$ semilinear for $\sigma^{-1}$, and
$FV=VF=p$. The classification, height formula, and perfect-field
base change are those of \cite[Chapter~III, \S8,
pp.~71--72]{TomeACh04Demazure1972}; the connected formal-group dimension
formula is \cite[Chapter~III, \S9, p.~72]{TomeACh04Demazure1972}.
The convention $F=D(F_G)$ is fixed in
\cite[Chapter~III, \S5, pp.~63--64]{TomeACh04Demazure1972}.

\begin{theorem}[A height-two formal group with no abelian formal target]
\label{thm:finite-field-formal-nonembedding}
For every prime $p$, there is a smooth, one-dimensional commutative
formal $p$-divisible group $G/\mathbf F_p$ of height two such that
\[
 \operatorname{Hom}_{\mathbf F_{p^r}\text{-formal groups}}
       (G_{\mathbf F_{p^r}},\widehat A)=0
\]
for every positive integer $r$ and every abelian variety
$A/\mathbf F_{p^r}$. In particular, after no finite extension of the
base field does $G$ embed as a closed formal subgroup of an abelian
variety's formal completion at its identity.
\end{theorem}

\begin{proof}
We realize Grothendieck's transcendental Frobenius obstruction directly
in the Dieudonn\'e category. The construction must keep both $F$ and
$pF^{-1}$ integral; the relation $F^2=p\theta$ does this and also
controls every finite extension.

Choose a unit $\theta\in\mathbf Z_p^\times$ transcendental over
$\mathbf Q$. Such units exist because $\mathbf Z_p^\times$ is
uncountable, whereas the elements algebraic over $\mathbf Q$ form a
countable set. On $M=\mathbf Z_p e_1\oplus\mathbf Z_p e_2$ define
\[
 F_0=\begin{pmatrix}0&p\theta\\1&0\end{pmatrix},
 \qquad
 V_0=\begin{pmatrix}0&p\\\theta^{-1}&0\end{pmatrix}.
\]
The Witt Frobenius on $W(\mathbf F_p)=\mathbf Z_p$ is the identity.
Both matrices preserve $M$, and
\[
 F_0V_0=V_0F_0=p,\qquad F_0^2=p\theta,\qquad
 V_0^2=p\theta^{-1}.
\]
The Dieudonn\'e equivalence produces a $p$-divisible group $G$ of
height two. On $M/p^nM$ the operators $F_0$ and $V_0$ are nilpotent.
Thus all its finite truncations are connected, as are their Cartier
duals \cite[Chapter~III, \S6, p.~65]{TomeACh04Demazure1972}, and $G$ is
formal. The $F_0$-adic and $p$-adic topologies agree. Since $F_0$ is
injective and
\[
 F_0M=\mathbf Z_pe_2+p\mathbf Z_pe_1,
 \qquad M/F_0M\simeq\mathbf F_p,
\]
the formal-group criterion and dimension formula give smoothness and
dimension one.

Now let $k_r=\mathbf F_{p^r}$, $W_r=W(k_r)$, and
$K_r=\operatorname{Frac}(W_r)$. Base change gives the module
$W_r\otimes_{\mathbf Z_p}M$, with semilinear Frobenius $F_0\sigma$.
The entries of $F_0$ are fixed by $\sigma$ and $\sigma^r=1$ on $W_r$.
Consequently the $p^r$-power Frobenius is the $K_r$-linear matrix
$F_0^r$, with
\[
                  (F_0^r)^2=(p\theta)^r\operatorname{id}.
\]
An eigenvalue $\lambda$ of $F_0^r$ satisfies
$\lambda^2=(p\theta)^r$. If it were algebraic over $\mathbf Q$, then
$\theta^r$, and hence $\theta$, would be algebraic over $\mathbf Q$.
Thus every eigenvalue of $F_0^r$ is transcendental over $\mathbf Q$.

Let $f:G_{k_r}\to\widehat A$ be a formal homomorphism. Restricting to
the $p$-power kernels gives a homomorphism
$G_{k_r}\to A[p^\infty]$. Write $D_A$ for the rational Dieudonn\'e
module of $A[p^\infty]$, and $\Phi_A$ for its $p^r$-power Frobenius.
The characteristic polynomial of an abelian-variety endomorphism is
integral and is also its characteristic polynomial on the rational
Dieudonn\'e module
\cite[Chapter~V, \S2, corollary, p.~96]{TomeACh04Demazure1972}.
Hence some monic $P_A(T)\in\mathbf Z[T]$ satisfies
$P_A(\Phi_A)=0$. We need only this algebraicity assertion.

Contravariance gives a $K_r$-linear map
\[
             D(f):D_A\longrightarrow K_r\otimes_{\mathbf Z_p}M
\]
intertwining $\Phi_A$ and $F_0^r$. Since no eigenvalue of $F_0^r$ is
algebraic over $\mathbf Q$, the matrix $P_A(F_0^r)$ is invertible.
Therefore
\[
          P_A(F_0^r)D(f)=D(f)P_A(\Phi_A)=0
          \quad\Longrightarrow\quad D(f)=0.
\]
The integral Dieudonn\'e modules are free over $W_r$, so the integral
map is zero as well. Faithfulness shows that $f$ vanishes on every
$p$-power kernel. These kernels exhaust the formal $p$-divisible group,
so the formal homomorphism is zero. Since $G$ has height two, its zero
map is not an embedding.
\end{proof}

\begin{remark}
\label{rem:finite-field-formal-nonembedding-scope}
The finite-field structure is essential to this argument. Passing to
an algebraic closure does not preserve the arithmetic Frobenius datum
used in the obstruction. Lenstra and Oort's realization theorem concerns
geometric formal isogeny types and uses a CM-field construction and
Honda--Tate theory \cite[\S\S1--3, pp.~47--53]{Ch05LenstraOort1974}; it
does not identify every finite-field form of a given geometric type
with an abelian formal subgroup. The theorem above makes no claim
about nonembedding over arbitrary infinite extensions.
\end{remark}

%% file: chapters/ch05_genus_two_mixed.tex
\section{Mixed elliptic products and formal completions}
\label{ch05-genus2-mixed-section}

Consider an abelian surface isogenous to a product of one ordinary and
one supersingular elliptic curve. Its isogeny to that product, and even
an isomorphism of the associated formal groups, need not extend to an
isomorphism with an abelian product. The distinction is visible on an
explicit genus-two Jacobian.

\begin{lemma}\label{ch05-genus2-mixed-theta-obstruction}
Over an algebraically closed field of positive characteristic, the
Jacobian of a smooth projective curve of genus two and $p$-rank one
cannot be isomorphic, as an unpolarized abelian variety, to a product of
elliptic curves.
\end{lemma}

\paragraph{Proof idea and human inputs.}
The classical theta divisor of a genus-two Jacobian is an irreducible
copy of the curve and gives a principal polarization
\cite[Propositions 2.3 and 6.1, Theorem 6.6]{MixedMilneJV}.
A hypothetical elliptic product of $p$-rank one would have one ordinary
and one supersingular factor. These factors have no nonzero homomorphisms
between them, so the seesaw principle makes every line bundle an exterior
product. A principal polarization on this product consequently has a
reducible theta divisor. The argument below spells out that obstruction;
it uses the human results just cited and the seesaw and rigidity results
\cite[Corollary 2.2 and Theorem 5.1]{MixedMilneAV}.

\begin{proof}
We first recall explicitly why $p$-rank is an isogeny invariant. Put
$\#A[p](k)=p^{f(A)}$. Multiplication by $p$ is surjective on the
$k$-points of an abelian variety, so its restrictions to successive
$p$-power torsion groups give
\[
 \#A[p^r](k)=p^{r f(A)}.
\]
If $\alpha:A\to B$ is an isogeny, its kernel has bounded finite order,
and restriction to $p^r$-torsion gives
\[
 p^{r f(A)}\leq \deg(\alpha)\,p^{r f(B)}.
\]
An isogeny in the reverse direction exists because multiplication by
$\deg\alpha$ factors through $\alpha$
\cite[\S8, immediately after Proposition 8.1; Theorem 8.2]{MixedMilneAV}.
The reverse inequality and arbitrarily large $r$ give $f(A)=f(B)$.
The same definition makes $p$-rank additive on products.

Suppose $\operatorname{Jac}(C)\simeq E\times F$. Each elliptic
$p$-rank is zero or one, so after exchanging the factors $E$ is ordinary
and $F$ supersingular \cite[Theorem V.3.1]{TomeACh03Silverman2009}.
A nonzero homomorphism between elliptic curves is an isogeny. The
invariance just proved therefore implies
\[
 \operatorname{Hom}(E,F)=\operatorname{Hom}(F,E)=0.
\]

Let $L$ be a line bundle on $E\times F$. Let $L_E,L_F$ be its restrictions
to the two coordinate elliptic curves, and normalize
\[
 R=L\otimes\operatorname{pr}_E^*L_E^{-1}
       \otimes\operatorname{pr}_F^*L_F^{-1}.
\]
It is trivial on both coordinate axes (one-dimensional constant factors
are harmless). The degree-zero classes
$[R|_{\{e\}\times F}]$ define a morphism
$E\to\operatorname{Pic}^0(F)\simeq F$ sending zero to zero. By rigidity
this is a homomorphism, hence zero. Seesaw now gives
$R\simeq\operatorname{pr}_E^*N$ for a line bundle $N$ on $E$; restriction
to $E\times\{0\}$ makes $N$ trivial. Thus
\[
 L\simeq \operatorname{pr}_E^*L_E\otimes\operatorname{pr}_F^*L_F.
\]

Transport the canonical theta line bundle of $\operatorname{Jac}(C)$
to $E\times F$. It is ample and gives a principal polarization.
For an exterior product its polarization homomorphism is the product
of the two polarization homomorphisms. Both restrictions are ample,
and each factor must therefore have degree one: on an elliptic curve
the polarization associated with a degree-$d$ line bundle has degree
$d^2$ \cite[Theorem 13.3]{MixedMilneAV}. Each $L_E,L_F$ has a one-dimensional space of global sections and
its nonzero section vanishes at a single point. Consequently $L$ also
has a one-dimensional space of sections and its unique effective divisor
is
\[
 (\{e\}\times F)+(E\times\{f\}),
\]
which is reducible. On a genus-two Jacobian the canonical theta divisor
is the Abel--Jacobi image of $C$, hence irreducible. An isomorphism
preserves irreducibility, giving the contradiction. Notice that the
argument has excluded an unpolarized product isomorphism; mere
indecomposability with the product polarization would not by itself
have sufficed.
\end{proof}

\begin{proposition}\label{ch05-genus2-mixed-explicit}
Let $k=\overline{\mathbf F}_3$, and let $C$ be the smooth projective
model of
\[
 C:\quad y^2=x^6-x^4-1.
\]
Define elliptic curves, with their points at infinity as origins, by
\[
 E:\quad Y^2=u^3-u^2-1,\qquad
 F:\quad Z^2=1-t-t^3.
\]
Then $E$ is ordinary and $F$ is supersingular. The curve $C$ has genus
two, and there is an étale isogeny
\[
 \Psi:\operatorname{Jac}(C)\longrightarrow E\times F
\]
inducing an isomorphism of formal groups
\[
 \widehat{\operatorname{Jac}(C)}\xrightarrow{\sim}
 \widehat E\times\widehat F.
\]
Nevertheless $\operatorname{Jac}(C)$ is not isomorphic over $k$, even as
an unpolarized abelian variety, to any product of elliptic curves.
\end{proposition}

\paragraph{Mechanism and human inputs.}
The construction uses the classical Albanese and theta theorems for a
Jacobian \cite[Propositions 2.2--2.3 and 6.1, Theorem 6.6]{MixedMilneJV},
the elliptic Hasse-invariant criterion
\cite[Theorems V.3.1 and V.4.1(a)]{TomeACh03Silverman2009}, and the seesaw
argument in Lemma~\ref{ch05-genus2-mixed-theta-obstruction}. The proof
has six steps.
\begin{enumerate}
\item Verify that the sextic is square-free and defines a genus-two curve.
\item Construct two degree-two elliptic quotients and distinguish their
ordinary and supersingular types by their Hasse coefficients.
\item Compute the two pullbacks of regular differentials; their linear
independence makes the induced homomorphism an étale isogeny.
\item Invert its linear term successively in the completed local rings
to obtain an isomorphism of formal groups.
\item Use isogeny invariance of $p$-rank to force any hypothetical
elliptic product decomposition to have one factor of each type.
\item Apply the absence of cross homomorphisms and the seesaw principle
to contradict irreducibility of the canonical theta divisor.
\end{enumerate}

\begin{proof}
The sextic $f=x^6-x^4-1$ has derivative $-x^3$ in characteristic
three, and $f(0)=-1$, so it is square-free. Its six roots are the six
branch points of the separable degree-two map to $\mathbf P^1$.
There is no branching at infinity: with $s=1/x$ and $w=y/x^3$ the
equation is
\[
 w^2=1-s^2-s^6,
\]
and the two points $(s,w)=(0,\pm1)$ are smooth. Riemann--Hurwitz gives
$2g(C)-2=2(-2)+6=2$, hence $g(C)=2$. The regular differentials have
basis
\[
 \omega_1=dx/y,\qquad\omega_2=x\,dx/y.
\]

The elliptic cubics are square-free as well. The derivative of
$u^3-u^2-1$ is $u$, whose only zero is not a root of the cubic; the
derivative of $1-t-t^3$ is $-1$. For an elliptic equation
$v^2=a(u)$ with square-free cubic $a$ in odd characteristic $p$, the
curve is supersingular precisely when the coefficient of $u^{p-1}$
in $a(u)^{(p-1)/2}$ is zero
\cite[Theorem V.4.1(a)]{TomeACh03Silverman2009}. In characteristic three
the exponent is one. The relevant coefficients are $-1=2$ for $E$
and zero for $F$. Thus $E$ is ordinary and $F$ supersingular; their
one-dimensional formal groups have heights one and two, respectively
\cite[Theorem V.3.1]{TomeACh03Silverman2009}.

Define two rational maps by
\[
 \pi_E(x,y)=(x^2,y),\qquad
 \pi_F(x,y)=(x^{-2},y/x^3).
\]
The first equation follows by substituting $u=x^2$. The second follows
from
\[
 (y/x^3)^2=1-x^{-2}-x^{-6}.
\]
Both maps extend to morphisms of smooth projective curves. Their
function fields are the fixed fields of the involutions
$(x,y)\mapsto(-x,y)$ and $(x,y)\mapsto(-x,-y)$, respectively, so both
have degree two.

Choose the point $P$ at infinity with $w=1$, and use it to define
$j:C\to J=\operatorname{Jac}(C)$. Then
$\pi_E(P)=0_E$ and $\pi_F(P)=(0,1)$. Apply the Albanese property to
$\pi_E$ and to the translated map $\pi_F-(0,1)$. The resulting
homomorphisms $q_E:J\to E$ and $q_F:J\to F$ define
$\Psi=(q_E,q_F)$. Translation preserves invariant differentials, and
direct calculation gives
\[
 \pi_E^*(du/Y)=2\omega_2,\qquad
 \pi_F^*(dt/Z)=-2\omega_1=\omega_1.
\]
The Abel--Jacobi pullback identifies regular differentials of $J$ and
$C$ \cite[Proposition 2.2]{MixedMilneJV}. Relative to the displayed
bases, $\Psi^*$ therefore has matrix
\[
 \begin{pmatrix}0&1\\2&0\end{pmatrix},\qquad
 \det=-2=1\quad\text{in }k.
\]
Its differential at the identity is an isomorphism. The kernel has
zero tangent space and is a zero-dimensional reduced group scheme.
The closed image has dimension two and hence is all of $E\times F$.
Thus $\Psi$ is a finite surjective homomorphism, and translation
makes it étale everywhere
\cite[Proposition 8.1 and the differential argument after Theorem 8.2]{MixedMilneAV}.

This étaleness already gives the formal comparison. More explicitly,
the completed local rings of the two smooth groups are power-series
rings in two variables, and the homomorphism has invertible linear
term. Successive comparison of homogeneous degrees constructs a unique
inverse formal power series. This inverse respects the group laws
because $\Psi$ does. Consequently
$\widehat J\simeq\widehat E\times\widehat F$; no assertion about the
global degree of $\Psi$ is required.

Finally, isogeny invariance and additivity of $p$-rank give
$f(J)=f(E)+f(F)=1$. These facts and their finite-kernel justification
were given in Lemma~\ref{ch05-genus2-mixed-theta-obstruction}.
That lemma excludes any unpolarized elliptic product isomorphism of
$J$ over the algebraic closure.
\end{proof}

\begin{remark}[Cartier and Hasse--Witt conventions]
\label{ch05-genus2-mixed-matrices}
Let $\sigma(a)=a^3$ and $\tau=\sigma^{-1}$, and use column vectors.
For a hyperelliptic curve $y^2=f(x)$, write
$f^{(p-1)/2}=\sum c_mx^m$. The Cartier--Manin matrix in the basis
$x^{j-1}dx/y$ has entries $c_{pi-j}^{1/p}$
\cite[\S3.1]{MixedAchterHowe2018}. In this example,
\[
 M=\begin{pmatrix}c_2&c_1\\c_5&c_4\end{pmatrix}
   =\begin{pmatrix}0&0\\0&2\end{pmatrix},\qquad
 [\mathcal C\omega]=M[\omega]^\tau.
\]
In the Serre-dual basis of $H^1(C,\mathcal O_C)$, Frobenius acts by
\[
 [F\eta]=H[\eta]^\sigma,\qquad
 H=(M^\sigma)^{\mathsf T}=M
\]
\cite[\S2.4, equation (2.2)]{MixedAchterHowe2018}. Every positive
twisted iterate has rank one. The equality of the two coefficient
matrices is particular to this diagonal prime-field example; the
operators have opposite semilinearity. The zero Cartier line is the
pullback from $F$, and the invertible Cartier line is the pullback from
$E$.
\end{remark}

%% file: chapters/ch05_cyclic_displays_derivatives.tex
\section[Cyclic displays and derivatives]{Cyclic displays, integral derivatives and Poincar\'e coefficients}
\label{sec:ch05-cyclic-displays}

All coordinate slopes in this section refer to the specified Teichm\"uller
coordinates and to invariant derivations normalized by their tangent vectors.
We write $v_p(p)=1$, set $v_p(0)=+\infty$, and give a formal series the
infimum of the valuations of its coefficients.  An inequality for a formal
series is always coefficientwise.  The notation $s_p(n)$ denotes the sum
of the base-$p$ digits of the nonnegative integer $n$.

\subsection{The integral model and the meaning of completion}
\label{subsec:ch05-model}

Let $p$ be any prime, let $k$ be a perfect field of characteristic $p$,
and put $R=W(k)$ and $K=R[1/p]$.  Fix $h\geq2$, put $q=p^h$, and let
$A$ be a nonempty proper subset of $\mathbb Z/h\mathbb Z$.  All vertex
subscripts are cyclic.  Set
\[
 m=|A|,\qquad \ell=h-m,\qquad a_i=1_A(i),\qquad
 \mathcal W=W(R),\qquad I=V\mathcal W=\ker(w_0).
\]
Here $w_n$ is the $n$th Witt ghost component, and $F$ and $V$ on Witt
vectors have their usual meaning.  Choose arbitrary $u_i\in\mathcal W^\times$.
The word ``unit'' below permits all these Witt units; it does not restrict
them to Teichm\"uller representatives.

\begin{proposition}[The cyclic integral group and its dual]
\label{prop:ch05-cyclic-model}

Put
\[
 P=\bigoplus_{i\bmod h}\mathcal W e_i,\qquad
 T=\bigoplus_{i\in A}\mathcal W e_i,\qquad
 L=\bigoplus_{i\notin A}\mathcal W e_i,\qquad Q=L\oplus IT.
\]
The rules
\begin{equation}
\label{eq:ch05-display-arrows}
 Fe_i=u_i p^{1-a_i}e_{i+1},\qquad
 F_1e_i=u_i e_{i+1}\ (i\notin A),\qquad
 F_1(V(\xi)e_i)=\xi Fe_i\ (i\in A)
\end{equation}
define a nilpotent display.  Its associated group $H_{A,u}$ is a connected
formal $p$-divisible group of height $h$ and dimension $m$ over $R$.
Its actual Cartier dual is $H_{A^c,u^{-1}}$, with forward arrows
\begin{equation}
\label{eq:ch05-dual-arrows}
 Fe_i^*=u_i^{-1}p^{a_i}e_{i+1}^*,\qquad
 F_1e_i^*=u_i^{-1}e_{i+1}^*\ (i\in A).
\end{equation}
In particular the reciprocal unit belongs to the same starting vertex.
Both groups are connected.  The section
\begin{equation}
\label{eq:ch05-teich-section}
 (X_i)_{i\in A}\longmapsto\sum_{i\in A}[X_i]e_i
\end{equation}
gives integral formal coordinates on $H_{A,u}$.
\end{proposition}

\begin{proof}
The Witt identity $F(V\xi)=p\xi$ gives compatibility of
\eqref{eq:ch05-display-arrows} with Frobenius semilinearity.  On $L$ we
have $F=pF_1$.  The normal map $F|_T+F_1|_L$ has a cyclic monomial
matrix with unit entries, so is invertible.  Modulo $p$, the inverse
normal matrix restricted to $L$ follows the cyclic arrows until it
meets $A$; its $L$-part is therefore nilpotent.  These are precisely
the normal-decomposition and nilpotence conditions in
\cite[pp.~129--131]{ZinkDisplay2002}.  Applying Theorems~5 and~81 of
that paper over every $R/p^n$ gives the formal $p$-divisible group,
of height $\operatorname{rank}_{\mathcal W}P=h$, with tangent module
$P/Q$ of rank $m$.  Zink's Corollary~86, p.~208, gives compatibility
with base change.  The inverse-limit passage to $R$ is supplied by
\cite[Lemma~2.15, p.~2221]{TomeACh04Lau2014Relations}.

Pair $e_i$ with $e_j^*$ by $\delta_{ij}$.  Formula
\eqref{eq:ch05-dual-arrows} gives, on basis vectors,
\[
 \langle Fe_i,Fe_j^*\rangle=pF\langle e_i,e_j^*\rangle.
\]
The identities with one $F_1$ follow from the same computation and
$F_1(V\xi x)=\xi Fx$.  The dual tangent summand is indexed by $A^c$.
This is the perfect dual display pairing of
\cite[Definition~19 and (22), pp.~143--144]{ZinkDisplay2002}.
The complementary display is nilpotent by the same cyclic-path
argument, since $A^c$ is nonempty.  Zink's biextension construction
(216)--(218), pp.~238--239, and Proposition~121 and Theorem~122,
pp.~241--247, identify its group with the Cartier dual.  Equivalently,
one may check the resulting morphism on the special fiber by
Dieudonn\'e duality and then on each finite flat $p$-power torsion
group by Nakayama.  The all-prime display comparison and duality are
also given by \cite[Corollaries~5.5--5.6, p.~2244]{TomeACh04Lau2014Relations}.

The formal group in Zink's Theorem~81 is formally smooth.  The section
\eqref{eq:ch05-teich-section} induces the identity on its tangent
module.  A formal map with invertible linear term has an inverse over
the base ring: recursively solve its homogeneous terms, using the
inverse linear matrix at every degree.  Thus this section supplies
integral coordinates.

These arguments include $p=2$.  The construction here uses the ordinary
Witt display over $R/p^n$.  The hypothesis $2R=0$ in the introduction
of \cite[pp.~241--242]{LauDisplayDuality2009} prevents using its
Theorem~3.4 alone for a mixed-characteristic $2$-adic base.  The later
comparison in \cite[pp.~2257--2259]{TomeACh04Lau2014Relations} explicitly
accounts for the modified differential $u_0F_1-1$; we use its
comparison, without replacing that differential by $F_1-1$.
\end{proof}

\begin{definition}[Canonical formal completion]
\label{def:ch05-completion}
The completed integral quotient in this section means the formal
completion furnished by Zink's display construction.  More explicitly,
for a nilpotent augmentation algebra $N$ over $R/p^n$, take
\[
 \operatorname{coker}\left(
 \widehat Q_N\xrightarrow{F_1-1}\widehat P_N\right).
\]
\[
 \begin{aligned}
 \widehat P_N&=\widehat W(N)\otimes_{\mathcal W}P,\\
 \widehat Q_N&=(\widehat W(N)\otimes L)
                   \oplus(V\widehat W(N)\otimes T).
 \end{aligned}
\]
Here $\widehat W(N)$ is the group of Witt vectors with finitely many
nonzero components, as in Zink's construction over a base on which
$p$ is nilpotent.  Pass compatibly to the limit in $n$ and in the
augmentation-degree truncations.  This is the completion of the
formal group of \cite[Theorem~81 and (145)--(157), pp.~204--208]{ZinkDisplay2002}.
All convergence statements below refer to these $p$-adic and formal
augmentation limits.
\end{definition}

\subsection{Path logarithms and weighted inverses}
\label{subsec:ch05-paths}

For $v\geq0$ define
\[
 N_i(v)=\sum_{t=0}^{v-1}a_{i+t},\qquad
 U_i(v)=\prod_{t=0}^{v-1}w_{v-1-t}(u_{i+t}),
\]
with empty sum zero and empty product one.  All the factors in $U_i(v)$
are units: modulo $p$, $w_n(u_i)$ equals $w_0(u_i)^{p^n}$.

\begin{lemma}[The exact path logarithm]
\label{lem:ch05-path-log}

The tangent-normalized logarithm $L_A$ in the coordinates
\eqref{eq:ch05-teich-section} is
\begin{equation}
\label{eq:ch05-path-log}
 (L_A)_j(X)=
 \sum_{\substack{i\in A,\ v\geq0\\i+v=j}}
       U_i(v)p^{-N_i(v)}X_i^{p^v},\qquad j\in A.
\end{equation}
If every $u_i=1$, let $\operatorname{prev}(j)$ be the preceding selected
vertex and $d_j$ its positive gap to $j$.  When $A$ is a singleton
this gap is $h$.  Then
\begin{equation}
\label{eq:ch05-constant-log}
 L_A=\sum_{n\geq0}p^{-n}M^{\circ n},\qquad
 M_j(X)=X_{\operatorname{prev}(j)}^{p^{d_j}}.
\end{equation}
The path sums converge in the completion of
Definition~\ref{def:ch05-completion}.
\end{lemma}

\begin{proof}
Use ordinary rational ghost coordinates $z_{i,n}$.  The extension of
$F_1$ to the ghost module, killing vectors supported in ghost level
zero, is
\begin{equation}
\label{eq:ch05-ghost-operator}
 (\mathcal Fz)_{i+1,n}=w_n(u_i)p^{-a_i}z_{i,n+1}.
\end{equation}
Indeed this follows from $w_n(F\xi)=w_{n+1}(\xi)$ and
$w_{n+1}(V\xi)=p w_n(\xi)$.  In the quotient by $F_1-1$, eliminating
a ghost at level $v$ along its $v$ arrows multiplies it by
$U_i(v)p^{-N_i(v)}$.  The level-zero summand on $L$ is killed, and
the level-zero summand on $T$ remains.  The Teichm\"uller vector
$[X_i]e_i$ has $n$th ghost $X_i^{p^n}e_i$.  This proves
\eqref{eq:ch05-path-log}.  It is the logarithm of the integral group:
the elimination is the ghost description of the exponential
construction (153)--(157) in \cite[pp.~206--208]{ZinkDisplay2002}.
Its linear term is the identity.  Grouping paths by the number of
selected vertices traversed proves \eqref{eq:ch05-constant-log}.
The factors $p^{-n}$ in that formula are outside the composition
powers of $M$.

Here is a direct convergence check, including arbitrary Witt vectors
in the completed presentations.  It suffices to work first in the
$p$-torsion-free universal algebra with a nilpotent augmentation ideal
$N$ satisfying $N^D=0$.  If $D\geq2$, put
$C=\lfloor\log_p(D-1)\rfloor$.  For a Witt vector with components
$b_0,b_1,\ldots\in N$ its divided ghost is
\[
 \frac{w_n(b)}{p^n}
 =\sum_{r=0}^{\min(n,C)}\frac{b_{n-r}^{p^r}}{p^r}.
\]
Consequently its coefficients have valuation at least $-C$, uniformly
in $n$.  In these divided ghosts, \eqref{eq:ch05-ghost-operator}
multiplies an arrow by $w_n(u_i)p^{1-a_i}$.  Every full cycle therefore
contributes $p^{\ell}$ times a unit.  Since $\ell>0$, its path sums
and telescoping boundary terms converge $p$-adically, the latter to
zero, on every fixed augmentation truncation.  The same proof for
the dual uses $m>0$.  On a Teichm\"uller section the ghost powers
also vanish when their degrees reach $D$.  Thus the identities are
compatible with both limits in Definition~\ref{def:ch05-completion}.
For $D=1$ there is no augmentation part.  Reduction of the universal
identities gives the stated interpretation on all the test algebras.
\end{proof}

\begin{remark}[Constant arrows]
\label{rem:ch05-functional-equation}
For $u_i=1$ the law determined by \eqref{eq:ch05-constant-log} is over
$\mathbb Z_p$, already by Proposition~\ref{prop:ch05-cyclic-model}
with $k=\mathbb F_p$.  It also follows directly from
\cite[Functional Equation Lemma~2.3, (2.4)--(2.6), p.~74]{Ch5Hazewinkel1979}.
In that lemma take $B=\mathbb Z_p$, its fraction field, the ideal
$pB$, Frobenius lift the identity, and its parameter equal to $p$.
For each gap $v$ use the matrix having entry $1/p$ in position
$(j,\operatorname{prev}(j))$ when $d_j=v$ and zero otherwise.
The required matrices become integral after multiplication by $p$,
and the functional equation is exactly
\eqref{eq:ch05-constant-log}.
\end{remark}

Put $[t]_h\in\{0,\ldots,h-1\}$ for the representative of a cyclic
residue.  For every vertex set
\begin{equation}
\label{eq:ch05-weights}
 s=\frac1{p-1},\qquad
 r_i=\frac{\sum_{a\in A}p^{[i-a]_h}}{q-1},\qquad c_i=s-r_i.
\end{equation}
Then $0<r_i,c_i<s\leq1$ and
\begin{equation}
\label{eq:ch05-weight-recurrence}
 r_{i+1}=pr_i-a_{i+1}.
\end{equation}
For a formal series $f=\sum_\nu f_\nu X^\nu$, its weight at a vector
$\mathbf r$ is
$\nu_{\mathbf r}(f)=\inf_\nu(v_p(f_\nu)+\sum_i r_i\nu_i)$.

\begin{lemma}[Weighted logarithms and inverse logarithms]
\label{lem:ch05-weighted-inverse}

In a valued extension containing scalars $\alpha_i$ with
$v_p(\alpha_i)=r_i$, both
\[
 \widetilde L_j(Z)=\alpha_j^{-1}(L_A)_j((\alpha_iZ_i)_i)
 \quad\hbox{and}\quad
 \widetilde E_j(Z)=\alpha_j^{-1}E_j((\alpha_iZ_i)_i),\qquad E=L_A^{-1},
\]
have integral coefficients.  Their reductions are
\begin{equation}
\label{eq:ch05-reduced-inverse}
 \overline{\widetilde L}=\operatorname{id}+M_\eta,
 \qquad
 (M_\eta)_j=\eta_jZ_{\operatorname{prev}(j)}^{p^{d_j}},
 \qquad
 \overline{\widetilde E}=\sum_{n\geq0}(-1)^nM_\eta^{\circ n},
 \qquad \eta_j\ne0.
\end{equation}
The inverse series converges formally in the augmentation degree.
The integrality assertions hold with every $r_i$ replaced by $br_i$
for every real $b\geq1$, whenever scalars of those valuations are
present.  Equivalently, the corresponding weighted coefficient
inequalities hold for every such real weight.  In particular
$\nu_{\mathbf r}(E_j)\geq r_j$.

For $A=\{0\}$ put $\rho=1/(q-1)$.  Its logarithm reduces after scaling
to $Z+\eta Z^q$.  For the complementary type $A=\{1,\ldots,d\}$,
where $d=h-1$, its weights are $r_i=s-p^i\rho$, and
\[
 (M_\eta)_1=\eta_d Z_d^{p^2},\qquad
 (M_\eta)_i=\eta_{i-1}Z_{i-1}^{p}\quad(2\leq i\leq d).
\]
The labels on the nonzero constants in this last display are chosen
by the starting arrow.
\end{lemma}

\begin{proof}
For a path of length $v>0$ between selected endpoints $i$ and $j=i+v$,
iteration of \eqref{eq:ch05-weight-recurrence} gives
\[
 p^v r_i-r_j=\sum_{t=1}^{v}a_{i+t}p^{v-t}\geq N_i(v).
\]
The counts in positions $0,\ldots,v-1$ and $1,\ldots,v$ agree because
both endpoints are selected.  Equality holds exactly when $j$ is
the next selected vertex.  If at least two selected vertices occur,
the excess is at least $p-1$.  Apply this inequality to each coefficient
of \eqref{eq:ch05-path-log}.  It proves integrality and exactly the
first reduction in \eqref{eq:ch05-reduced-inverse}.

A formal map with identity linear term over any ring has an integral
formal inverse, by recursive inversion.  Over the residue field
$M_\eta$ is additive and raises degree.  Hence the geometric series
in \eqref{eq:ch05-reduced-inverse} composes with
$\operatorname{id}+M_\eta$ to the identity.  This proves the inverse
formula, including at $p=2$.  For scaled weights $br_i$ the coefficient
valuation is at least
$-N_i(v)+b(p^v r_i-r_j)\geq0$; the same inverse argument applies.
The singleton and complement formulas follow directly from
\eqref{eq:ch05-weights} and their gaps.  Convergence on the specified
completed quotient is the convergence established in
Lemma~\ref{lem:ch05-path-log}; no pointwise assertion at the boundary
of a rigid analytic disc is needed.
\end{proof}

\subsection{Invariant derivatives and propagation}
\label{subsec:ch05-derivatives}

Let $D_i$ be the invariant derivation on $H_{A,u}$ with tangent vector
$\partial/\partial X_i$, for $i\in A$.  The integral group law makes
these derivations integral, and commutativity of the group makes
them commute.  Define the integral translation operators $\Delta_\nu$ by
\[
 f(H_{A,u}(X,Z))=\sum_\nu\Delta_\nu f(X)Z^\nu.
\]
These operators commute with every $D_i$.  Translation in additive
logarithm coordinates gives
\begin{equation}
\label{eq:ch05-translation}
 \left(\prod_iD_i^{n_i}\right)f(X)
 =\left(\prod_i n_i!\right)
 [t^{\mathbf n}]f\bigl(H_{A,u}(X,E(t))\bigr).
\end{equation}
The factorial valuation is
\begin{equation}
\label{eq:ch05-legendre}
 v_p(n!)=\sum_{v\geq1}\left\lfloor\frac n{p^v}\right\rfloor
        =sn-s\,s_p(n).
\end{equation}
The first equality counts, for each $v$, the factors of $n!$ divisible
by $p^v$; summing the base-$p$ expansion gives the second.

\begin{lemma}[Mixed digit sums and the integral floor]
\label{lem:ch05-floor}

For integral $f$ and nonnegative $n_i$,
\begin{equation}
\label{eq:ch05-mixed-digit}
 v_p\left(\prod_iD_i^{n_i}f\right)
 \geq\max\left\{0,\sum_i c_i n_i-s\sum_i s_p(n_i)\right\}.
\end{equation}
For $i\in A$ put
\begin{equation}
\label{eq:ch05-floor-definition}
 E_i(n)=\sum_{\substack{v\geq1\\i+v\notin A}}
                   \left\lfloor\frac n{p^v}\right\rfloor.
\end{equation}
Then $D_i^n(R[[X]])\subset p^{E_i(n)}R[[X]]$ for every $n\geq0$.
\end{lemma}

\begin{proof}
The coefficients in $X$ of $f(H_{A,u}(X,Z))$ are integral series in
$Z$.  Substitute the integral scaled inverse from
Lemma~\ref{lem:ch05-weighted-inverse}, then apply
\eqref{eq:ch05-translation} and \eqref{eq:ch05-legendre}.
This gives the second entry of the maximum in
\eqref{eq:ch05-mixed-digit}; integrality of the derivations gives zero.

The complementary sum in \eqref{eq:ch05-weights} also gives
\[
 c_i=\sum_{\substack{v\geq1\\i+v\notin A}}p^{-v}.
\]
For $n=p^b$ write
$c_i p^b=E_i(p^b)+T_b$.  Both selected and unselected vertices recur,
so the tail satisfies $0<T_b<s\leq1$.  Formula
\eqref{eq:ch05-mixed-digit} therefore bounds the integral valuation
of $D_i^{p^b}f$ by $E_i(p^b)+T_b-s>E_i(p^b)-1$.
Rounding up proves the desired floor at $p^b$.
For $n=\sum_b n_b p^b$, compose the operators
$D_i^{p^b}$ with multiplicities $n_b$.  Their divisibilities add, and
expanding each floor in base $p$ gives
$\sum_b n_bE_i(p^b)=E_i(n)$.  This proves the assertion for all $n$.
\end{proof}

\begin{lemma}[The first selected gap]
\label{lem:ch05-gap-jet}
Let $g$ be the positive gap from a selected vertex $i$ to the next
selected vertex $j$, and put $N=p^g$ and
$e=v_p(N!)-1=p+\cdots+p^{g-1}$.  Then
\begin{equation}
\label{eq:ch05-first-gap-jet}
 E(te_i)=te_i-\frac{U_i(g)}p t^N e_j+O(t^{N+1}).
\end{equation}
For $0\leq n<N$, $D_i^n/n!$ is an integral operator, and
\begin{equation}
\label{eq:ch05-gap-operator}
 D_i^N=p^e b_iD_j+p^{e+1}\mathcal R_i,
 \qquad b_i\in R^\times,
\end{equation}
where $\mathcal R_i$ is an integral continuous finite-order
differential operator commuting with every invariant derivation.
\end{lemma}

\begin{proof}
On the $i$th input axis, \eqref{eq:ch05-path-log} has no nonlinear
term of degree less than $p^g$ and its first term is
$U_i(g)t^{p^g}e_j/p$.  Solving for the inverse gives
\eqref{eq:ch05-first-gap-jet}.  Substitute that jet into the
translation expansion.  For $n<N$ it gives
$D_i^n/n!=\Delta_{ne_i}$.  At degree $N$ it gives the exact identity
\[
 \frac{D_i^N}{N!}=\Delta_{Ne_i}-\frac{U_i(g)}pD_j.
\]
Write $N!=p^{e+1}\varepsilon$ with
$\varepsilon\in\mathbb Z_p^\times$.  Then
$b_i=-\varepsilon U_i(g)$ and
$\mathcal R_i=\varepsilon\Delta_{Ne_i}$ prove
\eqref{eq:ch05-gap-operator}.  Translation operators commute with
invariant derivations.  Their finite differential order, with
integral coefficient functions, also proves the claimed continuity.
\end{proof}

\begin{lemma}[Exact tangent coefficients]
\label{lem:ch05-sharp-coefficients}
For every $i\in A$ and $t\geq0$,
\begin{equation}
\label{eq:ch05-sharp-slope}
 v_p\bigl((D_i^{q^t}X_i)(0)\bigr)=c_i(q^t-1).
\end{equation}
If $g_a$ is the positive forward selected gap from $a\in A$, the
single monomial
\begin{equation}
\label{eq:ch05-sharp-monomial}
 f_A=\prod_{a\in A}X_a^{p^{g_a}-1}
\end{equation}
satisfies, for every $i\in A$,
\begin{equation}
\label{eq:ch05-sharp-loss}
 v_p\bigl((D_i^{q-1}f_A)(0)\bigr)=c_i(q-1)-\ell.
\end{equation}
\end{lemma}

\begin{proof}
In the reduction \eqref{eq:ch05-reduced-inverse}, there is exactly one
path from input $i$ back to output $i$ for each whole number of
cycles.  Its coefficient is nonzero, even when the arrow units are
not Frobenius-fixed.  Hence
\[
 v_p([t^{q^t}]E_i(te_i))=-r_i(q^t-1).
\]
Equation \eqref{eq:ch05-translation} at $X=0$, followed by
\eqref{eq:ch05-legendre}, gives \eqref{eq:ch05-sharp-slope}.

For each selected $a$ let $d_a=[a-i]_h$.  The reduced component
$\widetilde E_a(te_i)$ first has degree $p^{d_a}$ with nonzero
coefficient.  The next possible degrees are $p^{d_a}q^t$.
Following the selected vertices once around the cycle gives
\[
 \sum_{a\in A}(p^{g_a}-1)p^{d_a}=q-1.
\]
The coefficient of degree $q-1$ in the reduced scaled
$f_A(E(te_i))$ is therefore the product of the first coefficients,
and is nonzero.  Along a selected gap,
$p^{g_a}r_a-r_{\operatorname{next}(a)}=1$, so summing gives
$\sum_a(p^{g_a}-1)r_a=m$.  Consequently
\[
 v_p([t^{q-1}]f_A(E(te_i)))=m-r_i(q-1).
\]
Since $s_p(q-1)=h(p-1)$, multiplication by $(q-1)!$ gives
\eqref{eq:ch05-sharp-loss}.
\end{proof}

\begin{proposition}[Full-cycle strict propagation]
\label{prop:ch05-propagation}

For each selected $i$ put
\[
 C_i=E_i(q)=c_i(q-1)\in\mathbb Z_{>0}.
\]
There are an actual scalar $b_i\in R^\times$ and an integral continuous
finite-order differential operator $\mathcal R_i$, commuting with
every invariant derivation, such that
\begin{equation}
\label{eq:ch05-full-cycle-operator}
 D_i^q=p^{C_i}b_iD_i+p^{C_i+1}\mathcal R_i.
\end{equation}
\end{proposition}

\begin{proof}
The identity for $C_i$ follows by grouping the periodic expansion of
$c_i$ into blocks of length $h$; the distance $h$ is selected.
The floor lemma makes $\Delta=p^{-C_i}D_i^q$ integral.  For
$0<k<q$, write $t=v_p(k)<h$.  Then
\[
 v_p\binom qk=h-t,
 \qquad
 E_i(q)-E_i(k)-E_i(q-k)
   =\#\{v:t<v\leq h,\ i+v\notin A\}.
\]
The second equality follows because the sum of the two floors is
$q/p^v$ when $p^v\mid k$ and $q/p^v-1$ otherwise.  Since $i+h=i$
is selected, their difference gives
\[
 v_p\binom qk+E_i(k)+E_i(q-k)-C_i\geq1.
\]
The Leibniz expansion thus makes $\Delta\bmod p$ a derivation.
It is translation invariant and is determined by its tangent vector.

After a faithfully flat unramified extension containing $\mathbb F_q$,
the maps $e_a\mapsto[\zeta^{p^a}]e_a$, for
$\zeta\in\mu_{q-1}$, preserve the display, including its arbitrary
unit arrows.  Equivariance implies that a coefficient of
$E_b(te_i)$ of degree $q$ is zero unless
$qp^i\equiv p^b\pmod{q-1}$.  The numbers $p^b$ are distinct modulo
$q-1$ for $0\leq b<h$, so only $b=i$ is possible.
Lemma~\ref{lem:ch05-sharp-coefficients} shows that
\[
 b_i=p^{-C_i}(D_i^qX_i)(0)
\]
is a unit of $R$.  Thus $\Delta-b_iD_i$ has image in $pR[[X]]$.
Dividing by $p$ defines $\mathcal R_i$ and proves
\eqref{eq:ch05-full-cycle-operator}.  Descent removes the auxiliary
unramified extension.  The displayed polynomial in commuting
invariant derivations has finite differential order, and its
integrality proves the stated continuity.
\end{proof}

\begin{theorem}[Sharp cyclic divisibility]
\label{thm:ch05-cyclic-divisibility}

For every integral series $f$ and $n\geq0$,
\begin{equation}
\label{eq:ch05-cyclic-affine}
 v_p(D_i^nf)\geq
 \max\{E_i(n),\lceil c_i n-\ell\rceil\},\qquad i\in A.
\end{equation}
The mixed digit-sum estimate \eqref{eq:ch05-mixed-digit} also holds.
Moreover the nonnegative integer exponents in the directional
bounds \eqref{eq:ch05-cyclic-affine} add under composition of
different directions.  Every directional slope and the common
affine loss $\ell=h-m$ are sharp, with the witnesses
\eqref{eq:ch05-sharp-slope} and \eqref{eq:ch05-sharp-monomial}--
\eqref{eq:ch05-sharp-loss}.  All assertions hold at every prime.
\end{theorem}

\begin{proof}
The floor bound and the mixed digit-sum bound were proved in
Lemma~\ref{lem:ch05-floor}.  For $0\leq n<q$, the difference
$c_i n-E_i(n)$ is a sum over the $\ell$ unselected distances
$1\leq v<h$ of
\[
 \frac{n}{p^v(1-q^{-1})}-\left\lfloor\frac n{p^v}\right\rfloor.
\]
Each summand is at most one: its fractional part is at most
$1-p^{-v}$ and its remaining term
$n/(p^v(q-1))$ is at most $p^{-v}$.  Hence
$E_i(n)\geq c_i n-\ell$ on this initial range.

For $n\geq q$, multiply \eqref{eq:ch05-full-cycle-operator} by
$D_i^{n-q}$ and induct on $n$.  The main term has valuation at least
\[
 C_i+c_i(n-q+1)-\ell=c_i n-\ell.
\]
The error term, using its commutation and integrality, has valuation
at least
\[
 C_i+1+c_i(n-q)-\ell=c_i n-\ell+(1-c_i)>c_i n-\ell.
\]
Thus the affine estimate propagates strictly, since $c_i<1$.
Combining with the floor proves \eqref{eq:ch05-cyclic-affine}.
Applying the divided integral directional operators successively
adds their integer exponents.  Finally
Lemma~\ref{lem:ch05-sharp-coefficients} proves all the stated
optimality assertions.
\end{proof}

\subsection{The Honda dual and one mixed affine loss}
\label{subsec:ch05-honda}

Let $d=h-1$, let $G_h$ be the one-dimensional formal group with
logarithm $L_0(S)=\sum_{n\geq0}S^{q^n}/p^n$, and define
\[
 M_1(X)=X_d^{p^2},\qquad M_i(X)=X_{i-1}^{p}\ (2\leq i\leq d),
 \qquad L_H=\sum_{n\geq0}p^{-n}M^{\circ n}.
\]
Put $H(X,Y)=L_H^{-1}(L_H(X)+L_H(Y))$ and
$c_i=p^i/(q-1)$ for $1\leq i\leq d$.  This is precisely the
constant-arrow complementary type in the preceding construction.

\begin{theorem}[Honda dual estimates over arbitrary base algebras]
\label{thm:ch05-honda}

The law $H$ has coefficients in $\mathbb Z_p$.  Over
$\mathcal O=W(\mathbb F_q)$ its $p$-divisible group is isomorphic to
the actual Cartier dual of the group of $G_h$.
Let $B$ be any $\mathbb Z_p$-algebra and let
$f\in B[[X_1,\ldots,X_d]]$.  For the invariant derivations with
tangent vectors $\partial/\partial X_i$ one has
\begin{align}
\label{eq:ch05-honda-direction}
 D_i^nf&\in p^{\max\{0,\lceil c_i n-1\rceil\}}B[[X]],\\
\label{eq:ch05-honda-composed}
 \prod_iD_i^{n_i}f&\in
 p^{\sum_i\max\{0,\lceil c_i n_i-1\rceil\}}B[[X]],\\
\label{eq:ch05-honda-digit}
 \prod_iD_i^{n_i}f&\in
 p^{\max\{0,\lceil\sum_i c_i n_i-s\sum_i s_p(n_i)\rceil\}}B[[X]],\\
\label{eq:ch05-honda-mixed-affine}
 \prod_iD_i^{n_i}f&\in
 p^{\max\{0,\lceil\sum_i c_i n_i-1\rceil\}}B[[X]].
\end{align}
Over $\mathbb Z_p$ the slopes and the affine constant are optimal:
\[
 v_p((D_i^{q^t}X_i)(0))=c_i(q^t-1),\qquad
 v_p((D_i^{q-1}f_*)(0))=c_i(q-1)-1,
\]
where one function works for every $i$,
\[
 f_*=\left(\prod_{j<d}X_j^{p-1}\right)X_d^{p^2-1}.
\]
Finally $\sum_{i=1}^d c_i=c_h$, where
$c_h=1/(p-1)-1/(q-1)$.  These assertions include $p=2$.
\end{theorem}

\begin{proof}
Proposition~\ref{prop:ch05-cyclic-model} and
Remark~\ref{rem:ch05-functional-equation} give the integral law and
duality.  Here $A=\{1,\ldots,d\}$ and $\ell=1$, so
Theorem~\ref{thm:ch05-cyclic-divisibility} proves
\eqref{eq:ch05-honda-direction}--\eqref{eq:ch05-honda-digit} over
$\mathbb Z_p$ and gives the stated witnesses.  The last selected gap
is two, while all the other selected gaps are one; hence its monomial
is exactly $f_*$.  The geometric sum gives $\sum_i c_i=c_h$.

For the single mixed loss, introduce integral commuting operators
\[
 T_0=D_d^p/p,\qquad T_i=D_i\ (1\leq i\leq d),\qquad
 w_i=p^i/(q-1)\ (0\leq i\leq d).
\]
The floor bound gives integrality of $T_0$.  The selected-gap
identities in Lemma~\ref{lem:ch05-gap-jet} give
\begin{equation}
\label{eq:ch05-honda-T-recurrence}
 T_i^p=b_iT_{i+1}+pR_i\quad(0\leq i<d),\qquad
 T_d^p=pT_0,
\end{equation}
where $b_i$ are units and the $R_i$ are integral and commute with
every $T_j$.  For $i=0$ the calculation is
$T_0^p=D_d^{p^2}/p^p$, and the gap-two exponent of
Lemma~\ref{lem:ch05-gap-jet} is $e=p$.  Thus this argument also
applies when $d=1$.

We prove by induction on $\sum_i n_i$ that
\[
 T_0^{n_0}\cdots T_d^{n_d}(\mathbb Z_p[[X]])
 \subseteq
 p^{\max\{0,\lceil\sum_iw_i n_i-1\rceil\}}\mathbb Z_p[[X]].
\]
If all $n_i<p$, then
$\sum_iw_i n_i\leq(p-1)\sum_{i=0}^dp^i/(q-1)=1$, so integrality
suffices.  Otherwise choose $n_i\geq p$ and use
\eqref{eq:ch05-honda-T-recurrence}.  In the main replacement with
$i<d$ the weight is preserved because $pw_i=w_{i+1}$.
For $i=d$ the extracted factor $p$ preserves the valuation plus
weight because $pw_d=1+w_0$.  Each replacement lowers the number
of generators.  In an error term with $i<d$, commutation and
integrality of $R_i$, followed by induction, give valuation at least
\[
 1+\left(\sum_jw_jn_j-pw_i\right)-1
 =\sum_jw_jn_j-pw_i>\sum_jw_jn_j-1,
\]
since $pw_i\leq p^d/(q-1)<1$.  The induction is complete.
Set $n_0=0$ to obtain \eqref{eq:ch05-honda-mixed-affine} over
$\mathbb Z_p$.

For completeness, every divisibility assertion just obtained
extends to a possibly nonflat $\mathbb Z_p$-algebra $B$.
Each of the divided operators involved has finite differential
order over $\mathbb Q_p$, and can be written as a finite sum
\[
 T=\sum_{|\alpha|\leq N}a_\alpha(X)\partial^{[\alpha]},
 \qquad
 \partial^{[\alpha]}X^\beta=\binom\beta\alpha X^{\beta-\alpha}.
\]
Its preservation of $\mathbb Z_p[[X]]$ forces every
$a_\alpha(X)$ to be integral.  Indeed, evaluate successively on
$X^\beta$ in increasing total degree: the coefficient of
$\partial^{[\beta]}$ is obtained from $T(X^\beta)$ by subtracting
the already integral lower terms.  Thus each divided operator
exists with integral coefficients before base change.  Its
identity with the relevant power of $p$ times that operator is an
identity of integral differential operators, and remains true over
every $B$.  This proves all four inclusions without assuming
$p$-torsion-freeness of $B$.  The exact valuations are asserted over
$\mathbb Z_p$, as in the statement.
\end{proof}

\begin{remark}[Human antecedents for divisibility]
\label{rem:ch05-human-divisibility}
Katz's Main Theorem~3.11 in
\cite[pp.~672--673]{KatzCartierDuality1981} treats $q=p^2$ with a
trace-zero hypothesis on the function and a separate $2$-adic loss.
The one-dimensional factorial and Lubin--Tate estimates in
\cite[Propositions~3.3--3.5, pp.~529--532]{BannaiKobayashi2016} are
related antecedents.  The standard divided-power algebra is
recorded in \cite[Tags 07GL, 07GM, 07H5]{TomeAPDStacksBasics,TomeAPDStacksFree}.  The arbitrary-type
constants, the coefficientwise propagation and the exact witnesses
used here are supplied by the proofs above; none of these references
is being used as a same-scope citation for them.
\end{remark}

\subsection{The total coordinate slope}
\label{subsec:ch05-total-slope}

\begin{theorem}[Total slope and Cartier duality]
\label{thm:ch05-total-slope}

For every cyclic position define
\[
 \gamma_i(A)=
 \frac{\sum_{j:\,1_A(j)\ne1_A(i)}p^{[i-j]_h}}{q-1},\qquad
 N_t=|A\mathbin{\triangle}(A+t)|,\qquad
 S_h(A)=\sum_i\gamma_i(A).
\]
These are the coordinate derivative slopes of $H_{A,u}$ and of
its actual Cartier dual.  They satisfy
\begin{equation}
\label{eq:ch05-total-identities}
 S_h(A)=\frac{\sum_{t=1}^{h-1}N_tp^t}{q-1},\qquad
 \sum_{i\in A}\gamma_i=
 \sum_{i\notin A}\gamma_i=\frac{S_h(A)}2.
\end{equation}
With $c_2=p/(p^2-1)$ one has
\begin{equation}
\label{eq:ch05-total-bounds}
 S_h(A)\leq\frac{4m(h-m)}h c_2,\qquad
 S_h(A)\leq h c_2.
\end{equation}
For a nonconstant type, equality in either bound holds exactly
when $h$ is even and $A$ consists of alternating residues.
The comparison weights all the local coordinate directions equally.
\end{theorem}

\begin{proof}
For $i\in A$, \eqref{eq:ch05-weights} gives $\gamma_i=c_i$;
for $i\notin A$ it gives the corresponding slope of the
complementary dual.  Counting unequal pairs by their cyclic
difference proves the first identity in
\eqref{eq:ch05-total-identities}.  For each distance $t$, the
number of pairs from $A$ to $A^c$ equals that in the other
direction: both are $m-|A\cap(A+t)|$.  This proves the two half-sums.

Set $x_i=1_A(i)-m/h$.  Then
$\sum_i x_i=0$, $\sum_i x_i^2=m(h-m)/h$, and
\[
 S_h(A)=\frac1{q-1}\sum_{t=1}^{h-1}p^t
                         \sum_i(x_i-x_{i-t})^2.
\]
The Fourier vector of angle $\theta=2\pi k/h$ diagonalizes this
quadratic form.  Summing the geometric series gives its eigenvalue
\begin{align}
\label{eq:ch05-fourier-eigenvalue}
 \lambda(\theta)
 &=2\left(\frac1{p-1}
             -\operatorname{Re}\frac1{pe^{\mathrm i\theta}-1}\right)\notag\\
 &=\frac{2p(p+1)(1-\cos\theta)}
          {(p-1)(p^2+1-2p\cos\theta)}.
\end{align}
This is the elementary circulant diagonalization described in
\cite[\S3.1, (3.5)--(3.13), pp.~186--188, and Theorem~7, p.~188]{GrayCirculants2006}.
As a function of $1-\cos\theta$, the last expression is strictly
increasing.  Its maximum is
$\lambda(\pi)=4p/(p^2-1)=4c_2$.  Parseval therefore gives
\[
 S_h(A)\leq4c_2\frac{m(h-m)}h\leq h c_2.
\]
For a nonconstant type, equality in the first step forces every
nonzero Fourier component of $x$ to have angle $\pi$.  Thus $h$ is
even and $x_i=C(-1)^i$.  Because $1_A$ takes both values zero and
one, its mean must be $1/2$ and $C=\pm1/2$.  These are exactly
the alternating subsets, and they give equality in both bounds.
Equality in the final bound forces equality in both steps.  In
particular a balanced nonalternating subset still gives strict
inequality for $S_h(A)$.
\end{proof}

\subsection{An integral Poincar\'e frame and its logarithmic splitting}
\label{subsec:ch05-poincare-frame}

For the rest of the section use the singleton $A=\{0\}$ and its
complementary dual.  Write $G=H_{\{0\},u}$ and
$H=H_{\{1,\ldots,d\},u^{-1}}$, where $d=h-1$, and assume
$k\supseteq\mathbb F_q$.  Use coordinates $S$ on $G$ and
$Y_1,\ldots,Y_d$ on $H$.  Their logarithms are denoted by $L_0,L_H$
and their inverse logarithms by $E_0,E_H$.  Put
\[
 \rho=\frac1{q-1},\qquad s=\frac1{p-1},\qquad
 r_i=s-p^i\rho\quad(1\leq i\leq d).
\]
The primitive biextension is the evaluation biextension of the
perfect pairing $\langle e_i,e_j^*\rangle=\delta_{ij}$, with no
additional scalar multiple of that pairing.

\begin{proposition}[The frame and the invariant splitting]
\label{prop:ch05-poincare-frame}

The primitive Poincar\'e biextension on $G\times H$ has an integral
frame which is one on both axes and invariant under
\begin{equation}
\label{eq:ch05-torus}
 (S,Y_1,\ldots,Y_d)\longmapsto
 (\zeta S,\zeta^{-p}Y_1,\ldots,\zeta^{-p^d}Y_d),
 \qquad\zeta\in\mu_{q-1}.
\end{equation}
In each such specified frame there is a unique compatible invariant
rational logarithmic splitting.  Here compatibility means that its
exponential is a bilinear section for the two biextension laws.
\end{proposition}

\begin{proof}
On the display and its dual, the actions
$e_i\mapsto[\zeta^{p^i}]e_i$ and
$e_i^*\mapsto[\zeta^{-p^i}]e_i^*$ preserve every arrow and the
pairing.  They induce \eqref{eq:ch05-torus} in the Teichm\"uller
coordinates.  Zink's construction
\cite[(216)--(218), pp.~238--239]{ZinkDisplay2002} presents the
biextension as a quotient of a trivial torsor on the two Witt-module
presentations.  Pull its scalar-one section back by their
Teichm\"uller sections.  This gives an integral frame; bilinearity
makes it one on the axes, and the displayed actions make it invariant.

We construct its rational splitting explicitly below.  Uniqueness
can already be seen in additive coordinates $x=L_0(S)$ and
$y_i=(L_H)_i(Y)$.  The difference of two compatible logarithmic
splittings is additive in each argument over the characteristic-zero
field $K$, hence is a bilinear polynomial $\sum_i b_i x y_i$.
Indeed additivity of a characteristic-zero power series eliminates
all homogeneous degrees other than one, in each group of variables.
Invariance under \eqref{eq:ch05-torus} forces
$b_i\zeta^{1-p^i}=b_i$ for all $\zeta$.  Since
$1-p^i\not\equiv0\pmod{q-1}$ for $1\leq i<h$, every $b_i=0$.
The construction and descent in the next lemma prove existence.
\end{proof}

\begin{lemma}[The primitive ghost splitting, with sign fixed]
\label{lem:ch05-primitive-splitting}
For the scalar-one Teichm\"uller frame in the preceding proposition,
use Zink's convention
\begin{equation}
\label{eq:ch05-hex-sign}
 \log\operatorname{hex}(z)=-\sum_{n\geq0}\frac{w_n(z)}{p^n}.
\end{equation}
Its logarithmic splitting in integral coordinates is
\begin{equation}
\label{eq:ch05-primitive-formula}
 b(S,Y)=L_0(S)\Psi(Y)
 -\sum_{i=1}^d\sum_{\ell,n\geq0}
       A_{i,\ell,n}
       \frac{S^{p^{n+\ell h+i}}Y_i^{p^n}}{p^{n+\ell+1}},
\end{equation}
where
\begin{equation}
\label{eq:ch05-primitive-factors}
 L_0(S)=\sum_{b\geq0}U_b\frac{S^{q^b}}{p^b},\qquad
 \Psi(Y)=\sum_{i=1}^d\sum_{\ell\geq0}
 B_{i,\ell}\frac{Y_i^{p^{h-i+\ell h}}}{p^{h-i+d\ell}}.
\end{equation}
All displayed $A_{i,\ell,n},B_{i,\ell},U_b$ are units of $R$,
$U_0=1$, and $B_{d,0}=w_0(u_d)^{-1}$.  In additive coordinates put
\begin{equation}
\label{eq:ch05-beta-definition}
 \beta(x,\mathbf y)=b(E_0(x),E_H(\mathbf y)).
\end{equation}
\end{lemma}

\begin{proof}
Let $\mathcal F,\mathcal F'$ be the ordinary ghost operators
\eqref{eq:ch05-ghost-operator} for the singleton and its dual.
On the rational ghost presentations set
\[
 \begin{gathered}
 \mathcal H(z,z')=\sum_{n\geq0}p^{-n}\langle z_n,z_n'\rangle,\\
 g(z)=\left(\sum_{r\geq0}\mathcal F^r z\right)_0,
 \qquad
 g'(z')=\left(\sum_{r\geq0}(\mathcal F')^r z'\right)_0.
 \end{gathered}
\]
These series converge on the nilpotent augmentation truncations
of Definition~\ref{def:ch05-completion}.  To check this directly,
the divided-ghost bound in Lemma~\ref{lem:ch05-path-log} gives
$v_p(z_n)\geq n-C$ and the analogous bound for $z_n'$.
Each full cycle of the divided operator adds respectively $d$ or
$1$ to the valuation.  Thus the pairing sum has terms tending to
zero with $n$, and the double sums below have terms tending to zero
also with the path length.  On the Teichm\"uller sections their
degrees tend to infinity as well.

Reciprocity of the arrows gives the exact identity
\begin{equation}
\label{eq:ch05-ghost-pairing}
 \mathcal H(\mathcal Fz,\mathcal F'z')
   =\mathcal H(z,z')-\langle z_0,z_0'\rangle.
\end{equation}
Indeed each product of the two arrow factors is $p^{-1}$, and
shifting the summation index removes exactly level zero.
Let $T$ be the singleton tangent summand and let $L'=T^*$ be
the dual normal summand.  Define
\begin{equation}
\label{eq:ch05-theta}
 \Theta(z,z')=-\sum_{r\geq1}\mathcal H(\mathcal F^r z,z')
       +\langle\operatorname{pr}_Tg(z),
                    \operatorname{pr}_{L'}g'(z')\rangle.
\end{equation}
For relation vectors $z\in Q$ and $z'\in Q'$ it satisfies
\begin{equation}
\label{eq:ch05-theta-relations}
 \begin{split}
 \Theta((\mathcal F-1)z,y)&=\mathcal H(\mathcal Fz,y),\\
 \Theta(x,(\mathcal F'-1)z')&=-\mathcal H(x,z').
 \end{split}
\end{equation}
For the first equality the path sum telescopes and
$\operatorname{pr}_Tz_0=0$.  For the second, use
\eqref{eq:ch05-ghost-pairing} to telescope the path sum.  Its result
is $-\mathcal H(x,z')+\langle g(x),z_0'\rangle$; the change in the
last term of \eqref{eq:ch05-theta} is
$-\langle\operatorname{pr}_Tg(x),z_0'\rangle$.  These cancel
because $z_0'\in L'$.

It remains to specify which scalar has these variations.  Zink's
formula \eqref{eq:ch05-hex-sign} is (196), p.~232, and (211),
p.~236, of \cite{ZinkDisplay2002}.  The two relation multipliers
in the biextension presentation have logarithms
$-\mathcal H(\mathcal Fz,y)$ and $+\mathcal H(x,z')$.
In the quotient relation of Proposition~106, p.~226, a lift change
adds that multiplier to the frame scalar.  A descended section
therefore has the opposite scalar variation.  Equations
\eqref{eq:ch05-theta-relations} show that its logarithm is
$b=\Theta$ in convention \eqref{eq:ch05-hex-sign}.  More generally,
if $\log\operatorname{hex}=\varepsilon\mathcal H$, the descended
splitting is $b=-\varepsilon\Theta$.  The inverse sign between a
frame multiplier and a splitting scalar is part of the convention.
Bilinearity of \eqref{eq:ch05-theta} on the presentations proves
compatibility with both biextension laws.  Pairing invariance proves
its torus invariance, so this is the splitting of
Proposition~\ref{prop:ch05-poincare-frame}.

Finally evaluate on the Teichm\"uller sections.  To make the unit
coefficients completely explicit, put
\[
 \Pi_i(r;n)=\prod_{t=0}^{r-1}w_{n+r-1-t}(u_{i+t}),\qquad
 \Pi_i^\vee(r;n)=\prod_{t=0}^{r-1}w_{n+r-1-t}(u_{i+t}^{-1}).
\]
Every factor is a unit.  A path from $0$ to $i$ has length
$i+\ell h$ and crosses the selected singleton $\ell+1$ times.
The $n$th term of the ghost pairing contributes the additional
denominator $p^n$.  Thus the negative path sum in
\eqref{eq:ch05-theta} gives the second term of
\eqref{eq:ch05-primitive-formula}, with
$A_{i,\ell,n}=\Pi_0(i+\ell h;n)$.
The positive product in \eqref{eq:ch05-theta} gives
\eqref{eq:ch05-primitive-factors}, with
\[
 U_b=\Pi_0(bh;0),\qquad
 B_{i,\ell}=\Pi_i^\vee(h-i+\ell h;0).
\]
The dual path crosses $h-i+d\ell$ selected vertices.  In particular
$B_{d,0}=w_0(u_d)^{-1}$.  This proves the complete formula for
arbitrary Witt-unit arrows.
\end{proof}

\subsection{Nonunit scalar exponents and exact coefficients}
\label{subsec:ch05-nonunit}

For a one-variable series $F(t)=\sum_n f_nt^n$ set
$\nu_w(F)=\inf_n(v_p(f_n)+wn)$.  This definition concerns weighted
coefficient valuations, including $\nu_w(F)=-\infty$.

\begin{theorem}[A scalar exponent divisible by $p$]
\label{thm:ch05-poincare-nonunit}

Assume $p$ is odd and $h\geq3$.  Keep the arbitrary-unit singleton
display and its actual complementary dual, over
$R=W(k)$ with perfect $k\supseteq\mathbb F_q$, and the primitive
biextension just specified.  Let $u\in R^\times$, and let
$\mathbf v\in R^d$ be primitive.  Put
\[
 j=\min\{i:v_i\in R^\times\},\qquad k_0=h-j,\qquad
 S_{k_0}=\frac{p^{k_0}-1}{p-1}.
\]
For $\kappa=p^a\lambda$, with $a\geq1$ and arbitrary
$\lambda\in R^\times$, write
\[
 K_\kappa(t)=\exp\bigl(\kappa\beta(ut,\mathbf vt)\bigr)
           =\sum_{n\geq0}A_nt^n.
\]
For every rational $w\geq0$,
\begin{equation}
\label{eq:ch05-nonunit-radius}
 \nu_w(K_\kappa)=
 \begin{cases}-\infty,&w<r_j,\\0,&w\geq r_j.\end{cases}
\end{equation}
More precisely, for every $m\geq0$,
\begin{equation}
\label{eq:ch05-nonunit-sequence}
 N_m=p^{k_0}q^m+1,\qquad
 v_p(A_{N_m})=a-S_{k_0}-r_jp^{k_0}(q^m-1).
\end{equation}
Consequently
\begin{equation}
\label{eq:ch05-nonunit-slope}
 \liminf_{n\longrightarrow\infty}\frac{v_p(n!A_n)}n
       =s-r_j=\frac{p^j}{q-1}.
\end{equation}
All these assertions, including every exact valuation in
\eqref{eq:ch05-nonunit-sequence}, hold in every normalized invariant
integral frame of the same primitive biextension.

For every integral formal function $U\in R[[S,Y_1,\ldots,Y_d]]$,
put
\[
 V(t)=U(E_0(ut),E_H(\mathbf vt)),\qquad
 V(t)K_\kappa(t)=\sum_n C_nt^n.
\]  Then
\begin{equation}
\label{eq:ch05-nonunit-prefactor}
 v_p(n!C_n)\geq\frac{p^j}{q-1}n-\frac{s_p(n)}{p-1}.
\end{equation}
This slope is sharp as a bound uniform over all integral $U$, since
$U=1$ attains \eqref{eq:ch05-nonunit-slope}.  There is no assertion
of equality for each individual prefactor.
\end{theorem}

\begin{proof}
Write
\[
 \delta=r_j-\rho>0,\qquad
 \tau=r_j+pr_d-1=s-1+\delta.
\]
The positivity uses the height assumption: the numerator of
$\delta$ is
$p+\cdots+p^{h-1}-p^j$, whose minimum is
$p+\cdots+p^{h-2}>0$.
We first prove the assertions in the scalar-one Teichm\"uller frame.

\emph{The boundary inverse.}
Adjoin scalars $\alpha_i$ of valuations $r_i$ for $1\leq i\leq d$,
and choose $\gamma=\alpha_j$ and $\alpha_0=\gamma$, of valuation
$r_j$.  By Lemma~\ref{lem:ch05-weighted-inverse}, the scaled dual
inverse is integral.  Its input components are $v_i\gamma/\alpha_i$.
For $i>j$ these have positive valuation because $r_i<r_j$.
For $i<j$ they have positive valuation because $v_i\in pR$ and
$0<r_i-r_j<1$.  Exactly the $j$th unit input remains in the
reduction.  Formula \eqref{eq:ch05-reduced-inverse} therefore gives
\begin{equation}
\label{eq:ch05-nonunit-inverse-cycle}
 \overline{\alpha_d^{-1}(E_H)_d(\mathbf v\gamma T)}
       =\sum_{m\geq0}\xi_m T^{p^{d-j}q^m},\qquad\xi_m\ne0.
\end{equation}
There is one path from vertex $j$ to vertex $d$ followed by any
number of full cycles, so these coefficients cannot cancel.

For the line, scaling both input and output with valuation $r_j$
makes the logarithm integral and reduces it to the identity.
Indeed the nonlinear term of degree $q^b$ has normalized valuation
$(q^b-1)r_j-b>0$ for $b>0$, because $r_j>\rho$ and
$(q^b-1)\rho\geq b$.  Its inverse therefore satisfies
\begin{equation}
\label{eq:ch05-nonunit-line-reduction}
 \overline{\alpha_0^{-1}E_0(u\gamma T)}=\bar u T.
\end{equation}

\emph{The unique lowest-weight term of the entire ghost formula.}
Give $S$ weight $r_j$ and $Y_i$ weight $r_i$, and set
$\mu=\alpha_0\alpha_d^p/p$, so $v_p(\mu)=\tau$.
We check all terms of \eqref{eq:ch05-primitive-formula}, not just
a finite initial segment.  In its negative family put
$A_i^*=p^i r_j+r_i=s+p^i\delta>s$.  The term with $n=\ell=0$
has weight $A_i^*-1$, exceeding $\tau$ by
$(p^i-1)\delta>0$.  The additional weight at general $n,\ell$ is
\[
 (p^n-1)A_i^*-n+p^{n+i}r_j(q^\ell-1)-\ell.
\]
Both contributions are nonnegative and are strictly positive
when their respective index is positive: use
$(p^n-1)s\geq n$, $A_i^*>s$, and $r_j(q-1)>1$.

For the positive product family put $e_i=h-i$.
Its baseline weight exceeds $\tau$ by
\[
 r_j+p^{e_i}r_i-e_i-\tau
       =(p^{e_i}-p)s-e_i+1\geq0,
\]
with equality exactly when $e_i=1$, that is, $i=d$.
The additional weight from a line index $b$ and a dual cycle
index $\ell$ is
\[
 r_j(q^b-1)-b+p^{e_i}r_i(q^\ell-1)-d\ell.
\]
It is positive when either index is positive.  For the dual term use
\[
 p^{e_i}r_i(q-1)\geq\frac{q-p}{p-1}
                  =p+p^2+\cdots+p^{h-1}>d.
\]
Thus the unique minimum is $B_{d,0}SY_d^p/p$, and
\begin{equation}
\label{eq:ch05-nonunit-primitive-initial}
 \overline{\mu^{-1}b(\alpha_0S,\alpha_1Y_1,\ldots,\alpha_dY_d)}
        =\overline{w_0(u_d)}^{-1}SY_d^p.
\end{equation}
This comparison remains valid when $\tau$ is negative; division
by $\mu$ is precisely the normalization making the coefficients
integral.

Compose \eqref{eq:ch05-nonunit-primitive-initial} with the integral
scaled inverses.  Equations
\eqref{eq:ch05-nonunit-inverse-cycle} and
\eqref{eq:ch05-nonunit-line-reduction}, and Frobenius additivity
in the residue field, give
\begin{equation}
\label{eq:ch05-nonunit-log-initial}
 \overline{\mu^{-1}\beta(u\gamma T,\mathbf v\gamma T)}
 =\overline{w_0(u_d)}^{-1}\bar u T
       \left(\sum_{m\geq0}\xi_m T^{p^{d-j}q^m}\right)^p
 =\sum_{m\geq0}\chi_m T^{N_m},\qquad\chi_m\ne0.
\end{equation}
In particular the logarithm has boundary weight $\tau$, attained
at every $N_m$.  Since
$\tau-r_j(p^{k_0}+1)=-S_{k_0}$, this proves
\begin{equation}
\label{eq:ch05-nonunit-log-coefficients}
 v_p([t^{N_m}]\beta(ut,\mathbf vt))
 =-S_{k_0}-r_jp^{k_0}(q^m-1).
\end{equation}

\emph{The infinite initial form survives exponentiation.}
Set $\omega=a+\tau=a+s-1+\delta>s$.  The series
$z(T)=\kappa\beta(u\gamma T,\mathbf v\gamma T)$ has coefficient
valuation at least $\omega$.  For every exponential order $b\geq2$,
\[
 v_p(z^b/b!)-\omega
 \geq(b-1)\omega-v_p(b!)
 \geq(b-1)(\omega-s)>0,
\]
where $v_p(b!)\leq(b-1)/(p-1)$ follows from
\eqref{eq:ch05-legendre}.  Thus the initial form of
$\exp(z)-1$, divided by $\kappa\mu$, is precisely
\eqref{eq:ch05-nonunit-log-initial}.  It follows that
\[
 v_p(A_{N_m})+r_jN_m=a+\tau
\]
for every $m$, which is \eqref{eq:ch05-nonunit-sequence}.
This argument uses only that $\lambda$ is a unit of $R$; it requires
no binomial-integrality assertion for a scalar outside $\mathbb Z_p$.

The constant coefficient of $K_\kappa$ is one, and all its
nonconstant coefficients have positive weight at $r_j$.
Hence $\nu_w(K_\kappa)=0$ for $w\geq r_j$.  If $w<r_j$, its
displayed coefficients satisfy
\[
 v_p(A_{N_m})+wN_m=a+\tau-(r_j-w)N_m\longrightarrow-\infty.
\]
This proves \eqref{eq:ch05-nonunit-radius}.  Legendre's formula
gives the lower asymptotic slope $s-r_j$.  Along $N_m$, the
coefficient weight is the constant $a+\tau$ and $s_p(N_m)=2$,
so the same value is attained in the limit.  This proves
\eqref{eq:ch05-nonunit-slope}.

\emph{Every normalized invariant integral frame.}
Let a second such frame be $J$ times the first.  Then
$J\in R[[S,Y]]^\times$, $J(S,0)=J(0,Y)=1$, and $J$ is invariant
under \eqref{eq:ch05-torus}.  A monomial $S^bY^{\mathbf n}$ in
$J-1$ has $b\geq1$, $N=\sum_i n_i\geq1$, and
\[
 b-\sum_i p^i n_i\in(q-1)\mathbb Z.
\]
At the original weights $(\rho,r_1,\ldots,r_d)$ its weight is
$\rho(b-\sum_i p^i n_i)+sN$, which lies in $s\mathbb Z$ and
is positive.  It is therefore at least $s$.
Increasing the scalar weight from $\rho$ to $r_j=\rho+\delta$
raises it by at least $\delta$.  Integrality of the scaled inverse
substitutions thus gives
\[
 \nu_{r_j}\bigl(J(E_0(ut),E_H(\mathbf vt))-1\bigr)\geq s+\delta.
\]
The same lower bound holds for its logarithm: for each $b\geq1$,
$v_p(b)\leq(b-1)s$, so the $b$th logarithm term has weight at least
$b(s+\delta)-v_p(b)\geq s+\delta$.

The logarithm of the compatible splitting in the new frame is
$\beta-\log J(E_0,E_H)$.  There is no invariant bilinear ambiguity
by Proposition~\ref{prop:ch05-poincare-frame}.
Since $s+\delta=\tau+1$, its change after multiplication by
$\kappa$ has weight at least $a+\tau+1$.  It cannot change
\eqref{eq:ch05-nonunit-log-initial} or any of the exact coefficient
valuations.  The exponential estimate still applies and proves all
the stated frame quantifiers.

\emph{Integral prefactors.}
For any integral $U$, the same inverse substitutions give
$\nu_{r_j}(V)\geq0$.  Since $\nu_{r_j}(K_\kappa)=0$, their
product has $v_p(C_n)\geq-r_jn$.  Add
\eqref{eq:ch05-legendre} to obtain
\eqref{eq:ch05-nonunit-prefactor}.  Taking $U=1$ proves uniform
sharpness by \eqref{eq:ch05-nonunit-slope}.  It does not prove
sharpness for each $U$; for instance $U=0$ is allowed.
\end{proof}

\begin{remark}[Scope and boundary cases]
\label{rem:ch05-boundaries}
The height restriction in Theorem~\ref{thm:ch05-poincare-nonunit}
is essential to its displayed exact sequence.  At $h=2$ one has
$r_1=\rho$, and with constant arrows and $u=v_1=1$ the lowest part
of \eqref{eq:ch05-primitive-formula} is
$(SY_1^p-S^pY_1)/p$.  It vanishes on the additive diagonal to
degree $p+1$, so $A_{p+1}=0$, contrary to the finite valuation that
an extension of \eqref{eq:ch05-nonunit-sequence} would assert.
The hypotheses that $u$ is a unit and $\mathbf v$ is primitive
also matter: on a zero axis the normalized kernel is identically one.

An invariant integral frame need not be unique; it can, for example,
be multiplied by $1+S^pY_1$.  Uniqueness in
Proposition~\ref{prop:ch05-poincare-frame} is uniqueness of the
compatible invariant rational splitting in a specified frame.
The exact logarithm \eqref{eq:ch05-constant-log} is the
constant-arrow formula; arbitrary arrows require
\eqref{eq:ch05-path-log}.  For example, with $h=2$, $A=\{0\}$,
$u_0=[a]$ and $u_1=1$, its $X^{p^2}$ coefficient is $a^p/p$.
Finally all completion and inverse-series assertions use
Definition~\ref{def:ch05-completion}; they are formal coefficient
assertions and do not assert convergence at every point of a
closed analytic boundary disc.
\end{remark}

%% file: chapters/ch05_lubin_tate.tex
\section{Lubin--Tate groups and integral coordinates}
\label{ch05-lt-integral-coordinates}
\label{ch05-lt-statements}\label{ch05-lt-proofs}

\paragraph{Valuations and duality.}\label{ch05-lt-proof-0}

For a finite extension \(K/\mathbf Q_p\), write \(A=\mathcal O_K\), choose a uniformizer \(b=\pi\), put \(e=v_K(p)\) with \(v_K(b)=1\), and let \(f=[k:\mathbf F_p]\). The acting copy of \(A\) and the base copy of \(A\) are distinct; \(a=\pi\otimes1\) and \(b=1\otimes\pi\). An elementary exponent is measured with the base valuation \(v_K(b)=1\), not with \(v_p(p)=1\).

There are three different ramification statements:

\begin{enumerate}
\item
  The ordinary characteristic-zero divided powers on the maximal ideal \((\pi)\) preserve that ideal exactly when \(e\le p-1\).
\item
  Those divided powers on all nontrivial finite quotients of that ideal are nilpotent when \(e<p-1\), and fail nilpotence at \(e=p-1\).
\item
  For the explicitly normalized Lubin--Tate full comparison derived below, equality of the two integral lattices holds exactly when \(e\le p\). The normalized tangent exponent is zero for every \(e\).
\end{enumerate}

The last statement is proved using an all-prime window/crystal comparison, not by applying a nilpotent divided-power deformation theorem at a nonnilpotent endpoint.

For the period discussion, \(C=\widehat{\overline K}\) and \(C(1)\) carries the cyclotomic action. Our weight label \(+1\) means the summand \(C(1)\). Authors who give the cyclotomic character Hodge--Tate weight \(-1\) use the opposite numerical convention. The source manuscript assumes \(K/\mathbf Q_p\) Galois for its individual embedding-character equations; without that assumption one restricts to a finite extension containing the normal closure before treating every embedding factor as stable.

The coefficient dual used below is the \textbf{integral tensor dual}: if the special contravariant module is \(\Omega\otimes_{\mathbf Z_p}W\), its covariant dual is \(L\otimes_{\mathbf Z_p}W\), with

\[
L=\operatorname{Hom}_{\mathbf Z_p}(\Omega,\mathbf Z_p).
\]

Equivalently this is the \(W\)-linear dual after tensoring with \(W\). It must not be replaced by a chosen identification of an \(A\)-dual or by an unnormalized trace pairing. For \(\Omega=A\), the trace realization is the inverse different. In a monogenic Eisenstein presentation \(A=W[X]/E_0(X)\), the relative trace dual is \(E_0^{\prime}(\pi)^{-1}A\), by the interpolation identities for \(\operatorname{Tr}(\pi^r/E_0^{\prime}(\pi))\). We use this integral tensor dual throughout. All scalar identifications in the comparison are made before asking whether lattices agree.

\paragraph{The manuscript questions.}\label{ch05-lt-source-record}\label{ch05-lt-proof-1}
The notes on crystalline deformation propose filtration and
universal-extension constructions \cite[cote~6, scans~24--25 and 31--32]{GrothCote6}.
The Lubin--Tate discussion gives the multiplication quotient and asks
about the tangent and full lattices \cite[cote~8, scans~44, 46, 48 and 50]{GrothCote8}.
We keep these constructions distinct from Lubin--Tate's existence and
reciprocity theorems. The truncated co-Lie question occurs separately
in cote~129, scan~95 \cite{GrothCote129}.

\subsection{Lifting a finite Kummer extension}

\begin{proposition}[Lifting a finite Kummer extension]\label{ch05-lt-kummer}

\smallskip

Let \(K\) be a characteristic-zero field containing \(\mathbf Q_p\), let \(n\ge1\), and let \(\psi:G_K\to\mathbf Z_p^\times\) have finite order prime to \(p\). Every extension \[
0\longrightarrow\mu_{p^n}\longrightarrow V_n
\longrightarrow(\mathbf Z/p^n)(\psi^{-1})\longrightarrow0
\] whose underlying \(\mathbf Z/p^n\)-module is free of rank two is the \(p^n\)-torsion of a Barsotti--Tate group over \(K\), filtered by \(\mu_{p^\infty}\) and \((\mathbf Q_p/\mathbf Z_p)(\psi^{-1})\).

The construction includes \(p=2\), with the stated prime-to-\(p\)
condition, and takes place over the field \(K\).

\end{proposition}

\emph{Proof idea.} Kummer theory lifts the restricted finite class to a compatible system. Corestriction and division by the prime-to-\(p\) character order descend it. The resulting integral Galois representation supplies every torsion level.

\begin{proof}\label{ch05-lt-proof-2}

Here \(K\) may be any characteristic-zero field containing \(\mathbf Q_p\); it need not be a local field, complete, or discretely valued. Let \(\psi:G_K\to\mathbf Z_p^\times\) have finite order \(d\) prime to \(p\). Put

\[
T=\mathbf Z_p(1)\otimes\psi,
\qquad T_n=T/p^nT.
\]

Choosing a splitting of the underlying \(\mathbf Z/p^n\)-module in the displayed extension identifies its class with

\[
c_n\in H^1(G_K,T_n).
\]

The splitting exists because the quotient is free of rank one over \(\mathbf Z/p^n\). This verifies the stated freeness condition.

Let \(L/K\) be the finite Galois extension cut out by \(\psi\), of degree \(d\). Over \(L\) the twist is trivial. Kummer theory identifies the restriction of \(c_n\) with a class in

\[
L^\times/(L^\times)^{p^n}.
\]

Choose a representative \(z\in L^\times\), then compatible roots \(z_m\in\overline K\) with \(z_0=z\) and \(z_{m+1}^{p}=z_m\). The compatible cocycles

\[
g\longmapsto g(z_m)/z_m
\]

define a continuous \(\mathbf Z_p(1)\)-valued cocycle, hence a class \(\widetilde c\in H^1(G_L,T)\) lifting the restriction of \(c_n\). Continuity follows coordinate by coordinate in the inverse-limit topology; no unsupported interchange of \(H^1\) and inverse limits is needed.

Corestrict and divide by \(d\):

\[
c=d^{-1}\operatorname{cor}_{L/K}(\widetilde c)\in H^1(G_K,T).
\]

Reduction modulo \(p^n\), followed by the restriction-corestriction identity, gives

\[
c\bmod p^n=d^{-1}\operatorname{cor}\operatorname{res}(c_n)=c_n.
\]

The identity is an identity in cohomology with its original twisted coefficients. It does not require the cyclotomic action on \(G_L\) to be trivial.

The class \(c\) constructs a continuous extension of free \(\mathbf Z_p\)-modules

\[
0\to\mathbf Z_p(1)\to E\to\mathbf Z_p(\psi^{-1})\to0.
\]

For every \(m\), the finite continuous \(G_K\)-module \(E/p^mE\) corresponds to a finite étale group scheme over \(K\). The usual inclusions \(E/p^mE\to E/p^{m+1}E\), \(x\mapsto px\), make these group schemes a height-two Barsotti--Tate group. The submodule and quotient give the required filtration by \(\mu_{p^\infty}\) and \((\mathbf Q_p/\mathbf Z_p)(\psi^{-1})\). At level \(n\) its extension class is the prescribed one, so its \(p^n\)-torsion is \(V_n\), as an extension and not merely as an unfiltered module.

The argument works at \(p=2\): a finite prime-to-2 character into \(\mathbf Z_2^\times\) is then trivial. The prime-to-\(p\) condition is used to divide by \(d\). The construction takes place over \(K\); it does not supply an integral model over a valuation ring.

\end{proof}

\subsection{Integral height-two coordinates and all inverse Newton polygons}

\begin{proposition}[Integral height-two coordinates and all inverse Newton polygons]\label{ch05-lt-newton}

Let \(R\) be a complete DVR of mixed characteristic with perfect residue field, and let \(F/R\) be a one-dimensional height-two formal Barsotti--Tate group with supersingular reduction. Normalize \(v_R(\varpi)=1\), set \(a=v_R(p)\) and \(q=p^2\). After an unramified extension if necessary, an integral coordinate has a parameter \(u\) with \(b=v_R(u)>0\), allowing \(b=\infty\), and \[
\begin{gathered}
[p](T)=pT+(1-p^{p-1})uT^p+\sum_{i>p}c_iT^i,\\
c_i\in(p,u)\ (p<i<q),\qquad c_q\equiv1\pmod{(p,u)}.
\end{gathered}
\] The coefficients in degrees \(2,\ldots,p-1\) vanish.

If \(b\ge ap/(p+1)\), all \(q-1\) nonzero \(p\)-torsion values are \(a/(q-1)\). Otherwise they are \[
A=\frac{a-b}{p-1}\quad(p-1\text{ points}),\qquad
B=\frac b{p(p-1)}\quad(q-p\text{ points}).
\] For a nonzero torsion target with \(0<Z<a\), its \(p\)-division values are \[
\begin{cases}
Z/q\quad(q\text{ points}),&b\ge Z(p-1)/p,\\
(Z-b)/p\quad(p\text{ points}),\quad B\quad(q-p\text{ points}),
&b<Z(p-1)/p.
\end{cases}
\] After a division of the first type, or a division to \(B\), each later division along the chain divides the value by \(q\). Both equality boundaries and \(u=0\) are included.

\end{proposition}

\emph{Proof idea.} The integral coordinate comes from the \(p\)-typical construction of Hopkins--Gross and Hazewinkel \cite[Proposition 5.7; equations (12.3)--(12.5); Proposition 12.10]{Ch5HopkinsGross1994}\cite[Lemma 2.3 and equations (2.4)--(2.8), pp.~74--75]{Ch5Hazewinkel1979}. We compare the logarithm through degree \(p^2\), then take the two possible three-vertex Newton hulls. Their inequalities also control every later inverse step.

\begin{proof}\label{ch05-lt-proof-3}

\par\smallskip\noindent\textbf{Integral coordinate}\quad\phantomsection\label{ch05-lt-integral-coordinate}

The \(p\)-typical construction gives an integral coordinate in which

\[
\ell(T)=T+\frac{v_1}{p}T^p+
\left(\frac{v_2}{p}+\frac{v_1^{p+1}}{p^2}\right)T^{p^2}+\cdots.
\]

Height two implies \(v_1\) lies in the maximal ideal and \(v_2\) is a unit. After a finite unramified extension, a unit change \(T\mapsto\lambda T\) can normalize \(v_2=1\): adjoining a residue \((p^2-1)\)-st root and applying Hensel's lemma suffices, since \(p^2-1\) is prime to \(p\). Denote the resulting \(v_1\) by \(u\). Higher \(v_i\) do not affect degrees at most \(p^2\).

From \(\ell([p](T))=p\ell(T)\), comparison below degree \(p\) gives zero coefficients in degrees \(2,\ldots,p-1\). Comparison at degree \(p\) gives

\[
[T^p][p](T)=(1-p^{p-1})u.
\]

On setting \(u=0\), the logarithm has no nonlinear term below degree \(q=p^2\), and the coefficient at degree \(q\) is \(1/p\). Thus all coefficients with \(p<i<q\) vanish after setting \(u=0\), while the coefficient at \(q\) is \(1-p^{q-1}\). Integrality of the formal group and its endomorphisms is the content of the human functional-equation construction. In particular the asserted, weaker bounds hold:

\[
c_i\in(p,u)\ (p<i<q),\qquad c_q\equiv1\pmod{(p,u)}.
\]

This proves the coefficient assertion without requiring a finite unramified extension to trivialize an entire arbitrary infinite-height automorphism torsor: \(p\)-typification and normalization of the degree-\(q\) unit are enough. If one instead uses the universal Honda framing, the requisite unramified extension may be completed; that stronger framing is unnecessary here.

The derivation works for every prime. At \(p=2\), the coefficient of \(T^2\) is \(-u\), and no division by \(2\) has been introduced integrally. The first terms are \(2T-uT^2+2u^2T^3+(-7-8u^3)T^4+\cdots\). Thus the dyadic case follows from the coefficient calculation itself.

\par\smallskip\noindent\textbf{The Newton polygons}\quad\phantomsection\label{ch05-lt-the-newton-polygons}

Put \(a=v_R(p)>0\), \(b=v_R(u)>0\), allowing \(b=+\infty\), and \(q=p^2\). For nonzero \(p\)-torsion, divide \([p](T)\) by \(T\). The only possible lower-hull vertices are

\[
(0,a),\quad(p-1,b),\quad(q-1,0).
\]

Indeed the other coefficients below \(q\) have valuation at least \(\min(a,b)\), which lies above the candidate edges in either regime; the higher coefficients are integral and cannot lie below the positive-root part of the polygon. The middle point lies on or above the straight edge precisely when

\[
b\ge a\frac{q-p}{q-1}=\frac{ap}{p+1}.
\]

In that case all \(q-1\) nonzero \(p\)-torsion points have valuation \(a/(q-1)\). Otherwise the two edge slopes give

\[
A=\frac{a-b}{p-1}\quad(p-1\text{ roots}),\qquad
B=\frac b{q-p}=\frac b{p(p-1)}\quad(q-p\text{ roots}).
\]

At the equality boundary \(A=B=a/(q-1)\); it belongs to the first case, with no missing roots.

For a nonzero target \(x\) with \(Z=v_R(x)\in(0,a)\), the possible lower-hull vertices of \([p](T)-x\) are

\[
(0,Z),\quad(p,b),\quad(q,0).
\]

The point \((1,a)\) lies strictly above the relevant edges because \(Z<a\). The same coefficient bounds exclude every other point. The middle vertex is on or above the first-to-last edge exactly when

\[
b\ge Z(1-p/q)=Z(p-1)/p.
\]

Consequently the \(q\) division points have valuation \(Z/q\) in that case. In the other case the two slopes give \((Z-b)/p\), with multiplicity \(p\), and \(B=b/[p(p-1)]\), with multiplicity \(q-p\). The equality case again has a single slope and all \(q\) roots.

These are point multiplicities, not inseparable lengths: in characteristic zero the formal invariant differential identity gives

\[
[p]'(T)=p\,w([p](T))/w(T)
\]

for an invertible formal series \(w\), so the relevant roots are simple. Weierstrass preparation gives exactly \(q\) positive-valuation roots of the inverse equation.

If a step gives \(Z'=Z/q\) under the first inequality, then \(b\ge Z'(p-1)/p\) automatically. If a step gives \(Z'=B\), then \(Z'(p-1)/p=b/p^2\le b\). Induction proves the asserted subsequent division by \(q\). The case \(u=0\) has \(b=+\infty\) and always takes the first branch. The input restriction \(0<Z<a\) is essential to this particular three-vertex inverse polygon; it has not been replaced by a claim for arbitrary targets.

\end{proof}

\subsection{Scalar-compatible full-level frames}

\begin{proposition}[Scalar-compatible full-level frames]\label{ch05-lt-frames}

\smallskip

Let \(p\) be any prime, \(n\ge1\), \(\kappa_0=\overline{\mathbf F}_p\), and \(R_n(\kappa_0)\) the universal full-level deformation ring of a fixed one-dimensional height-two framing group over \(\kappa_0\). Let \(A\) be a complete mixed-characteristic DVR with algebraically closed residue field \(\kappa\supset\kappa_0\) and a fixed compatible map \(W(\kappa_0)\subset W(\kappa)\to A\). A formal deformation of the fixed framing group over \(A\) with the scalar-extended framing, together with a full \(p^n\)-frame over a finite extension valuation ring \(B\), gives a continuous homomorphism \(R_n(\kappa_0)\to B\).

The level-zero deformation and identity-reducing formal isomorphism are defined over \(A\). If \(\operatorname{Frac}(B)\) is the Galois splitting field, the map is equivariant for the actual Galois image on the frame. The integral coordinate isomorphism preserves the valuation of each positive-valuation point.

\end{proposition}

\emph{Proof idea.} Lubin--Tate's enlarged-residue-field theorem gives the deformation and its coordinate over \(A\) \cite[Theorem 3.1, p.~56]{Ch5LT1966}. Drinfeld's finite full-level presentation then evaluates in \(B\) \cite[Section 4, Propositions 4.1--4.3]{Ch5Drinfeld1974}. The coordinate descends to \(A\), so the actual Galois image acts only on the frame, and an integral coordinate change preserves positive valuations.

\begin{proof}\label{ch05-lt-proof-4}

Fix the special framing over \(\kappa_0=\overline{\mathbf F}_p\), its scalar extension to \(\kappa\), and the compatible coefficient map \(W(\kappa_0)\to W(\kappa)\to A\). Lubin--Tate 1966, Theorem 3.1, applied with its allowed enlarged residue field, gives the level-zero parameter over \(A\) and the unique identity-reducing isomorphism over \(A\). This supplies the residue-extension step that is not literally part of Drinfeld's fixed-residue-field deformation category.

The full-level ring is obtained over the level-zero ring by adjoining a full Drinfeld frame and its finite torsion/divisor relations. Drinfeld §4, Proposition 4.3(1)--(3), proves representability and finite flatness. A full \(p^n\)-frame in the finite extension valuation ring \(B\) satisfies those relations, so evaluating the finite presentation gives a continuous local homomorphism

\[
R_n(\kappa_0)\longrightarrow B.
\]

Equivalently one first scalar-extends the presentation to \(W(\kappa)\), applies its representing property, and restricts the resulting map. If the frame is initially specified as a basis of geometric torsion points, its Drinfeld divisor identity holds over the fraction field and hence over \(B\): the relevant coefficients are integral and \(B\) injects into its fraction field.

Let the fraction field of \(B\) be the Galois splitting field. The level-zero data and the chosen identity-reducing coordinate lie over \(A\), so Galois acts only on the evaluated frame. For \(\gamma\) its effect is exactly the actual matrix \(\rho(\gamma)\) on that frame. The defining evaluation map is therefore equivariant for the actual image \(\rho(G_K)\), using the corresponding right/left action convention on universal frames. There is no assertion that the image is the entire general linear group.

Finally an integral coordinate isomorphism has the form \(h(T)=c_1T+\sum_{j\ge2}c_jT^j\), with \(c_1\in A^\times\) and every \(c_j\in A\). At a positive-valuation point, the first term has strictly smaller valuation than every later term. Hence \(v(h(x))=v(x)\). This establishes the last assertion at every prime, including \(2\).

\end{proof}

\subsection{The specified strict Lubin--Tate lift}

\begin{proposition}[The specified strict Lubin--Tate lift]\label{ch05-lt-lift}

Let \(A=\mathcal O_K\) for a finite extension \(K/\mathbf Q_p\), let \(\pi\) be a uniformizer, \(e=v_K(p)\), \(k=\mathbf F_q\), \(q=p^f\). The specified dimension-one, height-\(ef\), \(A\)-linear special group whose \(\pi\)-action is the \(q\)-power Frobenius has a strict Lubin--Tate lift with the structural tangent character. Its unframed isomorphism class is unique; its automorphism group is \(A^\times\), so isomorphisms in the unframed category are not unique. After fixing the special identification, the identity-reducing isomorphism is unique.

\end{proposition}

Lubin--Tate's construction and uniqueness theorem give this result \cite[Lemma 1 and Theorem 1, pp.~381--383]{Ch5LT1965}. We retain the distinction between an unframed isomorphism class and an isomorphism with prescribed reduction.

\begin{proof}[Classical proof route]\label{ch05-lt-proof-5}

\par\smallskip\noindent\textbf{The specified lift}\quad\phantomsection\label{ch05-lt-the-specified-lift}

We fix a dimension-one, height-\(ef\), \(A\)-linear special Barsotti--Tate group over \(k=\mathbf F_{p^f}\), with structural tangent character, whose chosen uniformizer acts as the \(q\)-power Frobenius. In formal coordinates its special-fiber series is \([\pi](T)=T^q\).

Choose any \(f(T)\in A[[T]]\) with \(f(T)=\pi T+O(T^2)\) and \(f(T)\equiv T^q\pmod\pi\), for example \(\pi T+T^q\). Lubin--Tate Lemma 1 and Theorem 1 construct an integral formal \(A\)-module \(F_f\). Its special fiber has the stated Frobenius action and its tangent action is structural. The classical perfect-field Dieudonné classification (also recovered from Lau's perfect-field display equivalence) identifies this special fiber with the specified special \(A\)-module. It has \(A\)-height one and underlying \(p\)-height \(ef\).

Conversely, any strict lift in that category has a \([\pi]\)-series satisfying the same two conditions. Lubin--Tate Lemma 1 identifies its formal group law and its \(A\)-endomorphisms with \(F_f\). Thus the unframed isomorphism class is unique. An automorphism has a unit linear coefficient \(c\in A^\times\), and Lemma 1 makes it exactly \([c]\). The automorphism group is \(A^\times\), so the unframed isomorphisms are nonunique. If a particular special-fiber identification is fixed and isomorphisms must reduce to that identification, rigidity makes the isomorphism unique. These are distinct categories; isomorphisms are nonunique only in the unframed category.

The construction and uniqueness are due to Lubin--Tate \cite[Lemma 1 and Theorem 1, pp.~381--383]{Ch5LT1965}.

\end{proof}

\subsection{Torsion, generators and reciprocity}

\begin{proposition}[Torsion, generators and reciprocity]\label{ch05-lt-torsion}

For the Lubin--Tate group \(G\), \[
G[\pi^m](\overline K)\simeq A/\pi^mA,\qquad
G[\pi^\infty](\overline K)\simeq K/A.
\] The finite-level generators form a torsor under \((A/\pi^mA)^\times\). Compatible generator systems form an \(A^\times\)-torsor, and \(T_pG\) is free of rank one over \(A\). The Galois group of the Lubin--Tate torsion extension identifies with \(A^\times\). Under Lubin--Tate's Artin convention a unit \(u\) acts by \([u^{-1}]\); the reciprocal convention reverses this formula.

At the \(p^n\)-torsion level the generator group is
\((A/p^nA)^\times\); when \(e>1\), this level differs from the
\(\pi^n\)-torsion level.

\end{proposition}

The torsion and Galois assertions are Lubin--Tate's Theorem 2, pp.~383--384; the reciprocity convention is fixed by their Theorem 3 and corollary, pp.~385--386 \cite{Ch5LT1965}.

\begin{proof}[Classical proof route]\label{ch05-lt-proof-5b}

\par\smallskip\noindent\textbf{Torsion generators and reciprocity}\quad\phantomsection\label{ch05-lt-torsion-generators-and-reciprocity}

Lubin--Tate Theorem 2 gives

\[
F[\pi^m](\overline K)\simeq A/\pi^mA,
\qquad F[\pi^\infty](\overline K)\simeq K/A.
\]

At a \textbf{finite} level the generators form a torsor for \((A/\pi^mA)^\times\), not a free torsor for the whole \(A^\times\). Compatible generator systems form a torsor for

\[
\varprojlim_m(A/\pi^mA)^\times=A^\times.
\]

The inverse-limit Tate module is free of rank one over \(A\). The usual \(p\)-adic Tate module has the same \(A\)-rank because the \(p^n\)- and \(\pi^m\)-power systems are cofinal. If one specifies a \(p^n\)-torsion level, its generator group is \((A/p^nA)^\times\); it must not be silently relabelled as a \(\pi^n\)-level when \(e>1\).

For \(K_\pi=K(F[\pi^\infty])\), Theorem 2(d),(e) identifies \(\operatorname{Gal}(K_\pi/K)\) with \(A^\times\) through its action on the Tate module. Under the Artin convention in Theorem 3 and its corollary, a unit \(u\in A^\times\) acts on torsion as \([u^{-1}]\); a uniformizer has trivial action on \(K_\pi\). Choosing the reciprocal Artin convention reverses this displayed unit.

\end{proof}

\subsection{Embedding weights and period equations}

\begin{proposition}[Embedding weights and period equations]\label{ch05-lt-periods}

\label{ch05-lt-dispositions}

Let \(C=\widehat{\overline K}\), write \(\chi_\pi:G_K\to A^\times\) for the Lubin--Tate character and \(\tau\) for the cyclotomic character. Use the convention that the structural summand \(C(1)\) has weight \(+1\). The embedding decomposition of \(T_pG\otimes_{\mathbf Z_p}C\) has this structural summand and weight-zero summands at the other embeddings.

For individual scalar equations assume \(K/\mathbf Q_p\) is Galois, as in the manuscript. For each nonstructural \(\sigma\) there are nonzero solutions \[
g(x_\sigma)=\sigma(\chi_\pi(g))x_\sigma,
\] and for the structural embedding there are nonzero solutions \[
g(x_1)=\tau(g)^{-1}\chi_\pi(g)x_1.
\] For each equation the nonzero solutions form a \(K^\times\)-torsor. They do not form a single \(A^\times\)-orbit without further normalization. There is no nonzero \(x\in C\) satisfying the untwisted structural equation \(g(x)=\chi_\pi(g)x\).

For nonnormal \(K\), we restrict to a finite extension containing
its normal closure before treating each labeled embedding factor
as stable. The invariants field and the scalar ambiguity after
restriction are that larger field.

\end{proposition}

\emph{Proof idea.} Tate's functorial Hodge--Tate decomposition determines the embedding lines and their twists \cite[Section 4, Theorem 3 and Corollary 2, pp.~175--180]{Ch5Tate1967}. His invariants theorem gives the ratio of two solutions; his cyclotomic vanishing excludes the untwisted structural period \cite[Section 3, Theorems 1--2]{Ch5Tate1967}. The pair \(x,\pi x\) detects the failure of integral-unit uniqueness.

\begin{proof}\label{ch05-lt-proof-6}

Assume first that \(K/\mathbf Q_p\) is Galois, as in the manuscript display. Let \(\chi_\pi:G_K\to A^\times\) be the Tate-module character, and let \(\tau:G_K\to\mathbf Z_p^\times\) be the cyclotomic character. The factors of \(T_pF\otimes_{\mathbf Z_p}C\) are indexed by embeddings \(\sigma:K\to C\); on the \(\sigma\)-factor the action is semilinear with scalar \(\sigma(\chi_\pi(g))\).

Tate's Hodge--Tate decomposition is functorial in the \(A\)-action. The structural tangent line contributes \(C(1)\) at the structural embedding. Every other embedding contributes an untwisted line. We use the convention that \(C(1)\) has weight \(+1\). For nonnormal \(K\), the same labeled weights are obtained after restriction to a finite extension containing its normal closure; one must not claim that all individual \(\sigma\)-factors are already \(G_K\)-stable.

After choosing a generator of the Tate module, the scalar equations are \cite[cote~8, scan~56]{GrothCote8}:

\[
g(x_\sigma)=\sigma(\chi_\pi(g))x_\sigma\quad(\sigma\ne\mathrm{id}),
\qquad
g(x_1)=\tau(g)^{-1}\chi_\pi(g)x_1.
\]

Tate's decomposition gives a nonzero solution of each of these correctly twisted equations. If \(x,y\) are two nonzero solutions of the same equation, then \(g(y/x)=y/x\). Tate's theorem \(C^{G_K}=K\) gives

\[
y/x\in K^\times.
\]

Conversely every \(K^\times\)-multiple is again a solution. Thus the equations alone determine the nonzero period \textbf{modulo \(K^\times\)}. They do not determine it modulo \(A^\times\): \(x\) and \(\pi x\) satisfy the same equation and their ratio is not a unit. An equal-valuation normalization, or the choice of a primitive generator of a specified integral period lattice, would reduce the residual ambiguity to \(A^\times\), but neither is contained in the bare eigen-equations.

The assertion that the equations determine a period modulo \(A^\times\) is therefore false. For a concrete counterexample take \(K=\mathbf Q_2\) and the multiplicative Lubin--Tate group. Then \(\chi_\pi=\tau\), the twisted structural equation is \(g(x)=x\), and the solutions \(1,2\in\mathbf Q_2^\times\) have ratio outside \(\mathbf Z_2^\times\).

On the other hand there is \textbf{no} nonzero untwisted structural period

\[
g(x)=\chi_\pi(g)x\qquad(g\in G_K)
\]

in \(C\). Such a solution would identify the structural \(C(1)\)-line with an untwisted \(C\)-line, contradicting Tate's vanishing of cyclotomic invariants.

\end{proof}

\subsection{Ordinary maximal-ideal divided powers and their endpoint}

\begin{proposition}[Ordinary maximal-ideal divided powers and their endpoint]\label{ch05-lt-pd}

In a mixed-characteristic \((0,p)\) DVR \(A\), with \(v_A(\pi)=1\) and \(e=v_A(p)\), the ordinary divided powers \(\gamma_m(x)=x^m/m!\) preserve \((\pi)\) exactly when \(e\le p-1\). If \(e<p-1\), their induced PD ideal on every finite quotient is nilpotent in the total-divided-degree sense. At \(e=p-1\), the ideal modulo \(\pi^2\) is not nilpotent: \(\gamma_{p^s}(\pi)\) has valuation one for all \(s\ge0\).

This includes \(p=2,e=1\). The assertion describes the ordinary
maximal-ideal divided powers; the full-lattice equality criterion
in Theorem~\ref{ch05-lt-smith} has a different endpoint.

\end{proposition}

\emph{Proof idea.} The valuation \(m-e v_p(m!)\) determines stability. Legendre's formula gives a positive bound proportional to the total divided degree when \(e<p-1\); the indices \(m=p^s\) show exactly why nilpotence fails at the endpoint.

\begin{proof}\label{ch05-lt-proof-7}

In a characteristic-zero DVR the divided powers, if they exist, are forced by torsion-freeness:

\[
\gamma_m(x)=x^m/m!.
\]

For \(x=\pi\),

\[
v_K(\gamma_m(\pi))=m-e\,v_p(m!).
\]

If \((\pi)\) is stable, the case \(m=p\) gives \(p-e\ge1\), hence \(e\le p-1\). Conversely Legendre's formula gives \(v_p(m!)\le(m-1)/(p-1)\), so for \(e\le p-1\) every displayed valuation is at least one. The same bound applies to every element of \((\pi)\), proving stability.

If \(e<p-1\), put \(c=1-e/(p-1)>0\). Then \(v_K(\gamma_m(x))\ge cm\) for \(x\in(\pi)\). A product of divided powers of total degree \(N\) has valuation at least \(cN\). Thus on every quotient \(A/\pi^r\), all products of sufficiently large total divided-power degree vanish. This is exactly Messing's III Definition 1.1, not merely pointwise eventual vanishing.

At \(e=p-1\),

\[
v_K(\gamma_{p^s}(\pi))
=p^s-(p-1)\frac{p^s-1}{p-1}=1
\]

for every \(s\ge0\). The divided powers remain nonzero modulo \(\pi^2\) in arbitrarily high degrees; the PD ideal is not nilpotent. The quotient \(A/\pi\) has zero ideal and is of course vacuous. At \(p=2,e=1\), this is already the failure of nilpotence of the canonical divided powers of \(2\) modulo \(4\).

The endpoint failure concerns the ordinary maximal-ideal PD route. Messing's deformation theorem assumes locally nilpotent divided powers and its stated locally liftable category \cite[III, Definition 1.1, pp.~77--78; V, Theorem 1.6, pp.~151--152]{TomeACh04Messing1972}. The window comparison in Theorem~\ref{ch05-lt-comparison} has no such ramification bound.

\end{proof}

\subsection{Exact denominator in a ramified tensor factor}

\begin{lemma}[Exact denominator in a ramified tensor factor]\label{ch05-lt-denominator}

\smallskip

Let \(V\) be a DVR with uniformizer \(b\), let \(p_0\in V\) have valuation \(e\ge1\), and let \[
B=V[t]/E(t),\qquad E(t)=t^e+a_{e-1}t^{e-1}+\cdots+a_0
\] with all \(a_j\in p_0V\) and \(a_0/p_0\in V^\times\). For \(m\ge1\), the least \(c\ge0\) such that \(b^ct^{-m}\in B\) is \[
c=e\lceil m/e\rceil.
\] In particular, \[
t^{-m}\in p_0^{-\lceil m/e\rceil}B,\qquad
[t^{e-1}]t^{-1}=-a_0^{-1},\qquad v(a_0)=e.
\] This applies to each Frobenius-twisted rank-\(e\) tensor factor of a finite extension of \(\mathbf Q_p\), including \(p=2\). Neither completeness nor a domain hypothesis on \(B\) is needed for this algebra lemma.

\end{lemma}

\emph{Proof idea.} We write \(t^e\) as \(-p_0\) times a unit. Clearing the predicted denominator leaves a power-basis vector whose reduction is nonzero, which proves optimality as well as the inclusion.

\begin{proof}\label{ch05-lt-proof-8}

Let \(V\) be a DVR with uniformizer \(b\), let \(p_0\in V\) have valuation \(e\ge1\), and let \[
B=V[t]/E(t),\qquad E(t)=t^e+a_{e-1}t^{e-1}+\cdots+a_0,
\] where every \(a_j\in p_0V\) and \(a_0/p_0\in V^\times\). In the tensor application, \(p_0\) is the rational prime.

Write \(U(t)=\sum_{j=0}^{e-1}(a_j/p_0)t^j\). In \(B\), \(t^e=-p_0U(t)\). Since \(B/bB=k[t]/t^e\) and \(U\) has nonzero constant term, \(U\in B^\times\). For \(m\ge1\), put \(k_m=\lceil m/e\rceil\) and \(r=ek_m-m\in\{0,\ldots,e-1\}\). Then \[
p_0^{k_m}t^{-m}=(-1)^{k_m}t^rU(t)^{-k_m}\in B.
\] Its reduction modulo \(b\) is nonzero: \(t^r\) times a unit in \(k[t]/t^e\). Thus its power-basis coefficient vector is primitive. The smallest \(c\ge0\) with \(b^ct^{-m}\in B\) is exactly \[
c=e\lceil m/e\rceil.
\] This proves the bound and its exact minimality. Dividing \(E(t)=0\) by \(t\) also gives \[
t^{-1}=-a_0^{-1}(t^{e-1}+a_{e-1}t^{e-2}+\cdots+a_1),
\] so \([t^{e-1}]t^{-1}=-a_0^{-1}\) and \(v(a_0)=e\).

For the tensor application, write \(A=W[X]/E_0(X)\) with \(E_0\) monic Eisenstein. Splitting the unramified copies gives \[
B_i=A_{\rm base}[t]/E_i(t),
\] where \(E_i\) is the corresponding Frobenius twist of \(E_0\). Its degree is \(e\), its nonleading coefficients lie in \(pA\), and its constant coefficient divided by \(p\) is a unit. The proof applies to each factor, including \(p=2\), without assuming \(B_i\) is a domain.

Replacing the rounded denominator exponent \(e\lceil m/e\rceil\) by \(m\) can fail. At \(e=3,m=1\), \(t^{-1}\) has a coefficient of valuation \(-3\), so multiplication by \(b\) does not clear it. The degree, valuation normalization and divisibility hypotheses are all used.

\end{proof}

\subsection{The normalized comparison and tangent lattice}

\begin{theorem}[The normalized comparison and tangent lattice]\label{ch05-lt-comparison}

\smallskip

Let \(A=\mathcal O_K\), \(e=v_K(p)\), \(k=\mathbf F_{p^f}\), \(W=W(k)\), and distinguish \(A_{\rm act}\) from \(A_{\rm base}\), with \(a=\pi\otimes1\) and \(b=1\otimes\pi\). Let \(\Omega\) be an invertible \(A\)-module, and let the normalized contravariant special module be \(M_0=\Omega\otimes_{\mathbf Z_p}W\), the single noninvertible Frobenius arrow having the identity unramified factor as source. Put \[
L=\Omega^\vee=\operatorname{Hom}_{\mathbf Z_p}(\Omega,\mathbf Z_p),
\quad M_{\rm const}=\Omega\otimes_{\mathbf Z_p}A.
\] We normalize the rational crystalline comparison to be the identity at \(u=0\) on the rational special module in the window construction. Write \(M_{\rm dR}\) for the transported full contravariant de Rham lattice.

The transported tangent lattice of the strict Lubin--Tate group is \[
t_G=L.
\] Thus, if the exponent is defined by either \(t_G=b^{\alpha}L\) or \(t_G=b^{-\alpha^{\prime}}L\), we have \(\alpha=\alpha^{\prime}=0\), for every finite extension and every prime.

\end{theorem}

\emph{Proof idea.} We construct an explicit Breuil window and use Lau's crystalline realization, including its prime-two modification, to identify its Frobenius and Hodge quotient \cite[Remark 6.3, Corollary 6.7 and Proposition 7.1, pp.~2245--2249]{TomeACh04Lau2014Relations}. The identity-normalized horizontal comparison is the unique solution of a Frobenius equation. Its product converges at the ramified point and becomes a unit in the tangent multiplication quotient.

\begin{proof}\label{ch05-lt-proof-9}

\par\smallskip\noindent\textbf{Special module and covariance}\quad\phantomsection\label{ch05-lt-special-module-and-covariance}

The contravariant special module is \[
M_0=\Omega\otimes_{\mathbf Z_p}W,
\] where \(\Omega\) is invertible over \(A\). Frobenius cycles the \(f\) unramified factors, multiplying by \(a=\pi\) at one distinguished step and by \(1\) elsewhere; its \(f\)-fold iterate is \(a\). The component location is fixed by the structural tangent character and the chosen special identification.

The integral covariant dual is \[
N_0=L\otimes_{\mathbf Z_p}W,\qquad
L=\operatorname{Hom}_{\mathbf Z_p}(\Omega,\mathbf Z_p).
\] Its Frobenius is \(p\) times the inverse transpose of the contravariant one: a factor \(p/a\) at one step and \(p\) at every other step. This is Lau's covariance convention. The contravariant full comparison is recovered by integral duality after the computation.

\par\smallskip\noindent\textbf{Explicit Breuil window, at every prime}\quad\phantomsection\label{ch05-lt-explicit-breuil-window-at-every-prime}

Set \(S=W[[u]]\), with \(S\to A_{\rm base}\) sending \(u\) to \(b\). Choose \(E(u)\) defining this quotient with \(E(0)=p\). Multiplying a monic Eisenstein equation by a unit of \(W\) gives this normalization, without changing its ideal. Let \(\sigma\) be Witt Frobenius and \(u\mapsto u^p\). In \(A_{\rm act}\otimes_{\mathbf Z_p}S\), let \(e_0\) be the structural unramified factor and index cyclically so \(\sigma(e_j)=e_{j-1}\).

Take \(Q=L\otimes_{\mathbf Z_p}S\) and define \(\phi:Q\to Q^{(\sigma)}\), under the fixed cyclic identification, by \[
\Phi(u)=e_0(a-u)+\sum_{j\ne0}e_j.
\] On the structural factor \(E(u)\) is divisible by \(a-u\), and on the others \(\Phi=1\). Therefore \(E\Phi^{-1}\) is integral and \(\operatorname{coker}\phi\) is annihilated by \(E\). This is a Breuil window. Its cokernel is the structural multiplication quotient, a free rank-one module over \(A\). Its acting \(A\)-action is structural, so the Hodge quotient is admissible.

At \(u=0\), the multiplier is \(a\) at one step and \(1\) elsewhere. Lau Proposition 7.1 gives covariant Frobenius \(p/a\) at the distinguished step and \(p\) elsewhere. The perfect-field display/Dieudonné equivalence identifies the reduction with the specified special \(A\)-group. Lau Remark 6.3 and Corollary 6.7 therefore produce its strict dimension-one lift; Proposition~\ref{ch05-lt-lift} identifies it with the Lubin--Tate group. This applies to \(p=2\) because Lau's classification \textbf{and Proposition 7.1} include the modified display unit there. Classification alone would not identify the crystal or its Hodge quotient.

\par\smallskip\noindent\textbf{Solve the comparison equation with its normalization}\quad\phantomsection\label{ch05-lt-solve-the-comparison-equation-with-its-normalization}

Lau Proposition 7.1 identifies the covariant crystal over the PD envelope with \(Q^{(\sigma)}\), its filtration with the image of \(\phi(Q)\), and its Frobenius with the semilinear map induced by \(\sigma(E\Phi^{-1})\). Put \[
D(u)=e_0(1-u/a)+\sum_{j\ne0}e_j,
\qquad \Phi(u)=\Phi(0)D(u).
\] Relative to the constant special Frobenius \(F_0\), the deformed Frobenius has multiplier \[
\frac{\sigma(E(u))}{p}\,\sigma(D(u))^{-1}.
\] The comparison \(C(u)\), directed \textbf{from the deformed covariant module to the constant module}, must satisfy \[
\frac{C(u)}{\sigma(C(u))}
=\frac p{\sigma(E(u))}\sigma(D(u)),\qquad C(0)=1.
\] Define \[
H(u)=\prod_{n\ge1}\frac{\sigma^n(E(u))}{p},
\qquad
G(u)=\prod_{n\ge1}\sigma^n(D(u)).
\] The products are defined in the \(u\)-adic rational coefficient algebra; their successive factors start in degree \(p^n\). They telescope under Frobenius, so \[
C(u)=G(u)/H(u)
\] solves the equation. The solution with constant term \(1\) is unique: a quotient of two solutions is fixed by \(\sigma\), and a least positive \(u\)-degree cannot equal a degree multiplied by \(p\).

This is the normalized crystalline comparison, not an arbitrary scalar identification. For clarity, the connection supplies an independent definition of this comparison. After extending the crystal to the rational formal neighborhood of \(u=0\), its integrable connection has a unique formal horizontal trivialization with value \(1\) at zero: solve the matrix differential equation coefficient by coefficient, dividing by the positive integer at each step, which is allowed in characteristic zero. Frobenius is horizontal. Applying Frobenius to this trivialization and correcting by the two Frobenius matrices gives another horizontal trivialization with the same value at zero. Uniqueness makes the trivialization Frobenius compatible, so it satisfies the displayed equation. The already proved uniqueness of that equation identifies it with \(G/H\). The explicit convergent evaluation below supplies the continuation to the ramified base. If the comparison is instead directed from the constant module to the deformed one, its multiplier is \(H/G\). Thus reversing the comparison direction replaces its multiplier by its reciprocal.

\par\smallskip\noindent\textbf{Convergence at \(u=b\)}\quad\phantomsection\label{ch05-lt-convergence-at-ub}

For every \(n\ge1\), all nonconstant terms of \(\sigma^n(E)(b)/p\) have positive valuation. A term of degree \(j<e\) has coefficient in \(pW\) and valuation at least \(jp^n\); the leading term has valuation \(e(p^n-1)>0\). These bounds tend to infinity with \(n\). Hence \[
H(b)\in A^\times.
\]

On the factor whose product indices satisfy \(n\equiv i\pmod f\), with \(1\le i\le f\) and \(i=f\) the zero class, the numerator is \[
g_i=\prod_{r\ge0}\left(1-\frac{b^{p^{i+fr}}}{t}\right)
\in B_i[1/p]^\times.
\] The denominator lemma shows convergence in the rational algebra. Once \(p^{i+fr}\ge e\), the factor and its inverse are integral units of \(B_i\): at equality its nonconstant reduction is nilpotent, and thereafter the reduction is \(1\). Thus only finitely many factors can alter a lattice.

The transported covariant lattice relative to the constant one is therefore given on this factor by multiplication by \(g_i\), since \(H(b)\) is a scalar integral unit. Theorem~\ref{ch05-lt-smith} computes this relative position.

\par\smallskip\noindent\textbf{Tangent exponent}\quad\phantomsection\label{ch05-lt-tangent-exponent}

The Hodge quotient is the structural multiplication map \[
\mu:A_{\rm act}\otimes_{\mathbf Z_p}A_{\rm base}\to A,\qquad a\mapsto b.
\] The corresponding constant covariant quotient is \(L\). Under the normalized comparison its tangent lattice is multiplied by \(\mu(C(b))\). Each nontrivial numerator factor becomes \(1-b^{p^n-1}\), an integral unit, and their product converges to a unit; factors outside the structural component become 1. The denominator \(H(b)\) is a unit too. Consequently \[
t_G=L=\Omega^\vee,\qquad \alpha(A)=0.
\] This holds for every finite extension and every prime. It is equality of lattices in the chosen normalized rational line; changing an integral generator only multiplies by a unit. Multiplying a rational comparison by \(b^r\), on the other hand, would change its normalization and shift the exponent by \(r\).

\end{proof}

\subsection{Every elementary divisor and the sharp equality criterion}

\begin{theorem}[Every elementary divisor and the sharp equality criterion]\label{ch05-lt-smith}

\smallskip

Use the same setup and normalization. On factor \(i\), \(1\le i\le f\), with \(i=f\) representing the zero residue class, put \[
\begin{gathered}
\beta_{i,j}=p^{i+(j-1)f},\qquad
S_{i,0}=0,\qquad S_{i,j}=\sum_{h=1}^j\beta_{i,h},\\
d_{i,j}=\max\{0,e-S_{i,j-1}-j\beta_{i,j}\}.
\end{gathered}
\] For each positive \(d_{i,j}\), the relative elementary exponents contain one copy of \(-d_{i,j}\) and one copy of \(+d_{i,j}\). If \(r_i\) such values are positive, the other \(e-2r_i\) exponents on the factor are zero. The full multiset is the union over all \(f\) factors; equal values arising on different factors have the sum of those multiplicities. The contravariant comparison has the same multiset.

The formula holds for every Eisenstein equation and every prime, including \(2\). Its largest magnitude is \(\max(0,e-p)\). Therefore \[
M_{\rm dR}=M_{\rm const}\quad\Longleftrightarrow\quad e\le p.
\] For every prime, \(A=\mathbf Z_p[\pi]\), \(\pi^{p+1}=p\), has exactly one pair \(-1,+1\), together with \(p-1\) zero exponents, while its tangent lattice still equals \(L\).

\end{theorem}

\emph{Proof idea.} The denominator lemma reduces the negative exponents to a finite Hankel matrix. Every determinantal valuation is attained by one anti-diagonal monomial with coefficient \(\pm1\). A finite lower-Toeplitz identity gives the same Smith invariants for reciprocal coefficients, so the positive exponents and their multiplicities are proved independently of any assumed symmetry.

\begin{proof}\label{ch05-lt-proof-10}

We prove that each positive \(d_{i,j}\) contributes one negative and one positive exponent on its factor. Equal values from different factors have the sum of their multiplicities.

Fix one factor over the complete base DVR \(V=A_{\rm base}\) and put \[
\beta_j=p^{i+(j-1)f},\quad q_j=b^{\beta_j},\quad
S_j=\sum_{r=1}^j\beta_r,\quad S_0=0.
\] Then \(\beta_1\ge2\) and \(\beta_j\) strictly increases. Set \[
c(z)=\prod_{j\ge1}(1-q_jz)=\sum_{m\ge0}c_mz^m,
\qquad h(z)=c(z)^{-1}=\sum_{m\ge0}h_mz^m.
\] The elementary-symmetric coefficient \(c_m\) has valuation exactly \(S_m\): its unique least-valuation monomial uses \(q_1,\ldots,q_m\). The complete-symmetric coefficient \(h_m\) has valuation exactly \(m\beta_1\): its unique least-valuation monomial is \(q_1^m\). These statements include residue characteristic \(2\), because the leading coefficients are \(\pm1\).

\par\smallskip\noindent\textbf{All polar terms reduce to one Hankel matrix}\quad\phantomsection\label{ch05-lt-all-polar-terms-reduce-to-one-hankel-matrix}

The denominator lemma gives \(t^{-m}\in p^{-\lceil m/e\rceil}B\). For \(m\ge e\), \[
e\lceil m/e\rceil\le m+e-1\le2m-1,
\] while \(v(c_m)\ge2m\) and \(v(h_m)\ge2m\). Thus every index \(m\ge e\) term in \(c(t^{-1})\) and \(h(t^{-1})\) is integral. Both series converge since coefficient valuations minus denominator bounds tend to infinity. In particular \[
g=c(t^{-1}),\quad g^{-1}=h(t^{-1})\in p^{-1}B,
\qquad pB\subset gB\subset p^{-1}B.
\]

Write \(t^e=-pU(t)\), with \(U\in B^\times\). For \(1\le m<e\), \[
pt^{-m}=-t^{e-m}U(t)^{-1}.
\] Therefore \(x\mapsto pgx\bmod pB\) differs by multiplication by the integral unit \(-U^{-1}\) from multiplication by \[
Z(t)=\sum_{m=1}^{e-1}c_mt^{e-m}
\] in \((V/pV)[t]/t^e\). With rows ordered by \(t^{e-r}\), \(1\le r\le e\), and columns by \(t^{s-1}\), \(1\le s\le e\), its matrix is \[
H_c=(c_{r+s-1})_{1\le r,s\le e}\pmod p.
\] Entries of index at least \(e\) vanish modulo \(p\) because their valuations are at least \(e\).

If the relative lattice exponents of \(gB\) against \(B\) are \(\lambda_1,\ldots,\lambda_e\), then \((gB+B)/B\) has cyclic summands of lengths \(-\lambda_j\) for \(\lambda_j<0\). Multiplication by \(p\) identifies this quotient with the image of \(pg:B\to B/pB\). Hence, if \(H_c\) has Smith valuations \(k_j\), the negative exponents are \[
-\max(0,e-k_j)
\] for the positive entries in that list. This is an exact identification of modules, not only a bound on entries.

\par\smallskip\noindent\textbf{Every determinantal valuation}\quad\phantomsection\label{ch05-lt-every-determinantal-valuation}

Take any \(j\times j\) minor of \(H_c\), with increasing positive row indices \(r_1,\ldots,r_j\) and column indices \(s_1,\ldots,s_j\). Every monomial in its symmetric-polynomial expansion has degree \[
D=\sum r_a+\sum s_a-j\ge j^2.
\] Every variable \(q_\nu\) occurs at most \(j\) times, since each elementary-symmetric factor is squarefree in those variables. Under the constraints of degree at least \(j^2\) and multiplicity at most \(j\), the smallest possible valuation is \(jS_j\), using the first \(j\) variables each \(j\) times. Thus every \(j\times j\) minor has valuation at least \(jS_j\).

In the leading \(j\times j\) minor, the monomial \((q_1\cdots q_j)^j\) occurs exactly once. Every one of its \(j\) elementary-symmetric factors must contain all \(j\) variables. Total degree is \(j^2\), so every factor must be \(c_j\). The only such permutation is the anti-diagonal \(r+s-1=j\). Its coefficient is \(\pm1\), and no cancellation is possible, including at \(p=2\). Therefore the leading minor has valuation exactly \(jS_j\).

The minimum valuation of the \(j\)-minors is consequently \[
\Delta_j=jS_j.
\] The Smith valuations of \(H_c\) are \[
k_j=\Delta_j-\Delta_{j-1}=S_{j-1}+j\beta_j.
\] They strictly increase. The negative relative exponents are exactly \[
-d_j,\qquad d_j=e-S_{j-1}-j\beta_j>0,
\] each once.

\par\smallskip\noindent\textbf{Positive exponents, without assuming symmetry}\quad\phantomsection\label{ch05-lt-positive-exponents-without-assuming-symmetry}

The reciprocal coefficients give the same finite Hankel Smith invariants. The formal identity \[
\frac{h(x)-h(y)}{x-y}
=-h(x)h(y)\frac{c(x)-c(y)}{x-y}
\] implies \[
H_h=-L_hH_cL_h^{\mathsf T}.
\] Here \(H_h=(h_{r+s-1})\), and \(L_h\) is the lower triangular Toeplitz matrix whose \((r,s)\)-entry is \(h_{r-s}\) if \(r\ge s\), and zero otherwise. This identity holds exactly for every finite leading square block: coefficients of degree \(r-1,s-1\) only use smaller indices. Since \(h_0=1\), \(L_h\) is unimodular over \(V\). Thus \(H_h\) and \(H_c\) have identical Smith valuations.

Applying the preceding Hankel reduction to \(g^{-1}\) shows that its negative exponents are again \(-d_j\). These are the negatives of the positive exponents of the original comparison. Therefore the complete nonzero multiset is \[
\{-d_j,+d_j:d_j>0\},
\] each pair once. If \(r\) values \(d_j\) are positive, the remaining \(e-2r\) exponents are zero. The count is nonnegative: \(k_r\ge2r\) and \(k_r<e\), so \(2r<e\). Rank \(e\) leaves no further exponents.

Restoring \(i\), this is \[
\beta_{i,j}=p^{i+(j-1)f},\qquad
d_{i,j}=\max\{0,e-S_{i,j-1}-j \beta_{i,j}\}.
\] There are exactly \(e\) exponents on each factor and \(ef\) overall. Integral duality negates every exponent; the paired multiset is unchanged, proving the contravariant assertion. The proof depends on the Eisenstein divisibilities and the unit \(U\), and on no other Eisenstein coefficient.

\par\smallskip\noindent\textbf{Thresholds and examples}\quad\phantomsection\label{ch05-lt-thresholds-counterexample-and-adverse-controls}

The largest magnitude on factor \(i\) is \(\max(0,e-p^i)\), and globally it is \(\max(0,e-p)\). All exponents vanish exactly when \(e\le p\). Then both comparison matrix and inverse are integral, so the two full lattices agree.

For \(A=\mathbf Z_p[\pi]\), \(\pi^{p+1}=p\), one has \(f=1,e=p+1\). Exactly one pair is nonzero: \(-1,+1\), with \(p-1\) zero exponents. Thus the full lattices are unequal for every prime, including \(2\), while Theorem~\ref{ch05-lt-comparison} still gives \(\alpha=0\). This gives the asserted full-lattice counterexample.

The equality endpoint is \(e=p\), and the first failure is \(e=p+1\). An example with several pairs is \(p=2,f=1,e=13\), giving \(d_1=11,d_2=3\) and exponents \(-11,-3,0^{\times9},3,11\). For \(p=2,f=2,e=13\), factor \(i=1\) contributes \(\pm11\) and factor \(i=2\) contributes \(\pm9\); the zero residue class is \(i=f=2\), not \(i=0\) with \(p^0=1\).

The sum of exponents is zero, but that alone cannot imply equality. Even \[
\begin{pmatrix}1&b^{-1}\\0&1\end{pmatrix}
\] has unit determinant and unequal lattices. The full Smith argument, not a determinant or a list of tests, establishes the theorem.

\end{proof}

\subsection{General-base truncated co-Lie transitions}

\begin{theorem}[General-base truncated co-Lie transitions]\label{ch05-lt-colie}

Let \(p^N\mathcal O_S=0\), \(N\ge1\), and let \(G/S\) be truncated Barsotti--Tate of level \(n\ge N\). Set \[
\ell_G=e^*L_{G/S},\quad n_G=H^{-1}(\ell_G),\quad
\omega_G=H^0(\ell_G).
\] Both \(n_G\) and \(\omega_G\) are finite locally free of the same rank. For \(n\ge n'\ge N\), inclusion \(G[p^{n'}]\hookrightarrow G\) gives an isomorphism on \(\omega\), and its map on \(n\) is zero when \(n-n'\ge N\). The projection \([p^{n-n'}]:G\to G[p^{n'}]\) gives an isomorphism on \(n\), and its map on \(\omega\) is zero when \(n-n'\ge N\). For \(n\ge2N\), the boundary map gives \(\omega_G\simeq n_G\).

\end{theorem}

Illusie's theorem gives the two transition isomorphisms and the two vanishings, including equality endpoints \cite[Proposition 2.2.1(b),(c), pp.~158--159]{TomeACh04Illusie1985}. The boundary deduction is Remark 2.2.6, p.~165, checked with the erratum \cite{Ch5IllusieErratum}.

\begin{proof}\label{ch05-lt-proof-11}

Let \(p^N\mathcal O_S=0\), \(N\ge1\), and let \(G/S\) be truncated Barsotti--Tate of level \(n\ge N\). Put \[
\ell_G=e^*L_{G/S},\qquad n_G=H^{-1}(\ell_G),\qquad
\omega_G=H^0(\ell_G).
\] Illusie proves the transition statements in \cite[Proposition 2.2.1(b),(c), pp.~158--159]{TomeACh04Illusie1985}. Over this arbitrary base, including \(n=N\), \(\omega_G,n_G\) are finite locally free of the same rank. For \(n\ge n'\ge N\):

\begin{itemize}
\item
  Inclusion \(j:G[p^{n'}]\hookrightarrow G\) induces an isomorphism \(\omega_G\to\omega_{G[p^{n'}]}\). If \(n-n'\ge N\), its map \(n_G\to n_{G[p^{n'}]}\) is zero.
\item
  Projection \(q=[p^{n-n'}]:G\twoheadrightarrow G[p^{n'}]\) induces an isomorphism \(n_{G[p^{n'}]}\to n_G\). If \(n-n'\ge N\), its map \(\omega_{G[p^{n'}]}\to\omega_G\) is zero.
\end{itemize}

These are the exact closed inequalities in the original printed proposition. Strict inequalities are not substituted at \(n'=N\) or \(n-n'=N\).

For \(n\ge2N\), put \(H=G[p^{2N}]\) and \(J=G[p^N]\). The sequence \[
0\longrightarrow J\longrightarrow H\xrightarrow{p^N}J\longrightarrow0
\] gives the co-Lie triangle and its six-term cohomology sequence. The two transition vanishings and two transition isomorphisms force the boundary \[
\delta:n_J\xrightarrow{\sim}\omega_J.
\] This is Illusie Remark 2.2.6, p.~165. Transporting \(n_J\) to \(n_G\) by projection and \(\omega_G\) to \(\omega_J\) by inclusion proves \(\omega_G\simeq n_G\) for \(n\ge2N\). This is an isomorphism of cohomology modules, not a canonical global splitting of the entire co-Lie complex.

The erratum \cite{Ch5IllusieErratum} changes \(L/V\) to \(L/F\) in a preceding proof on p.~165. It does not alter these level hypotheses, maps or the boundary isomorphism. 

For sharpness take \(G=\mu_{p^n}\) over \(\mathbf Z/p^N\): \[
\ell_G=[\mathcal O_S\xrightarrow{p^n}\mathcal O_S].
\] For \(n<N\), \(\omega_G=\mathcal O_S/p^n\) is generally not locally free. For \(n,n'\ge N\), the inclusion is \(1\) in degree zero and \(p^{n-n'}\) in degree \(-1\); projection has the reverse pair. Thus the vanishings need the gap \(n-n'\ge N\). This also checks the equality endpoints and \(p=2\). Equal ranks alone would not imply the boundary isomorphism.

\end{proof}

\subsection{Covariance and integral distinctions}
\begin{remark}[Integral structures]\label{ch05-lt-proof-12}
The following calculations distinguish the integral structures used above.
\begin{itemize}
\item
  The contravariant special module with \(F^f=a\) has slope \(1/(ef)\); its covariant dual has slope \(1-1/(ef)\).
\item
  An invertible \(A\)-module has \(W\)-rank \(e\). The full module \(\Omega\otimes_{\mathbf Z_p}W\) has \(W\)-rank \(ef\), which differs when \(f>1\).
\item
  The componentwise Frobenius-equivariant Hom condition is \(x_{j-1}F_j=F'_jx_j\). One rational coefficient determines the others; all component integrality conditions remain necessary.
\item
  Intersections of two full lattices in the same isocrystal, both stable under \(F,V\), are full and stable under \(F,V\). A common effective lattice is not equality of the original lattices.
\item
  For \(e>1\), \(\Omega/p\Omega\) has \(A\)-length \(e\) whereas \(\Omega/\pi\Omega\) has length one.
\item
  The integral \(\mathbf Z_p\)-dual of \(A\), realized by trace, is the inverse different. For a monogenic Eisenstein presentation over \(W\), the relative trace dual is \(E_0'(\pi)^{-1}A\), by the interpolation identities for \(\operatorname{Tr}(\pi^r/E_0'(\pi))\). An unrecorded replacement of this dual by \(A\) can shift an exponent.
\item
  The multiplication quotient is \(\mu(x\otimes y)=xy\); the window Hodge quotient is finite free. PD stability, PD nilpotence and full-lattice equality have the distinct bounds in Proposition~\ref{ch05-lt-pd} and Theorem~\ref{ch05-lt-smith}.
\item
  Dual comparisons negate their elementary exponents. The multiset agrees here because pairing was proved, not because covariance never matters.
\end{itemize}
\end{remark}

%% file: chapters/ch05_open_filtered_questions.tex
\subsection{Crystalline arrows, ordinary data and adic lifting}
\label{subsec:ch05-open-filtered-questions}

\paragraph{The extra crystalline arrows remain a separate question.}
\label{q:ch05-source-two-crystalline-triangles}
Cote~8, scan~2 \cite{GrothCote8} draws morphisms \(\varphi:S_{\rm cris}\to S_{\rm zar}\)
and \(\varepsilon:S_{\rm zar}\to S_{\rm cris}\), with
\(\varphi\varepsilon=F_S\). Scan~004 uses the crystalline site
over \(\mathbf F_p\), for finite locally free groups killed by
\(p\), and proposes
\[
 A_F\xrightarrow{i_{\rm I}}D^{(p)}
 \xrightarrow{\pi_{\rm I}}A_V\longrightarrow A_F[1],
 \qquad
 A_V\xrightarrow{i_{\rm II}}D
 \xrightarrow{\pi_{\rm II}}A_F\longrightarrow A_V[1],
\]
where \(A_F=[\mathcal M^{(p)}\xrightarrow{F}\mathcal M]\) and
\(A_V=[\mathcal M\xrightarrow{V}\mathcal M^{(p)}]\).
It proposes \(\varphi^*(\ell[-1])=A_F\) and
\(\varphi^*(\check\ell')=A_V\).
Scan~006 specifies the further factorizations
\begin{align*}
 F_{\Delta^*}&:
 (\Delta^*)^{(p)}\xrightarrow{\pi_0^{(p)}}(\check\ell')^{(p)}
 \xrightarrow{\varepsilon^*i_{\rm II}}\Delta^*,\\
 V_{\Delta^*}&:
 \Delta^*\xrightarrow{\varepsilon^*\pi_{\rm II}}\ell^{(p)}[-1]
 \xrightarrow{i_0^{(p)}}(\Delta^*)^{(p)}.
\end{align*}
The question is to construct and compare these two crystalline
triangles and their arrows in one fixed convention, retaining the
Frobenius twists and shift signs. The all-base Hodge triangle by
itself does not answer that additional question.
The displayed relation \(\varepsilon^*(\pi_{\rm II})i_0\) versus
\(V_\ell[-1]\) is written with a crossed equality on scan~6,
but used as an equality later on that same page; scan~4 quotes
an equality. That source conflict is retained. The large
cancellation on scan~5 covers its data (a)--(d), and is not
removed by the later constructions.

Scan~010 changes the crystalline base to \(\mathbf Z_p\), permits
groups not necessarily killed by \(p\), and asks to lift the
filtration to a PD thickening \(S'\):
\[
 \overline\ell[-1]\longrightarrow\Delta^*(S')
 \longrightarrow\overline{\check\ell'}\longrightarrow\overline\ell.
\]
Its asserted derived reduction must first be normalized as above.
This finite-flat filtered-complex question includes no separately
printed nilpotence assumption on the divided powers. A BT deformation
equivalence at its own hypotheses does not by itself prove it.

\input{his/ch05-filtered-pd-question.tex}

\subsection{The ordinary and adic questions}

\paragraph{The BT group killed by \(p\) question.}
\label{q:ch05-source-bt1-filtration}
Cote~8, scans~13--14 \cite{GrothCote8} concerns truncated BT groups killed by \(p\),
with exact \(F,V\) sequences. It records
\[
 0\to\omega\to M\to\nu'\to0,
 \qquad 0\to n\to M\to t'\to0,
\]
where \(\omega=H^0\ell\), \(n=H^{-1}\ell\),
\(t'=H^0\check\ell'\), and \(\nu'=H^1\check\ell'\).
The proposed conditions identify \(\varphi^*\omega\) with
\(\operatorname{Im}V\) and \(\varphi^*n\) with
\(\ker F\); the page then identifies \(n\) with \(\omega\)
and \(t'\) with \(\nu'\). It asks whether
\((\mathcal M,F,V)\) alone recovers all of the filtered datum.
The maps retained on scan~14 are
\(V_\omega:\omega\to\omega^{(p)}\) and
\(F_{t'}:t'^{(p)}\to t'\), with
\(\omega^{(p)}=\operatorname{Im}V_M\) and
\(t'^{(p)}=\operatorname{Coker}V_M\).
The known finite-level differential statements are
Proposition~\ref{prop:ch05-source-bt-range}; they do not constitute
an equivalence with an uncompleted category of this data.

\paragraph{The ordinary six-datum question.}
\label{q:ch05-source-ordinary-category}
In cote~8, scan~25 \cite{GrothCote8}, \(S_0\) is smooth over a perfect field \(k\),
\(S\) is a formally smooth formal \(W(k)\)-lift, and
\(F_S\) is compatible with Witt Frobenius and lifts the absolute
Frobenius of \(S_0\). Its proposed category
\(\mathcal C_{S,F_S}\) consists of the following data:
\begin{enumerate}
\item Twisted-constant \(p\)-adic sheaves \(P',Q'\), locally
free of finite type.
\item An extension
\[
 0\to Q'\otimes_{\mathbf Z_p}\mathcal O_S\to M
 \to P'\otimes_{\mathbf Z_p}\mathcal O_S\to0.
\]
\item An integrable connection \(\nabla\) on \(M\), compatible
with this extension and with the canonical connections on its ends.
\item A horizontal map \(F_M:F_S^*M\to M\), inducing the
canonical \(F_{Q'}\) on the subobject and \(pF_{P'}\) on the
quotient.
\item A splitting \(\mathrm{Fil}_0\) of the extension modulo
\(p\), compatible with \(F_{M_0}\). The splitting need not be
horizontal. The previous two-step-filtration wording is canceled.
\end{enumerate}
The page asks whether its contravariant functor
\[
 \mathbb D:\operatorname{BTO}(S_0)^{\rm op}
       \longrightarrow\mathcal C_{S,F_S}
\]
is an equivalence. This remains a question at this exact source
scope. The page does not separately define morphisms, impose a
quasi-nilpotence or admissibility condition, or specify a bound on
\(p\). Defining morphisms to preserve every displayed structure
would be an explicit modern completion; it is not an additional
line read from the manuscript. No exact human theorem identifying
this entire category has been established here.

\paragraph{The adic filtered-lifting and Tate questions.}
\label{q:ch05-source-adic-filter}
Cote~6, scan~31 \cite{GrothCote6} proposes, for a BT group \(\phi\) over a base with
all residue characteristics \(p\),
\[
 0\longrightarrow t_{\phi^D}^{\vee}\longrightarrow H(\phi)
       \longrightarrow t_\phi\longrightarrow0.
\]
Its formal-additive coefficient object for a suggested group
\(H^2\) interpretation is expressly left undefined there.
The sheet retracts invariance of the whole universal extension
under unrestricted infinitesimal variation. It tentatively retains
a first-order possibility and the ordinary ind-étale-by-toric
case.

The next sheet, cote~6, scan~32 \cite{GrothCote6}, assumes that \(A\) is noetherian,
\(J\)-adic, separated and complete, with all residue
characteristics of \(A/J\) equal to \(p\). Its complete-DVR
example permits mixed characteristic. The filtered-lifting question
is restricted to the special ordinary structure just mentioned,
over a perfect residue field \(k\). It asks whether lifting the
group to \(A\) is equivalent to lifting the displayed filtration
of \(M\otimes_{W(k)}k\) to one of type \((g,g^*)\) on
\(M\otimes_{W(k)}A\), where \(M\) is the special-fiber
Dieudonn\'e module. The rank is written \(g+g'\) in one place;
the two source symbols are retained.
The following sentence separately asks for the generic-fiber Tate
module in terms of that filtered datum. A third question asks what
the invariant retains for more general BT groups.

These are definite questions with the base hypotheses stated on the sheets.
The sheet does not supply a chosen \(W(k)\to A\), PD structure,
ramification bound, admissibility condition, or Tate-recovery
functor. In particular the displayed scalar extension requires a
choice of its ring map before it is a mathematical datum.

\paragraph{Precise positive cases available for these questions.}
Theorem~\ref{thm:ch05-three-deformation-scopes} supplies the known
Grothendieck--Messing classification for a PD ring \((B,I,\gamma)\)
with \(p^N B=0\), \(R=B/I\), and the \emph{full} contravariant
BBM crystal. The target retains a BT group over \(R\) and a direct
summand of its evaluated crystal lifting the Hodge submodule.
It is an equivalence for connected groups, for groups with
connected Cartier dual, or for all groups when a bounded divided
power filtration vanishes locally. The first two cases do not
require nilpotent divided powers. These statements include \(p=2\)
and do not require noetherianity. Their human routes are
Grothendieck's Nice address, \S4, pp.~433--434, and Lau,
Remark~2.6, p.~11 of the 14 June 2010 version
\cite{TomeACh05GrothendieckNice1971,TomeACh05LauSmoothness2010}.

For a \(p\)-adically separated complete ring \(A\), the complete
Hodge-pair category in Definition~\ref{def:ch05-hodge-pairs}
retains \(G_0/A\!\bmod p\) and a Hodge summand in the inverse
limit of the full crystalline evaluations with their canonical
divided powers. Theorem~\ref{thm:ch05-complete-reconstruction}
gives an equivalence at odd \(p\), faithfulness at every \(p\),
and full faithfulness after inverting \(p\).
Its integral functor on the whole BT category is fully faithful
exactly when \(p\geq3\), or when \(p=2\) and \(2A=0\);
at \(2\) the Hom cokernels are annihilated by \(2\).
The rational assertion is Grothendieck's Nice address, \S5,
pp.~434--435; the complete criterion has the proof and separate
human inputs given in that theorem.
These positive cases specify their categories and ring hypotheses.
They do not automatically identify the six-datum category above,
or answer the generic Tate-recovery question for every adic DVR.

\paragraph{The elliptic parameter boundary.}
Cote~6, scans~34--36 \cite{GrothCote6} treats good ordinary reduction over a complete
DVR \(A\), with fraction field \(K\) and residue characteristic
\(p\). In characteristic zero it uses an unramified rank-one
quotient \(L\) and
\[
 0\to L^\vee(1)\to T_p(E_{\overline K})\to L\to0,
 \qquad
 H^1(K,L^{-2}\otimes T_p\mathbf G_m).
\]
The separably closed residue-field case gives its inverse-limit
Kummer expression. The good-reduction term is printed
\(L^{-2}\otimes A^{**}\), but the small definition of
\(A^{**}\) is not legible enough to identify it with a specified
unit subgroup or completion. In characteristic \(p\), the
notation \(T_p(E_K)\) means the full associated BT group, as
scan~37 explicitly says; it retains the multiplicative connected
part. The parameter-to-model classification and the exact meaning
of \(A^{**}\) therefore remain questions at this manuscript scope.

\subsection{Formal isogenies and the simple locus}

\begin{remark}[Separate isogeny and moduli questions]
\label{ch05-genus2-mixed-scope}
The proposition refutes the implication from a mixed elliptic-product
isogeny to an actual abelian-product isomorphism. It even supplies an
isomorphism of the corresponding formal groups. The separate
formal-isogeny question concerns abelian varieties of $p$-rank zero over
an algebraically closed field of characteristic $p$: does isogeny of
their connected formal groups imply isogeny of the abelian varieties?
The example here has $p$-rank one and does not address that question;
its abelian isogeny is explicit.

For a moduli locus $N$ of genus-two Jacobians with the indicated mixed
formal type, the proposed existence of a nonempty open subset
$U\subset N$ consisting of simple abelian varieties is another assertion.
This Jacobian is itself isogenous to an elliptic product, and no claim of
geometric simplicity follows from its failure to be isomorphic to a
product. Questions about the simple locus require a separate moduli
argument; countability of a collection of isogeny loci alone supplies
no assertion that their union is closed. The present counterexample
requires no uncountability hypothesis.
\end{remark}

\subsection{Affine duality and a deformation coefficient}

\paragraph{The coefficient category in the Picard formula.}
\label{q:ch05-affine-picard-duality-category}
For an abelian scheme \(A/S\) and a finite-type multiplicative-type
group \(T/S\), Theorem~\ref{thm:ch05-weil-barsotti-multiplicative-coefficients}
identifies the fppf extension sheaf with the homomorphism sheaf
from the character sheaf \(D(T)\) to \(\operatorname{Pic}^0_{A/S}\).
Proposition~\ref{prop:ch05-picard-component-correction} explains why
the full Picard functor cannot replace its identity component.
The coefficient in cote~133, scan~42 (his p.~41), is described
more broadly as commutative affine
\cite{GrothCote133}.
For that broader coefficient, which specified duality category and
additional hypotheses make the proposed extension--Picard formula
meaningful and valid? Its symbol \(D\) must be defined in that
category. The theorem for multiplicative-type coefficients does not
by itself answer this separate question.

\paragraph{The marginal \(\operatorname{Hom}(\omega,J)\) term.}
\label{q:ch05-deformation-margin-coefficient}
Cote~129, scan~95 (his p.~96, archive sheet~94), retains
a marginal \(\operatorname{Hom}(\omega,J)\) expression beside
the deformation formulas. The precise known statement is
Theorem~\ref{thm:ch05-source-illusie-deformations}: for a discrete
commutative ring \(R\), it uses the equivariant coefficient
\[
 C_H={}_R\ell_{H_0}^{\vee}
       \otimes_{\mathcal O_{S_0}}^L J,
 \qquad J\subseteq K,\qquad JK=0,
\]
and the indicated Ext groups of sheaves of \(R\)-modules on the
big Zariski site. Here \(J\) and \(K\) define
\(S\hookrightarrow S'\) and \(S_0\hookrightarrow S'\),
respectively. This is the human placement from Illusie,
\S\S3.0--3.2, printed pp.~166--168
\cite{TomeACh04Illusie1985}.
Which particular deformation problem and degree does the marginal
term intend, and under what additional hypotheses can it be
identified with the corresponding group from this complex?
The missing source identification is retained; neither an
\(\mathcal O\)-linear replacement of all the Ext groups nor
removal of the \(R\)-action is asserted.

\subsection{The two remaining representability formulations}
\label{q:ch05-representability-remaining-implications}

Take the conditions in their final form on cote~131, his pp.~13
and~15 (scans~14 and~16), with actual modularity in
condition~7, the finite universal Artinian requirement in
condition~5, and the minimal-field-of-definition requirement
\cite{GrothCote131}.
Two questions must be distinguished.

First, do conditions~1--6 together with the literal unrestricted
condition~8 imply condition~7? Theorem~\ref{ch05:repr-H-counterexample}
proves failure of generization with condition~8 only on locally
finite-type test schemes. Thus its counterexample does not answer
this unrestricted implication, as explained in
Remark~\ref{ch05:repr-L2-binding-boundary}.

Second, after restricting condition~8 to locally finite-type test
schemes, does the resulting full list, including condition~7,
give a necessary and sufficient criterion for a separated locally
quasi-finite representative at the stated source hypotheses?
Proposition~\ref{ch05:repr-finite-type-repair} proves the relevant
openness assertion for represented functors at its explicit
hypotheses; it does not prove this whole amended criterion.
Proposition~\ref{prop:ch05-terminal-functor-eight-condition-counterexample}
already shows that unrestricted condition~8 is not necessary even
for the terminal represented functor. Accordingly the original
unrestricted equivalence is refuted, while these two formulations
remain questions. Murre's printed unramified criterion and the
separately announced locally quasi-finite analogue retain their
distinct scopes \cite[pp.~246--247]{TomeACh05Murre1966}.

%% file: chapters/01_cartier_pairing.tex
\chapter[Cartier trace and curve Frobenius]{Cartier trace, exact-form duality and curve Frobenius}
\label{sec:cartier-trace-pairing}

\noindent\textit{Methods:} Monic division; finite duality and Cartier trace; determinant and Pfaffian identities; Hodge and conjugate filtrations.

\sourceplace{93}{177--186}

Top-degree Cartier is the trace on dualizing forms for relative
Frobenius. We use its local coefficient formula to construct perfect
pairings on exact forms, to determine their determinant normalization,
and to distinguish the two Frobenius ranks attached to a proper smooth
curve.

The pairings below are perfect over arbitrary coefficient rings. Their
normalizations distinguish the intrinsic Pfaffian from an ordered-basis
trivialization, and in characteristic two they place the canonical
square root on the Frobenius twist. For proper smooth curves, the same
trace identifies the two filtrations and explains why full de Rham
Frobenius always has rank equal to the genus, even when coherent
Frobenius does not.

The arguments have five steps.
\begin{enumerate}
\item Monic division gives bounded monomial bases. The top-coefficient
functional pairs complementary monomials, so it realizes finite duality.
\item The identity \(C\dd=0\) descends \(C(f\,\dd g)\) to functions
modulo constants. Direct differentiation gives the anti-diagonal
\(i+j=p\), with unit entries.
\item A single matching contributes to the Pfaffian. Its coefficient
fixes the normalization; an integral polynomial identity and a separate
connected-fiber argument prove coordinate invariance.
\item In characteristic two this rank-one pairing squares to the
canonical line on the twist. A norm valuation obstructs a square root
on an explicit conic, while a separably closed imperfect field tests
the quantifier on the base field.
\item Splittings of the de Rham complex descend from \(\mathbf F_p\)
and make exact-form duality perfect over the coefficient ring. On a
curve, the two exact sequences and trace transitivity then give the
transpose maps and their kernels.
\end{enumerate}

The finite duality, Cartier and proper smooth duality theorems used
below are classical. We state their precise forms before making the
calculations which repair the signs, coefficients and hypotheses in
the historical discussion.

\section{The coefficient ring and the duality trace}
\label{subsec:c-trace-local}

Let \(A\to B\) be a homomorphism of rings of characteristic \(p>0\).
We distinguish the Frobenius twist from the image of its relative
Frobenius:
\[
B'=B\otimes_{A,F_A}A,\qquad
F:B'\longrightarrow B,\quad b\otimes a\longmapsto b^pa,
\qquad \Lambda=A[B^p]\subset B.
\]
Write \(i(b)=b\otimes1\). The coefficient module in degree \(j\) is
\begin{equation}
E_\Lambda^j
=\Omega^j_{B'/A}\otimes_{B',F}\Lambda
\simeq \Omega^j_{B/A}\otimes_{B,F_B}\Lambda .
\label{eq:c-trace-twisted-line}
\end{equation}
The map on scalars in the last expression is \(b\mapsto b^p\).
It is not a retraction of \(\Lambda\subset B\).

\begin{lemma}[Finite differential bases]
\label{lem:c-trace-differential-basis}
Assume \(B\) is of finite type over \(\Lambda\). If
\(\dd x_1,\ldots,\dd x_n\) is a \(B\)-basis of
\(\Omega^1_{B/A}\), the monomials \(x^\alpha\), with
\(0\leq\alpha_i<p\), are a \(\Lambda\)-basis of \(B\).
Under the same finite-type hypothesis, local freeness of
\(\Omega^1_{B/A}\) of finite rank therefore supplies local \(p\)-bases.
\end{lemma}

This is the finite-type criterion of EGA
\citep[0\textsubscript{IV}, 21.1.5--21.1.7,
pp.~155--156]{TomeAEGAIV1}. The coefficient ring is essential:
every \(A\)-derivation of \(B\) kills \(\Lambda\).
For example, independence of the indicated monomials follows by
applying the derivations dual to the \(\dd x_i\) to a relation and
selecting a componentwise maximal exponent. The resulting coefficient
is multiplied by \(\prod_i\alpha_i!\), a unit. The finite-type premise
is retained when passing to local charts.

Now let \(f:X\to S\) be smooth of pure relative dimension \(n\), with
\(S\) of characteristic \(p\). Put
\[
X'=X\times_{S,F_S}S,\qquad
\pi:X'\to X,\qquad F=F_{X/S}:X\to X',\qquad g:X'\to S,
\]
and \(\omega=\Omega^n_{X/S}\), \(\omega'=\Omega^n_{X'/S}\).
The relative Frobenius is finite locally free of rank \(p^n\).
Its image identifies \(\mathcal O_{X'}\) with the local ring
\(\Lambda\) above, even when \(S\) is nonreduced.

We use the ordered coefficient-extraction residue along every local
section, including after étale base change. In particular, in ordered
parameters \(t_1,\ldots,t_n\), the residue of
\[
\left[\frac{\dd t_1\wedge\cdots\wedge\dd t_n}
{t_1,\ldots,t_n}\right]
\quad\hbox{is }1.
\]
Over a noetherian base this characterizes Verdier's isomorphism
\(\omega[n]\simeq f^!\mathcal O_S\)
\citep[Proposition 4.2.2 and Theorem 5.4.8,
pp.~22--23 and 29]{TomeANayakSastry2019}.
The proper traces below are the adjunction counits with this
normalization. For proper smooth morphisms over noetherian schemes,
these identifications and traces commute with arbitrary base change,
including nonflat Frobenius on the base
\citep[Remark 2.3.2, equation (2.5), and Theorem 2.3.5,
pp.~738--740]{TomeASastry2004}.

\begin{theorem}[Cartier as a finite duality trace]
\label{thm:c-trace-cartier}
The finite duality trace \(F_*\omega\to\omega'\) is top-degree
Cartier. In local \(p\)-basis coordinates, write
\(h=\sum_{\alpha_i<p}b_\alpha x^\alpha\), with
\(b_\alpha\in\mathcal O_{X'}\). Then
\begin{equation}
C(h\,\dd x_1\wedge\cdots\wedge\dd x_n)
=b_{(p-1,\ldots,p-1)}
  \dd x'_1\wedge\cdots\wedge\dd x'_n ,
\qquad x'_i=i(x_i).
\label{eq:c-trace-extraction}
\end{equation}
The finite duality identification is
\begin{equation}
F_*\omega \xrightarrow{\ \sim\ }
\mathcal H\!om_{\mathcal O_{X'}}
       (F_*\mathcal O_X,\omega'),\qquad
\eta\longmapsto\bigl(b\longmapsto C(b\eta)\bigr);
\label{eq:c-trace-adjunction}
\end{equation}
its counit evaluates a homomorphism at \(1\).
\end{theorem}

For the Cartier normalization, see
\citet[Theorem 7.2, pp.~200--202]{TomeAKatz1970}.
The trace on the de Rham complex, its vanishing below top degree,
and its top-degree surjectivity are
\citet[Lemma 50.19.5, Tag 0FW2]{TomeAStacksCartier}.
The complete-intersection normalization and the evaluation counit
are given in
\citet[Proposition 49.13.2, Tag 0FKD; Section 49.5,
Tag 0FKW]{TomeAStacksFiniteDuality}.
Compatibility with the normalized smooth duality is made explicit in
\citet[Propositions 9.1.10 and 9.2.11(iv),
pp.~48--49 and 55--56]{TomeANayakSastry2019}.
Indeed, present the polynomial Frobenius over \(A\) using
\[
R=A[t_1,\ldots,t_n],\quad
E=R[T_1,\ldots,T_n],\quad u_i=T_i^p-t_i.
\]
For \(\eta=h\,\dd T_1\wedge\cdots\wedge\dd T_n\), their formula
uses
\[
\dd u_1\wedge\cdots\wedge\dd u_n\wedge\eta
=h\,\dd T_1\wedge\cdots\wedge\dd T_n
       \wedge\dd t_1\wedge\cdots\wedge\dd t_n:
\]
the sign is \((-1)^{n+n^2}=1\).
The Tate functional of this monic presentation selects
\(T_1^{p-1}\cdots T_n^{p-1}\), proving the normalization in
\eqref{eq:c-trace-extraction}.
The cited duality statements use noetherian schemes. The finite
formula extends to any base from this universal polynomial model:
finite free \(\Hom\) and its coefficient formula commute with
coefficient and étale base changes.
Locally the perfection in \eqref{eq:c-trace-adjunction} is especially
transparent: the coefficient pairing matches \(x^\alpha\) with
\(x^{p-1-\alpha}\). If an exponent in their product reaches \(p\),
its reduction has exponent at most \(p-2\), so it cannot make an
additional contribution to the top coefficient.

This duality trace differs from the ordinary algebra trace. If \(n>0\),
\begin{equation}
\operatorname{Trace}_{F_*\mathcal O_X/\mathcal O_{X'}}=0,
\qquad
C\bigl(x_1^{p-1}\cdots x_n^{p-1}
             \dd x_1\wedge\cdots\wedge\dd x_n\bigr)
  =\dd x'_1\wedge\cdots\wedge\dd x'_n .
\label{eq:c-trace-not-algebra-trace}
\end{equation}
Indeed, multiplication by a nonconstant bounded monomial has no
diagonal entries in the monomial basis. Multiplication by a scalar
has trace \(p^n\) times that scalar, which is zero.

\section{Residues and the scope of the trace construction}
\label{subsec:c-trace-residues}

Let \(f_1,\ldots,f_n\) be
ordered local equations in the smooth relative \(n\)-fold \(X/S\),
with finite common zero scheme \(Z\). Then \(Z/S\) is finite locally
free and these equations give a relative complete intersection.
This follows from the flatness criterion for a quasi-finite algebra
cut out by \(n\) equations in a smooth \(n\)-dimensional algebra
\citep[Lemma 49.12.2, Tag 0BWD]{TomeAStacksIntersection}.
The dimension and number of equations belong to the hypotheses.

Use the ordered Koszul resolution to write a section of the dualizing
module of \(Z/S\) as
\[
\left[\frac{\eta}{f_1,\ldots,f_n}\right].
\]
Its residue is evaluation at \(1\) under finite duality.
Changing the ordered equations by an invertible matrix changes their
conormal determinant by its determinant, and the dual Koszul
generator by the inverse determinant. This fixes the order convention.

\begin{proposition}[Relative residues]
\label{prop:c-trace-residue}
Let \(f_i'=i(f_i)\), and let
\(Z'=V(f'_1,\ldots,f'_n)\subset X'\). Then
\begin{equation}
\operatorname{Res}_{Z'/S}
 \left[\frac{C\eta}{f'_1,\ldots,f'_n}\right]
=
\operatorname{Res}_{V(f_1^p,\ldots,f_n^p)/S}
 \left[\frac{\eta}{f_1^p,\ldots,f_n^p}\right].
\label{eq:c-trace-multiresidue}
\end{equation}
\end{proposition}

\begin{proof}
The inverse image of the ordered equations of \(Z'\) under \(F\)
is \(f_1^p,\ldots,f_n^p\). Since \(F\) is flat, their ordered
Koszul resolution pulls back to that of this inverse image.
The trace on its dualizing numerator is \(C\).
Finite-duality counits compose: for finite algebras \(A\to D\to B\),
the identification
\[
\Hom_D(B,\Hom_A(D,A))\simeq\Hom_A(B,A)
\]
sends \(\phi\) to \(b\mapsto\phi(b)(1)\).
Evaluating at \(1\) again gives the same functional as the composite
trace. This proves \eqref{eq:c-trace-multiresidue}, including its
Koszul sign.
\end{proof}

For coordinates on affine space, the residue against
\(x_1^{m_1},\ldots,x_n^{m_n}\) is the coefficient of
\(\prod_i x_i^{m_i-1}\). Thus in characteristic three the form
\(x^2y^2\,\dd x\wedge\dd y\) has residue \(1\) against \(x^3,y^3\);
its Cartier image has residue \(1\) against \(x',y'\).
This tests both the denominator powers and the normalization.

For Laurent differentials on a formal curve the relative formula is
\begin{equation}
C\left(\sum_m a_m t^m\,\dd t\right)
 =\sum_j a_{pj+p-1}(t')^j\,\dd t',
\qquad \operatorname{Res}(C\eta)=\operatorname{Res}(\eta).
\label{eq:c-trace-laurent}
\end{equation}
Here the coefficients on both sides belong to the same base ring.
After transporting the twist back over a perfect field, the absolute,
semilinear convention instead reads
\[
\bigl(\operatorname{Res}C_{\rm abs}\eta\bigr)^p
       =\operatorname{Res}\eta.
\]

There is also a degree-\(j\) trace defined by wedge adjunction,
\[
\Theta^j(\eta)\wedge\zeta
       =C(\eta\wedge F^*\zeta),
\qquad \zeta\in\Omega^{n-j}_{X'/S}.
\]
Pullback by relative Frobenius kills positive-degree differentials.
Since the wedge pairing on \(X'\) is perfect, it follows that
\begin{equation}
\Theta^j=0\quad(j<n),\qquad \Theta^n=C .
\label{eq:c-trace-lower-gysin}
\end{equation}
The equation \(C\dd=0\) makes these a map of de Rham complexes.
They must be distinguished from Cartier on the cohomology sheaves of
that complex.

The proposed nonsmooth extension is most naturally formulated with
dualizing complexes. Suppose \(S\) is noetherian, \(f:X\to S\) is
proper of finite type, and its relative Frobenius \(F:X\to X'\) is
finite. For \(K_{X/S}=f^!\mathcal O_S\) and
\(K_{X'/S}=g^!\mathcal O_S\), transitivity of right adjoints gives
\(K_{X/S}\simeq F^!K_{X'/S}\) and therefore the counit
\begin{equation}
RF_*K_{X/S}\longrightarrow K_{X'/S}.
\label{eq:c-trace-nonsmooth}
\end{equation}
Flatness of \(F\) is unnecessary. Since \(F\) is finite, taking
cohomology always gives
\[
F_*\mathcal H^{-n}(K_{X/S})
       \longrightarrow\mathcal H^{-n}(K_{X'/S}).
\]
Concentration in degree \(-n\) is needed to replace the entire
dualizing complexes by these sheaves shifted by \(n\).
To identify the target with a Frobenius pullback of a source
dualizing object, one must also have the relevant base-change
isomorphism. Top Kähler differentials cannot replace these objects
without a further hypothesis.

\section{Global transpose and the Picard group}
\label{subsec:c-trace-global}

Let \(f:X\to S\) again be proper smooth of pure relative dimension
\(n\), with \(S\) noetherian of characteristic \(p\). If \(E\) is a
perfect complex, put
\[
E'=L\pi^*E,\qquad E^{[p]}=LF_X^*E=LF^*E'.
\]
The square defining \(X'\) is Tor independent because \(f\) is flat.
Proper perfect base change and the finite-adjunction unit give
\begin{equation}
u_E:LF_S^*Rf_*E\simeq Rg_*E'
                  \longrightarrow Rf_*E^{[p]}.
\label{eq:c-trace-frobenius-complex}
\end{equation}

\begin{proposition}[Derived transpose]
\label{prop:c-trace-derived-transpose}
Under relative Serre duality, the dual of \(u_E\) is
\begin{equation}
Rf_*\bigl((E^{[p]})^\vee\otimes\omega[n]\bigr)
\longrightarrow
Rg_*\bigl((E')^\vee\otimes\omega'[n]\bigr),
\label{eq:c-trace-derived-transpose}
\end{equation}
induced by \(1\otimes C\) and the projection formula.
\end{proposition}

\proofidea The pairing is evaluation followed by proper trace.
Transposing the finite-adjunction unit gives its counit, and
transitivity compares that counit with the proper traces. The residue
normalization fixes the scalar which an unspecified dualizing
isomorphism would leave undetermined.

\begin{proof}
Proper smooth duality identifies \(f^!\mathcal O_S\) with
\(\omega[n]\). For perfect \(M\), its perfect pairing is the
evaluation pairing followed by the trace:
\[
Rf_*M\otimes^L Rf_*(M^\vee\otimes\omega[n])
\longrightarrow Rf_*\omega[n]\xrightarrow{\Tr_f}\mathcal O_S .
\]
Existence and perfection are the assertions of
\citet[Remark 48.12.6, Tag 0G81; Lemma 48.15.7,
Tag 0BRT]{TomeAStacksRelativeDuality}.
Their isomorphism is fixed here by the residue normalization above,
not by an unspecified choice up to a unit.
The transpose of \(E'\to F_*F^*E'\) is the finite-duality counit.
Under the projection formula this is
\[
(E')^\vee\otimes F_*\omega[n]
\xrightarrow{\,1\otimes C\,}
(E')^\vee\otimes\omega'[n].
\]
Transitivity gives \(\Tr_f=\Tr_g\circ Rg_*\Tr_F\).
The two evaluation pairings consequently agree, proving the
assertion with its displayed shift and coefficient dual.
\end{proof}

For a vector bundle over a field this yields transpose maps in
cohomological degrees \(i\) and \(n-i\). In a family, the corresponding
statement on individual cohomology modules requires that those modules
be locally free and commute with the stated base changes.
The complementary degree is \(n-i\). The notation \(E^{[p]}\)
means Frobenius pullback, not a \(p\)-fold tensor power.

For the Picard interpretation, suppose \(X/k\) is proper and that
\(P=\Pic^0_{X/k}\) is smooth and representable, that
\(P'=\Pic^0_{X'/k}\) is its Frobenius base change, and that
\(\Lie P=H^1(X,\mathcal O_X)\) has the usual deformation-theoretic
identification. Pullback by \(F\) gives \(w:P'\to P\).
Line-bundle tensor powers imply \(wF_P=[p]\).
The group-scheme Verschiebung has the same defining relation
\citep[Exposé VII\textsubscript{A}, 4.3]{TomeASGA3VIIA}.
Smoothness makes \(F_P\) faithfully flat, so cancellation gives
\begin{equation}
w=V_P,\qquad V_PF_P=[p]_P,\qquad F_PV_P=[p]_{P'}.
\label{eq:c-trace-picard-verschiebung}
\end{equation}
On tangent vectors represented by \(1+\varepsilon a_{ij}\), the
derivative \(dV_P\) is coherent-cohomology Frobenius linearized from
the twisted tangent space.

The corresponding restricted \(p\)-operation on \(\Lie P\) is
\begin{equation}
[a_{ij}]^{[p]}=[a_{ij}^{\,p}].
\label{eq:c-trace-restricted-p}
\end{equation}
For completeness, the symmetric-variable construction of this
operation in SGA~3, Exposé VII\textsubscript{A}, 6.2, makes the formula
explicit. Multiply the \(p\) infinitesimal transition functions
\(1+d_\nu a_{ij}\), where \(d_\nu^2=0\), and write the result in
elementary symmetric functions \(\sigma_\nu\) of the \(d_\nu\).
Sending \(\sigma_\nu\) to zero for \(\nu<p\), and
\(\sigma_p\) to \(\varepsilon\), leaves
\(1+\varepsilon a_{ij}^p\). This is
\eqref{eq:c-trace-restricted-p}. Its linearization is \(dV_P\).
To express its transpose by top differential forms, we additionally
assume \(X\) smooth and apply
Proposition~\ref{prop:c-trace-derived-transpose}; smoothness of the
Picard group alone does not provide that hypothesis.

\section{The one-variable pairing and its normalization}
\label{subsec:c-trace-quotient}

Let \(\Lambda\) be any commutative \(\mathbf F_p\)-algebra, let
\[
B=\Lambda[x]/(x^p-a),\qquad Q=B/\Lambda,\qquad L=\Lambda\ell,
\]
and define \(C:B\,\dd x\to L\) by selecting the coefficient of
\(x^{p-1}\dd x\). Geometrically \(L\) is the Frobenius-twisted
differential line; this convention determines its change of basis.

The geometric pairing is classical: Raynaud constructs it for
proper smooth curves over an algebraically closed field and obtains
its Serre self-duality
\citep[Section 4.1, p.~118]{TomeARaynaud1982}.
The following explicit algebraic version supplies the coefficient-ring
scope and the normalization needed here.

\begin{proposition}[Pairing on functions modulo constants]
\label{prop:c-trace-quotient-pairing}
The formula
\[
b(\bar f,\bar g)=C(f\,\dd g)
\]
defines a perfect \(\Lambda\)-bilinear pairing \(Q\times Q\to L\).
It is alternating for odd \(p\). For \(p=2\) it is symmetric and,
over a nonzero base, not alternating. In the basis
\(e_i=\overline{x^i}\), \(1\leq i\leq p-1\), it has matrix
\begin{equation}
b(e_i,e_j)=j\,\delta_{i+j,p}\ell.
\label{eq:c-trace-antidiagonal}
\end{equation}
\end{proposition}

\proofidea Raynaud's geometric pairing becomes a coefficient
calculation in a monic presentation. Exact differentials have no top
coefficient, which proves descent; the resulting anti-diagonal matrix
proves perfection over the ring and detects the characteristic-two
exception.

\begin{proof}
The monic relation gives a basis \(1,x,\ldots,x^{p-1}\) of \(B\).
Its relative differential imposes no relation on \(\dd x\).
For \(h=\sum h_i x^i\), differentiation gives
\(\dd h=\sum_{i=1}^{p-1} i h_i x^{i-1}\dd x\), whence
\(C(\dd h)=0\). Changing \(f\) by a constant therefore does not
change \(C(f\,\dd g)\); changing \(g\) by a constant has no effect
already before applying \(C\).

The product \(x^i\dd(x^j)\) is
\(j x^{i+j-1}\dd x\). It contributes to the selected coefficient
precisely when \(i+j=p\). An exponent at least \(p\), after reduction
by \(x^p=a\), is at most \(p-3\) and contributes nothing.
This proves \eqref{eq:c-trace-antidiagonal}.
Its nonzero anti-diagonal entries are units in \(\Lambda\), proving
perfection without a field or reducedness assumption.

The identity
\(f\,\dd g+g\,\dd f=\dd(fg)\) gives skew-symmetry after applying \(C\).
If \(p\) is odd, \(2\) is invertible and \(b(\bar f,\bar f)=0\).
If \(p=2\), the displayed matrix is \((1)\), so
\(b(\bar x,\bar x)=\ell\).
\end{proof}

This calculation also corrects the adjective applied to this pairing
in \citet[Section 1.2.1, immediately before Proposition 1.2.1.1,
p.~526]{TomeATong2010}. The standing hypotheses there include
characteristic two, but alternation holds only in odd characteristic.
In characteristic two the pairing is symmetric and nonalternating.
Its perfection, and the canonical square-root construction in
Section 1.2.2, p.~527, remain valid.

\input{his/cartier-pairing.tex}

Three distinctions in this calculation matter. The anti-diagonal is
\(i+j=p\); the rank of \(Q\) is \(p-1\) over \(\Lambda\); and the
exact differential \(\dd(fg)\) need not itself vanish. For example,
when \(p=3\) and \(f=g=x\), it is \(2x\,\dd x\), although its
Cartier image is zero.

Suppose now \(p=2r+1\) is odd. The determinant of the scalar matrix
in \eqref{eq:c-trace-antidiagonal} is
\begin{equation}
\Delta_p=(-1)^{(p+1)/2}=(-1)^{r+1}.
\label{eq:c-trace-determinant}
\end{equation}
Indeed, reversal of \(2r\) entries has sign \((-1)^r\), and the
product of the anti-diagonal entries is \((p-1)!=-1\).
Thus \(\Delta_3=1\), \(\Delta_5=-1\), and \(\Delta_7=1\).

\begin{proposition}[Pfaffian and ordered-basis normalization]
\label{prop:c-trace-pfaffian}
Let
\[
c_p=(-1)^r r!,\qquad
\Pf(b)=\frac{b^{\wedge r}}{r!}:\det Q\longrightarrow L^{\otimes r},
\]
where \(b\) is regarded as an alternating \(L\)-valued two-form.
If \(\delta_b:(\det Q)^{\otimes2}\to L^{\otimes2r}\) is the
determinant pairing, then \(\Pf(b)^{\otimes2}=\delta_b\).
The intrinsic map
\begin{equation}
\psi=c_p^{-1}\Pf(b),\qquad
\psi(e_1\wedge\cdots\wedge e_{2r})=\ell^{\otimes r}
\label{eq:c-trace-normalized-pfaffian}
\end{equation}
satisfies
\[
\psi^{\otimes2}=\Delta_p^{-1}\delta_b .
\]
\end{proposition}

\begin{proof}
In the Pfaffian expansion, the only nonzero matching is
\((1,2r),(2,2r-1),\ldots,(r,r+1)\).
Its permutation has \(r(r-1)\) inversions, an even number. Its
contribution is
\[
(p-1)(p-2)\cdots(p-r)=(-1)^r r!=c_p.
\]
The usual exterior expansion of the Pfaffian gives
\(\Pf(b)^2=\det(b)\); equivalently one may square this sole matching
and compare with the reversal determinant above.
Pairing the factors in \((p-1)!\) gives
\((-1)^r(r!)^2=-1\), hence \(c_p^2=\Delta_p\).
Division by the unit \(c_p\) proves both formulas for \(\psi\).
\end{proof}

\input{his/cartier-normalization.tex}

In particular, the ordered-power-basis normalization is generally not
a literal square root of the determinant pairing. Characteristic five
already distinguishes the two assertions.

\subsection{Two checks of coordinate invariance}
\label{subsec:c-trace-pfaffian}

Let \(y=\sum_{j=0}^{p-1}b_jx^j\) be another \(p\)-basis, and put
\(h=\dd y/\dd x\). The twisted generator transforms by
\(\ell_y=h^p\ell_x\). The equality which makes \(C\) independent of
the chosen coordinate is
\begin{equation}
[x^{p-1}]\bigl(y^{p-1}h\bmod(x^p-a)\bigr)=h^p.
\label{eq:c-trace-coordinate-polynomial}
\end{equation}
Here \(h^p\) belongs to \(\Lambda\).

To prove the equality over every \(\Lambda\), work first with
independent variables over \(\mathbf Z\). For
\(Y=\sum_{j=0}^{p-1}b_jX^j\), the integer identity
\((Y^p)'=pY^{p-1}Y'\) implies
\[
[X^{mp-1}](Y^{p-1}Y')
       =m[X^{mp}](Y^p).
\]
Cancellation takes place over \(\mathbf Z\), before reduction
modulo \(p\). After that reduction, the right side is \(m b_m^p\).
Reduction by \(X^p=a\) therefore gives
\[
\sum_{m=1}^{p-1}m b_m^p a^{m-1}
       =\left(\sum_{m=1}^{p-1}m b_m x^{m-1}\right)^p=h^p.
\]
This proves \eqref{eq:c-trace-coordinate-polynomial} universally,
including with nilpotent coefficients. Since \(C\) annihilates
\(\dd B\), and \(B\,\dd x/\dd B\) has basis \(x^{p-1}\dd x\),
the identity proves coordinate invariance of \(C\), then of \(b\)
and \(\Pf(b)\).

There is also a geometric verification of the normalized power wedge.
The \(p\)-bases of \(B\) form the open subset where \(\dd y/\dd x\)
is a unit in the affine space of coefficients of \(y\).
On a geometric fiber, translate \(x\) by a \(p\)-th root of \(a\).
The algebra becomes \(\bar k[z]/(z^p)\), and a coordinate is a
\(p\)-basis precisely when its linear coefficient in \(z\) is
nonzero. Thus this space has connected geometric fibers
\(\mathbf A^{p-1}\times\mathbf G_m\).

For each coordinate, let \(\theta_y\) send its ordered power wedge
to \(\ell_y^{\otimes r}\). The determinant calculation gives
\(\theta_y^{\otimes2}=\Delta_p^{-1}\delta_b\), so
\(\theta_y/\theta_x\) takes values in \(\mu_2\).
It equals \(1\) at \(y=x\), and the connected geometric fibers make
it equal to \(1\) at every geometric point. Since \(2\) is invertible,
the subschemes \(1\) and \(-1\) of \(\mu_2\) are disjoint open and
closed subschemes. The inverse image of the latter is empty, even
over a nonreduced base. Hence \(\theta_y=\theta_x\).
The resulting determinant transformation is
\[
\det(e_i(y)\text{ in the }e_i(x)\text{ basis})
       =(h^p)^r.
\]
Both arguments give the same intrinsic map \(\psi\), by different
methods.

\section{The characteristic-two line and imperfect fields}

Raynaud also identifies the following characteristic-two line
on the Frobenius twist \citep[Section 4.1, p.~118]{TomeARaynaud1982}.
We retain the twist explicitly and test the distinction over an
imperfect field.

\begin{proposition}[A square root on the Frobenius twist]
\label{prop:c-trace-theta-line}
Let \(X/k\) be a smooth proper geometrically connected curve in
characteristic two, of genus \(g\), and let \(F:X\to X'\) be relative
Frobenius. Then
\[
Q=F_*\mathcal O_X/\mathcal O_{X'}
\]
is a line bundle on \(X'\), with a canonical isomorphism
\begin{equation}
Q^{\otimes2}\simeq\omega_{X'/k},\qquad \deg Q=g-1.
\label{eq:c-trace-theta-line}
\end{equation}
\end{proposition}

\begin{proof}
The local \(p\)-basis makes \(F_*\mathcal O_X\) free on \(1,x\);
therefore \(Q\) is a line bundle. The intrinsic pairing
of Proposition~\ref{prop:c-trace-quotient-pairing}, whose matrix
is \((1)\), gives the isomorphism in
\eqref{eq:c-trace-theta-line}. The degree formula follows from
\(\deg\omega_{X'/k}=2g-2\), or directly from Riemann--Roch
\citep[Lemma 53.5.2, Tag 0BS6]{TomeAStacksRiemannRoch}.
\end{proof}

Over a perfect field, the projection \(X'\to X\) is an isomorphism
of schemes because Frobenius on the base field is an automorphism.
It is generally semilinear, rather than an isomorphism of
\(k\)-schemes. Over an imperfect field, even the existence of a
square root on \(X\) can fail.

\begin{counterexample}[The twist cannot be suppressed]
\label{ex:c-trace-imperfect-conic}
Over \(k=\mathbf F_2(s,t)\), the conic
\[
\mathcal C:\quad U^2+UV+sV^2+tZ^2=0
\]
is smooth and has no \(k\)-point. Its canonical line has no square
root. Its Frobenius twist has the point \([t:0:1]\), is split, and
the line of \eqref{eq:c-trace-theta-line} is
\(\mathcal O_{\mathbf P^1}(-1)\).
\end{counterexample}

\proofidea The binary quadratic part is a norm from a separable
quadratic extension. In the Laurent-series field that norm has even
valuation, whereas the remaining term has odd valuation. This proves
the absence of points; Riemann--Roch converts a hypothetical square
root into a point. The twisted equation can then be checked directly.

\begin{proof}
The partial derivatives of the displayed equation are \(V,U,0\).
A singular projective point would have \(U=V=0\), which is
incompatible with the equation and \(t\ne0\).

Set \(k_0=\mathbf F_2(s)\). The polynomial \(T^2+T+s\) is
irreducible over \(k_0\): if \(s=u^2+u\), its pole at infinity would
have even positive order or there would be no pole, whereas \(s\)
has pole order one. Let \(\alpha\) be a root. The expression
\(U^2+UV+sV^2\) is the norm of \(U+\alpha V\).
After embedding \(k\) in \(K=k_0((t))\), the extension
\(k_0(\alpha)((t))/K\) is unramified quadratic. The valuation of
every nonzero norm is even, since conjugation preserves the
valuation. If \(Z\ne0\), a point of the conic would give a norm
equal to \(tZ^2\), whose valuation is odd. If \(Z=0\), a zero norm
forces \(U=V=0\). No point exists over \(K\), hence none over \(k\).

A square root \(M\) of \(\omega_{\mathcal C/k}\) would have
degree \(-1\). By Riemann--Roch, \(M^{-1}\), of degree one, has a
nonzero section: the dual correction term has negative degree.
Its zero divisor has degree one and therefore gives a \(k\)-point,
a contradiction.
On the twist the equation is
\(U^2+UV+s^2V^2+t^2Z^2=0\), and substitution of \([t:0:1]\)
gives zero. A smooth conic with a rational point is isomorphic to
\(\mathbf P^1\), by projection from that point. The line in
\eqref{eq:c-trace-theta-line} consequently has degree \(-1\)
and is \(\mathcal O_{\mathbf P^1}(-1)\).
\end{proof}

\begin{proposition}[The quantifier on imperfect fields]
\label{prop:c-trace-imperfect-quantifier}
\label{prop:c-trace-imperfect-universal}
There are imperfect fields over which every nonempty smooth
finite-type scheme has a rational point. In particular, imperfection
alone does not imply the existence of a pointless smooth conic.
\end{proposition}

\begin{proof}
Take \(k=\mathbf F_2(t)^{\rm sep}\). A square root of \(t\), if
it belonged to \(k\), would be both separable and purely inseparable
over \(\mathbf F_2(t)\), hence would belong to \(\mathbf F_2(t)\).
The \(t\)-adic valuation rules this out. Thus \(k\) is imperfect.

For a nonempty smooth finite-type \(k\)-scheme, choose a nonempty
open with an étale map to affine space. Its image is open.
Since \(k\) is infinite, that image has a \(k\)-point. The nonempty
étale fiber has a closed point with finite separable residue field;
as \(k\) is separably closed, that residue field is \(k\).
These local-chart and separable-point facts are precisely
\citet[Lemma 33.25.6, Tag 056U]{TomeAStacksSmoothPoints}.
\end{proof}

\section{Duality for exact forms in every degree}
\label{subsec:c-trace-higher-boundaries}

Return to an arbitrary \(\mathbf F_p\)-algebra \(\Lambda\), and put
\[
B=\Lambda[x_1,\ldots,x_n]/(x_1^p-a_1,\ldots,x_n^p-a_n),
\qquad n\geq1.
\]
Write \(\Omega^\bullet=\Omega^\bullet_{B/\Lambda}\),
\(B_{\rm ex}^i=\im(\dd:\Omega^{i-1}\to\Omega^i)\),
and \(Z^i=\ker(\dd:\Omega^i\to\Omega^{i+1})\).
Let \(L=\Lambda\ell\), and let \(C:\Omega^n\to L\) select the
coefficient of \(x_1^{p-1}\cdots x_n^{p-1}
\dd x_1\wedge\cdots\wedge\dd x_n\).

The geometric duality of exact forms appears in the proof of
\citet[Lemma 1.1, p.~194]{TomeAMehtaSrinivas1987}.
Our proof records its algebraic form over arbitrary, possibly
nonnoetherian or nonreduced, \(\Lambda\), together with the swap
sign and the precise rank.

\begin{proposition}[Exact-form duality]
\label{prop:c-trace-higher-boundaries}
For \(1\leq i\leq n\), the rule
\begin{equation}
b_i(\dd\alpha,\dd\beta)=C(\alpha\wedge\dd\beta)
:\ B_{\rm ex}^i\times B_{\rm ex}^{n+1-i}\longrightarrow L
\label{eq:c-trace-boundary-pairing}
\end{equation}
is well defined and perfect. Its symmetry and rank are
\begin{align}
b_i(u,v)&=(-1)^{i(n+1-i)}b_{n+1-i}(v,u),
\label{eq:c-trace-boundary-sign}\\
\rank_\Lambda B_{\rm ex}^i
  &=(p^n-1)\binom{n-1}{i-1}.
\label{eq:c-trace-boundary-rank}
\end{align}
Every \(B_{\rm ex}^i\) is a split finite free summand of \(\Omega^i\).
\end{proposition}

\proofidea We use the trace-wedge construction underlying the
duality of Mehta and Srinivas. To retain arbitrary coefficient rings,
we first split the differential matrices over \(\mathbf F_p\) and
extend the splittings. Stokes' identity identifies the annihilator of
the boundary module, and the splitting extends every functional on
it. These two facts prove perfection without a fiberwise inference.

\begin{proof}
Monic division gives the basis \(x^r\), with \(0\leq r_j<p\).
The defining relations have zero relative differential; hence
\(\Omega^q\) is free over \(B\) on the increasing wedge monomials
\(\dd x_I\). In the resulting \(\Lambda\)-basis,
\[
\dd(x^r\dd x_I)
 =\sum_{j\notin I}r_jx^{r-e_j}\dd x_j\wedge\dd x_I.
\]
All matrix entries lie in \(\mathbf F_p\) and are independent of
the \(a_j\). As a complex of modules, this is scalar extension from
the complex with \(a_j=0\) over \(\mathbf F_p\).
Choose vector-space complements to its cycles and boundaries and
extend them to \(\Lambda\). They give split finite free cycles and
boundaries over \(\Lambda\); no projective-to-free inference is needed.

The one-variable complex has two zero-differential cohomology
summands, represented by \(1\) and \(x^{p-1}\dd x\).
Its other summands are the isomorphisms
\(\Lambda x^r\xrightarrow{\dd}\Lambda r x^{r-1}\dd x\),
for \(1\leq r<p\). Tensoring these complexes gives cohomology
of rank \(\binom nq\) in degree \(q\). If
\(b_q=\rank B_{\rm ex}^q\), the split decomposition yields
\[
b_q+b_{q+1}=(p^n-1)\binom nq,\qquad b_0=0.
\]
Pascal's identity proves \eqref{eq:c-trace-boundary-rank}.

The trace-wedge pairing
\(\Omega^q\times\Omega^{n-q}\to L\) is perfect.
Indeed, monomials pair by complementary exponents and complementary
wedge indices, with only the exterior sign. An exponent which
reduces modulo \(x_j^p-a_j\) cannot become \(p-1\), so this matrix
is a signed permutation matrix.
Moreover \(C\dd=0\): differentiating in any variable leaves its
exponent at most \(p-2\).
For a closed \(z\in\Omega^{i-1}\), the Leibniz rule now gives
\(C(z\wedge\dd\beta)=0\). The first argument of
\eqref{eq:c-trace-boundary-pairing} is independent of its primitive,
and the second only involves the form \(\dd\beta\).

Consider
\[
\Phi:\Omega^{i-1}\longrightarrow
\Hom_\Lambda(B_{\rm ex}^{n+1-i},L),\qquad
\alpha\longmapsto\bigl(\dd\beta\longmapsto
C(\alpha\wedge\dd\beta)\bigr).
\]
Its kernel is \(Z^{i-1}\). One inclusion was just proved; for the
other, Stokes' identity gives
\[
C(\dd\alpha\wedge\beta)=(-1)^i C(\alpha\wedge\dd\beta)=0
\]
for every \(\beta\), so perfection of trace-wedge duality forces
\(\dd\alpha=0\).
For surjectivity, a functional on \(B_{\rm ex}^{n+1-i}\) extends to
\(\Omega^{n+1-i}\), because that boundary module is a direct summand.
Trace-wedge perfection represents the extended functional by some
\(\alpha\). Thus \(\Phi\) is surjective, and
\(\Omega^{i-1}/Z^{i-1}\simeq B_{\rm ex}^i\) proves perfection of
\(b_i\) over the ring \(\Lambda\) itself.

Finally set \(j=n+1-i\). The Leibniz rule followed by exterior
commutation gives
\[
C(\alpha\wedge\dd\beta)
=(-1)^i C(\dd\alpha\wedge\beta)
=(-1)^{i+i(j-1)}C(\beta\wedge\dd\alpha),
\]
which is \eqref{eq:c-trace-boundary-sign}.
\end{proof}

For \(n=1\), differentiation identifies \(Q\) with \(B_{\rm ex}^1\).
The proposition is then the quotient pairing above. For \(p=2\)
and \(n=2\), take
\[
B=\Lambda[x,y]/(x^2-a,y^2-b).
\]
Bases of \(B_{\rm ex}^1\) and \(B_{\rm ex}^2\), respectively, are
\[
\dd x,\ \dd y,\ \dd(xy);
\qquad
\dd x\wedge\dd y,\ x\,\dd x\wedge\dd y,\
y\,\dd x\wedge\dd y.
\]
Using primitives \(x,y,xy\), the matrix of \(b_1\) is
\[
\begin{pmatrix}0&0&1\\0&1&0\\1&0&0\end{pmatrix}.
\]
This displays the predicted rank \(3\) and perfection directly.
The symmetry sign in characteristic two does not imply alternation:
already for \(\Lambda=\mathbf F_2[\varepsilon]/(\varepsilon^2)\),
\(B=\Lambda[x]/(x^2-\varepsilon)\), one has
\(b_1(\dd x,\dd x)=\ell\).

For a smooth proper \(n\)-fold over a field, these local pairings
glue, by intrinsic Cartier, to a perfect
\(\omega_{X'}\)-valued pairing of the corresponding sheaves on \(X'\).
Relative Serre duality gives
\begin{equation}
H^q(X',B_{\rm ex}^i)^\vee
\simeq H^{n-q}(X',B_{\rm ex}^{n+1-i}).
\label{eq:c-trace-boundary-cohomology}
\end{equation}
Over a base the primary statement is a duality of derived
pushforwards. Its expression on individual cohomology modules
requires the qualifications given after
Proposition~\ref{prop:c-trace-derived-transpose}.

\section{The two filtrations for a proper smooth curve}
\label{subsec:c-trace-curve-diagram}

Assume \(S\) is noetherian of characteristic \(p\), and \(f:X\to S\)
is proper smooth with geometrically connected one-dimensional fibers.
Work where the genus \(g\) is constant. Set
\[
W=f_*\omega_{X/S},\quad V=R^1f_*\mathcal O_X,\quad
H=\mathcal H^1(Rf_*\Omega^\bullet_{X/S}).
\]
The corresponding bundles on the base twist are
\[
W'=F_S^*W,\qquad V'=F_S^*V.
\]
The bundles \(W,V\) have rank \(g\), commute with arbitrary base
change, and are dual under relative Serre duality.
Also \(R^1f_*\omega\simeq\mathcal O_S\).
For precision, \(Rf_*\mathcal O_X\) splits locally as
\(\mathcal O_S\oplus P\). Geometric connectedness and the
dimension-one bound put \(P\) in Tor amplitude \([1,1]\), so
\(P=V[-1]\) with \(V\) locally free. Relative duality gives the
remaining statements
\citep[Lemmas 50.24.2--50.24.3, Tags 0G8H--0G8I]{TomeAStacksHodge}.

\begin{theorem}[Hodge and conjugate exact sequences]
\label{thm:c-trace-curve-sequences}
There are natural exact sequences of vector bundles
\begin{align}
0\longrightarrow W\xrightarrow{\iota}H
 \xrightarrow{q}V\longrightarrow0,
\label{eq:c-trace-hodge}\\
0\longrightarrow V'\xrightarrow{\alpha}H
 \xrightarrow{\beta}W'\longrightarrow0.
\label{eq:c-trace-conjugate}
\end{align}
They exist without an ordinarity hypothesis and satisfy
\begin{equation}
q\alpha=F_V:V'\to V,\qquad
\beta\iota=C_W:W\to W',
\label{eq:c-trace-cross-maps}
\end{equation}
where \(F_V\) is linearized coherent Frobenius and \(C_W\) is Cartier.
\end{theorem}

\proofidea The Hodge sequence comes from the vanishing of the two
possible differentials, with top-degree vanishing taken in its relative
form. Cartier gives the conjugate sequence. Affine cocycles identify
the crossing maps and preserve the Frobenius twists explicitly.

\begin{proof}
The map \(\dd:f_*\mathcal O_X=\mathcal O_S\to W\) is zero.
The other possible Hodge differential,
\(R^1f_*\mathcal O_X\to R^1f_*\omega\), is zero by the relative
top-degree vanishing theorem
\citep[Lemma 50.24.4, Tag 0G8J]{TomeAStacksTopDifferential}.
The two-column Hodge spectral sequence therefore gives
\eqref{eq:c-trace-hodge}.
Cartier identifies the cohomology sheaves of
\(F_*\Omega^\bullet_{X/S}\) with \(\mathcal O_{X'}\) and
\(\omega'\) in degrees zero and one. Their spectral sequence,
together with the vanishing of coherent cohomology above degree one,
gives \eqref{eq:c-trace-conjugate}.
Each end term is a vector bundle, so \(H\) is a vector bundle of
rank \(2g\). These constructions commute with the indicated base
changes.

To identify the crossing maps, represent a class by an affine
\v Cech--de Rham cocycle \((\omega_i,b_{ij})\), with
\[
\delta b=0,\qquad \omega_j-\omega_i=\dd b_{ij}.
\]
The map \(q\) gives \([b_{ij}]\), while \(\beta\) gives the glued
form \(C\omega_i\); gluing follows from \(C\dd=0\).
A class \([a_{ij}]\in H^1(X',\mathcal O_{X'})\) maps under
\(\alpha\) to \((0,F^*a_{ij})\).
These descriptions prove \eqref{eq:c-trace-cross-maps}.
\end{proof}

\subsection{The cup pairing, including characteristic two}

We take \(D=\delta+(-1)^r\dd\) in \v Cech degree \(r\), and the
product sign \((-1)^{s r'}\) when form degree \(s\) passes the next
\v Cech degree \(r'\).
Let
\(\langle z,z_1\rangle=\Tr_f(z\cup z_1)\), with the trace
normalized as in relative Serre duality. If
\(S_f(v,w)\) denotes the Serre pairing with \(V\) first, then
\begin{equation}
\langle z,\iota w\rangle=S_f(qz,w),\qquad
\langle\iota w,z\rangle=-S_f(qz,w).
\label{eq:c-trace-hodge-pairing}
\end{equation}
Indeed the first product is represented by \(b_{ij}w_j\), and
the reversed product has the stated sign.
The subbundle \(W\) is isotropic. In a local splitting of
\eqref{eq:c-trace-hodge}, its cross blocks are the perfect Serre
pairings, so the whole pairing on \(H\) is perfect. This is
consistent with relative de Rham duality
\citep[Proposition 50.24.5, Tag 0G8K]{TomeAStacksDeRhamDuality}.

The pairing is alternating also in characteristic two, including
over a nonreduced base. A two-affine representative expresses a square
as \(b\,\dd b\); the trace is its residue, whose coefficients cancel
in opposite pairs. This checks alternation over the base ring itself.
Étale locally there are two disjoint sections: apply the existence
of étale local sections to
\((X\times_S X)\setminus\Delta\to S\)
\citep[Lemma 37.38.6, Tag 055U]{TomeAStacksSmoothPoints}.
Their divisors have positive degree on every fiber and are relatively
ample \citep[Lemmas 33.44.14 and 37.50.3, Tags 0B5X and
0D2S]{TomeAStacksAmpleSections}. After restricting to an affine base
their complements form a two-affine cover \(U,V\): a sufficiently
high power of each divisor line embeds \(X\) in projective space,
including the power of its defining section among the coordinates,
and its complement is closed in the associated affine chart.
For a class \((\omega_U,\omega_V;b)\), with
\(\omega_V-\omega_U=\dd b\), its square is represented by
\[
b\omega_V-\omega_U b=b\,\dd b
\]
in \(\check C^1(\omega)\).
The trace of a principal-part representative at the omitted section
is its residue, by the compatibility of normalized proper trace and
local residue \citep[diagram (4.1.5) and Section 5.1,
pp.~22 and 24]{TomeANayakSastry2019}.
The class \(t^{-m}\dd t\) is evaluated by the same ordered Koszul
counit as the residue against \(t^m\).
Passing through these finite principal-part modules gives the
trace for any Laurent representative.
Write \(b=\sum_m b_m t^m\), with finitely many negative powers.
Then
\[
\operatorname{Res}(b\,\dd b)
 =\sum_{m+n=0}n b_m b_n=0.
\]
Terms with \(n\) and \(-n\) cancel, and the term \(n=0\) vanishes.
This equality is an identity over the coefficient ring. It proves
alternation after a faithfully flat étale cover and hence on \(S\).
Checking geometric fibers alone would not have justified the
assertion over a nonreduced base.

Cartier's transpose theorem over an algebraically closed field is
recorded, with credit to Cartier, by
\citet[Section 10, Proposition 9, p.~40]{TomeASerreMexico1958}.
Oda's definitions and kernel calculations distinguish the full de
Rham operators from the coherent quotient over a perfect field
\citep[Definitions 5.3 and 5.6, Propositions 5.4 and 5.7,
pp.~120--124]{TomeAOda1969}.
The next formulation keeps the family hypotheses and fixes all
pairing signs.

\begin{proposition}[Transpose, kernels and the two ranks]
\label{prop:c-trace-curve-transpose}
With these conventions,
\begin{equation}
\langle\alpha a,z\rangle=S_g(a,\beta z).
\label{eq:c-trace-alpha-beta}
\end{equation}
Thus \(\beta\) is the transpose of \(\alpha\) under the identification
\(H\to H^\vee,\ z\mapsto\langle -,z\rangle\), and
\(\im\alpha\) is Lagrangian. If \(H'=F_S^*H\), define
\begin{equation}
F_H=\alpha q':H'\to H,\qquad
V_H=\iota'\beta:H\to H'.
\label{eq:c-trace-fv}
\end{equation}
Then \(F_H,V_H\) are adjoint, \(F_HV_H=V_HF_H=0\), and
\begin{equation}
\begin{aligned}
\ker F_H&=\im V_H=W',\\
\ker V_H&=\im F_H=\im\alpha .
\end{aligned}
\label{eq:c-trace-fv-kernels}
\end{equation}
In particular, \(F_H\) has rank \(g\) on every fiber.
The maps \(F_V\) and \(C_W\) are transposes under Serre duality.
They are isomorphisms exactly when \(W\) and \(\im\alpha\)
are complementary in \(H\).
\end{proposition}

\proofidea Cartier's transpose relation follows by applying the
projection formula to the product of two cocycles and then composing
the traces. Once that relation is fixed, the kernels and ranks follow
from injectivity and surjectivity in the two exact sequences. This
separates the constant rank of the full de Rham operator from the
variable rank of its coherent quotient, as in Oda's field formulation.

\begin{proof}
For a \v Cech representative \(a_{ij}\) and a de Rham representative
\((\omega_i,b_{ij})\), the first product in
\eqref{eq:c-trace-alpha-beta} is represented by
\(F^*a_{ij}\,\omega_j\).
Cartier sends this to \(a_{ij}C\omega_j\), by the projection formula.
Transitivity of the finite and proper traces proves
\eqref{eq:c-trace-alpha-beta}. Taking \(z=\alpha a_1\) shows
isotropy, since \(\beta\alpha=0\); its rank \(g\) then makes
\(\im\alpha\) Lagrangian.

For \(z'\in H'\) and \(z\in H\), the two sign identities give
\[
\langle F_Hz',z\rangle
=S_g(q'z',\beta z)
=\langle z',\iota'\beta z\rangle.
\]
Thus the maps are adjoint with the stated convention.
The composite \(F_HV_H\) vanishes because \(q'\iota'=0\);
the composite \(V_HF_H\) vanishes because \(\beta\alpha=0\).
Injectivity of \(\alpha,\iota'\) and surjectivity of \(q',\beta\)
give \eqref{eq:c-trace-fv-kernels}. They also give
\(\rank F_H=\rank\im\alpha=g\).

Finally, for \(a\in V'\) and \(w\in W\),
\[
S_f(F_Va,w)=\langle\alpha a,\iota w\rangle
          =S_g(a,C_Ww).
\]
Hence \(F_V\) and \(C_W\) are transposes.
The restriction of \(q\) to \(\im\alpha\) is \(F_V\), so its
invertibility is equivalent to complementarity with \(W=\ker q\).
Equivalently, the restriction of \(\beta\) to \(W\) is \(C_W\)
and is invertible. This proves the final equivalences over \(S\),
and therefore on any specified ordinary locus.
\end{proof}

\input{his/cartier-curve-diagram.tex}

Ordinarity concerns the latter coherent map. It is not detected by
asking whether \(F_H\) has rank \(g\), because that rank is constant
for all the curves under discussion.

\subsection{The quotient sheaf measures one-step corank}

Over a field, the exact sequences
\[
0\to\mathcal O_{X'}\to F_*\mathcal O_X\to Q\to0,
\qquad
0\to Q\xrightarrow{\dd}F_*\omega\overset C\longrightarrow\omega'\to0
\]
give
\begin{align}
0&\to H^0(X',Q)\to V'\overset{F_V}\longrightarrow V
   \to H^1(X',Q)\to0,
\label{eq:c-trace-q-functions}\\
0&\to H^0(X',Q)\to W\overset{C_W}\longrightarrow W'
   \to H^1(X',Q)\to0.
\label{eq:c-trace-q-forms}
\end{align}
In the second line the final trace map between the one-dimensional
top cohomology spaces is an isomorphism, by trace transitivity.
The quotient pairing identifies
\(Q\simeq Q^\vee\otimes\omega'\); Serre duality consequently gives
\[
H^1(X',Q)\simeq H^0(X',Q)^\vee.
\]
The common corank of \(F_V\) and \(C_W\) is \(h^0(X',Q)\).
This is a one-step statement; it does not identify stable ranks of
iterated Frobenius maps.

\begin{example}[Two elliptic curves in characteristic two]
\label{ex:c-trace-elliptic}
Regular differentials make the distinction visible: Cartier fixes a
logarithmic differential and kills an exact one. We check regularity
at the affine exceptional point and at infinity, so that the local
formulas determine the global operators.

Over \(\mathbf F_2\), consider
\[
E_{\rm o}:y^2+xy=x^3+1,\qquad
E_{\rm s}:y^2+y=x^3.
\]
Both are smooth. For the first equation the affine partial
derivatives are \(y+x^2,x\), whose simultaneous vanishing gives
\((0,0)\), off the curve. For the second, the \(y\)-derivative is
\(1\). On each projective closure the sole point at infinity is
\([0:1:0]\), where the \(Z\)-derivative is \(1\).

Regular invariant differentials are \(\dd x/x\) on \(E_{\rm o}\)
and \(\dd x\) on \(E_{\rm s}\). At the possible affine problem
\(x=0\) on the first curve,
\(\dd x/x=\dd y/(y+x^2)\), whose denominator is a unit.
At infinity put \(u=X/Y,\ v=Z/Y\). On the first curve,
\[
v+uv=u^3+v^3,\qquad
\frac{\dd x}{x}=\frac{\dd u}{1+u+v^2}.
\]
For the second, \(v+v^2=u^3\) gives
\(\dd v=u^2\dd u\) and \(\dd x=\dd(u/v)=\dd u\).
These formulas verify regularity and nonvanishing at infinity.

In the separating coordinate \(x\), Cartier fixes the logarithmic
differential \(\dd x/x=x^{-2}x\,\dd x\), whereas it kills
\(\dd x\). Thus the coherent Frobenius ranks are respectively
\(1\) and \(0\). On both curves, \(H\) has dimension two and
\(F_H\) has rank one.

Here \(Q\) has degree zero and \(Q^{\otimes2}\simeq\mathcal O\).
For \(E_{\rm o}\), \eqref{eq:c-trace-q-functions} gives \(h^0(Q)=0\);
it is a nontrivial line of order two. For \(E_{\rm s}\), \(h^0(Q)=1\);
a nonzero section of a degree-zero line has no zeros, so \(Q\)
is trivial.
\end{example}

\section{Hypotheses required by the extensions}

All the algebraic pairings above allow arbitrary coefficient rings
of characteristic \(p\). The geometric applications retain separate
conditions: proper smoothness for duality by top differential forms,
smoothness of the Picard group for cancellation by its relative
Frobenius, and local freeness with base change for individual
cohomology statements in families.
For nonsmooth schemes, \eqref{eq:c-trace-nonsmooth} is the established
complex-valued construction, and its maps on cohomology sheaves are
always available. Replacing the whole complexes by a single shifted
sheaf, or expressing them by Frobenius base change, requires the
additional conditions stated there.
The conic example establishes an obstruction over a particular
imperfect field; Proposition~\ref{prop:c-trace-imperfect-quantifier}
rules out the stronger universal assertion.